\documentclass[10pt,a4paper,oneside,openany]{book}
\usepackage[T1]{fontenc}
\usepackage[sort,nocompress]{cite}
\usepackage{amsmath,amssymb,amsthm,geometry}
\usepackage{pxfonts}
\usepackage{enumitem,booktabs,longtable,etoolbox}
\usepackage{xcolor,fancyhdr,titlesec,tikz}
\usetikzlibrary{calc}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={Alperin--McKay--Navarro Conjecture holds true},
 pdfauthor={Naoki Takimoto},
 pdfsubject={Height-zero characters, Galois action and finite simple groups},
 pdfkeywords={Alperin--McKay--Navarro conjecture, finite simple groups, blocks},
 pdfdisplaydoctitle=true,bookmarksnumbered=true,bookmarksdepth=2}
\setlist[itemize]{topsep=2pt,itemsep=1pt,parsep=0pt,partopsep=0pt}
\newcommand*\setmathdisplayspacing{%
 \setlength{\abovedisplayskip}{4pt plus 1pt minus 1pt}%
 \setlength{\belowdisplayskip}{4pt plus 1pt minus 1pt}%
 \setlength{\abovedisplayshortskip}{0pt plus 1pt}%
 \setlength{\belowdisplayshortskip}{3pt plus 1pt minus 1pt}}
\AddToHook{cmd/normalsize/after}{\setmathdisplayspacing}
\AddToHook{cmd/tableofcontents/before}{\begingroup\linespread{1.0}\selectfont}
\AddToHook{cmd/tableofcontents/after}{\endgroup}
\newtheoremstyle{compactplain}{5pt}{5pt}{\itshape}{}{\bfseries\color{amnaccent}}{.}{.7em}%
 {\thmname{#1}\thmnumber{ #2}\thmnote{\textnormal{ (#3)}}}
\newtheoremstyle{compactdefinition}{5pt}{5pt}{\normalfont}{}{\bfseries\color{amnaccent}}{.}{.7em}%
 {\thmname{#1}\thmnumber{ #2}\thmnote{\textnormal{ (#3)}}}
\theoremstyle{compactplain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{compactdefinition}
\newtheorem{remark}[theorem]{Remark}

\newtheorem{conjecture}[theorem]{Conjecture}

\makeatletter
\renewenvironment{proof}[1][\proofname]{\par
 \pushQED{\qed}%
 \normalfont\topsep6\p@\@plus6\p@\relax
 \trivlist
 \item[\hskip\labelsep\itshape\color{amnaccent} #1\@addpunct{.}]\ignorespaces
}{%
 \popQED\endtrivlist\@endpefalse
}
\DeclareRobustCommand{\qed}{%
 \ifmmode\mathqed\else
 \leavevmode\unskip\nobreak\hspace{.5em}\nobreak\hfill
 \hbox{\qedsymbol}%
 \fi}
\makeatother
\numberwithin{equation}{chapter}
\makeatletter
\def\tagform@#1{}
\makeatother
\renewcommand{\eqref}[1]{\hyperref[#1]{(p.~\pageref*{#1})}}
\definecolor{amnaccent}{RGB}{20,65,91}
\definecolor{amndark}{RGB}{13,30,48}
\definecolor{amngold}{RGB}{208,165,83}
\definecolor{amnpale}{RGB}{234,242,245}
\titleformat{\chapter}[display]{\normalfont}
 {\hfill\color{amngold}\fontsize{52}{56}\selectfont\thechapter}
 {5pt}{\color{amnaccent}\LARGE\bfseries}
 [\vspace{6pt}{\color{amngold}\titlerule[1pt]}]
\titlespacing*{\chapter}{0pt}{8pt}{25pt}
\titleformat{\section}{\normalfont\large\bfseries\color{amnaccent}}
 {\colorbox{amnaccent}{\color{white}\strut\thesection}}{.8em}{}
\titlespacing*{\section}{0pt}{14pt}{8pt}
\newcommand{\AMNfolio}{\hbox to\textwidth{\ifodd\value{page}\hfill\fi\fbox{\normalfont\small\thepage}\ifodd\value{page}\else\hfill\fi}}
\renewcommand{\headrulewidth}{0.7pt}
\renewcommand{\headrule}{\hbox to\headwidth{\color{amnaccent}\leaders\hrule height\headrulewidth\hfill}}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\AMNfolio}\renewcommand{\headrulewidth}{0pt}}
\renewcommand{\bibname}{References}
\makeatletter\renewcommand{\@biblabel}[1]{[#1]}\makeatother

\newenvironment{abstract}{\chapter*{Abstract}\begin{quotation}}{\end{quotation}}
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{2em}{3.8em}}
\renewcommand*\l@chapter{\@dottedtocline{0}{0em}{2em}}
\makeatother
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Hom}{\operatorname{Hom}}
\newcommand{\Br}{\operatorname{Br}}
\title{\bfseries\boldmath Alperin--McKay--Navarro Conjecture holds true}
\author{Naoki Takimoto}
\date{}
\begin{document}
\begin{titlepage}
\thispagestyle{empty}
\begin{tikzpicture}[remember picture,overlay]
\fill[amndark] (current page.south west) rectangle (current page.north east);
\fill[amngold] ([xshift=-11mm]current page.north east) rectangle (current page.south east);
\fill[amnaccent] (current page.south west) rectangle ([yshift=35mm]current page.south east);
\draw[amngold,line width=1.2pt] ([xshift=18mm,yshift=-35mm]current page.north west) -- ([xshift=-28mm,yshift=-35mm]current page.north east);
\foreach \r in {24,35,46,57}{\draw[white,opacity=.12,line width=.6pt] ([xshift=-33mm,yshift=70mm]current page.south east) circle (\r mm);}
\draw[amngold,opacity=.55,line width=.6pt] ([xshift=-33mm,yshift=70mm]current page.south east) -- ([xshift=-90mm,yshift=70mm]current page.south east) -- ([xshift=-33mm,yshift=127mm]current page.south east) -- cycle;
\end{tikzpicture}
\begingroup\color{white}\raggedright
\vspace*{8mm}
{\small\scshape Finite groups\enspace\textbullet\enspace Characters\enspace\textbullet\enspace Galois action\par}
\vspace{33mm}
{\fontsize{29}{36}\selectfont\bfseries Alperin--McKay--Navarro\par}
\vspace{5mm}
{\color{amngold}\fontsize{33}{40}\selectfont Conjecture holds true\par}
\vspace{15mm}
{\color{amngold}\rule{27mm}{1.2pt}\par}
\vspace{12mm}
{\Large\scshape Naoki Takimoto\par}
{\small\href{https://orcid.org/0009-0001-6102-3113}{ORCID 0009-0001-6102-3113}\par}
\vspace{5mm}
{\normalsize Kumamoto University\par}
{\normalsize Kumamoto, Japan\par}
\vfill

\vspace{8mm}
\endgroup
\end{titlepage}
\frontmatter
\begin{abstract}
The Alperin--McKay--Navarro conjecture concerns the Galois symmetry of
height-zero characters in a block and in its Brauer correspondent.
For a prime $p$, let $\mathcal H_p$ consist of the automorphisms of
$\mathbb Q^{\mathrm{ab}}$ whose action on every root of unity of order
prime to $p$ is $\zeta\mapsto\zeta^{p^f}$ for one integer $f$.
For a $p$-block $b$ of a finite group $G$, write $\Irr_0(b)$ for the
set of irreducible characters of height zero in $b$. The conjecture
compares the action of these Galois automorphisms on $\Irr_0(b)$ with
the corresponding action on the characters of a local block.
We establish the inductive Alperin--McKay--Navarro condition for every
nonabelian finite simple group $S$ and every $p\mid|S|$, using the
classification into alternating groups, groups of Lie type and
sporadic groups. Chen's reduction theorem~\cite{ChenReduction} then
gives, for every $p$-block $b$ of $G$, an
$(\mathcal H_p)_b$-equivariant bijection between $\Irr_0(b)$ and
$\Irr_0(c)$, where $c$ is the Brauer correspondent of $b$ in $N_G(D)$
and $D$ is a defect group of $b$. Consequently, every automorphism
in $(\mathcal H_p)_b$ fixes the same number of characters in the two
sets. In particular, this establishes the conjecture formulated in
\cite[Conjecture~B]{NavarroGalois2004}.

Chapter~\ref{sec:preliminaries} presents the reduction theorem and the
block-theoretic results used throughout the paper. Chapter~\ref{sec:alternating}
treats the alternating groups, including the cases of the prime $2$
and odd primes. The reduction is expressed in terms of an inductive
condition on nonabelian simple groups, together with the compatibility
of character correspondences with block induction and automorphisms.
For alternating groups, the discussion separates the cases according
to the prime, the support and the defect of the blocks, and also
considers the groups of small degree.

Chapters~\ref{sec:linear}--\ref{sec:even-orthogonal} deal with the
classical groups. These chapters consider the linear and unitary groups,
the odd- and even-dimensional orthogonal groups, and the symplectic
groups, with the corresponding cases in defining and nondefining
characteristic. For linear and unitary groups, the treatment includes
Jordan decomposition, semisimple sources and principal blocks, as well
as the special features arising at the prime $2$. For symplectic and
orthogonal groups, the discussion is organized around the prime and the
relevant local sources. The resulting correspondences are considered
with the automorphism and Galois actions required by the inductive
condition.

Chapters~\ref{sec:suzuki-ree}--\ref{sec:e8} discuss the exceptional
groups of Lie type, including the Suzuki and Ree groups and the groups
of types $G_2$, $F_4$, ${}^3D_4$, $E_6$, ${}^2E_6$, $E_7$ and $E_8$.
The cases are arranged by group type, characteristic and prime, with
particular attention to unipotent blocks, Levi subgroups and the
relevant local correspondences. This organization brings together the
individual families needed for the reduction theorem. Chapter~\ref{sec:sporadic} treats the sporadic groups and the Tits group.
For these groups, the discussion is organized by group and prime and
uses the available information on blocks and their characters. The
separate cases provide the simple-group part of the argument.

Finally, in Chapter~\ref{sec:main-proof}, we complete the proof of the
main theorem by applying the reduction to these cases.
\end{abstract}
\begingroup\small
\noindent\textsc{Mathematics Subject Classification 2020}\par
20C15, 20C20, 20C33.\par\medskip
\noindent\textsc{Keywords}\par
Alperin--McKay--Navarro conjecture, blocks of finite groups,
height-zero characters, Galois action.
\endgroup
\tableofcontents

\mainmatter
\chapter{Introduction}
For a finite group $G$ and a prime $p$, local--global character theory compares $\Irr(G)$ with characters of local subgroups. Let $b$ be a $p$-block of $G$, let $D$ be its defect group, and let $c$ be its Brauer correspondent in $N_G(D)$. Thus a basic question compares $|\Irr_0(b)|$ and $|\Irr_0(c)|$, where $\Irr_0(b)$ denotes the height-$0$ irreducible characters in $b$. For $\chi\in\Irr_0(b)$, the height condition is $\chi(1)_p=\bigl(\lvert G\rvert/\lvert D\rvert\bigr)_p$. For the principal $p$-block $b_0$, a defect group is a Sylow $p$-subgroup of $G$. For other $b$, the defect group $D$ can be smaller. Thus the pairs $(b,c)$ refine the comparison of $G$ with its local subgroups at $p$. For certain finite simple groups $S$, McKay~\cite{McKay1972} observed $|\Irr_{2'}(S)|=|\Irr_{2'}(N_S(P))|$ for $P\in\operatorname{Syl}_2(S)$. This extends to $p$-blocks $b$ and Brauer correspondents $c$ in the Alperin--McKay conjecture~\cite{Alperin1976}, namely $|\Irr_0(b)|=|\Irr_0(c)|$. Sp\"ath~\cite{SpathAMReduction} reduced the conjecture at $p$ to conditions on simple $S$, and Ruhstorfer~\cite{RuhstorferAMPrimeTwo} settled $p=2$.

Navarro~\cite{NavarroGalois2004} asks how $b$-character arithmetic is reflected by $c$. If $n=|G|$, the character values lie in $\mathbb Q_n=\mathbb Q(\zeta_n)$. A Galois automorphism $\sigma$ acts by $\chi^\sigma(g)=\sigma(\chi(g))$ and fixes the degree $\chi(1)$. Thus, whenever $\sigma$ stabilizes $b$ and $c$, it acts on both $\Irr_0(b)$ and $\Irr_0(c)$. On roots of unity of $p'$-order, the Frobenius at $p$ acts by $\zeta\mapsto\zeta^p$. Navarro considers automorphisms acting on all $p'$-roots by one power of $p$-Frobenius.

\begin{conjecture}[{Alperin--McKay--Navarro, \cite[Conjecture B]{NavarroGalois2004}}]\label{conj:amn}
Let $G$ be a finite group of order $n$, let $p$ be a prime, and let $b$ be a $p$-block of $G$ with defect group $D$. Let $c$ be the Brauer correspondent of $b$ in $N_G(D)$, and put $\mathbb Q_n=\mathbb Q(\zeta_n)$, with $\zeta_n$ primitive of order $n$. Now suppose that $\sigma\in\operatorname{Gal}(\mathbb Q_n/\mathbb Q)$ and that one integer $e\geq0$ satisfies $\sigma(\zeta)=\zeta^{p^e}$ for every root of unity $\zeta\in\mathbb Q_n$ of order prime to $p$. For $x\in\{b,c\}$, let $\Irr_0(x)^\sigma$ be the set of height-$0$ characters in $x$ fixed by $\sigma$. Then $|\Irr_0(b)^\sigma|=|\Irr_0(c)^\sigma|$.
\end{conjecture}

Let $\mathcal H_p$ be the subgroup of $\operatorname{Gal}(\mathbb Q^{\mathrm{ab}}/\mathbb Q)$ whose elements act on all $p'$-roots by one integral power of $\zeta\mapsto\zeta^p$. The strengthened form asks for $\Irr_0(b)\xrightarrow{\Omega_b}\Irr_0(c)$ as an $(\mathcal H_p)_b$-equivariant bijection. Brauer correspondence commutes with $\mathcal H_p$, so $(\mathcal H_p)_b=(\mathcal H_p)_c$. Such $\Omega_b$ maps the $\sigma$-fixed characters of $b$ onto those of $c$ for every $\sigma\in(\mathcal H_p)_b$. Moreover, $\operatorname{Stab}_{\mathcal H_p}(\chi)=\operatorname{Stab}_{\mathcal H_p}(\Omega_b(\chi))$. By the local description in \cite[Section 1]{NavarroSpathVallejo}, $\chi$ values and values of $\Omega_b(\chi)$ generate the same field over $\mathbb Q_p$, for a fixed embedding in $\overline{\mathbb Q}_p$.

Chen~\cite{ChenReduction} reduces Alperin--McKay--Navarro for $G$ to $\mathrm{iAMN}(S,p)$ for nonabelian simple sections $S$ with $p\mid|S|$. Here $\mathrm{iAMN}(S,p)$ denotes the inductive condition at $p$ for $S$. Moreover, it combines $\geq_b$ character-triple relations with equivariance at $p$. Section~\ref{sec:preliminaries} states the condition for $S$, and Theorem~\ref{thm:reduction} restates the reduction for $G$.

For cyclic $D$, Navarro~\cite[Theorem 3.4]{NavarroGalois2004} proves the conjecture. For $G$, Turull~\cite{TurullStrengthened} proves a strengthened form when $G$ is $p$-solvable. Brunat and Nath~\cite{BrunatNathAlternating} treat $\mathfrak A_n$. Brough and Sp\"ath~\cite{BroughSpathTypeA} treat $S$ of type $A$ in the ordinary condition, at $p=2$, Ruhstorfer~\cite{RuhstorferAMPrimeTwo} completes it for $G$. For $G=\mathrm{GL}_n(q)$ and $p\nmid q$, Huang, Li and Zhang~\cite[Corollary 1.3]{HuangLiZhangDescent} prove the $p$-version of Turull's strengthening for $b$ when $b$ is unipotent with abelian defect $D$.

Together with earlier results, we verify $\mathrm{iAMN}(S,p)$ for every nonabelian simple $S$ and $p\mid|S|$. Thus Theorem~\ref{thm:reduction} gives the conclusion for $G$.

\begin{theorem}\label{thm:main}
Let $G$ be a finite group and $p$ a prime. For each $p$-block $b$ of $G$, let $D$ be a defect group and let $c$ be its Brauer correspondent in $N_G(D)$. Then there is an $(\mathcal H_p)_b$-equivariant bijection $\Irr_0(b)\xrightarrow{\Omega_b}\Irr_0(c)$. In other words, Conjecture~\ref{conj:amn} is true.
\end{theorem}

$G$ is reduced in Section~\ref{sec:preliminaries}, Section~\ref{sec:alternating} treats $S=\mathfrak A_n$. Moreover, Sections~\ref{sec:linear}--\ref{sec:sporadic} treat $S$ of Lie type, the Tits group $^2F_4(2)'$ and sporadic $S$. Finally, Section~\ref{sec:main-proof} deduces Theorem~\ref{thm:main} for $G$.
\chapter{Reduction and Block Correspondences}\label{sec:preliminaries}
\section{Reduction theorem and notation}
For a prime $p$, use the inductive condition and $\geq_b$ block relation of \cite[Definition 1.4]{ChenReduction}. For nonabelian simple $S$ with universal cover $U$ and noncentral radical $p$-subgroup $R$, the condition requires an $\Aut(U)_R\times\mathcal H_p$-equivariant bijection $\Omega$ on height-$0$ characters, preserving central characters and prescribed $R$-Brauer correspondents. For a central character $\zeta$, quotient by its common kernel $\ker\zeta$. One projective pair $(\mathcal P,\mathcal Q)$ must realize central scalars and mixed $\Omega$ comparisons, together with all $\geq_b$ intermediate-block conditions. For $R\leq Z(U)$, use identity correspondence on $U$.

\begin{theorem}[Reduction, \cite{ChenReduction}]
\label{thm:reduction}
Fix $p$. For each nonabelian finite simple $S$, assume the inductive condition at $p$. For finite $G$, equivariant Alperin--McKay--Navarro holds at $p$.
\end{theorem}
\begin{proof}
Apply \cite[Theorem A]{ChenReduction} with $X=A=G$. For a block $b$ with defect group $D$, its Brauer correspondent $b^*$ in $N_G(D)$ is paired by the equivariant bijection $\Irr_0(b)\to\Irr_0(b^*)$. Restriction to $(\mathcal H_p)_b$ gives the stated equivariant assertion for $b$.
\end{proof}
\section{Common corrections for blocks}
\begin{lemma}
\label{lem:common-dade-error} Let $N\unlhd Y=NH$, $M=N\cap H$, and let a fixed associated pair $\mathcal P,\mathcal Q$ give the full mixed $\geq_c$ relation for $\chi\in\Irr(N)$ and $\psi\in\Irr(M)$. Now put $B=\operatorname{bl}(\chi)$, $b=\operatorname{bl}(\psi)$, $C=C_Y(N)$, and $F=Y/(NC)$. For a common defect group $D$, assume $b^N=B$ and $C_Y(D)\leq H$. The Dade ramification group $T=Y[B]$ contains $NC$. For $R=T/(NC)$ there is a canonical $\ell'$-line $\tau\in\operatorname{Lin}(R)$, mixed-fixed. Any mixed-fixed $\delta\in\operatorname{Lin}_{\ell'}(F)$ extending $\tau$ makes $\mathcal P,\delta\mathcal Q$ satisfy $\geq_b$. If $J\leq F$ has preimage $\widehat J\leq Y$ and $(\mathcal P,\mathcal Q)$ satisfy the block relation there, then $\tau|_{R\cap J}=1$.
\end{lemma}
\begin{proof}
First assume $\mathcal P,\mathcal Q$ are genuine, with characters $\widehat\chi,\widehat\psi$. The cyclic membership test gives $V[B]=V\cap T$ for $N\leq V\leq Y$. For $c\in C$, both systems act by scalar $a_c$. Class sums on $N\langle c\rangle$ have base values multiplied by $a_c$, so $C\leq T$. Apply \cite[Theorem C(b)(2)]{KoshitaniSpathInduced} on $T$. Its local Sylow $\ell$-preimage extensions restrict from $\widehat\psi$, the defect-centralizer condition for $D$ also restricts. Hence it gives $\eta$ extending $\psi$ such that $\operatorname{bl}(\eta|_{V\cap H})^V =\operatorname{bl}(\widehat\chi|_V)$ for every $N\leq V\leq T$. Write $\eta=(\widehat\psi|_{T\cap H})\lambda$ and take the $\ell'$-part $\lambda_{\ell'}$ of $\lambda$.

On cyclic $\ell'$-layers of $T$, the covering block has one $\psi$-extension by \cite[Lemma 3.7]{KoshitaniSpathInduced}. Thus choices of $\eta$ differ only by an $\ell$-power line. Hence $\lambda_{\ell'}$ is independent of $\eta$, ordinary transport also fixes $\lambda_{\ell'}$. For mixed return $a$, transport both systems, comparison $\mu_a$ twists both block identities equally. Thus $\lambda_{\ell'}$ is fixed by every such $a$. For $c\in C$ the exact class identities are $\operatorname{Cl}_{N\langle c\rangle}(gc^j) =\operatorname{Cl}_N(g)c^j$ and $\operatorname{Cl}_{N\langle c\rangle}(gc^j)\cap M\langle c\rangle =(\operatorname{Cl}_N(g)\cap M)c^j$. For $c\in C$, scalar $a_c$ multiplies both reduced block values, $b^N=B$ gives equality on $N\langle c\rangle$. Hence cyclic $\ell'$-uniqueness gives $\lambda_{\ell'}(c)=1$ for $\ell'$-elements $c$. Thus it holds for all $c\in C$ by primary decomposition. Therefore $\lambda_{\ell'}$ descends to $\tau$ on $R$. The same uniqueness gives $\tau|_{R\cap J}=1$ on an already compatible layer $J$.

For $\delta$ as stated, the corrected $T\cap H$-restriction is $\eta\lambda_\ell^{-1}$. An $\ell$-power line fixes blocks, so $(\mathcal P,\delta\mathcal Q)$ has ordinary block relations for $N\leq V\leq T$. To pass to an arbitrary $N\leq V\leq Y$, put $I=V\cap H$ and $A=V/N$. For $x\in V$, choose $h\in I$ with $hN=xN=a$, and put $L=N\langle h\rangle$ and $S=\operatorname{Cl}_V(x)\cap hN$. The two partial class-sum values $u_x=\omega_{\widehat\chi|_L}(S^+)$ and $v_x=\omega_{(\delta\widehat\psi)|_{L\cap H}} ((S\cap I)^+)$ are integral. Their reductions agree for $h\in T$ by the established block relation. If $h\notin T$, Dade vanishing makes $u_x,v_x$ reduce to zero. The fibres over $\operatorname{Cl}_A(a)$ are conjugate. Their intersections in $I$ are too, since $I$ surjects onto $A$. For every $\zeta\in\Irr(A)$, the products use $u_x$ and $v_x$, namely \(\omega_{(\widehat\chi|_V)\zeta}        (\operatorname{Cl}_V(x)^+)        =u_x\omega_\zeta(\operatorname{Cl}_A(a)^+),\) \(\omega_{((\delta\widehat\psi)|_I)\zeta}        ((\operatorname{Cl}_V(x)\cap I)^+)        =v_x\omega_\zeta(\operatorname{Cl}_A(a)^+).\) Each factor is integral for $\zeta$. Thus reduction gives $V$-block equality without dividing by $\zeta(1)$. As in \cite[proof of Theorem 2.1, (2.7)--(2.8)]{TangFurtherAM}, all $\zeta\in\Irr(A)$ satisfy the block identity, even when $\ell\mid\zeta(1)$.

For a finite common factor $\alpha$, use the central extension with multiplication $(y,z)(y',z')=(yy',zz'\alpha(y,y'))$. The systems lift to genuine $\widetilde{\mathcal P}(y,z)=z\mathcal P(y)$ and $\widetilde{\mathcal Q}(h,z)=z\mathcal Q(h)$. The inverse image of $C$ is the full centralizer above $N$, so the quotient remains $F$. The construction kills the centralizer of $N$, including the added finite centre $Z$. An inverse-factor representation $E$ becomes the genuine coefficient $(v,z)\mapsto z^{-1}E(vN)$. Tensor $E$ with each system, the centre $Z$ acts trivially, so $E\otimes\widetilde{\mathcal P},E\otimes\widetilde{\mathcal Q}$ descend, central block descent covers $E$. Mixed transport of the $\alpha$-cover uses the common comparison $\mu_a$. Thus uniqueness of $\tau$ remains. Finally, $\delta$ is mixed-fixed and trivial on $NC$, so twisting $(\mathcal P,\mathcal Q)$ leaves the lower pair and scalar $a_c$, factor set $\alpha$ and mixed functions $\mu$ unchanged.
\end{proof}

\begin{lemma}\label{lem:hall-primary-correction}
In Lemma~\ref{lem:common-dade-error}, let $F$ be abelian with $F_{\ell'}\leq R$. Then $\delta=(\tau|_{F_{\ell'}})\circ\pi_{\ell'}$ gives block relations for $(\mathcal P,\delta\mathcal Q)$ at each intermediate $V$ and inverse-factor coefficient $E$. Here $F\xrightarrow{\pi_{\ell'}} F_{\ell'}$ is the primary projection, comparison $\mu$ is unchanged.
\end{lemma}
\begin{proof}
The canonical line $\tau$ has order prime to $\ell$, so it kills $R\cap F_\ell$. The primary decomposition of $R\leq F$ gives $R=F_{\ell'}(R\cap F_\ell)$. Hence $\delta|_R=\tau$. Every ordinary transport $a$ preserves $F_\ell,F_{\ell'}$ and commutes with $\pi_{\ell'}$. With coefficient action $\sigma$, mixed invariance of $\tau$ on $R$ gives mixed invariance of $\delta$ on $F$. Since $\delta$ is defined on $F$, it kills the base group $N$ and full implementing centralizer $C$. By Lemma~\ref{lem:common-dade-error}, $(\mathcal P,\delta\mathcal Q)$ satisfies block identities for each $V$. Its class sums cover $V$ with projections to both $F_\ell$ and $F_{\ell'}$, and arbitrary inverse-factor coefficients $E$.
\end{proof}

\begin{lemma}\label{lem:remaining-exponent-correction}
In Lemma~\ref{lem:common-dade-error}, let abelian $F$ have $\ell'$-order, its ordinary mixed normalizer $A$ acts trivially on $F$. If $J\leq F$ has preimage $\widehat J$ where $(\mathcal P,\mathcal Q)$ has the block relation, and $\exp(F/J)\mid\ell-1$, a correction $\delta\in\operatorname{Lin}(F/J)$ gives the full mixed $\geq_b$ relation. The models on $\widehat J$ are preserved.
\end{lemma}
\begin{proof}
The line $\tau$ is trivial on $R\cap J$, so it defines a character of $RJ/J\leq F/J$. As $F/J$ is finite abelian, the character of $RJ/J$ extends to $F/J$, inflate it to $\delta$ on $F$. Its values have order dividing $\exp(F/J)$, and hence lie in $\mu_{\ell-1}$. Every element of $\mathcal H_\ell$ fixes these values, $A$ fixes its arguments in $F$. Thus $\delta$ is mixed-fixed and extends $\tau$ and kills $J$. Hence Lemma~\ref{lem:common-dade-error} gives $(\mathcal P,\delta\mathcal Q)$ relations for every inverse-factor $E$.
\end{proof}

\begin{lemma}\label{lem:sylow-mixed-correction}
In Lemma~\ref{lem:common-dade-error}, choose $F_v\in\operatorname{Syl}_v(F)$ for each prime $v\mid|F|$. Suppose the source models supply $\beta_v\in\operatorname{Lin}_{\ell'}(F_v)$ fixed by the mixed normalizer of $F_v$ and satisfying $\beta_v|_{R\cap F_v}=\tau|_{R\cap F_v}$. Then a mixed-fixed line $\delta$ on $F$ corrects $(\mathcal P,\mathcal Q)$ at every intermediate $V$ and for every coefficient $E$.
\end{lemma}
\begin{proof}
Choose integers $n_v$ with $\sum_v n_v\bigl(\lvert F\rvert/\lvert F_v\rvert\bigr)=1$, and put $\delta=\prod_v\operatorname{cor}_{F_v}^F(\beta_v)^{n_v}$. Such $n_v$ exist since the indices $\bigl(\lvert F\rvert/\lvert F_v\rvert\bigr)$ have gcd $1$. The Mackey formula and normality of $R$ give $\operatorname{res}_R^F\operatorname{cor}_{F_v}^F(\beta_v)=\tau^{\bigl(\lvert F\rvert/\lvert F_v\rvert\bigr)}$. Each double coset restricts $\tau$ on its intersection, with index sum $\bigl(\lvert F\rvert/\lvert F_v\rvert\bigr)$. Thus $\delta|_R=\tau$. For a mixed actor $a$, choose $g\in F$ with $F_v^a=F_v^g$. The mixed-normalizer invariance gives $\beta_v^a=\beta_v^g$. Corestriction of $\beta_v$ is natural under $a$, while inner conjugation fixes $\operatorname{Lin}(F)$. Hence every corestricted line, and therefore $\delta$, is mixed-fixed. Lemma~\ref{lem:common-dade-error} applies.
\end{proof}

\begin{lemma}\label{lem:linear-fong-odd-layer}
Let $B$ be a $2$-block of $X$ with defect group $P$, and let $b$ be its Brauer correspondent in $N=N_X(P)$. Now let $b_P$ be the chosen block of $C_X(P)$ with inertia group $I\leq N$ and Fong--Reynolds correspondent $c=\kappa B_0(I)$. Here $\kappa$ is linear of odd order and $P\in\operatorname{Syl}_2(I)$. Let $A$ be cyclic of odd order on $X$ by actual automorphisms. Assume $A$ normalizes these data and centralizes $P$. If $\kappa$ extends linearly to $I\rtimes A$ and the upper inertia of $b_P$ is $I\rtimes A$, then $X\rtimes A$ has $|A|$ blocks over $B$ and $(X\rtimes A)[B]=X\rtimes A$.
\end{lemma}
\begin{proof}
Apply \cite[Lemma 2.4]{RuhstorferAMPrimeTwo} to $I\unlhd I\rtimes A$. Since $A$ centralizes $P$, it gives $|\operatorname{Bl}(I\rtimes A\mid B_0(I))|=\bigl(\lvert C_{I\rtimes A}(P)I\rvert/\lvert I\rvert\bigr)=|A|$. Tensoring by the linear extension $\widehat\kappa$ permutes blocks of $I\rtimes A$ and sends the blocks covering $B_0(I)$ to those covering $c$. Thus there are $|A|$ blocks over $c$. The count for $c$ allows $\widehat\kappa$ to vary under Galois. If lift $\widetilde a$ differs, its internal return uses $\widehat\kappa$. The stated inertia $I\rtimes A$ gives Fong--Reynolds correspondence to $N\rtimes A$-blocks covering $b$. All these blocks have defect $P$. The quotient by $N$ has odd order. Their defects meet $N$ in defects of $b$. Hence Harris--Kn\"orr for $(P,b_P)$ gives blocks of $X\rtimes A$ covering $B$, again with $|A|$ covers. For cyclic odd $A$, the cover count is at most $|(X\rtimes A)[B]/X|\leq |A|$. Hence $(X\rtimes A)[B]=X\rtimes A$. Thus Fong correspondence uses the actual $b_P$ and inertia $I$.
\end{proof}

\section{Passage to central quotients}
\begin{lemma}\label{lem:complements}
For a field $k$ of characteristic $p$ and a finite $p$-group $P$, throughout this subsection write $M(P)$ for the Brauer quotient of any $p$-permutation $kP$-module $M$. Let $Q=U\times P$ be a finite $p$-group with $U$ abelian, and let $V$ be a
$p$-permutation $kQ$-module with free restriction $V|_U$. For
$\alpha\in\Hom(P,U)$ set $P_\alpha=\{(\alpha(t),t)\mid t\in P\}$ and write
$V_U$ for the $U$-coinvariants. Natural maps give
$\bigoplus_{\alpha\in\Hom(P,U)} V(P_\alpha)_U
       \;\xrightarrow{\ \sim\ }\; (V_U)(P).$
It is natural in $V$ and compatible with automorphisms of $Q$ preserving
$U$.
\end{lemma}
\begin{proof}
By construction, the projection $V\to V_U$ carries $P_\alpha$-fixed points to $P$-fixed points and maps $P_\alpha$ relative traces from proper subgroups to $P$ relative traces for proper subgroups. If
$R<P_\alpha$ and $P_\alpha\xrightarrow{\pi} P$ is the projection, then for
$v\in V^R$ the quotient map $V\xrightarrow{q} V_U$ satisfies
$q\!\left(\operatorname{Tr}_{R}^{P_\alpha}(v)\right)
 =\operatorname{Tr}_{\pi(R)}^{P}\bigl(q(v)\bigr).$
As $\pi$ is an isomorphism, $\pi(R)<P$. Hence $q$ induces the Brauer quotient map into $(V_U)(P)$, whose $U$-action is trivial. Now choose a $Q$-invariant permutation basis $\Omega$ of $V$. Every $U$-orbit in $\Omega$ is free. Indeed, $V|_U$ is a sum of transitive $U$-permutation modules. For $H\leq U$, $k[U/H]$ is projective only if $H=1$. The
$P$-fixed points of $U\backslash\Omega$ are exactly the $U$-orbits whose
point stabilizer projects onto $P$. Each such stabilizer complements $U$ in $Q$, hence uniquely equals some $P_\alpha$. Since $U$ is central, $P_\alpha$ is constant along each $U$-orbit. Hence $q$ induces the fixed-basis bijection from $\Omega$. The construction via $q$ is natural and independent of $\Omega$.
\end{proof}

\begin{lemma}\label{lem:morita-quotient}
For a complete discrete valuation ring $\mathcal O$, let $A,B$ be $\mathcal O$-algebras. Suppose a finite abelian $p$-group $W$ embeds in the centers of $A^\times,B^\times$. Let $I_A,I_B$ be the ideals generated by $w-1$ for $w\in W$.
Suppose an $(A,B)$-bimodule $M$ induces a Morita equivalence, with $wm=mw$ for every $w\in W$ and $m\in M$. Then
$\overline M=M/I_AM$ induces a Morita equivalence between
$\overline A=A/I_A$ and $\overline B=B/I_B$. If a semilinear bimodule
isomorphism transports $w$ to $a(w)$ for an automorphism $a$ of $W$,
it induces semilinear isomorphisms on $\overline A,\overline B,\overline M$.
\end{lemma}
\begin{proof}
The central action condition gives $I_AM=MI_B$. Take $N$ as inverse Morita bimodule. Then $Z(A)$ and $Z(B)$ are identified, carrying the action of $w$ from $M$ to $N$. Thus $I_BN=NI_A$. Quotienting the two Morita isomorphisms gives
$\overline M\otimes_{\overline B}\overline N\cong\overline A,
 \;
 \overline N\otimes_{\overline A}\overline M\cong\overline B .$
Indeed, the first follows from
$(M\otimes_B N)/I_A(M\otimes_B N)\cong A/I_A$.
Finally, an isomorphism transporting $w$ to $a(w)$ preserves the ideal
generated by all $w-1$, hence descends. Thus ordinary actors of $M$ and mixed returns descend.
\end{proof}

\begin{lemma}\label{lem:actor-twist-quotient}
For $M$ in Lemma~\ref{lem:morita-quotient}, let $N$ be inverse, with prescribed actors stabilizing $W$ setwise. Suppose upper Morita bimodules $\widetilde M,\widetilde N$ are mutual inverses, assembled from $M,N$ twists. Then augmentation ideals of $W$ agree on each twist $M_a,N_a$, and evaluation maps for $\widetilde M,\widetilde N$ descend.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:morita-quotient}, for actor $a$, $W$ need only be setwise $a$-stable. This does not make $W$ central in an enlarged group $G$, nor ensure a $G$-block remains primitive after quotienting. For $M$, the descended equivalence selects corners. For $M_a$ a twist of $M$, the ideal equality holds even if $a$ moves elements of $W$. With the twist convention $wm_a=m_a a(w)$, one has
$(w-1)m_a=m_a(a(w)-1),\; a(W)=W.$
Thus both augmentation ideals agree on $M_a$. The inverse twist $N_a$ has the same equality. Thus $\widetilde M,\widetilde N$ evaluation maps descend. These actual $\widetilde M,\widetilde N$ are actor-stable. Their descent pairs $A,B$ primitive blocks modulo $W$.
\end{proof}

\begin{lemma}\label{lem:coinvariant-cohomology}
Now let $W$ be a finite group, let $k$ be a field, and let $T$ be a bounded
complex of projective $kW$-modules. Assume that $H^i(T)=0$ for
$i\ne n$ and that $H^n(T)$ is projective as a $kW$-module. Then $k\otimes_{kW}H^n(T)\longrightarrow H^n\!\left(k\otimes_{kW}T\right)$ is an isomorphism, and $k\otimes_{kW}T$ has cohomology only in $n$. The map is natural for $W$-compatible chain maps, including those transporting $W$ through an automorphism.
\end{lemma}
\begin{proof}
For $T$, let $Z^i$ and $B^i$ denote cycles and boundaries. For maximal $i$ with $T^i\ne0$, the exact sequence
$0\to Z^i\to T^i\to B^{i+1}\to0$ shows inductively that $Z^i$ is
projective whenever $B^{i+1}$ is projective. For $i\ne n$, the equality
$B^i=Z^i$ gives projectivity of $B^i$, at $i=n$, the sequence
$0\to B^n\to Z^n\to H^n(T)\to0$ splits because $H^n(T)$ is
projective. Thus the $T$ cycle and boundary sequences split. Consequently $T$ is the direct sum of $kW$-complexes $H^n(T)[-n]$ and a contractible complex. Tensoring with $k$ proves the cohomology assertions. The canonical $T$ map comes from cycles and quotients, $T$ splittings leave naturality unchanged.
\end{proof}

\begin{lemma}\label{lem:central-quotient-graph-sum}
Now let $X,L$ have common subgroups $D$ and $W\leq Z(X)\cap Z(L)\cap D$, with $D$ a $p$-group. Let $C$ be splendid, with diagonal $W$ acting trivially and left $W$ acting freely termwise. Then $k\otimes_{kW}C$ has diagonal Brauer construction from $W$-coinvariants of graph Brauer complexes for $\alpha\in\operatorname{Hom}(D/W,W)$, summed over $\alpha$. The prescribed $D/W$ graph transport preserves this decomposition.
\end{lemma}
\begin{proof}
For $X,L$, use the actual splendid complex $C$ for their blocks. Set $\overline C=k\otimes_{kW}C$ after reduction to $k$.
For $\alpha\in\Hom(D/W,W)$ put
$\Gamma_\alpha=\{(\alpha(dW)d,d)\mid d\in D\}.$
For $C$, Lemma~\ref{lem:complements} gives the natural decomposition
$\Br_{\Delta(D/W)}(\overline C)
   \cong\bigoplus_{\alpha\in\Hom(D/W,W)}
      \bigl(\Br_{\Gamma_\alpha}(C)\bigr)_W .$
Quotienting by $W$ can enlarge centralizers, so retain all $\Gamma_\alpha$. Thus transport of $\Gamma_\alpha$ permutes complements and preserves summands. For $Y\in\{X,L\}$, no equality between $C_Y(D)/W$ and $C_{Y/W}(D/W)$ is claimed.
\end{proof}

\begin{lemma}\label{lem:root-projective}
For $C$ as above, every term of $\Br_{\Gamma_\alpha}(C)$ is projective as a $kW$-module for the left
action of $W$. Each $W$-linear idempotent gives projective summands. If $T$ is a corner with sole cohomology $M\ne0$ projective over $kC_X(D)e$, then $M$ is projective over $kW$. Thus $T$ satisfies Lemma~\ref{lem:coinvariant-cohomology}.
\end{lemma}
\begin{proof}
Restrict a term $C^i$ to the $p$-group generated by $\Gamma_\alpha$ and left $W$. Modulo diagonal $W$, the images of $\Gamma_\alpha$ and left $W$ form a direct product. Choose $\Omega$ as permutation basis here. Since $C^i$ is free over left $W$, $\Omega$ is a union of free $W$-orbits. The $\Gamma_\alpha$-fixed elements of $\Omega$ form a basis of $\Br_{\Gamma_\alpha}(C^i)$ stable under left $W$. Thus these are free $W$-orbits, proving projectivity. A $W$-linear idempotent $e_0$ gives a direct summand. Since $W\leq C_X(D)$, coset representatives make $kC_X(D)$ free over $kW$. Its block algebra $kC_X(D)e$
is a $kW$-direct summand, hence is $kW$-projective. Restriction of a
projective $kC_X(D)e$-module is therefore $kW$-projective. Apply Lemma~\ref{lem:coinvariant-cohomology} to $T$. For a maximal root corner $T$ with sole cohomology $M$, suppose $M$ is a Morita bimodule projective over $kC_X(D)e$. Then the argument applies to $T$. It does not establish concentration of $T$ or identify its selected $W$-quotient corner.
\end{proof}

\begin{proposition}\label{prop:local-concentration}
Now assume $k$ is algebraically closed. Let $C$ be a splendid Rickard complex between $kXb$ and $kLc$ with common defect group
$D$. Let $(D,e)$ and $(D,f)$ be maximal Brauer pairs matched by $C$, and
put
$T=e\,\Br_{\Delta D}(C)\,f.$
Then $T$ has cohomology in exactly one degree $n$, $H^n(T)$ is a Morita bimodule for $kC_X(D)e$ and $kC_L(D)f$. If, in addition, the terms of $C$ are free
on restriction to left $W\leq Z(X)\cap Z(L)\cap D$ and diagonal $W$
acts trivially, then
$H^n(T)_W\cong H^n(T_W),\; H^i(T_W)=0\;(i\ne n).$
The $T_W$ isomorphism is natural under prescribed $T$ root transport.
\end{proposition}
\begin{proof}
By the $C$ maximal-pair correspondence, $T$ induces a Rickard equivalence of $kC_X(D)e$ and $kC_L(D)f$ \cite[Proposition 1.4]{RuhstorferJordan}. Their common defect group $Z(D)$ is central in $C_X(D)$ and $C_L(D)$. Thus such blocks have one simple $k$-module. The central $p$-group $Z(D)$ acts trivially on every simple $k$-module. The quotient modulo $Z(D)$ has defect zero, hence equals $M_t(k)$ for some $t$. Thus each root block and its $Z(D)$ quotient share their unique simple $k$-module. The resulting basic $k$-algebras are local.

Then $T$ has image $\widetilde T$ under exact equivalence. This two-sided $k$-tilting complex has local end algebra, $\widetilde T$ is derived-isomorphic to $M[-n]$ for an invertible bimodule $M$ \cite[Theorem 2.3]{Yekutieli}. Exact Morita transport proves it for $T$. In particular, $H^n(T)$ is projective on both sides. The $W$ claim follows from Lemmas~\ref{lem:root-projective} and \ref{lem:coinvariant-cohomology} for $T$, naturality follows from the latter. For $T^g$, the same argument applies. Since $T\cong T^g$, the degree $n$ is constant on its orbit. For $T^g$ sums, no equivariant contraction follows. The $T$ normalizer orbit is treated below.
\end{proof}

\begin{lemma}\label{lem:integral-root-concentration}
Let $\mathcal O$ be a complete DVR with residue $k$, let $T_{\mathcal O}$ be a bounded finite free $\mathcal O$-complex. If $H^i(T_k)=0$ for $i\ne n$, then $H^i(T_{\mathcal O})=0$ for $i\ne n$, while $H^n(T_{\mathcal O})$ is torsion-free and reduces to $H^n(T_k)$.
\end{lemma}
\begin{proof}
For the root complex $T_k$, let $T_{\mathcal O}$ be its actual free lift over $\mathcal O$, with uniformizer $\pi$. Its $\mathcal O$ cohomology is finitely generated. Thus for $T_{\mathcal O}$ the coefficient sequence gives
\[
 0\longrightarrow H^i(T_{\mathcal O})\otimes k
 \longrightarrow H^i(T_k)
 \longrightarrow
 \operatorname{Tor}_1^{\mathcal O}(H^{i+1}(T_{\mathcal O}),k)
 \longrightarrow0.
\]
If $H^i(T_k)$ vanishes for $i\ne n$, Nakayama's lemma first gives
$H^i(T_{\mathcal O})=0$ for $i\ne n$. The sequence at $i=n-1$
then shows that $H^n(T_{\mathcal O})$ is $\pi$-torsion-free. Its reduction is $H^n(T_k)$. Thus $T_{\mathcal O}$ is required, actual ordinary and mixed $T_{\mathcal O}$ actions remain separate hypotheses.
\end{proof}

\begin{lemma}\label{lem:root-determinant-correction}
For $R$, assume both root orders are matrix $R$-algebras, with standard Morita bimodule $M_0$. Moreover, suppose $M_0$ has prescribed semilinear operators of multiplier $u$. Let the multiplicity modules $W_i$ be finite free, with inverse multiplier $u^{-1}$ and alternating rank $\sum_i(-1)^{i-n}\operatorname{rank}_R W_i=1$. Set $\mathcal L=\bigotimes_i(\det_R W_i)^{(-1)^{i-n}}$. Then $M_0\otimes_R\mathcal L$ has a genuine ordinary action, $M_0\otimes_R\mathcal L$ retains its prescribed returns.
\end{lemma}
\begin{proof}
For commutative $R$, the standard Morita bimodule $M_0$ has chosen semilinear operators of multiplier $u$. For the specified lifted terms
$V_i$, put $W_i=\operatorname{Hom}_{A-B}(M_0,V_i)$ and assume $W_i$ are finite free over $R$ with inverse multiplier $u^{-1}$. If
$\sum_i(-1)^{i-n}\operatorname{rank}_R W_i=1,
 \;
 \mathcal L=\bigotimes_i(\det_R W_i)^{(-1)^{i-n}},$
then the multiplier on $\mathcal L$ is $u^{-1}$, and
$M_0\otimes_R\mathcal L$ has a genuine ordinary action. Actual $V_i$ returns are retained. No $V_i$ differential compatibility or $M_0\otimes_R\mathcal L$ mixed-return isomorphism follows.
\end{proof}

\begin{lemma}\label{lem:ordinary-lift-comparison}
For finite $E$ and let $R_0=\mathcal O_0Z$, where $\mathcal O_0$ is unramified, and $E$ fixes coefficients while permuting $Z$. Let $M,M'$ be identified matrix bimodules with ordinary $E$-actions differing by central units. If $M,M'$ actions agree modulo $p$ for odd $p$, or modulo $4$ for $p=2$, then $M,M'$ are isomorphic via adjustment congruent to $1$. For $p=2$, actions agreeing modulo $2$ have discrepancy $[c]$. It vanishes exactly when its $E_z\longrightarrow k_0^+$ stabilizer maps vanish.
\end{lemma}
\begin{proof}
For existing $M,M'$ ordinary lifts, retain $R_0=\mathcal O_0 Z$ with unramified $\mathcal O_0$. The finite group $E$ fixes coefficients and permutes $Z$. The identified actions on $M,M'$ differ by central $R_0$ units and agree modulo $p$. Their ratio is then a
$1$-cocycle in $1+pR_0$.
For odd $p$, the $p$-adic logarithm identifies $1+pR_0$ with the additive permutation lattice $pR_0$. On each $E$-orbit in $Z$,
Shapiro's lemma gives
$H^1(E,\operatorname{Ind}_{E_z}^{E}p\mathcal O_0)
 \cong\operatorname{Hom}(E_z,p\mathcal O_0)=0.$
Thus the ordinary lifts $M,M'$ are isomorphic by adjustment congruent to $1$ modulo $p$. For $p=2$ the same argument applies to
$1+4R_0$, requiring agreement modulo $4$. This compares ordinary lifts of $M,M'$. For mixed lifts of $M,M'$, fix a modular isomorphism $\overline M\cong\overline M'$ respecting actual mixed returns. For $E$, apply ordinary cohomology there.

For $p=2$, put $U_1=1+2R_0$ and $U_2=1+4R_0$. The quotient
$U_1/U_2$ is the additive $E$-module $k_0Z$. Indeed, writing a cocycle as
$1+2c(a)$ modulo $4$ gives a cocycle $c$ with values in $k_0Z$.
The preceding vanishing for $U_2$ makes
$H^1(E,U_1)\longrightarrow H^1(E,k_0Z)$
injective. Thus decompose $Z$ into $E$-orbits and choose a representative $z$ of each orbit. The component of $[c]$ on that orbit is the
homomorphism
$E_z\longrightarrow k_0^+,
 \; h\longmapsto\text{the coefficient of }z\text{ in }c(h).$
The cocycle identity gives homomorphisms. For $c$, coboundary changes leave them unchanged, since $E_z$ fixes $z$. Thus the integral discrepancy $[c]$ vanishes iff these maps vanish. For $\overline M\cong\overline M'$, vanishing remains specified.
\end{proof}

\begin{lemma}\label{lem:orbit-complex}
Let finite $G$ act on a finite $G$-set $\Omega$ and on $T=\bigoplus_{\omega\in\Omega}T_\omega$ by chain automorphisms, permuting $T_\omega$ accordingly. For an orbit
$\mathcal O=G\omega$ and $H=G_\omega$, the map
$kG\otimes_{kH}T_\omega\longrightarrow
 \bigoplus_{\nu\in\mathcal O}T_\nu,\;
 g\otimes t\longmapsto gt$
is a natural isomorphism of $kG$-complexes. Moreover,
$H^i\!\left(\bigoplus_{\nu\in\mathcal O}T_\nu\right)
 \cong kG\otimes_{kH}H^i(T_\omega)$
as $kG$-modules. If every $T_\nu$ outside $\mathcal O$ is acyclic, orbit inclusion induces $H^i(T)$ isomorphisms.
\end{lemma}
\begin{proof}
By $H$-stability of $T_\omega$, the map is well defined. Choose $G/H$ representatives for a termwise identification. This $T_\omega$ map is canonical, $G$-equivariant and commutes with differentials. Then $H^i$ commutes with induction because $kG$ is free as a right $kH$-module, so $kG\otimes_{kH}-$ is exact. Finally, finite $G$-orbit sums commute with cohomology. No $G$-equivariant contraction is required outside $\mathcal O$.
\end{proof}

\begin{lemma}\label{lem:induction-coinvariants}
Let $G$ be a finite group, $H\leq G$, and $Z\trianglelefteq G$ with
$Z\leq H$. For a $kH$-complex $T$, there is a natural isomorphism of $k[G/Z]$-complexes
$\bigl(kG\otimes_{kH}T\bigr)_Z
   \;\cong\;
 k[G/Z]\otimes_{k[H/Z]}T_Z .$
It is natural for $T$ chain maps and automorphisms preserving $H,Z$.
\end{lemma}
\begin{proof}
By tensor right-exactness, $(kG\otimes_{kH}T)_Z$ identifies with $k[G/Z]\otimes_{kH}T$. Similarly, the $H$-action on $T_Z$ factors through $H/Z$, giving the same complex. Thus $g\otimes t$ maps to $(gZ)\otimes[t]$. The identifications commute with $T$ differentials and compatible transport. Locally take $G=N_X(D)\times N_L(D)$, $H=N_{X\times L}(\Delta D)$ and $Z=W\times W$. Then $Z\leq H$. On the diagonal Brauer complex $T$, $\Delta W$ acts trivially. Hence $Z$-coinvariants are coinvariants for either $W$ copy. At chain level, the $Z$ quotient of the old $kG\otimes_{kH}T$ normalizer complex is canonically induced from $T_Z$. After quotienting by $W$, comparing with the new $W$-quotient Brauer complex uses $\Gamma_\alpha$ graph decomposition, including nonidentity components.
\end{proof}

\begin{lemma}\label{lem:orbit-block-cut}
Let $G$ be a finite group, $H\leq G$, and $T$ a complex of
$kH$-modules. Let $e\in Z(kG)$ be an idempotent. By Lemma~\ref{lem:orbit-complex}, $e$ cuts down the orbit isomorphism to
$e\bigl(kG\otimes_{kH}T\bigr)
   \;\cong\; e\!\left(\bigoplus_{gH\in G/H}gT\right),$
and for every $i$ its cohomology is naturally
$e\bigl(kG\otimes_{kH}H^i(T)\bigr).$
For finite orthogonal central idempotents $e_j$ with $\sum_j e_j=e$, the statements hold simultaneously.
\end{lemma}
\begin{proof}
The $kG$-linear orbit map commutes with $e$. On a $kG$-complex, $e$ and $1-e$ are complementary chain projections. Hence
$H^i(eT)=eH^i(T)$. Exact induction gives the formula for $e$, while $e=\sum_j e_j$ splits the projection.
\end{proof}

\begin{remark}
Use $e$ to cut quotient normalizer blocks after $G$ induction on $T$, without cohomology loss or contraction. For $G'$ larger, permuting primitive idempotents $e_i$, their orbit sum $e$ is stable, restrict to stabilizers for $e_i$ corners. For the original Morita module $M$, the lemma does not determine its $e_i$ pairing.
For splendid $C$, normalizer identification uses conjugacy of maximal $D$ Brauer pairs \cite[Theorem 1.1]{BrelandMiller}. In the notation
$N=N_X(D)$, $H=N_L(D)$ and $K=N_{X\times L}(\Delta D)$, the identity-graph stabilizer in $\overline{\mathcal N}=N_{(N/W)\times(H/W)}(\Delta(D/W))$ is $K/(W\times W)$.
Indeed, its inverse image consists of $(x,y)\in N\times H$ that
normalize the image of $\Delta D$ in $(X\times L)/\Delta W$.
As $\Delta W$ is contained in $\Delta D$, the image has inverse image $\Delta D$, so this condition is equivalent to
$(x,y)\in K$. Identity graph means complement before $(W\times W)/\Delta W$-coinvariants.
By conjugacy, noncontractible maximal-root $D$ graph corners lie in the $(D,e),(D,f)$ orbit. When these form an actual $\overline{\mathcal N}$-stable direct sum $\mathcal T$, Lemma~\ref{lem:orbit-complex} gives $\overline{\mathcal N}$ induction and cohomology. Proposition~\ref{prop:local-concentration} identifies $W$-coinvariant identity-graph cohomology. For $\overline{\mathcal N}$, Lemma~\ref{lem:orbit-block-cut} applies quotient block idempotents after $\overline{\mathcal N}$ induction. Propositions~\ref{prop:normalizer-comparison} and~\ref{prop:quotient-square} identify the resulting $\overline{\mathcal N}$ primitive pairing with the descended global $M$ pairing.
\end{remark}

\begin{proposition}
\label{prop:normalizer-comparison}
For individual blocks, let $C$ be a splendid Rickard complex with $D$ as common defect and matched $\Delta D$ as maximal diagonal Brauer pair. For $W$, put
\[
 \bar G=(N_X(D)/W)\times(N_L(D)/W),\;
 \bar K=N_{\bar G}\bigl(\Delta(D/W)\bigr),\;
 \bar K_0=K/(W\times W).
\]
Write $T_0=\Br_{\Delta D}(C)$ and let $\mathcal O$ be the $\bar K$-orbit of identity complement in $\bar C$ graph decomposition. Then graded $k\bar G$-modules admit canonical isomorphism
\[
 H^*\!\left(\operatorname{Ind}_{\bar K}^{\bar G}
   \Br_{\Delta(D/W)}(\bar C)\right)
 \cong
 H^*\!\left(
   \bigl(\operatorname{Ind}_{K}^{N_X(D)\times N_L(D)}T_0\bigr)_{W\times W}
 \right).
\]
All $k\bar G$ central block projections commute with the $H^*$ isomorphism, specified automorphisms preserving $C,\bar C$ and transport maps do too.
\end{proposition}
\begin{proof}
For $C$, Proposition~\ref{prop:graph-orbit} makes each graph summand outside $\mathcal O$ $W$-linearly contractible before $W$-coinvariants and acyclic afterward. Thus $\mathcal O$ condition follows from $C$ maximal-pair conjugacy. Then $\bar K$ permutes graph summands naturally, $\Gamma_0$ has stabilizer $\bar K_0$.
Thus Lemma~\ref{lem:orbit-complex} identifies the $\mathcal O$ subcomplex with $\operatorname{Ind}_{\bar K_0}^{\bar K}(T_0)_W$. Other summands outside $\mathcal O$ are acyclic, inclusion induces an $H^*$ isomorphism. Induction to $\bar G$ is exact, transitivity gives $H^*(\operatorname{Ind}_{\bar K_0}^{\bar G}(T_0)_W)$.
By Lemma~\ref{lem:induction-coinvariants}, $\operatorname{Ind}_{\bar K_0}^{\bar G}(T_0)_W$ identifies with the old $K$-induced quotient. Write $\Phi$ for the resulting $H^*$ map. The quotient of $T_0$, the actual $\bar G$ action and induction build $\Phi$. Thus $\Phi$ commutes with compatible automorphisms $a$ and central block projections $e$.
\end{proof}

\begin{proposition}\label{prop:graph-orbit}
Assume $C$ gives a splendid Rickard equivalence of $b_X,b_L$ with common defect $D$, and a matched maximal $C$-Brauer pair on $\Delta D$. The hypotheses preceding Proposition~\ref{prop:normalizer-comparison} hold for $D$. Then its orbit condition holds for $C$.
\end{proposition}
\begin{proof}
Fix a graph $\Gamma_\alpha$ outside the orbit of $\Delta D$. Both projections of $\Gamma_\alpha$ are $D$. Indeed $d\mapsto\alpha(dW)d$ is the identity on $W$ and on $D/W$, hence an automorphism. For $C$, use primitive central idempotents of $kC_X(D)$ and $kC_L(D)$ to decompose $\operatorname{Br}_{\Gamma_\alpha}(C)$ into finitely many corners. If $E$ is noncontractible, it determines a $C$-Brauer pair with projections $D$. Both projections $D$ lie in defect groups of order $|D|$, so the pair of order $|D|$ is maximal. By \cite[Theorem 1.1(b)]{BrelandMiller}, some $g\in X\times L$ sends it to the chosen $\Delta D$-pair. Both projections are $D$ before and after, so $g\in N_X(D)\times N_L(D)$. Moreover, $\Gamma_\alpha$ and $\Delta D$ have the same diagonal image modulo $W\times W$. Thus the image of $g$ lies in $\bar K$. This places $\Gamma_\alpha$ in $\mathcal O$, a contradiction. Thus all corners of $\operatorname{Br}_{\Gamma_\alpha}(C)$ are contractible over $k[C_X(D)\times C_L(D)^{\mathrm{opp}}]$. Their contracting homotopies sum to $s$, which contracts $\operatorname{Br}_{\Gamma_\alpha}(C)$ and is $W$-linear since $W\leq C_X(D)$. Hence $s$ descends to $W$-coinvariants. The summand outside $\mathcal O$ is acyclic.
\end{proof}

For $C$, Propositions~\ref{prop:normalizer-comparison} and~\ref{prop:graph-orbit} give cohomology comparison on $\bar G=(N_X(D)/W)\times(N_L(D)/W)$. For overgroups $\widetilde X,\widetilde L$, use the actual extension $\widetilde C$ with primitive block idempotents $b_i,c_i$. By Proposition~\ref{prop:quotient-square}, $\widetilde C$ identifies their pairings.
\begin{remark}
The comparison for $\widetilde C$ uses projection to a matched corner $bCc$, its normalizer orbit $\mathcal O$, and passage to $W$-coinvariants. For the matched root $\Delta D$, Proposition~\ref{prop:local-concentration} gives concentration and passage through $W$-coinvariants. Select descended corners $E$ and assemble $\mathcal O$. Thus, with integral local Morita module $M_D$ and mixed semilinear isomorphisms $\Phi$, Lemma~\ref{lem:morita-quotient} descends these maps for $p=2$ as well. No uniqueness of integral $M_D$-lifts is asserted.
\end{remark}

\begin{proposition}\label{prop:quotient-square}
For $\bar X=X/W$ and $\bar L=L/W$, assume $\bar C$ is a splendid Rickard complex for $\bar X,\bar L$, with actual extension as in \cite[Lemma 1.20]{RuhstorferJordan}. Let $\widetilde{\bar C}$ be the induced complex. Now write $\bar c=c_1+\cdots+c_r$ and $\bar b=b_1+\cdots+b_r$ as matched primitive overgroup idempotents, with $b_i\widetilde{\bar C}c_i\ne0$ in the homotopy category. For $Q$ characteristic in $D/W$, let $B_{Q,i},C_{Q,i}$ be Harris--Kn\"orr idempotents for $Q$. Apply Brauer construction and induction to $\widetilde{\bar C}$, and write $\mathcal C_Q$ for this complex.
\begin{itemize}
\item[(i)] Then $\mathcal C_Q$ is the direct sum of its $C_{Q,i}$-corners.
\item[(ii)] Each $C_{Q,i}$-corner gives a derived equivalence of $B_{Q,i}$ and $C_{Q,i}$.
\item[(iii)] If $\widetilde{\bar C}$ has cohomology only in degree $m$, then $H^m(\widetilde{\bar C})$ detects the primitive block pairing.
\end{itemize}
\end{proposition}
\begin{proof}
(i) By \cite[Remark 1.21]{RuhstorferJordan}, $\mathcal C_Q$ is the direct sum of its $C_{Q,i}$-corners.

(ii) The cited result shows the $C_{Q,i}$-corner induces a derived equivalence between $B_{Q,i}$ and $C_{Q,i}$.

(iii) If $\widetilde{\bar C}$ has cohomology only in degree $m$, fix $c_i$. The induced equivalence sends nonzero $k\widetilde{\bar L}c_i$ to a nonzero object represented by $\widetilde{\bar C}c_i$. The decomposition has a unique matched $b_i$, while $b_j\widetilde{\bar C}c_i$ is homotopy zero for $j\ne i$. Thus $b_iH^m(\widetilde{\bar C})c_i\ne0$ and $b_jH^m(\widetilde{\bar C})c_i=0$ for $j\ne i$. Consequently $H^m(\widetilde{\bar C})$ detects the homotopy pairing $\pi$. No acyclic bimodule complex $K$ is claimed contractible.
\end{proof}

For the quotient $\bar C$, Proposition~\ref{prop:quotient-square} gives a block square. Its $M_D$ link holds when $C$ and its models are given.
\begin{proposition}\label{prop:specified-normalizer-descent}
For $C$, assume hypotheses in Propositions~\ref{prop:normalizer-comparison}, \ref{prop:graph-orbit} and~\ref{prop:quotient-square} for $\bar C$. Now suppose $C$ has integral global Morita cohomology $M$ and integral local normalizer Morita model $M_D$. Assume $M_D\otimes k$ is cohomology of diagonal Brauer complex $\mathcal T$, induced in matched maximal-root orbit $\mathcal O$. Moreover, the two $W$-actions agree on $M,M_D$. Each stated ordinary or mixed actor $a$ preserves $W$ and the root orbit $\mathcal O$. On matched quotient block corners, put $\overline M_D=M_D/I_WM_D$ and let $\mathcal N$ be the quotient normalizer complex \(\operatorname{Ind}_{\bar K}^{(N_X(D)/W)\times(N_L(D)/W)}\Br_{\Delta(D/W)}(\bar C_k).\) Then $\Theta$ is the natural isomorphism $\overline M_D\otimes k\cong H^*(\mathcal N)$. Thus $\Theta$ respects ordinary transport and restriction on $A$. The pairing of $b_i,c_i$ follows Proposition~\ref{prop:quotient-square}, allowing upper blocks $B$ to split.
\end{proposition}
\begin{proof}
Write $N=N_X(D)$, $H=N_L(D)$ and $K=N_{X\times L}(\Delta D)$. For $\alpha\in\operatorname{Hom}(D/W,W)$ gives summand $S_\alpha$. The identity summand has stabilizer $K/(W\times W)$ in $\bar K$. By Proposition~\ref{prop:graph-orbit}, each maximal-root corner $E$ is contractible outside $\mathcal O$. Contractions outside $\mathcal O$ are $W$-linear, remain contractible modulo $W$. The diagonal corner of $C$ transports by conjugation across $\mathcal O$. By Proposition~\ref{prop:local-concentration} and Lemma~\ref{lem:root-projective}, only degree $m$ occurs. They identify cohomology after $W$-coinvariants with the original cohomology modulo $W$. Exact induction from $\bar K$ and Lemma~\ref{lem:induction-coinvariants} identify $H^*(\mathcal N)$ with $W$-coinvariants of induced local cohomology $H_{\mathrm{loc}}$. By hypothesis $H_{\mathrm{loc}}=M_D\otimes k$ in $\mathcal O$, giving $\overline M_D\otimes k$. The map $\Theta$ uses actual conjugation and induction on $\mathcal O$, with canonical quotient map $\pi$. No equivariant contraction $s$ is chosen to define $\Theta$. Moreover, stable root and block sums $e$ are preserved. For a primitive stabilizer $S$, restriction gives corners. For $\mathcal N$, Proposition~\ref{prop:quotient-square} gives primitive global pairing $\pi_0$ and Harris--Kn\"orr normalizer pairing $\pi_D$. Both $\pi_0,\pi_D$ are detected by $\overline M_D\otimes k$, without a separate Morita equivalence for $\overline M_D$.
\end{proof}

\begin{proposition}\label{prop:specified-mixed-descent}
For the integral models $M,M_D$ of Proposition~\ref{prop:specified-normalizer-descent}, suppose $M,M_D$ carry ordinary overgroup actions $\rho$ and mixed semilinear isomorphisms $\Phi$ from the source comparison. Then $\overline M=M/I_WM$ and $\overline M_D=M_D/I_WM_D$ inherit these actions with factor $\alpha$ and comparison functions $\mu$. The reductions $\overline M\otimes k,\overline M_D\otimes k$ give both arrows in the $\bar C$-block square. This also applies for $p=2$, without requiring coefficient automorphisms to fix $p$-power roots $\zeta$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:morita-quotient}, $M,M_D$ descend as Morita bimodules. The ideal $I_W$ works at each prescribed ordinary layer $V$. For a mixed return $(a,\sigma)$, the given semilinear map $F$ sends $(w-1)M_D$ to $(a(w)-1)M_D$. Since $a(W)=W$, the induced quotient map $\bar F$ is integral. For $m\in M_D$, one has $F((w-1)m)=(a(w)-1)F(m)$ and $\overline F([m])=[F(m)]$. Its inverse $F^{-1}$ preserves the ideal, so $\overline F$ is an isomorphism, likewise for $M$. Products and returns of $\rho$ survive through quotient operators $\bar\rho$, since $\bar\rho$ is the image of $\rho$.

Tensor the projective models with $\overline M,\overline M_D$. The semilinear maps $\Phi$ act on both arrows and transport $\alpha$ and mixed comparisons $\mu$. For $p=2$, the specified integral isomorphism $\Psi$ identifies both models. For action $\rho_2$, no uniqueness of integral lifts $L$ is asserted. By Proposition~\ref{prop:specified-normalizer-descent}, $\overline M_D\otimes k$ equals $H^*(\mathcal N)$ with block projections $e_i$. The global quotient $\overline M\otimes k$ is the sole cohomology of $\bar C$ in degree $m$. Thus $(\overline M,\overline M_D)$ give the square of Proposition~\ref{prop:quotient-square} for $\bar C$. Their operators and corners restrict to $V$. Since no new source pair $(\chi,\psi)$ preserving blocks is constructed, use $C$, its ordinary extensions and integral maps $\Phi$.
\end{proof}

\begin{proposition}\label{prop:inner-central-butterfly}
Let $U$ be quasisimple with $\operatorname{Aut}(U)=\operatorname{Inn}(U)$, let $R$ be a noncentral radical $p$-subgroup, and put $M=N_U(R)$. Suppose $\chi\in\operatorname{Irr}_0(B)$ and $\psi\in\operatorname{Irr}_0(b)$ are matched by an $\mathcal H_p$-equivariant, central-character-preserving bijection, with $R$ a defect group of $B$ and $b^U=B$. Put $W=Z(U)\cap\ker\chi$ and $X=U/W$. The pair on $X\rtimes(M/Z(U))$ and its local counterpart $(M/W)\rtimes(M/Z(U))$ satisfies $\geq_b$ by \cite[Lemma 1.10]{ChenReduction}.
\end{proposition}
\begin{proof}
Put $W=Z(U)\cap\ker\chi=Z(U)\cap\ker\psi$, $X=U/W$, $L=M/W$ and $D=RW/W$. Central quotient block correspondence for $W_p,W_{p'}$ preserves height-zero Brauer data for $B,b$. Thus $D$ is their common defect, with $\operatorname{bl}(\overline\psi)^X=\operatorname{bl}(\overline\chi)$. Since $R$ contains $Z(U)_p$, it lies in $\operatorname{Syl}_p(RW)$ and $N_X(D)=L$. Take genuine $R_\chi,R_\psi$ on $X,L$ affording $\overline\chi,\overline\psi$. Thus they give $(X,X,\overline\chi)_{\mathcal H_p}\geq_b(L,L,\overline\psi)_{\mathcal H_p}$. Their central scalars $\nu$ agree, while factor sets $\alpha$ and mixed comparisons $\mu$ are trivial. Only $X$ is intermediate, its block condition on $X$ is $b^U=B$ after descent. By equivariance, $\overline\chi,\overline\psi$ have the same Galois stabilizer.

Set $\Gamma=\operatorname{Aut}(U)_R=M/Z(U)$, acting on $X$ by inner automorphisms. By \cite[Lemma 1.10]{ChenReduction}, $(X\rtimes\Gamma,X,\overline\chi)_{\mathcal H_p}\geq_b(L\rtimes\Gamma,L,\overline\psi)_{\mathcal H_p}$. All ordinary automorphisms stabilize $\chi$, so $X\rtimes\Gamma$ is the required ordinary ambient for $\chi$. The cited transport supplies mixed comparisons $\mu$ and block relations at each intermediate $V$. The Alperin--McKay condition for $B,b$ does not replace it. For $N\unlhd G_1=NH_1$ with $M_1=N\cap H_1$ and $C_{G_1}(N)\leq H_1$, let $N\unlhd G_2$ and assume the conjugation images in $\operatorname{Aut}(N)$ coincide. Taking $H_2$ as the inverse image in $G_2$ of the image of $H_1$ gives $G_2=NH_2$, $H_2\cap N=M_1$ and $C_{G_2}(N)\leq H_2$. If $n\in N$ and $h\in H_1$ induce the same action, $nh^{-1}\in C_{G_1}(N)\leq H_1$, so $n\in M_1$. Thus the local base is $M_1$. The block-butterfly transport for $(\chi,\psi)$ supplies the comparison, identities for $G_2$ alone do not.

Now let $\nu$ be the common central character, put $Z=Z(X)$, and choose $L/Z\xrightarrow{t} L$ with $t(1)=1$. For $a,b\in L/Z$, put $c(a,b)=t(a)t(b)t(ab)^{-1}\in Z$. Then $\mathcal P(x,a)=R_\chi(x t(a))$ and $\mathcal Q(l,a)=R_\psi(l t(a))$ have common factor $\alpha(a,b)=\nu(c(a,b))$. Equivalently, use $(X\times L)/\Delta Z\cong X\rtimes(L/Z)$ with $[(x,m)]\mapsto(xm^{-1},\operatorname{inn}(m))$. For $\kappa(b,a)=t(b)t(a)t(b)^{-1}t(bab^{-1})^{-1}\in Z$, both comparisons equal $\nu(\kappa(b,a))^{-1}$. Stabilizing Galois automorphisms fix $\nu$. On $C=C_{X\rtimes\Gamma}(X)$, common scalars agree. Nontrivial $Z$-factors remain, thus section $t$ gives the factor set. In $X\rtimes(L/Z)$, multiplication is $(x,a)(y,b)=(x\,t(a)y t(a)^{-1},ab)$. Since $t(a)t(b)=c(a,b)t(ab)$ and $c(a,b)\in Z$, the operators for $(x,a)$ and $(y,b)$ multiply with scalar $\nu(c(a,b))$. The same calculation applies to $\mathcal Q$, since $Z$ acts via $\nu$. The discrepancy $\kappa(b,a)$ is central and yields $\nu(\kappa(b,a))^{-1}$ on both. Since inner automorphisms fix $\chi,\psi$, a stabilizing mixed return $(a,\sigma)$ has coefficient part fixing $\nu$. Thus both comparisons agree without $\nu=1$. An intermediate subgroup corresponds to $Z\leq K\leq L$ and has central-product form $(X\times K)/\Delta Z$, with local counterpart $(L\times K)/\Delta Z$. For arbitrary-dimensional inverse-factor coefficients $\eta\in\operatorname{Irr}(K\mid\nu^{-1})$, the paired characters $\chi_K,\psi_K$ descend from $\overline\chi\otimes\eta$ and $\overline\psi\otimes\eta$. The block-butterfly transport applies to $(\overline\chi,\overline\psi)$ for every $K,\eta$.
\end{proof}

If $p\nmid |Z(U)|$ and $R$ is cyclic, each block $B$ covers one linear character $\nu$ of $Z(U)$. Its Brauer correspondent $b$ also covers $\nu$. Therefore the cyclic-defect $\mathcal H_p$-bijection preserves $\nu$. Thus block-orbit transport for $B$ and Proposition~\ref{prop:inner-central-butterfly} apply. This uniqueness for $\nu$ is not asserted for a central $p$-subgroup.

\begin{lemma}\label{lem:odd-cyclic-involution}
For centerless $X$, let $R$ be a defect group of a $p$-block $B$ of $X$, and put $M=N_X(R)$, let $b$ be the Brauer correspondent of $B$ in $M$. Suppose $X\unlhd A=XH\leq\operatorname{Aut}(X)$, where $H=N_A(R)$ and $|A/X|$ is odd with $A/X$ cyclic, and let $\chi\in\operatorname{Irr}(B)$ and $\psi\in\operatorname{Irr}(b)$ be invariant under $A$ and $H$, respectively, with common mixed stabilizer $S$. Further, let $\tau$ be a cyclotomic involution fixing $\chi,\psi$ and inverting each $|A/X|$-th root $\zeta$. Then the unique $\tau$-fixed extensions $\widehat\chi,\widehat\psi$ to $A,H$ satisfy the mixed block relation for $J$ and ordinary coefficient $\xi$. It transports to the semidirect ambient $G$ of the inductive condition.
\end{lemma}
\begin{proof}
Since $A/X$ is cyclic, $\chi$ extends to $\Theta$. Write $\Theta^\tau=\Theta\lambda$ with $\lambda\in\operatorname{Irr}(A/X)$. Squaring on $\operatorname{Irr}(A/X)$ is invertible, so a unique $\kappa$ satisfies $\kappa^2=\lambda$. Then $\widehat\chi=\Theta\kappa$ is $\tau$-fixed. Two $\tau$-fixed extensions of $\chi$ differ by a line $\nu$ with $\nu^2=1$, so they coincide. Similarly $\widehat\psi$ on $H$. For $X\leq J\leq A$, restrictions are the unique $\tau$-fixed extensions on $J$ and $J\cap H$. Mixed transport commutes with $\tau$, so both comparison functions equal $1$. The representations are genuine and $C_A(X)=1$, so the conditions for $\chi,\psi$ on factors and centralizers agree.

For $L\unlhd J$ with odd cyclic $J/L$, let $c$ be a $J$-invariant block of $L$ and $L_p/L$ the Sylow $p$-subgroup of $J/L$. There is one block $c_p$ of $L_p$ covering $c$. The $p'$-quotient dual $\operatorname{Irr}(J/L_p)$ acts transitively on covering blocks of $J$. Indeed, a dual orbit sum $e$ of covering idempotents is fixed by $\operatorname{Irr}(J/L_p)$ and supported on $L_p$. It is central below $c_p$, hence equals $c_p$. Consequently the covers form a torsor $\mathcal T$ for an odd-order quotient of $\operatorname{Irr}(J/L)$. If $c^\tau=c$, then $\tau$ acts on $\mathcal T$ by inversion followed by translation. Since $|\mathcal T|$ is odd, it fixes one point $t$. Thus $c$ has exactly one $\tau$-stable covering block.

This action of $\tau$ on blocks does not require $\tau\in\mathcal H_p$. If $\tau(\zeta_m)=\zeta_m^u$, then $C^+\mapsto(C^u)^+$ is an integral automorphism of $Z(\mathbb ZJ)$. The class multiplication constants $n_{C_1,C_2}^{C_3}$ are integers, unchanged by simultaneous $\tau$-action on their character formulas. Thus $u$ defines a permutation whose inverse realizes $\tau$ on block idempotents. Also $\tau$ commutes with the Brauer map, since $x$ centralizes $R$ exactly when $x^u$ does. Thus $\tau$ commutes with class-sum projection to $K\leq J$, since $\langle x\rangle=\langle x^u\rangle$. Hence $\tau$ commutes with block induction \cite[Section 2 and Lemma 3.1]{HethelyiHorvathGaloisBlocks}.

Now fix $X\leq J\leq A$ and put $Y=J\cap H=N_J(R)$. The block $c_Y=\operatorname{bl}(\widehat\psi|_Y)$ is the unique $\tau$-stable cover of $b$. Choose a defect group $D$ of $c_Y$ with $D\cap M=R$. Since $Y\cap X=M$, it follows that $D\cap X=R$. Every element of $N_J(D)$ normalizes $D\cap X$, so $N_J(D)\leq Y$. Thus $c_Y^J$ is defined and covers $B$ by \cite[Theorem B]{KoshitaniSpathInduced}. It is $\tau$-stable, so uniqueness gives $c_Y^J=\operatorname{bl}(\widehat\chi|_J)$. Every character above $\chi$ is $\widehat\chi|_J$ times a line of $J/X$. Likewise, characters above $\psi$ use $\widehat\psi|_Y$ and the same line group $Y/M=J/X$. Twisting by a line of $J/X$ commutes with block induction, yielding the $J$-identities. Finally, \cite[Lemma 1.10]{ChenReduction} pulls $\widehat\chi,\widehat\psi$ to the semidirect ambient $G$, including the full implementing kernel of $G$ and all inverse-factor coefficients.
\end{proof}

\begin{proposition}\label{prop:index-two-block-upgrade}
Let $X\unlhd A$ with $\bigl(\lvert A\rvert/\lvert X\rvert\bigr)\leq2$, let $D$ be a noncentral defect group in $X$, and put $M=N_X(D)$ and $H=N_A(D)$. Assume $A=XH$ and $C_A(X)=Z(X)$. Now suppose that $\chi\leftrightarrow\psi$ matches height-zero characters in $B,b$ with $b^X=B$, and associated projective representations give full $\geq_c$ Galois relation on $A,H$. Then $\chi\leftrightarrow\psi$ admits the block relation when its $H$-representation is twisted by the rational $H/M$-sign at most. For $b,B$, apply \cite[Theorems B and C]{KoshitaniSpathInduced}.
\end{proposition}
\begin{proof}
If $A_\chi=X$, ordinary inertia has no group above $X$. The given equality $b^X=B$ supplies the block condition. The original $\geq_c$ pair controls mixed returns involving $A$ and Galois automorphisms, suppose $A_\chi=A$ instead. Then $H_\psi=H$, and both characters extend. Since $\bigl(\lvert A\rvert/\lvert X\rvert\bigr)\leq2$, the complex Schur multiplier of $A/X$ is trivial. A common cochain gives $\widehat\chi,\widehat\psi$ as genuine extensions, retaining $\chi,\psi$ mixed comparisons. Thus coefficients are $1$ and, for nontrivial $A/X$, its sign $\varepsilon$. For $\sigma$ fixing the bottom character, extensions form $\varepsilon$-torsors. Thus an exponent $e_\sigma\in\{0,1\}$ satisfies $\widehat\chi^{\,\sigma}=\varepsilon^{e_\sigma}\widehat\chi$ and $\widehat\psi^{\,\sigma}=\varepsilon^{e_\sigma}\widehat\psi$. The assumed comparison for $\chi\leftrightarrow\psi$ equates exponents. The mixed comparison for $\chi,\psi$ governs simultaneous outer--Galois returns.

For $p=2$, a stable block of $X$ has a unique covering block in $A$. As $C_A(D)\leq H$, Theorem B of \cite{KoshitaniSpathInduced} sends the local $b$-cover to the global $B$-cover. Both coefficients satisfy this for $\chi\leftrightarrow\psi$.

For odd $p$, let $T=A[B]$ be the Dade ramification group. If $T=X$, covers of $B$ have reduced central characters vanishing on $A\setminus X$. The sign $\varepsilon$ fixes each cover, while $A/X$-characters act transitively on covers. Hence $B$ has one cover. Theorem B sends $b$-covers there. If $T=A$, Theorem C(b)(2) of \cite{KoshitaniSpathInduced} gives $\eta$ extending the same $\psi$ with $\operatorname{bl}(\eta)^A=\operatorname{bl}(\widehat\chi)$. The two extensions of $\psi$ differ by $\delta\in\{1,\varepsilon\}$, so take $\eta=\delta\widehat\psi$. Twisting by $\varepsilon$ commutes with block induction. Hence $\eta$ handles both ordinary coefficients.

The character $\delta$ takes values in $\{\pm1\}$ and is Galois fixed, conjugation fixes $\delta$ as $\bigl(\lvert A\rvert/\lvert X\rvert\bigr)\leq2$. If $\mu_a$ is the original mixed comparison, then $(\delta\mathcal Q)^a\simeq\delta^a\mu_a\mathcal Q=\mu_a(\delta\mathcal Q)$. Moreover $\delta$ is trivial on $C_A(X)=Z(X)\leq X$, so centralizer scalars remain unchanged. Choose $\delta$ on mixed orbit representatives, stabilizers fix $\delta$, so transport works. Thus $\chi\leftrightarrow\psi$ retains the bijection and comparison for $\chi,\psi$.
\end{proof}

\begin{lemma}\label{lem:central-kernel-trace-descent}
Let $X$ be a perfect universal cover with $W\leq Z(X)$ the common central kernel of $\chi\leftrightarrow\psi$. The actual normalizer descends to $X/W$, as do centralizer scalars for $X$. If $|W|$ is prime to $p$, the tests and trace equalities for $\chi\leftrightarrow\psi$ are equivalent over $X$ and $X/W$.
\end{lemma}
\begin{proof}
For the universal cover $X$, the common central kernel $W=Z(X)\cap\ker\chi=Z(X)\cap\ker\psi$ is stable under mixed stabilizers. Its $p$-part lies in $D$, and $D$ is the unique Sylow $p$-subgroup of $DW$ after adjoining the central $p'$-part. Hence normalizers descend to $X/W$. If an element $a$ centralizes $X/W$ modulo $W$, then $x\mapsto[x,a]$ is a homomorphism from perfect $X$ to $W$, and is trivial, scalars descend to $X/W$. For the prime-to-$p$ part of $W$, we relate trace tests. Let $\bar x$ be a $p'$-element in the quotient stabilizer, with $p'$-lift $x$. Put $C_W(x)=\{n\in X\mid [n,x]\in W\}$. Then $C_W(x)/W=C_{X/W}(\bar x)$, while the commutator map has kernel $C_X(x)$ and image in the $p'$-group $W$. Hence the two centralizers have equal $p$-parts. If $\bar x$ centralizes $DW/W$, it normalizes $DW$ and hence its unique Sylow $p$-subgroup $D$. Moreover $[D,x]\leq D\cap W=1$. Therefore the test is equivalent over $X$ and $X/W$. For $\chi,\psi$, traces and degrees are unchanged on $X/W$. Both normalized coefficients are divided by $|W|$, a $p'$-unit. Thus the trace equalities for $\chi\leftrightarrow\psi$ agree. This excludes the central $p$-part.
\end{proof}

\begin{lemma}\label{lem:central-p-kernel-trace}
Let $W\leq Z(X)$ be a $p$-subgroup. If ordinary inertia acts on $W$ with $p$-power order, its $p'$-trace tests centralize $W$, and both comparisons descend to $X/W$. This inertia condition holds on $\ker\lambda$ for a nontrivial central character $\lambda$ when $Z(X)_p$ is cyclic. It also holds at $p=2$ when $Z(X)_2$ has at most two generators and $\lambda$ is nontrivial.
\end{lemma}
\begin{proof}
For a central $p$-subgroup $W$, a separate calculation applies when the $p'$-element $x$ centralizes $W$. If $n\in X$ satisfies $n^x=nw$ with $w\in W$, then iteration gives $n^{x^{|x|}}=nw^{|x|}=n$. Since $|x|$ is prime to $p$, this forces $w=1$. Consequently $C_{X/W}(\bar x)=C_X(x)/W$. In particular, a quotient test centralizing $D/W$ lifts to one centralizing $D$ when the lift centralizes $W$. This hypothesis holds for each $p'$-inertia element if its action on $W$ has $p$-power order. Hence tests lift to $X$, reverse comparison covers lifts acting on $W$ only with $p$-power order, mixed stabilizers merely preserve $W$, and the original comparison remains with $\chi\leftrightarrow\psi$.

For cyclic $Z(X)_p$, the condition holds on $\ker\lambda$ for nontrivial central $\lambda$. Write $Z(X)_p=\langle z\rangle$ of order $p^a$, and let the common central character $\lambda$ have order $p^b$ with $1\leq b\leq a$. An ordinary inertia element acts as $z\mapsto z^u$ and fixes $\lambda$, so $u\equiv1\pmod{p^b}$. Its image on $Z(X)_p$ lies in the kernel of $\operatorname{Aut}(C_{p^a})\longrightarrow\operatorname{Aut}(C_{p^b})$, a group of order $p^{a-b}$. Its action on $\ker\lambda$ consequently has $p$-power order. This conclusion assumes nontrivial $\lambda$. The trivial $\lambda$ retains the separate inertia hypothesis.

For $p=2$ the condition also holds for nontrivial $\lambda$ when $Z(X)_2$ has at most two generators. On $Z(X)_2/2Z(X)_2$, the automorphism action has $2$-group kernel and image in $GL_2(2)$. Odd torsion in the stabilizer of $\lambda$ would yield a $3$-element. Thus its action on $\operatorname{Hom}(Z(X)_2,C_2)$ would be nontrivial of order $3$, without nonzero fixed vectors in dimension $\leq2$. But if $\lambda$ has order $2^b$, then $\lambda^{2^{b-1}}$ is a nontrivial character of order $2$, fixed by it. Thus the $\lambda$-stabilizer has $2$-group image on $Z(X)_2$, and hence on $\ker\lambda$. Thus this includes nontrivial lines of $C_2^2$ and $C_4^2$, the trivial line retains the $W$-inertia hypothesis.
\end{proof}

After applying Proposition~\ref{prop:index-two-block-upgrade} to $X/W$, the block-butterfly lemma \cite[Lemma 1.10]{ChenReduction} transports $\chi\leftrightarrow\psi$ to the full mixed stabilizer of $\chi\leftrightarrow\psi$ in the semidirect product. It retains $\chi\leftrightarrow\psi$ across all intermediate groups. Thus for $\chi,\psi$, inverse-factor $E$ has arbitrary dimension, lines suffice for $\bigl(\lvert A\rvert/\lvert X\rvert\bigr)\leq2$.

\section{Blocks in defining characteristic}

\begin{proposition}\label{prop:defining-block-labels}
Let $X$ be a usual simply connected $\mathbb F_q$-group of characteristic $p$, in the simple-quotient range below, $P$ is a Sylow $p$-subgroup with $B=N_X(P)$. The defining-$p$ classification gives positive-defect $X$ blocks and their Brauer correspondents in $B$ the same prime-to-$p$ central labels. Thus a correspondence preserving $Z(X)$ characters restricts the $p'$-degree characters to height $0$ characters of each matched $X,B$ block pair.
\end{proposition}
\begin{proof}
Let $X$ be a usual simply connected $\mathbb F_q$-group of Lie type, with $q=p^f$, in the family's simple-quotient range, $P$ is the unipotent radical of $B=N_X(P)$, a defining Borel. For $X$, Humphreys' classification in \cite[Proposition 8.1]{MalleNavarroHeightZero} gives the Steinberg $X$ block with defect $0$, and the remaining $X$ blocks have defect $P$ and correspond to characters of the $p'$-center. Moreover, local $B$ blocks have the same $Z(X)$ labels. The constructions use classification for $X$ and the stated correspondence range for $X$. For positive-defect $X$ blocks, the height formula $v_p(\chi(1))=\operatorname{ht}(\chi)$ shows height $0$ is equivalent to $p'$-degree. The assumed $X,B$ correspondence preserves ordinary $Z(X)$ characters, so the $X,B$ blocks share a Brauer label. The $X,B$ base matching requires comparisons on associated $\chi,\psi$ representations for intermediate groups.

For $\nu\in\operatorname{Irr}(Z(X))$, denote
the corresponding positive-defect $X$ block by $B_\nu$ and its Brauer
correspondent in $B$ by $b_\nu$. The blocks have defect $P$ and
$\operatorname{Irr}_0(B_\nu)
   =\{\chi\in\operatorname{Irr}_{p'}(X)\mid \chi|_{Z(X)}=\chi(1)\nu\},$
$\operatorname{Irr}_0(b_\nu)
   =\{\psi\in\operatorname{Irr}_{p'}(B)\mid \psi|_{Z(X)}=\psi(1)\nu\}.$
On the local side $P\triangleleft B$, so every $p$-block of $B$
has defect $P$. In family models with $C_X(P)=Z(X)Z(P)$, the centralizer $C_X(P)$ is a direct product of a $p'$-central group and a $p$-group. Thus $C_X(P)$ block idempotents are indexed by $\operatorname{Irr}(Z(X))$. Brauer's first main theorem for $P$ carries labels to $B$ and $X$. Hence a correspondence preserving $\nu$ restricts to a bijection on $(B_\nu,b_\nu)$, not merely matching total $p'$-degree counts. For matched $\chi,\psi$, retain the actual ordinary stabilizer and $2$ associated representations from the defining-$p$ construction. Their common factor set and $X$-centralizer scalars belong to the $\chi,\psi$ assumptions, with Galois comparison functions. However, $X,B$ block labels do not settle $\geq_b$ relations for $(\chi,\psi)$. The next proposition uses these $\chi,\psi$ representations.
\end{proof}

\begin{proposition}\label{prop:defining-common-trace}
For $X,B$, suppose a defining-$p$ correspondence gives an equivariant bijection $\Omega$ preserving central characters. The associated pair $\mathcal P,\mathcal Q$ is common and satisfies full mixed $\geq_c$ conditions. Suppose in actual ordinary ambient $I$ that every $p'$-element centralizing $P$ centralizes $X$, including on $X/W$ and $B/W$ for common central kernel $W$. Then $\mathcal P,\mathcal Q$ satisfy the intermediate-block relations for $B$.
\end{proposition}
\begin{proof}
Remove the common central kernel $W$ of the matched pair and write $\overline X=X/W$, $\overline B=B/W$, $\overline P=PW/W$. The blocks have common Sylow defect $\overline P$. Thus for a $p'$-element $x$ in the local ordinary stabilizer of \cite[Theorem 4.4]{NavarroSpath}, $\overline P\in\operatorname{Syl}_p(C_{\overline X}(x))$ implies that $x$ centralizes $\overline P$. By hypothesis it centralizes $\overline X$. The given $\geq_c$ pair therefore supplies one scalar $c$ with
$\mathcal P(x)=cI_{\chi(1)},\;
 \mathcal Q(x)=cI_{\psi(1)}.$
Both degrees are prime to $p$ and have height $0$, so the normalized residues are $c|\overline X|_{p'}$ and $c|\overline B|_{p'}$. The $X,B$ normalizer index equals the Sylow number
$\bigl(\lvert \overline X\rvert/\lvert \overline B\rvert\bigr)=\bigl(\lvert X\rvert/\lvert B\rvert\bigr)=n_p(X)\equiv1\pmod p.$
Thus residues agree. The criterion gives $\geq_b$ for every ordinary intermediate group $J$ and every common inverse-factor coefficient $\eta$ representation. The original $\mathcal P,\mathcal Q$ retain central scalars, mixed $\mathcal H_p$ comparisons and factor sets of $(\mathcal P,\mathcal Q)$ stay fixed.
\end{proof}

\begin{lemma}\label{lem:defining-trace-quotients}
For $W\leq Z(X)$ of order prime to $p$, retain the setting of Proposition~\ref{prop:defining-common-trace}. Then $N_X(P)$ descends to $B/W$, and the $P$ centralizer condition on $X/W$ and normalized trace comparison pass to $W$'s actual stabilizer. For defect $0$, use identity. For exact-defect set $\varnothing$, use the empty correspondence.
\end{lemma}
\begin{proof}
The $P$ centralizer inclusion of \cite[Lemma 1.5]{ChenReduction} uses the same $X$ semidirect product. If $(u,a)$ centralizes $P$ and $a$ already normalizes $P$, then $u\in N_X(P)=B$. Equivariance gives the local ordinary $B$ stabilizer inside $I$, containing this centralizer. For $W$, the family quotient calculation uses $|W|$ prime to $p$. The group $PW=P\times W$ has $P$ as its unique Sylow $p$-subgroup. Consequently normalizers descend to $N_{X/W}(PW/W)=B/W$. In the actual stabilizer of $W$, a quotient $p'$-actor $a$ has a $p'$-lift $x$ in the inverse image of $\langle a\rangle$. If $x$ normalizes $P$ and centralizes it modulo $W$, its commutators with $P$ lie in both $P$ and $W$, so $x$ centralizes $P$. Apply the family centralizer calculation to $x$. Its action on $X$ is trivial, hence trivial on $X/W$. Both $X,B$ trace coefficients are divided by $|W|$. The common scalar $c$ stays unchanged. If $W$ moves under an automorphism, use the $W$ stabilizer on $X/W$, do not assume $W$ stability under full graph action on $X$. The Steinberg defect-$0$ case uses identity at $X=N_X(1)$. If noncentral radical $R$ is not Sylow, no positive-defect $X$ block has defect $R$ in this classification. Its normalizer is $N_X(R)$. Brauer's first main theorem for $R$ gives empty exact-defect sets on $X,N_X(R)$. These $R$ cases remain in reduction, although nonempty $X$ positive-defect blocks have Sylow defect $P$. Moreover, each family supplies its own $P$ centralizer calculation and $\mathcal H_p$ character-triple comparison.
\end{proof}

\begin{proposition}\label{prop:solvable-normalizer-refinement}
Let $V\triangleleft A$ be finite, with $V$ solvable, and let $D\le V$ be a $p$-subgroup. There is an $N_A(D)\times\mathcal H_p$-equivariant bijection from height-$0$ characters in $V$ blocks with defect group $D$ to those in blocks of $N_V(D)$ with defect group $D$. Moreover, it preserves Brauer correspondence for $D$ and affords the $\mathcal H_p$-triple block relation for actual ambient $A$.
\end{proposition}
\begin{proof}
As permitted by \cite[Remark 5.5]{ChenReduction}, apply \cite[Section 5.1]{ChenReduction} for $R(V)$ to the class $\mathcal C$ of solvable groups. For any $V\in\mathcal C$, its subgroups and quotients lie in $\mathcal C$, finite central extensions also lie in $\mathcal C$. The class $\mathcal C$ has no nonabelian simple sections. Thus $R(V)$ has empty simple-group hypothesis, ambient $A$ is arbitrary. These $\mathcal H_p$ relations include projective factor sets for $A$, central scalars and mixed $\mathcal H_p$ functions, correspondences cover all ordinary intermediate $J$. Hence they compose with a $V$-ending relation, using \cite[Lemma 1.6]{ChenHTriples}. In particular, suppose $V\le X\triangleleft A$, $N_X(D)\le V$, and $N_A(D)$ normalizes $V$. Apply the proposition to $V\triangleleft V N_A(D)$. Its local endpoint is $N_V(D)=N_X(D)$, and $N_{V N_A(D)}(D)=N_A(D)$. A correspondence from $X$ to solvable $V$ thus refines to $N_X(D)$. Thus block induction's transitivity identifies $N_X(D)$'s block with its Brauer correspondent.
\end{proof}

\chapter{Alternating groups}\label{sec:alternating}

\begin{theorem}\label{thm:family-alternating}
Let $S$ be simple and alternating, and let $p$ be prime.
Then $S$ satisfies the inductive AMN condition at $p$.
\end{theorem}
\section{The case of the prime two}

\noindent The standard double cover at $2$.
Let $n\geq8$, $U=2.\mathfrak A_n$, and $Z=Z(U)\cong C_2$.
Now take a noncentral radical $2$-subgroup $R$ of $U$.
For $R$, the construction uses $N_U(R)$ as local group. We construct the
$U/Z$ correspondence, then inflate its representations to $U$.

\noindent The central quotient $U/Z$.
Write $U\xrightarrow{\pi} X=U/Z\cong\mathfrak A_n$.
If $R=Z$, use the identity correspondence on $U$.
For $R\ne Z$, the quotient has these properties.

\begin{lemma}\label{lem:alternating-two-central-quotient}
Let $R$ be a noncentral radical $2$-subgroup of $U$.
Set $D=\pi(R)$. Then
\[
 Z\leq R,\; R=\pi^{-1}(D),\;
 N_U(R)/Z=N_X(D),\; O_2(N_X(D))=D.
\]
Let $\mathcal B$ be a block of $U$ with defect group $R$.
Let $\mathcal b$ be its Brauer correspondent in $N_U(R)$.
Then every height-zero character of $\mathcal B$ or $\mathcal b$ has
$Z$ in its kernel. Thus $U/Z$ and $N_U(R)/Z$ have block characters of height $0$. Inflation identifies these with $\Irr_0(\mathcal B)$ and $\Irr_0(\mathcal b)$, respectively. Moreover, these bijections
commute with $\mathcal H_2$ and induced automorphisms. They preserve
$2$-heights.
\end{lemma}
\begin{proof}
The group $Z$ is central in $N_U(R)$. Since
$R=O_2(N_U(R))$, we obtain that $Z\leq R$. Thus
$R=\pi^{-1}(D)$. For $x\in U$, the relation
$x\in N_U(R)$ holds if and only if $\pi(x)\in N_X(D)$.
Hence $N_U(R)/Z=N_X(D)$.
The inverse image of $O_2(N_X(D))$ is a normal $2$-subgroup of
$N_U(R)$. Therefore $O_2(N_X(D))=D$. Since $R\ne Z$, the group
$D$ is nontrivial.
Let $B$ be the block of $X$ dominated by $\mathcal B$.
By \cite[Sections 2.1--2.2]{DenoncinAlternating}, the defect group
$D$ is a Sylow $2$-subgroup of $\mathfrak A_{2w}$, where $w$ is
the block weight. Since $D\ne1$, we have $w\geq2$. Indeed,
$\mathfrak A_0$ and $\mathfrak A_2$ are trivial. For $w\geq2$,
\cite[Propositions 3.1 and 4.2]{DenoncinAlternating} exclude spin characters of height $0$ in both $\mathcal B$ and $\mathcal b$.
Thus $Z$ lies in the relevant kernels.
The $U/Z$ quotient gives blocks $B$ and $b$ below $\mathcal B$
and $\mathcal b$, respectively. By
\cite[Lemma 4.2]{DenoncinAlternating}, the blocks satisfy $b^X=B$.
Inflation leaves character degrees unchanged. The $2$-parts of $|U|$
and $|R|$ are both divided by $|Z|$ in the quotient. Hence, for
$\chi=\operatorname{Inf}_X^U\bar\chi$, the character $\chi$ has the
same height as $\bar\chi$. Inflation commutes with $\mathcal H_2$
and with automorphisms of $U/Z$. Moreover,
$R=\pi^{-1}(D)$ gives the corresponding stabilizers.
\end{proof}

\begin{lemma}\label{lem:alternating-two-inflated-triples}
For $U,Z,R,X,D$ as in Lemma~\ref{lem:alternating-two-central-quotient}, inflation identifies $X$- and $U$-stabilizers for matched pairs on $X,N_X(D)$ and $U,N_U(R)$. Their common central kernel is $Z$. The $U$-models and mixed functions descend to $U/Z$.
\end{lemma}
\begin{proof}
For an inflated pair $(\chi,\psi)$, the common central kernel is
$W=Z$. Indeed, for $U$, Lemma~\ref{lem:alternating-two-central-quotient} gives
\[
 W=Z(U)\cap\ker\chi=Z(U)\cap\ker\psi=Z,
 \; U/W=X,\; N_U(R)/W=N_X(D).
\]
The identification for $U$ gives
$\Aut(U)_R\cong\Aut(X)_D$, because $R=\pi^{-1}(D)$. Write
$\overline\chi$ for the character of $X$ below $\chi$. Then
$\bigl(\operatorname{Inf}_X^U\overline\chi\bigr)^{a\sigma}
 =\operatorname{Inf}_X^U(\overline\chi^{\overline a\sigma})
 \;(a\in\Aut(U)_R,\ \sigma\in\mathcal H_2),$
and the same identity holds on $N_U(R)$. Thus the stabilizers of $(\chi,\psi)$ correspond to those on $X$.
The $X$ and $U$ triples share models and comparisons. If $U$ has no block with defect $R$, Brauer correspondence makes the $U$ and $N_U(R)$ sets empty.
\end{proof}

\begin{lemma}\label{lem:alternating-two-weight-active}
Let $n\geq8$ and $X=\mathfrak A_n$. Let $B$ be a $2$-block of $X$
with nontrivial defect group $D$, let $\gamma$ and $w$ be the $2$-core and weight of a covering $\mathfrak S_n$-block.
\begin{itemize}
\item[(i)] Then $|D|$ determines $w$ and $\gamma$.
\item[(ii)] The active-factor correspondence $\vartheta$ in the $2$-core-and-quotient construction for $B$ is equivariant for $\operatorname{Aut}(X)_D$ and $\mathcal H_2$, including $w=2,3$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For the $X$-block $B$ with defect $D$, write $\gamma$ for
the $2$-core of a covering $\mathfrak S_n$-block, and write $w$ for
its weight. Put $r=|\gamma|$, then $n=r+2w$. In the standard
embedding, take $D\in\operatorname{Syl}_2(\mathfrak A_{2w})$.
Since $D\ne1$, we have $w\geq2$ and
$v_2(|D|)=w+v_2(w!)-1.$
Indeed, the even factors in $(2w)!$ give
$v_2((2w)!)=w+v_2(w!)$, while
$\bigl(\lvert \mathfrak S_{2w}\rvert/\lvert \mathfrak A_{2w}\rvert\bigr)=2$. Their difference at $w+1$ and $w$ is $1+v_2(w+1)>0$. Hence
$|D|$ determines $w$. Then $r=n-2w$ determines the staircase
$2$-core $\gamma$, since a staircase of size $r$ has
$r=t(t+1)/2$ for a unique $t$. Thus at most one global block $B$ for $D$. Set
$K=N_{\mathfrak S_n}(D)$ and $N=K\cap X$, and let $b$ be the Brauer
correspondent of $B$. For the standard realization of $B$, $b$
and $N$, use \cite[Sections 4.2--4.3]{DenoncinAlternating}.

(ii) For $w$, the quotient construction of
\cite[Section 6.2]{BrunatNathAlternating} uses $\vartheta$ between odd-degree characters of $\mathfrak A_{2w}$
and its Sylow normalizer. The map $\vartheta$ must preserve both
ordinary and $\mathcal H_2$ actions on the chosen labels.
For $w\geq4$, choose the automorphism-equivariant map $\vartheta$ of
\cite{DenoncinAlternating} on the principal $2$-block $B_0$.
By \cite[Section 6.2]{BrunatNathAlternating}, these characters are $\mathcal H_2$-fixed. Thus $\vartheta$ is equivariant for
ordinary and $\mathcal H_2$ actions.
For $w=2$, the subgroup $D$ is the Klein four subgroup of
$\mathfrak A_4$, and $N_{\mathfrak A_4}(D)=\mathfrak A_4$.
Thus $\vartheta$ is the identity. For $w=3$, the construction uses
$D\in\operatorname{Syl}_2(\mathfrak A_6),\; D\cong D_8,
 \; N_{\mathfrak A_6}(D)=D,
 \; \bigl(\lvert N_{\mathfrak S_6}(D)\rvert/\lvert D\rvert\bigr)=2.$
The $N_{\mathfrak S_6}(D)$ contains an odd element
centralizing $D$. Hence conjugation fixes all four $D$-linear characters, since $D/[D,D]\cong C_2^2$. The principal $2$-block of $\mathfrak A_6$ has four characters of odd degree $1,5,5,9$. Moreover, $\mathfrak S_6$ fixes them. Both sets are rational, $N_{\mathfrak S_6}(D)$
and $\mathcal H_2$ act trivially. Thus any bijection gives $\vartheta$.

For the weight $w=3$ choice, take $P_4\in\operatorname{Syl}_2(\mathfrak S_4)$, let $j=(56)$, and write $\epsilon(g)\in\{0,1\}$ for the parity of $g\in P_4$. Conjugate the Sylow subgroup and take $D=\{g j^{\epsilon(g)}\mid g\in P_4\}$. Then $j$ centralizes $D$ and is odd. The normalizer satisfies $N_{\mathfrak S_6}(D)=D\times\langle j\rangle$. Thus every linear character of $D$ has two rational extensions to $N_{\mathfrak S_6}(D)$.
The four odd-degree characters of $\mathfrak A_6$ are fixed by odd conjugation in $\mathfrak S_6$. Each restricts from a rational $\mathfrak S_6$ character. In particular its partition label $\mu$ is not self-conjugate. Thus $Q_2$ is conjugation-compatible, as is the $2$-core. Hence a partition $\lambda$ with $Q_2(\lambda)=\mu$ is not self-conjugate. Thus $\chi_\lambda|_{\mathfrak A_n}$ is irreducible and rational. Locally, $\widetilde\psi_\mu$ is a rational extension. The core $\gamma$ is self-conjugate, whereas $\widetilde\psi_\mu$ and its sign twist differ. Thus $\chi_\gamma\otimes\widetilde\psi_\mu$ and its sign twist differ. Its $N$-restriction is rational and irreducible, $\mathcal H_2$ and odd conjugation fix them. Thus $\vartheta$ is jointly equivariant for $w=3$. For $w=3$, split pairs need no orientation.
\end{proof}

\begin{lemma}\label{lem:alternating-two-sign-comparison}
Let $\vartheta$ be the map from Lemma~\ref{lem:alternating-two-weight-active}. Put $N=N_X(D)$ and
$K=N_{\mathfrak S_n}(D)$, and let $b$ be the Brauer correspondent of $B$, let $\lambda$ have core $\gamma$ and quotient $\mu=Q_2(\lambda)$,
and let $\widetilde\psi_\mu$ be the upper character. Moreover, assume $\chi_\mu$ and $\widetilde\psi_\mu$ are rational. Use the same $\lambda$-restriction choices. Let $\epsilon$ record whether the $\lambda$-constituent is fixed or exchanged.
\begin{itemize}
\item[(i)] If $\lambda$ is self-conjugate, any $\sigma$ fixing odd roots fixes its $\lambda$-constituents.
\item[(ii)] For $\sigma\in\mathcal H_2$, the signs agree, namely
$\epsilon_\lambda(\sigma)=\epsilon_{\chi_\gamma\otimes\widetilde\psi_\mu}(\sigma)$.
The restriction pairing is equivariant for $K$ and $\mathcal H_2$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Indeed, for self-conjugate $\lambda$, let $h_1,\ldots,h_d$ be the diagonal hook lengths of $\lambda$. Its constituents have parameter
$\Delta_\lambda=(-1)^{(n-d)/2}\prod_{i=1}^{d}h_i.$
Each $h_i$ is odd, and $\sum_i h_i=n$. Consequently,
$\Delta_\lambda
 =\prod_{i=1}^{d}\bigl((-1)^{(h_i-1)/2}h_i\bigr)\equiv1\pmod4,$
because $(-1)^{(h_i-1)/2}h_i\equiv1\pmod4$. Let $d_\lambda$ be the
square-free part of $\Delta_\lambda$. Removing an odd square gives
$d_\lambda\equiv1\pmod4$. Hence
$\mathbb Q(\sqrt{\Delta_\lambda})=\mathbb Q(\sqrt{d_\lambda})$ has
odd discriminant unless it is $\mathbb Q$. Gauss sums place this field in $\mathbb Q(\zeta_m)$ for odd $m$.
Any $\sigma$ fixing odd roots fixes $\sqrt{\Delta_\lambda}$
and both $\lambda$-constituents. Thus apply this to $\gamma$ and $\mu$ in the sign comparison.

(ii) Let $\sigma_2$ square odd-order roots. By
\cite[Theorem 6.2 and Section 6.2]{BrunatNathAlternating},
\refstepcounter{equation}\label{eq:alternating-two-frobenius-sign}$\epsilon_\lambda(\sigma_2)
 =\epsilon_\gamma(\sigma_2)\epsilon_\mu(\sigma_2).$
The sign $\epsilon\in\{1,-1\}$ records whether $\lambda$-constituents
are fixed or exchanged. Locally $\epsilon_\gamma\epsilon_\mu$ occurs
by \cite[Proposition 3.2]{BrunatNathAlternating}.
On finite cyclotomic fields, $\mathcal H_2$ has image generated by
$\sigma_2$ and the subgroup $K_0$ fixing odd roots. Apply $d_\lambda\equiv1\pmod4$ to $K_0$. The sign identity treats
$\sigma_2$. Thus the comparison holds for $\sigma\in\mathcal H_2$.
Equivariance of $\vartheta$ identifies the action of each
$\sigma\in\mathcal H_2$ on both lower characters. Upper characters
$\chi_\mu$ and $\widetilde\psi_\mu$ are rational, their common sign is
$\epsilon_\mu(\sigma)=\epsilon_{\widetilde\psi_\mu}(\sigma)$.
For a nonsplit restriction, use sign $1$. Thus the tensor formula gives
$\epsilon_\lambda(\sigma)=\epsilon_{\chi_\gamma\otimes\widetilde\psi_\mu}(\sigma)$,
using the same $\gamma$ and $\mu=Q_2(\lambda)$ in both $\epsilon$ calculations.
For a split pair $(\chi,\psi)$, odd conjugation gives the other
$K$-pair. Equal signs give $\mathcal H_2$-equivariance. Both $K$-pairs are conjugate by $K\setminus N$. Unsplit constituents are $\mathcal H_2$-fixed and
odd-conjugation invariant. Thus $\vartheta$ has both equivariances. For
$B$, membership and surjectivity use \cite[Theorem 6.3]{BrunatNathAlternating}.
Choose equivariant $\vartheta$ above. Thus the $w=3$
case handles the factor omitted when $w>3$ in the fixedness argument.
\end{proof}

\begin{lemma}\label{lem:alternating-two-labelled-correspondence}
Let $n\geq8$, $X=\mathfrak A_n$, and let $B$ be a $2$-block
of $X$ with nontrivial defect group $D$. Put $N=N_X(D)$ and
$K=N_{\mathfrak S_n}(D)$, and let $b$ be the Brauer correspondent
of $B$. Then the $2$-core-and-quotient map for $B$ gives a
$K\times\mathcal H_2$-equivariant bijection
$\Irr_0(B)\xrightarrow{\Omega_B}\Irr_0(b)$.
Moreover, one constituent choice realizes $K$ and $\mathcal H_2$ actions.
\end{lemma}
\begin{proof}
By Lemma~\ref{lem:alternating-two-weight-active}, $D$ determines $w$
and $\gamma$, and the active map $\vartheta$ can be chosen as stated.
Put $r=|\gamma|$, $n=r+2w$, $N=N_X(D)$ and
$K=N_{\mathfrak S_n}(D)$. Let $b$ be the Brauer correspondent of $B$.
Now let $\lambda$ be a partition label for $\mathfrak S_n$, with core
$\gamma$ and quotient $\mu=Q_2(\lambda)$. For the local side, let
$\widetilde\psi_\mu$ be the upper character obtained from
$\vartheta$. Then define the correspondence on $X$ by
\refstepcounter{equation}\label{eq:alternating-two-labelled-map}$\vartheta_\lambda^{\pm}\longmapsto
 \bigl(\chi_\gamma\otimes\widetilde\psi_\mu\bigr)^{\pm}.$
The superscripts $\pm$ denote constituents, restriction to $X$
need not split. Let $\mathcal P_\gamma$ consist of partitions
$\mu$ of $2w$ such that $\chi_\mu$ has height zero in the principal
$2$-block of $\mathfrak S_{2w}$, together with self-conjugate
$\mu$ for which $\chi_\mu$ has height one. By
\cite[Theorem 6.3]{BrunatNathAlternating}, the labels $\lambda$ with $2$-core $\gamma$ and
$Q_2(\lambda)\in\mathcal P_\gamma$ give precisely $\Irr_0(B)$. The $\mathcal P_\gamma$ restriction constituents label
$\Irr_{2'}(B_0(\mathfrak A_{2w}))$. Moreover, split height-one $B$-labels and nonsplit labels of height $0$ use
$\vartheta$.

Let $\widetilde b$ be the unique block of $K$ covering the Brauer
correspondent $b$. By \cite[Theorem 6.3]{BrunatNathAlternating},
each constituent of $(\chi_\gamma\otimes\widetilde\psi_\mu)|_N$
in the construction lies in $\Irr_0(b)$, and every member of
$\Irr_0(b)$ arises this way. Hence $\Omega_B$ preserves blocks and heights. The same $\vartheta$
and upper extensions realize ordinary and $\mathcal H_2$ comparisons.
For the upper choices, use $K/N$ Clifford theory. Put
$P=N_{\mathfrak S_{2w}}(D)$. If the odd coset fixes $\eta$, then
$\eta$ has two extensions to $P$, pair them. If odd conjugation exchanges $\eta$ and $\eta'$, induction gives one upper character above $\{\eta,\eta'\}$. Ordinary equivariance of
$\vartheta$ matches types. In split restriction choose $(\chi,\psi)$, odd conjugation determines the other $K$-pair. For an
unsplit restriction, choose $(\chi,\psi)$. These
give the required pairing for $K/N$. Locally use rational
upper characters of $D$. For
$w\geq3$, the lower active normalizer is $D$, its upper group $P$
is Sylow at $2$. The relevant $D$-characters are linear and rational. Let $\eta\in\Irr(D)$ be fixed. Then $\eta$ extends rationally. If $\eta$ and $\eta'$ are exchanged, induction is rational since $\eta$ is. For
$w=2$, the upper group is $\mathfrak S_4$. Its characters are rational. Thus $\mathcal H_2$-fixed extensions
use the $P$-realization for these Clifford restrictions. These $P$-choices satisfy Lemma~\ref{lem:alternating-two-sign-comparison}. Thus $\vartheta$ has the required $\mathcal H_2$-sign comparison. Together with its $K$-compatibility, it gives $\Omega_B$-equivariance.
\end{proof}

\begin{lemma}\label{lem:alternating-two-rational-extension}
With $B,D,N,K,b$ as in
Lemma~\ref{lem:alternating-two-labelled-correspondence}, every
$K$-invariant character $\psi\in\Irr_0(b)$ has a rational-valued
extension $\widetilde\psi\in\Irr(K)$. In particular,
$\widetilde\psi$ is fixed by $\mathcal H_2$.
\end{lemma}
\begin{proof}
Use the standard embedding of $D$ and write $n=r+2w$, where
$r=|\gamma|$ for the $2$-core $\gamma$ of $B$.
By \cite[Lemma 4.6 and Section 4.3]{DenoncinAlternating} and
\cite[proof of Theorem 6.3]{BrunatNathAlternating}, the $D$-normalizer satisfies
$K=\mathfrak S_r\times N_{\mathfrak S_{2w}}(D),\; \bigl(\lvert K\rvert/\lvert N\rvert\bigr)=2,$
and the unique block of $K$ covering $b$ is
$\widetilde b=B_\gamma\otimes B_0$. Here $B_\gamma$ is defect zero, with sole character $\chi_\gamma$.
Thus the Brauer correspondent $b$ has these labels. The core block
$B_\gamma$ has weight zero with sole character $\chi_\gamma$. For $w\geq3$, the active normalizer $P=N_{\mathfrak S_{2w}}(D)$ is a $2$-group, so it has one block, $B_0$. For $w=2$, the active normalizer is $\mathfrak S_4$. Its partitions all have empty $2$-core, so it has one $2$-block, namely $B_0$. By \cite[Theorem 6.3]{BrunatNathAlternating}, upper characters have form $\chi_\gamma\otimes\widetilde\psi_\mu$ and restrict over $b$. Consequently their covering block is $B_\gamma\otimes B_0$, in the stated standard embedding.

Suppose $\psi\in\Irr_0(b)$ is $K$-invariant. Since $K/N$ is cyclic, $\psi$ has two extensions to $K$, both in the unique covering block $\widetilde b$. For $w\geq3$, write $\widetilde\psi=\chi_\gamma\otimes\lambda$ with $\lambda\in\Irr(P)$. The defect groups $D$ and $P$ have index $2$, as do $N$ and $K$. Therefore extension preserves the height and $v_2(\widetilde\psi(1))=v_2(|K|)-v_2(|P|)=v_2(|\mathfrak S_r|)$. Since $\chi_\gamma$ has defect zero, $v_2(\chi_\gamma(1))=v_2(|\mathfrak S_r|)$. Hence $\lambda(1)$ is odd, and $\lambda$ is linear because $P$ is a $2$-group.
The group $P$ is a direct product of $C_2$-wreath towers, each regular. For a $2$-group $Q$, the map $(q_1,q_2\mid \tau^e)\mapsto(\overline q_1\overline q_2,e)$ gives $(Q\wr C_2)_{\mathrm{ab}}\cong Q_{\mathrm{ab}}\times C_2$. The swap identifies both copies of $Q_{\mathrm{ab}}$. Starting from $C_2$, induction shows that $P_{\mathrm{ab}}$ is elementary abelian. Thus $\lambda$ takes values in $\{\pm1\}$, and $\widetilde\psi=\chi_\gamma\otimes\lambda$ is rational-valued. For $w=2$, every irreducible character of $\mathfrak S_4$ is rational-valued. Thus $\widetilde\psi$ is rational and $\mathcal H_2$-fixed. Thus $r=0,1$ are included, with $\chi_\gamma=1$.
\end{proof}

\begin{proposition}\label{prop:alternating-two-bridge}
Let $n\geq8$, $X=\mathfrak A_n$, $Y=\mathfrak S_n$, and let
$D$ be a nontrivial block defect at $2$ for $X$.
Put $N=N_X(D)$ and $K=N_Y(D)$. Then the bijection
$\Irr_0(X\mid D)\xrightarrow{\Omega}\Irr_0(N\mid D)$ from
Lemma~\ref{lem:alternating-two-labelled-correspondence} preserves blocks.
For each $\psi=\Omega(\chi)$, one associated pair $(\mathcal P,\mathcal Q)$
shares factors and central scalars. Its $\mathcal H_2$-comparison and block relations for $(\chi,\psi)$ match.
\end{proposition}
\begin{proof}
The group $X$ is centerless, $C_Y(X)=1$, $K\cap X=N$ and
$\bigl(\lvert K\rvert/\lvert N\rvert\bigr)\leq2$. For $A\leq K$, use the homomorphism
$X\rtimes A\xrightarrow{\pi_A} Y,\; (x,a)\longmapsto xa.$
Its kernel is $C_{X\rtimes A}(X)$ and lies in $N\rtimes A$.
Moreover, $\chi$ and $\psi$ have matched mixed stabilizers. Moreover,
$\operatorname{bl}(\psi)^X=\operatorname{bl}(\chi)$.
First suppose $K=N$, or the pair moves under $K\setminus N$.
Then its ordinary automorphism stabilizer is $N$. Choose genuine
representations $\rho_\chi$ and $\rho_\psi$, and set
$\mathcal P(x,a)=\rho_\chi(xa),\;
 \mathcal Q(y,a)=\rho_\psi(ya)$
on $X\rtimes N$ and $N\rtimes N$, respectively. Moreover, both factor sets
are $1$. The kernel acts trivially on $\mathcal P,\mathcal Q$.
Let $(k,\sigma)$ belong to the mixed stabilizer.
Then $\chi^{k\sigma}=\chi$ and $\psi^{k\sigma}=\psi$ give intertwiners for $\mathcal P,\mathcal Q$. Both pullback
comparison functions are $1$, intertwiners need not coincide, including for $k\in K\setminus N$.

The inner action of $N$ gives
$X\rtimes N\cong X\times N,\;
 N\rtimes N\cong N\times N,$
Thus the intermediate groups are $X\times J$, with $J\leq N$.
For $\eta\in\Irr(J)$, the associated correspondence takes
$\chi\otimes\eta$ to $\psi\otimes\eta$. Set
$B=\operatorname{bl}(\chi)$, $b=\operatorname{bl}(\psi)$ and
$c=\operatorname{bl}(\eta)$. Since $b^X=B$, the block relation is
$(b\otimes c)^{X\times J}=B\otimes c.$
This is the $B\otimes c$ product-block step of \cite[Lemma 6.1]{ChenReduction}.
Now suppose $K\ne N$ and the pair is $K$-fixed. The group $K$
contains an odd permutation, so $XK=Y$. Since $\chi$ is $Y$-fixed,
it extends to $Y$. Choose $\widetilde\chi\in\Irr(Y)$ extending
$\chi$. The character $\widetilde\chi$ is rational-valued, and so
$\chi$ is fixed by $\mathcal H_2$. Equivariance of $\Omega$ then
also fixes $\psi$ under $\mathcal H_2$.
Lemma~\ref{lem:alternating-two-rational-extension} supplies a
rational-valued extension $\widetilde\psi\in\Irr(K)$, which is
therefore fixed by $\mathcal H_2$.

Let $\mathcal P,\mathcal Q$ be pullbacks of genuine representations of
$\widetilde\chi,\widetilde\psi$ through $\pi_K$. Moreover, both factor sets are
$1$, and $C_{X\rtimes K}(X)$ acts trivially. The $K$-action is implemented, and both are $\mathcal H_2$-fixed, so both comparison functions equal $1$.
For block comparison, take odd-order $h\in N\rtimes K$ as in \cite[Theorem 4.4]{NavarroSpath}, with
$D\in\operatorname{Syl}_2(C_X(h))$. Put $y=\pi_K(h)$. Then $y$ has
odd order, and $\bigl(\lvert K\rvert/\lvert N\rvert\bigr)=2$ gives $y\in N$. The actions of $h$ and $y$
on $X$ agree. Hence $y$ centralizes $D$, and
$D\in\operatorname{Syl}_2(C_X(y))$.
Apply the criterion to $(X,X,\chi)$ and $(N,N,\psi)$, using $b^X=B$. The traces of the
pullbacks at $h$ are $\chi(y)$ and $\psi(y)$. Thus $\mathcal P,\mathcal Q$ satisfy the normalized trace equality at $h$. Thus the criterion gives $(\chi,\psi)$ the block relations.
\end{proof}

\begin{proposition}\label{prop:alternating-two-assembly}
Let $n\geq8$ and $U=2.\mathfrak A_n$.
The group $\mathfrak A_n$ satisfies the inductive $\mathrm{AMN}$
condition at $p=2$, with local group $N_U(R)$ for every radical
$2$-subgroup $R$ of $U$. For each pair $(\chi,\psi)$, the same
correspondence and representations give $\mathcal H_2$ comparisons
and intermediate-block relations.
\end{proposition}
\begin{proof}
Put $Z=Z(U)$. For $R=Z$, use identical $U$ representations and the
identity correspondence. Take $R\ne Z$ and set $D=R/Z$.
Lemma~\ref{lem:alternating-two-central-quotient} gives
$R=\pi^{-1}(D)$, $N_U(R)/Z=N_{\mathfrak A_n}(D)$ and the inflation bijections preserving $2$-heights. If $R$ is not a block defect, both $R$-defect sets for $U$ and $N_U(R)$
are empty by Brauer correspondence.
Otherwise $D$ is a nontrivial block defect for $X=U/Z$. Its order
determines weight $w$ and core $\gamma$ by
Lemma~\ref{lem:alternating-two-labelled-correspondence}. Then apply
Proposition~\ref{prop:alternating-two-bridge} to $D$ and its map
$\Omega$. Inflate each pair $(\chi,\psi)$ with common central kernel $Z$
and the quotient representations. Moreover, $R=\pi^{-1}(D)$ identifies stabilizers via
$\Aut(U)_R\cong\Aut(X)_D$. The same quotient pair $(\chi,\psi)$
retains factors and $\mathcal H_2$-comparisons and block relations.
For $U$, this gives the inductive condition.
\end{proof}
\begin{lemma}\label{lem:alternating-small-two-a5}
Let $U=2.\mathfrak A_5$ and $P\in\operatorname{Syl}_2(U)$. For noncentral defect $P$, the inductive $\mathrm{AMN}$ condition at $p=2$ holds with local group $N_U(P)$.
\end{lemma}
\begin{proof}
For these covers, combine $p=2$ inductive McKay--Navarro data for
$\mathfrak A_5,\mathfrak A_6,\mathfrak A_7$ with a block-cover theorem
and $\mathcal H_2$-triple transport. By \cite[Theorem A and Proposition 2.1]{RuhstorferSchaefferFryTwo}, these $p=2$ data hold,
upgrade these $p=2$ blocks.
Put $U=2.\mathfrak A_5\cong\mathrm{SL}_2(5)$ and $Z=Z(U)$. Here a
Sylow $2$-subgroup $P$ is quaternion of order $8$. Thus the unique
involution of $U$ is the nonidentity element of $Z$. A cyclic
subgroup $C\leq P$ of order four has normalizer $P$, and so $C$ is
not radical. Consequently, apart from $Z$, the radical subgroup is $P$. The local
group $L=N_U(P)$ has quotient $M=L/Z$ and satisfies
\[
 L=N_U(P)\cong2.\mathfrak A_4,\;
 S=U/Z\cong\mathfrak A_5,\;
 M=L/Z\cong\mathfrak A_4,\; D=P/Z\cong V_4.
\]
The irreducible degrees of $P\cong Q_8$ are $1,1,1,1,2$. Hence
an odd-degree character of $U$ restricts to $P$ with a linear constituent, trivial on $P'=Z$. Since $Z$ acts
scalarly, the character kills $Z$ as well, as for $L$. Thus the comparison is on $S=U/Z$ and $M=L/Z$.

The centralizers $C_S(D)$ and $C_M(D)$ both equal $D$. Thus the unique
block of $D$ forces full-defect blocks of $S$ and $M$ to be principal and match at $D$. On $S$, label the odd-degree characters by
$1,\chi_{3,+},\chi_{3,-},\chi_5$. For $M$, use
$1,\omega,\omega^2,\tau_3$, where $\omega$ is nontrivial on $M/D$
and $\tau_3(1)=3$. The correspondence is
$1\longleftrightarrow1,\; \chi_5\longleftrightarrow\tau_3,
 \;\chi_{3,+}\longleftrightarrow\omega,
 \;\chi_{3,-}\longleftrightarrow\omega^2.$
Let $\sigma\in\mathcal H_2$ act by $2^k$ on odd-order roots. The
characters $\chi_{3,+}$ and $\chi_{3,-}$ have field
$\mathbb Q(\sqrt5)$, and $2$ is a nonsquare modulo $5$. Thus
$\sigma$ exchanges them exactly when $k$ is odd. The same parity
exchanges $\omega$ and $\omega^2$. The outer involution $a$ exchanges both pairs, so $a$ and $\sigma$
fix the $S$--$M$ map.

For fixed pairs, use rational $\mathfrak S_5$ Specht extensions and $\mathfrak S_4$
for fixed pairs, of degrees $1,5$ and $1,3$, respectively. Normalized
comparisons and factors equal $1$. For moved pairs, the inertias are
$S$ and $M$. Genuine representations give normalized comparisons on $S,M$.
A mixed return may involve $a$. Indeed, $a$ and
$\sigma$ with odd $k$ each exchange $\chi_{3,+}$ and $\chi_{3,-}$,
but $a\sigma$ fixes both, each also exchanges $\omega$
and $\omega^2$. The chosen $S,M$ representations admit intertwiners
for these $a\sigma$ returns. The upper groups of $S,M$ have index $2$, their stable principal $2$-blocks
have unique covering blocks. Moreover,
$C_{\mathfrak S_5}(D)\leq\mathfrak S_4$. By \cite[Theorem B]{KoshitaniSpathInduced}, block induction matches
covers on $S$ and $M$. Their upper quotients are $C_2$, this leaves two layers. Sign $\epsilon$
preserves blocks. For $(\chi,\psi)$, use \cite[Lemma 1.10]{ChenReduction} to transport the $S,M$ representations to the semidirect product. Their $\mathcal H_2$ comparisons and coefficients are retained.
\end{proof}

\begin{lemma}\label{lem:alternating-small-two-sixfold-full}
Let $U=6.\mathfrak A_n$ with $n\in\{6,7\}$, and let
$P\in\operatorname{Syl}_2(U)$. For each full-defect $U$-block and central character $\zeta$, the inductive McKay--Navarro pair for $\zeta$ retains block relations for each $J$, the mixed $\mathcal H_2$ comparisons and every coefficient for $J/U$.
\end{lemma}
\begin{proof}
Let $U=6.\mathfrak A_n$, with $n=6$ or $7$, and let
$P\in\operatorname{Syl}_2(U)$. For this $U$, the construction uses
\[
 N_U(P)=Z(U)_3\times P,\; C_U(P)=Z(U),
 \; |P|=16,\; Z(U)_2\leq P',
\]
where $P$ is generalized quaternion. Put $\Gamma=\Aut(U)_P$.
Here the inner kernel $N_U(P)/Z(U)$ is a $2$-group. Moreover, $\Gamma$ has outer image in $\operatorname{Out}(\mathfrak A_6)\cong C_2^2$ or
$\operatorname{Out}(\mathfrak A_7)\cong C_2$. Hence $\Gamma$ is a
$2$-group.
Every full-defect height-zero $U$-character $\chi$ has odd degree. Since
$Z(U)_2\leq P'$, the restriction argument for $\mathfrak A_5$
places $Z(U)_2$ in its kernel. For each
$\zeta\in\Irr(Z(U)_3)$, let $e_\zeta$ be its central idempotent over
$k$, a splitting field of characteristic $2$. The local algebra
$kC_U(P)e_\zeta\cong kC_2$ is local, and
$\operatorname{Br}_P(e_\zeta)=e_\zeta\ne0$. Exactly one block summand
of $e_\zeta$ has nonzero Brauer image at $P$. Thus it is the unique $U$-block of full defect above $\zeta$.

The inductive McKay--Navarro local group $M$ satisfies
$N_U(P)\leq M<U$. Thus $P$ is Sylow in $M$ and $C_M(P)=Z(U)$.
The same local argument gives $M$ a unique full-defect block above
$\zeta$. Both have the same $N_U(P)$ Brauer correspondent, with central
idempotent $e_\zeta$. Thus $U,M$ blocks match. Above $\zeta$, the normalizer $N_U(P)=Z(U)_3\times P$
has four odd-degree characters $\zeta\otimes\lambda$, where
$\lambda$ runs over linear characters of $P$ and $P/P'\cong C_2^2$.
Hence the $\mathcal H_2$ action on this fiber follows $\zeta$.
Use \cite{RuhstorferSchaefferFryTwo} for $(\chi,\psi)$ and its
equivariant projective pair. For $(\chi,\psi)$ put
\[
 W=Z(U)\cap\ker\chi=Z(U)\cap\ker\psi,
 \; N=U/W,\; L=M/W,\; D=PW/W.
\]
Now fix an intermediate group $J$ and its local intersection $J_L$, namely
$N\leq J\leq(N\rtimes\Gamma)_\chi,\;
 J_L=J\cap(L\rtimes\Gamma).$
Then $J/N$ and $J_L/L$ are $2$-groups. Hence, over $J,J_L$, each base block has a unique $J$- or $J_L$-cover. The pair $(\mathcal P,\mathcal Q)$ gives characters in the $J,J_L$ covers for each coefficient on $J/N$. If $g=n\gamma\in C_J(D)$, then $\gamma$ preserves $D$
and $n$ normalizes $D$. The quotient normalizer lies in $L$, so
$C_J(D)\leq J_L$. By \cite[Theorem B]{KoshitaniSpathInduced}, the $J_L$ cover induces to the $J$ cover, for every $J$ and common $J_L$-coefficient and the same $\mathcal H_2$ comparison. Let $\mathcal P$ and $\mathcal Q$
be associated, with factor set $\alpha$. On $J/N$, take an
irreducible projective coefficient $\mathcal R$ with factor set $\alpha^{-1}$. The genuine characters
afforded by $\mathcal P\otimes\mathcal R$ and
$\mathcal Q\otimes\mathcal R$ lie over $\chi$ and $\psi$,
respectively. Thus their blocks cover the $\chi,\psi$ blocks.
Accordingly, apply induction to $\mathcal R$ without assuming linearity. The kernel
$C_{N\rtimes\Gamma}(N)$ remains in $N\rtimes\Gamma$.
\end{proof}

\begin{lemma}\label{lem:alternating-small-two-proper}
For $n=6,7$, put $U=6.\mathfrak A_n$ and let $p=2$.
\begin{itemize}
\item[(i)] If a block of $6.\mathfrak A_6$ has non-full defect, then its $2$-defect is $Z(U)_2$.
\item[(ii)] The noncentral proper-defect case of $6.\mathfrak A_7$
has the required $\mathcal H_2$-mixed and ordinary block comparison.
\end{itemize}
\end{lemma}
\begin{proof}
(i) If $U=6.\mathfrak A_6$, each proper-defect block has defect
$Z(U)_2$.

(ii) If $U=6.\mathfrak A_7$, the remaining noncentral defect
group is $Q_8$ of order $8$. Here its height-zero degrees are
$6,10,10,14$ and contain $Z(U)$ in their kernels. Thus the $U$-characters factor through $S=\mathfrak A_7$, and the defect becomes $D=V_4$
on the first four letters. For $D$, put
\[
 M=N_S(D)=(\mathfrak S_4\times\mathfrak S_3)\cap\mathfrak A_7,
 \; K=N_{\mathfrak S_7}(D)=\mathfrak S_4\times\mathfrak S_3,
 \; I=\mathfrak A_4\times C_3.
\]
The global block $B$ has core $(2,1)$ and weight $2$. Its
height-zero set is $\{\chi_6,\chi_{14},\chi_{10,+},\chi_{10,-}\}$.
Moreover, $\chi_6,\chi_{14}$ arise from $(6,1),(4,3)$,
respectively. The pair $\chi_{10,\pm}$ comes from the self-conjugate
partition $(4,1,1,1)$ and has field $\mathbb Q(\sqrt{-7})$. Since
$2$ is a square modulo $7$, the group $\mathcal H_2$ fixes all. The outer involution exchanges $\chi_{10,+}$ and
$\chi_{10,-}$ and fixes $\chi_6,\chi_{14}$.

Choose nontrivial characters $\omega\in\Irr(C_3)$ and
$\eta\in\Irr(\mathfrak A_4/V_4)$, let $\tau$ be the character of
$\mathfrak A_4$ of degree $3$. Then its principal $2$-block has ordinary
characters $1,\eta,\eta^2,\tau$. For $I$, form the tensor product of
this $2$-block with the $C_3$-block labelled by $\omega$. An element
of $M\setminus I$ sends $\omega$ to $\omega^2$, so this block has
inertia group $I$. The block $b$ of $M$ contains the four characters
induced from $I$, namely
$\psi_{2,\allowbreak{}0}=\operatorname{Ind}_I^M(1\otimes\omega),\allowbreak{}
 \psi_6=\operatorname{Ind}_I^M(\tau\otimes\omega),\allowbreak{} 
 \psi_{2,\allowbreak{}+}=\operatorname{Ind}_I^M(\eta\otimes\omega),\allowbreak{}
 \psi_{2,\allowbreak{}-}=\operatorname{Ind}_I^M(\eta^2\otimes\omega).$
For each source character $\theta$ in $I$, conjugation outside $I$
changes its $C_3$-factor from $\omega$ to $\omega^2$. Thus $I$ is
the inertia group of $\theta$, and Clifford theory makes
$\operatorname{Ind}_I^M\theta$ irreducible. The four induced $M$-characters are distinct, with degrees $2,6,2,2$. Since $|M|_2=8$
and $|D|=4$, all four characters have height $0$ in $b$.
Consequently the list equals $\Irr_0(b)$.

For $\sigma\in\mathcal H_2$, let $2^k$ be the odd-root exponent of $\sigma$. Hence $\omega^\sigma=\omega^{(-1)^k}$,
$\eta^\sigma=\eta^{(-1)^k}$ and $\tau^\sigma=\tau$. If $k$ is odd,
an element of $M\setminus I$ inverts both $\omega$ and $\eta$. Thus
the $M$-orbit of each inducing character is $\sigma$-stable, and
$\mathcal H_2$ fixes every character of $b$. By contrast,
$K\setminus M$ exchanges $\psi_{2,+},\psi_{2,-}$ and fixes
$\psi_{2,0},\psi_6$. Hence the joint correspondence sends $\chi_6$
to $\psi_{2,0}$, sends $\chi_{14}$ to $\psi_6$, and sends
$\chi_{10,\pm}$ to $\psi_{2,\pm}$.
The Brauer root uses the nontrivial $C_3$-line in
$C_S(D)=D\times C_3$. The defect-zero core character of
$\mathfrak S_3$ has degree $2$ and restricts to $\omega+\omega^2$.
Thus the $C_3$-root identifies the local block $b$ with the global block
$B$ of core $(2,1)$, giving $b^S=B$.
For $K$-fixed pairs, extend $\chi_6,\chi_{14}$ rationally by Specht modules to $\mathfrak S_7$. Let $\rho$ and $\delta$ be
the standard characters of $\mathfrak S_3$ and $\mathfrak S_4$,
respectively. Then $\rho=\operatorname{Ind}_{C_3}^{\mathfrak S_3}\omega$
and $\delta|_{\mathfrak A_4}=\tau$. Put
$J=\mathfrak S_4\times C_3$. Since $K=MJ$ and $M\cap J=I$,
Mackey's formula gives $(1\otimes\rho)|_M=\psi_{2,0}$ and
$(\delta\otimes\rho)|_M=\psi_6$. Thus both $K$-extensions are rational and $\mathcal H_2$-fixed. Their $K$-models have factor set $1$ and mixed comparison function $1$.
The moved $\chi,\psi$ have ordinary inertia groups $S$ and $M$. Since
$\mathcal H_2$ fixes each constituent, the genuine $S$- and
$M$-representations have factor set $1$ and comparison function
$1$. The comparison uses the same $\chi_{10,\pm}$ and
$\psi_{2,\pm}$ as the blockwise map above. The $S,M$ block covers are unique, and
$C_{\mathfrak S_7}(D)\leq K$. Hence \cite[Theorem B]{KoshitaniSpathInduced} gives the upper $K$-block relation. Transporting $(\chi,\psi)$ by \cite[Lemma 1.10]{ChenReduction} gives the $6.\mathfrak A_7$ semidirect-product pair.
\end{proof}

\begin{lemma}\label{lem:alternating-small-two}
Thus the groups $\mathfrak A_5$, $\mathfrak A_6$ and $\mathfrak A_7$
satisfy the inductive $\mathrm{AMN}$ condition at $p=2$. It includes the proper-defect $2$-block of $6.\mathfrak A_7$, and
all central fibers for $6.\mathfrak A_6$ and $6.\mathfrak A_7$ full-defect blocks.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:alternating-small-two-a5} treats $2.\mathfrak A_5$.
For $6.\mathfrak A_6$ and $6.\mathfrak A_7$, Lemmas~\ref{lem:alternating-small-two-sixfold-full} and~\ref{lem:alternating-small-two-proper} treat full and proper $U$-defects. For central defect $Z(U)_2$, use the identity on $U$. If a radical $R$ is not a block defect, its $R$-defect sets are empty. Thus $U$ has all relevant radical subgroups covered.
\end{proof}
\section{The case of odd primes}

\begin{lemma}\label{lem:alternating-odd-common-weight}
Let $p$ be odd, $n\geq8$, and $U=2.\mathfrak A_n$. If $R$ is noncentral and radical, and $R$ is a block defect group, then $|R|$ determines the weight $w$ and the number $r=n-pw$ of fixed letters. Thus both $U$-fibres use $w$ and $r$, retaining their respective $p$-core and $p$-bar-core labels.
\end{lemma}
\begin{proof}
Let $p$ be odd, $n\geq8$, $U=2.\mathfrak A_n$ and $Y=2.\mathfrak S_n$, and let $R$ be a noncentral radical subgroup of $U$ and a defect group of a $p$-block. By both block classifications for $Y$, the image of $R$ is a Sylow $p$-subgroup on $pw$ letters, where $w>0$. Put $r=n-pw$. Since $|R|=p^{w+v_p(w!)},$ the order $|R|$ determines $w$. Indeed, Legendre's formula gives
\[
 v_p((pw)!)=w+v_p(w!),\;
 \bigl(w+1+v_p((w+1)!)\bigr)
 -\bigl(w+v_p(w!)\bigr)=1+v_p(w+1)>0.
\]
Both $U$ central-character fibres therefore use $w$, the fixed-letter number $r=n-pw$, and the same subgroup $R$. Their labels remain distinct, namely $p$-cores index the ordinary fibre, whereas $p$-bar cores index the spin $U$-fibre.
\end{proof}

\begin{lemma}\label{lem:alternating-odd-normalizer}
If $p$ is odd, $m$ is a positive multiple of $p$, and $P\in\operatorname{Syl}_p(\mathfrak S_m)$, then $N_{\mathfrak S_m}(P)$ contains an odd permutation.
\end{lemma}
\begin{proof}
On $p$ letters, identify a Sylow subgroup of $\mathfrak S_p$ with the translations of $\mathbb F_p$, multiplication by a generator of $\mathbb F_p^\times$ normalizes this subgroup and fixes $0$. Its remaining orbit has length $p-1$, which is even. Hence $N_{\mathfrak S_p}(\mathbb F_p^+)$ contains an odd element. For $P_a$ on $p^a$ letters, use $P_{a+1}=P_a\wr C_p$. Suppose $t_a$ is odd and normalizes $P_a$, and apply $t_a$ on all $p$ blocks. The resulting element normalizes $P_a^p$ and commutes with the top $p$-cycle. Moreover, its sign is $\operatorname{sgn}(t_a)^p=-1$. Thus every $P_a$ has an odd normalizer element. Write $m=\sum_{a\geq1}b_ap^a$ with $0\leq b_a<p$. A standard Sylow subgroup $P_0\leq\mathfrak S_m$ is the product of copies of $P_a$ on disjoint orbits, choose one $P_a$-orbit and extend $t_a$ trivially to obtain $t\in N_{\mathfrak S_m}(P_0)$. Then $t$ is odd. By Sylow conjugacy in $\mathfrak S_m$, the result holds for $P$.
\end{proof}

\begin{lemma}\label{lem:alternating-odd-ordinary-fibre}
Let $p$ be odd, $n\geq8$, $U=2.\mathfrak A_n$ and $Y=2.\mathfrak S_n$. Let $R$ be a noncentral radical subgroup of $U$ and a defect group of a $p$-block, with support $pw$ and $r=n-pw>0$, let $V$ be the inverse image of $\mathfrak S_r\times\mathfrak S_{pw}$ in $Y$, and put $L=V\cap U$.
\begin{itemize}
\item[(i)] Then $J=N_Y(R)$ lies in $V$, with $N_U(R)\leq L<U$ and $J/N_U(R)\cong C_2$.
\item[(ii)] Moreover, the central-trivial $U$ core-and-quotient matching preserves $p$-height zero and Brauer correspondence for $U$, and respects odd conjugation and $\mathcal H_p$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Assume $r>0$, let $V$ be the inverse image of $\mathfrak S_r\times\mathfrak S_{pw}$ in $Y$, and put $L=V\cap U$ and $J=N_Y(R)$. Each element of $J$ preserves the fixed letters of $R$ and their complement. Hence $J\leq V$ and $N_U(R)\leq L<U$. Write $P$ for the Sylow image of $R$. By Lemma~\ref{lem:alternating-odd-normalizer}, $P$ has an odd normalizer in $\mathfrak S_n$. Its lift normalizes $R$. The inverse image of $P$ has central kernel $C_2$ and a unique Sylow $p$-subgroup. Thus $J\nleq U$, and $J/N_U(R)\cong C_2.$ The quotient $C_2$ gives the outer direction for $(U,L)$. If a radical subgroup $R$ is not a defect group, use $N_U(R)$. Brauer correspondence gives empty sets for $U$ and $N_U(R)$.

(ii) Work in the symmetric-group quotient $\mathfrak S_n$. For $\lambda\vdash n$ with $p$-core $\gamma\vdash r$, let $\mu\vdash pw$ have empty $p$-core and the same $p$-quotient as $\lambda$. The upper matching is $\chi_\lambda\longmapsto\chi_\gamma\otimes\chi_\mu\;\text{on}\;\mathfrak S_n\ \text{and}\ \mathfrak S_r\times\mathfrak S_{pw}.$ The core $\gamma$ and quotient determine $\lambda$ uniquely, and the same quotient determines $\mu$. Hence the matching between $\mathfrak S_n$ and $\mathfrak S_r\times\mathfrak S_{pw}$ is a bijection. Conjugation of $\lambda$ takes $(\gamma,\mu)$ to $(\gamma',\mu')$. Thus the matching commutes with the $\operatorname{sgn}$-twists on both upper groups.

Write $b_\gamma$ for the $\mathfrak S_r$-block labelled by $\gamma$, and $B_\varnothing$ for the empty-core block of $\mathfrak S_{pw}$. The character $\chi_\gamma$ lies in the defect-zero block $b_\gamma$, so $\chi_\gamma(1)_p=|\mathfrak S_r|_p$. The target block is $C_\gamma=b_\gamma\otimes B_\varnothing,$ with defect group $P$ on the moving letters. Since the $p$-core towers of $\lambda$ and $\mu$ agree in all positive levels, the $p$-core-tower criterion shows that $\chi_\lambda$ has height zero exactly when $\chi_\mu$ does. The block $B_\varnothing$ has full defect. Hence $p\nmid\chi_\mu(1)$ is the condition. In that case $(\chi_\gamma\otimes\chi_\mu)(1)_p=|\mathfrak S_r|_p$. Restriction to the even subgroups of $\mathfrak S_n$ and $\mathfrak S_r\times\mathfrak S_{pw}$, followed by inflation to $U$ and $L$, preserves $p$-height, since $p$ is odd.

If $\lambda\ne\lambda'$, both restrictions are irreducible. If $\lambda=\lambda'$, then $\gamma=\gamma'$ and $\mu=\mu'$, and both restrictions split. For $\sigma\in\mathcal H_p$, the construction uses $\epsilon(\chi_\lambda,\sigma)=\epsilon(\chi_\gamma,\sigma)\epsilon(\chi_\mu,\sigma).$ By \cite[Proposition 3.2]{BrunatNathAlternating}, the product $\epsilon(\chi_\gamma,\sigma)\epsilon(\chi_\mu,\sigma)$ is the restriction sign of $\chi_\gamma\otimes\chi_\mu$. The global comparison for $\chi_\lambda$ uses \cite[Theorem 4.17]{BrunatNathAlternating}. Thus the $\chi_\lambda$ split directions respect $\mathcal H_p$ and odd conjugation. Upper characters of $\mathfrak S_n$ are rational-valued, and the labels $(\gamma,\mu)$ use the finite cyclotomic image of $\mathcal H_p$. On each orbit under $\mathcal H_p$ and odd conjugation, choose $(\chi^+,\chi^-)$ with a direction, transported to $(\chi^\pm)^{a\sigma}$. For a return of $(\chi^+,\chi^-)$, the sign identity for $\sigma$ matches both permutations, conjugation exchanges $\chi^\pm$. The return fixes the choice for $(\chi^+,\chi^-)$. For an unsplit restriction, $\chi_\lambda,\chi_{\lambda'}$ determine the unique constituents $(\chi,\psi)$. The labels $(\gamma,\mu)$ identify the local block for $\gamma$.

For blocks, fix the Sylow image $P$ and its normalizer $N_{\mathfrak S_n}(P)=\mathfrak S_r\times N_{\mathfrak S_{pw}}(P).$ On the moving letters, $P$ has no fixed points and centralizer $Z(P)$. The full-defect block of $\mathfrak S_{pw}$ and its block in $N_{\mathfrak S_{pw}}(P)$ are principal Brauer correspondents. Thus $C_\gamma$ has Brauer correspondent $b_\gamma$ tensored with the principal block of $N_{\mathfrak S_{pw}}(P)$. By \cite[Section 6.1]{BrunatNathAlternating}, the global block with core $\gamma$ has the same correspondent in $N_{\mathfrak S_n}(P)$. For descent to $\mathfrak A_n$, consider $\gamma$ and $\gamma'$. If $\gamma\ne\gamma'$, their upper blocks cover one $\mathfrak A_n$-block of positive defect. If $\gamma=\gamma'$, the $\mathfrak S_n$-block covers exactly one positive-weight $\mathfrak A_n$-block. The cited description for $\gamma$ gives the analogous statement at $N_{\mathfrak S_n}(P)$. Brauer correspondence and transitivity connect $C_\gamma$ to the global block through $N_{\mathfrak S_n}(P)$, with the same identification of $\gamma$ and $\gamma'$. Consequently the local blocks for $P$ are the actual $P$-blocks. Thus inflation to $U$ and $L$ gives the central-trivial fibre for $U$.
\end{proof}

\begin{lemma}\label{lem:alternating-odd-spin-fibre}
In the setting of Lemma~\ref{lem:alternating-odd-ordinary-fibre}, let $\rho$ be a $p$-bar core of size $r$. The positive-weight Young spin matching $\Omega$ thus preserves $p$-height zero and Brauer correspondents for $U$, and respects $\mathcal H_p$, sign twist and odd conjugation in $Y$, and its fixed-letter idempotent $e$ identifies the common Brauer root for $U$ and $L$.
\end{lemma}
\begin{proof}
Let $\rho$ be a $p$-bar core of size $r$, and keep $R,V,L$. The Young spin blocks of $V$ and their height-preserving $\mathcal H_p$-matching are given by \cite[Theorems 7.2 and 7.4]{BrunatNathLittlewood}. Here $e=e_{\rho,0}$ is the defect-zero core, choose $(K,\mathcal O,k)$ sufficiently large with residue field $k$ of characteristic $p$. Let $Y_0$ be the fixed-letter cover, with $U_0$ its even subgroup. If $\rho$ yields two associated $p$-defect-zero blocks, take $e$ be their sum, as in \cite{DuHuangSpin}. Then $e\in kU_0$ and $e$ is central in $kY_0$. Since $e$ is even, it commutes with $\widetilde{\mathfrak S}_{pw}$, the active factor, disjoint from $Y_0$. Thus $e$ is central in $kV$ and $kL$. For $\rho=\varnothing$, use $e=(1-z)/2$, where $z$ is the central involution.

Let $c_V,c_L$ be the Young block idempotents. In $\Gamma$, the covering model of \cite[Theorem 7.2]{BrunatNathLittlewood}, put $H=\widetilde{\mathfrak A}_r\times\widetilde{\mathfrak A}_{pw}$. Then $H$ is an ordinary direct product with $\bigl(\lvert \Gamma\rvert/\lvert H\rvert\bigr)=4$. Each Young-block $H$-constituent has fixed-letter factor in $\rho$'s defect-zero fibre. If $\rho$'s fibre splits on restriction to $\widetilde{\mathfrak A}_r$, both factors are included. Hence $e$ acts as the identity on each $H$-constituent of each Young-block $\pi\in\Irr(V)$. Thus $e$ acts as $1$ on $\pi$. The same holds for $L$. Its characters occur in $V$-block restrictions, with labels from \cite[Theorem 7.2]{BrunatNathLittlewood}. Since $e$ is even and central, $L$-constituents retain its action. The $V$- and $L$-representations arise from $\Gamma$ with $\ker(\Gamma\to V)$ acting trivially. Hence $e$ acts as $1$ after quotienting by $\ker(\Gamma\to V)$. Over a splitting field $K$, the character idempotents give $c_Ve=c_V$ and $c_Le=c_L$. Hence these identities hold over $\mathcal O$ and, after reduction to $k$, in the modular group algebras $kV,kL$.

The fixed-letter subgroup $Y_0$ commutes with $R$. Indeed, disjoint-support commutators lie in $\langle z\rangle\cong C_2$. The induced map on $R$ is therefore trivial. Therefore $e\in kC_V(R)$ and $\operatorname{Br}_R(e)=e$. Applying the Brauer map gives $\operatorname{Br}_R(c_V)=\operatorname{Br}_R(c_V)e,\;\operatorname{Br}_R(c_L)=\operatorname{Br}_R(c_L)e.$
The images $\operatorname{Br}_R(c_V),\operatorname{Br}_R(c_L)$ are nonzero, since their defect is $R$. For $w>0$, the global spin blocks $B_Y,B_U$ have Brauer correspondents in $N_Y(R)$ and $N_U(R)$ with identity $e$, respectively, by \cite[Theorem 6.5(ii) and Section 7]{DuHuangSpin}. Positive weight $w>0$ is essential. At $w=0$ blocks can split by \cite[Theorem 6.7]{DuHuangSpin}. Moreover, $N_V(R)=N_Y(R)$ and $N_L(R)=N_U(R)$, so the Young blocks use $e$. The equations give $e\operatorname{Br}_R(c_V)\ne0$ and $e\operatorname{Br}_R(c_L)\ne0$. The Brauer-pair criterion selects identity $e$. Thus the Young blocks $c_V,c_L$ share the global Brauer correspondents, with $e$ acting through $\Gamma\to V$ as above. The argument uses $w>0$ without imposing $w<p$.
Write $\varepsilon$ for the sign character of $Y/U$ and its restriction to $V/L$. For spin labels $\rho$, use the map $\Omega$ of \cite[Equation (41) and Theorem 6.3]{BrunatNathLittlewood} on $Y,V$ and their even subgroups $U,L$. If $\widetilde\chi$ and $\widetilde\chi\varepsilon$ differ, their restrictions to $U$ coincide and are irreducible $U$-characters. The corresponding pair $\widetilde\psi,\widetilde\psi\varepsilon$ has the same property over $L$. The paired associates respect $\varepsilon$ and restriction in this case. If $\widetilde\chi$ is sign-fixed, its restriction is $\chi^++\chi^-$, while $\widetilde\psi$ restricts as $\psi^++\psi^-$. The same labelled map pairs $\chi^\pm$ with $\psi^\pm$, odd conjugation interchanges both $\chi^\pm$ and $\psi^\pm$. The Galois comparison for $\mathcal H_p$ applies to $\Omega$. For two non-self-associated factors $\xi_1,\xi_2$, retain their Humphreys-product factor for $\xi_1,\xi_2$ from \cite[Equation (46)]{BrunatNathLittlewood} in that comparison. Thus $\varepsilon$, restriction, odd conjugation and $\mathcal H_p$ use one label system on $Y,V$.
\end{proof}

\begin{proposition}\label{prop:alternating-odd-nonfull}
In the preceding setup, let $r>0$. Let $V$ be the inverse image of $\mathfrak S_r\times\mathfrak S_{pw}$ in $Y$, and put $L=V\cap U$. Then $N_U(R)\leq L<U$. The labelled correspondence between $U$ and $L$ is $\Aut(U)_R\times\mathcal H_p$-equivariant and matches Brauer correspondents. For $(U,L)$, the common-section representations give mixed $\mathcal H_p$ comparisons and block relations for $(\chi,\psi)$.
\end{proposition}
\begin{proof}
By Lemmas~\ref{lem:alternating-odd-ordinary-fibre} and~\ref{lem:alternating-odd-spin-fibre}, the $U,L$ correspondences retain $L$ and a common Brauer root in $N_U(R)$. Retain $R$ and their notation. Let $\beta$ be the common Brauer correspondent in $N_U(R)$ identified above. For corresponding blocks $B$ of $U$ and $b$ of $L$, the block identification gives $\beta^U=B$ and $\beta^L=b$. Transitivity gives $b^U=B$. Since $N_L(R)=N_U(R)$, Brauer's theorem gives unique blocks of $U$ and $L$ above each normalizer block of defect $R$. The blockwise maps for $U,L$ are disjoint and exhaustive. The idempotent $e$ and descent identify the root $\beta$ on both $U,L$ sides. Thus the union is $\Irr_0(U\mid R)\xrightarrow{\Omega_R}\Irr_0(L\mid R)$, with the same $R$ and $L$ and with central characters retained. For $r=0$, use a different proper subgroup.

Keep $U\trianglelefteq Y$, $L=U\cap V$, $V=LJ$ and $J=N_Y(R)$. Write $Z=Z(U)$ and $\Gamma=\Aut(U)_R$. For $\chi\leftrightarrow\psi$ in $\Omega_R$, the preceding labels give $\Gamma\times\mathcal H_p$ equivariance and the common central character $\nu$. The block identification gives common defect $R$ and $\operatorname{bl}(\psi)^U=\operatorname{bl}(\chi)$. In particular, the $U,L$ statements use the matching $\Omega_R$ and the Brauer-root identification for $\beta$. In the fixed case, choose extensions $\widetilde\chi\in\Irr(Y)$ and $\widetilde\psi\in\Irr(V)$ in upper blocks satisfying $\operatorname{bl}(\widetilde\psi)^Y=\operatorname{bl}(\widetilde\chi)$. The core--quotient matching on $Y,V$ and spin map of \cite[Equation (41) and Theorem 6.3]{BrunatNathLittlewood} give $\widetilde\Omega$, commuting with $\mathcal H_p$ and $\varepsilon$-twists. For $\sigma\in(\mathcal H_p)_\chi$, the two extensions of $\chi$ form an $\varepsilon$-pair. Hence $\widetilde\chi^\sigma=\varepsilon^{e(\sigma)}\widetilde\chi$ for $e(\sigma)\in\{0,1\}$. Consequently $\widetilde\Omega(\widetilde\chi^\sigma)=\varepsilon^{e(\sigma)}\widetilde\psi$, whereas $\widetilde\Omega(\widetilde\chi)^\sigma=\widetilde\psi^\sigma$. Equivariance of $\widetilde\Omega$ gives \refstepcounter{equation}\label{eq:odd-common-extension-twist}$\widetilde\chi^{\sigma}=\varepsilon^{e(\sigma)}\widetilde\chi,\;\widetilde\psi^{\sigma}=\varepsilon^{e(\sigma)}\widetilde\psi\;\bigl(\sigma\in(\mathcal H_p)_\chi\bigr).$ Thus both sides use $e(\sigma)$. Indeed, $\widetilde\Omega$ is labelled and commutes with $\mathcal H_p$ and $\varepsilon$. The upper blocks share $\beta$, the common Brauer correspondent. For moved $(\chi,\psi)$, the ordinary inertias are $U,L$. A mixed stabilizer may contain $(h,\sigma)$ with outer--Galois return, handled by $s$ below.

Let $W=Z\cap\ker\chi=Z\cap\ker\psi$. Since $|W|$ is prime to $p$, take groups and characters modulo $W$, retaining the names $U,Y,V,L$. The remaining center is $Z/W$, with induced character $\nu$. The subgroup $R$ maps isomorphically to its image, and $RW=R\times W$ has unique Sylow $p$-subgroup $R$. Hence $N_{U/W}(RW/W)=N_U(R)W/W.$ Thus the local containment holds in $U/W$. The argument uses the perfection of $U$. An automorphism acting trivially on $U/W$ has central discrepancy $U\to W$, a homomorphism and hence trivial. Thus $U/W$ has no new automorphism kernel. In $Y/W$, the same calculation controls $C_{Y/W}(U/W)$. For $\chi$, distinguish the $\mathcal H_p$-orbit and ordinary stabilizers, namely $\mathcal A=\Gamma_{\chi^{\mathcal H_p}},\;\mathcal T=\Gamma_\chi,\;G=U\rtimes\mathcal A,\;H=L\rtimes\mathcal A.$ The bijection gives identical stabilizers for $\psi$. The associated representations are defined on $G_\chi=U\rtimes\mathcal T,\;H_\psi=L\rtimes\mathcal T,$ whereas mixed comparison may use $h\in H\setminus H_\psi$. Thus an odd automorphism returning $\chi$ only after $\sigma\in\mathcal H_p$ remains in the mixed stabilizer of $\chi$.

Choose a section $\mathcal A\xrightarrow{t} J$ of the conjugation map, with $t(1)=1$, and put $s(u,a)=ut(a).$ Modulo the remaining center $Z$, the section $s$ is a homomorphism, restricting to $\operatorname{id}_U$ and taking $H$ into $V$. For moved $(\chi,\psi)$, its ordinary-stabilizer restrictions map into $U$ and $L$. Let $\rho_\chi,\rho_\psi$ afford the selected upper extensions of $\chi,\psi$ in the fixed case. Otherwise $\rho_\chi,\rho_\psi$ afford the base characters. Define $\mathcal P(x)=\rho_\chi(s(x)),\;\mathcal Q(x)=\rho_\psi(s(x))$ on ordinary stabilizers $G_\chi,H_\psi$. Their restrictions to $U,L$ are genuine. Moreover, on $H_\psi$ the common factor set is $\alpha(x,y)=\nu\bigl(s(x)s(y)s(xy)^{-1}\bigr).$ The argument of $\nu$ is central, so $\alpha$ takes values in $\{\pm1\}$. For $c\in C_G(U)$, the element $s(c)$ lies in $C_Y(U)=Z$, and $c\in H$. Thus $\mathcal P(c)$ and $\mathcal Q(c)$ equal the common scalar $\nu(s(c))$. Both use $s$ and the central normalization for $\nu$.

Use the convention $\theta^{h\sigma}(u)=\theta(huh^{-1})^\sigma$. For a mixed return $(h,\sigma)\in(H\times\mathcal H_p)_\chi$, put $y=s(h)$. For $x\in H_\psi$, the common section gives $s(hxh^{-1})=z(h,x)\,y s(x)y^{-1},\; z(h,x)\in Z.$ The central element $z(h,x)$ is common and equals $1$ on the base group. Its $\nu$-value is $\sigma$-fixed. For fixed $(\chi,\psi)$, use extension-twist intertwiners. Substituting in $s$ gives on both sides $\mu_{h,\sigma}(x)=\nu(z(h,x))\,\varepsilon(s(x))^{e(\sigma)}.$ The sign contributions at $y$ and $y^{-1}$ cancel, conjugation by $y$ is absorbed by intertwining. For moved $(\chi,\psi)$, $s(x)\in L$, whereas $y$ may lie in $V\setminus L$. The equalities $\chi^{y\sigma}=\chi$ and $\psi^{y\sigma}=\psi$ give return intertwiners. The $\varepsilon^{e(\sigma)}$ factor is absent, both comparisons are $\mu_{h,\sigma}(x)=\nu(z(h,x)).$ Thus $\mathcal P,\mathcal Q$ share the mixed function, including returns $h\notin H_\psi$. Thus both $\mathcal P,\mathcal Q$ use one action convention and normalize $\mu_{h,\sigma}$ identically.

Take a $p'$-element $h\in H_\psi$ satisfying the Sylow-centralizer condition for $R$ in \cite[Theorem 4.4]{NavarroSpath}. Put $y=s(h)$. Since $s$ realizes the action of $h$ on $U$, the element $y$ centralizes $R$. If $|h|=k$, then $y^k$ is central, with $|y^k|\le2$. Since $p$ is odd, $y$ is a $p'$-element. In the moved case $y\in L$. Apply the necessary trace criterion to $(U,U,\chi)$ and $(L,L,\psi)$, using the block anchor $\beta$. Thus the required residues are $\frac{|U|_{p'}\operatorname{tr}(\mathcal P(h))}{p^{\operatorname{ht}(\chi)}\chi(1)_{p'}},\;\frac{|L|_{p'}\operatorname{tr}(\mathcal Q(h))}{p^{\operatorname{ht}(\psi)}\psi(1)_{p'}}.$ Thus the pullback traces $\chi(y)$ and $\psi(y)$ give the required equality for $\mathcal P,\mathcal Q$.

In the fixed case $y\in V$. Since $\bigl(\lvert Y\rvert/\lvert U\rvert\bigr)=\bigl(\lvert V\rvert/\lvert L\rvert\bigr)=2$ is prime to $p$, the subgroup $R$ satisfies that condition in $Y$. Apply the criterion to $(Y,Y,\widetilde\chi)$ and $(V,V,\widetilde\psi)$, using the core Brauer root $\beta$ for upper block induction. Moreover, extensions $\widetilde\chi,\widetilde\psi$ have the degrees and heights of $\chi,\psi$. Also $|Y|_{p'}=2|U|_{p'}$ and $|V|_{p'}=2|L|_{p'}$. Thus each upper trace is $2$ times its lower counterpart. Since $p$ is odd, cancellation of $2$ gives the lower equality for $\mathcal P,\mathcal Q$ after reduction modulo $p$. Applying the sufficient criterion to $\mathcal P,\mathcal Q$ yields the block relations for $U,L$. Indeed, factor set $\alpha$, central scalar $\nu$, and mixed function $\mu_{h,\sigma}$ form the bridge. The labels give $e(\sigma)$. The core Brauer root $\beta$ gives upper induction for $\Omega_R$. Consequently the central fibres share $L,R$ and section $s$, and assemble by central characters $\nu$. The case $r=0$ uses the $p$-adic support decomposition.
\end{proof}

\section{Blocks with full support}

\begin{lemma}\label{lem:alternating-multidigit-support-degree}
Let $p$ be odd, $n\ge8$ and $p\mid n$, where $n$ has at least two nonzero $p$-adic digits. Now put $t=p^a$, $m=bt$ and $n=s+m$, where $bt$ is its highest nonzero digit term, $1\le b<p$ and $0<s<t$. Let $U=2.\mathfrak A_n$, $Y=2.\mathfrak S_n$, and let $R\in\operatorname{Syl}_p(U)$ have image $P_s\times P_m$. Let $V$ be the inverse image of $\mathfrak S_s\times\mathfrak S_m$ in $Y$, and put $L=V\cap U$. Then
\begin{itemize}
\item[(i)] $N_Y(R)\le V$, $N_U(R)\le L<U$, and $p\nmid\binom ns$. Moreover, $N_Y(R)$ contains an odd element.
\item[(ii)] Let $\lambda$ be a strict partition of $n$ with $\chi_\lambda$ of $p'$-degree, let $\kappa$ be its $t$-bar core, and let $\mu$ have empty $t$-bar core and the same $t$-bar quotient as $\lambda$. Then $|\kappa|=s$, $|\mu|=m$, and $v_p(\chi_\lambda(1))=v_p\binom ns+v_p(\chi_\kappa(1))+v_p(\chi_\mu(1))$. Conversely, core--quotient reconstruction applies to $(\kappa,\mu)$. The degree $\chi_\lambda(1)$ is prime to $p$ precisely when $\chi_\kappa(1)\chi_\mu(1)$ is.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Assume $p$ is odd, $p\mid n$, and the $p$-adic expansion of $n$
has several nonzero digits. Then write
$t=p^a,\; m=bt,\; n=s+m,\;
 1\leq b<p,\;0<s<t,$
where $bt$ is the highest nonzero digit. Take $R\in\operatorname{Syl}_p(U)$ with image $P=P_s\times P_m$ on the
two supports. For $R$, let $V$ be the inverse image of $\mathfrak S_s\times\mathfrak S_m$ in the double cover, and set $L=V\cap U$. Here the $P_s$-orbits have size smaller than $t$, while the
active $P_m$-orbits have size $t$. Thus every element of $N_Y(R)$ preserves both supports. Hence $N_Y(R)\leq V$ and
$N_U(R)\leq L<U$. By Lemma~\ref{lem:alternating-odd-normalizer}, the normalizer $N_Y(R)$ contains an odd element. No $p$-adic carry occurs in
$n=s+m$, so
$p\nmid\binom ns.$
Equivalently, the valuation calculation is
$v_p\binom ns
 =\sum_{j\geq1}\left(
   \left\lfloor\frac{n}{p^j}\right\rfloor
  -\left\lfloor\frac{s}{p^j}\right\rfloor
  -\left\lfloor\frac{m}{p^j}\right\rfloor\right)=0.$
For $j\leq a$, the summand vanishes because $p^j$ divides $m$. For
$j>a$, all three floors vanish because $n<p^{a+1}$. This valuation applies to both $U$-central fibers.

(ii) For a strict partition $\lambda$, let $\kappa$ be its $t$-bar core.
Moreover, let $\mu$ have the same $t$-bar quotient as $\lambda$ and empty
$t$-bar core. The construction for $\lambda$ uses the bar-weight identity
$v_p(\chi_\lambda(1))=
 \sum_{j\geq1}\bigl(\lfloor n/p^j\rfloor-w_{p^j}(\lambda)\bigr).$
If $\chi_\lambda$ has $p'$-degree, the nonnegative summands force
$w_t(\lambda)=b$. Hence $|\kappa|=s$ and $|\mu|=m$. Conversely, a
strict partition of size $s<t$ is a $t$-bar core. Hence reconstruction gives $\lambda$ from the indicated pair $(\kappa,\mu)$. The relative degree calculation for $\lambda$ uses the identity
\refstepcounter{equation}\label{eq:alternating-spin-degree-valuation}$v_p(\chi_\lambda(1))=
 v_p\binom ns+v_p(\chi_\kappa(1))+v_p(\chi_\mu(1)).$
Let $\mathcal B(\tau)$ be the bar-length multiset for $\tau$. In \cite{GramainOlssonBars}, a bar length $h$ is
replaced by $|h+t(x_i-x_j)|$. If $t\nmid h$, then $v_p(h)<a$, so
the replacement has the same $p$-valuation. If $t\mid h$, the
runner description has $i=j$, and $h$ is unchanged. The bar multiset $\mathcal B(\lambda)$ decomposes as in \cite[Theorem 4.1]{GramainOlssonBars}. Core bars for $\kappa$ separate from modified quotient bars for $\mu$. Its replacements $h\mapsto2h$ preserve the valuation because
$p$ is odd. Thus
$v_p\!\left(\prod\mathcal B(\lambda)\right)=
 v_p\!\left(\prod\mathcal B(\kappa)\right)+
 v_p\!\left(\prod\mathcal B(\mu)\right).$
Schur's bar degree formula for $\lambda$ gives the valuation identity. Powers of $2$ in the formula for $\lambda$ and the Young product have zero $p$-valuation. Since
$p\nmid\binom ns$, the global character has $p'$-degree exactly when both $\chi_\kappa,\chi_\mu$ do. Thus the $p$-valuations give the comparison for $\lambda$.
\end{proof}
\begin{lemma}\label{lem:alternating-multidigit-square-class}
Retain $t=p^a$ and Lemma~\ref{lem:alternating-multidigit-support-degree}, including $\lambda,\kappa,\mu$ from part (ii). For $\tau\in\{\lambda,\kappa,\mu\}$, put $d_\tau=|\tau|-\ell(\tau)$, $b_\tau=d_\tau\bmod2$, and $\mathcal D(\tau)=2^{b_\tau}(-1)^{\lceil d_\tau/2\rceil}\prod_{x\in\tau}x$. Set $\mathcal D_{\mathrm{loc}}=\mathcal D(\kappa)\mathcal D(\mu)(-1)^{b_\kappa b_\mu}$ and $\mathcal L=(\prod_{x\in\lambda}x)/((\prod_{x\in\kappa}x)(\prod_{x\in\mu}x))$. Let $c\ge0$ be the integer satisfying $\ell(\lambda)=\ell(\kappa)+\ell(\mu)-2c$. Then
\begin{itemize}
\item[(i)] $\mathcal D(\lambda)/\mathcal D_{\mathrm{loc}}\equiv(-1)^c\mathcal L\pmod{(\mathbb Q^\times)^2}$.
\item[(ii)] $(-1)^c\mathcal L\in(\mathbb Q_p^\times)^2$. Consequently $\mathcal D(\lambda)/\mathcal D_{\mathrm{loc}}\in(\mathbb Q_p^\times)^2$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For a strict partition $\tau$ write
\[
 d_\tau=|\tau|-\ell(\tau),\; b_\tau=d_\tau\bmod2,
 \;
 \mathcal D(\tau)=2^{b_\tau}(-1)^{\lceil d_\tau/2\rceil}
                       \prod_{x\in\tau}x.
\]
For $\lambda$, the global pair is controlled by $\sqrt{\mathcal D(\lambda)}$. The Humphreys-product parameter for $L$ is
$\mathcal D_{\mathrm{loc}}=
 \mathcal D(\kappa)\mathcal D(\mu)(-1)^{b_\kappa b_\mu}.$
The extra sign occurs when $\chi_\kappa,\chi_\mu$ are non-self-associated. For $\lambda$, \cite[Lemma 3.11]{BrunatNathLittlewood} gives $c\geq0$
such that
$\ell(\lambda)=\ell(\kappa)+\ell(\mu)-2c,
 \; d_\lambda=d_\kappa+d_\mu+2c.$
Put $\mathcal L=(\prod_{x\in\lambda}x)/
((\prod_{x\in\kappa}x)(\prod_{x\in\mu}x))$. For $\lambda$, parity gives the square-class equality
$\frac{\mathcal D(\lambda)}{\mathcal D_{\mathrm{loc}}}
 \equiv(-1)^c\mathcal L\pmod{(\mathbb Q^\times)^2}.$
Indeed, the exponent of $2$ after cancellation is
$-2b_\kappa b_\mu$, while the sign exponent is $c$ modulo $2$. The
parity residues satisfy
$b_\lambda-b_\kappa-b_\mu=-2b_\kappa b_\mu,$
and
$\left\lceil\frac{d_\kappa+d_\mu}{2}\right\rceil
 -\left\lceil\frac{d_\kappa}{2}\right\rceil
 -\left\lceil\frac{d_\mu}{2}\right\rceil
 -b_\kappa b_\mu\equiv0\pmod2.$
The term $2c$ in $d_\lambda$ contributes $c$ to the exponent of
$-1$. Moreover, the factor $(-1)^{b_\kappa b_\mu}$ is needed in $\mathcal D_{\mathrm{loc}}$ when both factors have odd $d$.

(ii) For runners with positive charge $c_i$, the black and white
positions $D_i,A_i$ partition $\{0,\ldots,c_i-1\}$. Reflection
$x\mapsto c_i-1-x$ defines the reflected subsets, including
$D_i'=\{c_i-1-x\mid x\in D_i\}.$
Indeed, reflection takes the partition $D_i\sqcup A_i$ to the
corresponding reflected partition. For $x\in D_i$, the two unmatched
parts are
$tx+(t-i),\; t(c_i-1-x)+i,$
whose sum is $tc_i$. Thus they are opposite modulo $t$. Other matched parts on runner $i$ differ by a multiple of $t$, while identical core parts for $\kappa$ cancel. Similarly, a negative charge $c_i$ exchanges the two runners. For $c_i=0$ and for the zero runner $i=0$, matched parts coincide. Let $v=v_p(i)<a$. For a matched pair, remove equal $p$-powers. Its ratio then lies in $1+p\mathbb Z_p$ and is therefore a square in $\mathbb Q_p$. The unmatched pair has valuations $v$, and
\[
 \frac{tx+(t-i)}{p^v}\equiv-\frac{i}{p^v}\pmod p,
 \;
 \frac{t(c_i-1-x)+i}{p^v}\equiv\frac{i}{p^v}\pmod p.
\]
Thus their product, after removing $p^{2v}$, has residue
$-(i/p^v)^2$. Each pair contributes square class $-1$, and inversion preserves that class in $\mathbb Q_p^\times$. The number of pairs is $\sum_i|D_i|=c$, from the length identity. Consequently,
\refstepcounter{equation}\label{eq:alternating-multidigit-square}$(-1)^c\mathcal L\in(\mathbb Q_p^\times)^2,
 \;
 \mathcal D(\lambda)/\mathcal D_{\mathrm{loc}}
                  \in(\mathbb Q_p^\times)^2.$
The comparison for $\lambda$ uses runner pairing and odd $p$.
\end{proof}
\begin{lemma}\label{lem:alternating-multidigit-spin-directions}
Retain $L$ from Lemma~\ref{lem:alternating-multidigit-support-degree} and the $p$-adic square classes of Lemma~\ref{lem:alternating-multidigit-square-class}. For $U$, match spin directions under restriction and $\varepsilon$-twist. They also respect $Y$-conjugation and $\mathcal H_p$. For the chosen corresponding upper extensions $\widetilde\chi,\widetilde\psi$, there is a common exponent $e(\sigma)$ such that $\widetilde\chi^\sigma=\varepsilon^{e(\sigma)}\widetilde\chi$ and $\widetilde\psi^\sigma=\varepsilon^{e(\sigma)}\widetilde\psi$.
\end{lemma}
\begin{proof}
In a finite cyclotomic field, $\mathcal H_p$ induces the decomposition group at a $p$-adic prime. Its action on $p$-power roots is unrestricted. On $p'$-roots it is generated by $p$-powering. Under the local embedding, $\mathcal H_p$ fixes $\mathbb Q_p\cap\mathbb Q^{\mathrm{ab}}$. Moreover, the square-root ratio for $\lambda$ lies in that intersection. Hence every $\sigma\in\mathcal H_p$ changes both quadratic-parameter signs for $\lambda$ together.
If $b_\lambda=0$, the upper characters for $\lambda$ are self-associated. Each restriction to $U$ splits in two, choose a $U$-direction. Equal quadratic signs make it $\mathcal H_p$-equivariant, odd cosets exchange directions for $U$. If $b_\lambda=1$, the upper pair for $\lambda$ has two sign twists and one $U$-restriction. Choose the upper directions for $\lambda$. Their extensions $\widetilde\chi,\widetilde\psi$ have a common comparison exponent, namely
$\widetilde\chi^\sigma=\varepsilon^{e(\sigma)}\widetilde\chi,
 \;\widetilde\psi^\sigma=\varepsilon^{e(\sigma)}\widetilde\psi.$
Moreover, the length identity for $\lambda$ gives the same Clifford type for $U$ on both sides for $\lambda$. Moreover, the core-quotient bijection for $\lambda$ and the valuation identity cover $p'$-degree labels. One choice for $\lambda$ keeps restriction and sign twist for $U$, odd conjugation by $Y$, and $\mathcal H_p$-transport, as required for $U$ by the common-section construction for $R$.
\end{proof}

\begin{lemma}\label{lem:alternating-multidigit-ordinary-support}
For $n=s+m$, core-tower matching respects $\lambda\mapsto\lambda'$. Its $s$- and $m$-supports give the same $N_Y(R)$-character. The fixed ordinary extensions for $Y$ and $J$ are rational, with common twist exponent $0$.
\end{lemma}
\begin{proof}
For ordinary partitions, the $p$-core tower separates at row $a$.
The core $\kappa$ retains the rows below $a$, while the empty-core
remainder $\mu$ retains those from $a$ onward. For a $p'$-degree
label, their sizes are $s$ and $m$. The upper matching is
$\chi_\lambda\leftrightarrow\chi_\kappa\otimes\chi_\mu$. The
normalizers split as
$N_{\mathfrak S_n}(P)=N_{\mathfrak S_s}(P_s)\times
                        N_{\mathfrak S_m}(P_m).$
Moreover, \cite[Sections 3 and 5]{BrunatNathAlternating} sends both sides for $\lambda$ to one $N_{\mathfrak S_n}(P)$-character. It respects $\lambda\mapsto\lambda'$, more precisely,
$\Psi_n(\chi_\lambda)=
 \Psi_s(\chi_\kappa)\otimes\Psi_m(\chi_\mu)
 \;\text{on }N_{\mathfrak S_s}(P_s)\times
                 N_{\mathfrak S_m}(P_m).$
Here the rows below $a$ determine the first factor, rows from $a$ onward determine the second factor for $\mu$. Moreover, the equality for $\lambda$ uses runner labels up to simultaneous $U$-relabelling. The restriction signs for $\sigma$ satisfy
$\epsilon_\lambda(\sigma)=
 \epsilon_{\Psi_s(\kappa)}(\sigma)\epsilon_{\Psi_m(\mu)}(\sigma)
 =\epsilon_\kappa(\sigma)\epsilon_\mu(\sigma).$
Thus the ordinary matching for $U$ uses the same support split for $U$. Its extensions are rational with exponent $0$. Moreover, the two central fibers of $U$ use the same proper group $L$ and normalizer section for $R$. The ordinary extensions for $U$ have twist zero, spin extensions for $U$ have the square-class twist for $\lambda$. Thus the actual pairs for $R$ satisfy the common-section assumptions for $R$. Proposition~\ref{prop:alternating-full-sylow-blocks} gives block relations for $R$ and the trace relations for $R$.
\end{proof}

\begin{proposition}\label{prop:alternating-full-multiple-digits}
Let $p$ be odd, $p\mid n$, and let the $p$-adic expansion of $n$
have several nonzero digits. For $L$ the Young subgroup above,
$N_U(R)\leq L<U$. The core--quotient correspondence for $U$ preserves central characters of $U$ and bijects global and Young $p'$-degree characters. Moreover, it respects $U$-restriction, sign twist, odd $Y$-conjugation and $\mathcal H_p$, corresponding upper extensions for $U$ have the same sign twist under $\mathcal H_p$.
\end{proposition}

\begin{proof}
Lemma~\ref{lem:alternating-multidigit-support-degree} supplies the proper subgroup $L$, the inclusion $N_U(R)\le L$ and the spin degree comparison. For $U$, Lemma~\ref{lem:alternating-multidigit-spin-directions} gives compatible spin $L$-directions and common $\mathcal H_p$-twists. Lemma~\ref{lem:alternating-multidigit-ordinary-support} supplies the ordinary $U$-matching on the $s$- and $m$-supports. Thus both $U$-correspondences preserve central characters, restriction, $\varepsilon$-twist, $Y$-conjugation and $\mathcal H_p$. Finally, Proposition~\ref{prop:alternating-full-sylow-blocks} gives $R$-block and trace relations for these $R$-pairs.
\end{proof}

\begin{proposition}\label{prop:alternating-full-single-digit}
Let $p$ be odd and $n=bp^a\geq8$, with $a\geq1$ and $1\leq b<p$.
Let $R\in\operatorname{Syl}_p(U)$ and $L=N_U(R)$. Moreover, global $U$ labels and local $L$ labels preserve central characters and biject $p'$-degree characters, compatible with $\mathcal H_p$, sign twist and restriction to $U$. Moreover, corresponding upper extensions for $U$ have the same sign twist under $\mathcal H_p$.
\end{proposition}
\begin{lemma}\label{lem:alternating-single-inertia}
Let $p$ be odd, $t=p^a$, $a\ge1$, and $n=bt\ge8$ with $1\le b<p$. Write $U=2.\mathfrak A_n$, $Y=2.\mathfrak S_n$ and $J=N_Y(R)$ for $R\in\operatorname{Syl}_p(U)$. For $J$, let $\alpha$ be the strict local component. Let $I_p\leq\mathcal H_p$ fix all $p'$-roots. For $\tau\in I_p$ with $\tau(\zeta_p)=\zeta_p^u$, the self-associated elementary factors for $J$ have exchange sign $(\frac up)^{a\ell(\alpha)}$. Moreover, $I_p$ has exponent $0$ on the non-self-associated elementary $J$ factors. Here $\sigma$ denotes a Galois element fixing the $p$th roots and acting by $p$-powering on prime-to-$p$ roots in the $n=bt$ construction.
\end{lemma}
\begin{proof}
Use the affine representation $\Phi$ of
$\mathbb F_p\rtimes\mathbb F_p^\times$ on the basis indexed by
$\mathbb F_p^\times$. Here translations are diagonal in $p$th roots, and multiplication in $\mathbb F_p^\times$ is represented by permutation matrices. Thus $\Phi$ is fixed by $\sigma$. The elementary spin model is
$\rho_a=\Lambda_a\otimes\Phi^{\boxtimes a}.$
The associator $J_a$ is diagonal, its entries for $\Phi$ are products of Legendre symbols. Hence $J_a$ is rational,
$J_a^2=1$ and
$J_a\rho_a(x)J_a^{-1}=\varepsilon(x)\rho_a(x)$. For inertia on $\rho_a$, let $I_p\leq\mathcal H_p$ fix all roots of $p'$-order. Let $\tau\in I_p$ satisfy
$\tau(\zeta_p)=\zeta_p^u$, where $u\in\mathbb F_p^\times$. Now, on the
affine basis $\{e_v\mid v\in\mathbb F_p^\times\}$, use
$\Phi(x)e_v=\zeta_p^v e_v,\;
 \Phi(c)e_v=e_{c^{-1}v},\;
 B_u e_v=e_{uv},$
where $x$ is a translation generator and $c$ generates $\mathbb F_p^\times$. Calculation on the basis gives
$B_u\Phi(g)^\tau B_u^{-1}=\Phi(g),\;
 B_uB_v=B_{uv}.$
If $J e_v=(\frac vp)e_v$, then $J$ is rational and
$B_uJ^\tau B_u^{-1}=
 \left(\frac up\right)J.$
For $I_p$, elementary linear factors have $p'$-order values and
are fixed by $I_p$. Thus both kinds of factors for $I_p$ are included.

For the self-associated $\rho_a$, set $B_{a,u}=B_u^{\otimes a}$ and $J_a=J^{\otimes a}$. It follows that
$B_{a,\allowbreak{}u}\rho_a(x)^\tau B_{a,\allowbreak{}u}^{-1}=\rho_a(x),\allowbreak{}
 \;
 B_{a,\allowbreak{}u}J_a^\tau B_{a,\allowbreak{}u}^{-1}
      =\left(\frac up\right)^a J_a.$
For $r$ repetitions, write $(-1)^{e(u)}=(\frac up)$ and use the
homogeneous intertwiner
$C_{a,\allowbreak{}r}(u)=
 \prod_{j=1}^{r}(J_a^{(j)})^{a e(u)(j-1)},\allowbreak{}\;
 B_{a,\allowbreak{}r}(u)=C_{a,\allowbreak{}r}(u)B_{a,\allowbreak{}u}^{\otimes r}.$
The signs cancel at each $\rho_a$ tensor position. For adjacent block exchanges $A_j$, the homogeneous formula gives
$B_{a,\allowbreak{}r}(u)A_j^\tau B_{a,\allowbreak{}r}(u)^{-1}
    =\left(\frac up\right)^{a(r-1)}A_j.$
For the two Clifford types of $\alpha$, \cite[Lemmas 4.4--4.6]{BrunatNathSpinRationality} gives the exchange sign
$\left(\frac up\right)^{a\ell(\alpha)}.$
Non-self-associated elementary factors under $I_p$ add no inertia exponent. Use $B_u$ on each affine factor, also $\tau$ fixes $i$ in the Humphreys product for $U$. Moreover, induction retains the associator
$h\otimes v\mapsto\varepsilon(h)h\otimes Jv$. This gives the inertia comparison for $\alpha$. Moreover, the Frobenius calculation for $\alpha$ is required for the full $\mathcal H_p$ action.
\end{proof}

\begin{lemma}\label{lem:alternating-single-self-frobenius}
Retain $t=p^a$ and the self-associated model $\rho_a$ from Lemma~\ref{lem:alternating-single-inertia}. For $r\ge1$ repetitions and a strict outer label $\alpha\vdash r$, let $d\equiv r-\ell(\alpha)\pmod2$, with $d\in\{0,1\}$, and put $\mathcal D_s=2^d(-1)^{\lceil(rt-\ell(\alpha))/2\rceil}t^{\ell(\alpha)}\prod_j\alpha_j$. Frobenius $\sigma$ acts on the pair with sign $\sigma(\sqrt{\mathcal D_s})/\sqrt{\mathcal D_s}$ for both Clifford types of $J$.
\end{lemma}
\begin{proof}
For the proof, put $h=(p-1)/2$ and $H=hp^{a-1}$. The lifts $x_i$ of the multiplicative coordinate generators satisfy
$x_i^{p-1}=z^{H(H+1)/2},$
where $z$ is central of order $2$. Indeed, the power of $x_i$ is a product of $H$ disjoint transposition lifts, each
squaring to $z$ and anticommuting with the other $H-1$ lifts. The linear spin factor on $U$ is trivial on the $p$-part, has value $-1$ at $z$, and has
order dividing $2(p-1)$. Consequently, with
$C=(-1)^{H(H+1)/2}=(-1)^u$,
$\rho_a(x)^\sigma=C^{\partial x}\rho_a(x).$
The lifted generators, the $p$-part and $z$ determine the quotient equality. For $r$ repetitions, write $J_j$ for
$J_a$ on tensor position $j$ and put $J_E=J_1\cdots J_r$. The
homogeneous model has
$E(x^{(j)})=(J_1\cdots J_{j-1})^{\partial x}\rho_a(x)^{(j)}.$
Thus $J_E^u$ returns the Galois twist for $\rho_a$ operators. The exchange operator is $A_j=J_{a,j}^{\perp}P_jQ_j$,
where $Q_j$ is a rational polynomial in adjacent $J_a$ associators, and $P_j$ exchanges the tensor factors in $E$. Moreover, these rational operators commute with $J_E$. The remaining spin exchange scalar is
$\gamma_t=1$ or $i$ according as $t\equiv1$ or $3\pmod4$. Put
$v=\left(\frac{-1}{p}\right),\;
 g=v^{(t-1)/2}=(-1)^q.$
Then $\gamma_t^\sigma/\gamma_t=g$.

For the strict outer label $\alpha\vdash r$, put
$d=r-\ell(\alpha)\pmod2$ and
$\mathcal D_\alpha=2^d(-1)^{\lceil(r-\ell(\alpha))/2\rceil}
                             \prod_j\alpha_j.$
The strict-partition character difference gives
$s_\alpha=\sigma(\sqrt{\mathcal D_\alpha})/\sqrt{\mathcal D_\alpha}$.
If $d=0$, the total associator is $J_E\otimes J_\alpha$. The
correction $J_\alpha^q$ removes the $\rho_a$ scalar twist and commutes with $J_E\otimes J_\alpha$. Thus the even-subgroup sign is $s_\alpha$. If $d=1$, multiply the base intertwiner by
$J_E^{q+e_\alpha}$, where $(-1)^{e_\alpha}=s_\alpha$. This gives
$g s_\alpha$ on the entire homogeneous group for $\alpha$. The correction includes base generators for $\rho_a$. Moreover, the homogeneous parameter is
$\mathcal D_s=2^d(-1)^{\lceil(rt-\ell(\alpha))/2\rceil}
                              t^{\ell(\alpha)}\prod_j\alpha_j.$
Moreover, its ratio with $\mathcal D_\alpha$ is
$(-1)^{r(t-1)/2}t^{\ell(\alpha)}$. The Gauss sum for $p$ gives sign $g^{r+\ell(\alpha)}=g^d$ on this ratio for $\alpha$. Thus both types have sign
$\sigma(\sqrt{\mathcal D_s})/\sqrt{\mathcal D_s}$. When $r=1$, the elementary model has associator $J_a$.
Since the correction commutes with $J_a$, the even constituents for $L$ are fixed. This agrees with $\mathcal D_s=(-1)^{(t-1)/2}t$, whose
sign under $\sigma$ is $g^2=1$.
\end{proof}

\begin{lemma}\label{lem:alternating-single-nonself-frobenius}
Now retain $t=p^a$ from Lemma~\ref{lem:alternating-single-inertia}. Let $\rho$ be non-self-associated and occur $r\ge1$ times, with outer partition $\mu\vdash r$. Put $\mathcal D_o=2^{r\bmod2}(-1)^{\lceil rt/2\rceil}$. Moreover, its Frobenius comparison has sign $\sigma(\sqrt{\mathcal D_o})/\sqrt{\mathcal D_o}$. Moreover, the sign for $\rho$ is independent of $\mu$.
\end{lemma}
\begin{proof}
For a non-self-associated representation $\rho$,
repeated $r$ times with outer partition $\mu\vdash r$, put
$u=\left(\frac2p\right),\; v=\left(\frac{-1}p\right),
 \; g=v^{(t-1)/2},\; C=uvg.$
The Frobenius identity for $\rho$ is $\rho(x)^\sigma=C^{\partial x}\rho(x)$, including higher-dimensional elementary factors for $J$. The homogeneous generators are
$E(x^{(j)})=\rho(x)^{(j)}\otimes F_{r-j+1}^{\partial x},\allowbreak{} 
 E(t_j)=P_j\otimes\gamma_tD_j\otimes S^\mu(s_j),\allowbreak{} 
 D_j=(-1)^{r-j-1}i(F_{r-j}+F_{r-j+1})/\sqrt2,\allowbreak{}$
where $F_i^2=1$, $F_iF_j=-F_jF_i$ and Specht matrices for $\mu$ are rational. Since $\sigma(\gamma_t i/\sqrt2)/(\gamma_t i/\sqrt2)=C$,
use an intertwiner satisfying
$B F_i^\sigma B^{-1}=CwF_i\;(w\in\{\pm1\})$
The intertwiner $B$ compares the homogeneous representation for $\rho$ with its parity twist by $w$. The two factors $C$ cancel on base generators of $J$, and the exchange generators for $J$ have the same cancellation. If $r=2k$, the even Clifford algebra for $r$ is a full matrix algebra. Choose $w=1$.
The associator $J=i^kF_r\cdots F_1$ then satisfies
$BJ^\sigma B^{-1}=v^kJ$. Thus the even-subgroup sign is $v^k$.
If $r=2k+1$, the volume element $\Omega=F_r\cdots F_1$ is scalar,
with $\Omega^2=(-1)^k$ and $\Omega^\sigma=v^k\Omega$. Equality of
the volume scalars requires $Cw=v^k$, giving $w=Cv^k$ on the upper associated pair for $\rho$. Both cases give
$\mathcal D_o=2^{r\bmod2}(-1)^{\lceil rt/2\rceil},
 \; s_o(\sigma)=\sigma(\sqrt{\mathcal D_o})/\sqrt{\mathcal D_o}.$
Moreover, the partition $\mu$ uses its rational Specht factor for $J$, so the sign is independent of $\mu$. The odd case includes $r=1$,
where the volume-element condition for $J$ is the elementary comparison.
\end{proof}

\begin{lemma}\label{lem:alternating-single-local-product}
Retain $t=p^a$ and $\sigma$ from Lemma~\ref{lem:alternating-single-inertia}. For a local label $(\alpha\mid \mu_1,\ldots,\mu_e)$, where $e=(t-1)/2$ and $|\alpha|+\sum_i|\mu_i|=b$, put $\ell=\ell(\alpha)$, $\delta\equiv b-\ell\pmod2$ with $\delta\in\{0,1\}$, and $\mathcal D=2^\delta(-1)^{\lceil(bt-\ell)/2\rceil}t^\ell\prod_j\alpha_j$. The Humphreys product preserves $J$-associated type under Clifford induction. Its $J$-sign is $\sigma(\sqrt{\mathcal D})/\sqrt{\mathcal D}$.
\end{lemma}
\begin{proof}
For homogeneous factors of types $d_i\in\{0,1\}$ with signs
$s_i(\sigma)$, the character-difference formulas give
$s(\sigma)=\prod_i s_i(\sigma)
       \left(\frac{\sigma(i)}i\right)^{\sum_{i<j}d_id_j}.$
For self-associated factors $\rho_1,\rho_2$ with signs $s_1,s_2$, or factors of distinct types $d_1,d_2$, the formula gives $s_1s_2$. If $\rho_1,\rho_2$ are both non-self-associated, their $J$-product contains $2i$ times the odd-component product for $J$, giving the extra $\sigma(i)/i$. Iteration gives total type $\sum_i d_i\pmod2$. The sign for $J$ is unchanged by reordering in $J$. These formulas follow from \cite[Section 5]{BrunatNathLittlewood}. Put $r_0=|\alpha|$ and
$r_i=|\mu_i|$. Then the product has square class
$(-1)^{\sum_{i<j}d_id_j}\prod_i\mathcal D_i.$
For the parity calculation, put
$e_0=r_0t-\ell,\; e_i=r_it\;(i\geq1),\;
 k=\sum_i d_i.$
Then $e_i\equiv d_i\pmod2$ and
$\sum_i e_i=bt-\ell$. Writing $e_i=2q_i+d_i$ gives
\[
 \sum_i\left\lceil\frac{e_i}{2}\right\rceil
  -\left\lceil\frac{\sum_i e_i}{2}\right\rceil
 =\left\lfloor\frac{k}{2}\right\rfloor
 \equiv \frac{k(k-1)}2
 =\sum_{i<j}d_id_j\pmod2.
\]
The exponent of $2$ in the product differs from
$\delta\equiv k\pmod2$ by an even integer. The $k$-congruence cancels the Humphreys sign for $J$, giving the square class $\mathcal D$ in
$\mathbb Q^\times/(\mathbb Q^\times)^2$. In particular, the $2i$ contribution occurs when both types $d_i$ are odd. The sign for $\mathcal D$ applies to Young inertia in $J$. Moreover, Frobenius preserves each $J$ elementary class, multiplicity and inertia in $J$. Clifford induction for $J$ preserves irreducibility and associated type for $J$ \cite[Lemma 3.17]{BrunatNathSpinRationality}. For self-associated factors the $J$-operators are
$\widetilde J(h\otimes v)=\varepsilon(h)h\otimes Jv,
 \; \widetilde B(h\otimes v)=h\otimes Bv.$
They respect the induction relations for $J$. If
$BJ^\sigma B^{-1}=sJ$, then
$\widetilde B\widetilde J^\sigma\widetilde B^{-1}=s\widetilde J$.
For non-self-associated factors of $J$, induction commutes with $\mathcal H_p$ and sign twist, keeping the associated $J$-characters distinct, induction preserves sign for $J$ in both cases, giving $\mathcal D$. Empty factors and $r_i=1$ use the standard conventions for $J$. Moreover, the global comparison for $U$ and block-triple assembly for $R$ use the formula and identities for $J$.
\end{proof}

\begin{lemma}\label{lem:alternating-single-global-labels}
Retain $n=bt$ from Lemma~\ref{lem:alternating-single-inertia}. A strict partition $\lambda$ of $n$ labels a spin character of $p'$-degree precisely when its $t$-bar core is empty and its $t$-bar quotient has total size $b$. Moreover, the $t$-quotient has strict component $\alpha$ and $e=(t-1)/2$ ordinary components $\mu_i$. These tuples give matching $Y$- and $J$-classes, preserving type. The parts of $\alpha$ are the parts of $\lambda$ divisible by $t$, divided by $t$.
\end{lemma}
\begin{proof}
Keep $n=bt$, where $t=p^a$, $a\geq1$ and $1\leq b<p$. Let
$R\in\operatorname{Syl}_p(U)$, $J=N_Y(R)$ and
$L=J\cap U=N_U(R)$. For $J$, use the spin classes in \cite[Section 5, equations (36)--(37)]{BrunatNathSpinRationality}. Their $J$ labels have size $b$ at level $a$ of the
$p$-bar core tower for size $n$, other rows vanish. Moreover, row $a$ is
$(\alpha\mid \mu_1,\ldots,\mu_e)$, where $e=(t-1)/2$, and put
$\ell=\ell(\alpha)$. By \cite[Lemma 5.1]{BrunatNathSpinRationality}, the associated type for $\alpha$ is preserved. Use its ordering on $J$ throughout.
In \cite[Section 2.5]{GramainIsaacsNavarro} and \cite[Section 2]{GramainOlssonBars}, the strict component $\alpha$
comes from the zero runner for $\lambda$. Its parts are parts of $\lambda$ divisible by $t$, divided by $t$. If the spin
character labelled by $\lambda$ has $p'$-degree, the core-tower criterion for $\lambda$ in \cite[Proposition 2.7]{GramainIsaacsNavarro} puts size $b$ in row $a$ and zero in other rows of $\lambda$. The components of the $t$-bar quotient have no further nonempty $p$-quotient. Otherwise a later row for $\lambda$ is nonempty. Their total size is $b$,
and the bar-core size formula
$|\lambda|=|\kappa_t(\lambda)|
       +t\left(|\alpha|+\sum_{i=1}^{e}|\mu_i|\right)$
forces $\kappa_t(\lambda)=\varnothing$. Conversely, suppose the $t$-bar core of $\lambda$ is empty, with quotient size $b$.
Every component has size below $p$ and is already a $p$-core or
$p$-bar core, later quotient rows for $\lambda$ are empty. For earlier rows of $\lambda$, use \cite[Theorem 2.1]{GramainOlssonBars}. Its doubled partition has empty $t$-core. Indeed, a beta-set for $\lambda$ doubled with bead number divisible by $t$ has equal bead counts on the $t$ runners. Grouping the runners modulo $p$, and repeating within each class for $t$, gives empty rows below level $a$.
The correspondence for $\lambda$ returns zero and paired runners of $\lambda$ to the tower for $\lambda$. Thus row $a$ has total size $b$ and others vanish. The criterion for $\lambda$ gives a $p'$-degree spin character.
Moreover, the $t$-bar quotient has strict component $\alpha$ and
$e=(t-1)/2$ ordinary components $\mu_i$, opposite runners for $\mu_i$ are transposes. Core and quotient reconstruct $\lambda$ uniquely. Thus its tuples give all $p'$-degree associated classes for $Y$, before choosing directions for $U$ and comparing local Frobenius actions for $L$. The argument includes $a=1$, without intermediate runner groupings.
\end{proof}

\begin{lemma}\label{lem:alternating-single-global-square}
Retain $n=bt$ from Lemma~\ref{lem:alternating-single-local-product} and the $\lambda$-labels of Lemma~\ref{lem:alternating-single-global-labels}. For $\lambda$ labeling a $p'$-degree spin character, put $\mathcal D_\lambda=2^\delta(-1)^{\lceil(bt-\ell(\lambda))/2\rceil}\prod_{x\in\lambda}x$, where $\delta\equiv b-\ell(\alpha)\pmod2$ and $\delta\in\{0,1\}$. Then $\mathcal D_\lambda\equiv\mathcal D\pmod{(\mathbb Q_p^\times)^2}$ for the local parameter $\mathcal D$ of Lemma~\ref{lem:alternating-single-local-product}.
\end{lemma}
\begin{proof}
For each nonzero residue $i$ modulo
$t$, the numbers of parts of $\lambda$ congruent to $i$ and $-i$
are equal. Indeed, removing a $t$-bar decreases a part by $t$,
deletes a part equal to $t$, or deletes a pair with sum $t$. Each operation on $\lambda$ preserves the difference of counts for $i$. The empty core has difference $0$. Now pair opposite residues. If $x\equiv i$, $y\equiv-i\pmod t$ and $c=v_p(i)<a$, then
$v_p(x)=v_p(y)=c,\; x/p^c\equiv-y/p^c\pmod p.$
Thus $-xy/p^{2c}$ is a $p$-adic unit with square residue. Since
$p$ is odd, it is square in $\mathbb Q_p$, giving
$xy\in-(\mathbb Q_p^\times)^2$. Let $q$ count these pairs, remaining parts are $t\alpha_1,\ldots,t\alpha_\ell$.
Consequently,
$\ell(\lambda)=\ell+2q,\;
 \prod_{x\in\lambda}x\equiv(-1)^q t^\ell\prod_j\alpha_j
       \pmod{(\mathbb Q_p^\times)^2}.$
The global Schur difference parameter $\mathcal D_\lambda$ is
\[
 \mathcal D_\lambda
 =2^\delta(-1)^{\lceil(bt-\ell(\lambda))/2\rceil}
                    \prod_{x\in\lambda}x,
 \; \delta\equiv b-\ell\pmod2,\;\delta\in\{0,1\}.
\]
Substituting $\ell(\lambda)=\ell+2q$ decreases the exponent of
$-1$ by $q$ and cancels the $\lambda$ paired-part sign. Hence
\refstepcounter{equation}\label{eq:single-digit-global-local-square}$\mathcal D_\lambda\equiv
 2^\delta(-1)^{\lceil(bt-\ell)/2\rceil}t^\ell\prod_j\alpha_j
 =\mathcal D\pmod{(\mathbb Q_p^\times)^2},$
where $\mathcal D$ is the local parameter. For $\lambda$ use the zero runner and size $b$. No separate nonzero-runner identification for $\lambda$ is needed with reordered factors of $J$.
\end{proof}

\begin{lemma}\label{lem:alternating-single-galois-comparison}
Now retain $t=p^a$ from Lemmas~\ref{lem:alternating-single-inertia}, \ref{lem:alternating-single-local-product} and~\ref{lem:alternating-single-global-square}. Put $h=\lceil(bt-\ell)/2\rceil$, $p^*=(-1)^{(p-1)/2}p$ and $A=2^\delta(-1)^{h+(p-1)a\ell/2}\prod_{j=1}^{\ell}\alpha_j$. For $\sigma\in\mathcal H_p$ with $\sigma(\zeta_p)=\zeta_p^u$ and $p^k$-power action on prime-to-$p$ roots, the associated classes for $Y$ and $J$ have the same exchange sign $(\frac up)^{a\ell}(\frac Ap)^k$. A choice of $L$-directions respects $\mathcal H_p$, restriction, sign twist and odd $J$-conjugation.
\end{lemma}
\begin{proof}
Fix the compatible $p$-adic embedding of the cyclotomic field $K$. Moreover, its inertia subgroup $G(p)$ and the Frobenius lift $\sigma_p$
belong to its decomposition group. Here $\sigma_p$ fixes the
$p$-power roots and acts by $p$-powering on prime-to-$p$ roots.
Hence $G(p)$ and $\sigma_p$ fix square roots in $\mathbb Q_p$. The square-class comparison for $\lambda$, Schur's difference formula for $\lambda$ and local calculations for $J$ give the same sign for $\sigma_p$
on corresponding associated classes of $J$. For both actions, define $h,p^*,A$ by
\[
 h=\left\lceil\frac{bt-\ell}{2}\right\rceil,\;
 p^*=(-1)^{(p-1)/2}p,\;
 A=2^\delta(-1)^{h+\frac{p-1}{2}a\ell}
       \prod_{j=1}^{\ell}\alpha_j.
\]
The empty product is $1$. Each part of $\alpha$ is at most $b<p$,
so $A$ is a $p$-adic unit. The common parameter is
$\mathcal D=(p^*)^{a\ell}A.$
For $\sigma\in\mathcal H_p$, write
$\sigma(\zeta_p)=\zeta_p^u$ and let $\sigma$ act on prime-to-$p$ roots by the $p^k$-power map. The exchange sign for $\sigma$ is
\refstepcounter{equation}\label{eq:alternating-single-digit-full-galois}$\mathcal E(\sigma,\alpha)
   =\left(\frac up\right)^{a\ell}
      \left(\frac Ap\right)^k.$
The quadratic Gauss sum for $p$ gives
$\sigma(\sqrt{p^*})/\sqrt{p^*}=(\frac up)$. Since $A$ is a
$p$-adic unit, adjoining $\sqrt A$ gives an unramified extension of $\mathbb Q_p$ of degree at most $2$. Inertia fixes $\sqrt A$, while Frobenius acts by $(\frac Ap)$. Their product is the sign for $\sigma$. It is independent of representatives of $u$ and $k$, because it is the action on $\mathcal D$. Globally, the $t$-zero runner gives the same $\mathbb Q_p$-class. Locally, inertia matrices for $J$ give the first factor in $\mathcal E$. Moreover, the Frobenius calculation for $J$ and the product give the second $\mathcal E$ factor. Neither depends on ordering of $\mu_i$. Moreover, both actions for $J$ use the same elementary representatives for $J$ and their matrix normalizations for $J$.

The inertia comparison for $\tau_p$ is the labelwise statement of \cite[Lemma 5.2]{BrunatNathSpinRationality} for $J$. The finite image of $\mathcal H_p$ is generated by inertia and $\sigma_p$. Both comparisons for $J$ use one correspondence of $J$-associated classes. For non-self-associated $J$-characters, pair upper characters for $J$ with sign twist. Restrictions to $L$ give irreducible characters. For self-associated $J$-characters, choose one $L$-direction, odd conjugation gives another in $L$. Both Galois generators permute paired $L$-constituents equally. The choice works for $\sigma\in\mathcal H_p$. Moreover, odd $J$-conjugation exchanges split branches for $L$ and fixes the unsplit restriction for $L$. Finally, the correspondence for $J$ uses elementary models and induction for $J$.
\end{proof}

\begin{lemma}\label{lem:alternating-single-ordinary-fiber}
Retain $n=bt$ from Lemma~\ref{lem:alternating-single-inertia}, and put $L=N_U(R)$. On the trivial central fiber of $U$, the matching at $L$ respects $\mathcal H_p$, restriction, sign twist and $J$-conjugation. For an invariant pair at $J$, its extensions are $\mathcal H_p$-fixed with common twist exponent $0$. A moved $J$-pair uses base inertia groups $U$ and $L$.
\end{lemma}
\begin{proof}
For $U$, the trivial central fiber passes to $\mathfrak S_n$ and $\mathfrak A_n$. The core-tower map of \cite[Section 5]{BrunatNathAlternating} pairs $Y$-characters $\chi_\lambda$ with $J$-characters $\psi_\lambda$. Moreover, its $\varepsilon$-twist compatibility is $\chi_{\lambda'}=\varepsilon\chi_\lambda\longleftrightarrow\varepsilon\psi_\lambda$, with the local $J$-labels from \cite[Lemma 3.4]{BrunatNathAlternating}. If $\lambda\ne\lambda'$, the upper characters share one irreducible $\mathfrak A_n$-restriction. Their local $J$-partners share one irreducible $L$-restriction. Thus these pairs define one $L$-restriction map. If $\lambda=\lambda'$, the restrictions to $U$ and $L$ both split. The $\lambda$-sign comparison permits one $L$-direction, $J$-conjugation determines the other $L$-direction. This choice is $\mathcal H_p$-equivariant. Consequently, the two fibers of $U$ share restriction and $J$-conjugation conventions.
The image of $R$ is Sylow in the quotients of $Y$ and $U$. The kernel has order $2$, and $p$ is odd. Thus the $Y$- and $U$-normalizers lift to $J$ and $L$, and both central fibers use $L$. By \cite[Proposition 2.3]{BrunatNathAlternating}, the relevant global and local $J$-characters are $\mathcal H_p$-fixed. For a $J$-invariant pair, its $\mathcal H_p$-fixed extensions have exponent $e(\sigma)=0$. For a moved $J$-pair, the inertia groups are $U$ and $L$. The selected $L$-directions supply the matching at $R$.
\end{proof}

\begin{proof}
For Proposition~\ref{prop:alternating-full-single-digit}, Lemma~\ref{lem:alternating-single-global-labels} matches $Y$ spin labels with local labels at $L$, preserving associated type. For $J$, Lemmas~\ref{lem:alternating-single-inertia}--\ref{lem:alternating-single-local-product} give $I_p$-inertia and Frobenius comparisons on $J$. Lemma~\ref{lem:alternating-single-global-square} identifies square classes over $\mathbb Q_p$. Hence Lemma~\ref{lem:alternating-single-galois-comparison} chooses $L$-directions compatible with $\mathcal H_p$, restriction, sign twist and $J$-conjugation. On the other $U$-fiber, Lemma~\ref{lem:alternating-single-ordinary-fiber} uses $L=N_U(R)$. Both fibers preserve central characters of $U$, and their paired $Y$- and $J$-extensions have the same $\mathcal H_p$ sign twist.
\end{proof}

\section{Blocks of full defect}
\begin{proposition}\label{prop:alternating-full-sylow-blocks}
Let $U=2.\mathfrak A_n$, with $n\geq8$, and let $p$ be an odd prime dividing $n$. Choose $R\in\operatorname{Syl}_p(U)$ and $L$ as in the preceding constructions for $R$. Then
\begin{itemize}
\item[(i)] Each $\nu\in\Irr(Z(U))$ labels one full-defect block of $U$ and its corresponding block of $L$.
\item[(ii)] For a matched pair $(\chi,\psi)$, the representations $\mathcal P,\mathcal Q$ satisfy the trace criterion for $U,L$ on every intermediate block.
\end{itemize}
\end{proposition}

\begin{lemma}\label{lem:alternating-full-single-digit-blocks}
Let $U=2.\mathfrak A_n$, where $p$ is odd, $n=bp^a\geq8$, $a\geq1$ and $1\leq b<p$. Let $R\in\operatorname{Syl}_p(U)$ and $L=N_U(R)$. Then
\begin{itemize}
\item[(i)] Each $\nu\in\Irr(Z(U))$ labels exactly one defect-$R$ block of $U$.
\item[(ii)] Since $|Z(U)|$ is prime to $p$, its Brauer correspondent in $L$ has the same central character $\nu$, and the matching for $n=bp^a$ pairs their height-zero sets in $U,L$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $n=bp^a$, take $L=N_U(R)$. The ordinary and spin defect groups $D$ are Sylow on $pw$ letters, where $w$ is the weight. For $n-pw>0$, this core size is divisible by $p$ and hence at least $p$. Then $v_p((pw)!)\leq v_p((n-p)!)<v_p(n!),$ so the block cannot have defect $R$. Thus defect $R$ forces $\kappa=\varnothing$, for the ordinary or bar core $\kappa$. The ordinary empty-core block $B$ is unique. It covers one $U/Z(U)$-block of positive defect. For spin $p$-blocks use \cite[Theorem 4.5]{KleshchevLiveseyDVR}. Under this classification, $U$ has one defect-$R$ block for each $\nu\in\Irr(Z(U))$.

(ii) Brauer's theorem pairs these with $N_U(R)$-blocks of defect $R$. The Brauer map preserves $Z(U)$-idempotents because $|Z(U)|$ is prime to $p$. Hence corresponding blocks of $N_U(R)$ lie in the same $Z(U)$-fibres, and every defect-$R$ local block arises. For $\theta\in\Irr(F)$ and finite $F$, the height formula is $v_p(\theta(1))=v_p(|F|)-v_p(|D_\theta|)+\operatorname{ht}(\theta).$ Thus $p\nmid\theta(1)$ is equivalent to full defect $D_\theta$ and height $\operatorname{ht}(\theta)=0$. The $p'$-degree bijection for $U,L$ preserves $\nu$ and matches $U,L$ blocks and height-zero sets at $R$. Below, the $\nu$-block for the several-digit subgroup $L$ is also identified.
\end{proof}

\begin{lemma}\label{lem:alternating-full-centralizer-blocks}
Now let $U=2.\mathfrak A_n$, $Y=2.\mathfrak S_n$, $n\geq8$ and $p$ be odd with $p\mid n$. Let $R\in\operatorname{Syl}_p(U)$ and $N_U(R)\leq L\leq U$. Then
\begin{itemize}
\item[(i)] $C_Y(R)=Z(U)\times Z(R)\leq U$, with the same equality modulo each $W\leq Z(U)$.
\item[(ii)] Each $\nu\in\Irr(Z(U))$ lies under at most one defect-$R$ block of each of $U,L$.
\item[(iii)] Moreover, these $U,L$ blocks exist, with common correspondent $\beta$ in $N_U(R)$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $P_0$ be the image of $R$ in $\mathfrak S_n$. The $p$-adic orbit factors of $P_0$ are independent. Consequently, a permutation centralizing $P_0$ preserves every orbit $\Delta$. Otherwise, an element of $P_0$ acts nontrivially on $\Delta$ and trivially on another orbit $\Delta'$, contradicting commutation. Each orbit factor of $P_0$ is a transitive $p$-group, with semiregular permutation centralizer $C$ of $p$-power order. Thus $C_{\mathfrak S_n}(P_0)$ is a $p$-group. Its product with $P_0$ is a $p$-group since $P_0$ commutes with $C_{\mathfrak S_n}(P_0)$. Sylow maximality gives $C_{\mathfrak S_n}(P_0)\leq P_0$, and hence $C_{\mathfrak S_n}(P_0)=Z(P_0).$ For a lift centralizing $P_0$, commutators with $R$ give a homomorphism $R\to C_2$, trivial because $|R|$ is odd. Therefore lifting gives \refstepcounter{equation}\label{eq:alternating-full-centralizer}$C_Y(R)=Z(U)\times Z(R)\leq U.$ The same equality holds modulo $W\leq Z(U)$. A commutator trivial modulo $W$ is trivial by coprimality.

(ii) Fix $\nu\in\Irr(Z(U))$, and a sufficiently large splitting field $k$ of characteristic $p$. Since $p$ is odd, the idempotent $e_\nu$ is defined in $kZ(U)$. For $F=U$ or $F=L$, the centralizer calculation gives $C_F(R)=Z(U)\times Z(R)$ and $kC_F(R)e_\nu\cong kZ(R)$. The algebra $kZ(R)$ is local. If a block $B$ of $F$ has defect group $R$ and lies above $\nu$, its Brauer image $\operatorname{Br}_R(e_B)$ is a nonzero idempotent in $kZ(R)$. Distinct full-defect blocks give orthogonal $kZ(R)$-idempotents, so at most one $B$ lies above $\nu$.

(iii) For existence, put $N=N_U(R)=N_L(R)$. Since $R$ is a normal Sylow $p$-subgroup of $N$, every block of $N$ has defect $R$. The nonzero idempotent $e_\nu$ contains a block $\beta$ of $N$ above $\nu$. By Brauer's first main theorem, $\beta$ induces blocks $\beta^U$ and $\beta^L$ of defect $R$, both above $\nu$. The blocks $\beta^U,\beta^L$ are unique in the $\nu$-fibres of $U,L$. Thus their common Brauer correspondent is $\beta$, and the $\nu$-matching is blockwise for $L$ in each case.
\end{proof}

\begin{lemma}\label{lem:alternating-full-mixed-section}
In Proposition~\ref{prop:alternating-full-sylow-blocks}, fix $(\chi,\psi)$, section $s$ and its upper extensions. Moreover, the $\mathcal P,\mathcal Q$ models retain actual returns.
\begin{itemize}
\item[(i)] Their $s$ factor and centralizer scalars coincide.
\item[(ii)] $\mathcal P,\mathcal Q$ have the same mixed stabilizers of $(\chi,\psi)$. If $(\chi,\psi)$ is fixed or moved, their $s$ comparison functions agree.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $\chi,\psi$ be matched, with common kernel $W=Z(U)\cap\ker\chi=Z(U)\cap\ker\psi.$ Retain names modulo $W$ and central character $\nu$. As in the construction for $(U,L)$, put $\mathcal A=\Gamma_{\chi^{\mathcal H_p}},\;\mathcal T=\Gamma_\chi,\;G=U\rtimes\mathcal A,\;H=L\rtimes\mathcal A.$ Use the same section $\mathcal A\xrightarrow{t} N_Y(R)$ and put $s(u,a)=ut(a)$. For fixed $(\chi,\psi)$, take upper extensions. For moved $(\chi,\psi)$, use base representations. These give $\mathcal P,\mathcal Q$ on $G_\chi,H_\psi$. Their common factor set is $\alpha(x,y)=\nu\bigl(s(x)s(y)s(xy)^{-1}\bigr).$ For $c\in C_G(U)$, the image $s(c)$ lies in $Z(U)$. Both representations have scalar $\nu(s(c))$.

(ii) Label calculations give the common exponent $e(\sigma)$ for upper pairs. For multiple $p$-adic digits of $n$, use the square class in \eqref{eq:alternating-multidigit-square}. For $n=bp^a$, use the sign in \eqref{eq:alternating-single-digit-full-galois}. For $\nu=1$, the upper extensions are $\mathcal H_p$-fixed and $e(\sigma)=0$. For moved $(\chi,\psi)$, the label comparisons give matching $\mathcal H_p$ and odd-conjugation permutations on $(\chi,\psi)$. Their mixed stabilizers agree. For fixed $(\chi,\psi)$, the section $s$ gives the common comparison $\mu_{h,\sigma}(x)=\nu(z(h,x))\varepsilon(s(x))^{e(\sigma)}$. For moved $(\chi,\psi)$, both comparisons equal $\mu_{h,\sigma}(x)=\nu(z(h,x))$. Here $z(h,x)$ is defined by $s(hxh^{-1})=z(h,x)s(h)s(x)s(h)^{-1}$. In particular, $h\notin H_\psi$ may occur. The block calculation uses $\mathcal P,\mathcal Q$.
\end{proof}

\begin{lemma}\label{lem:alternating-full-trace-bridge}
In Proposition~\ref{prop:alternating-full-sylow-blocks}, take $(\chi,\psi)$ and $\mathcal P,\mathcal Q$ as in Lemma~\ref{lem:alternating-full-mixed-section}. For $(\chi,\psi)$, the following hold.
\begin{itemize}
\item[(i)] Modulo $p$, the normalized traces agree for the $R$ tests of \cite[Theorem 4.4]{NavarroSpath}. Moreover, the $U,L$ intermediate-block relations hold.
\item[(ii)] $C_{G_\chi}(R)\leq H_\psi$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Take a $p'$-element $h\in H_\psi$ with
$R\in\operatorname{Syl}_p(C_U(h))$, as in
\cite[Theorem 4.4]{NavarroSpath}. Its section image $y=s(h)$ has the
same action on $U$ and so centralizes $R$. If $h$ has order $k$,
then $y^k$ lies in the remaining center $Z(U)$, of order at most two. Thus
$y$ is a $p'$-element. The displayed centralizer identity puts
$y\in Z(U)Z(R)$. Its component in the $p$-group $Z(R)$ is trivial.
Therefore
$\operatorname{tr}\mathcal P(h)=\nu(y)\chi(1),\;
 \operatorname{tr}\mathcal Q(h)=\nu(y)\psi(1).$
The characters $\chi,\psi$ have $p'$-degree and height zero for $U,L$. Hence their traces reduce to
$|U|_{p'}\nu(y),\; |L|_{p'}\nu(y).$
Both groups have Sylow subgroup $R$ and the same normalizer
$N_U(R)$, because $N_U(R)\leq L$. The Sylow numbers for $U$ and $L$ give
\[
 \bigl(\lvert U\rvert/\lvert N_U(R)\rvert\bigr)\equiv\bigl(\lvert L\rvert/\lvert N_U(R)\rvert\bigr)\equiv1\pmod p,
 \; \bigl(\lvert U\rvert/\lvert L\rvert\bigr)\equiv1\pmod p.
\]
The index $\bigl(\lvert U\rvert/\lvert L\rvert\bigr)$ is prime to $p$, so
$|U|_{p'}=\bigl(\lvert U\rvert/\lvert L\rvert\bigr)|L|_{p'}$. Thus the normalized traces of $\mathcal P,\mathcal Q$ agree modulo $p$. For each such $h$, Theorem 4.4 gives the block relations for $(\chi,\psi)$. For full-support $R$, upper-block comparison is unnecessary.

(ii) For $C_{G_\chi}(R)\leq H_\psi$ as in \cite[Lemma 1.5]{ChenReduction}, take
$g=(u,a)\in C_{G_\chi}(R)$. The centralizer identity gives
$s(g)\in Z(U)Z(R)\leq U$. Hence
$t(a)\in U\cap N_Y(R)=N_U(R)\leq L$, and then $u\in L$. Equivariance gives $\chi,\psi$ the same ordinary stabilizer, so $g\in H_\psi$. Thus $C_{G_\chi}(R)\leq H_\psi$.
\end{proof}

\begin{proof}
(i) For Proposition~\ref{prop:alternating-full-sylow-blocks}, use $L$ in the several-digit construction and $L=N_U(R)$ in the single-digit construction. Here $p$ is odd, $n\geq8$, $p\mid n$, and $R\in\operatorname{Syl}_p(U)$ has no fixed letters in $\mathfrak S_n$. Thus the chosen subgroup $L$ satisfies $N_U(R)\leq L<U,\; L\text{ stable under }\Gamma=\Aut(U)_R.$ Moreover, the $Z(U)$ character is the same on $U,L$. The full-defect blocks of $U$ and $L$ are identified. The trace uses $(\mathcal P,\mathcal Q)$ throughout. For $n=bp^a$, Lemma~\ref{lem:alternating-full-single-digit-blocks} gives the block assertion for $U,L$. For both choices of $L$, Lemma~\ref{lem:alternating-full-centralizer-blocks} gives the $U,L$ block pairing.

(ii) For $\mathcal P,\mathcal Q$, Lemma~\ref{lem:alternating-full-mixed-section} gives the mixed comparison for $(\chi,\psi)$. By Lemma~\ref{lem:alternating-full-trace-bridge}, $U,L$ have the trace relation at $R$. Ordinary and spin labels give $(\chi,\psi)$ with upper restrictions. Their section $s$ gives factors and central scalars for $\mathcal P,\mathcal Q$, their mixed comparisons use $s$. Consequently, the traces of $\mathcal P,\mathcal Q$ yield intermediate-block relations for $(\chi,\psi)$. For $n=bp^a$, use the two-fibre classification for $U,L$. For several digits of $n$, use the Young-block identification for $L$. Both $L$ cases use the centralizer argument for $R$. The $L$ spin models retain common labels and $\mathcal H_p$ extension-twist relations.
\end{proof}

\section{Alternating groups of small degree}

For odd $p$, use the universal covers $U=2.\mathfrak A_5$, $6.\mathfrak A_6$ and $6.\mathfrak A_7$. For each $U$, the matching $\Omega$ preserves central characters in $\Irr(Z(U))$ and the corresponding Brauer blocks. For $p$-blocks $B$ with defect $D$, their Brauer correspondents lie in $N_U(D)$. For $U$, the associated representations for $\Omega$ have common ordinary factors and mixed $\mathcal H_p$ comparisons. Moreover, for $C\le Z(U)$, characters of $U/C$ arise from $U$-characters whose kernels contain $C$. In particular, a central character $\nu\in\Irr(Z(U))$ descends to $Z(U)/C$ exactly when $C\le\ker\nu$.

\begin{proposition}\label{prop:alternating-small-a5-odd}
Let $U=2.\mathfrak A_5$, $p=3$ and $R\in\operatorname{Syl}_3(U)$.
The normalizer $L=N_U(R)$ is proper. Moreover, the matching $\Omega$ below preserves the characters of $Z(U)$ and Brauer correspondence, and is $\Aut(U)_R\times\mathcal H_3$-equivariant. Moreover, $\Omega$ has common-section representations with mixed $\mathcal H_3$ and intermediate-block relations.
\end{proposition}
\begin{proof}
Let $U=2.\mathfrak A_5$, $Z=Z(U)$ and $R\in\operatorname{Syl}_p(U)$.
For $p=3$, the image $\overline R=RZ/Z$ is a $3$-cycle fixing $2$
letters. Its normalizer in $\mathfrak A_5$ is the even subgroup of $\mathfrak S_2\times\mathfrak S_3$, of order $6$. Let $V$ be the
inverse image of $\mathfrak S_2\times\mathfrak S_3$ in
$2.\mathfrak S_5$, and put $L=V\cap U$. Then the inverse image of $\overline R$ in $U$ has the unique Sylow subgroup $R$ at $3$.
Thus $L=N_U(R)$, $|L|=12$ and $\bigl(\lvert U\rvert/\lvert L\rvert\bigr)=10$. The $R$-stabilizer in
$\Aut(U)\cong\mathfrak S_5$ preserves the $R$-fixed letters and hence $L$.
Write $R=\langle x\rangle$ and $Z=\langle z\rangle$. The quotient
$L/Z\cong\mathfrak S_3$ contains an involution inverting $RZ/Z$.
A lift $t$ of that involution has $t^2=z$, since $z$ is the unique involution of $U$. Thus $L=\langle x,t\mid x^3=1,\ t^4=1,\
txt^{-1}=x^{-1}\rangle$ and $z=t^2$. In particular, the subgroup
$H=R\times Z$ has index $2$ in $L$.

The linear characters $\lambda_j$ of $L$ satisfy $\lambda_j(x)=1$ and $\lambda_j(t)=i^j$ for $j\in\mathbb Z/4$.
For $\varepsilon\in\{1,-1\}$, let $\theta_\varepsilon\in\Irr(H)$
have $\theta_\varepsilon(x)=\zeta_3$ and
$\theta_\varepsilon(z)=\varepsilon$. Since $t$ inverts $x$, the
induced character $\vartheta_\varepsilon=\operatorname{Ind}_H^L
\theta_\varepsilon$ is irreducible of degree $2$. Together with $\lambda_0,\ldots,\lambda_3$, these characters exhaust $\Irr(L)$.
Indeed, their squared-degree sum is $4+2\cdot2^2=|L|$. Each
central character of $Z$ occurs on $2$ $\lambda_j$ and one
$\vartheta_\varepsilon$.
For $\sigma\in\mathcal H_3$, write its action on $i$ as
$i\mapsto i^{3^k}$. Then $\lambda_j^\sigma=\lambda_{3^k j}$. The
value $\zeta_3$ is sent to $\zeta_3$ or $\zeta_3^{-1}$, and $t$ conjugates the $2$ choices. Hence
$\vartheta_\varepsilon^\sigma=\vartheta_\varepsilon$. Thus
$\vartheta_+,\lambda_0,\lambda_2$ are $\mathcal H_3$-fixed. In the faithful fibre, $\vartheta_-$ is fixed and $\lambda_1,\lambda_3$ are exchanged when $k$ is odd.
By \cite[Section 4.7.4]{CTblLibJ4}, the $3'$-degree characters of $U$
have degrees $1,4,5$ in the trivial central fiber and $2,2,4$ in the faithful $Z$-fiber. The characters of degrees $1,4,5$ are rational, with distinct $U$-degrees. For the faithful $Z$-fibre, the $2$ degree-$2$ characters have values involving
$\zeta_5+\zeta_5^{-1}$ and $\zeta_5^2+\zeta_5^{-2}$, respectively.
The degree-$4$ character is rational. Thus $\sigma\in\mathcal H_3$
exchanges the degree-$2$ pair exactly when $k$ is odd. Thus $\sigma$ acts on $\lambda_1,\lambda_3$ in the same way. The degree-$4$ character matches the
fixed local character $\vartheta_-$.

Relabel so $\overline R=\langle(123)\rangle$, and let $\alpha$ be
induced by $(45)$. Choose lifts $u,s$ of $(45),(12)$ in
$2.\mathfrak S_5$. The Schur-cover relations give $us=zsu$, so
$t=su$ is a valid choice and $utu^{-1}=zt$. Therefore $\alpha$ exchanges $\lambda_1,\lambda_3$
and fixes $\lambda_0,\lambda_2$. It also fixes each
$\vartheta_\varepsilon$, as these are the unique degree-$2$
characters in their respective $Z$-fibres. On $U$,
$\alpha$ exchanges the $2$ faithful degree-$2$ characters and
fixes the remaining $3'$-degree characters. Thus match the faithful $U$ degree-$2$ pair with $\lambda_1,\lambda_3$ in
either direction. Let $\Omega$ combine this match with the $\mathfrak A_5$ Young map on the trivial $Z$-fibre. Thus $\Omega$ is
equivariant for $\Aut(U)_R\times\mathcal H_3$.
For the faithful degree-$4$ character $\chi$ of $U$, the upper spin
label is $(3,2)$. For $(3,2)$, the difference-character formula on $2.\mathfrak S_5$ in \cite[Equation (18)]{BrunatNathLittlewood} gives the square class
$12$ for its $2$ extensions to $2.\mathfrak S_5$. Thus their
$\mathcal H_3$ exchange is governed by $\sqrt3$.

The local model has square class $3$. Choose a model of
$\vartheta_-$ with $x$ acting as
$\operatorname{diag}(\zeta_3,\zeta_3^{-1})$, and $t$ acting as
$\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$. Then the
choice $u=\operatorname{diag}(i,-i)$ satisfies $u^2=z$ and
$utu^{-1}=zt$. Thus $u$ extends the model to $V$, and its trace at $ux$ is $i(\zeta_3-\zeta_3^{-1})$, whose square is $3$. The other $V$-extension changes the sign of $\operatorname{tr}(ux)$. For $\sigma\in\mathcal H_3$, the extensions of $\chi$ and $\vartheta_-$ transform under $\sigma$ by the same $V/L$-sign power. Thus $\chi,\vartheta_-$ have matching twists.
The centralizer of $\overline R$ in $\mathfrak A_5$ is $\overline R$. Consequently $C_U(R)=Z\times R$, and the same holds
for $C_L(R)$. Let $e_\nu$ be the central idempotent for
$\nu\in\Irr(Z)$ over a splitting field $k$ of characteristic $3$.
Then $kC_U(R)e_\nu\cong kR$ is local. The nonzero Brauer image $\operatorname{Br}_R(e_\nu)$ contains exactly one block of defect $R$. As $R$ is a normal Sylow subgroup of $L$, Brauer correspondence gives one block of $U,L$ each. Thus the $2$ blocks above $\nu$ correspond, and the $Z$-character-preserving map $\Omega$
pairs the $U,L$ blocks. The positive-defect blocks at $p=3$ have cores $\gamma$ or bar cores
$\rho$ of size $2$. The Young maps use subgroup $L$, sign twist and restriction. Since
$V=N_Y(R)$, the upper Young $V$-block corresponds to the selected $Y$-block under Brauer correspondence. For $\Omega$, let $\Gamma=\Aut(U)_R$ and choose a section
$a\mapsto t(a)$ of $V/Z\to\Gamma$. The map $s(g,a)=gt(a)$ is a
homomorphism modulo $Z$. For a fixed pair $(\chi,\psi)$, pull back its upper extensions along $s$. For a moved pair $(\chi,\psi)$, pull back its base representations along $s$. Denote the resulting representations by $\mathcal P,\mathcal Q$. Their common factor set is $\nu(s(x)s(y)s(xy)^{-1})$. The extension twist is common to $U$ and $L$. For a moved $(\chi,\psi)$, the section combines $\alpha$ with
$\sigma\in\mathcal H_3$. Both comparison functions use the same $Z$-valued defect. Thus the comparison uses $(\mathcal P,\mathcal Q)$. More precisely, put
$\mathcal A=\Gamma_{\chi^{\mathcal H_3}}$ and
$\mathcal T=\Gamma_\chi$. For a mixed return $(h,\sigma)$ and
$x\in L\rtimes\mathcal T$, let $z(h,x)\in Z$ be determined by
$s(hxh^{-1})=z(h,x)s(h)s(x)s(h)^{-1}$. In the fixed case, both $\mathcal H_3$ comparison functions are $\nu(z(h,x))\varepsilon(s(x))^{e(\sigma)}$, where $\varepsilon$ is the sign character of $V/L$. For moved $(\chi,\psi)$, both functions equal $\nu(z(h,x))$. These formulas cover an outer return $h$ and use $s$ and the central character $\nu$.
For blocks, the common normalizer is $V=N_Y(R)$. The upper Young block of $V$ corresponds to the selected $Y$-block. On $U$ and $L$, the matching $\Omega$ pairs blocks with equal $Z$-characters. By Proposition~\ref{prop:alternating-odd-nonfull}, $\Omega$ satisfies the trace criterion on $U,L,V,Y$, giving the intermediate-block relations for $(\chi,\psi)$.
The Sylow subgroup $R$ represents all noncentral $3$-radical classes. For $R\le Z(U)$, use the identity correspondence.
\end{proof}

\begin{proposition}\label{prop:alternating-small-a5-five}
Let $U=2.\mathfrak A_5$, $p=5$ and $R\in\operatorname{Syl}_5(U)$.
The defining-characteristic correspondence between $U$ and $N_U(R)$ preserves characters of $Z(U)$. Moreover, its associated pair satisfies the $\geq_b$ relation.
\end{proposition}
\begin{proof}
Put $Z=Z(U)$, $\overline R=RZ/Z$ and $L=N_U(R)$. At $p=5$, the image $\overline R$ is a $5$-cycle. Its normalizer in $\mathfrak A_5$ is $D_{10}$, so $L=N_U(R)$ has order $20$ and
$\bigl(\lvert U\rvert/\lvert L\rvert\bigr)=6$. Identify $U$ with $\mathrm{SL}_2(5)$. Then $R$ is a
unipotent subgroup and $L$ is its Borel normalizer. For $A_1$, \cite[Theorem 7.4 and its proof]{RuhstorferDefining} gives an equivariant $5'$-degree correspondence with an associated $\geq_c$ pair for $U$ and $L$. Write $\Omega$ for the map. Its scalar makes $\Omega$ preserve $\Irr(Z)$. Since $C_U(R)=Z\times R$, the centralizer algebra in each $Z$-fibre is a local $5$-group algebra. As for $p=3$, this identifies the unique full-defect $U,L$ blocks as Brauer correspondents. Moreover, $C_U(R)=Z\times R$ and
$C_{\Aut(U)}(R)=R$. A $5'$-element $h$ in the trace test induces
$a\in C_{\Aut(U)}(R)$, so $a=1$. The associated $U,L$ models have common scalar $c$, and $\bigl(\lvert U\rvert/\lvert L\rvert\bigr)=6\equiv1\pmod5$ gives the trace equality at $h$. The cited pair uses
$U/(Z\cap\ker\chi)$ and its local quotient.
For $p=5$, the Sylow subgroup $R$ represents the noncentral $5$-radical class, a central subgroup $Q\le Z$ uses the identity.
\end{proof}

\begin{proposition}\label{prop:alternating-a6-three}
Let $U=6.\mathfrak A_6$, $p=3$ and $P\in\operatorname{Syl}_3(U)$.
Every $3'$-degree character of $U$ or $N_U(P)$ has $Z(U)_3$ in its kernel. The full-defect $U$-blocks and $N_U(P)$ are paired by their central $2$-characters. Any associated $\geq_c$ pair for these blocks satisfies $\geq_b$ by the trace criterion.
\end{proposition}
\begin{proof}
Write $U=6.\mathfrak A_6$, $Z_3=Z(U)_3$ and
$P\in\operatorname{Syl}_3(U)$. The local structure is
$P\cong3_+^{1+2}$ with $[P,P]=Z_3$, and every radical subgroup contains $Z_3$. Now an image of order $3$ in $\mathfrak A_6$ has centralizer $C_3^2$, normal in $N_{\mathfrak A_6}(C_3^2)$. Its preimage in $U$ is not radical, and $P$ represents the noncentral $3$-radical class. If $\theta$ is a $3'$-degree character of $U$ or $N_U(P)$, its restriction to $P$ contains a linear $P$-constituent, other degrees of $P$ are divisible by $3$. That constituent
has $[P,P]$ in its kernel. Since $Z_3$ acts by scalars,
$Z_3\leq\ker\theta$. We may therefore work on
$X=U/Z_3\cong\mathrm{SL}_2(9),\;
 B=N_U(P)/Z_3=(\mathbb F_9,+)\rtimes C_8.$
For a central $2$-character $\zeta$, let $e_\zeta$ be its idempotent over $k$, a splitting field of characteristic $3$. The centralizer $C_U(P)=Z(U)$ gives $kC_U(P)e_\zeta\cong kZ_3$, a local algebra. Distinct $U$-blocks have orthogonal Brauer images at $e_\zeta$. Hence at most one full-defect $U$-block lies above $\zeta$. Since $P$ is normal Sylow in $N_U(P)$, every block above $\zeta$ there has defect $P$. Brauer correspondence gives the unique $U$-block of full defect above $\zeta$. Likewise, the argument for $C_U(P)$ gives a unique $N_U(P)$ block. Thus equal central $2$-characters identify the corresponding full-defect $U$-blocks and $N_U(P)$ blocks. For local characters, put $\bar P=P/Z_3=(\mathbb F_9,+)$ and choose a generator $u$ of $\mathbb F_9^\times$. Let $a=\operatorname{diag}(u,u^{-1})\in B$ and write $x(t)=\left(\begin{smallmatrix}1&t\\0&1\end{smallmatrix}\right)$. Then $a x(t)a^{-1}=x(u^2t)$ and $z=a^4=-I$ generates $Z(X)$. The $8$ linear characters $\lambda_j$ of $B/\bar P$ satisfy $\lambda_j(a)=\zeta_8^j$ and $\lambda_j(z)=(-1)^j$.

The nontrivial characters of $\bar P$ form $2$ $\langle a\rangle$-orbits indexed by square and nonsquare $\langle a\rangle$-classes in $\mathbb F_9^\times$. Each orbit has length $4$ and stabilizer $\langle z\rangle$. For each $\langle a\rangle$-orbit, extend a representative to $\bar P\langle z\rangle$ with either central sign, induce to $B$. Clifford theory gives $4$ irreducible characters of degree $4$. Together with $\lambda_j$, their squared degrees sum to $8+4\cdot4^2=|B|$, giving all irreducible characters of $B$. Thus each central $2$-character occurs on $4$ linear and $2$ degree-$4$ characters.

A diagonal outer automorphism $\delta$ multiplies the $\bar P$-parameter by a nonsquare in $\mathbb F_9$ and exchanges the nontrivial $\bar P$-orbits and fixes $\lambda_j$. The field automorphism sends $a$ to $a^3$, taking $\lambda_j$ to $\lambda_{3j}$ and preserving each square class. For $\sigma\in\mathcal H_3$, its action on $\zeta_8$ is a power of $3$, giving the same $\lambda_j$ permutation. On nontrivial additive characters, $\sigma$ fixes or inverts cubic values. Since $-1=u^4$ is a square in $\mathbb F_9$, inversion preserves both $\bar P$-orbits. The central signs $\pm1$ are rational. Each degree-$4$ local character is fixed by $\mathcal H_3$.

The global $3'$-degrees are $1,10,8,8,5,5$ for sign $+1$ and $10,10,8,8,4,4$ for sign $-1$.
Let $F$ be the field automorphism. For $F$, the exceptional pairs of degrees $5$ and $4$ are exchanged by $\delta$ and fixed by $F$ and $\mathcal H_3$. They match the nontrivial $\bar P$-orbits in their $Z$-fibres. The nonexceptional $X$-labels are torus characters $\theta$ modulo inversion. On $\theta$, the field map $F$ and a generator $\sigma_3$ of the finite $\mathcal H_3$ action both act by cubing,
$\delta$ fixes them. Thus $F$ and $\mathcal H_3$ induce the same permutation of $\theta$.

On the trivial central fibre, pair $1,10$ with $\lambda_0,\lambda_4$ and the degree-$8$ pair with $\lambda_2,\lambda_6$. For the nontrivial fibre, pair degree-$10$ orbit with $\{\lambda_1,\lambda_3\}$ and the degree-$8$ orbit with $\{\lambda_5,\lambda_7\}$. Choose one direction in each $2$-element orbit. Then $F$-transport agrees with $\mathcal H_3$-transport.
The pairing preserves $\zeta$ and is $\langle\delta,F\rangle\times\mathcal H_3$-equivariant. For $S=\mathrm{PSL}_2(9)$ at $3$, the prime-to-$3$ part of its universal cover is $X=\mathrm{SL}_2(9)$, with Sylow normalizer $B$. The proof of \cite[Proposition 5.3]{JohanssonDefining} applies to $X$ the defining-characteristic construction. The $\operatorname{Aut}(X)_{\bar P}\times\mathcal H_3$-equivariant bijection and its associated $\geq_c$ relation provide the hypothesis for $X$ in \cite[Lemma 5.1]{JohanssonDefining}. For the block upgrade on $X$, use that bijection and associated $\geq_c$ pair, including its mixed field directions, $X$-labels above specify the $\langle\delta,F\rangle\times\mathcal H_3$ actions for comparison. Their scalar on $Z(U)$ gives the same central $2$-character $\zeta$ on $U$ and $N_U(P)$, so the full-defect $U$-blocks and $N_U(P)$ blocks are Brauer correspondents. For matched $\chi,\psi$ on $U,N_U(P)$, the common central kernel is $W=Z(U)\cap\ker\chi=Z(U)\cap\ker\psi$. Both characters kill $Z_3$. If $\zeta$ is nontrivial then $W=Z_3$ and $U/W\cong\mathrm{SL}_2(9)$. If $\zeta=1$ then $W=Z(U)$ and $U/W\cong\mathfrak A_6$. The corresponding local $B$-quotient is used, so the associated $\geq_c$ pair uses the $W$-quotient.

For the block step, write $\bar P=(\mathbb F_9,+)$. The Sylow
stabilizer in $\Aut(X)$ is the affine semilinear group
$\bar P\rtimes\Gamma\mathrm L_1(9)$. On the affine line
$\mathbb F_9$, its elements act as $t\mapsto a t^{3^e}+b$, with
$a\in\mathbb F_9^\times$, $b\in\mathbb F_9$ and $e\in\{0,1\}$.
The subgroup $\bar P$ acts by translations. For this $g$, conjugation sends translation by $v$ to translation by $av^{3^e}$. Thus an element centralizing $\bar P$
satisfies $av^{3^e}=v$ for every $v\in\mathbb F_9$. Taking $v=1$
gives $a=1$, and then $e=0$ because Frobenius is nontrivial on $\mathbb F_9$. Consequently $C_{\Aut(X)}(\bar P)=\bar P$, where
$\bar P$ denotes the inner automorphisms from $X$. This calculation applies to $X/Z(X)\cong\mathfrak A_6$.
In the trace test, a $3'$-element $h$ induces an automorphism centralizing $\bar P$, so it lies in the $3$-group
$C_{\Aut(X)}(\bar P)$ and is trivial. The given $\geq_c$ pair
therefore takes $h$ to the same scalar $c$ on both sides, with normalized traces $c|X|_{3'}$ and $c|B|_{3'}$, and
$\bigl(\lvert X\rvert/\lvert B\rvert\bigr)=10\equiv1\pmod3$. Thus this $\geq_c$ pair satisfies the $X$-block trace condition on $X$ and on $X/Z(X)$. Since the common central
kernel contains $Z_3$, these are the quotients required for
$6.\mathfrak A_6$.
\end{proof}

\begin{proposition}\label{prop:alternating-a7-three-sylow}
Let $U=6.\mathfrak A_7$, $p=3$ and $P\in\operatorname{Syl}_3(U)$.
Let $L=6.\mathfrak A_6$ be the fixed-letter stabilizer. Then
$N_U(P)=N_L(P)$, the relevant $3'$-degree characters kill $Z(U)_3$,
and each central $2$-character determines corresponding full-defect $U$-blocks and $L$-blocks. The fixed-letter correspondence on $U/Z(U)_3$ has the stated mixed compatibilities and $\geq_b$ relations.
\end{proposition}
\begin{proof}
For $U=6.\mathfrak A_7$, put $Z_3=Z(U)_3$ and
$P\in\operatorname{Syl}_3(U)$. The image in $\mathfrak A_7$ of a
noncentral radical $3$-subgroup is generated by one $3$-cycle or is
a Sylow subgroup $C_3^2$. The product of $2$ disjoint $3$-cycles
has a larger normal $3$-subgroup in its normalizer. Hence the $2$
noncentral radical classes have orders $9$ and $27$ in $U$. We first
treat the Sylow class $P\cong3_+^{1+2}$, whose commutator is $Z_3$.
The image of $P$ therefore fixes one letter. Let $L=6.\mathfrak A_6$ be its
fixed-letter stabilizer in $U$. Every element of $N_U(P)$ preserves
that letter, so $N_U(P)\leq L<U$ and $N_L(P)=N_U(P)$. The same
fixed-letter condition makes $L$ stable under $\Gamma=\Aut(U)_P$.
Moreover, $P$ is Sylow in both $U$ and $L$, and $\bigl(\lvert U\rvert/\lvert L\rvert\bigr)=7$.
For $F\in\{U,L\}$ and $\theta\in\Irr_{3'}(F)$, the restriction
$\theta|_P$ has a linear constituent, which kills
$P'=Z_3$, since $Z_3$ acts by scalars, $Z_3\leq\ker\theta$.

Write $\overline P$ for the image of $P$ in $\mathfrak A_7$. Then
$C_{\mathfrak A_7}(\overline P)=\overline P$. The commutator pairing
on $P/Z_3$ is nondegenerate. Thus, if $g\in C_U(P)$, its image is
represented by some $x\in P$. The nondegenerate pairing forces
$x\in Z_3$. Consequently $C_U(P)=Z(U)$. Since $L$ contains $P$ and
$Z(U)$, it follows that $C_L(P)=Z(U)$ as well.
Let $k$ be a splitting field of characteristic $3$, and let
$\zeta\in\Irr(Z(U)_2)$ with idempotent $e_\zeta$. For $F=U,L$,
the algebra $kC_F(P)e_\zeta\cong kZ_3$ is local. Hence at most one $F$-block of full defect lies above $\zeta$. The common normalizer
$N_U(P)=N_L(P)$ has a block above $\zeta$ with defect $P$, because
$P$ is normal Sylow. Thus $P$-Brauer correspondence gives one such $U$-block and $L$-block, both corresponding to the same $N_U(P)$ block.

Let $U\xrightarrow{\pi} U/Z_3\cong2.\mathfrak A_7$. Then
$L/Z_3\cong2.\mathfrak A_6$ and $P=\pi^{-1}(\pi(P))$. Inflation
identifies the $3'$-degree characters on both sides, preserving
$\Gamma$, $\mathcal H_3$ and the central $2$-character. On
$U/Z_3$ and $L/Z_3$, use the fixed-letter Young correspondence $\Omega$ and common associated representations. For matched $\chi,\psi$, put $W=Z(U)\cap\ker\chi=Z(U)\cap\ker\psi$. Since $Z_3\leq W$, the quotients $U/W$ and $L/W$ are the corresponding quotients of $U/Z_3$ and $L/Z_3$. Thus the same representations apply to $U/W$ and $L/W$, with mixed comparisons and $\geq_b$ relations. The preceding construction supplies $\Omega$ and its associated pair.
\end{proof}

\begin{lemma}\label{lem:alternating-a7-three-local-pair}
Let $U=6.\mathfrak A_7$, let $R$ be the order-$9$ radical subgroup above $\langle(123)\rangle$, and put $X=U/Z(U)_2$, $Z=Z(X)$ and $M=N_X(RZ(U)_2/Z(U)_2)$. Then $C_U(R)=R\times Q_8$. The block of defect $R$ has $3$ height $0$ characters in each fibre over $\Irr(Z)$, and the map $\chi_{\lambda,6}\mapsto\psi_{\lambda,+}$, $\chi_{\lambda,15}\mapsto\psi_{\lambda,2}$, $\chi_{\lambda,21}\mapsto\psi_{\lambda,-}$ is jointly equivariant for ordinary and $\mathcal H_3$ action. Moreover its local block $b$ satisfies $b^X=B$.
\end{lemma}
\begin{proof}
For the order-$9$ radical subgroup $R$ above
$\langle(123)\rangle$, the $9$-character construction uses
$R\cong C_3^2,\; C_U(R)=R\times Q_8,
 \; |N_U(R)|=432.$
For the centralizer calculation, put $Q=\langle(123)\rangle$,
choose $x\in R$ above its generator, and write $Z_3=Z(U)_3$. In
the permutation quotient,
$C_{\mathfrak A_7}(Q)=Q\times\mathfrak A_4,$
where $\mathfrak A_4$ acts on the other $4$ letters. For
$g\in C_{\mathfrak A_7}(Q)$ and a lift $\widetilde g\in U$, the
commutator $[\widetilde g,x]$ lies in $Z_3$ and depends only on
$g$. This defines a homomorphism trivial on $Q$. Choose a
$3$-cycle on the other $4$ letters, together with $Q$, it
generates a Sylow $C_3^2$ in the permutation quotient. Its
$3$-covering preimage is extraspecial of order $27$, so the commutator of the $2$ lifted generators is nontrivial. Thus the $\mathfrak A_4$ homomorphism is nontrivial. Since
$\mathfrak A_4/V_4\cong C_3$, its kernel there is $V_4$. Hence the
image of $C_U(R)$ in $\mathfrak A_7$ is $Q\times V_4$, and
$|C_U(R)|=|Z(U)|\,|Q\times V_4|=6\cdot12=72.$
The inverse image of $V_4$ in the double cover is $Q_8$. The lifts
of the $3$ nonidentity elements of $V_4$ square to the central involution $z_2\in Z(U)$. Moreover, the central $3$-extension splits on this $2$-group.
The resulting $Q_8$ commutes with $R$, meets it trivially and has $|Q_8||R|=72$. Thus $C_U(R)=R\times Q_8$.

The decomposition matrix of $6.\mathfrak A_7$ at $3$ in \cite{ModularAtlas} has one defect-exponent-$2$ block. For each $\lambda\in\Irr(Z(U)_3)$, it has characters of degrees $6,15,21$, one each. Since $\bigl(\lvert U\rvert/\lvert R\rvert\bigr)_3=3$ and each of these degrees has $3$-part $3$, all $9$ characters have height $0$. The additional spin $6.\mathfrak A_7$-blocks have defect exponents $3$ or $1$. Thus the required characters kill $Z(U)_2$. Work first with
$X=3.\mathfrak A_7$, with center $Z=\langle z\rangle$, and retain
$R$ for its image. Thus locally,
$C_X(R)=R\times V,\; V\cong V_4,\;
 M=N_X(R),\; |M|=216.$
The exceptional-cover argument for $X$ uses these data. Compare the local $M$ normalizer table in \cite{CTblLibJ4}.

Moreover, $M$ permutes the $3$ nontrivial characters of $V$
transitively. Thus fix one, $\nu$, and let $I$ be its inertia subgroup,
of index $3$ in $M$. In $3.\mathfrak A_7.2$, take an involution
$t$ above $(45)$ which inverts $z$, and an involution $s\in X$
above $(12)(45)$. Choose $\nu$ fixed by both. Their images in $\mathfrak A_7$ commute, so $tst^{-1}=sz^c$ for some $c$. Squaring gives
$z^{2c}=1$, hence $c=0$. Choose $x\in R$ above $(123)$. Since $R$
has exponent $3$, a suitable central adjustment makes
$txt^{-1}=x$. Write $sxs^{-1}=x^{-1}z^d$. The commutation of $s,t$
and inversion of $z$ by $t$ give $d=0$. Thus the $2$ actions are
$(z,x)\overset{s}{\longmapsto}(z,x^{-1}),\;
 (z,x)\overset{t}{\longmapsto}(z^{-1},x).$
Put $K_0=\ker\nu\leq V$. Since $s$ fixes $\nu$ and $s^2=1$, the
quotient of $I=(R\times V)\rtimes\langle s\rangle$ is
$I/K_0\cong C_2\times
       \bigl(\langle z\rangle\times(\langle x\rangle\rtimes\langle s\rangle)\bigr)
       \cong C_2\times(C_3\times\mathfrak S_3).$
The $\nu$-part is the first $C_2$ factor's nontrivial character times characters of $C_3\times\mathfrak S_3$. In characteristic $3$, the latter has a single $R$-block. Thus $M$-inertia correspondence gives a unique block $b$ of $M$ on this orbit. The central $3$-character remains in the local $M$ construction.

For $\lambda\in\Irr(Z)$, let $\rho_{\lambda,\pm}$ be the linear
characters of $I$ with value $\lambda$ on $z$, value one on $x$,
restriction $\nu$ to $V$, and value $\pm1$ on $s$. On $R\times V$,
take the character with value $\lambda$ on $z$, a chosen nontrivial
cubic value on $x$, and $\nu$ on $V$. Its induction to $I$ is
$\rho_{\lambda,2}$, of degree $2$. The other nontrivial value on $x$ gives the same character because $s$ exchanges them. Define
$\psi_{\lambda,\pm}=\operatorname{Ind}_I^M\rho_{\lambda,\pm},
 \;
 \psi_{\lambda,2}=\operatorname{Ind}_I^M\rho_{\lambda,2}.$
Inertia correspondence gives the $9$ height $0$ characters of $b$ and their irreducibility. Thus each $Z$-fibre has degrees $3,3,6$. Write $\chi_{\lambda,d}$ for the unique global $U$-character with central character $\lambda$ and degree $d$. The map is
$\chi_{\lambda,6}\longleftrightarrow\psi_{\lambda,+},\;
 \chi_{\lambda,15}\longleftrightarrow\psi_{\lambda,2},\;
 \chi_{\lambda,21}\longleftrightarrow\psi_{\lambda,-}.$
For $\sigma\in\mathcal H_3$, the linear source characters satisfy
$\rho_{\lambda,\pm}^\sigma=\rho_{\lambda^\sigma,\pm}$. The
$\mathfrak S_3$ character of degree $2$ is rational. On $x$ its
value is $\zeta_3+\zeta_3^{-1}=-1$. Therefore
$\rho_{\lambda,2}^\sigma=\rho_{\lambda^\sigma,2}$ as well. Induction
from $I$ to $M$ commutes with $\sigma$, giving
$\psi_{\lambda,i}^\sigma=\psi_{\lambda^\sigma,i}$ for
$i\in\{+,-,2\}$. On $I/K_0$, the involution $t$ fixes the
$\mathfrak S_3$ factor and inverts $z$. Hence
$\psi_{\lambda,i}^t=\psi_{\lambda^{-1},i}$.
The global block $B$ has a unique character $\chi_{\lambda,d}$ for
each displayed $\lambda$ and $d$. Consequently, both $\sigma$ and
$t$ act on $\chi_{\lambda,d}$ through their action on $\lambda$.
Thus the labelled map is $\Gamma\times\mathcal H_3$-equivariant, including mixed elements that
restore $\lambda$. Finally, the unique global $R$-defect block $B$ and Brauer correspondence give $b^X=B$.
\end{proof}

\begin{lemma}\label{lem:alternating-a7-three-nontrivial-fibres}
For a matched pair $(\chi,\psi)$ from Lemma~\ref{lem:alternating-a7-three-local-pair} with central character $\lambda\ne1$, the common-section representations of $\chi,\psi$ have equal factor sets and $Z$-scalars, their mixed $\mathcal H_3$ comparison functions also agree. The same $\chi,\psi$ pair satisfies the ordinary $\geq_b$ relations.
\end{lemma}
\begin{proof}
Let the outer involution be $t$, as in Lemma~\ref{lem:alternating-a7-three-local-pair}. Since $\lambda\ne1$, it exchanges the $2$ nontrivial $Z$-fibres. Thus inertia groups in $X\langle t\rangle$ and $M\langle t\rangle$ are $X$ and $M$. Nevertheless, an outer automorphism and $\sigma\in\mathcal H_3$ may jointly stabilize $(\chi,\psi)$. Put $\Gamma=\Aut(U)_R$, $\mathcal A=\Gamma_{\chi^{\mathcal H_3}}$ and $\mathcal T=\Gamma_\chi$. The ordinary stabilizer $\mathcal T$ is realized by inner automorphisms from $M$, whereas $\mathcal A$ may contain an outer automorphism, set $G=X\rtimes\mathcal A$ and $H=M\rtimes\mathcal A$.
Choose one section $\mathcal T\xrightarrow{t_0} M$ and write $s(x,a)=xt_0(a)$ on the ordinary stabilizer $\mathcal T$. Then pull back genuine representations of $\chi$ and $\psi$ along $s$. Their factor sets are both $\lambda(s(g)s(h)s(gh)^{-1})$, and their central scalars agree. If $(x,a)\in C_G(X)$, then $a=\operatorname{Int}(x^{-1})$, since $a$ stabilizes $R$, one has $x\in N_X(R)=M$. Thus $C_G(X)\leq H$. For a mixed return $(h,\sigma)$ and an element $x$ of the local ordinary stabilizer, let $\beta_h$ be the automorphism of $X$ induced by $h$. The common section gives $s(hxh^{-1})=c(h,x)\beta_h(s(x))$ for one $c(h,x)\in Z$. The equalities $\chi^{h\sigma}=\chi$ and $\psi^{h\sigma}=\psi$ supply intertwiners for $\chi$ and $\psi$, and the $2$ normalized comparison functions are $\lambda(c(h,x))^\sigma$. In particular, it includes mixed $h$-returns with outer component.

For the $\geq_b$ trace condition, take a $3'$-element $h\in H_\psi$ with $R\in\operatorname{Syl}_3(C_X(h))$, and put $y=s(h)\in M$. If $|h|=k$, then $y^k\in Z$. As $3\nmid k$, there is $z_0\in Z$ with $z_0^k=(y^k)^{-1}$. Thus $y_0=yz_0$ is a $3'$-element inducing the same automorphism of $X$ as $y$. In particular, $R\in\operatorname{Syl}_3(C_X(y_0))$. The necessary direction of \cite[Theorem 4.4]{NavarroSpath}, applied to $b^X=B$, gives equal normalized traces at $y_0$ for the base pair. Passing from $y_0$ back to $y$ multiplies both traces by $\lambda(z_0)^{-1}$. Therefore the pulled-back $\chi,\psi$ pair has equal traces at $h$. The sufficient direction gives its $\geq_b$ relations. Equivalently, the base realization for $\chi,\psi$ has trivial ordinary quotient. Thus the $\chi,\psi$ transport in \cite[Lemma 1.10]{ChenReduction} retains it and mixed $\mathcal H_3$ comparisons and inverse-factor coefficients in $G,H$ semidirect-product realization.
\end{proof}

\begin{proposition}\label{prop:alternating-a7-three-nine}
Let $U=6.\mathfrak A_7$ and $p=3$. For the noncentral radical
subgroup $R$ of order $9$, the $9$ height $0$ characters in the relevant $R$-block admit an equivariant pairing $\Omega$ with local $N_U(R)$ characters, preserving central characters. For $\Omega$, the same section and fixed-letter $U$ comparison give mixed comparisons and $\geq_b$ relations for Brauer-corresponding blocks $B,b$.
\end{proposition}
\begin{proof}
For the $\Gamma\times\mathcal H_3$-equivariant pairing, use groups and labels $\chi,\psi$ from Lemma~\ref{lem:alternating-a7-three-local-pair}. Lemma~\ref{lem:alternating-a7-three-nontrivial-fibres} covers $\lambda\ne1$. Thus treat $\lambda=1$.
For $\lambda=1$, descend to $S=\mathfrak A_7$ with
$D=\langle(123)\rangle$ and
$L=N_S(D)=(\mathfrak S_3\times\mathfrak S_4)\cap\mathfrak A_7,
 \; K=N_{\mathfrak S_7}(D)=\mathfrak S_3\times\mathfrak S_4.$
Choose the weight-one block $\widehat B$ of $\mathfrak S_7$ with
$3$-core $(3,1)$. Thus its $3$ characters restrict to the global
degrees $6,15,21$. Let $\tau$ be the degree-$3$ defect-zero
Specht character of $\mathfrak S_4$ with core $(3,1)$. Thus the upper
local block is
$\widehat b=B_0(\mathfrak S_3)\otimes\operatorname{bl}(\tau),$
with characters $1\otimes\tau$, $\operatorname{sgn}\otimes\tau$ and
$\operatorname{std}_2\otimes\tau$. Their restrictions have degrees
$3,3,6$, respectively, name the first $2$ restrictions
$\psi_{1,+}$ and $\psi_{1,-}$. The third is $\psi_{1,2}$.

For the global labels, take $\lambda_6=(6,1)$,
$\lambda_{15}=(3,1^4)$ and $\lambda_{21}=(3,2,2)$. Each has
$3$-core $(3,1)$. Thus, using $7$ beads on the $3$-abacus, their unique moves use runners $0,2,1$. Under this convention, the partitions $(3),(2,1),(1^3)$ of $3$ have
empty core. Their $3$-abacus moves use runners $0,2,1$. Thus the
core--quotient matching sends $\chi_{1,6}$ to $1\otimes\tau$,
$\chi_{1,15}$ to $\operatorname{std}_2\otimes\tau$, and
$\chi_{1,21}$ to $\operatorname{sgn}\otimes\tau$. Thus restriction gives the $3$ pairings above with signs as in $\psi_{1,\pm}$. The common core Brauer root gives $\widehat b^{\mathfrak S_7}=\widehat B$.
Use genuine rational representations for $\widehat B,\widehat b$ characters, their factor sets and mixed $\mathcal H_3$ comparison functions are $1$. Thus the ordinary layers are $S,\mathfrak S_7$ and $L,K$. Moreover, the nontrivial quotient coefficient is $\operatorname{sgn}$. Simultaneous twisting by $\operatorname{sgn}$ moves the selected $\widehat B,\widehat b$ to conjugate-core covers, $\mathfrak S_7$ block induction commutes with twisting, coefficients $1,\operatorname{sgn}$ satisfy the block relation.
A block $c$ in characteristic $3$ need not have a unique index-$2$ cover. Thus choose the $2$ covers explicitly and use $\chi,\psi$ character-triple transport for the final $U$-quotient pair. Its common kernel is $Z(U)_2$ for $\lambda\ne1$
and $Z(U)$ for $\lambda=1$. Thus these quotients are required for $U=6.\mathfrak A_7$.
\end{proof}

\begin{lemma}\label{lem:alternating-sixfold-five-blocks}
Let $U$ be $6.\mathfrak A_6$ or $6.\mathfrak A_7$, let $p=5$, and let $P\in\operatorname{Syl}_5(U)$. Then
\begin{itemize}
\item[(i)] In both cases $P\cong C_5$ and $C_U(P)=Z(U)\times P$. The orders of $N_U(P)$ and $C_{\Aut(U)}(P)$ appear in the calculation below.
\item[(ii)] Each $\nu\in\Irr(Z(U))$ determines unique full-defect blocks on $U$ and $N_U(P)$, which correspond. Moreover, the indicated equivariant $\geq_c$ pairing preserves $\nu$ and those blocks.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $p=5$, let $U$ be $6.\mathfrak A_6$ or $6.\mathfrak A_7$, let $P\in\operatorname{Syl}_5(U)$, and put $M=N_U(P)$. Thus in both cases $P\cong C_5$ and $C_U(P)=Z(U)\times P$. Moreover, the normalizers have $|M|=2^2\cdot3\cdot5$ for $6.\mathfrak A_6$ and $|M|=2^3\cdot3\cdot5$ for $6.\mathfrak A_7$, see the local data in \cite{CTblLibJ4}. Consequently $\bigl(\lvert U\rvert/\lvert M\rvert\bigr)=2^2\cdot3^2$ in the first case and $\bigl(\lvert U\rvert/\lvert M\rvert\bigr)=2\cdot3^2\cdot7$ in the second. Both $\bigl(\lvert U\rvert/\lvert M\rvert\bigr)$ indices are congruent to $1$ modulo $5$, the $P$-stabilizer in $\Aut(U)$ has order $2^3\cdot5$, and its pointwise centralizer of $P$ is $P\times\langle\alpha\rangle$, with $|\alpha|=2$.

(ii) For $\nu\in\Irr(Z(U))$, let $e_\nu\in kZ(U)$ be its central idempotent, where $k$ is a splitting field of characteristic $5$. Since
$C_U(P)=Z(U)\times P$, the algebra $kC_U(P)e_\nu$ is isomorphic to
$kP$ and is local. Moreover, $\operatorname{Br}_P(e_\nu)=e_\nu$.
The block idempotents below $e_\nu$ have orthogonal Brauer images.
The local $kP$ algebra admits one nonzero image.
Thus $U$ has one full-defect block above $\nu$. The same argument
applies to $M$, since $C_M(P)=C_U(P)$ and $P\in\operatorname{Syl}_5(M)$.
The $U$-block and $M$-block have the same correspondent in $M$. The
central character $\nu$ identifies their block pairing.
For $U=6.\mathfrak A_6$, use the $\operatorname{Aut}(U)_P\times\mathcal H_5$-equivariant correspondence and its associated $\geq_c$ pair in \cite[Theorem 4.4]{TappSmallRank}. Common $Z(U)$ scalars preserve $\nu$, which uniquely determines the full-defect $U$ and $M$ blocks. Moreover, on $Z(U)_3$-trivial fibers, \cite[Theorem 4.4]{TappSmallRank} uses the $\mathrm{SL}_2(9)$ correspondence for reference operators. This paired $\mathrm{SL}_2(9)$ system is used for comparison.

For $U=6.\mathfrak A_7$, the group is perfect and $P[5]=P$, so $N_U(P[5])=N_U(P)=M$. Hence \cite[Proposition 2.9]{GMdraft} supplies an $\operatorname{Aut}(U)_P\times\mathcal H_5$-equivariant bijection $\Irr_{5'}(U)\xrightarrow{\Omega}\Irr_{5'}(M)$ together with its associated $\geq_c$ relation. The proof in \cite{GMdraft} constructs $\Omega$ blockwise, pairing each full-defect $U$-block with its Brauer correspondent in $M$. Its virtual character is defined on $(U\times M)/\operatorname{diag}Z(U)$. Consequently each paired product $\chi\boxtimes\Omega(\chi)^\vee$ has trivial diagonal $Z(U)$ action, and the $2$ characters have equal central characters on $Z(U)$. In both groups $|P|=5$, so their $5'$-degree characters are precisely the height $0$ characters in the full-defect $U$-blocks. Trace calculations upgrade the chosen $\geq_c$ pairs to $\geq_b$.
\end{proof}

\begin{lemma}\label{lem:alternating-sixfold-a6-trace-locations}
Let $U=6.\mathfrak A_6$, $P\in\operatorname{Syl}_5(U)$, $M=N_U(P)$, and let $(\chi,\psi)$ be a matched pair with kernel $W$ on $Z(U)$. Then put $N=U/W$ and $L=M/W$. Thus
\begin{itemize}
\item[(i)] The pointwise automorphism centralizer of $P$ is $P\times\langle\alpha\rangle$, where $|\alpha|=2$ and $\alpha$ inverts $Z(U)_3$.
\item[(ii)] In the ordinary-stabilizer $N$ trace test, identity gives equal $N,L$ normalized traces, sole nonidentity action is $\alpha$, which does not stabilize nontrivial central $3$-characters.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Put $U=6.\mathfrak A_6$, $P\cong C_5$ and $M=N_U(P)$. Thus the local
structure gives $C_U(P)=Z(U)\times P$. Thus each central character $\nu$ determines one full-defect $U$-block and its unique correspondent in $M$. Other defect groups lie in $Z(U)$. Moreover, the $P$ automorphism stabilizer has order $40$, and
$C_{\Aut(U)_P}(P)=C_5\times\langle\alpha\rangle,
 \; |\alpha|=2.$
Thus the diagonal outer class from $\mathrm{PGL}_2(9)$ has a representative centralizing $P$. Its $5'$-part is $\alpha$, because $C_{\Aut(U)_P}(P)=P\times\langle\alpha\rangle$. The diagonal class inverts $Z(3.\mathfrak A_6)$, see \cite[Section 5.2]{FlickerValentiner}. Inner automorphisms of $U$ act trivially on $Z(U)$, so $\alpha$ inverts $Z(U)_3$. In particular, no character with nontrivial $Z(U)_3$ character is fixed by $\alpha$.

(ii) Fix a matched pair $(\chi,\psi)$, remove its common central kernel $W$, and put
$N=U/W$, $L=M/W$. Thus a trace-test $5'$-element acts on $N$ as identity or $\alpha$. In the identity case, the $2$ representations share a central scalar. Thus $\bigl(\lvert N\rvert/\lvert L\rvert\bigr)=36\equiv1\pmod5$ gives equal normalized traces. If $\alpha$ moves $\chi$, no case remains. Otherwise any $\alpha$-inducing element differs from $h_0=(1,\alpha)$ by an element centralizing $N$. The common factor set for $\chi,\psi$ and scalar on an $N$-centralizing element scale traces equally. Only $h_0$ remains. The nontrivial central $3$-fibers have no ordinary $\alpha$ trace term, since $\alpha$ swaps them, mixed returns may combine $\alpha$ with $\sigma\in\mathcal H_5$ inverting the central $3$-character, mixed comparison remains necessary for $(\alpha,\sigma)$.
\end{proof}

\begin{lemma}\label{lem:alternating-sixfold-a6-reference-traces}
In the setting of Lemma~\ref{lem:alternating-sixfold-a6-trace-locations}, let $h_0=(1,\alpha)$ and retain the associated mixed $\geq_c$ pair from \cite[Theorem 4.4]{TappSmallRank}. If $\alpha$ stabilizes the pair, so its central $3$-character is trivial, the local representation $\mathcal Q$ admits a rational outer linear twist $\eta\mathcal Q$ when needed, giving equal traces at $h_0$. This twist preserves the $\chi,\psi$ factor set and mixed $\mathcal H_5$ comparisons, central scalars and base pair $(\chi,\psi)$.
\end{lemma}
\begin{proof}
For the $2$ remaining central fibers, use the $\mathrm{SL}_2(9)$
pairs in the proof of \cite[Theorem 4.4]{TappSmallRank}, namely $1$
corresponds to $1$, the Steinberg character $\mathrm{St}$ to Weyl sign $\epsilon$, and degree-$8$
torus characters to degree-$2$ local characters. The $2$ degree-$4$
characters are moved by $\alpha$ and have no $\alpha$ trace term.
In the nonsplit torus $\mathbb F_{81}^\times$ of $\mathrm{GL}_2(9)$,
choose $y$ realizing $\alpha$, with $y^2\in\mathbb F_9^\times$ and
$y^9=-y$. For a degree-$8$/degree-$2$ pair, choose the same
central character $\kappa$ of $\mathbb F_9^\times$ extending the
common $\mathrm{SL}_2$ central character. Explicitly, let $\kappa_1$ and $\kappa_2$ be $2$ extensions of the same character of $\{\pm1\}$. Their quotient is trivial on $-1$, so it has the form $c\mapsto\xi(c^2)$ for a character $\xi$ of $\mathbb F_9^\times$. First define $\xi$ on the square subgroup of $\mathbb F_9^\times$ and extend it to $\mathbb F_9^\times$. Twisting a reference extension by $\xi\circ\det$ multiplies its scalar on $cI$ by $\xi(c^2)$. It is trivial on $\mathrm{SL}_2(9)$ and preserves the base representation. Both $\chi,\psi$ reference extensions share $\kappa$. Their $y$-operators satisfy
\[
 A_\chi^2=A_\psi^2=\kappa(y^2)I,
 \;
 \operatorname{tr}A_\chi=-(\widetilde\theta(y)+\widetilde\theta(y^9)),
 \;
 \operatorname{tr}A_\psi=\widetilde\theta(y)+\widetilde\theta(y^9).
\]
For a nontrivial central $2$-character, both traces vanish because
$\widetilde\theta(-1)=-1$. For the trivial central $2$-character,
the normalized traces agree modulo $5$, since $8\equiv-2\pmod5$.
The $1/1$ reference operators have square and trace $1$. For the
$\mathrm{St}/\epsilon$ pair, both squares are $1$ and their traces
are $-1,1$. The congruence $9\equiv-1\pmod5$ equalizes normalized traces. Use them at $h_0$ for the given $\geq_c$ pair, identifying its base representations with $\chi,\psi$. By Schur's lemma, its $h_0$ matrices are
$c_\chi A_\chi,c_\psi A_\psi$. If the common projective factor is
$a$, both squares equal $a(h_0,h_0)I$. The common reference square
$tI$ therefore gives
$c_\chi^2=c_\psi^2=a(h_0,h_0)/t,
 \; c_\psi/c_\chi\in\{1,-1\}.$
Thus nonzero $h_0$ traces differ at most by sign $\pm1$. The $0/0$ case holds. When needed, choose $\eta$ linear of $\operatorname{Out}(\mathfrak A_6)\cong C_2^2$ with $\eta(\alpha)=-1$, and inflate it to the local $\psi$ ordinary stabilizer. Replace the local representation $\mathcal Q$ by $\eta\mathcal Q$. Since $\eta$ is linear, $\partial\eta=1$ so the common $\chi,\psi$ factor set is unchanged. Rational $\eta$ factors through an abelian outer quotient, $\eta^{h\sigma}=\eta$ for every mixed return $(h,\sigma)$. If $\mu_{h,\sigma}$ is the original comparison function, then $(\eta\mathcal Q)^{h\sigma}$ is intertwined with $\mu_{h,\sigma}(\eta\mathcal Q)$. Thus the mixed comparison for $(h,\sigma)$ remains unchanged. Finally, an element centralizing $N$ has trivial outer action, so $\eta$ is $1$ there and the common $\chi,\psi$ central scalars remain unchanged on $N$-centralizing elements. Its restriction to $N$ is unchanged, so the paired $\chi,\psi$ and blocks remain fixed. The adjusted $\chi,\psi$ pair has equal normalized traces at $h_0$.
For an element acting trivially on $N$, the common scalar and
$\bigl(\lvert N\rvert/\lvert L\rvert\bigr)\equiv1\pmod5$ give the same equality. If $\alpha$ moves the central character, no ordinary $h_0$ term occurs. These cases exhaust the $5$-trace test. Thus \cite[Theorem 4.4]{NavarroSpath} gives $\geq_b$ for the same $\chi,\psi$ pair and all common coefficients.
\end{proof}

\begin{lemma}\label{lem:alternating-p-plus-two-ordinary-traces}
Let $p\geq5$, $n=p+2$, and take $U=6.\mathfrak A_7$ when $p=5$, or $U=2.\mathfrak A_n$ when $n\geq9$. Let $P\in\operatorname{Syl}_p(U)$ and $M=N_U(P)$, let $\alpha$ be the transposition on the last $2$ letters, and let $(\chi,\psi)$ be matched with common central kernel $W$. Then take the indicated cyclic associated $\geq_c$ pair. On the trivial $Z(U)$ fibre, a rational outer-sign twist $\eta$ matches identity and $\alpha$ trace tests. This retains the common $\chi,\psi$ factor set and mixed $\mathcal H_p$ comparisons, scalars and base block pair $(\chi,\psi)$.
\end{lemma}
\begin{proof}
For $p\geq5$, take $n=p+2$, with $U=6.\mathfrak A_7$ when $p=5$
and $U=2.\mathfrak A_n$ when $n\geq9$. Use \cite{GMdraft} for the cyclic $\geq_c$ pair with $M=N_U(P)$, equivariant and preserving central characters. Moreover
$C_U(P)=Z(U)\times P,\;
 C_{\Aut(U)}(P)=P\times\langle\alpha\rangle,$
where $\alpha$ is the transposition on the last $2$ letters. Thus only the identity and $\alpha$ actions enter the $p$-trace test, identity uses scalar $c$ with $\bigl(\lvert U\rvert/\lvert M\rvert\bigr)\equiv1\pmod p$. For
$6.\mathfrak A_7$, the nontrivial central $3$-fibers are moved by
$\alpha$ and have no $\alpha$ trace term. In the trivial fibre, $\mathfrak S_n$ partitions have weight $1$ and cores
$(2)$ or $(1,1)$. These conjugate cores exclude self-conjugate $\mathfrak S_n$ labels, so alternating characters have rational $\mathfrak S_n$ Specht extensions. Put $c(\lambda)=\sum_{(i,j)\in\lambda}(j-i)$.
Thus transposition class-sum formula is
$\binom n2\widehat\chi_\lambda(\alpha)
       =c(\lambda)\chi(1).$
The contents of a removable $p$-rim hook are $p$ consecutive integers summing to $0$ modulo odd $p$. Hence
$c(\lambda)\equiv c(\operatorname{core}_p\lambda)=\pm1\pmod p$.
Since $\binom{p+2}{2}\equiv1\pmod p$ and $p\nmid\chi(1)$, we obtain
$\widehat\chi_\lambda(\alpha)/\chi(1)\equiv\pm1\pmod p.$
The core values are $c((2))=1$ and $c((1,1))=-1$, so the core determines the $c(\lambda)$ sign. A local $M$ element acts on the first $p$ letters and, when needed, uses $\alpha$ to correct its parity. The transposition $\alpha$
centralizes both factors, so the local $\alpha$ reference is identity, operators square to $1$.
The given $\chi,\psi$ pair has a common factor set $a$, so the squares of its
$2$ $\alpha$-operators are both $a(\alpha,\alpha)I$. By Schur's
lemma, the scalar ratio $c_\psi/c_\chi$ lies in $\{1,-1\}$. The
congruence $c(\lambda)\equiv\pm1\pmod p$ leaves only a sign in the $\alpha$-trace comparison.

If negative, twist local $\mathcal Q$
by the outer sign character $\eta$ with $\eta(\alpha)=-1$. Since
$\partial\eta=1$, the factor set $a$ is unchanged. Moreover, rational $\eta$ factors through an abelian outer quotient, $(h,\sigma)$ fixes $\eta$ for every mixed return. The $\mathcal Q$ comparisons therefore also work
for $\eta\mathcal Q$. The character $\eta$ is trivial on the base $U/W$ and equals $1$ on its centralizer, so the paired $\chi,\psi$ and common central scalars agree. The $\eta$ twist corrects the $\alpha$ trace while retaining the $\chi,\psi$ block pair and coefficient system.
\end{proof}

\begin{lemma}\label{lem:alternating-p-plus-two-faithful-traces}
With $U,P,\alpha$ as in Lemma~\ref{lem:alternating-p-plus-two-ordinary-traces}, the faithful central $2$-fibre has zero $\alpha$ trace whenever the lower character $\theta$ is fixed. If $\theta$ is moved, no test occurs at $\alpha$. Thus this pair has the $\geq_b$ relations, including the $6$ central fibres of $6.\mathfrak A_7$ and the case $n=p+2\geq9$.
\end{lemma}
\begin{proof}
For the faithful central $2$-fiber, take the Schur double cover $\widetilde{\mathfrak S}_n$ of $\mathfrak S_n$ and a lift $t$ of $\alpha$. On the first $p$
letters, choose a primitive $u\in\mathbb F_p^\times$, multiplication by $u$ is odd and lifts to $v$. The disjoint supports give $vtv^{-1}=zt$ by the Schur-cover relation, where $z$ is their central involution, upper character $\widehat\theta$ with $z$ acting by $-1$ has trace zero at $t$. If the lower character $\theta$ is $\alpha$-fixed, it has a cyclic outer $\alpha$ extension. These zero $t$ traces give intertwiners, scalar comparison preserves $0$ on both sides. If $\theta$ is not $\alpha$-fixed, no $\alpha$ test occurs.
Thus the criterion upgrades $\geq_c$ pair on intermediate groups.
For $6.\mathfrak A_7$ at $p=5$, this includes its $6$ central
fibers, using \cite{GMdraft}. For $n=p+2\geq9$, the group $U=2.\mathfrak A_n$ is perfect and its Sylow $p$-subgroup $P$ has order $p$. Thus $P[p]=P$, and \cite[Proposition 2.9]{GMdraft} supplies the $\Aut(U)_P\times\mathcal H_p$-equivariant associated $\geq_c$ pair with $M=N_U(P)$. The identity and $\alpha$ trace comparisons apply to this $\geq_c$ pair, giving ordinary $\geq_b$ relations by \cite[Theorem 4.4]{NavarroSpath}.
\end{proof}

\begin{proposition}\label{prop:alternating-sixfold-five}
Let $U$ be $6.\mathfrak A_6$ or $6.\mathfrak A_7$, let $p=5$, and let $P\in\operatorname{Syl}_5(U)$. Then
\begin{itemize}
\item[(i)] Each central character $\nu$ determines one full-defect $U$-block and its correspondent in $N_U(P)$.
\item[(ii)] For the indicated equivariant $\geq_c$ correspondence, trace comparisons give the $\geq_b$ relations for the same pair over $U$.
\end{itemize}
\end{proposition}

\begin{proof}
(i) Lemma~\ref{lem:alternating-sixfold-five-blocks} gives full-defect $U$-blocks and their Brauer correspondence.

(ii) For $U=6.\mathfrak A_6$, Lemmas~\ref{lem:alternating-sixfold-a6-trace-locations} and~\ref{lem:alternating-sixfold-a6-reference-traces} give comparisons for this $\geq_c$ pair. For $U=6.\mathfrak A_7$, Lemmas~\ref{lem:alternating-p-plus-two-ordinary-traces} and~\ref{lem:alternating-p-plus-two-faithful-traces} give the corresponding $\alpha$ comparisons. Thus both cases satisfy the $\geq_b$ relations.
\end{proof}

\begin{lemma}\label{lem:alternating-a7-seven-nontrivial-fibres}
Let $U=6.\mathfrak A_7$, $P\in\operatorname{Syl}_7(U)$ and $M=N_U(P)$. Then on fibres nontrivial on $Z_3=Z(U)_3$, cyclic-block correspondences are equivariant under $\Aut(U)_P\times\mathcal H_7$. Their common-section representations for matched $(\chi,\psi)$ have the same factor set for $\chi,\psi$, central scalars and mixed $\mathcal H_7$ comparison functions.
\end{lemma}
\begin{proof}
Fix $\nu\in\Irr(Z(U))$ nontrivial on $Z_3$. Since every element of
$\mathcal H_7$ fixes $\nu$ (as $7\equiv1\pmod3$ and the central $2$-character is fixed), \cite[Theorem 3.4(a)]{NavarroGalois2004} gives an
$\mathcal H_7$-equivariant correspondence $F_\nu$ on cyclic-defect $U$-blocks. An odd normalizer automorphism $\alpha$
inverts $Z_3$ and exchanges $\nu$ with $\nu'=\nu^\alpha$. Define
the second correspondence by
$F_{\nu'}(\chi^\alpha)=F_\nu(\chi)^\alpha.$
This is consistent because $\alpha^2$ is inner, induced locally by $M$. The $\mathcal H_7$ and group actions commute, so $F_\nu\cup F_{\nu'}$ is jointly equivariant. Inner automorphisms from $M$ fix both sets. For matched $(\chi,\psi)$, put $W=\ker\nu$, $X=U/W$ and
$\overline M=M/W$. Let $\Gamma=\Aut(U)_P$ and let
$\mathcal A=\Gamma_{\chi^{\mathcal H_7}}$. Every member of
$\mathcal A$ acts on $X$ as an inner automorphism. Galois fixes
$\nu$, whereas the odd coset inverts $\nu$, since $\Gamma$ stabilizes $P$, its inner actions are induced by $\overline M$. Choose such an element $t(a)$ for each
$a\in\mathcal A$, and use the same section $s(x,a)=xt(a)$ for
$X\rtimes\mathcal A$ and its subgroup $\overline M\rtimes\mathcal A$.
The defect $s(g)s(h)s(gh)^{-1}$ lies in $Z(X)$. Thus pulling back representations of $\chi$ and $\psi$ along $s$ gives equal factor sets via $\nu$ on both sides. Their central $(\chi,\psi)$ scalars agree. For a mixed return $(h,\sigma)$, the section defect enters both comparisons, $\mathcal H_7$ fixes its value under $\nu$. Thus both $(h,\sigma)$ comparison functions agree.
\end{proof}

\begin{proposition}\label{prop:alternating-a7-seven}
Let $U=6.\mathfrak A_7$, $p=7$ and $P\in\operatorname{Syl}_7(U)$.
Thus $M=N_U(P)$ is proper, and each central character $\nu$ labels a unique full-defect $U$-block and its Brauer correspondent in $M$. The cyclic-block correspondence $\Omega$ and associated pairs are equivariant on $6$ central fibres, those pairs satisfy the $7$-trace criterion.
\end{proposition}

\begin{proof}
For $U=6.\mathfrak A_7$ and $p=7$, use the cyclic construction. Put
$P\cong C_7,\; M=N_U(P)\cong C_6\times(C_7\rtimes C_3).$
Here $C_U(P)=Z(U)\times P$, so each central character $\nu$ determines unique full-defect blocks $B$ and $b$ on both sides. All characters in $B,b$ have height $0$. For each $B$, \cite[Theorem 3.4(a)]{NavarroGalois2004} gives a bijection between $B$ and its Brauer correspondent, equivariant under $(\mathcal H_7)_B$. Since $7\equiv1\pmod6$, every element of $\mathcal H_7$ fixes every character of $Z(U)$. The uniqueness of $B$ above its central character therefore gives $(\mathcal H_7)_B=\mathcal H_7$. Compatibility with $\Aut(U)_P$ and the associated $\geq_c$ pair is addressed below. On $Z_3$-nontrivial fibres, Lemma~\ref{lem:alternating-a7-seven-nontrivial-fibres} gives equivariant $\geq_c$ pairs. For the $2$ fibres trivial on $Z_3$, work with $X=2.\mathfrak A_7$ and the double cover
$Y=2.\mathfrak S_7$ in which adjacent-transposition lifts satisfy
$t_i^2=z$. Put $V=N_Y(P)$ and $L=V\cap X$. Then a lift $c$ of a
$6$-complement generator has $c^6=1$. Its cube lifts $3$ disjoint
transpositions, whose square is $z^3z^3=1$ in this convention. Thus
$V\cong C_2\times(C_7\rtimes C_6),\;
 L\cong C_2\times(C_7\rtimes C_3).$
For each central $2$-character, the local fiber has $3$ linear
characters and $2$ characters of degree $3$. The linear
characters extend to $V$ with values among $6$th roots, fixed by $\mathcal H_7$. The degree-$3$ pair comes from the $2$ nontrivial $P$-character orbits under $C_3$. Choose $\tau\in\mathcal H_7$ to fix the $7'$-roots and act on $\zeta_7$ by a nonsquare exponent. Also choose $\sigma_7\in\mathcal H_7$ to fix the $7$-power roots and raise each $7'$-root to its $7$th power. To describe them, choose $P=\langle x\rangle$ and a generator of the
$C_3$-complement acting by $x\mapsto x^2$. Write
$\theta_j(x)=\zeta_7^j$. Thus nontrivial characters of $P$ split into
$\{\theta_1,\theta_2,\theta_4\},
 \;
 \{\theta_3,\theta_5,\theta_6\}.$
Inducing either $P$-orbit representative to $P\rtimes C_3$ gives
one of the irreducible degree-$3$ characters. On $x^m$, their
values are
$\zeta_7^m+\zeta_7^{2m}+\zeta_7^{4m},
 \;
 \zeta_7^{3m}+\zeta_7^{5m}+\zeta_7^{6m}.$
Multiplication by a nonsquare interchanges the $2$ sets, as does inversion. Frobenius $\sigma_7$ fixes the
$7$-power roots, so it fixes the $2$ characters individually.
The $3$ linear characters are inflated from $C_3$ and tensored
with the chosen central $2$-character. Their extensions to $C_6$
have values in $6$th roots, fixed by $\mathcal H_7$. Thus the same
central $2$-character is used throughout the $L$ fibre.

The global ordinary $X$-fibre has degrees $1,6,15,10,10$. Thus the first
$3$ characters have rational $\mathfrak S_7$ extensions. The
degree-$10$ pair comes from $(4,1,1,1)$, with difference parameter
$-7$. Its permutations under odd conjugation $\alpha$, inertia and $\sigma_7$ match the local degree-$3$ pair.
Moreover, in the spin $X$-fibre, the relevant strict labels are
$(7)\mapsto(4^+,4^-),\; (6,1)\mapsto20,\;
 (5,2)\mapsto36,\; (4,3)\mapsto20.$
Thus the split degree-$4$ pair again has parameter $-7$. For the other $3$ labels, associated extension pairs have parameters
$-12,-20,-24$, respectively, by \cite[Section 4.2]{BrunatNathAlternating}. Their residues modulo
$7$ are $2,1,4$, all squares. Thus Frobenius fixes these $Y$ extensions. Their parameters are prime to $7$, so inertia fixing prime-to-$7$
roots fixes them too. These $3$ outer-fixed spin characters have
$\mathcal H_7$-fixed upper extensions. The strict label $(4,2,1)$
has both $X$ degrees divisible by $7$ and contributes no
height $0$ full-defect character.

In either central $2$-fibre, $\Omega$ matches the unique Galois $2$-orbit with the local degree-$3$ pair. The remaining $3$ characters are fixed, odd conjugation follows $\tau$ on both character sets. Therefore $\Omega$ satisfies $\Omega(\chi^\alpha)=\Omega(\chi^\tau)
=\Omega(\chi)^\tau=\Omega(\chi)^\alpha$. Inner automorphisms fix
characters, so $\Omega$ is equivariant under the full
$P$-stabilizer as well as under $\mathcal H_7$. The $\alpha$-fixed matched characters have the $\mathcal H_7$-fixed extensions above, while moved $\Omega$ pairs have matching ordinary $\alpha$ inertia. Thus the common section gives $\geq_c$ for the pair on these $2$ fibres. For all $6$ fibres, let $W\leq Z(U)$ be the common central kernel, put $X=U/W$ and
$\overline M=M/W$. Since $7\nmid|W|$, the image of $P$ in $X$ is
isomorphic to $P$. The image of $P$ in $\mathfrak A_7$ is a
$7$-cycle, so its centralizer in $\mathfrak S_7$ is $P$. Moreover,
$X$ is perfect. An automorphism of $X$ inducing the identity on
$X/Z(X)\cong\mathfrak A_7$ gives a homomorphism from $X$ to $Z(X)$,
and is therefore trivial. Hence $\Aut(X)$ embeds in
$\Aut(\mathfrak A_7)\cong\mathfrak S_7$, and the automorphisms
centralizing $P$ form a $7$-group.

In the trace test, a $7'$-element $h$ acts on $X$
and centralizes $P$. Thus $h$ acts trivially on $X$, so the associated
pair sends $h$ to a common scalar $c$. Its normalized
traces are $c|X|_{7'}$ and $c|\overline M|_{7'}$. Since
$\bigl(\lvert X\rvert/\lvert \overline M\rvert\bigr)=\bigl(\lvert U\rvert/\lvert M\rvert\bigr)=2^3\cdot3\cdot5\equiv1\pmod7$, these traces
agree modulo $7$. Hence the trace criterion gives $\geq_b$ for the
selected associated pair.
The $4$ nontrivial-$Z_3$ fibres and $2$ trivial-$Z_3$ fibres use $M$ and are assembled on stable $\Aut(U)_P\times\mathcal H_7$ orbits, and their common quotients serve $U$. Thus the central $7$-radical case is the identity, and $P$ represents the unique noncentral $7$-radical class. This $U$ construction uses \cite[Theorem 3.4(a)]{NavarroGalois2004}, the stated $Y$ convention and the difference formula in \cite[Section 4.2]{BrunatNathAlternating}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family-alternating}]
Write $S=\mathfrak A_n$, where $n\geq5$, and let $U$ be the universal cover of $S$. Fix a radical $p$-subgroup $R\le U$. If $R\leq Z(U)$, the local group is $U$, and the identity correspondence uses identical $U$-representations. If no block has defect $R$, Brauer correspondence makes the exact-defect $U$-sets and $N_U(R)$-sets empty. Thus the empty $R$-map is equivariant. Hence assume $R$ is a noncentral block defect.
For $p=2$ and $n\geq8$, Proposition~\ref{prop:alternating-two-assembly} applies. The map for $R$ comes from Lemma~\ref{lem:alternating-two-labelled-correspondence}, extensions for $R$ follow from Lemma~\ref{lem:alternating-two-rational-extension}. Moreover, for $R$, Proposition~\ref{prop:alternating-two-bridge} gives block relations for $(\chi,\psi)$ on the chosen mixed pair at $p=2$. For $n=5,6,7$, Lemma~\ref{lem:alternating-small-two} handles $p=2$, including the proper-defect block of $6.\mathfrak A_7$.

Now let $p$ be odd and $n\geq8$. The ordinary and spin $p$-block classifications realize the image of $R$ as a Sylow subgroup on $pw$ letters. Put $r=n-pw$. If $r>0$, Proposition~\ref{prop:alternating-odd-nonfull} applies to $R$. The core for $R$ identifies the corresponding $U$-block and its root in $N_U(R)$. The common section for $R$ gives mixed and block relations at $p$. If $r=0$, then $R$ is Sylow in $U$ and $p\mid n$. If $n$ has several nonzero $p$-adic digits, use Proposition~\ref{prop:alternating-full-multiple-digits}. If $n$ has one nonzero $p$-digit, use Proposition~\ref{prop:alternating-full-single-digit}. In either case $R$ satisfies Proposition~\ref{prop:alternating-full-sylow-blocks} on the same paired $\chi,\psi$ and their $U$-extensions. Both central fibers of $U$ use one proper, $\Aut(U)_R$-stable subgroup containing $N_U(R)$. The kernels in $Z(U)$ are removed for $S$ by the inductive condition.

For $n=5$, the odd primes are $3$ and $5$. Use Propositions~\ref{prop:alternating-small-a5-odd} and~\ref{prop:alternating-small-a5-five}. For $n=6$, use Propositions~\ref{prop:alternating-a6-three} and~\ref{prop:alternating-sixfold-five}. For $n=7$, the $3$-Sylow and order-$9$ defects use Propositions~\ref{prop:alternating-a7-three-sylow} and~\ref{prop:alternating-a7-three-nine}, respectively. For $p=5,7$, use Propositions~\ref{prop:alternating-sixfold-five} and~\ref{prop:alternating-a7-seven} on $U$, respectively. If $p\nmid|U|$, the only defect is $R=1$. Thus these cases exhaust $n,p,R$. Each construction for $R$ preserves central characters of $U$ and Brauer correspondence, is equivariant under $\Aut(U)_R\times\mathcal H_p$, and supplies one associated pair for $R$ and all intermediate groups. Hence $S$ satisfies the inductive condition.
\end{proof}
\chapter{Linear groups}\label{sec:linear}

\begin{theorem}\label{thm:family-linear}
Let $p$ be prime and $S$ a finite simple linear group.
Then $S$ satisfies the inductive AMN condition at $p$.
\end{theorem}
\section{Blocks in defining characteristic}\label{sec:linear-defining}

\begin{lemma}\label{lem:linear-defining-centralizer} Let $X=\mathrm{SL}_n(q)$, where $q=p^f$, $n\geq3$, with $X$ in its usual-cover range for $n$, and let $P$ be the upper unitriangular Sylow $p$-subgroup and $B=N_X(P)$. Let $I$ be the inner-diagonal ambient of $X$, including field and graph automorphisms of $X$. If a $p'$-element centralizes $P$, it acts trivially on $X$. Moreover, the associated pair for $X$ preserves each central character $\nu$ and satisfies the trace equality on $X/W$ for every common central kernel $W$. \end{lemma} \begin{proof} Let $q=p^f$ and $X=\mathrm{SL}_n(q)$, with $n\geq3$, in the usual-cover range. Let $P$ be the upper unitriangular group. Then $B=N_X(P)$ is upper triangular, and $|Z(X)|=(n,q-1)$ is prime to $p$. For odd $p$, the construction uses \cite[Theorems 5.7 and 7.4]{RuhstorferDefining} for an $\Aut(X)_P\times\mathcal H_p$-equivariant $p'$-degree correspondence and the same associated $\geq_c$ pair. For $p=2$, use \cite[Theorem 1.3, Assumption 5.4 and Theorem 5.7]{RuhstorferDefining} in the type-$A$ comparison. For $X$, the upper correspondence and restriction preserve $Z(X)$-characters. After the $P$ calculation, Proposition~\ref{prop:defining-common-trace} applies to $X$. However, nonstandard covers lie outside this $X$ range.

The center $Z(X)$ consists of scalar matrices $zI$ with $z^n=1$ and $z\in\mathbb F_q^\times$. For $\nu\in\operatorname{Irr}(Z(X))$, the central idempotent is $e_\nu=|Z(X)|^{-1}\sum_{z\in Z(X)}\nu(z^{-1})z$. Its denominator is a $p$-adic unit. The correspondence retains $Z(X)$-characters above $X$ and on restriction to $X,B$. Thus the $\nu$-fibres in $X,B$ match with factor set $\alpha$ as in Section~\ref{sec:preliminaries} and mixed function $\mu$. The Steinberg block of $X$ uses the separate convention. For radicals $R$ with $\Irr_0(X\mid R)=\varnothing$, use that convention for $R$.

Work in $I$. An automorphism normalizing $P$ has an upper-triangular representative in $\mathrm{GL}_n(q)$, since $P$ fixes its complete flag $\mathcal F$. Choose the graph representative preserving $P$. On the simple-root coordinates $P/[P,P]\cong(\mathbb F_q^+)^{n-1}$, a representative acts by scalars $c_i$, and the field map sends $t$ to $t^{p^j}$. Graph reverses the coordinate order in $P/[P,P]$. If $x$ centralizes $P$, its group component lies in $B$. Its graph part is trivial. For $n\geq3$, reversal moves independent coordinates of $P/[P,P]$, including in characteristic $2$, even though its signs disappear. Hence $c_it^{p^j}=t$ for every $t\in\mathbb F_q$. Taking $t=1$ gives $c_i=1$, varying $t$ gives $f\mid j$. Thus the induced automorphism of $X$ is inner-diagonal. Comparing $I+tE_{i,i+1}$ in every simple position gives $C_{\mathrm{GL}_n(q)}(P)  =\{aI+bE_{1n}\mid a\in\mathbb F_q^\times,\ b\in\mathbb F_q\}.$ Its image in $\mathrm{PGL}_n(q)$ is a $p$-group. If $x$ has $p'$-order, its automorphism image has both $p$-power and $p'$-order. Hence $x\in C_I(X)$. The implementing kernel in $I$ retains the common scalar for $(\chi,\psi)$. For the trace criterion, let $W$ be their common kernel. Take $h$ of $p'$-order. In Proposition~\ref{prop:defining-common-trace}, let $h$ satisfy the trace test. By Section~\ref{sec:preliminaries}, $h$ centralizes $X/W$. Hence both representations have scalar $c$ at $h$. Since $\chi(1)$ and $\psi(1)$ are prime to $p$, their normalized traces reduce to $c|X/W|_{p'}$ and $c|B/W|_{p'}$, respectively. Moreover, $\bigl(\lvert X/W\rvert/\lvert B/W\rvert\bigr)=\bigl(\lvert X\rvert/\lvert B\rvert\bigr)\equiv1\pmod p$, because $B=N_X(P)$. Hence the residues agree. This includes $p=2$, and the mixed comparison for $(\chi,\psi)$ is unchanged. Finally, an element centralizing $P$ has its group component in $N_X(P)=B$, so $B$ has the required centralizer inclusion.
\end{proof}

\begin{lemma}\label{lem:linear-rank-one-defining-traces}
Let $X=\mathrm{SL}_2(q)$, with $q=p^f$ and $X/Z(X)$ simple, choose $P\in\operatorname{Syl}_p(X)$ and put $B=N_X(P)$. A $p'$-element in the semilinear ambient $I$ centralizing $P$ acts trivially projectively on $X$. Hence the associated pair for $X$ satisfies the trace criterion for $\bigl(\lvert X\rvert/\lvert B\rvert\bigr)=q+1$. The same holds for $\mathrm{SU}_2(q)$ through its actual action image.
\end{lemma}
\begin{proof}
For $X=\mathrm{SL}_2(q)$ use the defining-characteristic pair at $p$ from \cite[Theorems 5.7 and 7.4]{RuhstorferDefining}. Write $P=\{u(t)\mid t\in\mathbb F_q\}$, where $u(t)=\begin{pmatrix}1&t\\0&1\end{pmatrix}$, and $B=N_X(P)$. The ordinary action image is $\mathrm P\Gamma\mathrm L_2(q)$, graph is inner on $X$. A semilinear actor centralizing $P$ therefore fixes its unique fixed point $\infty$. Thus its linear part has matrix $h=\left(\begin{smallmatrix}a&b\\0&d\end{smallmatrix}\right)$, and $h u(t^{p^j})h^{-1}=u((a/d)t^{p^j})=u(t)$ for $t\in\mathbb F_q$. Thus $a=d$ and $f\mid j$. The image in $\mathrm{PGL}_2(q)$ is a $p$-group. For an actor of $p'$-order, its image in $\mathrm{PGL}_2(q)$ is trivial. Thus $\bigl(\lvert X\rvert/\lvert B\rvert\bigr)=q+1\equiv1\pmod p$ gives the trace step. For $\mathrm{SU}_2(q)\cong\mathrm{SL}_2(q)$, transport $(X,B)$ through its action image $I$, retaining representations, returns and kernel $C_I(X)$. Finally, the nondefining constructions for $\mathrm{SL}_2(q)$ and $\mathrm{SU}_2(q)$ follow separately.
\end{proof}

\begin{proposition}\label{prop:linear-defining}
Let $X=\mathrm{SL}_n(q)$ cover the simple group $\mathrm{PSL}_n(q)$, with $q$ a power of $p$. For every common central kernel $W$, the correspondence for $X$ satisfies the full mixed relation on $X/W$ with all block conditions.
\end{proposition}
\begin{proof}
For $n\geq3$, the root calculation shows that $p'$-tests centralizing $P$ have trivial projective action on $X$. Hence both matrices have scalar $c$. Since $\bigl(\lvert X\rvert/\lvert B\rvert\bigr)\equiv1\pmod p$, Proposition~\ref{prop:defining-common-trace} gives those identities for $(\chi,\psi)$. The labels of $Z(X)$ distinguish full-defect blocks of $X$. The Steinberg block of $X$ uses the identity. Since $Z(X)$ has $p'$-order, the tests lift to $X/W$. The rank-one calculation treats $n=2$ with index $q+1$.
\end{proof}
\section{Jordan decomposition of characters}

\begin{lemma}\label{lem:linear-mixed-cocycle-correction}
Let $G=NH$, $M=N\cap H$, and let $\mathcal P,\mathcal Q$ be associated representations of $\theta\in\Irr(N)$ and $\varphi\in\Irr(M)$ with $G_\theta=NH_\varphi$. Suppose $\mathcal P,\mathcal Q$ have the same factor set $\alpha$ and the same scalars on $C_{G_\theta}(N)$. Moreover, suppose the ordinary $G$-block relations. For the common stabilizer $K$, the ratio $\delta_a=\mu_a/\mu'_a$ is a $1$-cocycle in $\mathcal X=\operatorname{Hom}(H_\varphi/M,K_{\mathrm{cyc}}^\times)$. If $\delta_a=\lambda^a/\lambda$ for one $\ell$-power-order line $\lambda$ trivial on the centralizer image, then $\mathcal P,\lambda\mathcal Q$ share mixed comparisons and retain intermediate $G$-relations. Such a line exists when $|K|$ is prime to $\ell$ and all $\delta_a$ lie in the corresponding $\ell$-primary subgroup of $\mathcal X$.
\end{lemma}
\begin{proof}
For $N\lhd G$, let $H\leq G$ satisfy $G=NH$, and put $M=N\cap H$. Choose $\theta\in\Irr(N)$ and $\varphi\in\Irr(M)$ with $G_\theta=NH_\varphi$. Assume that the associated representations $\mathcal P$ and $\mathcal Q$ have the same factor set $\alpha$ on $H_\varphi$, the same scalars on $C_{G_\theta}(N)$ and the intermediate-block relations for $G$. Moreover, suppose that $K=(H\times\mathcal H_\ell)_\theta=(H\times\mathcal H_\ell)_\varphi$ has finite image over $K_{\mathrm{cyc}}$, a sufficiently large cyclotomic field. For $a\in K$, write $\mu_a$ and $\mu'_a$ for the corresponding comparison functions on $H_\varphi$. Thus $\delta_a=\mu_a/\mu'_a$ is defined on $H_\varphi$, and $\mathcal X=\Hom(H_\varphi/M,K_{\mathrm{cyc}}^\times)$ is the relevant character group.

Because $\mathcal P$ and $\mathcal Q$ have the same concrete factor set $\alpha$, their mixed transforms satisfy $\alpha^a=(\partial\mu_a)\alpha=(\partial\mu'_a)\alpha$. Consequently $\partial\delta_a=1$, while $\delta_a|_M=1$ by the comparison-function normalization. Hence $\delta_a\in\mathcal X$. For $a,b\in K$, composition of the comparison functions gives $\delta_{ab}=\delta_a^b\delta_b$, using the right-action convention. Therefore $\delta$ is a $1$-cocycle with values in $\mathcal X$. Moreover, $\alpha_{\mathcal P}=\alpha_{\mathcal Q}$ is essential, equality of classes in $H^2(H_\varphi,K_{\mathrm{cyc}}^\times)$ needs prior normalization.
Let $\mathcal X_0\leq\mathcal X$ consist of characters trivial on the $C_{G_\theta}(N)$ image, with $\ell$-power order. Assume that $\delta_a\in\mathcal X_0$ for all $a\in K$ and that one $\lambda\in\mathcal X_0$ satisfies $\delta_a=\lambda^a/\lambda$ for all $a\in K$. Replace $\mathcal Q$ by $\lambda\mathcal Q$. Since $\lambda$ is linear, the common factor set $\alpha$ is unchanged, since $\lambda$ kills the image of $C_{G_\theta}(N)$, the central scalars coincide. Moreover, $\mu'_a$ changes to $\mu'_a\lambda^a/\lambda=\mu_a$, so $\mathcal P,\lambda\mathcal Q$ satisfy the mixed comparison for all $a\in K$.
For each intermediate group $J$, the replacement of $\mathcal Q$ twists each local character by $\lambda|_{J\cap H_\varphi}$. The values of $\lambda$ have $\ell$-power order and therefore reduce to $1$ in characteristic $\ell$. Thus $\lambda$ preserves the Brauer character on $J\cap H_\varphi$ and its block. Hence $\mathcal P,\lambda\mathcal Q$ retain the block relations over $J$. Both conditions on $\lambda$ matter. Triviality on $C_{G_\theta}(N)$ preserves central scalars, while $\ell$-power order preserves blocks of $J\cap H_\varphi$.

For the cocycle $\delta$, a sufficient vanishing condition is that $|K|$ be prime to $\ell$ and that $\delta_a\in\mathcal X_0$ for every $a\in K$. Indeed, $\mathcal X_0$ is a finite $\ell$-group, so multiplication by $|K|$ is invertible on $\mathcal X_0$. In additive notation, let $K\xrightarrow{f}\mathcal X_0$ be a $1$-cocycle and set $S=\sum_{g\in K}f(g)$. The cocycle identity gives $S=|K|f(k)+kS$ for $k\in K$. Hence $f(k)=k(-|K|^{-1}S)-(-|K|^{-1}S)$. Thus $f$ is a coboundary. If $\ell\mid |K|$, averaging does not apply. Indeed, $H^1(C_\ell,C_\ell)\ne0$ for the trivial action on $C_\ell$. Use averaging only on the $\ell'$-subgroup where $\delta$ takes values in $\mathcal X_0$. For the determinant fiber of $G$, Lemma~\ref{lem:A-auxiliary-descent} uses $C_{G_\theta}(N)$ and common matrix corners for $G$. Its normalization on $K$, given by \eqref{eq:A-aux-raw-Sylow-field}--\eqref{eq:A-aux-Sylow-line-matching}, retains the field $\ell$-part without averaging over $K$.
\end{proof}

\begin{lemma}\label{lem:linear-canonical-torus-extensions}
Let $\ell$ be odd and $W=\prod_j(C_{e_j}\wr\mathfrak S_{m_j})$, with $\ell\nmid e_j$. For a trivial $W$-module $C=\mu_{\ell^a}$, one has $H^1(W,C)=H^2(W,C)=0$. Consequently, in an extension $1\to A\to E\to W\to1$ with $A$ an abelian $\ell$-group, every $E$-invariant $\theta\in\Irr(A)$ has a unique $\ell$-power-order extension $\widehat\theta$. Under coefficient and group transport, $\widehat\theta$ is natural and satisfies $\widehat\theta(v)^r=\theta(v^r)$ for every lift $v$ of an element of order $r$ in $W$.
\end{lemma}
\begin{proof}
For the local torus, $E$ need not split. Let $\ell$ be odd and
$W=\prod_j(C_{e_j}\wr\mathfrak S_{m_j}),\;\ell\nmid e_j.$
For the trivial $W$-module $C=\mu_{\ell^a}$, the calculation gives $H^1(W,C)=H^2(W,C)=0$. Indeed, the phase base
$T=\prod_jC_{e_j}^{m_j}$ has order prime to $\ell$, so the positive-degree cohomology of $T$ with coefficients in $C$ vanishes. The extension spectral sequence reduces $H^1,H^2$ to those of $\prod_j\mathfrak S_{m_j}$. Its first two homology groups are $2$-groups, using $\mathfrak S_{m_j}$ abelianizations and multipliers, with the $W$ direct-product tensor terms. Hence
the $\Hom$ and $\operatorname{Ext}^1$ terms against $C$ in the universal-coefficient sequence for $W$ vanish. No restriction on $m_j!$ is used. Now take an extension
$1\longrightarrow A\longrightarrow E\longrightarrow W\longrightarrow1$
with $A$ an abelian $\ell$-group and $\theta\in\Irr(A)$ invariant.
Then push it out through $\theta$ into $C$ containing its values. Since
$H^2(W,C)=0$, the central extension splits, giving a $C$-valued linear extension $\widehat\theta$ of $\theta$. Extensions differ by a class in $H^1(W,C)$, so the extension is
unique. Taking $C$ of the order of $\theta$ gives the unique $\ell$-power-order extension $\widehat\theta$. When $E=A\rtimes W$, this extension has the explicit formula $\widehat\theta(aw)=\theta(a)$ for $a\in A$ and $w\in W$. Indeed, $W$ fixes $\theta$, so it is multiplicative, uniqueness gives $\widehat\theta$. If a lift $v$ has image of order $r$
in $W$, then
$\widehat\theta(v)^r=\theta(v^r).$
The return $v^r$ remains in this equation. If $\ell\nmid r$, it
determines the unique $\ell$-power-order $r$th root. Uniqueness
also gives $\widehat\theta^\sigma=\widehat{\theta^\sigma}$ for each Galois element $\sigma$. An isomorphism transporting $E$ and $\theta$ has the same property. For $L=A\times K$, assume $K$ characteristic in $L$ and normal in $N_\theta$. The extension is then on $N_\theta/K$, inflation makes it trivial on $K$. These hypotheses do not extend the $L$-source. Nor do they establish its $L$ packet comparison.

For general period $e=\operatorname{ord}_\ell(\varepsilon q)$, the source stabilizers are $\prod_j(C_{d_j}\wr\mathfrak S_{m_j})$ with $d_j\mid e$. Their
irreducible characters have values in $\mathbb Q(\zeta_D)$, where
$D=\operatorname{lcm}(d_j)\mid e$. Multipartition induction uses rational $\mathfrak S_{m_j}$ Specht factors. Since $e\mid\ell-1$, every element of
$\mathcal H_\ell$ fixes those values. Thus the relative $W$-coefficients remain fixed under $W$ phase/position transport. The torus parameter $\theta$ and source extension for $L$ match the global packet via $L$-source operators, the geometric pair \eqref{eq:A-final-geometric-correspondence} retains $\widehat\theta$.
\end{proof}

\begin{proposition}\label{prop:linear-split-period-labels}
Let $\widetilde X=\mathrm{GL}_n^\varepsilon(q)$, where $\varepsilon\in\{1,-1\}$ and $\ell$ is odd with $\ell\mid q-\varepsilon$. For scalar source $t$, pair the Jordan label $(t,\boldsymbol\nu)$ with the monomial character $\psi_{t,\boldsymbol\nu}$ defined below. Then $v_\ell(\chi_{t,\boldsymbol\nu}(1))=v_\ell(\psi_{t,\boldsymbol\nu}(1))$ for each partition label $\boldsymbol\nu$, field, graph and Galois actors preserve $t$-pairings. For $P=T_\ell\rtimes P_W$, with $P_W\in\operatorname{Syl}_\ell(\mathfrak S_n)$, the normalizer $N_{\widetilde X}(P)$ is contained in $T\rtimes\mathfrak S_n$.
\end{proposition}
\begin{proof}
Let $\widetilde X=\mathrm{GL}_n^\varepsilon(q)$, with
$\varepsilon=1$ for linear and $\varepsilon=-1$ for unitary groups.
Let $\ell$ be odd, with $\ell\nmid q$ and $\ell\mid q-\varepsilon$.
For the scalar source, take
$T=(C_{q-\varepsilon})^n,\; A=T_\ell,\;
 N=T\rtimes\mathfrak S_n.$
For a dual torus $\ell$-parameter $t$, let the distinct coordinate
colors $c$ have multiplicities $m_c$, with $\sum_cm_c=n$. Attach a
partition $\nu_c\vdash m_c$ to each color $c$. For the upper $\widetilde X$ packet, \cite[Theorem 7.1 and Proposition 7.3]{TangFurtherAM} gives the $T$-source block anchor for $\widetilde X$. For $t$, globally use $\chi_{t,\boldsymbol\nu}$. Moreover, let $\theta_t\in\Irr(A)$ be dual to $t$, and put $W_t=\prod_c\mathfrak S_{m_c}$. The
local character is
$\psi_{t,\boldsymbol\nu}
 =\operatorname{Ind}_{T\rtimes W_t}^{T\rtimes\mathfrak S_n}
       \left(\widehat\theta_t\otimes\boxtimes_c\eta_{\nu_c}\right),$
where $\widehat\theta_t$ is inflated trivially across $T_{\ell'}$ and $\eta_{\nu_c}$ is a Specht character, recoloring preserves $(t,\boldsymbol\nu)$. Moreover, the $\widetilde X$ packet fixes its transpose convention for $T$-block anchors. Put $a=v_\ell(q-\varepsilon)$. The odd-prime lifting formula gives
$v_\ell(q^j-\varepsilon^j)=a+v_\ell(j),\;
 v_\ell(|\mathrm{GL}_m^\varepsilon(q)|)=ma+v_\ell(m!).$
The Jordan degree and $\mathrm{GL}^\varepsilon$ hook formulas give, for $\chi_{t,\boldsymbol\nu}$,
\[\begin{aligned}
 v_\ell(\chi_{t,\boldsymbol\nu}(1))
 &=v_\ell(n!)-\sum_cv_\ell(m_c!)
   +\sum_c\left(v_\ell(m_c!)-\sum_{b\in\nu_c}v_\ell(h(b))\right)\\
 &=v_\ell\left(\bigl(\lvert \mathfrak S_n\rvert/\lvert W_t\rvert\bigr)\prod_c\eta_{\nu_c}(1)\right)
  =v_\ell(\psi_{t,\boldsymbol\nu}(1)).
\end{aligned}\]
Consequently, the identity holds for each $\boldsymbol\nu$, without the restriction $n<\ell$. For the specified full-defect $\widetilde X$ blocks, height-zero labels $\boldsymbol\nu$ match. For determinant descent from $\widetilde X$, keep all labels $\boldsymbol\nu$. An upper parent $\chi$ can have a height-zero $\mathrm{SL}_n^\varepsilon(q)$-constituent despite positive height. For $t$, use Galois--Jordan comparison in the $t$-series \cite{SchaefferTaylorVinrootJordan}. Its type-$A$ unipotent characters are rational. Thus $t$ follows its Galois power, and each $\nu_c$ follows its color.
Uniqueness of $\widehat\theta_t$ and rationality of the $\eta_{\nu_c}$ give the same formula for $\psi_{t,\boldsymbol\nu}$. Field and graph actors transport $t$ by powers and inversion via $N$-isomorphisms. Use the same $T$-source matrices and relative normalization \eqref{eq:A-geometric-relative-normalization} on $t$-packets. Accordingly, use the same $T$-choices for $t$-coefficients.

The normalizer argument takes $P=A\rtimes P_W$, with
$P_W\in\operatorname{Syl}_\ell(\mathfrak S_n)$. In the monomial
model, $A$ is characteristic in $P$. Indeed, an abelian normal subgroup of $P$ with nontrivial permutation part $\pi$ would require
$(\pi-1)^2A=0$. A nontrivial odd $\ell$-power cycle contradicts this on $A$ at a coordinate moved by $\pi$. The characters of $A$ separate natural lines, so $C_{\widetilde X}(A)=T$ and
$N_{\widetilde X}(P)\leq N$. This gives the containment for $N_{\widetilde X}(P)$. The ordinary $T$-packet gives its block anchor for $P$.
\end{proof}

\begin{proposition}\label{prop:linear-split-period-fibers}
For the scalar source of $\widetilde X$ in Proposition~\ref{prop:linear-split-period-labels}, let $X=\mathrm{SL}_n^\varepsilon(q)$ and $M=N\cap X$. Paired parents $\rho,\tau$ share determinant self-twist group $S$, and each restriction has $|S|$ constituents of degrees $\rho(1)/|S|$ and $\tau(1)/|S|$. For paired blocks of $X$ and $M$ with equal defect, paired constituents $\chi,\psi$ have equal heights. Their $S$-intertwiners and actual returns give $S$-eigenspaces. These supply the mixed $X$-pairing, preserving ordinary $X$-block directions.
\end{proposition}
\begin{proof}
Now put $X=\mathrm{SL}_n^\varepsilon(q)$, $M=N\cap X$ and
$C=\widetilde X/X\cong N/M$. Fix the lower block $b$ and its actual Brauer pair for $X$. Moreover, the $b$-descent retains all parent fibers over $\Irr_0(b)$, including positive-height parents. Pair $\rho,\tau$ by the all-label construction for $\widetilde X$ and the required determinant twists for $C$. For a scalar semisimple $\ell'$-parameter, a nontrivial prime-to-$\ell$ determinant line changes that scalar in $\widetilde X$. Thus the parent self-twist group $S$ is an $\ell$-group. Its lines are trivial at $-1$. In the local monomial group $N$ they multiply $T$-colors, with no permutation sign on $N$. Thus $\rho,\tau$ share self-twist group $S$, where $S$ is
\[
 S=\{\delta\in\Irr(C)\mid \rho\otimes\delta=\rho\}
  =\{\delta\in\Irr(C)\mid \tau\otimes\delta=\tau\},
 \; d=|S|.
\]
The cyclic quotient $C$ makes both restrictions multiplicity-free, with $d$ constituents each. Consequently, their degrees are $\rho(1)/d$ and $\tau(1)/d$. For paired constituents $\chi$ and $\psi$, the all-label equality above gives $v_\ell(\chi(1))=v_\ell(\rho(1))-v_\ell(d)=v_\ell(\tau(1))-v_\ell(d)=v_\ell(\psi(1))$. The paired $X$- and $M$-blocks have equal defect orders, so $\chi,\psi$ have equal heights, using positive-height $\widetilde X$ parents. For the mixed stabilizer of $X$, use $C$-fiber transport and diagonal triples \cite{GMdraft} for $C$. In the parent spaces $V,W$, choose semilinear intertwiners for determinant twist $\delta$. Moreover, retain actual returns on $V,W$ for field and graph actions on $\widetilde X$. Then their common concrete factor set $\alpha$ and $S$-action give the pairing through $\Hom(W,V)^S$. Moreover, in this model, common $S$-eigenvalue directions select $\Hom(W_\lambda,V_\lambda)$, determinant lifts translate both directions for $S$. Indeed, the intertwiners on $V,W$ must share the concrete factor set $\alpha$ and compatible returns on $V,W$. However, equal valuations for $\rho,\tau$ do not imply these $S$-conditions. The ordinary packet for $X$ fixes its Brauer direction. For $T$-scalar sources, an $\ell$-power determinant line reduces trivially modulo $\ell$, so the alignment keeps the $X$ block system. The mixed pair uses $T$-source and direction together.
\end{proof}

\begin{proposition}\label{prop:linear-general-period-source}
Let $e=\operatorname{ord}_\ell(\varepsilon q)>1$, $n=r+ew$, and $\lambda=\chi_\kappa\otimes1$ on $L=\mathrm{GL}_r^\varepsilon(q)\times T^w$. For $e$ within source-theorem ranges, canonical $T$-extensions and relative labels give $I_{\lambda,t}(\eta)$ satisfying $I_{\lambda,t}(\eta)^\sigma=I_{\lambda^\sigma,t^\sigma}(\eta)$ for $\sigma\in\mathcal H_\ell$. Moreover, their height-zero filter is $\bigl(\lvert W_\lambda\rvert/\lvert W_t\rvert\bigr)_\ell\eta(1)_\ell=1$. The actual determinant image preserves $\ell$-heights under restriction.
\end{proposition}
\begin{proof}
Now let $e=\operatorname{ord}_\ell(\varepsilon q)>1$. Here the unipotent core source has $n=r+ew$ and an $e$-core $\kappa$ of size $r$.
Its natural-module realization is
\[
 L=\mathrm{GL}_r^\varepsilon(q)\times T^w,
 \; \lambda=\chi_\kappa\otimes1,
 \; A=(T_\ell)^w,
 \; N_{\widetilde X}(L)_\lambda/L\cong C_e\wr\mathfrak S_w.
\]
Here $T$ is the cyclic torus in the $e$-dimensional model, and
phase acts on $T_\ell$ by the $\varepsilon q$ power. For unitary $L$, the signed $e$ differs from $L$'s algebraic split-Levi period. For $e$, \cite[Section 7]{TangFurtherAM} applies in its stated range, including $\ell=3$ by Proposition 7.6. For $\theta=\bigotimes_i\theta_i\in\Irr(A)$, let $O$ run over phase-orbits with length $d_O$ and total
multiplicity $m_O$. Move each color in $O$ to its reference via the actual $e$-phase lift. Then the stabilizer of $\theta$ has type
$W_\theta\cong\prod_O(C_{e/d_O}\wr\mathfrak S_{m_O}).$
Here $m_O$ counts the whole orbit. Since $e\mid\ell-1$, extension and relative $W_\theta$-character calculations apply to $W_\theta$. Moreover, the $e$-phase lifts and returns remain in $L$-source group. Put
$K=\mathrm{GL}_r^\varepsilon(q)\times(T_{\ell'})^w$. For a source model with projection
$N_{\widetilde X}(L)_\theta\xrightarrow{\operatorname{pr}_0}
\mathrm{GL}_r^\varepsilon(q)$ extending the core projection on $L$,
set
$\Lambda_\theta=(\chi_\kappa\circ\operatorname{pr}_0)\widehat\theta.$
Thus this extends $\lambda\theta$. Rationality of $\chi_\kappa$ and uniqueness of $\widehat\theta$ give
$\Lambda_\theta^\sigma=\Lambda_{\theta^\sigma}$. Moreover, an overall linear twist of $\widetilde X$ is restricted to $N_{\widetilde X}(L)_\theta$, transport follows its Galois conjugate. For $\eta\in\Irr(W_\theta)$,
$J_{\theta,\eta}
  =\operatorname{Ind}_{N_{\widetilde X}(L)_\theta}^{N_{\widetilde X}(L)}
                  (\Lambda_\theta\eta),\;
 J_{\theta,\eta}^\sigma=J_{\theta^\sigma,\eta}
                 \;(\sigma\in\mathcal H_\ell),$
with relative labels read after $\theta$'s actual transport. If $\operatorname{pr}_0$ is unavailable, construct source intertwiners for $L$ separately, denote the global packet by $I_{\lambda,t}(\eta)$.
Moreover, its required formula is
$I_{\lambda,t}(\eta)^\sigma=I_{\lambda^\sigma,t^\sigma}(\eta)$
under the same relative normalization for $L$. For $L$ in range, height-zero means
$\bigl(\lvert W_\lambda\rvert/\lvert W_t\rvert\bigr)_\ell\eta(1)_\ell=1$. However, fixedness of $\eta$ gives neither normalization for $I_{\lambda,t}(\eta)$ nor equal mixed factors without compatible $I_{\lambda,t}(\eta)$ choices and mixed operators.

Since $e>1$, the order $|\widetilde X/X|=q-\varepsilon$ is prime
to $\ell$. Cyclic Clifford restriction preserves each parent $\ell$-valuation and preserves height on $X$ for compatible defects. For $N$, use its determinant image
$N/(N\cap X)\leq\widetilde X/X$, without assuming surjectivity. Use $N$-image parent fibers. Then $S$ and semilinear factor $\alpha$ match on both sides, giving $X$-descent with constituent directions and an $X$-block anchor.
For nonscalar sources, $\ell'$-self-twists use grading on $L$ and Lemma~\ref{lem:A-auxiliary-descent}. For the actual normalizer $N$, use \eqref{eq:A-actual-normalizer-det} and the geometric pair \eqref{eq:A-final-geometric-correspondence}.
\end{proof}

\begin{proposition}\label{prop:linear-jordan-label-heights}
For $e>1$ in the general-period packet, write $m_0$ for the trivial-color multiplicity and $m_O$ for multiplicities of nontrivial phase orbits $O$. Then $W_\theta\cong(C_e\wr\mathfrak S_{m_0})\times\prod_O\mathfrak S_{m_O}$. The paired $\widetilde X$ and local characters have height $v_\ell(\bigl(\lvert W\rvert/\lvert W_\theta\rvert\bigr))+v_\ell(\eta(1))$, and coefficient Galois transport sends $(\theta,\eta)$ to $(\theta^\sigma,\eta)$ with the same runner convention for $W_\theta$.
\end{proposition}
\begin{proof}
Retain the core source with $e>1$ and $n=r+ew$. Put
$b=v_\ell((\varepsilon q)^e-1)$, so $T_\ell\cong C_{\ell^b}$.
Every nontrivial color of $T_\ell$ has phase-orbit length $e$.
Indeed, if a color of order $\ell^j$ is fixed by the $d$th phase
power, then $\ell\mid(\varepsilon q)^d-1$ and $e\mid d$.
Conversely, the $e$th phase power fixes it modulo $\ell^j$. Let
$m_0$ be the trivial-color multiplicity and $m_O$ the total multiplicity of an orbit $O$. Thus
$m_0+\sum_Om_O=w,\;
 W_\theta\cong(C_e\wr\mathfrak S_{m_0})\times\prod_O\mathfrak S_{m_O}.$
If $\sigma$ raises the $\ell^b$th roots to the $u$th power, then
$W_{\theta^\sigma}=W_\theta$ as actual subgroups, since $u$ is
invertible modulo $\ell^b$. The nontrivial orbits are relabelled
$O\mapsto O^u$. In the natural-module model for $t$, the dual centralizer is
$C_{\widetilde X^*}(t)^F\cong
 \mathrm{GL}_{r+em_0}^\varepsilon(q)
       \times\prod_O\mathrm{GL}_{m_O}^{\varepsilon^e}(q^e).$
For the first factor, take $\alpha_0$ with $e$-core
$\kappa$ and $e$-quotient $\boldsymbol\nu_0$, which labels the first factor of $\eta\in\Irr(W_\theta)$. On the other factors take $\alpha_O=\nu_O\vdash m_O$. Thus core-quotient reconstruction gives $|\alpha_0|=r+em_0$. For $t$, use packet and block classification \cite[Proposition 7.3]{TangFurtherAM} for $\alpha_0,\alpha_O$ in its stated range. These $\alpha_0,\alpha_O$ label the required characters. However, counting $\alpha_0,\alpha_O$ cannot establish block membership. Set $k=\lfloor r/e\rfloor$. The
hooks of $\alpha_0$ divisible by $e$, divided by $e$, give the hook multiset of $\boldsymbol\nu_0$. There are $m_0$ such hooks.
If $\eta_0$ is labelled by $\boldsymbol\nu_0$, then
$\eta_0(1)=\frac{m_0!}{\prod_i\prod_{h\in\nu_0^{(i)}}h}.$
For $\alpha_0,\alpha_O$, signed hooks and valuation lifting give
$v_\ell(\chi_{\alpha_0}(1))
 =kb+v_\ell((k+m_0)!)-v_\ell(m_0!)+v_\ell(\eta_0(1)),\allowbreak{}$ $v_\ell(\chi_{\alpha_O}(1))=v_\ell(f^{\nu_O}).$
For $\alpha_0$, the group-order numerator has $k+m_0$
factors indexed by multiples of $e$, while the hook denominator has
$m_0$. Each contributes $b$ plus the valuation after division by
$e$. The other factors over $q^e$ have split signed period one. Consequently $\alpha_O$ gives the Specht valuation $v_\ell(f^{\nu_O})$. Their group-order valuations are respectively
$(k+m_0)b+v_\ell((k+m_0)!),\;
 m_Ob+v_\ell(m_O!).$
Substitute these $\ell$-valuations in the Jordan formula. For $\rho_{\theta,\eta}$ and local core-source
character $J_{\theta,\eta}$, cancellation gives
\refstepcounter{equation}\label{eq:A-global-all-label-height}$v_\ell(\rho_{\theta,\allowbreak{}\eta}(1))
 =v_\ell(|\widetilde X|)-wb-v_\ell(|W_\theta|)+v_\ell(\eta(1)),\allowbreak{}$ \refstepcounter{equation}\label{eq:A-local-all-label-height}$v_\ell(J_{\theta,\allowbreak{}\eta}(1))
 =v_\ell(|N_{\widetilde X}(L)|)-wb-v_\ell(|W_\theta|)+v_\ell(\eta(1)).$
The core character of $L$ has defect zero, while $|A||W|_\ell$ is the specified defect order. Hence
$v_\ell(\bigl(\lvert W\rvert/\lvert W_\theta\rvert\bigr))+v_\ell(\eta(1))$ gives both heights, height zero means
$\bigl(\lvert W\rvert/\lvert W_\theta\rvert\bigr)_\ell\eta(1)_\ell=1.$
The calculation covers every $\eta$. However, exhausting height-zero $\widetilde X$ characters requires stated source classification. The $\eta$-formula excludes some positive-height $\widetilde X$ characters of the upper block. Under $t$-series Galois--Jordan normalization, partitions follow $O\mapsto O^u$ with their colors. The $W_\theta$
relative coefficients are fixed by $\mathcal H_\ell$, since their
values lie in $\mathbb Q(\zeta_e)$ or are rational Specht values for $\eta$. Thus the same labels give
$\rho_{\theta,\eta}^\sigma=\rho_{\theta^\sigma,\eta}$ and
$J_{\theta,\eta}^\sigma=J_{\theta^\sigma,\eta}$. The packet for $\theta$ fixes runner and phase conventions. For $W_\theta$, use its specified runner permutation.
\end{proof}

\begin{lemma}\label{lem:linear-determinant-irreducibility}
For $e>1$ and positive weight, the global parent $\rho$ and local parent $\tau$ have no nontrivial self-twists by $\Irr(\widetilde X/X)$. Thus $\rho|_X$ and $\tau|_{N\cap X}$ are irreducible. For $\widetilde X$, free upper block orbits identify $\rho,\tau$ uniquely over blocks. For lower mixed $h$, an equivariant upper correspondence transports $h$ by a common restoring line $\delta_h$ on both sides.
\end{lemma}
\begin{proof}
Keep $e>1$ and positive weight. Then $C=\widetilde X/X$ has order $q-\varepsilon$, prime to $\ell$.
In the active torus model, each $T$ maps onto $C$. For linear $\widetilde X$, this is the field norm. For $\widetilde X$ unitary, the odd-$e$ torus is $\mathrm{GU}_1(q^e)$ and the even-$e$ torus is
$\mathrm{GL}_1(q^e)$ with the stated unitary determinant. For $\mathrm{GL}_1(q^e)$, use surjectivity from \cite[Section 7.6]{TangFurtherAM}. Since $C$ has $\ell'$-order, the image of $T_\ell$ is trivial. Hence $T_{\ell'}$ already maps onto $C$.
Let $\rho$ lie in the unipotent block with $\ell$-parameter $t$, semisimple, and let $\delta\in\Irr(C)$. Twisting $\rho$ by $\delta$ multiplies $t$ by a central $\ell'$-element $z_\delta$ in the dual group. If $\rho\otimes\delta=\rho$, the parameters $t$ and $tz_\delta$ are conjugate. Their $\ell'$-parts are respectively $1$ and $z_\delta$, so $z_\delta=1$ and $\delta=1$. Thus $\rho$ has no self-twist by nontrivial $\delta$.

For a local source character $\tau$, every constituent of $\tau$ restricted to the source has trivial $T_{\ell'}^w$ action. If $\tau\otimes\delta|_N=\tau$, comparison on an active $T_{\ell'}$ gives $\delta\circ\det=1$ there. The surjectivity of $T_{\ell'}\to C$ forces $\delta=1$. Hence $\tau$ has no self-twist by nontrivial $\delta$. Both arguments remain valid for $\rho,\tau$ after a fixed determinant twist of $\rho,\tau$. As $C$ is cyclic, Clifford theory gives $\rho|_X$ irreducible and $\tau|_{N\cap X}$ irreducible.
Determinant lines move upper $\widetilde X$ blocks freely. On local source blocks, $T_{\ell'}$ characters move freely. By \cite[Lemma 7.4]{TangFurtherAM}, for $X$ and $N\cap X$ free block-orbit restriction yields $\rho$ or $\tau$ as unique parent of a lower $X$ or $N\cap X$ constituent. Hence $\rho,\tau$ descend without choosing constituents. For $\rho,\tau$, compare field--graph intertwiners via \eqref{eq:A-final-geometric-correspondence} for $\rho,\tau$. It also compares mixed factors for $\rho,\tau$. Use \eqref{eq:A-geometric-exact-field-comparison} for exact field comparison of $\rho,\tau$.
For a lower mixed return $h$, the determinant orbit provides a line $\delta_h$ with $\rho^h=\rho\otimes\delta_h$. Since $\rho$ has no nontrivial self-twist, $\delta_h$ is unique. If the correspondence respects $h$ and determinant twists $\delta$, this equality gives $\tau^h=\tau\otimes\delta_h|_N$. Thus both parents use $\delta_h$. The actual intertwiners and returns for $\rho,\tau$ enter the factor-set comparison for $\rho,\tau$. For $w=0$, use the defect-$0$ identity on the actual normalizer $N$.
\end{proof}

\begin{lemma}\label{lem:linear-defect-centralizer-determinant}
Let $R=(T_\ell)^w\rtimes P$, where $w>0$, $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$ and $e>1$. With $C=\widetilde X/X$, one has $\det C_{\widetilde X}(R)=C$ and $N_{\widetilde X}(R)=N_X(R)C_{\widetilde X}(R)$. In particular, $N_{\widetilde X}(R)$ has determinant quotient $C$. For $R$, free block orbits under $\Irr(C)$ restrict compatibly with the chosen $R$ Brauer pairs. \end{lemma} \begin{proof} Use the defect model
$R=A\rtimes P,\; A=(T_\ell)^w,\;
 P\in\operatorname{Syl}_\ell(\mathfrak S_w).$
Every element of $R$ has determinant one, since $C$ has
$\ell'$-order. Take a $P$-orbit $O$ of active blocks, of size
$\ell^a$. For $t\in T$, place $t$ on each block of $O$ and identity on blocks outside $O$, including active and core blocks. Thus $z_O(t)$
centralizes $A$ by commutativity and centralizes $P$ because its entries are constant on $O$. Moreover,
$\det z_O(t)=\det_T(t)^{\ell^a}.$
The determinant on $T$ is surjective, and raising to $\ell^a$ is
an automorphism of $C$. Hence \refstepcounter{equation}\label{eq:A-actual-normalizer-det}\[
 \det C_{\widetilde X}(R)=C,\;
 N_{\widetilde X}(R)/N_X(R)\cong C,\;
 N_{\widetilde X}(R)=N_X(R)C_{\widetilde X}(R).
\] For this, let $n\in N_{\widetilde X}(R)$ and choose $c\in C_{\widetilde X}(R)$ with $\det c=\det n$. Then $nc^{-1}\in N_X(R)$. One $P$-orbit suffices for any $w>0$. Let $b_R$ be the actual upper $R$ Brauer correspondent. Determinant twisting by $\Irr(C)$ commutes with block induction. Since $\Irr(C)$ acts freely on the global $\widetilde X$ block, Brauer's first main theorem gives $b_R$ a free action of $\Irr(C)$ by uniqueness. Thus restrict to $N_X(R)$ via free block-orbit restriction, using $C$. Upper and lower Brauer pairs for $R$ retain the lower block anchor under $X$. Thus descent uses $N_{\widetilde X}(R)/N_X(R)$.
\end{proof}

\begin{lemma}\label{lem:linear-source-quotient-normalizer}
In the split-quotient source realization $V/K=Q=A\rtimes W$, let $W=C_e\wr\mathfrak S_w$, $R=A\rtimes P$ and $P\in\operatorname{Syl}_\ell(W)$. Its normalizer quotient is $J=N_Q(R)$, and the relative color stabilizer is $N_{W_\theta}(P)$. Every relevant $W$-orbit has one $N_W(P)$-orbit of representatives whose stabilizer contains $P$, consequently local $J$ labels come from maps $\Irr_{\ell'}(W_\theta)\to\Irr_{\ell'}(N_{W_\theta}(P))$.
\end{lemma}
\begin{proof}
For the split-quotient source $V/K$, put
\[
 V=N_{\widetilde X}(L),\;
 K=\mathrm{GL}_r^\varepsilon(q)\times(T_{\ell'})^w,
 \; Q=A\rtimes W,\; W=C_e\wr\mathfrak S_w.
\]
Phase and permutation lifts give $V/K\cong Q$. A
phase lift $v$ has $v^e$ in the remaining $\ell$-torus, fixed by
the phase. Since $e>1$, the integer $\varepsilon q-1$ is invertible
modulo $\ell^b$, so this fixed element is $1$. The permutation lifts give the remaining $Q$ relations. The quotient $V/K$ requires the actual unitary returns in $K$. Otherwise, use the earlier nonsplit $V$ model.

The defect-zero core character $\chi_\kappa$ extends via projection. Thus characters are
$\chi_\kappa\otimes\operatorname{Inf}_Q^V\gamma$, with
$\gamma\in\Irr(Q)$. Their height is zero exactly when
$\ell\nmid\gamma(1)$. For $R=A\rtimes P$, put $J=N_Q(R)$. The
normalizer calculation gives
$J=A\rtimes N_W(P),\;
 N_W(P)=(C_e^w)^P\rtimes N_{\mathfrak S_w}(P).$
Indeed, a phase-permutation pair normalizes $P$ exactly when its permutation normalizes $P$ and its phase vector is $P$-orbit constant. For the actual $V$ source, the quotient is
$N_V(R)/C_K(R)\cong J,\;
 C_K(R)=\mathrm{GL}_r^\varepsilon(q)\times((T_{\ell'})^w)^P.$
The restricted source character remains $\chi_\kappa\otimes1$,
irreducible of defect zero. By \cite[Theorem 3.1]{TangFurtherAM}, for $\chi_\kappa\otimes1$ block and intermediate-group transport for $R$ hold under the stated hypotheses. For $\theta\in\Irr(A)$, Clifford
theory gives
$\gamma_{\theta,\eta}
  =\operatorname{Ind}_{A\rtimes W_\theta}^{Q}(\widehat\theta\eta),
 \; \gamma_{\theta,\eta}(1)=\bigl(\lvert W\rvert/\lvert W_\theta\rvert\bigr)\eta(1).$
The degree is prime to $\ell$ exactly when $W_\theta$ contains a
Sylow subgroup and $\eta(1)$ is prime to $\ell$. Choose a conjugate
with $P\leq W_\theta$, so the colors are constant on $P$-orbits.
Two such $W$-conjugate colors lie in one $N_W(P)$-orbit. Indeed, if $\theta'=\theta^g$ with $P\leq W_\theta\cap W_{\theta'}$, then $P^g$ and $P$ are Sylow subgroups of $W_{\theta'}$. Choose $k\in W_{\theta'}$ with $(P^g)^k=P$. Thus $gk\in N_W(P)$ and $\theta^{gk}=\theta'$, as required. The local stabilizer is $N_{W_\theta}(P)$, with
character formula
$j_{\theta,\beta}
  =\operatorname{Ind}_{A\rtimes N_{W_\theta}(P)}^{J}
                  (\widehat\theta\beta).$
Consequently the $J$ character problem reduces to compatible maps
$\Irr_{\ell'}(W_\theta)\xrightarrow{f_\theta}\Irr_{\ell'}(N_{W_\theta}(P)).$
The construction below gives $f_\theta$ character-level labels. Accordingly, to lift $f_\theta$ labels to triples, the later $V$ common-operator construction must give mixed $R$-associated representations and block transport on $V$.
\end{proof}

\begin{proposition}\label{prop:linear-relative-core-tower}
Let $p$ be odd and $H_m=N_{\mathfrak S_m}(P_m)$ for $P_m\in\operatorname{Syl}_p(\mathfrak S_m)$. Then the $p$-core tower gives a bijection $\Irr_{p'}(\mathfrak S_m)\xrightarrow{F_m}\Irr_{p'}(H_m)$. For $e\mid p-1$, the maps $F_m$ induce relative wreath-product bijections $f_\theta$ and the character pairing $\gamma_{\theta,\eta}\mapsto j_{\theta,f_\theta(\eta)}$, equivariant under $\mathcal H_p$ and phase-color automorphisms. In $W_\theta$, permutations of equal factors commute.
\end{proposition}
\begin{proof}
For $p=\ell$ in this coefficient calculation, write $m=\sum_{k\geq0}m_kp^k$, with $0\leq m_k<p$, and choose
$P_m\in\operatorname{Syl}_p(\mathfrak S_m)$ and put
$H_m=N_{\mathfrak S_m}(P_m)$. Then the symmetric-group construction \cite[Section 2]{BrunatNathAlternating} gives
$H_m/P_m'\cong\mathfrak S_{m_0}\times
     \prod_{k\geq1}(Y^k\wr\mathfrak S_{m_k}),\;
 Y=C_p\rtimes C_{p-1}.$
Thus the $p'$-degree characters of $H_m$ inflate from this quotient. The $p$ irreducible characters of $Y$ comprise $p-1$ linear characters and one of degree $p-1$. Their values lie in $\mathbb Q(\zeta_{p-1})$, fix the $Y$ character order below. For a partition $\lambda\vdash m$, one has $p'$-degree exactly when row $k$ of its
$p$-core tower has total size $m_k$. Thus each row entry has size $<p$. The row-zero partition labels
$\mathfrak S_{m_0}$, while an address $(j_1,\ldots,j_k)$ on row
$k$ labels the color $\xi_{j_1}\otimes\cdots\otimes\xi_{j_k}$ of
$Y^k$. For $F_m$, core-quotient reconstruction and $Y^k$ wreath-product Clifford theory give
$\Irr_{p'}(\mathfrak S_m)\xrightarrow{F_m}\Irr_{p'}(H_m).$
The local values lie in $\mathbb Q(\zeta_{p-1})$, by rational Specht factors for $H_m$ and tensor-permutation induction on $H_m$. Both sides are fixed by $\mathcal H_p$. Use the same $F_m$ on equal-size factors, transporting standard $H_m$ Sylow models by conjugation. Transporters for $H_m$ differ by local conjugation, hence give $F_m$. For $W=C_e\wr\mathfrak S_m$, with $e\mid p-1$, write
the phase base as $B_0=C_e^m$. Then
$N_W(P_m)=B_0^{P_m}\rtimes H_m$. Choose a height-zero color on $P_m$-orbits, with value $c_O$ on $O$. If $|O|=p^k$, its restriction to the diagonal $C_e$ has value
$c_O^{p^k}=c_O$. Thus global invariant colors match local $P_m$ colors. For total color size $m_c$, the global stabilizer is
$\prod_c\mathfrak S_{m_c}$ and the local stabilizer is
$\prod_cN_{\mathfrak S_{m_c}}(P_c)$. For $W$, use the map \[
 \operatorname{Ind}_{B_0\rtimes\prod_c\mathfrak S_{m_c}}^W
              (\theta\otimes\boxtimes_c\chi_{\lambda_c})
 \ \longmapsto\ 
 \operatorname{Ind}_{B_0^{P_m}\rtimes\prod_cN_{\mathfrak S_{m_c}}(P_c)}^{N_W(P_m)}
              (\theta|_{B_0^{P_m}}\otimes\boxtimes_cF_{m_c}(\chi_{\lambda_c})).
\]
Inertia extensions on $W$ are trivial on permutations. For $W$, Sylow fusion and $P_m$-invariant colors give representative independence for $W$ and exhaustion on both sides. For $C_e$, phase values and coefficients are $\mathcal H_p$-fixed, so the induced $W$ correspondence is $\mathcal H_p$-equivariant. It commutes with $W$ phase-color automorphisms. Equal factors use $F_m$, so their permutations commute with $F_m$. Apply this map to $C_e\wr\mathfrak S_{m_0}$ and
$F_{m_O}$ to each other factor to obtain $f_\theta$. Galois sends
$\theta$ to $\theta^u$ but keeps the actual stabilizer $W_\theta$, the relative coefficients remain fixed. Thus
$\gamma_{\theta,\eta}\mapsto j_{\theta,f_\theta(\eta)}$ is the $Q$ character-level Galois map. For $V$, compare field--graph returns and $V$ projective factors.
\end{proof}

\begin{lemma}\label{lem:linear-relative-sign-squares}
By construction, $F_m(\chi_{\lambda'})=F_m(\chi_\lambda)\operatorname{sgn}|_{H_m}$ in the balanced runner convention for $p$. The global and local sign intertwiners $U,V_0'$ share a genuine square $aI$. Then tensoring $U,V_0'$ over equal factors gives common factor $\alpha(g,h)=\prod_i a_i^{s_i(g)(\pi_gs(h))_i}$, retaining each square $a_i$.
\end{lemma}
\begin{proof}
For sign compatibility of $F_m$, put $s=(p-1)/2$ and write
$\zeta_j$, with $j$ modulo $p-1$, for the linear characters of
$Y$. Its permutation sign is $\zeta_s$. Label the nonlinear
character $\xi_s$, and choose
$\xi_j=\zeta_j,\; \xi_{p-1-j}=\zeta_{s+j}
                   \;(0\leq j<s).$
Then $\xi_j\otimes\operatorname{sgn}|_Y=\xi_{p-1-j}$. In the balanced runner convention \cite[Sections 3--4]{BrunatNathAlternating}, transposing $\lambda$ reverses tower addresses of $\lambda$ and transposes its row partitions. On $Y^k\wr\mathfrak S_{m_k}$, the sign multiplies $Y$ signs by the outer sign, since $p^k$ is odd. Therefore
$F_m(\chi_{\lambda'})=F_m(\chi_\lambda)\operatorname{sgn}|_{H_m}.$
For $C_e\wr\mathfrak S_m$, the uniform phase line $\Omega_\omega$
multiplies every base color by $\omega$. Its local restriction agrees, since $\omega^{p^k}=\omega$. Outer sign transposes each Specht partition $\lambda_c$. These types generate linear characters of $C_e\wr\mathfrak S_m$, so the relative map satisfies
$f_W(\chi\nu)=f_W(\chi)\nu|_{N_W(P_m)}
                       \;(\nu\text{ linear}).$

For self-conjugate $\lambda$, take a sign intertwiner $U$ and local intertwiner $V_0$. Use the common field fixed by $\mathcal H_p$'s finite image. By Schur's lemma, $U^2=aI$ and $V_0^2=bI$. Eigenvalues of $U,V_0$ distinguish alternating restriction branches. For $\sigma$, their Galois exchange signs are $\sigma(\sqrt a)/\sqrt a$ and
$\sigma(\sqrt b)/\sqrt b$. For $\lambda$, same-label comparison \cite[Section 5]{BrunatNathAlternating} equates signs. Hence
$c=\sqrt a/\sqrt b$ is fixed by the relevant $\mathcal H_p$-image. Replacing
$V_0$ by $V_0'=cV_0$ gives
$(V_0')^2=U^2=aI,$
with $U,V_0'$ fixed in the stated model for $\mathcal H_p$. This uses one common scaling, neither $\sqrt a$ nor $\sqrt b$ need be Galois-fixed. The square $a$ need not equal $1$. For example, at $p=m=3$ the rational sign intertwiner has square
$-3I$. For repeated factors, use identical $U_i,V_i'$ models and intertwiners. If $g$ permutes factors by $\pi_g$ with sign self-twist at output $i$ with exponent $s_i(g)\in\{0,1\}$,
set
$T_g=(\bigotimes_iU_i^{s_i(g)})\Pi_g,
 \; T'_g=(\bigotimes_i(V_i')^{s_i(g)})\Pi'_g.$
Tensor flips give one factor for $U_i,V_i'$, namely
$\alpha(g,h)=\prod_i a_i^{s_i(g)(\pi_gs(h))_i}.$
Thus the allowed permutation preserves squares $a_i$ of equal labels.
For distinct pairs $\lambda,\lambda'$, inverse identifications have two-step return $1$. The sign and permutation calculation for $U_i,V_i'$ uses ordinary tensor products of $U_i,V_i'$. Moreover, field and graph operators on $U_i,V_i'$ use the actual $U_i,V_i'$ returns.
\end{proof}

\begin{proposition}\label{prop:linear-active-core-block-pair}
Let $Q=A\rtimes(C_e\wr\mathfrak S_w)$ have faithful action on the normal $p$-group $A$, let $R=A\rtimes P$ be a Sylow $p$-subgroup, and put $J=N_Q(R)$. For the associated $Q,J$ system, active traces agree on every $p'$-test centralizing $R$. Thus the mixed $Q,J$ pair has intermediate-block relation. Core $\chi_\kappa$ is identical and defect zero, tensoring $\chi_\kappa$ with both endpoints preserves $Q,J$ relations, mixed comparisons, actual returns for $R$.
\end{proposition}
\begin{proof}
In $Q=A\rtimes(C_e\wr\mathfrak S_w)$ the relative action on $A$ is faithful, hence $C_Q(A)=A$. The source's argument gives a unique $p$-block. Every defect contains the normal $p$-group $A$, and distinct $p$-blocks would have orthogonal nonzero $kA$ Brauer images as block idempotents, whereas $kA$ has only one block. For $R=A\rtimes P$ and $J=N_Q(R)$ the same reasoning uses $R\lhd J$ and $C_J(R)\leq A$ to give a unique $J$ base block. These $Q,J$ anchors alone do not imply $Q,J$ intermediate-group relations. Let $Q\lhd Y$ and $H=N_Y(R)$, so that $Y=QH$ by the Frattini argument. An automorphism $\beta$ of $Q$ fixing $A$ pointwise satisfies $x^{-1}\beta(x)\in C_Q(A)=A$ for every $x\in Q$. Moreover, $\beta\mapsto(x\mapsto x^{-1}\beta(x))$ embeds these automorphisms into the $p$-group $A^Q$. Composition becomes pointwise multiplication because each $\beta$ fixes $A$. Thus every $p'$-automorphism of $Q$ fixing $A$ is trivial. In particular, a $p'$-element $x\in H$ with $R\in\operatorname{Syl}_p(C_Q(x))$ centralizes $R$, hence $A$, and therefore lies in $C_Y(Q)$.

Assume that $\gamma\in\operatorname{Irr}_{p'}(Q)$ and $\beta\in\operatorname{Irr}_{p'}(J)$ have the specified common defect group $R$, and that their associated projective $Q,J$ representations share a factor set and $C_Y(Q)$ scalars and matching mixed comparisons for $Q,J$. If $z$ is the common scalar at $x$, the two normalized traces are $|Q|_{p'}z$ and $|J|_{p'}z$. Since $\bigl(\lvert Q\rvert/\lvert J\rvert\bigr)$ is the number of Sylow $p$-subgroups of $Q$, one has $\bigl(\lvert Q\rvert/\lvert J\rvert\bigr)\equiv1\pmod p$. Hence the traces agree in $k$. Under the remaining hypotheses of \cite[Theorem 4.4]{NavarroSpath}, the $Q,J$ pair satisfies $R$ intermediate-block relations. The criterion leaves $Q,J$ representations and mixed comparisons unconstructed. For $V$, both share defect-zero core $\chi_\kappa$, namely
$V=X_0\times V_{\mathrm{act}},\;
 N_V(R)=X_0\times N_{V_{\mathrm{act}}}(R).$
Moreover, specified actual lifts preserve the $V$ decomposition after correction if needed. Let $S_g$ be the core semilinear operator and $U_g,U'_g$ be active operators. All share $\sigma_g$ and one coefficient field. Thus $g$ tensors are well defined, namely $\sigma_g$ acts equally on scalars. For $\alpha_0(g,h)$ as core factor and $\alpha(g,h)$ as both active factors,
$\mathcal P_g=S_g\otimes U_g,\;
 \mathcal Q_g=S_g\otimes U'_g$
have the common factor $\alpha_0\alpha$. Their mixed comparisons are $\mu_g^0\mu_g$ and $\mu_g^0\mu'_g$. Consequently equality of $\mu_g$ and $\mu'_g$ survives tensoring with $S_g$. The core factor $\alpha_0$ and mixed phase match, neither equals $1$ necessarily. A true return $(c_0,c_{\mathrm{act}})$ retains the same core matrix $\rho_\kappa(c_0)$ on both sides and actual $U_g,U_g'$ return matrices. For a quotient of $V$, its kernel must act identically before $\mathcal P_g,\mathcal Q_g$ descend.

For trace-test $x$, both traces acquire the same multiplier
$\frac{|X_0|_{p'}\operatorname{tr}(S_x)}{\chi_\kappa(1)_{p'}}.$
Thus active trace equality survives via $S_x$.
Here $R$ acts trivially on the core, nontrivial $A$ weights independently distinguish active spaces. Thus $V$ and $N_V(R)$ decompose as displayed, $V$ and $N_V(R)$ have identical core factors. The character $\chi_\kappa$ has defect zero, with DGN character $\chi_\kappa$. Thus the core Brauer pair for $R$ is unchanged, tensoring with the active $R$ pair selects the $V$ and $N_V(R)$ blocks. Use the same $S_g$ after common internal correction preserving the $V$ decomposition. For $V$, its factor and central scalar match, $S_g$ mixed comparisons do too. If $S_x$ is nonscalar, retain its trace. Thus $V$ trace criterion gives block relation for $V$ and $N_V(R)$, with actual returns.
\end{proof}

\begin{lemma}\label{lem:linear-uniform-power-returns}
Let $A=(C_{p^b})^w$, $W=C_e\wr\mathfrak S_w$ and $e\mid p-1$. For a $P$-invariant color $\theta$ with $P\in\operatorname{Syl}_p(W_\theta)$, uniform color-power restorers $w_u$ can be chosen multiplicatively in $N_W(P)$. The difference from an actual $W$ phase is a zero-color phase $z_0$, whose scalar $\prod_c c(v^k)^{n_c}$ agrees on both sides for $\theta$.
\end{lemma}
\begin{proof}
For the uniform-power action, write $A=(C_{p^b})^w$ and $W=C_e\wr\mathfrak S_w$, with $P\in\operatorname{Syl}_p(\mathfrak S_w)$ and $e\mid p-1$. Let $\theta\in\operatorname{Irr}(A)$ be $P$-invariant, and suppose that $P$ is also Sylow in $W_\theta$. Each nontrivial $\langle a\rangle$-orbit $O$ of colors has length $e$. Choose a representative $c_O$ and conjugate $\theta$ by phases constant on $P$-orbits, so that coordinates in $O$ all have color $c_O$. These phases normalize $P$, while color $0$ remains unchanged. Thus its stabilizer in $W$ is $C_e\wr\mathfrak S_{m_0}$ and the stabilizer on $O$ is $\mathfrak S_{m_O}$.

Let $U_\theta$ consist of the units modulo $p^b$ for which $\theta^u$ is $W$-conjugate to $\theta$. Thus $u\in U_\theta$ permutes nontrivial color orbits $O$ and preserves coordinate multiplicities. For each $O$, the unique phase index satisfies
\[
 c_O^u=c_{O^u}^{a^{j(u,O)}},\; a=\varepsilon q,\;
 j(uv,O)=j(u,O)+j(v,O^u)\pmod e.
\]
Because $P$ is Sylow in $W_\theta$, its orbit-size distribution on an $O$-block is determined by $m_O$. Hence $O$ and $O^u$ have matching $P$-orbits of each size. Match their $k$th orbits in coordinate order, apply $j(u,O)$ throughout each orbit. On zero-color $P$-orbits, use the identity. Then $w_u\in N_W(P)$ transport $\theta^u$ back to $\theta$. The phase identity and matching make $w_u$ multiplicative under right-action convention in $W$.

For $\eta\in\operatorname{Irr}_{p'}(W_\theta)$, let $f_\theta(\eta)$ be its local coefficient. For $u\in U_\theta$ stabilizing $\eta,f_\theta(\eta)$, use identical tensor flips for $\eta$ and $f_\theta(\eta)$ on permuted equal-label factors. With $w_u$ and the canonical extension of $\theta$ to its inertia group, flips give $\eta,f_\theta(\eta)$ transport on Clifford-induced spaces. For $v$ an actual torus power and $\sigma$ a coefficient automorphism acting on $\mu_{p^b}$ by $u_\sigma$, the color exponent is $vu_\sigma$. This treats uniform-power action on $Q$. For additional phases and permutations of $Q$, use \eqref{eq:A-nonsplit-actual-source-operator} and tensor-cycle identity \eqref{eq:A-source-tensor-cycle-trace} for $Q$. The $Q$ field--graph cross relations use \eqref{eq:A-nonsplit-graph-field-matrices} for $Q$. Thus internal returns are retained before $Q$.

Suppose the true field return in $Q$ is $z=v_{\mathrm{all}}^k$, the product of $k$th phase powers on active $Q$ coordinates. Standard restoration for $a^k$ uses the $a^k$ phase on nonzero colors, $0$ uses identity. Thus the difference is
$z_0=z w_{a^k}^{-1}=v_0^k,$
the uniform phase on color $0$ coordinates. If its coefficient has sizes $n_c$ at phase character $c$, its scalar is
$\omega_\eta(z_0)=\prod_c c(v^k)^{n_c}.$
The relative correspondence preserves phase colors $c$. On a local $P$-orbit of size $p^i$, the uniform phase contributes $c(v^k)^{p^i}=c(v^k)$, since $e\mid p-1$. Consequently the local coefficient has scalar $\omega_\eta(z_0)$, which need not be $1$. In particular, the actual unitary relation $u^{2f}=v_{\mathrm{all}}^2$ retains it, cyclic scalar correction for $u$ alone leaves cross relations with $\sigma$ or other automorphisms open.
\end{proof}

\begin{lemma}\label{lem:linear-quadratic-field-graph}
Let $q=r^f\equiv-1\pmod3$ and $K=\mathbb F_{q^2}$. In the trace-form realization, $u=\tau\phi$, with $\tau(x)=x^q$ and $\phi(x)=x^r$, satisfies $u^f=1$ and acts by the $qr$-power on the torus. Graph $\gamma_H$ has square $1$ and commutes with $u$. On the mixed color module for $u$, the exponent is $(qr)^i(-1)^j u_\sigma$. Thus the core comparison uses actual $u,\gamma_H$ returns.
\end{lemma}
\begin{proof}
For the linear case $\ell=3$ and $e=2$, write $q=r^f\equiv-1\pmod3$, where $r$ is the defining prime. Then $r\equiv-1\pmod3$ and $f$ is odd. Put $K=\mathbb F_{q^2}$, and choose a basis of $K/\mathbb F_q$ from $\mathbb F_{r^2}/\mathbb F_r$. On $K$ define $\tau(x)=x^q,\; \phi(x)=x^r,\; u=\tau\phi$. Then $\tau^2=1$ and $\phi^f=\tau$. Since $f$ is odd and $\tau$ commutes with $\phi$, one obtains $u^f=1$ and $u\tau=\tau u$. Write $M_z$ for multiplication by $z\in K^\times$, regarded as an element of $\mathrm{GL}_2(q)$. The semilinear lift $u$ then satisfies
$uM_zu^{-1}=M_{z^{qr}},\; u\tau u^{-1}=\tau.$
Thus the $qr$-power is the action of $u$ on the torus. The field map $\phi$ acts by the $r$-power and differs from $u$ by the inner phase $\tau$. Let $H$ be the Gram matrix of $\operatorname{Tr}_{K/\mathbb F_q}(xy)$ in the chosen basis. Since $f$ is odd, this basis gives nonsingular $H$ symmetric over $\mathbb F_r$. Multiplication is self-adjoint and $\tau$ preserves the trace form, so $M_z^TH=HM_z$ and $\tau^TH\tau=H$. Consequently
\[
 \gamma_H(g)=H^{-1}g^{-T}H,\;
 \gamma_H(M_z)=M_{z^{-1}},\;\gamma_H(\tau)=\tau,
 \;\gamma_H^2=1,\;\gamma_Hu=u\gamma_H.
\]
For odd $r$, choose a nonsquare $d\in\mathbb F_r$ and use the basis $(1,\sqrt d)$. Since $f$ is odd, $d$ remains a nonsquare in $\mathbb F_q$. For $a,b\in\mathbb F_q$, the corresponding matrices are
$M_{a+b\sqrt d}=\begin{pmatrix}a&db\\b&a\end{pmatrix},
 \; H=\begin{pmatrix}2&0\\0&2d\end{pmatrix},
 \;\tau=\begin{pmatrix}1&0\\0&-1\end{pmatrix},$
For $r=2$, choose $u_0\in\mathbb F_4$ with $u_0^2+u_0+1=0$ and use $(1,u_0)$. The matrices for $a,b\in\mathbb F_q$ become
$M_{a+bu_0}=\begin{pmatrix}a&b\\b&a+b\end{pmatrix},
 \; H=\begin{pmatrix}0&1\\1&1\end{pmatrix},
 \;\tau=\begin{pmatrix}1&1\\0&1\end{pmatrix}.$
Use these $M_z,H,\tau$ matrices on active blocks. For $V$, use a symmetric core form over $\mathbb F_r$. Thus block permutations commute with $u$ and $\gamma_H$. In the active quotient $A\rtimes(C_2\wr\mathfrak S_w)$, the actions of $u$ and $\gamma_H$ on $A$ are the $qr$-power and inversion, respectively. Both fix $C_2\wr\mathfrak S_w$ phase and position generators. If $\sigma$ acts on $\mu_{3^b}$ by $u_\sigma$, a mixed word $(u^i\gamma_H^j,\sigma)$ therefore has color exponent
$(qr)^i(-1)^j u_\sigma\pmod{3^b}.$
This is the power model for $u$, with actual relations $u^f=1$ and $\gamma_H^2=1$ retained. For odd $f$, the effective field--graph group is $C_f\times C_2$, the full $3$-part of $f$ is allowed. The paired models for $u,\gamma_H$ share factors, their $u,\gamma_H$ mixed comparisons match. Their $u,\gamma_H$ central scalars agree. Thus comparison for $C_f\times C_2$ uses actual returns. For $u,\gamma_H$, Section~\ref{sec:linear-all-weights} constructs the $u,\gamma_H$ global-to-source block comparison. For $V$ semisimple, transport uses the whole-block $\Omega_B$ of \eqref{eq:A-final-geometric-correspondence}.
\end{proof}

\begin{proposition}\label{prop:linear-semisimple-dimension-reduction}
Let $s_0$ be a non-scalar semisimple $\ell'$-parameter in the dual of $\mathrm{GL}_n^\varepsilon(q)$, with rational eigenvalue orbits $O$ of lengths $d_O$ and multiplicities $m_O$. Then every factor $\mathrm{GL}_{m_O}^{\varepsilon^{d_O}}(q^{d_O})$ has $m_O<n$, with period $e_O=e/\gcd(e,d_O)$. Geometric Jordan and Brauer maps for $s_0$ transport $\bigotimes_O\Phi_O$ for lower-dimensional source correspondences $\Phi_O$, preserving ordinary coefficients, mixed functions. For $O$, factor-cycle returns remain actual.
\end{proposition}
\begin{proof}
Let $\widetilde X=\mathrm{GL}_n^\varepsilon(q)$ and retain an odd nondefining prime $\ell$ with $e=\operatorname{ord}_\ell(\varepsilon q)>1$. For a non-scalar semisimple $\ell'$-parameter $s_0$, use the rational eigenvalue orbits under $\alpha\mapsto\alpha^{\varepsilon q}$. For orbit $O$ of length $d_O$ and multiplicity $m_O$, the connected-center model has \[
 n=\sum_Od_Om_O,\;
 C_{\widetilde X^*}(s_0)^F\cong
       \prod_O\mathrm{GL}_{m_O}^{\varepsilon^{d_O}}(q^{d_O}),
 \; e_O=\frac e{\gcd(e,d_O)}.
\]
For $\varepsilon=-1$, odd $d_O$ gives a unitary factor, even $d_O$ a linear factor in this convention, $e_O=1$ precisely when $e\mid d_O$. The identity $n=\sum_Od_Om_O$ gives $m_O\leq n$, equality requires a single orbit with $d_O=1$, contrary to non-scalar $s_0$. Thus every factor has $m_O<n$. A factor with $e_O=1$ uses its split-period system, whereas $e_O>1$ gives the general-period system over $q^{d_O}$ with sign $\varepsilon^{d_O}$.

The projective centralizer of $s_0$ also has a cyclic part. With $Z=Z(\widetilde X^*)$ and $\overline s_0=s_0Z$, put
$Z_{s_0}=\{z\in Z\mid zs_0\text{ is conjugate to }s_0\}.$
Then the finite-group quotient gives
$1\longrightarrow C_{\widetilde X^*}(s_0)/Z
 \longrightarrow C_{\widetilde X^*/Z}(\overline s_0)
 \longrightarrow Z_{s_0}\longrightarrow1.$
The last map sends $gZ$ to the scalar $z$ in $gs_0g^{-1}=zs_0$. Elements with equal images differ modulo $C_{\widetilde X^*}(s_0)$, giving the kernel. Thus determinants yield $z^n=1$, while $Z$ is cyclic of order $q-\varepsilon$. Hence $|Z_{s_0}|$ divides $(n,q-\varepsilon)$. Since $e>1$ implies $\ell\nmid(q-\varepsilon)$, the quotient $Z_{s_0}$ is an $\ell'$-group. Every $\ell$-subgroup of the projective centralizer of $\overline s_0$ lies in kernel, every defect subgroup $R$ lies in that component. The $s_0$ block uses whole-block equivalences \eqref{eq:A-final-geometric-correspondence} for $s_0$, like its correspondent, with same maximal $R$ Brauer pair.

For $\sigma\in\mathcal H_\ell$ acting by an $\ell^k$-power on $\ell'$-roots, the eigenvalue orbit $O$ moves to $O^{\ell^k}$. Its length $d_O$, multiplicity $m_O$ and period $e_O$ are unchanged, with partitions moving with $O$ factors, field and graph lifts on $O$ via actual powers and inversion for $s_0$, with needed scalar-restoring $s_0$ determinant lines. For $s_0$, choose on its connected part $\Phi_O$ with coefficients and mixed data on $O$. Equal factors use one model for $\Phi_O$, permutations use identical tensor flips for $\Phi_O$ on both sides. For $O$, each factor cycle retains actual $s_0$ final field or graph return, $s_0$ has composition
$\Omega=J_{\mathrm{loc}}\circ
              \left(\bigotimes_O\Phi_O\right)\circ J_{\mathrm{glob}}^{-1}.$
By \cite[Section 7.7 and Lemma 7.8]{TangFurtherAM}, $\Omega$ uses ordinary source transport for $s_0$ with actual defect data. The maps $J_{\mathrm{glob}}$ and $J_{\mathrm{loc}}$ carry the same semilinear operators for $s_0$ by \eqref{eq:A-geometric-coefficient-naturality} and \eqref{eq:A-geometric-exact-field-comparison}. For $s_0$, \eqref{eq:A-final-geometric-correspondence} carries ordinary coefficients and $s_0$ block anchors. Then $s_0$ determinant fibres use $\Omega$ for cyclic covering colours.
\end{proof}

\begin{lemma}\label{lem:linear-cyclic-color-affine-action}
Let $L'\lhd N'$ with $N'/L'\cong C_r$, where $r\ne\ell$ is prime, and let $\xi\in\Irr(L')$ extend to $N'$. Let $T_{\mathrm g},T_{\mathrm l}$ be global and local $\Irr(N'/L')$ extension torsors. Now choose origins on $T_{\mathrm g},T_{\mathrm l}$, identifying quotient lines. Thus translations $f_c(x)=x+c$ on $\mathbb F_r$ are exactly twist-compatible pairings. Moreover, $f_c$ is mixed-equivariant iff \eqref{eq:A-cyclic-color-coboundary} holds for $c$, the allowed block direction is $c\in C_{\mathrm{blk}}$.
\end{lemma}
\begin{proof}
Treat cyclic components via prime-order $L'\lhd N'$ with $N'/L'\cong C_r$ and $r\ne\ell$. Let $\xi\in\Irr(L')$ be stable and extendible, with extension $\widetilde\xi\in\Irr(N')$. For a generator $\delta\in\Irr(N'/L')$, Clifford theory parametrizes the extensions by $\widetilde\xi_x=\widetilde\xi\delta^x$, where $x\in\mathbb F_r$. Choose the corresponding origin on $T_{\mathrm l}$. Once the actual $N'/L'$ lines match, twist-compatible pairings are $f_c(x)=x+c$ for one $c\in\mathbb F_r$.

Next let finite mixed $H$ act effectively on the pair $T_{\mathrm g},T_{\mathrm l}$. For $h\in H$, source and inertia data for $T_{\mathrm g},T_{\mathrm l}$ are stable. Thus both actions share $a_h\in\mathbb F_r^\times$ as linear part, acting by
$x\longmapsto a_hx+b_h,\;
 y\longmapsto a_hy+b'_h.$
Here $a_h$ combines quotient and coefficient actions on $\zeta_r$. The constants $b_h,b'_h$ record origin twists. Thus comparing $f_c(hx)$ with $h f_c(x)$ shows that $f_c$ is $H$-equivariant precisely when
\refstepcounter{equation}\label{eq:A-cyclic-color-coboundary}$\Delta_h=b_h-b'_h=(a_h-1)c\;\text{for every }h.$
Composition in $H$ gives $\Delta_{hk}=\Delta_h+a_h\Delta_k$. If $r\nmid|H|$, the single choice
$c=-|H|^{-1}\sum_{h\in H}\Delta_h\in\mathbb F_r$
solves \eqref{eq:A-cyclic-color-coboundary}. Indeed, summing $\Delta_{gh}=\Delta_g+a_g\Delta_h$ over $h\in H$ gives $(a_g-1)c=\Delta_g$. The inverse $|H|^{-1}$ is taken in $\mathbb F_r$, and $H$ is the effective group on both $T_{\mathrm g},T_{\mathrm l}$ torsors. Its linear image $a(H)$ may be smaller than $H$. If the block anchor restricts translations, $c$ must also belong to $C_{\mathrm{blk}}$. The condition $r\ne\ell$ alone does not fix lines under $\mathcal H_\ell$ or permit arbitrary $f_c$ recoloring without moving a block.

Let $b$ be a stable source block with $B$ its unique cover. Then extensions of $\xi$ all have colors in $B$ and are paired. For several $b$ covers, retain $\xi$ colors. The actual $b$ Jordan--Brauer anchor pairs them. If $B'$ is a cover containing a unique $\widetilde\xi_x$, its mixed stabilizer preserves $\widetilde\xi_x$ by uniqueness. Otherwise $c$ must satisfy $c\in C_{\mathrm{blk}}$ and \eqref{eq:A-cyclic-color-coboundary}. If $b$ moves, construct correspondence in its inertia $I_b$. Use $I_b$ for Fong--Reynolds and Clifford induction. $\xi$ can move even with stable block $b$, so retain its inertia group for $\xi$. Preserve ordinary inverse-factor coefficients for $\xi$ before tensoring and induction.
\end{proof}

\begin{lemma}\label{lem:linear-tensor-cycle-returns}
Suppose $r$ equal factors cycle in matched $V,W$ models, with matched returns $J,J'$, scalar or matrix. Thus operators on $V,W$ share projective factors and mixed comparisons. $r$th powers retain returns. Changing root $a$ shifts both $V,W$ colors by one quotient line.
\end{lemma}
\begin{proof}
For $r$ identical cyclic factors, actual return $z$ acts by scalar $\omega(z)$ on matched representations $V,W$. Choose one root $a$ with $a^r=\omega(z)$, and let $T_V,T_W$ be ordinary tensor rotations. Then $aT_V,aT_W$ have the same $r$th power $\omega(z)I$. Replacing $a$ by $a\zeta_r^j$ changes the extension color by $j$ on both sides. If $\sigma$ fixes the models and $\omega(z)$, take tensor flips over a $\sigma$-fixed field. Then $\sigma(a)/a\in\mu_r$ is the common multiplier. For $P_v$ relabelling the cycle to power $v$, comparison with $(aT_V)^v$ and $(aT_W)^v$ gives the same scalar $a^{1-v}$. If the actual external lift fixes $z$ and maps the generator to power $v$, its group relation requires $\omega(z)^{v-1}=1$. For field or graph return $h$, retain its specified operator on $V$ and its cross relation. Thus $a$ aligns this cycle direction without requiring $r\mid\ell-1$. $a$ need not align mixed elements. Take $J\in\mathrm{GL}(V)$ as circuit intertwiner, and take $V$ for other factors in order. On $V^{\otimes r}$ define twisted rotation by
$T_J(v_0\otimes\cdots\otimes v_{r-1})
       =Jv_{r-1}\otimes v_0\otimes\cdots\otimes v_{r-2}.$
Writing $J_i$ for $J$ acting on position $i$, each iteration of $T_J$ moves one further tensor factor through $J$. Consequently
$T_J^r=J_0J_1\cdots J_{r-1}=J^{\otimes r}.$
The local construction uses actual return $J'$ in the same position order, though $V,W$ dimensions may differ. Let $T$ be the untwisted rotation, and let $P_v$ send position $i$ to $vi$ modulo $r$, where $1\leq v<r$ and $(v,r)=1$. Then $P_vT_JP_v^{-1}=J_0T^v$ and $T_J^v=J_0J_1\cdots J_{v-1}T^v$. Hence
$P_vT_JP_v^{-1}=(J_1\cdots J_{v-1})^{-1}T_J^v,$
The local identity holds with $J'$. For lower-group return $J$, corrections retain its action on the $V^{\otimes r}$ factors indicated. For field or graph $J$, retain lower-group relations for $V,W$.

For $J,J'$, suppose single-factor returns share $\mu_\sigma$, namely
\allowbreak{}$\sigma(J)=\mu_\sigma S_\sigma JS_\sigma^{-1},\allowbreak{}\;
 \sigma(J')=\mu_\sigma S'_\sigma J'(S'_\sigma)^{-1}.$
Rational position permutations give $T_J,T_{J'}$ equations
\[
 \sigma(T_J)=\mu_\sigma S_\sigma^{\otimes r}
                   T_J(S_\sigma^{-1})^{\otimes r},
 \;
 \sigma(T_{J'})=\mu_\sigma(S'_\sigma)^{\otimes r}
                   T_{J'}((S'_\sigma)^{-1})^{\otimes r}.
\]
Only one copy of $\mu_\sigma$ occurs in each cycle operator, since $T_J$ contains one $J$. The correction $(J_1\cdots J_{v-1})^{-1}$ has comparison factor $\mu_\sigma^{-(v-1)}$, and the local $J'$ correction has the same factor. Thus $T_J,T_{J'}$ and cross corrections use the given $\mu_\sigma$ comparison. For projective $J,J'$, retain factor sets and composition laws. $V,W$ ordinary coefficients and selected covers remain. $J,J'$ identities preserve the single-factor $V,W$ relation and selected covering blocks. For $V,W$, lower-dimensional constructions supply models $J,J'$ in each application.
\end{proof}

\begin{lemma}\label{lem:linear-scalar-cycle-lift}
For rational scalar $z$ cycles and linear Frobenius orbits, central $z$ of prime order $r$ multiplies the parameter $s$ through an actual lift $u$ of order $r$. If $u$ stabilizes the source block $c$, correct it to $u_D=xu$ at its chosen defect group $D$. Its return is $u_D^r=xu(x)\cdots u^{r-1}(x)$, as in \eqref{eq:A-cyclic-defect-return}. Tensor comparison retains the $u_D$ return.
\end{lemma}
\begin{proof}
For split cycles, choose $z$ of prime order $r\mid q-\varepsilon$, and a semisimple parameter
$s_0=\bigoplus_j\bigoplus_{i\in\mathbb Z/r}
                      (\alpha_jz^i)I_{m_j},
 \; n=r\sum_jm_j.$
Assume that the eigenvalues $\alpha_jz^i$ are distinct as indicated. For linear $s_0$, take $\alpha_j\in\mathbb F_q^\times$. For unitary $s_0$, take $\alpha_j\in\mu_{q+1}$ and equip repeated $s_0$ eigenspaces with identical nondegenerate Hermitian forms $h$. Thus the actual centralizer is
$C_{\widetilde X}(s_0)\cong
       \prod_j\bigl(\mathrm{GL}_{m_j}^{\varepsilon}(q)\bigr)^r.$
Shift $i$ to $i+1$ in each $j$-family via chosen coordinates. The matrix $u$ satisfies $u^r=1$ and $us_0u^{-1}=z^{-1}s_0$. For equal stable source labels of $s_0$, the extension uses the tensor cycle $J=I$, retaining all $r$ quotient colors. A mixed affine permutation $i\overset{P}{\mapsto} vi+b_j$ acts identically on both sides. Thus $P$ aligns colors if source operators on $V,W$ agree in lower dimensions. Use $J,J'$ for returns.

For nonsplit orbits in $\widetilde X=\mathrm{GL}_n(q)$, take a prime $r\mid q-1$ and $z\in\mathbb F_q^\times$ of order $r$, and suppose that $zs$ is conjugate to $s$. Multiplication by $z$ commutes with $q$-Frobenius, so each eigenvalue orbit $O$ is either fixed by $z$ or belongs to a $z$-cycle of length $r$. For a moved cycle with degree $d$ and multiplicity $m$, identify its spaces with $\mathbb F_{q^d}^m$, letting $s$ act by $z^i\alpha$ on the $i$th. The identity-coordinate map $i\mapsto i-1$ has order $r$ and conjugates $s$ to $zs$. It cycles the $r$ copies of $\mathrm{GL}_m(q^d)$. For stable $\mathrm{GL}_m(q^d)$ labels, use ordinary tensor models.

For $O$ fixed of length $d$, choose $j$ with $\alpha^{q^j}=z\alpha$. Because $z\ne1$, one has $d\nmid j$. Iterating the equality $r$ times gives $d\mid rj$. Since $r$ is prime, $r\mid d$ and $q^j$-Frobenius has order $r$ on $\mathbb F_{q^d}$. Applied coordinatewise on $\mathbb F_{q^d}^m$, it gives an actual $\mathbb F_q$-linear map $u_O$ satisfying $u_O^r=1$ and $u_OM_\alpha u_O^{-1}=zM_\alpha$. On $\mathrm{GL}_m(q^d)$, the action of $u_O$ is a field automorphism. Thus $u_O$ supplies the source intertwiner. Summing gives $u^r=1$ and $usu^{-1}=zs$. Hence $\langle C_{\widetilde X}(s),u\rangle/C_{\widetilde X}(s)$ has order $r$. If a source block of $C_{\widetilde X}(s)$ is $u$-stable with defect group $D$, then $u(D)$ is a conjugate defect group. Choose $x\in C_{\widetilde X}(s)$ so that $u_D=xu$ normalizes $D$. Its actual local return is
\refstepcounter{equation}\label{eq:A-cyclic-defect-return}$u_D^r=x\,u(x)\cdots u^{r-1}(x)\in N_{C_{\widetilde X}(s)}(D).$
Thus the order-$r$ global lift $u$ need not give an order-$r$ lift $u_D$ at the chosen normalizer of $D$. Insert field intertwiners on fixed orbits $O$ and moved-orbit rotations in the $J,J'$ formulas, retaining $u_D^r$. For $\mathrm{GL}$ sources, Section~\ref{sec:linear-all-weights} supplies these $u_O$ intertwiners. Thus $J,J'$ preserve mixed comparisons and block relations. $u_D$ retains its actual return $u_D^r$ locally.
\end{proof}

\begin{lemma}\label{lem:linear-unitary-cycle-isometries}
Let $z\in\mu_{q+1}$ have prime order $r$ and stabilize the orbit data of $s$. Then these constructions yield unitary $u$ with $u^r=1$ and $usu^{-1}=zs$. After restoring defect group $D$, the lift $u_D=xu$ has return \eqref{eq:A-cyclic-defect-return}. Thus source operators retain $u_D^r$ in ordinary and mixed comparisons.
\end{lemma}
\begin{proof}
Let $\widetilde X=\mathrm{GU}_n(q)$, let $r\mid q+1$ be prime, and take $z\in\mu_{q+1}$ of order $r$. For the unitary eigenvalue Frobenius $F(\alpha)=\alpha^{-q}$, one has $F(z)=z$. If an orbit $O$ of length $d$ is fixed by $z$, choose $\alpha\in O$ and $0<j<d$ with $F^j(\alpha)=z\alpha$. Iterating this equality gives $d\mid rj$. Since $r$ is prime and $d\nmid j$, it follows that $r\mid d$. The isometry depends on parity of $d$.

For odd $d$, put $E=\mathbb F_{q^{2d}}$. On $E^m$ over $\mathbb F_{q^2}$ take
$h(x,y)=\operatorname{Tr}_{E/\mathbb F_{q^2}}(x\cdot y^{q^d}).$
The equality $F^d(\alpha)=\alpha$ gives $\alpha^{q^d+1}=1$, so $M_\alpha$ is an isometry. Put $k_j=j$ for even $j$ and $k_j=d+j$ for odd $j$, modulo $2d$. Then $\alpha^{q^{k_j}}=F^j(\alpha)$, and $u_O(x)=x^{q^{k_j}}$ is $\mathbb F_{q^2}$-linear. The $q^{k_j}$-power commutes with the $q^d$-involution and preserves the trace to $\mathbb F_{q^2}$, hence $u_O$ preserves $h$. Its orbit action has order $r$, so $u_O^r=1$ and $u_OM_\alpha u_O^{-1}=zM_\alpha$. On $\mathrm{GU}_m(q^d)$ it induces the actual $q^{k_j}$-field action.

For even $d$, put $E=\mathbb F_{q^d}$ and use $E^m\oplus E^m$ with
$h((x,y),(x',y'))=
 \operatorname{Tr}_{E/\mathbb F_{q^2}}
       (x\cdot(y')^q+y\cdot(x')^{q^{d-1}}).$
The trace is invariant under $q^2$-powers, so $h$ is Hermitian. Its trace pairing makes $h$ nondegenerate. Now put $\beta=\alpha^{-q^{d-1}}$ and $s_O(x,y)=(\alpha x,\beta y)$. The identities $\alpha\beta^q=1$ and $\beta\alpha^{q^{d-1}}=1$ show that $s_O$ preserves $h$. Thus the centralizer is the copy
$g\longmapsto\operatorname{diag}(g,(g^{-T})^{q^{d-1}}),
                     \; g\in\mathrm{GL}_m(E).$
For even $j$, set $u_O(x,y)=(x^{q^j},y^{q^j})$, which induces $g\mapsto g^{q^j}$. For odd $j$, the condition $d\mid rj$ forces $r=2$, and the specified map is
$u_O(x,y)=(y^{q^{j+1}},x^{q^{j-1}}).$
Both exponents are even, so $u_O$ is $\mathbb F_{q^2}$-linear. In $h$, substitution of $u_O$ interchanges the cross terms using $q^{d-j-1}$- and $q^{d-j+1}$-powers under the trace $\operatorname{Tr}_{E/\mathbb F_{q^2}}$. Both exponents are even, so $\operatorname{Tr}$ is unchanged. Hence $u_O$ preserves $h$ and induces
$g\longmapsto(g^{-T})^{q^j}.$
This is graph--field. For odd $j$, the square of $u_O$ is the $q^{2j}$-map and $d\mid2j$. For even $j$, its $r$th power is the $q^{rj}$-map and $d\mid rj$. Thus $u_O^r=1$ in both cases. First, $F^j(\alpha)=z\alpha$ gives the scalar action. Next $z^{q+1}=1$ and isometry give the second. Hence $u_Os_Ou_O^{-1}=zs_O$.

For moved unitary orbit $O$, take $r$ isometric copies of the nondegenerate $O$ model. Use the identity-coordinate shift $u_O$. Their orthogonal direct sum gives unitary $u$ with $u^r=1$ and $usu^{-1}=zs$. Then correction to $u_D=xu$ at the specified defect group $D$ has return \eqref{eq:A-cyclic-defect-return}. Thus the system keeps $u_D^r$ in ordinary rotations. It also retains $u_D^r$ in odd-orbit field intertwiners. For $d$ even, graph--field intertwiners retain $u_D^r$ as well.
\end{proof}

\begin{lemma}\label{lem:linear-core-stability-anchor}
Let $c=\bigotimes_Oc_O$ be the product unipotent block of $L=C_{\widetilde X}(s)$, and let $u$ use the orbit identifications above. Then $c^u=c$ precisely when transported cores $\kappa_O$ agree on moved cycles. For lift $u_D$ restoring the defect, the Brauer correspondent $b_D$ in $N_L(D)$ is $u_D$-stable, and $N_{\langle L,u\rangle}(D)/N_L(D)$ maps onto $\langle L,u\rangle/L$ with the same actual return.
\end{lemma}
\begin{proof}
Let $L=C_{\widetilde X}(s)=\prod_OL_O$ and let $c=\bigotimes_Oc_O$ be the product block. Now write $\kappa_O$ for the $e_O$-core labelling $c_O$, where $e_O=e/\gcd(e,d_O)$. On a moved orbit cycle, $u$ permutes the factors $L_O$ via linear or unitary identifications. Thus $c$ is stable on this cycle when $\kappa_O$ agree, and conversely. On a fixed $O$, field or graph--field fixes type-$A$ unipotent block labels. Consequently $c^u=c$ precisely when the transported $\kappa_O$ agree on every moved cycle.

For $\xi=\bigotimes_O\xi_O\in\Irr(c)$, retain the full $\ell$-Jordan label $(t,\nu)$ of each $\xi_O$. Indeed, the $\ell$-element $t$ supplies eigenvalue orbits and $\nu$ supplies partition labels. On fixed linear $O$, the map $u$ acts on the eigenvalues of $t$ by the $q^j$-power. On odd unitary $O$ the power is $q^{k_j}$. For even unitary $O$ it is $q^j$ for even $j$ and $-q^j$ for odd $j$. In each case transport $\nu$ with its eigenvalue orbits. Thus $\xi_O$ is stable when its full label $(t,\nu)$ is unchanged. On a moved $O$ cycle, the transported full labels $(t,\nu)$ must agree on all factors. Thus $c$ can be stable while $\xi$ is moved, and $\xi$ requires its inertia group $I_\xi$. Field and Galois actions on $(t,\nu)$ use connected-centralizer Jordan theory for $L$ and the type-$A$ framework of \cite{SchaefferTaylorVinrootJordan,RuhstorferEtAlTowardsPublished}.

Now assume $c^u=c$, choose a defect group $D$ of $c$, and retain the correction $u_D=xu$ normalizing $D$. Let $b_D$ be the Brauer correspondent of $c$ in $N_L(D)$. Since $u_D$ fixes $c$ and $D$, the conjugate $b_D^{u_D}$ has defect $D$ and induces to $c$. Uniqueness gives $b_D^{u_D}=b_D$. Moreover, for $N=\langle L,u\rangle$ the quotient $N_N(D)/N_L(D)$ maps onto $N/L\cong C_r$, with generator $u_D$ and return \eqref{eq:A-cyclic-defect-return}. Thus this anchors $c$ locally. Stable $\xi$ use extensions or projective representations with $u_D^r$. Moved $\xi$ use inertia and induction. Thus $L_O$ has smaller dimension. Induct on $L_O$ via linear or unitary sources. For $L_O$, retain ordinary inverse-factor coefficients for $c$ in the tensor model. Whole-block $L$ arrows return to the special group.
\end{proof}

\section{Blocks with abelian defect}

\begin{remark}\label{rem:linear-integral-geometric-correspondences}
For the strictly quasi-isolated parameter $s$, use the hypotheses of \cite[Section 4]{FengLiZhangMorita}. In particular, $G=\mathrm{SL}_n^\varepsilon(q)$ and $s\ne1$ is a strictly quasi-isolated $\ell'$-element. Its proper $F$-stable Levi is $L'$, with source block $c'$ and common stabilizer $N'$. Moreover, $N'/L'$ has prime order different from $\ell$. Let $C'$ be the extended integral complex, with $M'$ its top-cohomology bimodule. By \cite[Theorem 4.1 and Section 4.6]{FengLiZhangMorita} and \cite{BonnafeDatRouquierII}, $C'$ gives the splendid Rickard equivalence, whereas $M'$ gives the global Morita equivalence for $G$.

For a source Brauer pair $(D,c_D)$, the diagonal $D$-Brauer construction on $C'$ specifies $(D,b_D)$. The pair map for $(D,c_D)$ is ordinarily equivariant by \cite[Lemmas 4.3 and 4.4]{FengLiZhangMorita}. The $(D,b_D)$ normalizer map is also equivariant. For $D$-normalizers, the Morita bimodules $M_D$ relate blocks and quotients by \cite[Theorems 4.5 and 4.6]{FengLiZhangMorita}. For $(D,b_D)$, apply the Brauer map to $C'$ modulo $\ell$. Its permutation-complex lift is $C_D$. For ordinary extensions of $C'$, use \cite[Theorems 5.8 and 5.11]{RuhstorferJordan} in their prime-to-$\ell$ range. Accordingly, $C'$ requires the stated overgroup stability.

Write $J$ for the global map and $J_D$ for the local map. Let $\Omega_{\mathrm{source}}$ denote the source map, so $J_D\circ\Omega_{\mathrm{source}}\circ J^{-1}$ is their composite. For $(\chi,\psi)$, use $C'$ globally and for $D$-Brauer transport. Retain the actual $D$-correction, ordinary coefficients and scalars for $(\chi,\psi)$. The mixed action on $C'$ uses \eqref{eq:A-geometric-coefficient-naturality} and \eqref{eq:A-geometric-exact-field-comparison}. Indeed, $\sigma$ passes through the Brauer map on $C'$. The second matches field operators $F$ over a characteristic-zero field $K$. Their quotient line is $\delta$, trivial on the $\ell$-part and with trivial $\ell'$-residue. Since reduction is injective on $\ell'$-roots, the line $\delta$ is trivial. Thus use $C'$ for both comparisons on $(\chi,\psi)$.
For a unipotent $\ell$-block of $\mathrm{GL}_n(q)$ with abelian defect $D$, \cite[Theorem 1.2, Corollary 1.3 and Remark 1.4]{HuangLiZhangDescent} gives a splendid complex $C$ and a Galois-equivariant block map $\Omega$. The defect $D$ is abelian exactly when $w<\ell$. Applying the result to $\mathrm{GL}_n(q)$ leaves restriction to $X=\mathrm{SL}_n(q)$, identification of $N_X(D)$ and construction of the mixed pair $(\chi,\psi)$. Similarly, for cyclic $D$, \cite{KessarLinckelmann} gives block-level descent for $D$ in its stated range.
\end{remark}

\begin{lemma}\label{lem:linear-relative-principal-unit-correction}
Let $\mathcal O$ be complete, with maximal ideal $\mathfrak m$ and residue field $k$ of characteristic $\ell$, assume that $\mathcal O$ is a discrete valuation ring. Let $\Gamma$ be a finite mixed group with $\Gamma$ acting on $\mathcal O$. Suppose that scalar-unit factors $\alpha,\beta$ have equal reductions, then their ratio $\delta$ is a cocycle in $1+\mathfrak m$. Its class is detected on $P$, a Sylow $\ell$-subgroup of $\Gamma$. If $\delta$ is a boundary on $\Gamma/N_0$ and its internal--external factors are $1$, an inflated cochain preserves all prescribed $N_0$-matrices.
\end{lemma}
\begin{proof}
For phase comparison, $\mathcal O$ has maximal ideal $\mathfrak m$ and residue characteristic $\ell$, let $\Gamma$ act on $\mathcal O$. Suppose that the global integral complex $C$ and its local object $C_D$ have semilinear comparisons $S_g,S_g^D$, whose reductions agree under $D$-Brauer comparison. On irreducible multiplicity layer $V$, assume that the factors $\alpha,\beta$ are equally reduced scalar units. Thus $\delta$ is their ratio, namely
$\delta(g,h)=\alpha(g,h)/\beta(g,h)\in1+\mathfrak m.$
The common coefficient action makes $\delta$ a semilinear two-cocycle. For $C_D$, assume modular compatibility. The description of $V$ is scalar by hypothesis.

When $N=|\Gamma|$ is prime to $\ell$, put $A(g)=\prod_{t\in\Gamma}\delta(g,t)$. For each $g,h,t\in\Gamma$, the semilinear cocycle identity reads
$\delta(g,h)\delta(gh,t)
   =g(\delta(h,t))\delta(g,ht).$
Multiplying over $t\in\Gamma$ and using the permutation $t\mapsto ht$ gives
$\delta(g,h)^N=A(g)g(A(h))/A(gh).$
The power map of exponent $N$ is an automorphism of $1+\mathfrak m$, so its unique inverse gives $b(g)=A(g)^{1/N}$ and $\delta=\partial b$. Multiplying the local comparison $S_g^D$ by $b(g)$ makes the factors agree, since $b(g)\equiv1\pmod{\mathfrak m}$, $C_D$ retains its modular comparison. For cyclic $\ell$-directions of order $n$, write the global return $S^n=aR_d$ and local return $(S_D)^n=bR'_d$, with the same specified internal return $d$. If their invariant ratio $t=a/b$ is a principal unit, the correction $cS_D$ matches the returns exactly when
$N_g(c)=c\,g(c)\cdots g^{n-1}(c)=t.$
All powers use the corrected generator $cS_D$. A faithful nonramified cyclic action of $g$ on the local coefficient field makes $N_g$ surjective on principal units. If $g$ fixes coefficients, the name of $g$ cannot imply faithfulness.

For $M=1+\mathfrak m$, let $P$ be a Sylow $\ell$-subgroup of $\Gamma$. Restriction followed by corestriction on $H^2(\Gamma,M)$ is multiplication by $\bigl(\lvert \Gamma\rvert/\lvert P\rvert\bigr)$. Because $\bigl(\lvert \Gamma\rvert/\lvert P\rvert\bigr)$ is prime to $\ell$, the power map on $M$ is an automorphism of this pro-$\ell$ group and hence of $H^2(\Gamma,M)$. Restriction to $P$ is therefore injective, so an $M$-valued boundary on the whole of $P$ suffices for the absolute correction of $\delta$. For cyclic $P$, its return class is the $N_g$-norm class. The absolute statement for $P$ alone does not preserve $N_0$-matrices or mixed functions for $\Gamma$.

For the relative version, take $N_0\lhd\Gamma$ and require both mixed normalizations $\delta(n,g)=\delta(g,n)=1$ for $n\in N_0$ and $g\in\Gamma$. The cocycle identity gives $\delta(g,hn)=\delta(g,h)$ and $\delta(gn,h)=\delta(g,h)$. It also gives $n(\delta(g,h))=\delta(g,h)$. Thus $\delta$ descends to a cocycle on $\Gamma/N_0$ with values in $M^{N_0}$. If $\delta$ is a boundary on $\Gamma/N_0$, a normalized cochain $b$ inflates and equals $1$ on $N_0$. Hence the correction preserves internal $N_0$-matrices. Equality only on $N_0\times N_0$ does not supply both normalizations for $\delta$.

For the stated stable models on $N_0$, both absolutely irreducible, assume that $N_0$ acts trivially on the coefficient field $E$. Choose a common section $s(q)$ for $q\in\Gamma/N_0$, with $s(1)=1$. For $i=1,2$, let $\rho_i$ be an absolutely irreducible $E$-representation of $N_0$, and choose semilinear intertwiners $T_i(q)$ implementing the actual conjugation by $s(q)$. Normalize $T_i(1)=1$, and set $\mathcal P_i(ns(q))=\rho_i(n)T_i(q)$. For $k(q,r)=s(q)s(r)s(qr)^{-1}\in N_0$, the products $T_i(q)T_i(r)$ and $\rho_i(k(q,r))T_i(qr)$ induce the same conjugation on $N_0$ and coefficient action on $E$. Hence Schur's lemma gives
$T_i(q)T_i(r)=\alpha_i(q,r)\rho_i(k(q,r))T_i(qr).$
Substituting $g=ns(q)$ and $h=ms(r)$ shows that the factor set of $\mathcal P_i$ is the inflation of $\alpha_i$. In particular, both mixed factors equal $1$. If $\alpha_1/\alpha_2$ is a principal-unit boundary on $\Gamma/N_0$, its inflated correction preserves every $\rho_2(n)$. This construction uses common $\Gamma,N_0$, a section $s$ and coefficient action, with exact intertwiners $T_i$ on both models. Thus $\Gamma$ must legitimately compare lower groups for $T_i$.
\end{proof}

\begin{lemma}\label{lem:linear-cyclotomic-norm-boundary}
Let $K=\mathbb Q(\zeta_3,\zeta_{13})$, let $g$ fix $\zeta_3$ and send $\zeta_{13}$ to $\zeta_{13}^3$, and put $F=K^{\langle g\rangle}$. The norm equation for $\zeta_3$ has a solution over the chosen $3$-adic completion of $K/F$, but $\zeta_3\notin N_{K/F}(K^\times)$.
\end{lemma}
\begin{proof}
The preceding norm arguments for $1+\mathfrak m$ are local, however, associated representations $\mathcal P$ require permitted coefficients in $\mathbb Q^{\mathrm{ab}}$, a root-of-unity factor set $\alpha$ and mixed functions $\mu$. Take $K=\mathbb Q(\zeta_3,\zeta_{13})$, let $g(\zeta_3)=\zeta_3$ and $g(\zeta_{13})=\zeta_{13}^3$, and put $P=\langle g\rangle\cong C_3$ and $F=K^P$. Since $3$ has order $3$ modulo $13$, the cyclic cocycle with return $\zeta_3$ is a boundary exactly when $\zeta_3$ is a norm from the relevant $P$-coefficient field.
At a chosen $3$-adic place, $K/F$ is unramified of degree $3$, and $\zeta_3$ is a principal unit in $F$. Hence the principal-unit norm for $K/F$ is surjective, giving a correction for $\zeta_3$. At a place over $13$, the extension $K/F$ is totally ramified of degree $3$ with residue field $\mathbb F_{13}$. The norm of a unit $u$ reduces to $\bar u^3\in\mathbb F_{13}^{\times}$, which has order $12$, its cube subgroup has order $4$. The nontrivial residue of $\zeta_3$ has order $3$, so this is no cube in $\mathbb F_{13}$. Hence $\zeta_3\notin N_{K/F}(K^\times)$, although the local equation for $\zeta_3$ is soluble.
Thus $K/F$ limits the criterion, with no type-$A$ obstruction asserted. A local correction for $\zeta_3$ cannot simply give a correction over $K$. For an enlargement $L/K$, retain the Galois directions of $L$ and cross relations. Accordingly, permitted operators $T$ in \eqref{eq:A-nonsplit-actual-source-operator} and the ordinary block normalization $\Omega$ in \eqref{eq:A-final-geometric-correspondence} build the actual source for $G$. They do not replace $T$ by a solution over a local $K$-completion.
\end{proof}

\begin{proposition}\label{prop:linear-abelian-restriction-normalizer}
Let $B$ be a unipotent block of $\widetilde X=\mathrm{GL}_n(q)$ with $e$-core $\kappa$, weight $0<w<\ell$ and $e=\operatorname{ord}_\ell(q)>1$, where $\ell$ is odd and $\ell\nmid q(q-1)$. With $X=\mathrm{SL}_n(q)$ and $D=(T_\ell)^w$, the integral correspondence for $D$ gives a height-zero bijection $\Omega_b$ from the chosen block $b$ of $X$ to $b_D$ in $N_X(D)$. Moreover, $\Omega_b$ is $\mathcal H_\ell$-equivariant. The natural decomposition of $V$ gives the actual normalizer $N_X(D)$. The field and graph maps $\varphi,\gamma$ satisfy \eqref{eq:A-abelian-actual-field-return} for $D$.
\end{proposition}
\begin{proof}
In particular, take $\widetilde X=\mathrm{GL}_n(q)$, $X=\mathrm{SL}_n(q)$, $\ell\nmid q(q-1)$, and $e=\operatorname{ord}_\ell(q)>1$. Let $B$ be a unipotent block with $e$-core $\kappa$ of size $r$ and weight $0<w<\ell$. Its defect group $D$ is as follows, namely
$D=(T_\ell)^w\leq X,\; T=\mathbb F_{q^e}^\times,
 \; n=r+ew.$
Each element in $D$ has a determinant that has $\ell$-power order in $\mathbb F_q^\times$, since $\ell\nmid q-1$, this determinant is $1$ and $D\leq X$. The full active torus $T$ centralizes $D$, and its determinant is $N_{\mathbb F_{q^e}/\mathbb F_q}$, the surjective field norm. Hence $\det C_{\widetilde X}(D)=\mathbb F_q^\times$. Put $N=N_{\widetilde X}(D)$, $M=N_X(D)$ and let $C$ be the Brauer correspondent of $B$ in $N$. Thus the determinant equality gives $N=MC_{\widetilde X}(D)$ and $N/M\cong\widetilde X/X$.

Let $\Delta=\Irr(\widetilde X/X)$ be the determinant lines. A nontrivial $\delta\in\Delta$ changes the prime-to-$\ell$ scalar label of $B$, so $B^\delta\ne B$. Twisting commutes with Brauer correspondence at $D$. Its uniqueness therefore gives $C^{\delta|_N}\ne C$ as well. Thus $B,C$ both have free $\Delta$-orbits. By \cite[Lemma 7.4]{TangFurtherAM}, there are blocks $b,c$ below $B,C$ and restriction bijections
$\Irr(B)\longrightarrow\Irr(b),\;
 \Irr(C)\longrightarrow\Irr(c).$
The indices $\bigl(\lvert \widetilde X\rvert/\lvert X\rvert\bigr)$ and $\bigl(\lvert N\rvert/\lvert M\rvert\bigr)$ are prime to $\ell$, with common defect group $D$. Hence restriction preserves heights. To identify $c$ as the Brauer correspondent of $b$, use their block idempotents
$E_b=\sum_{\delta\in\Delta}e_{B\delta},\;
 E_c=\sum_{\delta\in\Delta}e_{C\delta|_N}.$
For every $\delta\in\Delta$, the block $C^{\delta|_N}$ corresponds to $B^\delta$, so $\Br_D(e_{B^\delta})e_{C^{\delta|_N}}\ne0$. The distinct idempotents $e_{C^{\delta|_N}}$ are central and pairwise orthogonal. Multiplying $\Br_D(E_b)E_c$ by $e_{C^{\delta|_N}}$ recovers the nonzero summand for $\delta$. Hence $\Br_D(E_b)E_c\ne0$. The larger algebra for $D$ contains the lower algebra. Hence $c=b_D$ in $M$ by Brauer's first main theorem, since $D$ is common.

The $\mathbb Z_\ell$-defined splendid Rickard complex $\mathcal C$ in \cite[Theorem 1.2]{HuangLiZhangDescent}, together with descent from \cite{KessarLinckelmann}, gives $\Omega_{\widetilde X}$, a height-preserving Galois correspondence on $B,C$. For a compatible cyclotomic field $E$, the group $\mathcal H_\ell$ preserves the chosen $\ell$-adic place and fixes $\mathbb Q_\ell$. Hence the integral complex is $\mathcal H_\ell$-equivariant. Each $\chi\in\Irr(b)$ has a unique parent $\rho\in\Irr(B)$, so define $\Omega_b$ by
$\Omega_b(\rho|_X)=\Omega_{\widetilde X}(\rho)|_M$
The restrictions preserve heights and $c=b_D$, so $\Omega_b$ is a height-zero bijection. Moreover, $B,C$ are $\mathcal H_\ell$-stable and restriction commutes with $\sigma\in\mathcal H_\ell$. By uniqueness, the parent of $\chi^\sigma$ in $B$ is $\rho^\sigma$, and the equivariance of $\Omega_{\widetilde X}$ gives $\Omega_b(\chi^\sigma)=\Omega_b(\chi)^\sigma$. Thus the integral equivalence applies to $B,C$. The mixed models below yield $\Omega_b$ only when $\Omega_b$ has that common-label comparison.

Take $V=V_0\oplus\bigoplus_{j=1}^wV_j$, where $V_0=\mathbb F_q^r$ and $V_j=\mathbb F_{q^e}$. The group $D=(T_\ell)^w$ acts by multiplication on the summands $V_j$ and fixes $V_0$. Its nontrivial actions on $V_j$ are irreducible over $\mathbb F_q$ of dimension $e$, with distinct kernels. Thus $N=N_{\widetilde X}(D)$ preserves $V_0$ and permutes the $V_j$. On one $V_j$, the normalizer of the coordinate $\ell$-group is $T\rtimes\operatorname{Gal}(\mathbb F_{q^e}/\mathbb F_q)$. Therefore the actual normalizer is
$N=\mathrm{GL}(V_0)\times
       ((T\rtimes\langle F_q\rangle)\wr\mathfrak S_w),
 \; x\overset{F_q}{\longmapsto} x^q,\; |F_q|=e.$
Let $q=p^f$ and let the $p$-semilinear map $S$ raise coordinates on $V_0$ and elements of each $V_j$ to the $p$th power. Its conjugation $\varphi$ sends $m_t$ to $m_{t^p}$, fixes $F_q$ and position permutations, it preserves $D$. Moreover, $S^f$ is the identity on $V_0$ and is $F_q$ on each active $V_j$. Thus $\varphi^f$ has return
\refstepcounter{equation}\label{eq:A-abelian-actual-field-return}$\varphi^f=\operatorname{Int}(h),\;
 h=\operatorname{diag}(1,F_q,\ldots,F_q)\in N.$
The operator $h$ may be nontrivial or outside $X$. Accordingly, its diagonal effect remains on $X$ and $M$.

Take the standard symmetric form on $V_0$ and $\operatorname{Tr}_{\mathbb F_{q^e}/\mathbb F_q}(xy)$ on each $V_j$. Their orthogonal sum $B_V$ is nondegenerate and symmetric. If $g^*$ is the adjoint for $B_V$, define $\gamma(g)=(g^*)^{-1}$. Each multiplication operator $m_t$ is self-adjoint, while $F_q$ and the active position permutations preserve $B_V$. Consequently
$\gamma(m_t)=m_{t^{-1}},\;\gamma(F_q)=F_q,
 \;\gamma^2=1,\;\gamma\varphi=\varphi\gamma.$
The last equality uses $B_V(Sx,Sy)=B_V(x,y)^p$. Both $\varphi$ and $\gamma$ preserve $D$, $X$ and their actual normalizers in $N$. On the active quotient of $N$, they act by powers $p$ and $-1$, fixing phase and permutation lifts of $N$. Return \eqref{eq:A-abelian-actual-field-return} is a matrix relation for $\mathcal P$, although its inner action fixes $\Irr(N)$.
\end{proof}

\begin{proposition}\label{prop:linear-abelian-cyclotomic-operators}
For $Q=(C_{\ell^a})^w\rtimes(C_e\wr\mathfrak S_w)$, the induced color models $R_{\theta,\eta}$ are defined over $K=\mathbb Q(\zeta_{\ell^a},\zeta_e)$ in the abelian-defect branch. These $K$-models admit multiplicative mixed restorers. For $N$, the trivial normal-torus component is $b_{\mathrm{act}}\otimes b_0$. Here $b_{\mathrm{act}}$ is the unique active block and $b_0$ the defect-zero core block. For $b_0$, use a common flag model. For $Q$, zero-color correction retains the return $\varphi^f$ in \eqref{eq:A-abelian-actual-field-return}. Together, the data for $D$ give the same field comparisons on $X$ and $N_X(D)$, and matching coefficient comparisons.
\end{proposition}
\begin{lemma}\label{lem:linear-cyclotomic-induced-restorers}
Let $Q=A\rtimes W$, where $A=(C_{\ell^a})^w$ and $W=C_e\wr\mathfrak S_w$, in the linear source system. Then $R_{\theta,\eta}$ are defined over $K=\mathbb Q(\zeta_{\ell^a},\zeta_e)$. Their normalized mixed transporters $U_j$ are multiplicative on full stabilizer $J$ of $R_{\theta,\eta}$ and retain the chosen $W$-lifts.
\end{lemma}
\begin{proof}
Thus write $A=(C_{\ell^a})^w$, $W=C_e\wr\mathfrak S_w$ and $Q=A\rtimes W$, with phase generator of exact order $e$ modulo $\ell$. Standardize each nontrivial color of $\theta\in\Irr(A)$ to a fixed orbit representative. Since $C_e$ acts freely on nontrivial colors, $W_\theta$ has a zero-color wreath factor $C_e\wr\mathfrak S_{m_0}$ and symmetric factors $\mathfrak S_{m_O}$ for the nonzero color orbits $O$. Use phase lines for $R_\eta$ and rational Specht models over $\mathbb Q(\zeta_e)$, tensor products and induction give $R_\eta$. The canonical extension satisfies $\widehat\theta(aw)=\theta(a)$ for $a\in A$ and $w\in W_\theta$. Thus the induced representation $R_{\theta,\eta}=\operatorname{Ind}_{A\rtimes W_\theta}^{Q}(\widehat\theta\otimes R_\eta)$ is defined over $K=\mathbb Q(\zeta_{\ell^a},\zeta_e)$ in fixed $W/W_\theta$ coset bases. Each block of $R_{\theta,\eta}$ is zero or a $\theta$-value times a fixed $R_\eta$ matrix.

For a unit $v$ modulo $\ell^a$, define $\beta_v(aw)=a^vw$. The $v$-power commutes with $W$, so $\beta_v$ is an automorphism of $Q$ fixing the chosen $W$-lifts. If $\sigma\in\mathcal H_\ell$ acts on the $\ell$-power roots by $u_\sigma$, it fixes $\mathbb Q(\zeta_e)$ because $e\mid\ell-1$. Suppose $\theta^{vu_\sigma}=\theta$. Then $\beta_v$ preserves the coset permutation and the $W_\theta$ entries, while $\sigma$ sends each $\theta$-value to its $u_\sigma$-power. Thus the induced basis gives $R_{\theta,\eta}(\beta_v(x))^\sigma=R_{\theta,\eta}(x)$ for every $x\in Q$. Coefficientwise $\sigma$ supplies semilinear operators with composition over $K$.

For the full character stabilizer, $\theta^{vu_\sigma}$ may be only $W$-conjugate to $\theta$. Put $t=vu_\sigma$. Thus character stability requires preservation of $m_O$, the orbit multiplicity, and its partition $\lambda_O$. Number positions in each $O$, transport equal-numbered positions from $O$ to $tO$ using the unique phase carrying reference $\xi_O$ to the required color $\xi_{tO}$. At zero-color positions $i$, use the identity. Since $C_e$ acts freely on nonzero colors, $w_t$ satisfies $w_tw_s=w_{ts}$ with the chosen convention. For equal $\lambda_O$, use identical rational Specht spaces with $T_tT_s=T_{ts}$. The corrected mixed element $\widehat j=w_t^{-1}j$ stabilizes $\theta$ and normalizes its inertia subgroup. Its $T_t$, combined with coefficientwise $\sigma$, gives an inertia model inducing to $Q$. Hence compare the return in $N$ with the quotient return on $Q$ using \eqref{eq:A-abelian-actual-field-return} and the flag model for $b_0$.
\end{proof}

\begin{proof}
For Proposition~\ref{prop:linear-abelian-cyclotomic-operators}, use the $Q=A\rtimes W$ colour models and the restorers for $Q$ from Lemma~\ref{lem:linear-cyclotomic-induced-restorers}.
In this abelian branch $w<\ell$ and $e\mid\ell-1$, so $W$ has order prime to $\ell$. Write $K_0=(T_{\ell'})^w$, let $k$ be a splitting field of characteristic $\ell$, and let $b_\kappa$ be the defect-zero block of $X_0=\mathrm{GL}_r(q)$ containing $\chi_\kappa$. The trivial-$K_0$ idempotent $\epsilon_{K_0}=|K_0|^{-1}\sum_{z\in K_0}z$ is $N$-invariant. The quotient by $K_0$ therefore gives the algebra identification $(e_{b_\kappa}\epsilon_{K_0})kN\cong(e_{b_\kappa}kX_0)\otimes_k kQ$.

The action of $W$ on $A$ is faithful, so $C_Q(A)=A$. Since $A$ is normal Sylow in $Q$, every block of $Q$ has defect group $A$. Its nonzero Brauer image lies in $kA$ and is therefore $1$. Distinct block images are orthogonal, so $kQ$ has one block. The core algebra $e_{b_\kappa}kX_0$ is a matrix algebra. Hence $e_{b_\kappa}\epsilon_{K_0}$ is one block of $N$. For the specified maximum $A$-Brauer pair, the core block is $b_\kappa$ and the torus blocks for $A$ are principal. Thus this block of $N$ is the upper Brauer correspondent $C$. Its ordinary characters are the inflated $\chi_\kappa\otimes R_{\theta,\eta}$, all of height zero, restrictions to $b_D$ are unique by the free $\Delta$-orbit.

For the core $X_0$, fix a model for $\chi_\kappa$. On the complete-flag permutation module $\mathcal M=\mathbb Q[X_0/B_0]$, the commuting algebra is the type-$A$ split Hecke algebra, with $(T_i-q)(T_i+1)=0$. A rational primitive matrix idempotent $e_\kappa$ selects the absolutely irreducible core module $\mathcal M e_\kappa$. The field map permutes flags, fixing $B_0$-double cosets, so its operator $F_0$ commutes with the Hecke algebra, preserving $\mathcal M e_\kappa$. Its matrices are rational and $F_0^f=1$.
For the graph map, $\gamma_0=\operatorname{Int}(w_0)\gamma$ preserves $B_0$ and induces a rational flag operator $\Gamma_0$ sending $T_i$ to $T_{r-i}$. Put $T_0=T_{w_0}$ and $C_0=T_0^{-1}\Gamma_0$. The Hecke braid relations show that $C_0$ commutes with the Hecke algebra, preserving $\mathcal M e_\kappa$. Hence on this core component, $T_0^2=z_\kappa I$ and $C_0^2=z_\kappa^{-1}I$, where $z_\kappa$ is a positive rational power of $p$. The flag inner product makes $z_\kappa$ positive. The determinant uses eigenvalues $q,-1$ of the braid-conjugate generators, choose $c_\kappa=\sqrt{z_\kappa}$, put $G_0=c_\kappa C_0$, and undo the $w_0$ correction. Then the graph operator $G_\kappa$ satisfies $G_\kappa^2=1$, $G_\kappa F_0=F_0G_\kappa$, and $G_\kappa^\sigma=(\sigma(c_\kappa)/c_\kappa)G_\kappa$. Its coefficients lie in cyclotomic field $E$ containing $\sqrt p$. The sign $\epsilon=\sigma(c_\kappa)/c_\kappa$ may be nontrivial. Hence $\mathcal M e_\kappa$ retains $\epsilon$ on both sides. However, $F_0^f=1$ does not remove the active return $h$ in \eqref{eq:A-abelian-actual-field-return}.

Let $h$ be the product $\prod_i v_i$ of all active phase generators of $Q$. Its conjugation induces the $q$-power map on $A$. The canonical transporter $w_q$ acts by one phase on nonzero $A$-colors and fixes zero-color positions $I_0$. Hence $h w_q^{-1}=z_0$, where $z_0=\prod_{i\in I_0}v_i$ is central in the wreath factor $W_0$ for zero colors. For its $e$-multipartition label $(\nu^{(0)},\ldots,\nu^{(e-1)})$, the action of $z_0$ is the scalar $\omega_0=\zeta_e^{\sum_jj|\nu^{(j)}|}$. On the inertia space, operator $S_{j_0}$ for $j_0=(\beta_q,1)$ therefore satisfies $R(h)^{-1}S_{j_0}=\omega_0^{-1}I$, irreducibility extends it to the induced $Q$-space. If a field operator $S_\varphi$ is separately stable and has $f$th abstract return $j_0$, then $S_\varphi^f=\omega_0^{-1}R(h)$ before correction.

Let $V=\langle p,-1\rangle\leq(\mathbb Z/\ell^a\mathbb Z)^\times$, and fix an isomorphism $\mathbb F_\ell^\times\xrightarrow{\iota}\mu_{\ell-1}$. Since $\overline q$ has order $e$ in $\mathbb F_\ell^\times$, the root $\iota(\overline q)$ generates $\mu_e$. Choose $b$ with $\iota(\overline q)^b=\omega_0$, and define the character $\vartheta(v)=\iota(\overline v)^b$ on $V$. Thus $\vartheta(q)=\omega_0$, and every $\sigma\in\mathcal H_\ell$ fixes the values of $\vartheta$, because $\ell\equiv1\pmod{\ell-1}$.
On the effective mixed stabilizer, replace $S_{(\beta_v,\sigma)}$ by $\vartheta(v)S_{(\beta_v,\sigma)}$. The semilinear product is unchanged because $\vartheta(v)\sigma(\vartheta(v'))=\vartheta(vv')$. In particular, the abstract return becomes $S_{j_0}=R(h)$. If $\varphi$ is separately stable, the scalar $c=\vartheta(p)$ satisfies $c^f=\vartheta(q)=\omega_0$ and gives the actual $f$th return. This treats all $Q$ zero-color labels without restrictions on $\mu_e$-valued corrections. The core $\mathcal M e_\kappa$ occurs on both sides of \eqref{eq:A-source-tensor-cycle-trace}. For $\mathcal P$, exact Dade calculations retain inner returns $\mathcal R$ and identify the remaining ambient kernel $\mathcal K$ before one global sign correction. Consequently $\vartheta(v)$ retains the module $\mathcal M e_\kappa$ and its returns.
\end{proof}

\begin{lemma}\label{lem:linear-zero-color-graph-sign}
For $\mathrm{GL}_n(q)$ unipotent blocks with abelian defect, let $\lambda$ have
$e$-core $\kappa$. For $\xi\vdash m$ put
$E(\xi)=\binom m2+\sum_i\binom{\xi_i}2-\sum_i\binom{\xi'_i}2$.
Then $E$ gives these graph properties.
\begin{itemize}
\item[(i)] On the $\xi$-component of the flag model, $T_{w_0}^2$
acts by $q^{E(\xi)}$.
\item[(ii)] For every $\sigma\in\mathcal H_\ell$, the normalized graph
comparison scalars satisfy $\delta_\sigma(\lambda)=\delta_\sigma(\kappa)$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For a partition $\xi\vdash m$ with conjugate $\xi'$, put $E(\xi)=\binom m2+\sum_i\binom{\xi_i}2-\sum_i\binom{\xi'_i}2$. Thus $E(\xi)$ is $\binom m2$ plus the sum of the contents $j-i$ of the cells $(i,j)$ of $\xi$. In the flag-model Hecke convention, $T_{w_0}^2$ acts on the $\xi$-component as $q^{E(\xi)}I$. To see the exponent, write $d_\xi$ for the Specht dimension, $m_+$ for the multiplicity of $q$ as an eigenvalue of a generator $T_i$, and $L=\binom m2$. Braid conjugacy gives each $T_i$ the same multiplicities, hence $T_{w_0}^2$ has determinant $q^{2Lm_+}$. At $q=1$, the transposition sum for $\mathfrak S_m$ gives $2Lm_+/d_\xi=E(\xi)$. The positive central scalar is therefore $q^{E(\xi)}$.

(ii) The normalized graph operator for $\xi$ is a rational matrix times $(\sqrt q)^{E(\xi)}$. Hence its comparison scalar under $\sigma\in\mathcal H_\ell$ is $\delta_\sigma(\xi)=(\sigma(\sqrt q)/\sqrt q)^{E(\xi)}$, by \cite{DudasMalleExtended}. Use the same $\sqrt q$ for the global label $\lambda$ and the core $\kappa$.
Since $\lambda$ has $e$-core $\kappa$, consider adding an $e$-rim hook to a diagram with $m$ cells. The added cells have contents $b,\ldots,b+e-1$. The resulting change in $E$ is $e(m+b)+e(e-1)$. For even $e$, the change is even, removing $e$-hooks from $\lambda$ to $\kappa$ gives $E(\lambda)\equiv E(\kappa)\pmod2$. If $f$ is even, $\sqrt q$ is rational. In the remaining case, $e$ and $f$ are odd, writing $d=\operatorname{ord}_\ell(p)$ gives $e=d/\gcd(d,f)$, so $d$ is odd. Thus $p$ is a square modulo $\ell$, and the quadratic Frobenius action fixes $\sqrt p$ and $\sqrt q$. In all cases, $\delta_\sigma(\lambda)=\delta_\sigma(\kappa)$ for $\sigma\in\mathcal H_\ell$.
\end{proof}

\begin{lemma}\label{lem:linear-zero-color-field-anchor}
For $t=1$ in unipotent abelian-defect blocks of $\mathrm{GL}_n(q)$, let $n\geq3$. Retain the field-fiber models for $\eta$, with actual field return $h$ and source normalization. Now put $J=X\langle F\rangle$. On $J/X$, the pair $(\chi_\eta,\psi_\eta)$ has block anchors. For $u$ an inverse-factor coefficient, the pair $(\chi_\eta,\psi_\eta)$ satisfies ordinary intermediate-block relations for $f$.
\end{lemma}
\begin{proof}
For $n\geq3$, use the stated models. Put $J=X\langle F\rangle$ and $I=N_J(D)$, using the actual restoring representatives in $I$. Moreover, the quotients $J/X$ and $I/M$ are identified cyclic groups of order $f$. Let $\widehat\chi_\eta$ be the rational global extension and $\widehat\psi^0_\eta$ the corrected local extension. Both are $\mathcal H_\ell$-fixed. By Harris--Kn\"orr, $\operatorname{bl}(\widehat\chi_\eta)$ determines a local block $\widehat c_\eta$ over $b_D$. The anchor asks for an $\mathcal H_\ell$-fixed line $\delta_\eta\in\Irr(J/X)$ such that $\operatorname{bl}(\widehat\psi^0_\eta\,\delta_\eta|_I)=\widehat c_\eta$. Then common twisting by $\Irr(J/X)$ gives the field fiber.

For odd $f$, use the centralizer model. Each $C_I(D)$ element has common active phase $h^j$ and field power $\varphi^k$, with $p^kq^j\equiv1\pmod{\ell^a}$. Applying $\vartheta$ yields $c^k\omega_\eta^j=1$, so the active scalar cancels. For $t=1$, the torus correction is trivial. Hence $\widehat\psi^0_\eta|_{C_I(D)}=\eta(1)\tau$, where $\tau$ is a core character on $C_I(D)$, rational and independent of $\eta$. The block of $\tau$ has a unique $I$-cover, namely $D$ is central in $C_I(D)$, and the defect centralizer lies in $C_I(D)$. Thus this $I$-cover $B_I$ is real and contains $\widehat\psi^0_\eta$.
The Harris--Kn\"orr image of $B_I$ is a real block above $b$. Since $J/X$ has odd order, \cite[Lemma 2.7(2)]{RuhstorferSchaefferFryUnipotent} gives one real $J$-block above $b$. It is therefore $\operatorname{bl}(\widehat\chi_\eta)$. Thus the odd-field anchor is $\delta_\eta=1$. This argument allows $\ell\mid f$ and retains the actual $h$-return in the calculation.

For general $f=f_2f_o$, let $f_2$ be a power of $2$ and $f_o$ odd. The cyclic quotient $J/X$ has canonical subgroups $J_2/X\cong C_{f_2}$ and $J_o/X\cong C_{f_o}$. Thus the odd-field argument treats $J_o$ with field power $p^{f_2}$. On $J_2$, suppose first that $e$ is even and put $h_p=\operatorname{ord}_\ell(p)$. Since $e=h_p/\gcd(h_p,f)$ is even, $v_2(h_p)>v_2(f)$, and hence $f_2\mid\ell-1$. A quotient line $\delta_2$ placing $\widehat\psi^0_\eta$ in the needed block is $\mu_{\ell-1}$-valued and is $\mathcal H_\ell$-fixed.
For odd $e$, use zero-color normalization on $\eta$ as in Section~\ref{sec:linear-all-weights} for $F$. On the $F$-Dade layer of order $r$, its action kernel satisfies $(r,e\ell)=1$ by \eqref{eq:A-all-weight-pure-field-kernel}. The compensated representative $x$ has active scalar $1$. Indeed, that scalar has $r$th power $1$ and order supported on primes dividing $e$. The core retains its field operator $F_0$. Thus global and source models for $\eta$ have Shintani traces in \eqref{eq:A-all-weight-Shintani-traces} on $L$, for each cyclic sublayer $L$. By \eqref{eq:A-all-weight-degree-residue}, reduced normalized traces \eqref{eq:A-all-weight-pure-field-block-trace} agree on $L$. Thus the source-normalizer pair anchors $\eta$. The Dade discrepancy for $J_2/X$ is trivial in this normalization, take $\delta_2=1$. This calculates $\eta$ without invoking a global bijection, extend $\delta_2$ from the two-part of $J/X$, trivially on $J_o/X$, and write $\widehat\psi_\eta=\widehat\psi^0_\eta\delta_2|_I$. Accordingly, this retains the anchor on $J_o$ and gives the selected anchor on $J_2$. Moreover, the odd-part calculation covers $J_o/X$-subgroups. On $J_2/X$, the same trace calculation or $\mu_{\ell-1}$-valued correction restricts to subgroups of $J_2/X$. Thus the pair has relations on $J/X$-sublayers. Common twists supply coefficients, and $\widehat\psi_\eta$ remains $\mathcal H_\ell$-fixed.

For the field layer, put $T=J[b]$. Its quotient $T/X$ is generated by its intersections with $J_2/X$ and $J_o/X$. Compare $\widehat\psi_\eta|_{T\cap I}$ with a good extension on $T\cap I$ from \cite[Theorem 2.1]{TangFurtherAM}, and let $\alpha$ be their difference line. By uniqueness, $\alpha$ has prime-to-$\ell$ part trivial on both intersections and $T/X$. Thus the Dade argument for $T/X$ gives intermediate-block relations for $(\widehat\chi_\eta,\widehat\psi_\eta)$. Thus primary restrictions determine canonical discrepancy $\epsilon_D$ on the cyclic Dade quotient $\mathcal D$. For each inverse-factor coefficient $u$, Lemma~\ref{lem:common-dade-error} gives ordinary block relations for $(\widehat\chi_\eta,\widehat\psi_\eta)$ and arbitrary $f$.
\end{proof}

\begin{proposition}\label{prop:linear-abelian-zero-color-pair}
For $t=1$ in the abelian-defect branch, write $(\chi_\eta,\psi_\eta)$ for the source pair and $\Gamma$ for its ambient generated by $\widetilde X$, field and graph automorphisms.
\begin{itemize}
\item[(i)] The $\Gamma$-action on $(\chi_\eta,\psi_\eta)$ has a common factor set $\alpha$, centralizer scalar $\nu$ and mixed comparison $\mu$.
\item[(ii)] For $f$ and each inverse-factor coefficient $u$, the pair $(\chi_\eta,\psi_\eta)$ satisfies all ordinary intermediate-block relations.
\item[(iii)] $(\chi_\eta,\psi_\eta)$ retains graph sign $\delta_\sigma$ and field return $h$, with inner graph correction at $n=2$.
\end{itemize}
\end{proposition}
\begin{lemma}\label{lem:linear-zero-colour-ambient-model}
For the $t=1$ source system, the global flag model $\mathcal V$ and local core--relative model $\mathcal V_0$ extend to $\Gamma$ with a common factor set $\alpha$ and mixed comparison $\mu$. Their full-centralizer scalars agree on $\Gamma$, including the inner graph correction when $n=2$.
\end{lemma}
\begin{proof}
For $(\chi_\eta,\psi_\eta)$, Lemma~\ref{lem:linear-zero-color-graph-sign} gives the common sign $\delta_\sigma$. Construct the pair $(\chi_\eta,\psi_\eta)$ by fixing the common $t=1$ label using the source character $\widetilde\lambda=\chi_\kappa\otimes1$ of $\widetilde L=X_0\times T^w$. The torus norm makes its restriction $\lambda$ to $L=\widetilde L\cap X$ irreducible. Extend $\widetilde\lambda$ to $N$ with phase lifts trivial on $\chi_\kappa$ and permutation lifts also trivial on $\chi_\kappa$. Accordingly, write $\Lambda_0$ for its restriction to $M$. Thus $\Lambda_0$ extends $\lambda$, and $M/L\cong N/\widetilde L\cong W$. For $\eta\in\Irr(W)$, put $\psi_\eta=\Lambda_0\operatorname{Inf}_W^M\eta$. Define $\chi_\eta$ by the $d$-Harish--Chandra label and extension for $\chi_\eta$ in \cite[Theorem 8.10]{RuhstorferSchaefferFryUnipotent}. Translate earlier $e$-quotient runner labels to the label $\eta$. Since local matrices apply for all $\eta$, their return corrections survive reindexing.

On $\mathcal V$, let $\rho_\lambda$ be the $\mathrm{GL}_n(q)$ representation and choose the corrected operators $P_\varphi,P_\gamma$ for the actual representatives of $\varphi,\gamma$. These satisfy $P_\varphi^f=\rho_\lambda(h)$, $P_\gamma^2=1$ and $P_\varphi P_\gamma=P_\gamma P_\varphi$. Similarly, on the local model $\tau=\chi_\kappa\otimes\operatorname{Inf}_W\eta$, take $P'_\varphi=F_\kappa\otimes cI$ and $P'_\gamma=G_\kappa\otimes I$. The scalar $c$ is the all-label correction, so $(P'_\varphi)^f=\tau(h)$, $(P'_\gamma)^2=1$ and $P'_\varphi P'_\gamma=P'_\gamma P'_\varphi$. Thus both models retain return $h$ and have factor set $1$ in this environment.
The matrices for $\widetilde X$ and the core $X_0$ are rational, while the $\eta$ matrices and $c$ are fixed by $\mathcal H_\ell$. For $\sigma\in\mathcal H_\ell$, the field operators $P_\varphi,P'_\varphi$ are fixed, while graph operators acquire $\delta_\sigma$. In this presentation, $\mu_\sigma(x)=\delta_\sigma^{\operatorname{graph}(x)}$, where $\operatorname{graph}(x)$ is the graph-generator exponent modulo $2$. Thus the same pair gives equal $\mu_{(y,\sigma)}$ for mixed elements $(y,\sigma)$. For a quotient with kernel $K$, both models must kill $K$, and $\operatorname{graph}(x)$ must descend.

Full-centralizer calculations use $\Gamma/K$. For $n\geq3$, a semilinear actor $g$ commuting with elementary matrices of $X$ has linear part $aI$ and field part $1$. If a graph actor $g$ centralizes $X$, there is an invariant nondegenerate form $B$ on the natural module, $B$ is sesquilinear. Elementary transvections in $X$, using a third index, force $B=0$. Hence the centralizer of $X$ in this model is $Z(\widetilde X)$. The global representation is trivial on $Z(\widetilde X)$. The local core is trivial on $Z(\widetilde X)$. Moreover, the active scalar lies in $T_{\ell'}$, which acts trivially in $C$.
In rank $2$, the graph is inner on $X$. For the trace Gram matrix $B_V$ and the alternating matrix $J_0$, put $k_0=B_V^{-1}J_0$ and $c_0=k_0^{-1}\gamma$. The additional centralizer coset is $Z(\widetilde X)c_0$, with $c_0^2=-I$. The two signs for $c_0$ match after changing $P'_\gamma$ by a rational sign, preserving $\mu$. Thus the statements apply to the $t=1$ pair and return quotient $\Gamma/K$. The intermediate-block relations for $t=1$ require the block anchors for $(\chi_\eta,\psi_\eta)$ below.
\end{proof}

\begin{proof}
(i) Moreover, for $(\chi_\eta,\psi_\eta)$ in Proposition~\ref{prop:linear-abelian-zero-color-pair}, Lemma~\ref{lem:linear-zero-colour-ambient-model} gives field return $h$ and ordinary ambient $\Gamma$.

(ii) For $n\geq3$, Lemma~\ref{lem:linear-zero-color-field-anchor} supplies cyclic field anchors on $J/X$ and coefficient relations for $(\chi_\eta,\psi_\eta)$. To assemble the actual layers, choose $J$ containing $X$ in this frame, and write $Y=\widetilde XJ$ with $\widetilde X\cap J=X$. Put $H=N_Y(D)$, so the specified common quotient is $J_0=Y/X\cong H/M$. Use the fiber-product framework on $Y\times_{J_0}H$ from \cite[Proposition 2.4 and Corollary 2.5]{GMdraft} for $J_0$. The common-factor transport on $J_0$ is as in \cite[Section 3.2]{GMdraft}. Accordingly, on $Y\times_{J_0}H$, the selected representations give $\mathcal P\otimes\mathcal Q^\vee$. The specified restriction to $X\times M$ has multiplicity one. Its centralizer image $Z_\Delta$ acts trivially by common scalars, $\mu$ cancels. These lemmas apply to the $\mathcal H_\ell$-stabilizer under fixed-field conditions.

Thus $V$ has two idempotent sums over $\Irr(\widetilde X/V)$ for $X\leq V\leq\widetilde X$, from the free determinant orbit of $V$. Brauer-image orthogonality identifies blocks over $V$ as correspondents. Hence $(\chi_\eta,\psi_\eta)$ has its block relation at $V$. Twist the global field extension $\widehat\chi_\eta$ by common quotient line $\xi_0$, matching its field fiber. Ratio $\xi$ of the local extensions is $\mathcal H_\ell$-fixed, since their $\chi_\eta$ Galois returns agree. Extend $\xi$ to $J/X$ with trivial graph part. Then $\xi$ preserves the diagonal layer. For $J/X$, the correction of \cite[Corollary 2.2]{TangFurtherAM} requires a line $\epsilon$ of graph order at most $2$. Thus the rational sign $\epsilon$ preserves $\mu$ and the completed field layer $J/X$.

Put $T=Y[b]$. The determinant twists on $\widetilde X$ give the maximal free orbit over $b$. By \cite[Proposition 3.9]{MuraiNormalBlocks}, $\widetilde X=\widetilde X[b]\leq T$. Since $Y=\widetilde XJ$, it follows that $T=\widetilde X(T\cap J)$. Compare the local extension on $T\cap H$ with the good extension from \cite[Theorem 2.1]{TangFurtherAM}. Write $\alpha$ for their ratio, uniqueness makes its $\ell'$-part of $\alpha$ trivial on $\widetilde X$ and $T\cap J$. Hence that part is trivial on $T$, while the remaining $\ell$-power line fixes blocks. Thus $T$ has zero discrepancy, so Lemma~\ref{lem:common-dade-error} gives $(\chi_\eta,\psi_\eta)$ block relations on mixed groups $V$ of diagonal--field--graph type. The $\mathcal H_\ell$-fixed corrections retain $\mu$ and the central scalars.
Thus $t=1$ holds for arbitrary field degree $f$. The return kernel fixes labels $\eta$, and normalized traces match blocks for $\eta$ on each cyclic layer $L$. Finally, Dade calculations treat mixed groups $V$. This concerns linear unipotent $t=1$ pairs. Separate sources handle torus labels $t\ne1$, larger weights $w$, unitary groups $\mathrm{SU}_n(q)$ and other block primes.

(iii) $\delta_\sigma$ is common by Lemma~\ref{lem:linear-zero-color-graph-sign}, $(\chi_\eta,\psi_\eta)$ retains field return $h$ and inner graph correction when $n=2$.
\end{proof}

\begin{lemma}\label{lem:linear-abelian-central-quotients}
For linear or unitary special $X$, suppose $e=\operatorname{ord}_\ell(\varepsilon q)>1$ and $0<w<\ell$. Then the actual defect $D=(T_\ell)^w$ is radical in $X$. If $Z_0\leq Z(X)$ is stable in the ambient, then $DZ_0/Z_0$ is radical and $N_{X/Z_0}(DZ_0/Z_0)=N_X(D)/Z_0$. For perfect $X\lhd Y$, quotient centralizers satisfy $C_{Y/Z_0}(X/Z_0)=C_Y(X)/Z_0$. The pair $(\chi,\psi)$ descends through $Z_0$-block corners.
\end{lemma}
\begin{proof}
For this unipotent source $X$, use $e=\operatorname{ord}_\ell(\varepsilon q)>1$ and $0<w<\ell$. The upper normalizer has core factor $X_0$ and active quotient $C_e\wr\mathfrak S_w$ over $T^w$. Since $e\mid\ell-1$ and $w<\ell$, the active quotient has $\ell'$-order. Its normal $\ell$-subgroups therefore lie in $(T_\ell)^w=D$. The core factor $X_0$ has a defect-zero block, so $O_\ell(X_0)=1$. Consequently $O_\ell(N_{\widetilde X}(D))=D$.
The lower normalizer $N_X(D)$ is normal in $N_{\widetilde X}(D)$, and its $\ell$-core is characteristic there. Thus $O_\ell(N_X(D))\leq D$. The reverse inclusion follows from $D\lhd N_X(D)$. Hence $O_\ell(N_X(D))=D$, so $D$ is radical in $X$.

Let $Z_0\leq Z(X)$ be stable in the ambient $Y$. Its order is prime to $\ell$, and $DZ_0=D\times Z_0$ has $D$ as its unique Sylow $\ell$-subgroup. A normalizer of $DZ_0$ must therefore normalize $D$, giving $N_{X/Z_0}(DZ_0/Z_0)=N_X(D)/Z_0$. Let $U$ be the preimage of the $\ell$-core of this quotient. The subgroup $Z_0$ is a central Hall $\ell'$-subgroup of $U$. Schur--Zassenhaus gives an $\ell$-complement $P$, conjugacy makes $P$ unique because $Z_0$ is central. It is characteristic in $U$, hence normal in $N_X(D)$, so it lies in $D$. The reverse inclusion is immediate. Therefore $DZ_0/Z_0$ is radical in $X/Z_0$.

Assume $X$ is perfect and normal in $Y$, with $Z_0$ stable in $Y$. If $yZ_0$ centralizes $X/Z_0$, then the commutators $[y,x]$ lie in $Z_0$ for $x\in X$. Since $Z_0$ is central in $X$, they define a homomorphism $X\to Z_0$. Perfectness makes the homomorphism trivial. Hence $y\in C_Y(X)$ and $C_{Y/Z_0}(X/Z_0)=C_Y(X)/Z_0$. For the inductive comparison, let $Z_0$ be the central-character kernel for $(\chi,\psi)$, with mixed stabilizer $\Gamma_{Z_0}$. The identities on $\Gamma_{Z_0}$ transport the associated pair $(\chi,\psi)$. Block and mixed relations descend through $Z_0$-corners by Lemma~\ref{lem:morita-quotient} and Proposition~\ref{prop:quotient-square}.
\end{proof}

\begin{proposition}\label{prop:linear-nonzero-torus-diagonal-pair}
Let $B$ be the specified unipotent block of $\widetilde X=\mathrm{GL}_n(q)$, with $e>1$ and $0<w<\ell$. For nontrivial torus parameter $\theta$, let $\eta$ encode the ordered zero-color quotient $Q_0$ and nonzero-color partitions $\nu_O$. They define parents $\rho_{\theta,\eta},\tau_{\theta,\eta}$, height zero in the classification range, $\mathbb Q(\rho_{\theta,\eta})\subseteq\mathbb Q(\tau_{\theta,\eta})$. The stabilizers of $(\rho,\tau)$ match after determinant restriction. For $X\leq V\leq\widetilde X$ and $\xi\in\Irr(V/X)$, the pair satisfies block correspondence.
\end{proposition}
\begin{proof}
Set $\widetilde X=\mathrm{GL}_n(q)$, $X=\mathrm{SL}_n(q)$, $\ell$ odd, $\ell\nmid q(q-1)$, and $e=\operatorname{ord}_\ell(q)>1$. For these choices, the block has $e$-core $\kappa$, weight $0<w<\ell$, and actual defect $D=(C_{\ell^a})^w$, where $a=v_\ell(q^e-1)$. Now write $N=N_{\widetilde X}(D)$, $M=N_X(D)$ and $C$ for its upper correspondent. Use nontrivial $\theta\in\Irr(D)$.
For $\ell\geq5$, \cite[Theorem 5.2, Proposition 5.5 and Theorem 5.6]{BroughSpathTypeA} gives block membership and exhaustion for $B$. The height-zero parameter $s$ lies in the central $\ell$-part of the specified cuspidal Levi $L^*$. Its core factor $X_0^*$ has scalar center of order $q-1$, prime to $\ell$, so the parameters are dual to $D$. Let $m_0$ be the trivial-color multiplicity and $m_O$ the multiplicity on each nontrivial $q$-orbit $O$. Since the nontrivial orbits have length $e$, the corresponding centralizer is $\mathrm{GL}_{r+em_0}(q)\times\prod_O\mathrm{GL}_{m_O}(q^e)$. Its first factor has partition labels $\alpha_0$ with $e$-core $\kappa$ and quotient size $m_0$, the others have arbitrary labels $\nu_O\vdash m_O$. Cited identities place these characters in $B$. Thus $D$-packets exhaust height-zero characters of $B$.

Now fix $\prec$ as abacus runner order and phase $x\overset{r_0}{\mapsto} x^q$. The zero-color coefficient for $C_e\wr\mathfrak S_{m_0}$ has multipartition equal to the $e$-quotient of $\alpha_0$ in that order. For nonzero $O$, use $\nu_O$ on both sides. Thus define $\rho_{\theta,\eta}\mapsto\tau_{\theta,\eta}$. Comparison with the source map for $D$ requires matching conventions. Thus use labels $(\theta,\eta)$ for the common-factor calculation.
Since $m_0+\sum_Om_O=w<\ell$, the quotient hook lengths are below $\ell$. The $e$-quotient of $\alpha_0$ gives $m_0$ hooks divisible by $e$. Each $\nu_O$ contributes $m_O$ hooks over $\mathbb F_{q^e}$. Exponent lifting gives each denominator contribution $a$ to its $\ell$-valuation. Thus $v_\ell(\rho_{\theta,\eta}(1))=v_\ell(|\widetilde X|)-aw$. Since $|D|=\ell^{aw}$, every listed $\rho_{\theta,\eta}$ has height zero.
Its degree $\rho_{\theta,\eta}(1)$ need not be prime to $\ell$. Accordingly, use general Green operators for $\widetilde X$ in \cite[Section 3]{GMdraft}, and Harish--Chandra operators for $\rho_{\theta,\eta}$ as applicable. However, some results require $\ell'$-degree or Sylow endpoint $P$. Retain these hypotheses for $\rho$. The free determinant orbit yields irreducible $\chi=\rho|_X$ and $\psi=\tau|_M$, with target block $b_D$.

For the value-field comparison, let $\sigma$ be an absolute Galois automorphism with $\tau^\sigma=\tau$. Clifford uniqueness on $D$ preserves nonzero orbits and partitions under $\sigma$. However, the coefficient at $0$ may change under $\sigma(\zeta_e)$, but stability follows from $\tau^\sigma=\tau$. The global one-eigenvalue partition for $\rho$ is the rational unipotent label $\alpha_0$, nonzero centralizer factors of $s$ have rational unipotent labels for $\rho$. Hence Galois--Jordan compatibility fixes $\rho$, giving $\mathbb Q(\rho)\subseteq\mathbb Q(\tau)$. The argument does not require $\sigma$ to fix $\mu_e$.

The actual local idempotent $e_C=e_{b_\kappa}\epsilon_{(T_{\ell'})^w}$ is rational. If $\psi^\sigma=\psi$, then $\tau^\sigma$ belongs to $C$ and restricts to $\psi$, uniqueness of the parent in $C$ gives $\tau^\sigma=\tau$. Restriction also gives the converse, so $\mathbb Q(\tau)=\mathbb Q(\psi)$ and $\mathbb Q(\chi)\subseteq\mathbb Q(\psi)$. Put $A_0=\widetilde X/X\cong N/M$, $\mathfrak F=\widetilde X\times_{A_0}N$ and $K=\mathbb Q(\psi)$. Then $\beta=\operatorname{Res}_{\mathfrak F}^{\widetilde X\times N}(\rho\boxtimes\tau)$ is $K$-valued and restricts to $\chi\boxtimes\psi$ on $X\times M$ irreducibly with multiplicity one. Hence $\beta$ is irreducible. This is the multiplicity-one fibre-product setting of \cite[Proposition 2.4 and Corollary 2.5]{GMdraft} on $A_0$. For the larger fibre product $\mathfrak F'$, the Hom construction uses \eqref{eq:A-nonsplit-actual-source-operator} and \eqref{eq:A-nonsplit-restoring-return} on $\mathfrak F'$, retaining operators $P$ and their returns $\mathcal R$.

Both parents are trivial on scalar $Z(\widetilde X)$ in the specified blocks. Hence $\rho\boxtimes\tau^\vee$ is trivial diagonally. For $\sigma\in\mathcal H_\ell$, the common color action fixes $\rho$ exactly when it fixes $\tau$, since $\sigma$ fixes $\mu_e$. Thus $(\rho,\tau)$ and their parent blocks $B,C$ determine mixed stabilizers. For each $X\leq V\leq\widetilde X$, Brauer idempotents identify the blocks of $\rho|_V$ and $\tau|_{N_V(D)}$ as correspondents. A quotient coefficient $\xi\in\Irr(V/X)$ may move blocks, common $\xi$-twists move both. Thus $\operatorname{bl}((\tau|_{N_V(D)})\xi)^V=\operatorname{bl}((\rho|_V)\xi)$ for this parent pair and each $\xi$.
\end{proof}

\begin{lemma}\label{lem:linear-abelian-factor-and-lifts}
For unipotent labels $(\theta,\eta)$, global Green and Harish--Chandra operators $P_j$ and local operators $Q_j$ share factor $\alpha$ with the core. For odd $q$ and even $e$, the lifts satisfy $u^f=v$, $v^e=-I$, $c_*^2=1$ and $c_*u=uc_*$. The Hom construction for $(\chi,\psi)$ gives the mixed central relation on $\operatorname{Hom}(W,V)$, retaining all internal return matrices.
\end{lemma}
\begin{proof}
For $B,C$, retain the actual embeddings of $X_0$ and $N$. Mixed operations stabilize $B,C$ with free $\Delta$-orbits. Hence a restoring determinant line $\delta$ must be trivial. Otherwise $B^\delta\ne B$. In the notation of \cite[Section 3.2]{GMdraft}, this gives $\delta_a=1$ and $t_a=0$ on the stabilizer.

For even $q$, the ordered model has factor $\alpha_\rho(a,b)$, namely
\[
 \alpha_\rho(a,b)=\epsilon_{\sigma_a}^{\,L_\rho(b)+\gamma_b H_\rho},
 \; \epsilon_\sigma=\sigma(\sqrt q)/\sqrt q,
 \; H_\rho=E(\alpha_0)+\sum_OeE(\nu_O),
\]
Here $L_\rho$ is the weighted shuffle length and $E$ the content index. The core contributes $\epsilon_{\sigma_a}^{\gamma_b E(\kappa)}$. If $e$ is odd, $\mathcal H_\ell$ fixes $\sqrt q$, so both factors are $1$. For even $e$, each moved cuspidal rank is $e$, making the shuffle contribution even. Moreover, $eE(\nu_O)$ is even, and the $e$-rim-hook calculation gives $E(\alpha_0)\equiv E(\kappa)\pmod2$. Hence $\alpha_\rho$ equals the core factor for $\kappa$. The active model in \cite[Lemma 3.9]{GMdraft} has factor $1$. It retains embedding and return $h$.

For odd $q$ and odd $e$, the operator formulas before the $\ell'$-degree conclusion in \cite[Section 3.2]{GMdraft} have relative signs $(-1)^{t_aL_N(b)}$ and $(-1)^{t_a(L_R(b)+L_w(b))}$. At $t_a=0$ both are $1$, leaving the core factor $\alpha_{\mathrm{core}}$. Each nonzero cuspidal rank is $e$, so odd-rank transport uses $\iota$, the source embedding, by \cite[Lemma 3.12]{GMdraft}. For even $e$, each nonzero cuspidal torus line has $\ell$-power order. Hence $\theta_i(-1)=1$ and $b_i=0$. In its Lemma 3.19 notation, $B=Q_a=X_a=K_a=0$, the last equality also uses $t_a=0$. Thus the two difference exponents are $0$, namely
$(Sk_a+P\gamma_a)K_b+BLk_a\gamma_b+Et_a\gamma_b,
 \; Rk_aX_b$
give relative cochain $1$. This substitution does not require $E=0$. Its listed contributions vanish because $t_a=0$. Shuffle and rim-hook comparisons match $\nu_O$ Specht terms.

For odd $q$ and even $e$, retain the torus scalars of \cite[Lemmas 3.17--3.18]{GMdraft} for $\theta_i$. This cuspidal line has $\ell$-power order and is trivial on $\mathbb F_q^\times$, since $\ell\nmid q-1$. Thus its central character is $1$. The element $s_\sigma$ has order dividing $2(p-1)$, and $i_0$ has order dividing $4$. Because $e>1$ implies $\ell\nmid p-1$, both orders are prime to $\ell$. Hence $\theta_i(s_\sigma)=\theta_i(i_0)=1$. Together with $b_i=0$, this identifies raw and normalized $\theta_i$ source operators. The actual relation $v^e=-I$ remains.

For odd cuspidal rank $v$, the GG model uses determinant-one $t(a)=\operatorname{diag}(a^{(v-1)/2},\ldots,a^{-(v-1)/2})$ from \cite[Lemma 3.12]{GMdraft}. Over $E=F(\zeta_p)$, with $F=\mathbb Q(\zeta_{\ell^a})$, its semilinear operators are $S_\sigma h(g)=\sigma(h(t(a_\sigma)^{-1}g))$. The additive-character changes cancel, giving $S_\sigma S_\tau=S_{\sigma\tau}$. Moreover, the cuspidal projector over $F$ has multiplicity one. The field operator $F_v$ commutes with $S_\sigma$. Hence $F_v$ descends with the model to $F$.

For even cuspidal rank $v$, the central character of $\theta_i$ is trivial. Its torus scalars make $\alpha$ strict for field, graph and $\sigma$-coefficient cross actions, with GM-normalized $\alpha$. Thus on the action kernel $K$, Harish--Chandra and Hecke models use $F(\sqrt q)$, using the real root $\sqrt q$. These conclusions use operators for $\theta_i$. The base-character field $\mathbb Q(\chi)$ alone is insufficient.

For even $q$ or odd $e$, use the extension-field lifts $t\overset{u_0}{\mapsto} t^p$ and $t\overset{r_0}{\mapsto} t^q$, with $u_0^f=r_0$, and commuting trace-form graph representative $c_0$. These preserve $D,N$ and $K'=(T_{\ell'})^w$. For odd $q$ and even $e$, use the choice in \cite[Lemma 3.15]{GMdraft}. Put $L_e=(q^e-1)/(q-1)$ and let $\Delta$ be the Moore determinant. Now $z$ satisfies $z^{q^e}=-z$ and $z^{L_e}=\Delta^{-1}$, set $x=z^{p-1}$, $y=z^{q-1}$ and $b=z^2$.

From $z^{q^e}=-z$ one has $z^{2(q^e-1)}=1$. Since $\ell$ is odd, the $\ell$-part $z_\ell$ lies in $\mathbb F_{q^e}^{\times}$. Moreover, $\ell\nmid q-1$ makes $z_\ell^{L_e}=1$. Replacing $z$ by $zz_\ell^{-1}$ preserves both defining equations and makes $z$ an $\ell'$-element. Thus $x,y,b\in T_{\ell'}$. The actual lifts $u=xu_0$, $v=yr_0$ and $c_*=\operatorname{Int}(b^{-1})c_0$ retain $u^f=v$, $v^e=-I$, $c_*^2=1$ and $c_*u=uc_*$, with determinant-one linear parts. On $N/K'$, the actions of $u,v,c_*$ are power and inversion, fixing phase $r_0$ and position lifts $\mathfrak S_w$. The selected block kills $K'$, so the image of $v$ has order $e$ there, while $v^e=-I$ remains the actual relation.

For $(\rho,\tau)$, take semilinear operators $P_j,Q_j$ with the common factor $\alpha$, so $P_jP_k=\alpha(j,k)P_{jk}$ and $Q_jQ_k=\alpha(j,k)Q_{jk}$. On $\mathcal V=\Hom(W,V)$ define the diagonal action $\Pi(x,y)h=\rho(x)h\tau(y)^{-1}$, and set $U_j(h)=P_jhQ_j^{-1}$. Thus scalar factors cancel, giving $U_jU_k=U_{jk}$. The restriction to $X\times M$ is $\chi\boxtimes\psi^\vee$ with multiplicity one. For field return $v_{\mathrm{all}}$, its action is $\Pi(v_{\mathrm{all}},v_{\mathrm{all}})$, treat graph inner corrections on $\mathcal V$ and diagonal central scalars on $\mathcal V$. By the full-centralizer identification for $\mathcal V$ and the action-image calculation for $D$, \cite[Lemma 3.4 and Proposition 3.5]{GMdraft} gives the mixed $\geq_c$ pair. The labels are $(\theta,\eta)$. The zero-color label is the $e$-quotient of $\alpha_0$, and each nonzero orbit uses $\nu_O$ on both sides. Thus $\alpha$ matches across core $X_0$ and shuffle/hook comparisons, $u^f=v$ and, for odd $q$ and even $e$, $v^e=-I$, $c_*^2=1$ and $c_*u=uc_*$. All $U_j$ retain internal return matrices $R_j$. The image and centralizer for $X$ are calculated before the $t=1$ anchor and \eqref{eq:A-actual-normalizer-det}. Thus it applies to $(\theta,\eta)$.
\end{proof}

\begin{proposition}\label{prop:linear-abelian-Dade-pair}
For linear unipotent source $X$ with abelian defect $D$, the pointwise action kernel $K$ is the cyclic $\ell'$-group computed below. The preimage of $K$ identifies the Dade group $T$. For $(\chi,\psi)$, the diagonal and field-$\ell$ coefficient argument and a rational sign $\epsilon$ give ordinary intermediate-block relations for $(\chi,\psi)$. Every inverse-factor coefficient $u$ is covered, while $\epsilon$ preserves mixed functions $\mu$, central scalars $\nu$ and actual returns $h$.
\end{proposition}
\begin{lemma}\label{lem:linear-abelian-pointwise-kernel}
For $D$, retain the source of Proposition~\ref{prop:linear-abelian-Dade-pair}. Write $q=p^f$, $f=\ell^k m$ with $(m,\ell)=1$, $h_p=\operatorname{ord}_\ell(p)$, $d=(h_p,m)$, $t=m/d$ and $e=h_p/d$. Modulo actual $q$-phases, the pointwise kernel $K$ is the cyclic $\ell'$-group below. Hence no nontrivial field $\ell$-part centralizes $D$ pointwise.
\end{lemma}
\begin{proof}
Now write $q=p^f$ and $f=sm$, where $s=\ell^k$ and $(m,\ell)=1$. Next put $h_p=\operatorname{ord}_\ell(p)$, $d=(h_p,m)$, $t=m/d$ and $a_0=v_\ell(p^{h_p}-1)$. Since $h_p\mid\ell-1$, it is prime to $s$. Hence $e=\operatorname{ord}_\ell(p^f)=h_p/d$. Lifting the exponent gives $a=v_\ell(q^e-1)=a_0+k$, and the order of $p$ modulo $\ell^a$ is $h_ps$.

In $U=(\mathbb Z/\ell^a\mathbb Z)^\times/\langle q\rangle$, the class of $p$ has order $ds$, because $\langle q\rangle$ has order $e$ in $\langle p\rangle$. Thus $p^m$ has order $s$ in $U$, using $d\mid m$ and $(m,s)=1$. Similarly, $p^s$ has order $d$ in $U$. The field $\ell$-part, generated by $\varphi^m$, therefore acts faithfully on $U$.

A pointwise centralizer of $D$ fixes each independent coordinate of $D$. A $q$-phase cancels field--graph power on $D$, so that power has image $1$ in $U$. The field $\ell$-part has order $s$ in $U$, while other field--graph images have $\ell'$-order. Thus no nontrivial field $\ell$-part occurs. The remaining kernel $K$ is
\[
 \begin{array}{c|c}
 e\text{ odd},\ d\text{ odd}&K=\langle\varphi^{f/t}\rangle\cong C_t\\
 e\text{ odd},\ d\text{ even}&K=\langle\varphi^{f/(2t)}\gamma\rangle\cong C_{2t}\\
 e\text{ even}&K=\langle\varphi^{f/t}\rangle\times\langle\gamma\rangle\cong C_t\times C_2.
 \end{array}
\]
Since $(m/d,h_p/d)=1$, the case of even $e=h_p/d$ has odd $t=m/d$. Thus all three $K$ are cyclic of $\ell'$-order. These describe the action on $D$ modulo the actual $q$-phases. The field lift retains return $h$ in $N$.
\end{proof}

\begin{lemma}\label{lem:linear-abelian-field-coefficients}
For the source system of $D$ in Proposition~\ref{prop:linear-abelian-Dade-pair}, suppose $Y/\widetilde X$ is a field $\ell$-group, with common factor inflated from $Y/\widetilde X$. For each $X\leq V\leq Y$ and irreducible inverse-factor coefficient $S$, the local block $C_I$ and global block $B_V$ satisfy $C_I^V=B_V$, where $I=N_V(D)$. The associated pair $(\chi,\psi)$ and mixed comparisons are retained.
\end{lemma}
\begin{proof}
For $Y/\widetilde X$ as a field $\ell$-group, normalize the common factor on $Y$ via the parent model, inflated from $Y/\widetilde X$. For $X\leq V\leq Y$, put $V_0=V\cap\widetilde X$, $I=N_V(D)$ and $I_0=N_{V_0}(D)$. The quotient $V/V_0$ is an $\ell$-group. The actual identification gives $I/I_0\cong V/V_0$. For any irreducible inverse-factor coefficient $S$, inflation makes $S$ restrict ordinarily to the cyclic group $V_0/X$. By Clifford theory, constituents of $S$ form one $V/X$-orbit $\mathcal O$.

The global restrictions to $V_0$ and local restrictions to $I_0$ lie over block orbits $\{b_\xi\}$ and $\{c_\xi\}$, with $c_\xi^{V_0}=b_\xi$ by the diagonal step. For distinct $\xi\in\mathcal O$, the free determinant orbit separates $b_\xi$ and $c_\xi$. By Fong--Reynolds, the $\ell$-group quotients give $\mathcal O$ covering blocks $B_V,C_I$, one on each side. Since $D\lhd I$ and $C_V(D)\leq I$, the induced block $C_I^V$ is defined. Put $E_{\mathcal O}=\sum_{\xi\in\mathcal O}e_{b_\xi}$ in $Z(kV)$, and let $\operatorname{pr}_{I_0}$ project onto the terms supported on $I_0$. For $\xi_0\in\mathcal O$, the central-character calculation of \cite[Section 14.3]{Feitdraft} gives $\lambda_{C_I^V}(E_{\mathcal O})=\lambda_{c_{\xi_0}}(\operatorname{pr}_{I_0}E_{\mathcal O})=\lambda_{b_{\xi_0}}(E_{\mathcal O})=1$. The final equality uses orthogonality of $e_{b_\xi}$ for distinct $\xi$. Thus $C_I^V$ covers the orbit $\mathcal O$, and uniqueness gives $C_I^V=B_V$. The coefficient $S$ was arbitrary, including dimension greater than $1$. The individual moved blocks $b_\xi$ remain distinct. Thus $(\chi,\psi)$ retains mixed functions and actual returns $h$. The remaining $\ell'$-directions use the assembly of $K$ below.
\end{proof}

\begin{proof}
For Proposition~\ref{prop:linear-abelian-Dade-pair}, take $K$ with its lifts from Lemma~\ref{lem:linear-abelian-pointwise-kernel}. Let $Y$ be the ordinary stabilizer of $\chi$ in the actual ambient, and each $K$-direction preserves nonzero cuspidal orbits by $q$-phases and fixes labels. Their preimage $J=\widetilde X K$ lies in $Y$. The Dade inclusion $Y[b]\leq X C_Y(D)$ used in \cite[Section 14.3]{Feitdraft} gives $Y[b]\leq J$. For $J\leq Y[b]$, compute local covering blocks for $J$. Use Harris--Kn\"orr for $J$, with its core extension. For $\ell$-layers, Lemma~\ref{lem:linear-abelian-field-coefficients} gives relations for each $S$ of inverse factor.

For $J=\widetilde X K$, the stated GM model makes $(\chi,\psi)$ genuine. Its factors and comparisons on $J$ remain as computed. Now take $X\leq L\leq J$ with $L/X$ cyclic, and put $I=N_L(D)$, $L_0=L\cap\widetilde X$, $I_0=I\cap N$ and $R=I\cap K'$. The torus norm gives $N=MK'$. Intersecting with $L_0$ gives $I_0=MR$, and let $\lambda\in\Irr(L/X)$ stabilize the selected local covering block $c$. This block lies in the trivial $R$-character component, so $\lambda|_R=1$. Since $\lambda|_M=1$, it factors on $I$ through $I/I_0\cong L/L_0$.

Use the specified actual quotient by $R$. Indeed, the source normalizer algebra in $I/R$ splits into an active factor $A_0$ and a cyclic field--graph extension $E$ of the core. The core in $E$ has its stated genuine defect-$0$ extension. Thus $A_0$ has one block. Distinct lines on $I/I_0$ change the core block, so $\lambda$ is trivial. Thus $\Irr(L/X)$ acts freely on the selected block $c$. Harris--Kn\"orr transports the $c$-count globally, giving $|\operatorname{Bl}(L\mid b)|=|L/X|$. By \cite[Proposition 3.9]{MuraiNormalBlocks}, the cyclic $\ell'$-layer $L/X$ satisfies $L=L[b]$. Applying this to $L=X\langle x\rangle$ for $x\in J$ gives $J\leq Y[b]$. Together with the earlier inclusion, $Y[b]=J$ and $J[b]=J$. This count for $J$ therefore uses the local quotient for $I$, its core extension, actual return $h$ and killed $\ell'$-torus kernel.

Apply \cite[Theorem C(b)(2)]{KoshitaniSpathInduced} to $X\lhd J$, using the genuine global extension with $J=J[b]$. Since $J/X$ has $\ell'$-order, the Sylow-preimage condition for $J/X$ reduces to the base, and $\psi$ is retained. It gives an extension $\eta$ on $N_J(D)$ with required restriction blocks for $X\leq V\leq J$. Compare $\eta$ with the original local extension $\mathcal Q|_{N_J(D)}$. By Gallagher's theorem, one line $\lambda\in\operatorname{Lin}(J/X)$ satisfies $\eta=(\mathcal Q|_{N_J(D)})\lambda$.

At $V=\widetilde X$, the original local block $C$ and its $\lambda$-twist both induce to $B$. Their common defect group is $D$, so the unique Brauer correspondent gives $C^\lambda=C$. The free determinant-block orbit forces $\lambda|_N=1$. Since $\widetilde X=XN$, it follows that $\lambda|_{\widetilde X}=1$. Thus this line on $J$ inflates from $J/\widetilde X=K$.

The specified GG descent puts the $J$-model over $F(\sqrt q)$, where $F=\mathbb Q(\zeta_{\ell^a})$. Now choose $\iota\in\mathcal H_\ell$ to invert the $\ell$-power roots and fix the $\ell'$-roots. On $F(\sqrt q)$, the action of $\iota$ is complex conjugation and fixes $\ell$-regular values. Hence the global block $B_J$ is real. Representatives of $K$ have active factor $1$ or a real sign. The core $E_0$ is common and has real defect-$0$ extension. Thus $C_J$ is real. Harris--Kn\"orr sends $B_J$ to the real block of $\eta$.

Both local blocks cover $C$, because $\lambda$ is trivial on $N$. Taking complex conjugates of $\eta=(\mathcal Q|_{N_J(D)})\lambda$ gives the same block twisted by $\lambda^{-1}$. The core covers admit a free $K$-line action, so $\lambda=\lambda^{-1}$ and $\lambda^2=1$.

For the full field--graph quotient $Q$, the sign $\lambda$ extends to $Q$. For odd $e,d$, the possible nontrivial two-part of $K$ equals the full field $2$-part. When $e$ is odd and even $d$, the generator of $K$ has a graph part. For even $e$, the two-part of $K$ is the graph. Thus $\lambda$ comes from a rational sign $\nu$ of field or graph type on $Y$. It is trivial on $\widetilde X$ and the prescribed centralizer, and $\mathcal H_\ell$ and ordinary conjugation fix $\nu$. Multiplying the local associated representation by $\nu$ preserves the factor, comparisons and returns $h$. Its restriction to $N_J(D)$ gives $\eta$. The restriction of $\nu$ is the canonical discrepancy on $J$, the exact Dade group. For $J$, Lemma~\ref{lem:common-dade-error} gives block relations at each $V\leq Y$ containing $X$, for each inverse-factor coefficient $S$. For $J$, use the class-sum argument \cite[Definition 14.36 and Proposition 14.44]{Feitdraft}. Its $J$-transport under actual actions carries $(\chi,\psi)$ to the inductive ambient $G$.

Thus the unipotent branch with defect $D$ holds for all parities of $q,n,e,f$. Block classification gives the domain for $D$, and common operators give $(\chi,\psi)$. The calculation for $J$ and sign $\nu$ give block relations for $J$. Thus the residual diagonal $2$-part is retained in the $J$ calculation without assuming it cyclic, with $(\chi,\psi)$ unchanged and block relations satisfied.
\end{proof}

\begin{proposition}\label{prop:linear-abelian-three-blocks}
Let $\ell=3$, $q\equiv-1\pmod3$ and $0<w<3$, and let $B$ be a linear unipotent block with $2$-cuspidal source, whose mixed pair $(\chi,\psi)$ is as above, with defect $D=(C_{3^a})^w$. The block and sign construction for $B$ applies to its cyclic kernel $K$ of order prime to $3$.
\end{proposition}
\begin{proof}
For $\ell=3$, the condition $e>1$ forces $e=2$ and $q\equiv-1\pmod3$. Therefore $p\equiv-1\pmod3$ and $f$ is odd. By \cite[Assumptions 2.1.2 and 2.2.3, Propositions 2.1.6--2.1.7 and 2.3.5--2.3.6]{EnguehardJordanBlocks}, for type $A$ and its stated Mackey hypothesis, the $2$-cuspidal datum determines a maximal $B$-Brauer pair on $L=\mathrm{GL}_r(q)\times(\mathbb F_{q^2}^\times)^w$, with $D=(C_{3^a})^w$ and $0<w<3$. The block on $L$ is the product of its defect-$0$ core block and principal blocks on $w$ tori.

For $\ell=3$, the series-intersection formula for $B$ and \cite[Theorem 5.2]{BroughSpathTypeA} give height-zero range for $B$. The trivial-color partition has $2$-core $\kappa$. Each nontrivial inversion orbit $\mathcal O$ admits an arbitrary partition $\pi$. Their quotient hooks have lengths below $3$, so the Green calculation gives $v_3(\rho(1))=v_3(|\widetilde X|)-aw$ for each listed $\rho$. Thus these $B$-labels have height zero. For $\ell\geq5$, use \cite[Proposition 5.5]{BroughSpathTypeA} only for block preservation.

Thus $W=C_2\wr\mathfrak S_w$ has order prime to $3$. The local idempotent is $e_{b_\kappa}\epsilon_{K'}$. The determinant norm and free $B$-orbit yield unique lower restrictions. For $e=2$, use the GM operators. For $p$ odd, the cuspidal central character equals $1$, $s_\sigma$ has order dividing $2(p-1)$, and $i_0$ has order dividing $4$. Both orders are prime to $3$ because $p\equiv-1\pmod3$, so the same scalar substitutions for $p$ apply. For even $q$, use the extension-field model and $\epsilon$ as zero-color sign, fixed by $\mathcal H_3$ in both cases. Oddness of $f$ gives its chosen $f$th root. For odd $p$, the actual relations $v^2=-I$ and corrected graph square $-I_{\mathrm{act}}$ remain. Only the local $K'$ quotient kills that element.

Write $f=3^km$ with $3\nmid m$. Since $f$ is odd, $m$ is odd. Also $\operatorname{ord}_3(p)=2$ gives $d=(2,m)=1$. Hence the actual action kernel is $C_m\times C_2$, cyclic of order prime to $3$. The preceding even-period operators for $K$ give the same quotient and extension $E$ of the core on $C_m\times C_2$. Thus $K$ has maximal covering-block count and $B$-covers follow by Harris--Kn\"orr. $\psi$ is retained by \cite[Theorem C(b)(2)]{KoshitaniSpathInduced}, with global sign $\nu$ as discrepancy. Thus at $3$ has the same unipotent assembly for $B$. Nonunipotent sources and weights $w\geq\ell$ retain separate constructions, as do period $1$ and general unitary sources.
\end{proof}

\begin{lemma}\label{lem:linear-quadratic-source-setup}
For odd $q,\ell$ with $\ell\nmid q(q-1)$, let
$e=\operatorname{ord}_\ell(q)>1$. In $\widetilde X=\mathrm{GL}_n(q)$,
take the non-scalar parameter $s=\operatorname{diag}(I_{n_+},-I_{n_-})$ and source blocks with cores $\kappa_\pm$ and weights
$0\leq w_\pm<\ell$, where $w_++w_->0$. By hypothesis, the following hold for $s$.
\begin{itemize}
\item[(i)] For $s$, the global height-zero parents $\rho$ have height-zero factor labels $(\rho_+,\rho_-)$ and the valuation below.
\item[(ii)] For $s$, the local source with core $\xi$ and torus line $\lambda$ induces to its Brauer correspondent $b$, with $\ell$-height-zero labels and valuations for $b$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) By hypothesis, let $q$ and $\ell$ be odd, with $\ell\nmid q(q-1)$, and put $e=\operatorname{ord}_\ell(q)>1$ and $a=v_\ell(q^e-1)$. For $\widetilde X=\mathrm{GL}_n(q)$, take the non-scalar $\ell'$-parameter $s=\operatorname{diag}(I_{n_+},-I_{n_-})$, with $n_+,n_->0$. Its centralizer is $\mathrm{GL}_{n_+}(q)\times\mathrm{GL}_{n_-}(q)$. Choose unipotent blocks $B_\pm$ with cores $\kappa_\pm$ of sizes $r_\pm$ and weights $0\leq w_\pm<\ell$, where $n_i=r_i+ew_i$. Assume $w_++w_->0$, although the total weight may reach $\ell$.

Let $\delta$ be the quadratic character of $\mathbb F_q^\times$, and choose $\rho_\pm\in\Irr(B_\pm)$. The corresponding global parent $\rho$ is
$\rho=R_{\mathrm{GL}_{n_+}\times\mathrm{GL}_{n_-}}^{\widetilde X}
             (\rho_+\otimes(\delta\circ\det)\rho_-).$
The cuspidal supports of $\rho_+$ and $(\delta\circ\det)\rho_-$ have distinct $\ell'$-parts, so $\rho$ is irreducible. The Jordan correspondence for $s$ preserves heights and describes defects \cite[Theorem 1.4 and Section 2.1]{EnguehardJordanBlocks}. For $s$, \cite[Section 2]{SrinivasanQuadratic} also gives the construction for $s$. Hence height-zero parents $\rho$ correspond to height-zero labels of $\rho_+,\rho_-$, with $v_\ell(\rho(1))=v_\ell(|\widetilde X|)-a(w_++w_-)$. If $w_i=0$, use its core character of defect $0$.

(ii) Put $r=r_++r_-$. The inactive core $\xi$ is irreducible, with
$\xi=R_{\mathrm{GL}_{r_+}\times\mathrm{GL}_{r_-}}^{\mathrm{GL}_r}
       (\chi_{\kappa_+}\otimes(\delta\circ\det)\chi_{\kappa_-}).$
By the same calculation, $\xi$ has defect zero. If $r=0$, take $\xi=1$. On the $w=w_++w_-$ active tori $T=\mathbb F_{q^e}^\times$, let the $\ell'$-source line $\lambda$ be trivial on positive coordinates and $\delta\circ\operatorname{Norm}$ on negative coordinates, with inertia quotient $W_0=(C_e\wr\mathfrak S_{w_+})\times(C_e\wr\mathfrak S_{w_-})$. Thus the quadratic determinant extends $\lambda$ on the negative space. Untwisting $\delta\circ\det$, the source algebra has a defect-$0$ core and the single block of $D\rtimes W_0$.

Fong--Reynolds induction to $N_{\widetilde X}(D)$ gives the local block $b$. The cited maximum Brauer pair for $D$ has the same core $\xi$ and torus line $\lambda$, so $b$ is the Brauer correspondent. Degrees in $b$ include the permutation-index factor, although $w$ may be at least $\ell$, each $w_\pm<\ell$, and the resulting local valuation is $v_\ell(|N_{\widetilde X}(D)|)-aw$. Thus the $b$-labels have height zero.
\end{proof}

\begin{lemma}\label{lem:linear-quadratic-unequal-data}
For $s$ and source models of Lemma~\ref{lem:linear-quadratic-source-setup}, assume $(\kappa_+,w_+)\ne(\kappa_-,w_-)$. Then the quadratic correspondence for $s$ has block relations on each intermediate $V$, both mixed and ordinary, on $\mathrm{SL}_n(q)$ restriction, for every inverse-factor coefficient $S$. In particular, equal weights $w_+=w_-$ with unequal cores are included.
\end{lemma}
\begin{proof}
Assume $(\kappa_+,w_+)\ne(\kappa_-,w_-)$. A scalar preserving the semisimple colors $\{1,-1\}$ is $1$ or $-1$. As $-1$ exchanges the data, $B$ has a free determinant orbit. Thus $X=\mathrm{SL}_n(q)$ and $M=N_X(D)$ receive $(\chi,\psi)$ as unique irreducible restrictions. On $zI$ their common scalar is $\delta(z)^{n_-}=\delta(z)^{r_-+ew_-}$, possibly nontrivial. Twist by $\delta\circ\det$ the negative factor, retaining actual returns $h$ and inner corrections. Therefore $(\chi,\psi)$ retains mixed comparison.

The crossing difference $\Delta$ is given by $\Delta=n_+n_--r_+r_-=e(r_+w_-+r_-w_++ew_+w_-)$. Its mixed factor is $(\sigma(\sqrt q)/\sqrt q)^{\Delta\gamma}$. For even $e$, the exponent $\Delta$ is even. For odd $e$, the relevant Galois group fixes $\sqrt q$. Hence factors and comparisons for $(\chi,\psi)$ survive the merge. Hom retains $(\chi,\psi)$ after rational local induction, with return $h$ and common scalar.

For $n\geq3$ and use source and returns for $D$. Put $F=\mathrm{GL}_r(q)\times K'$ and $\chi_F=\xi\otimes\lambda$, a defect-zero character of $F$. Let $X\leq L\leq J$ have cyclic quotient $L/X$, and put $I=N_L(D)$ and $E=I\cap F$. By the determinant norm, $\chi_F|_E$ is irreducible and defect zero. If $\zeta\in\Irr(L/X)$ stabilizes the local block, comparison on $E$ and Clifford theory give $\chi_F^x=\chi_F\delta_0$ for some $x\in I$ and determinant line $\delta_0$. Field--graph transport preserves the two $\ell'$-colors, so this equality forces $C^{\delta_0}=C$ and hence $B^{\delta_0}=B$. The unequal data give $\delta_0=1$, and therefore $\zeta|_E=1$.

For $\chi_F$, pass to its inertia group $I_F$ and untwist by $\delta\circ\det$ and divide by $K'$ in the quotient model. A line $\eta$ acts on the defect-$0$ core extension. Nontrivial $\eta$ changes the core block. Thus $L/X$ acts freely on covers. For kernel $K_0$, Harris--Kn\"orr and \cite[Proposition 3.9]{MuraiNormalBlocks} give preimage $T$, the Dade group. The line $\epsilon$ measures discrepancy between the $\psi$-extension from \cite[Theorem C(b)(2)]{KoshitaniSpathInduced} and selected extension. Its $\epsilon$-diagonal part vanishes by freeness and $K_0$-twist freedom and reality imply $\epsilon^2=1$. For the field or graph quotient $Q$, $\epsilon$ extends. The same-pair criterion for $Q$ applies to $(\chi,\psi)$.

For both unipotent models over $\mathbb Q(\zeta_{\ell^a},\sqrt q)$, the comparison is real, and $\delta$ has values in $\{1,-1\}$. The Harish--Chandra merge uses $\sqrt q$ powers only. The core $\xi$ has the same real extension. For $D$, the active algebra has block $b_0$ only. Hence the extension blocks for $\epsilon$ are real. Free core twists force $\epsilon^2=1$. Lemma~\ref{lem:common-dade-error} then applies to $(\chi,\psi)$. The unequal data include the case $w_+=w_-$ but $\kappa_+\ne\kappa_-$. 
\end{proof}

\begin{lemma}\label{lem:linear-quadratic-equal-data}
For $s$ and source models of Lemma~\ref{lem:linear-quadratic-source-setup}, assume $\kappa_+=\kappa_-$ and $w_+=w_-$. The quadratic correspondence for $s$ retains both branches and gives $V$ mixed and ordinary block relations on $\mathrm{SL}_n(q)$ restriction, for each inverse-factor coefficient $S$.
\end{lemma}
\begin{proof}
Now take equal data $\kappa_+=\kappa_-=\kappa$ and $w_+=w_-=v$, where $0<v<\ell$. Put $c=|\kappa|$ and $m_*=c+ev$, so $n=2m_*$. Now let $d_\delta=\delta\circ\det$ on $\widetilde X$. The chosen field lift $\widetilde\varphi$ and Borel-core/trace-active lift $\widetilde\gamma$, the graph lift, extend $d_\delta$ with value $1$. Their determinant-one field returns are $h$.

Twisting a parent labelled by $(\rho_1,\rho_2)$ by $d_\delta$ exchanges the two labels. If $\rho_1\ne\rho_2$, the self-twist group is $1$, and both parents restrict irreducibly to $X$ with the same character. If $\rho_1=\rho_2$, the self-twist group is $C_2$. Both restrictions split, with crossing intertwiners $T_G,T_L$ satisfying $T_G^2=\delta(-1)^{m_*}I$ and $T_L^2=\delta(-1)^{c+ev}I$. For $T_L$, the core crossing contributes $\delta(-1)^c$, while exchanging active families gives $\delta(-1)^{ev}$. Choose the same root $j$ with $j^2=\delta(-1)^{m_*}$ on both sides, and divide $T_G,T_L$ by $j$. The resulting eigenspaces for $T_G,T_L$ have matching signs. If $j^2=-1$, retain the Galois action on $j$.

The difference from $m_*$ to $c$ is $m_*^2-c^2=ev(2c+ev)$. This gives no mismatch in $\sqrt q$, since its exponent is even when $e$ is even and $\mathcal H_\ell$ fixes $\sqrt q$ when $e$ is odd. For odd $e$, the remaining determinant exponent is $m_*^2-c^2-ev^2=2cev+e(e-1)v^2$, which is even. For even $e$, the active permutation determinant is $1$ and the actual $-I$ return stays in the model for $d_\delta$. By construction, use the mixed $d_\delta$-relations before eigenspaces.

The graph lift $\widetilde\gamma$ has core-intertwiner sign $\delta(-1)^c$, while its pure field sign is $1$. The global Borel-graph sign is $\delta(-1)^{m_*}$. The active inner correction $u$ has quadratic determinant $\delta(-1)^{ev}$, so the corrected global sign is $\delta(-1)^{m_*+ev}=\delta(-1)^c$. On the actual ambient define $\xi_0(x)=d_\delta(x)\delta(-1)^{c\gamma(x)}$, where $\gamma(x)$ is the graph exponent modulo $2$. Since field and graph preserve $d_\delta$, $\xi_0$ is genuine and quadratic.

For kernel $K$, cyclic in its defect action, let $A=\widetilde X K$ in the actual frame. Put $J=\ker(\xi_0|_A)$ and $\widetilde X_0=\ker d_\delta$. By the specified lifts, $J\cap\widetilde X=\widetilde X_0$ and $J/\widetilde X_0\cong K$. When the graph sign in $\xi_0$ is nontrivial, a graph word $g$ may need diagonal correction to reach $J$. Retain the actual $g$-representative corrected in $J$.

For a cyclic layer $X\leq L\leq A$, put $I=N_L(D)$ and let $C_I$ be the local covering block. For $F=\mathrm{GL}_{2c}(q)\times K'$, use the defect-zero source character $\chi_F=\xi\otimes\lambda$. The determinant restrictions of $\chi_F$ are irreducible. Comparing a line with $I$-conjugates of $\chi_F$ leaves the identity twist or the $d_\delta$-exchange. The latter has cross character $\xi_0$ by the graph calculation. After the $\xi_0$-exchange, core-extension lines move $C_I$ when nontrivial.

The exchange has square $\delta(-1)^{m_*}I$. Its Harish--Chandra normalization is a $q$-power, hence an $\ell$-unit. Use the twofold central extension $\widehat H$ and a stable integral lattice $\Lambda$ for the finite action of $\widehat H$. The exchange acts on $\Lambda$ and on the source matrix block $B_F$ of defect $0$ and its induced algebra $\mathcal A$. Since the active part of $\mathcal A$ has one block. For $\mathcal A$, any nontrivial stabilizing line $\eta$ is the exchange with cross character $\xi_0|_L$. Consequently the stabilizer is $\langle\xi_0|_L\rangle$ and $|\operatorname{Bl}(I\mid b_D)|=|L/X|/|\langle\xi_0|_L\rangle|$. Harris--Kn\"orr transfers the $I$-count. By \cite[Proposition 3.9]{MuraiNormalBlocks}, for a cyclic layer $L$, the Dade group contains $L$ exactly when $\xi_0$ is trivial there, giving $Y[b]=J$ via the defect action.

Since $v>0$, choose distinct factor labels $\rho_1,\rho_2$. Their parent is not fixed by $d_\delta$ and restricts irreducibly to $\widetilde X_0$. Thus the block $B$ has a unique block $B_0$ below it. If a line of $\widetilde X_0/X$ stabilizes $B_0$, extend it to $\widetilde X/X$. Its extension stabilizes $B$, whose determinant stabilizer is $\langle d_\delta\rangle$. This restricts trivially to $\widetilde X_0$. Thus the orbit of $B_0$ is free. The local orbit of $C_0$ is also free. The selected $B$-extensions are real with unique $\widetilde X_0$-blocks below. For $j^2=-1$, split characters may be nonreal.

Thus $d_\delta$-eigenspaces give genuine extensions on $J$ and $N_J(D)$. Since $J=J[b]$ and $J/X$ has order prime to $\ell$, \cite[Theorem C(b)(2)]{KoshitaniSpathInduced} applies on $J$ and retains $\psi$. Its difference line $\lambda_0$ is trivial on $\widetilde X_0$ by the free orbit. Then $\lambda_0^2=1$ by real-block comparison for $\lambda_0$ with free core twists. Hence extend $\lambda_0$ via a field or graph line $\nu$ trivial on $\widetilde X$. The line preserves the eigenspaces for $d_\delta$ and the mixed action. Thus $\nu$ restricts to the canonical discrepancy on $J=Y[b]$. By Lemma~\ref{lem:common-dade-error}, each intermediate $V$ and inverse-factor coefficient $S$ satisfy block relations using graph lift $\widetilde\gamma$ and eigenspaces. Together with unequal data, $w_i<\ell$ covers these sources, including total weight $w_++w_-$ at least $\ell$.
\end{proof}

\begin{proposition}\label{prop:linear-quadratic-source-blocks}
Let $q,\ell$ be odd, $\ell\nmid q(q-1)$ and $e=\operatorname{ord}_\ell(q)>1$. For $s=\operatorname{diag}(I_{n_+},-I_{n_-})$, choose source blocks with cores $\kappa_\pm$ and weights $0\leq w_\pm<\ell$, with $w_++w_->0$. The following hold for $s$.
\begin{itemize}
\item[(i)] For unequal full source data $\kappa_\pm,w_\pm$, the correspondence for $s$ gives each intermediate $V$ mixed and ordinary block relations after $\mathrm{SL}_n(q)$ restriction.
\item[(ii)] For equal full data $\kappa_\pm,w_\pm$, the same relations hold on $V$ and both branches for $s$ are retained.
\end{itemize}
No bound $w_++w_-<\ell$ is required.
\end{proposition}
\begin{proof}
(i) First suppose $s$ is scalar. For $s=I_n$, use the unipotent correspondence for $D$ in Propositions~\ref{prop:linear-abelian-restriction-normalizer} and~\ref{prop:linear-abelian-Dade-pair}, with the $s$-source systems of Proposition~\ref{prop:linear-unipotent-arbitrary-weight}.

For $s=-I_n$, let $\delta$ be the quadratic character of $\mathbb F_q^\times$. The source is the overall $(\delta\circ\det)$-twist of a unipotent source. Models $\mathcal L_G,\mathcal L_N$ are genuine lines, retaining actual values $c$ on internal corrections and returns $h$ of field and graph. By the $\ell'$-twist in Proposition~\ref{prop:linear-unipotent-arbitrary-weight}, $\delta\circ\det$ is field-graph stable. Thus the $s$-source retains mixed comparisons, scalars for $(\chi,\psi)$ and ordinary relations for each intermediate $V$. On $X=\mathrm{SL}_n(q)$ and $N_X(D)$ the line is trivial, so $(\chi,\psi)$ is unipotent.

For non-scalar $s$, Lemma~\ref{lem:linear-quadratic-source-setup} constructs global and local blocks $B,b$ with their Brauer correspondence. Lemma~\ref{lem:linear-quadratic-unequal-data} treats $s$ with unequal data.

(ii) For equal data, $w_++w_->0$ gives two nonzero eigenspaces. By Lemma~\ref{lem:linear-quadratic-equal-data}, $s$ retains both branches.
\end{proof}

\section{Blocks with semisimple sources}

\begin{proposition}\label{prop:linear-small-split-source}
Let $X_s=\mathrm{GL}_m(Q)$ with $\ell\mid Q-1$, $\ell$ odd and $1\leq m<\ell$, and take $D\in\operatorname{Syl}_\ell(X_s)$. Let $B$ be the principal block of $X_s$, and let $b$ be the block of $N_{X_s}(D)$ with trivial $\ell'$-torus component. Then $B,b$ have the same Green labels. The $B$ central characters agree with those of $b$. For $B,b$, all paired characters have $\ell'$-degree. Moreover, these $(B,b)$ models retain the field returns of $X_s$. The mixed block relation holds for $(B,b)$.
\end{proposition}
\begin{proof}
For $X_s$, put $a=v_\ell(Q-1)$, so $D=(C_{\ell^a})^m$ and $N=N_{X_s}(D)=(\mathbb F_Q^\times)^m\rtimes\mathfrak S_m$. Write $K'=((\mathbb F_Q^\times)_{\ell'})^m$. For $X_s$, special-group descent is deferred. The $B$ labels are the $\ell$-power one-dimensional colors $\theta$ and their partitions $\nu_\theta$, with $\sum_\theta|\nu_\theta|=m$. Every hook length $h$ satisfies $h<\ell$, so each denominator contributes $a$ to the $\ell$-valuation. The total contribution is $am=v_\ell(|X_s|)$. Hence all these characters have $\ell'$-degree. Locally, $N/K'=D\rtimes\mathfrak S_m$ has one block, and the $\epsilon_{K'}$ labels arise by Clifford induction. For $zI$, the action on both sides is $\prod_\theta\theta(z)^{|\nu_\theta|}$. Retain this $zI$-scalar even when nontrivial.

Moreover, the $X_s$ cuspidal models transport each color $\theta$ strictly. Their relative Specht models for $\theta$ are rational. For $Q=p^F$, the group $\mathcal H_\ell$ fixes $\sqrt Q$. It is rational when $F$ is even, and for odd $F$, use $Q\equiv1\pmod\ell$ to fix its Frobenius symbol. Thus $\mathcal H_\ell$ gives no extra sign. Use entrywise $p$-field and graph operators for $X_s$. Then they give the associated pair $(\mathcal P,\mathcal Q)$ with the common centralizer scalar.
Put $F=\ell^kb$ with $(b,\ell)=1$, and put $h_p=\operatorname{ord}_\ell(p)$ and $t=b/h_p$. Since $\ell\mid Q-1$, one has $h_p\mid b$. If $h_p$ is odd, the pointwise kernel on $D$ is $C_t$, generated by the field word $g$. If $h_p$ is even, it is $C_{2t}$, with generator $g$ the half-field--graph word. Hence $g$ acts trivially on $D\rtimes\mathfrak S_m$.
Let $A_0$ be the active block algebra and $K=\langle g\rangle$ the kernel. The $N$ quotient has source algebra given by $A_0$ times $K$. The covering lines of $K$ act freely. Thus $D_0$ is the exact Dade group for $N$. The local extension differs by $\delta$. The real-extension comparison makes $\delta$ a sign. The $X_s$ field or graph sign extends $\delta$. Thus the correction on $D_0$ preserves the central $\ell$-values and mixed comparisons for $X_s$. For each intermediate $J$, Lemma~\ref{lem:common-dade-error} gives the $J$-block relation for every coefficient $\eta$ with inverse factor. For $m=1$, the model is the identity on $X_s$. A Jordan factor with $e_i=1$ uses this period-one $X_s$ source system.
\end{proof}

\begin{lemma}\label{lem:linear-semisimple-centralizer-source}
Let $\ell\nmid q(q-1)$ be odd, and let a semisimple $\ell'$-parameter for $\mathrm{GL}_n(q)$ have Jordan weights $0\leq w_i<\ell$, with some $w_i>0$. For its abelian defect group $D$, the following hold.
\begin{itemize}
\item[(i)] The $D$ centralizer is $C=D\times C_0$, with the normal complement $C_0$ constructed below.
\item[(ii)] Moreover, the specified character $\phi_0$ of $C_0$ has defect zero, and $E=N_{\mathrm{GL}_n(q)}(D)_{\phi_0}$ satisfies $E/C\cong W_s$, an $\ell'$-group.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $\widetilde X=\mathrm{GL}_n(q)$ and an odd prime $\ell\nmid q(q-1)$, put $e=\operatorname{ord}_\ell(q)>1$ and $a=v_\ell(q^e-1)$. Let the semisimple $\ell'$-parameter have distinct rational $q$-eigenvalue orbits, of lengths $d_i$ and multiplicities $m_i$. Thus on the corresponding $i$th Jordan factor, let $\kappa_i$ be the core of size $r_i$ and write $m_i=r_i+e_iw_i$, with $0\leq w_i<\ell$ and at least one $w_i>0$. Set
\[
 g_i=(e,d_i),\; e_i=e/g_i,\; c_i=v_\ell(d_i),\;
 a_i=a+c_i,\; f_i=e\ell^{c_i},\;
 u_i=d_i/(g_i\ell^{c_i}),\; D_i=d_ie_i=f_iu_i.
\]
Since $g_i\mid e$ and $\ell\nmid e$, the integer $u_i$ is prime to $\ell$. Lifting the exponent gives $v_\ell(q^{D_i}-1)=a_i$, while the order of $q$ modulo $\ell^{a_i}$ is $f_i$. The torus/Brauer construction of \cite[Theorem 1.4 and Section 4.1]{EnguehardJordanBlocks} realizes $D=\prod_i(C_{\ell^{a_i}})^{w_i}$. Put $R=\sum_i d_ir_i$, then $n=R+\sum_iD_iw_i$.

An active $D_i$-dimensional summand consists of $u_i$ copies of the same $f_i$-dimensional irreducible defect module, with centralizer $C_i=\mathrm{GL}_{u_i}(q^{f_i})$. The active $D$-coordinate weights are independent, and $D$ fixes the inactive space. Hence $C_{\widetilde X}(D)=\mathrm{GL}_R(q)\times\prod_iC_i^{w_i}$. In particular, $C_i$ is a torus only when $u_i=1$.
Merge equal module types $(c,u)$ and let $b_{c,u}$ be their total coordinate number. Then $N_{\widetilde X}(D)$ is the complete normalizer, namely
$N_{\widetilde X}(D)=\mathrm{GL}_R(q)\times
  \prod_{(c,u)}
   \left((\mathrm{GL}_u(q^{e\ell^c})\rtimes C_{e\ell^c})
                         \wr\mathfrak S_{b_{c,u}}\right).$
Here actual Frobenius maps give the $D$ coordinate phases. Even for abelian $D$, the normalizer may have extra $\ell$-parts from phase factors or $\mathfrak S_{b_{c,u}}$ permutations. Moreover, lifts of determinant $1$ connect to the $D$ frame via inner corrections in $\widetilde X$ and returns.

In $C_i=\mathrm{GL}_{u_i}(q^{f_i})$, the cyclic defect coordinate of $C_i$ is the central $\ell$-part. Since $\ell\nmid u_i$, its inverse $u_i^{-1}$ exists modulo $\ell^{a_i}$. Define the retraction $r_i^{\det}(x)=((\det_{q^{f_i}}x)_\ell)^{u_i^{-1}}I$. The homomorphism $r_i^{\det}$ is identity on the central $D$ coordinate. For $zI$, the determinant contributes $z^{u_i}$. Thus its kernel is $C_i^0=\{x\mid (\det_{q^{f_i}}x)_\ell=1\}$. Hence $C_{\widetilde X}(D)=D\times C_0$, where $C_0=\mathrm{GL}_R(q)\times\prod_i(C_i^0)^{w_i}$. This $C_0$ is normal in $N_{\widetilde X}(D)$ and field and graph automorphisms preserve $C_0$, same-type $D$ coordinate transport does too, and $|C_0|$ may be divisible by $\ell$.

(ii) Let $\xi_0$ be the Jordan core character on $\mathrm{GL}_R(q)$. Since each factor core has defect $0$, the degree formula gives $v_\ell(\xi_0(1))=v_\ell(|\mathrm{GL}_R(q)|)$. For each active coordinate, pull the $\ell'$-torus parameter $\lambda_i$ back by $\operatorname{Norm}_{q^{D_i}/q^{d_i}}$, obtaining $\eta_i$. Its $q^{f_i}$-orbit has length $d_i/(d_i,f_i)=u_i$, so $\eta_i$ gives a cuspidal character $\phi_i$ of $C_i$. Since $\eta_i$ has $\ell'$-order, $\phi_i$ kills the central $D$ coordinate.
Thus the $C_i$ cuspidal degree formula gives $v_\ell(\phi_i(1))=v_\ell(|C_i|)-a_i$. The relevant torus denominator has valuation $a_i$ and $\ell\nmid u_i$. Thus $\phi_i$ is defect zero on the complement $C_i^0$. The actual source character $\phi_0=\xi_0\otimes\bigotimes_i\phi_i^{\otimes w_i}$ is consequently defect zero on $C_0$. The cited torus datum identifies the $\phi_0$ block, times the unique $D$ block, with the maximal $D$-Brauer-pair block of the chosen $\widetilde X$-block.
Let $E=N_{\widetilde X}(D)_{\phi_0}$. Under coordinate $q$-Frobenius, the orbit of $\phi_i$ has length $(d_i,f_i)=g_i\ell^{c_i}$, its phase inertia therefore has order $f_i/(g_i\ell^{c_i})=e_i$. Distinct rational $\lambda_i$ orbits remain distinct, while the $w_i$ equal factors may be permuted. Hence $E/C_{\widetilde X}(D)\cong W_s=\prod_i(C_{e_i}\wr\mathfrak S_{w_i})$. This quotient has $\ell'$-order and acts faithfully on $D$.
\end{proof}

\begin{proposition}\label{prop:linear-semisimple-abelian-source}
For a semisimple $\ell'$-parameter in the dual of $\mathrm{GL}_n(q)$, assume $\ell\nmid q(q-1)$ and $0\leq w_i<\ell$ in each Jordan factor. For defect $D$, the active-field construction gives $C=C_{\mathrm{GL}_n(q)}(D)=D\times C_0$, with $D$ abelian and canonical normal complement $C_0$ and specified defect-zero source $\phi_0$. For $E=N_{\mathrm{GL}_n(q)}(D)_{\phi_0}$, the source inertia quotient $E/C$ is the $\ell'$-group $W_s$. The $\phi_0$ source has signed Shintani phases and $W_s$ permutation extensions, covariant under determinant line $\delta$. Moreover, source labels have common $Z(\mathrm{GL}_n(q))$ character. The integral HC comparison for $D$ and nonsplit $\geq_c$ pair transport these labels. The sum $\sum_iw_i$ is unrestricted.
\end{proposition}
\begin{proof}
For chosen global block $B$, if every $w_i=0$, then $B$ has defect $0$ and $D=1$. Its correspondence is identity. Otherwise some $w_i>0$. Lemma~\ref{lem:linear-semisimple-centralizer-source} gives $C=D\times C_0$, the defect-zero source $\phi_0$ and the $\ell'$-quotient $W_s$. Thus we retain notation.
Then each $\phi_i$ extends over its stable cyclic $E$-phase quotient, equal $\phi_i$ factors use identical extensions and actual $E$ tensor permutations. These give $\beta_s$ as an ordinary extension of $\phi_0$, inflated across $D$. Its field--graph--Galois normalization for $\beta_s$ is specified below. For $\theta\in\Irr(D)$, first extend $\theta$ to $D\times C_0$ using the retraction. Its inertia quotient $W_{s,\theta}$ has $\ell'$-order, obstruction and difference groups for $\ell$-power-order extensions vanish. Hence $\theta$ has a unique $\ell$-power-order extension $\widehat\theta$, retaining actual $E$-lift returns for $\theta$, retaining coefficient and conjugation transport. Local $D$ characters are
$\operatorname{Ind}_E^{N_{\widetilde X}(D)}
 \operatorname{Ind}_{E_\theta}^{E}
                  (\beta_s|_{E_\theta}\,\widehat\theta\,\eta),
                  \;\eta\in\Irr(W_{s,\theta}).$
Since $\phi_0$ has defect zero and $W_s$ has $\ell'$-order, the induction has degree valuation $v_\ell(|N_{\widetilde X}(D)|)-v_\ell(|D|)$. Thus $D$ matrix-block separation and $N_{\widetilde X}(D)$ Fong--Reynolds give the corresponding $D$ block. All characters have height $0$.

On a positive-weight $D$ coordinate, the active torus maps onto $\mathbb F_q^\times$ by the determinant norm. Since $\ell\nmid q-1$, its $\ell'$-part already maps onto $\mathbb F_q^\times$ and lies in $C_i^0$. Hence $\det C_0=\mathbb F_q^\times$ and $N_{\widetilde X}(D)=N_X(D)C_0$. The active torus need not be $C_i$-normal, use the normal complement $C_0$ and its defect-zero character $\phi_0$. The $\phi_0$ determinant self-twist fibres remain.
Put $k_i=g_i\ell^{c_i}$, so $f_i=k_ie_i$ and $(u_i,e_i)=1$. Let $r_i^{\mathrm{ph}}$ be the original coordinate $q$-Frobenius phase and put $z_i=(r_i^{\mathrm{ph}})^{k_i}$, of order $e_i$. The source $\phi_i$ is the $e_i$-fold Shintani base change of cuspidal $\rho_i^0$ on $\mathrm{GL}_{u_i}(q^{k_i})$ with parameter $\lambda_i$. By \cite[Section 0.2, Remark 0.1 and Theorems 1--2]{SilbergerZinkShintani}, its specified ordinary extension satisfies $\beta_i^{\mathrm{Sh}}(xz_i)=\rho_i^0(\operatorname{Norm}(xz_i))$. In particular, $\beta_i^{\mathrm{Sh}}(z_i)=\rho_i^0(1)>0$. The norm convention fixes the original $z_i$ extension, uniqueness and norm compatibility transport $\beta_i^{\mathrm{Sh}}$ with $\phi_i$ under field, graph, coefficient actions. The $\phi_i$ identity compares projective intertwiners.

Next, an $\mathbb F_q$-normal basis gives phase $z_i$ with $u_ik_i$ cycles of length $e_i$. Hence $\det_{\mathbb F_q}(z_i)=(-1)^{u_ik_i(e_i-1)}=(-1)^{d_i(e_i-1)}$. Let $\delta\in\Irr(\mathbb F_q^\times)$ be a determinant line. Shintani-canonical $z_i$ extension has value $1$, whereas the actual $\delta\circ\det$ has value $\delta((-1)^{d_i(e_i-1)})$.
Put $b_i=\lambda_i(-1)\in\{\pm1\}$. Define the phase line $\epsilon_i$ by $\epsilon_i(z_i)=b_i$ when $d_i$ is odd and $e_i$ is even, and by $\epsilon_i(z_i)=1$ otherwise. This is a character of $\langle z_i\rangle$, since nontrivial values require even $e_i$. Replace $\beta_i^{\mathrm{Sh}}$ by $\beta_i^{\mathrm{Sh}}\epsilon_i$. Under the $\delta$ determinant twist, the changed value satisfies $b'_i/b_i=\delta(-1)^{d_i}$, so the phase correction supplies the $z_i$ determinant value.

On the $w_i$ repeated active summands, position permutation $\pi$ has determinant $(\operatorname{sgn}\pi)^{D_i}$. Write $b_i=(-1)^{B_i}$. Correct the tensor permutation by $\epsilon_i^{\mathrm{perm}}(\pi)=(\operatorname{sgn}\pi)^{B_i}$ when $D_i$ is odd, and by $1$ when $D_i$ is even. If $D_i$ is odd, then $d_i$ is odd and $b'_i/b_i=\delta(-1)$ supplies the missing determinant sign. If $D_i$ is even, the permutation determinant is $1$.
Tensor cyclic and permutation corrections with $\xi_0$ on the inactive space to obtain $\beta_s$. Both corrections are genuine $W_s$ lines, so $E$ relations hold. Their variation gives covariance $\beta_{s\delta}=\beta_s(\delta\circ\det)|_E$. Field, graph and coefficient actions preserve $\lambda_i(-1)$ and the relevant parities, choices follow $\phi_0$. If $z_i$ is replaced by corrected lift $x_iz_i$, use its actual value $\beta_s(x_iz_i)$ and retain the return at $x_iz_i$, positive normalization applies only to original $z_i$.

For the $i$th Jordan factor, take height $0$ color and partition labels. If $e_i=1$, the core is empty and $m_i=w_i<\ell$, so the one-period $e_i=1$ general-linear source above applies. If $e_i>1$, use the corresponding unipotent $\ell$-abelian-defect system over $\mathbb F_{q^{d_i}}$. The local relative stabilizer is $W_{s,\theta}=\prod_i(C_{e_i}\wr\mathfrak S_{w_i})_{\theta_i}$. Fix the $W_{s,\theta}$ runner convention, pairing the global label $\eta\in\Irr(W_{s,\theta})$ with the same $\eta$ in the local induction formula using $\beta_s$.
For $B$, Jordan block and height results identify $\Irr_0(B)$, locally use canonical $C_0$, the maximum Brauer pair and the $D$ matrix-block construction. The signed Shintani $\beta_s$ transports with determinant lines $\delta$, actual field, graph and $\mathcal H_\ell$ color actions. For a scalar $zI$, the inactive core contributes $\prod_i\lambda_i(z)^{r_i}$ and each active source contributes $\lambda_i(z)^{e_i}$. Since $m_i=r_i+e_iw_i$, the common central value is $\prod_i\lambda_i(z)^{m_i}$. The $\ell$-power color contributes trivially on $z$, because $\ell\nmid q-1$.

For the field-action kernel, write $q=p^F$, $F=\ell^kb$ with $(b,\ell)=1$, $h_p=\operatorname{ord}_\ell(p)$ and $d=(h_p,b)$. On the $i$th active coordinate, the order of $p$ modulo $\ell^{a_i}$ is $h_p\ell^{k+c_i}$, while $|\langle p\rangle/\langle q\rangle|=d\ell^k$. Thus reduction to the original $a$-level identifies quotients. A centralizer of $D$ cannot cancel uniform $p$-power action with nontrivial $D$ coordinate permutations. Thus $D$ coordinates give the same cyclic $\ell'$-action kernel, the Dade count retains $\phi_0$ and actual $\det$ fibres. Use covering-block count \eqref{eq:A-Dade-free-covering-blocks} for $\phi_0$ beyond the $D$ action kernel.
Integral HC comparison for $D$ in \eqref{eq:A-split-Brauer-sign} treats split colors, and the $\widetilde X$ geometric pair \eqref{eq:A-final-geometric-correspondence} treats semisimple colors for $\widetilde X$. Moreover, fixed $D$ source operators transport the pair through $D$ Brauer square. Lemma~\ref{lem:A-auxiliary-descent} retains every $X$ restriction constituent.
\end{proof}

\begin{lemma}\label{lem:linear-split-HC-brauer-sign}
Let $\ell\nmid q(q-1)$ be odd, with semisimple colors over $\mathbb F_q$ and source weights $w_i<\ell$. For the actual split source block $B_L$ and defect $D$, both assertions hold.
\begin{itemize}
\item[(i)] The bimodule carries $B_L,D$ to the global block $B$.
\item[(ii)] Its local comparison differs by $\nu$ in \eqref{eq:A-split-Brauer-sign}.
\end{itemize}
\end{lemma}
\begin{lemma}\label{lem:linear-split-HC-integral-transport}
Let $X=\mathrm{GL}_n(q)$ and let $\ell\nmid q(q-1)$ be odd. For semisimple $\mathbb F_q$-colors with weights $w_i<\ell$, choose the ordered source parabolic $P=LU$. The integral Harish--Chandra bimodule $\mathcal M_X$ in \eqref{eq:A-split-HC-integral} transports its block of defect $D$ to the global block. Its diagonal-$D$ Brauer construction gives the local bimodule $\mathcal M_N$ at $N_X(D)$.
\end{lemma}
\begin{proof}
Now let $X=\mathrm{GL}_n(q)$, let $\ell$ be odd with $\ell\nmid q(q-1)$, and put $e=\operatorname{ord}_\ell(q)>1$. Since semisimple colors are defined over $\mathbb F_q$, write the distinct $\ell'$-colors as $\lambda_i\in\Irr(\mathbb F_q^\times)$. The specified block has $e$-cores $\kappa_i$ of sizes $r_i=|\kappa_i|$ and weights $0\leq w_i<\ell$. Put $n_i=r_i+ew_i$, so $n=\sum_i n_i$. The total weight $\sum_iw_i$ may be at least $\ell$, each Jordan factor has weight $w_i<\ell$.

Choose the ordered $F$-stable parabolic $P=LU$ with $L=\prod_i\mathrm{GL}_{n_i}(q)$, and let $B_i$ be the unipotent block with core $\kappa_i$. Thus its source block is $B_L=\bigotimes_i(B_i\otimes(\lambda_i\circ\det))$. The corresponding parent characters are \refstepcounter{equation}\label{eq:A-split-HC-parent}$\rho=R_L^X\!\left(\bigotimes_i\rho_i(\lambda_i\circ\det)\right)$, with $\rho_i\in\Irr_0(B_i)$. Moreover, distinct $\lambda_i$ have disjoint cuspidal supports modulo $\ell$. Thus HC induction \eqref{eq:A-split-HC-parent} gives irreducible $\rho$ and exhausts height-zero characters in $B$. Locally, actual normalizers use the same $\rho_i$ labels. Combine inactive cores and active $D$ coordinates, then apply Fong--Reynolds to $D$-source inertia. For $w_i=0$, use the defect-zero character. For $w_i>0$, use the preceding unipotent system for $\mathrm{GL}_{n_i}(q)$.

Each $\lambda_i\circ\det$ is genuine and linear. For $\lambda_i$, field and graph transport use the $\lambda_i$ target in its family. For $\lambda_i$, coefficient and restoring-determinant transport uses $\lambda_i$ family targets. This natural identification of $\lambda_i$ adds no projective factor, however, $\lambda_i\circ\det$ retains its inner-correction values. Thus $d_i=1$, and signed Shintani corrections give $\lambda_i(-1)^{e-1}$ on the phase and $\lambda_i(-1)^e$ on active transpositions. Both restrict $\lambda_i\circ\det$, so the source convention gives local $\lambda_i$ numbering.

Choose a sufficiently large $\ell$-modular system $(K,\mathcal O,k)$. Since $|U|$ is prime to $\ell$, its averaging idempotent $e_U$ belongs to $\mathcal OU$. Using the block idempotents, put $\mathcal M_X=b_B\mathcal OX e_Ub_{B_L}$.\label{eq:A-split-HC-integral} The split-Levi Morita equivalence for $\mathcal M_X$ follows from \cite[Theorem B$'$ and Section 11.8]{BonnafeRouquierMorita}. For $P$, the Deligne--Lusztig module is $\mathcal M_X$ with its actual field action.

For $D$ as the chosen defect, let $N=N_X(D)$. Obtain $\mathcal M_N$ from the diagonal-$D$ Brauer construction of $\mathcal M_X$ in \eqref{eq:A-split-HC-integral}, extending its action to $N$. The active weights are independent, so $C_U(D)=U_R$, where $R=\sum_i r_i$ and $U_R$ is the core Levi radical for $\prod_i\mathrm{GL}_{r_i}(q)$ in $\mathrm{GL}_R(q)$. Thus $\mathcal M_N$ combines core HC induction with actual $D$-active-source Fong--Reynolds induction. Thus $N$ has the maximal Brauer pair at $D$ and its actual local block. Together $\mathcal M_X,\mathcal M_N$ provide global and localized modules for $D$, as in \cite[proof of Theorem 2.12]{RuhstorferAMJordan}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:linear-split-HC-brauer-sign}]
(i) For $D$, Lemma~\ref{lem:linear-split-HC-integral-transport} gives integral transport. Thus retain $\mathcal M_X,\mathcal M_N$, ordered colours, core ranks and actual $D$.

(ii) Thus, on $\mathcal M_X$ and $\mathcal M_N$, use adjacent averages and permutations for $i,j$ from \cite[Lemmas 3.6 and 3.13]{GMdraft}. Then each crossing of $i,j$ has normalization $q^{-n_in_j/2}$ globally and $q^{-r_ir_j/2}$ on the core, both are $\mathcal O$-units. For a mixed transporter $a$ preserving the current labels, let $L_n(a)$ and $L_r(a)$ be weighted stable-shuffle lengths for $a$, including graph reversal, and put $\Delta(a)=L_n(a)-L_r(a)$. Each crossing contributes
\refstepcounter{equation}\label{eq:A-split-crossing-difference}$n_in_j-r_ir_j
 =e(r_iw_j+r_jw_i+ew_iw_j).$
Thus $e\mid\Delta(a)$, and the coefficient comparison is $(\sigma(\sqrt q)/\sqrt q)^{\Delta(a)}=1$. If $e$ is even, then $\Delta(a)$ is even. If $e$ is odd, the $\mathcal H_\ell$ action fixes $\sqrt q$ as normalized in \cite{GMdraft}.

Compute signs for $D$ on these permutations. If $e$ is even, then $n_i\equiv r_i\pmod2$ and an active $e$-block permutation has determinant $1$. If $e$ is odd, odd-rank sets satisfy $I_n=I_r\mathbin\triangle I_w$, hence the $3$ weighted permutation signs have product $1$. A restoring line taking $-1$ on $-1$ interchanges the two classes distinguished by $\lambda_i(-1)$. The relevant color cycles of $\lambda_i$ have even length. For $\lambda_i$, graph inner correction cancels. Thus the $\Delta$ identity \eqref{eq:A-split-crossing-difference} does not require $\ell'$-degree characters. For $\lambda_i$, this is the calculation of \cite[proof of Proposition 3.14]{GMdraft}. Both $X,N$ models retain core central values and $\lambda_i$ values on actual inner returns.

For $D$ integral Brauer square, write $v=\sqrt q\in\mathcal O$, and let $\kappa_{\mathrm{Br}}\in\{1,-1\}$ be the unique sign lifting $\overline{v^e}\in k$. If $e$ is even, then $\kappa_{\mathrm{Br}}=-1$, if $e$ is odd, the chosen embedding determines $\kappa_{\mathrm{Br}}$. Thus $\mathcal H_\ell$ fixes $\kappa_{\mathrm{Br}}$. Raw $J_X$ averages localize to core averages and $D$ permutations. Comparing normalizations gives
\refstepcounter{equation}\label{eq:A-split-Brauer-sign}$\Br_{\Delta D}(J_X(a))=
 \kappa_{\mathrm{Br}}^{\Delta(a)/e}J_N(a).$
Thus the local correction is $\nu(a)=\kappa_{\mathrm{Br}}^{\Delta(a)/e}$. For paths concatenated at $a,b$, repeated crossings occur twice, and the $a,b$ stabilizer fixes the $\Delta$ weights in \eqref{eq:A-split-crossing-difference}. Consequently
$\frac{\Delta(ab)}e\equiv
 \frac{\Delta(a)}e+\frac{\Delta(b)}e\pmod2.$
Thus $\nu$ is genuine. On the internal base, $\nu$ is trivial. Coefficient transport also fixes $\nu$, and relabeling fixes it. Thus the $D$ Brauer bimodule aligns under $\nu$. The common projective factor for $\mathcal M_N$ and mixed comparison remain unchanged for $D$. On a cyclic restoring transporter, $\nu$ may renumber eigenspaces by $\nu$. The actual cyclic return for $a$ is retained. For graph reversal $\gamma$, its exponent is
$\frac{\Delta(\gamma)}e=
 \sum_{i<j}(r_iw_j+r_jw_i+ew_iw_j).$
For $\gamma$, all colors and weights $w_i$ are included. Thus on $L$ and $N_L(D)$, take the tensor product of unipotent $L$ same-pair systems with common defect-$0$ factors and genuine tensor permutations. The $\pi$ trace calculation is that of \cite[Section 14.3, proof of Proposition 14.68, Step 4]{Feitdraft}, namely
\refstepcounter{equation}\label{eq:A-source-tensor-cycle-trace}$\operatorname{tr}\!\left((\bigotimes_i A_i)T_\pi\right)
 =\prod_{(i_1,\ldots,i_t)\text{ cycle of }\pi}
   \operatorname{tr}(A_{i_1}\cdots A_{i_t}).$
Thus in coordinate $i$, use one associated pair for the $L$ block identity and coefficient comparison. For $L$, formula \eqref{eq:A-source-tensor-cycle-trace} combines these $L$ identities for inverse-factor coefficients. The $\lambda_i\circ\det$ color line contributes its value on $\pi$ cycle product. On a class sum, $\lambda_i\circ\det$ is constant. Thus both comparisons for $\lambda_i$ gain the same scalar.

Transport through $\mathcal M_X$ and the Brauer-aligned $\mathcal M_N$. Moreover, the block comparison uses $\mathcal M_X,\mathcal M_N$ with dual maps. For each subgroup $J$ of the ordinary stabilizer quotient, over $\mathcal O$ they give graded Morita data. For $J$, inverse-factor tensoring must commute with $\mathcal M_X,\mathcal M_N$ transport. Thus for $J$, primitive central idempotents correspond at $J$. The intended block square uses diagonal-$D$ localization of $\mathcal M_X$ in \eqref{eq:A-split-HC-integral}, correction by $\nu$ in \eqref{eq:A-split-Brauer-sign} aligns transports with local model $\mathcal M_N$.

The ordinary global and local bimodules $\mathcal M_X,\mathcal M_N$ are constructed in \cite[proof of Theorem 2.12]{RuhstorferAMJordan}. Crossings and sign $\nu$ require the comparison above. For $L,N_L(D)$, graded triple results in \cite{MarcusMinutaGraded} concern the $L,N_L(D)$ central relation. The block step for $D$ depends on the Brauer square and $\mathcal M_X,\mathcal M_N$ compatibility.
\end{proof}

\begin{lemma}\label{lem:linear-split-determinant-matrix-corners}
For $D$ in the setting of Lemma~\ref{lem:linear-split-HC-brauer-sign}, let $G=\mathrm{SL}_n(q)$ and $M=N_G(D)$. Thus the auxiliary groups for $G,M$ satisfy the following.
\begin{itemize}
\item[(i)] The $G,M$ Clifford bijections are \eqref{eq:A-aux-Clifford-global} and \eqref{eq:A-aux-Clifford-local}.
\item[(ii)] Moreover, for $D$ and each intermediate $J$, the common fixed corners give \eqref{eq:A-aux-matrix-intermediate} with $G,M$ coefficient action.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Now put $G=\mathrm{SL}_n(q)$ and $M=N_G(D)$. Since $\det C_X(D)=\mathbb F_q^\times$, both parent restrictions to $G,M$ have the same full cyclic quotient $\mathbb F_q^\times$. The restoring determinant lines enter the $G,M$ systems. The construction in \cite[Lemma 3.4 and Proposition 3.5]{GMdraft} pairs $G,M$ constituents. Thus it transports for $G,M$ the central relation and common $G$-center kernel. For $G,M$, self-twist groups have any order. $\nu$ numbers eigenspaces by one actual return. $J$ needs an additional block relation if $X\nleq J$.

Thus let $A=\mathbb F_q^\times$ and $a=q-1$. Now choose a cyclic group $Z$ and an isomorphism $A\xrightarrow{\iota} Z$, and write $T=\mathbb Z/a\mathbb Z$ additively as $\{t_j\}$. Define an automorphism of $Z\times X$ by $t_j(z,x)=(z\iota(\det x)^j,x)$. Since $t_jt_h=t_{j+h}$, these automorphisms form the finite groups
\refstepcounter{equation}\label{eq:A-det-auxiliary-groups}$H_X=(Z\times X)\rtimes T, 
 H_N=(Z\times N)\rtimes T=N_{H_X}(D).$
The last equality holds because $Z$ and $T$ centralize $D$ pointwise. The subgroup $R=Z\times T$ is normal abelian of order $a^2$, which is prime to $\ell$. The defining conjugation formulas are
\refstepcounter{equation}\label{eq:A-det-transvection-relations}$t_jxt_j^{-1}=\iota(\det x)^j x, 
 xt_jx^{-1}=\iota(\det x)^{-j}t_j.$

Now fix a faithful $\xi\in\Irr(Z)$, and let $\eta\in\Irr(R)$ restrict to $\xi$ on $Z$ and to $1$ on $T$. Faithfulness and determinant-surjectivity of $N$ give the actual inertia groups $(H_X)_\eta=R\times G$ and $(H_N)_\eta=R\times M$. Thus the conjugates of $\eta$ exhaust the $a$ extensions of $\xi$ to $R$. Clifford theory thus gives bijections
\refstepcounter{equation}\label{eq:A-aux-Clifford-global}$\Irr(G)\longrightarrow\Irr(H_X\mid\xi),\allowbreak{}
 \chi\longmapsto
 \operatorname{Ind}_{R\times G}^{H_X}(\eta\otimes\chi),\allowbreak{}$ \refstepcounter{equation}\label{eq:A-aux-Clifford-local}$\Irr(M)\longrightarrow\Irr(H_N\mid\xi),\allowbreak{}
 \psi\longmapsto
 \operatorname{Ind}_{R\times M}^{H_N}(\eta\otimes\psi).$
These bijections include all constituents in $G,M$, retaining parent self-twist eigenspaces for $G,M$. Thus $H_X$ realizes twists as actual elements of $H_X$ before upward Clifford theory.

(ii) Since $\ell\nmid a$, the linear-character idempotent $f=e_\eta=a^{-2}\sum_{r\in R}\eta(r^{-1})r$ belongs to $\mathcal OR$. Its $a$ conjugates are orthogonal and sum to $e_\xi\in\mathcal OZ$. Every $g\in G$ commutes with $f$, because $G$ centralizes $R$. If $h\notin R\times G$, orthogonality gives $fhf=0$. On $R\times G$, the factor $R$ acts by $\eta$. Consequently
\refstepcounter{equation}\label{eq:A-aux-corner-base}$f\mathcal OH_Xf=\mathcal OGf\simeq\mathcal OG,  f\mathcal OH_Nf=\mathcal OMf\simeq\mathcal OM.$
This calculation imposes no $\ell'$-degree condition on characters.

For each $u\in A$, choose $c_u\in C_X(D)$ with $\det c_u=u$, and choose $c_1=1$. Put $E_{uv}=c_ufc_v^{-1}$ for $u,v\in A$. By orthogonality, the conjugates of $f$ give
$E_{uv}E_{st}=\delta_{v,s}E_{ut}, 
 \sum_{u\in A}E_{uu}=e_\xi.$
Thus $E_{uv}$ give integral algebra isomorphisms
\refstepcounter{equation}\label{eq:A-aux-matrix-algebras}$\mathcal OH_Xe_\xi\simeq\operatorname{Mat}_a(\mathcal OG),  \mathcal OH_Ne_\xi\simeq\operatorname{Mat}_a(\mathcal OM).$
Each $E_{uv}$ is $D$-fixed, and $\Br_Q(E_{uv})=\overline E_{uv}$ for every $Q\leq D$. Thus \eqref{eq:A-aux-matrix-algebras} uses one factor in the $D$ Brauer square, preserving defect groups for $D$, Brauer pairs, and block induction. The $c_u\in C_X(D)$ identify global and local units for $D$ without a new phase. Thus $\ell'$-factors do not change $D$.

Use the compatible automorphism environment of $X$. Now suppose $\alpha$ extends to $X$ and satisfies $\det(\alpha(x))=\alpha_A(\det x)$. Extend $\alpha$ to $H_X$ by fixing $Z$ and sending $t_j$ to $t_{j\circ\alpha_A^{-1}}$, where $j$ denotes a homomorphism $A\to Z$. This action preserves \eqref{eq:A-det-transvection-relations} and fixes $\eta$. It includes field, graph and diagonal $X$ actions. Thus inner returns use $X$ matrices.

For an intermediate group $J$ containing $G$ in this compatible environment, form $H_XJ$ along their common $G$. Its $\eta$-inertia group is $RJ$, and the same $a$ matrix units give
\refstepcounter{equation}\label{eq:A-aux-matrix-intermediate}$\mathcal O(H_XJ)e_\xi\simeq\operatorname{Mat}_a(\mathcal OJ),\allowbreak{}$ $\mathcal ON_{H_XJ}(D)e_\xi
 \simeq\operatorname{Mat}_a(\mathcal ON_J(D)).$
Since each $c_u$ centralizes $D$, local matrix units equal the global $E_{uv}$. Thus this includes intermediate groups above $G$ which do not contain $X$. For finite central covers $C_1,C_2$ with equal action image, see \cite[Proposition 3.5]{GMdraft}, \cite[Proposition 14.44]{Feitdraft}. For $C_1,C_2$, passage retains genuine inner returns.

Let $V$ be an inverse-factor coefficient. As $V$ is trivial on $R$, tensoring with $V$ commutes with taking the $f$-corner. Primitive central idempotents for $J$ correspond via \eqref{eq:A-aux-matrix-intermediate}. Their common $D$-fixed Brauer square preserves the actual $J$ block-induction identity. Thus for $H_X,H_N$, full mixed block relations descend to $J$ with the same pair and $G,M$ coefficients.

Galois action on $\xi$ may move it, so use all $\xi$ that are faithful at once. Then $\sigma$ sends $(\xi,\eta,f)$ to $(\xi^\sigma,\eta^\sigma,f^\sigma)$, and the identifications $gf\mapsto g$ and $gf^\sigma\mapsto g$ intertwine the $G$ action. Remove the factor to recover $G$'s original action. Moreover, $a$th roots need not be $\mathcal H_\ell$-fixed.
\end{proof}

\begin{proposition}\label{prop:linear-split-HC-determinant-corner}
Let $\ell\nmid q(q-1)$ be odd, with semisimple colors over $\mathbb F_q$ and source weights $w_i<\ell$. For the source block $B_L$ with defect $D$, the following hold.
\begin{itemize}
\item[(i)] For $B_L$, the integral HC bimodule $\mathcal M_X$ carries $B_L,D$ to the global block $B$. Its local comparison differs by genuine $\nu$ in \eqref{eq:A-split-Brauer-sign}.
\item[(ii)] The auxiliary determinant groups $H_X,H_N$ have bijections \eqref{eq:A-aux-Clifford-global} and \eqref{eq:A-aux-Clifford-local}. Their common $D$-fixed corners give \eqref{eq:A-aux-matrix-intermediate} for each ordinary $J$.
\end{itemize}
\end{proposition}
\begin{proof}
(i) Thus apply Lemma~\ref{lem:linear-split-HC-brauer-sign} to the actual $D$ source bimodule and Brauer comparison for $D$.

(ii) Similarly, apply Lemma~\ref{lem:linear-split-determinant-matrix-corners} to $H_X,H_N$ and the same intermediate groups $J$.
\end{proof}

\begin{lemma}\label{lem:A-auxiliary-descent}
Now assume $\ell\nmid q-1$ and $\det C_X(D)=\mathbb F_q^\times$. Assume associated representations on $H_X,H_N$ have full mixed block relation, including $H_X$ determinant transvections, in \eqref{eq:A-det-auxiliary-groups}. Then for $G,M$ and each ordinary inverse-factor coefficient $V$, the $f$-corners give full mixed block relations. $J$ ranges over all intermediate groups for $G,M$ in the compatible actual environment. All $G,M$ restriction constituents are covered.
\end{lemma}
\begin{proof}
For $G,M$, use \eqref{eq:A-aux-Clifford-global}--\eqref{eq:A-aux-Clifford-local} for all constituents. Apply \eqref{eq:A-aux-matrix-intermediate} at $J$. Their $Q$-Brauer maps agree for every $Q\leq D$, so for $J$, transported primitive central idempotents have matching $J$ actual block-induction identities. Tensoring $V$ commutes with the $f$-corner, and mixed transports use $f^\sigma$ on the target. Thus $G,M$ retain the original associated pair.
\end{proof}
\begin{proposition}\label{prop:linear-split-special-descent}
Let $n\geq3$, let $\ell$ be odd, and put $e=\operatorname{ord}_\ell(q)>1$. Suppose the semisimple $\mathbb F_q$-colors have weights $w_i<\ell$ in each $X$ Jordan factor. Thus determinant construction on $H_X,H_N$ satisfies Lemma~\ref{lem:A-auxiliary-descent}. Each cyclic $G$ self-twist constituent and ordinary intermediate $J$ is included with inverse-factor coefficients $V$. Consequently $G$ retains mixed comparisons and actual returns.
\end{proposition}
\begin{proof}
$X,N$ satisfy the hypothesized mixed block relation. $H_X$ actual transvections are also required. For $\mathbb F_q$ sources, we construct them.

Now let $T_B\leq T$ stabilize the specified $X$-block, let $r=|T_B|$, and let $t=t_j$ generate it. Then put $\delta=\xi\circ\iota^j\in\Irr(A)$, of order $r$. Multiplication by $\delta$ permutes the distinct colors $\lambda_i$ in cycles of length $r$, since no nonidentity power of $\delta$ fixes a color. The block data $n_i,\kappa_i,w_i$ are constant on cycles. Choose $w$ as actual permutation matrix on the $n_i$-spaces along these color cycles. Then
$w^r=1,  w\in N_X(D), 
 \det w=(-1)^{(r-1)\sum_{\mathcal C}n_{\mathcal C}},$
with a representative from each cycle $\mathcal C$. The local construction uses this same $w$, including its active coordinates.

Thus in $H_X$ the defining relations give this return
\refstepcounter{equation}\label{eq:A-aux-true-color-return}$twt^{-1}=\iota(\det w)^jw, 
 (wt)^r=\iota(\det w)^{jr(r-1)/2}\in Z.$
The value of this return under $\xi$ is $\delta(\det w)^{r(r-1)/2}$. For odd $r$ it is $1$. For even $r$ it can be $-1$. In particular, $r=2$ recovers the equal-quadratic square for $wt$. All $r$ extension coefficients use this return, so $wt$ retains its actual power in \eqref{eq:A-aux-true-color-return}.

Place $\mathcal M_X$ in the $\xi$-corner. The action of $t$ shifts the entire $\lambda_i$ family by the actual line $\delta\circ\det$. Restore the ordered source with $w$ and normalized adjacent HC averages for $w$ in \cite[Lemmas 3.6 and 3.13]{GMdraft}. Transport for $w$ uses genuine tensor permutations on $L$ for equal unipotent factors. The lines $\lambda_i\circ\det$ are genuine, with the scalar for $wt$ given by \eqref{eq:A-aux-true-color-return}. Radical orders and $\sqrt q$ normalization powers are $\mathcal O$-units. Thus the operators on $\mathcal M_X$ are integral and satisfy $w$-path inverse and braid identities.

For $w$, \eqref{eq:A-det-transvection-relations} governs radical and crossing permutations. Transvection $t$ commutes with unipotent averaging terms. Moving $t$ past $w$ contributes $\xi(\iota(\det w)^j)$. Thus along the $r$-fold restoration path, these factors give $wt$'s central return in \eqref{eq:A-aux-true-color-return}. The $D$ Brauer localization uses the whole $D$ active permutation and correction $\nu$ in \eqref{eq:A-split-Brauer-sign}, so both sides use $wt$'s same actual return.

For $\mathcal M_X,\mathcal M_N$, the common finite central extension for $H_X,H_N$ makes projective Morita actions genuine. On $\mathcal M_X,\mathcal M_N$ inverse bimodules, use contragredients. Evaluation on $\mathcal M_X,\mathcal M_N$ is equivariant, with central cancellation. Therefore $H_X,H_N$ crossed products retain Morita data for $H_X,H_N$ on every extension subgroup. For $V$, tensoring cancels the extra central character. $H_X,H_N$ block identities descend for $V$ to the actual stabilizer quotient. For $B$ moved by a transvection $u$, take the complete orthogonal orbit sum. $B$ then uses Fong--Reynolds induction on $B$ without choosing a covering block.

For $w$, \eqref{eq:A-source-tensor-cycle-trace} applies to each cycle. Thus $\lambda_i\circ\det$ lines are genuine and one-dimensional. $w$-cycle products of these lines give $\lambda_i$'s actual color value, including $wt$'s central scalar in \eqref{eq:A-aux-true-color-return}. For $V$, block identities and mixed comparisons combine. $\mathcal M_X,\mathcal M_N$ bimodules and common Brauer localization carry $(\xi\otimes\rho,\xi\otimes\tau)$ to the mixed block system on $H_X,H_N$'s common central extension. For $\sigma$, the exact Sylow-field comparison for $\sigma$ and genuine line correction follow from \eqref{eq:A-aux-raw-Sylow-field}, \eqref{eq:A-aux-Sylow-line-matching}. $\sigma$'s full coefficient action descends.

For $H_X,H_N$, apply \cite[Theorem 2.19]{ChenHTriples} upward, increasing $Z\times X$ to $H_X$ and locally $Z\times N$ to $H_N$. Both indices equal the $\ell'$-number $a$, so no extra $\ell$-defect is introduced. For parent $\rho$ with determinant self-twist order $r_\rho$, its upward Clifford fiber has $r_\rho$ members corresponding to the $r_\rho$ constituents on $G$. They use return \eqref{eq:A-aux-true-color-return} and the same $\nu$ numbering as in Hom fibers.

Thus $(\xi\otimes\rho,\xi\otimes\tau)$ satisfies the mixed block hypothesis on $H_X,H_N$ in Lemma~\ref{lem:A-auxiliary-descent}. Apply it to the $f$ corner. For every ordinary intermediate $J$ and every inverse-factor coefficient $V$, the corner preserves equality with $B$ for induced local blocks. The endpoint $N_G(D)$ is actual by common choice $c_u\in C_X(D)$.
For $G,M$, mixed comparisons, common centralizer scalars enter $f$ corners with center kernels. The same $f$ data reach the actual image and $\ell'$-center quotient.

For $\mathrm{SL}_n(q)$ and $n\geq3$, consider the split semisimple branch for $\ell$ odd, with abelian defect. Here $e>1$, the $\ell'$-colors are defined over $\mathbb F_q$ with $w_i<\ell$ for every factor. For $G$, all cyclic self-twist orders occur. $J$ may be intermediate with $X\nleq J$ and all restriction constituents included. For $L$, use unipotent systems of Section~\ref{sec:linear-all-weights}. For $H_X,H_N$, use common projective Morita construction for $V$. Formula \eqref{eq:A-aux-raw-Sylow-field} gives exact field comparison for $\sigma$, while \eqref{eq:A-aux-Sylow-line-matching} aligns normalizations for $\sigma$ by a genuine line. A common $H_X,H_N$ central extension and the $D$ Brauer square preserve each $V$ inverse-factor coefficient. For $f$, Lemma~\ref{lem:A-auxiliary-descent} applies to this pair. No $H_X,H_N$ action needs a separate genuine extension. $X$ nonsplit colors need further comparisons below.
\end{proof}

\section{Blocks with nonsplit sources}

\begin{lemma}\label{lem:linear-nonsplit-field-operators}
Let $q=p^F$, let $\ell\ne p$ be prime, and put $e=\operatorname{ord}_\ell(q)>1$. Choose a semisimple orbit of degree $d$ with positive weight $w$. Accordingly, put $g=(e,d)$, $c=v_\ell(d)$, $e_0=e/g$, $k_0=g\ell^c$, $u=d/k_0$, $f_0=e\ell^c$ and $m_*=de_0$. Set $K=\mathbb F_{q^{f_0}}$, $L=\mathbb F_{q^d}$, $K_0=\mathbb F_{q^{k_0}}$ and $E=\mathbb F_{q^{m_*}}$. Then $K\cap L=K_0$ and $KL=E$. A normal basis $\mathcal B$ of $L/K_0$ is a $K$-basis of $E$. In this basis the coefficientwise maps $A_j$ and power maps $U_j$ have $U_j=Q_jA_j$ with a strict matrix cocycle $Q_j\in\mathrm{GL}_u(K_0)$. Moreover, the returns of $A_j,U_j$ are \eqref{eq:A-nonsplit-field-returns}.
\end{lemma}
\begin{proof}
Fix $d$, and put $q=p^F$, $g=(e,d)$, $c=v_\ell(d)$, $e_0=e/g$, $k_0=g\ell^c$ and $u=d/k_0$. Thus $f_0=e\ell^c=k_0e_0$, $m_*=de_0=f_0u$ and $(u,e_0)=1$. Put
$K=\mathbb F_{q^{f_0}},\; L=\mathbb F_{q^d},\;
 K_0=\mathbb F_{q^{k_0}},\; E=\mathbb F_{q^{m_*}}.$
Consequently $K\cap L=K_0$ and $KL=E$. Choose the normal basis $\mathcal B=(b,b^{q^{k_0}},\ldots,b^{q^{k_0(u-1)}})$ of $L/K_0$. Since $\dim_{K_0}(L)=u$ and $\dim_{K_0}(K)=e_0$ are coprime, $\mathcal B$ is also a basis of $E/K$. Thus the actual active space is $V=E\simeq K^u$, with centralizer $C=\mathrm{GL}_u(K)$. The active cyclic defect group $O_\ell(K^\times)$ acts by scalars, and multiplication embeds $E^\times$ in $C$. This retains the multiplicity space when $u>1$.

For $\mathcal B$, define the coefficientwise maps $A_j$ and actual power maps $U_j$ by
$A_j\!\left(\sum_i x_ib_i\right)=\sum_i x_i^{p^j}b_i,
 \; U_j(x)=x^{p^j}.$
These maps satisfy $A_1^{Ff_0}=1$ and $U_1^{Fm_*}=1$. Moreover, an explicit matrix $Q_j\in\mathrm{GL}_u(K_0)$ satisfies
\refstepcounter{equation}\label{eq:A-double-Frobenius}$U_j=Q_jA_j,
 \; Q_{j+h}=Q_jA_j(Q_h).$
The $i$th column of $Q_j$ consists of the coordinates of $b_i^{p^j}$ in $\mathcal B$. These entries lie in $K_0$, since $b_i^{p^j}\in L$. Let $P$ be the cycle permutation matrix of $\mathcal B$. Then $P^u=1$, $Q_{Fk_0}=P$ and $Q_jP=PQ_j$, because $p^j$ commutes with $q^{k_0}$. The second identity for $Q_j$ in \eqref{eq:A-double-Frobenius} follows by composing $Q_jA_j$ and $Q_hA_h$. This gives the strict $Q_j$ matrix cocycle. Its returns are
\refstepcounter{equation}\label{eq:A-nonsplit-field-returns}$U_{Fk_0}=PA_{Fk_0},\;
 U_{Fd}=A_{Fd},\;
 U_{Ff_0}=P^{e_0}\in C,\; U_{Fm_*}=1.$
Indeed, $q^d$ fixes all basis vectors in $L$, while $q^{f_0}$ permutes them as $q^{k_0e_0}$. Also $A_{Ff_0}=1$, so the $Ff_0$th actual field return is $P^{e_0}$. Since $P$ has order $u$ and $(u,e_0)=1$, the return $P^{e_0}$ is generally nontrivial. Thus the local $Q_jA_j$ transport retains its inner return.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-shintani-runners}
Let $O$ be the orbit of Lemma~\ref{lem:linear-nonsplit-field-operators}, with $z=A_{Fk_0}$ and $z_{\mathrm{glob}}=U_{Fd}$. Then $|z|=e_0$ and $z_{\mathrm{glob}}=z^u$. For $e_0>1$, if $j_N$ and $j_X$ are the cyclic labels for $z$ and $z_{\mathrm{glob}}$, respectively, their identification is $j_X\equiv uj_N\pmod{e_0}$, with inverse $j_N\equiv u^{-1}j_X\pmod{e_0}$. If $e_0=1$, there is one label. For $j_N,j_X$, Whittaker--Shintani has no shift. Thus $z,z_{\mathrm{glob}}$ labels respect field and graph on $O$ and coefficient actions.
\end{lemma}
\begin{proof}
The phase is $z=A_{Fk_0}$, with $|z|=e_0$. The global Jordan phase over $q^d$ is $z_{\mathrm{glob}}=U_{Fd}=A_{Fd}=z^u$. For $e_0>1$, the generators differ by power $u$ modulo $e_0$. Let the local label $j_N$ mean value $\zeta_{e_0}^{j_N}$ on $z$, and the global label $j_X$ mean value $\zeta_{e_0}^{j_X}$ on $z_{\mathrm{glob}}$. Their identification is
\refstepcounter{equation}\label{eq:A-nonsplit-runner-identification}$j_X\equiv u j_N\pmod{e_0},\;
 j_N\equiv u^{-1}j_X\pmod{e_0}.$
For $e_0=1$, one label occurs. Apply \eqref{eq:A-nonsplit-runner-identification} to active $O$ coordinates and quotient runners. For $O$, Specht labels use the same identification. $j_N,j_X$ determine the relative Weyl character via $z,z_{\mathrm{glob}}$ with actual powers and isomorphism.

For $\lambda\in\Irr(L^\times)$, put $\lambda_E=\lambda\circ\operatorname{Norm}_{E/L}$ and use its cuspidal character of $C$. By \cite[Theorems 1--2 and Lemma 1.3]{SilbergerZinkShintani}, Whittaker extensions of $C$ and Shintani normalization for $z,z^u$ share Green parameters and positive degree. $j_N,j_X$ in \eqref{eq:A-nonsplit-runner-identification} have no affine shift. For $z$, the signed correction vanishes unless $e_0$ is even, when $u$ is odd, so its values on $z^u$ and $z$ agree.

The orbit invariants $d,e_0,u$ survive field and graph actions on $O$ and coefficient action. Powers on $j_N$ and inversion commute with multiplication by $u^{-1}$. Thus runner identification for $z,z_{\mathrm{glob}}$ transports without a new choice of $\beta_s$, the canonical source extension.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-determinant-graph}
For $E,K$ and operators of Lemmas~\ref{lem:linear-nonsplit-field-operators} and~\ref{lem:linear-nonsplit-shintani-runners}, put $C=\mathrm{GL}_u(K)$ and $C_0=\ker(\det_\ell)$. Let $h(x,y)=\operatorname{Tr}_{E/K}(xy)$, with Gram matrix $H$ in the basis $\mathcal B$. Then
\begin{itemize}
\item[(i)] The determinants over $\mathbb F_q$ are $\det(z)=(-1)^{d(e_0-1)}$, $\det(U_F)=(-1)^{m_*-1}$, $\det(A_F)=(-1)^{u(f_0-1)}$ and $\det(Q_F)=(-1)^{u-1}$. The return $P^{e_0}$ lies in $C_0$.
\item[(ii)] Moreover, for $C$, relative and absolute adjoints agree. Graph $\gamma_H(x)=H^{-1}x^{-T}H$ satisfies $Q_j^THQ_j=H^{(p^j)}$ and $P^THP=H$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Thus the actual determinants over $\mathbb F_q$ are
$\det_{\mathbb F_q}(z)=(-1)^{d(e_0-1)},\allowbreak{}$ $\det_{\mathbb F_q}(U_F)=(-1)^{m_*-1},\allowbreak{}\;
 \det_{\mathbb F_q}(A_F)=(-1)^{u(f_0-1)},\allowbreak{}$ \refstepcounter{equation}\label{eq:A-nonsplit-actual-determinants}$\det_{\mathbb F_q}(Q_F)=(-1)^{u-1}.$
The last line compares $U_F$ with $A_F$. The $K$-determinant of $P$ is $(-1)^{u-1}$, so the $\ell$-part of $\det_K(P^{e_0})$ is trivial. Thus the return $P^{e_0}$ lies in the canonical complement $C_0=\ker(\det_\ell)$. This calculation does not put every $Q_j$ in $C_0$, in particular, when $e_0=1$, the actual source-line value $\theta_C(Q_j)$ is retained. A restoring determinant line $\delta$ contributes $\delta(\operatorname{Norm}_{K/\mathbb F_q}(\det_K Q_j))$, using the explicit matrix $Q_j$.

(ii) Moreover, define the relative trace pairing $h(x,y)=\operatorname{Tr}_{E/K}(xy)$. Its Gram matrix in $\mathcal B$ is $H_{ij}=\operatorname{Tr}_{L/K_0}(b_ib_j)\in K_0$. The powers of $q^{f_0}$ and $q^{k_0}$ run through the same $u$-cycle on $L$. Moreover, the absolute pairing is $b(x,y)=\operatorname{Tr}_{K/\mathbb F_q}(h(x,y))=\operatorname{Tr}_{E/\mathbb F_q}(xy)$. Both pairings are nondegenerate. For $x\in C$, the relative adjoint for $x$ satisfies the absolute adjoint identity. Hence $C$ adjoints agree. Its trace graph is $\gamma_H(x)=H^{-1}x^{-T}H$ on $C$, for all parities of $q,f_0,u$.

The power maps satisfy $h(U_jx,U_jy)=h(x,y)^{p^j}$, which in coordinates gives
\refstepcounter{equation}\label{eq:A-nonsplit-graph-field-matrices}$Q_j^T H Q_j=H^{(p^j)},\; P^THP=H.$
Thus the trace graph for $C$ is strictly compatible with $Q_jA_j$. In particular, $P$ and $z$ preserve it. Let $\mathcal T$ be actual Gram inner corrections. For $H$, Borel and determinant-one graphs use $\mathcal T$ as in \cite{GMdraft}. Evaluate $\mathcal T$ in the source of $C$, retaining determinant-line values of $\mathcal T$ in the comparison.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-source-transports}
Let $\Pi$ model the canonical source character $\varphi\otimes\theta_C$ ordinarily as in Lemmas~\ref{lem:linear-nonsplit-field-operators}--\ref{lem:linear-nonsplit-determinant-graph}. Now take $V_j$ as coefficient-field transport for $A_j$ with $V_{Ff_0}=1$, as in the source construction. Thus $W_j=\Pi(Q_j)V_j$ is the actual transporter, with the $V_j$ projective factor and $W_{Ff_0}=\Pi(P^{e_0})$. For a lift $tU_1$, powers retain the actual norm return $(tU_1)^m$ in \eqref{eq:A-nonsplit-corrected-lift-norm}. The $W_j$ comparison retains relative geometric normalization and $Q_j$ restoring-line values.
\end{lemma}
\begin{proof}
Now $\Pi$ ordinarily models the canonical source character $\varphi\otimes\theta_C$ over its family. Choose cyclic $V_j$ coefficient-field transport for $A_j$, agreeing with $\beta_s$ on the prescribed cyclic subgroup. Thus $V_{Ff_0}=1$. This ordinary $V_j$ model need not have $\mathcal H_\ell$-fixed extension roots.

For $U_j$, the transporter is $W_j=\Pi(Q_j)V_j$.\label{eq:A-nonsplit-actual-source-operator} When the character moves, $\Pi$ denotes the target model. By $Q_j$ cocycle in \eqref{eq:A-double-Frobenius}, matrices combine exactly. Thus $W_j$ keeps the factor of $V_j$. In particular, $W_{Ff_0}=\Pi(P^{e_0})$. The equality $\theta_C(P^{e_0})=1$ removes only the linear factor, so $\varphi(P^{e_0})$ is retained. Coefficient comparison transports $\Pi(Q_j)$ through the family. Restoring lines for $Q_j$ contribute norm values. For a lift $tU_1$,
\refstepcounter{equation}\label{eq:A-nonsplit-corrected-lift-norm}$(tU_1)^m=t\,U_1(t)\cdots U_1^{m-1}(t)\,U_m.$
The embedded torus element $t$ and norm factors agree in both $tU_1$ realizations. Thus the GM return $-I$ in even period differs from $U_{Fm_*}=1$. Equations \eqref{eq:A-nonsplit-field-returns}--\eqref{eq:A-nonsplit-corrected-lift-norm} specify actual $W_j$ transport. For $W_j$, use the geometric pair of \eqref{eq:A-final-geometric-correspondence}. Its $W_j$ field comparison is \eqref{eq:A-geometric-exact-field-comparison}. The residual $W_j$ comparison is removed in \eqref{eq:A-geometric-ratio-order-two}. Thus $\Pi(Q_j)$ and $(tU_1)^m$ survive Morita and Brauer transport on $W_j$, as in \eqref{eq:A-nonsplit-actual-source-operator} and \eqref{eq:A-nonsplit-corrected-lift-norm}.
\end{proof}

\begin{lemma}\label{lem:linear-geometric-coefficient-naturality}
Let $s$ label a semisimple block, let $\mathbf L$ be the $F$-stable Levi dual to the connected $s$ centralizer, and let $D$ be a defect group of $s$. Take unipotent $\mathbf U,\mathbf V$ radicals of parabolics with Levi $\mathbf L$, use constant-coefficient complexes and maps $\Theta_{\mathbf V,\mathbf U,s}$ of \cite[Theorems 2.27--2.28]{RuhstorferJordan} over a modular system $\mathcal O$ stable under coefficient actions. Then
\begin{itemize}
\item[(i)] For $\sigma\in\mathcal H_\ell$, transport sends the raw map on $s$ to the transported series, namely ${}^\sigma\Theta_{\mathbf V,\mathbf U,s}=\Theta_{\mathbf V,\mathbf U,s^\sigma}$, and transports its target block.
\item[(ii)] For $Q\le D$, coefficient transport commutes with $\operatorname{Br}_Q$ on $\ell$-permutation lattices. Also $Q$ localization and block cuts commute with $\sigma$. Normalizer induction and tensor products respect $\sigma$. Thus global and local squares share $\sigma$ transport.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For a block $s$, let $\mathbf L$ be the $F$-stable Levi dual to the connected $s$ centralizer. However $\mathbf L$ need not lie in an $F$-stable parabolic. Choose radical $\mathbf U$, and use the actual complex $\mathcal C_{\mathbf U}(s)=G\Gamma_c(Y_{\mathbf U}^{\mathbf X},\mathcal O)e_s^{\mathbf L}$ with the specified block cuts. By \cite[Theorem 2.28]{RuhstorferJordan}, $\mathcal C_{\mathbf U}(s)$ gives a splendid equivalence for $s$. Its top-degree Morita bimodule for $s$ follows as well. The local $D$ complex uses diagonal-$D$ Brauer construction of $\mathcal C_{\mathbf U}(s)$ and prescribed normalizer induction.

Moreover, take $\mathcal O$ with maximal ideal $\mathfrak m$, stable under finite coefficient actions. The $\mathcal H_\ell$ action lies in the $\ell$-adic decomposition group. Hence $\mathfrak m$ is preserved. The uncut complex uses $\mathbb Z_\ell$. Its modular base-change identity is
$G\Gamma_c(Y,k)\simeq
 k\otimes_{\mathbb F_\ell}G\Gamma_c(Y,\mathbb F_\ell),$
by \cite[Proposition 5.2]{HuangLiZhangDescent}. Moreover, integral change uses the $\mathbb Z_\ell$ construction. An individual semisimple idempotent $e_s$ or color $\lambda$ need not be defined over $\mathbb Z_\ell$, so its cut follows the target $s^\sigma$.

For two parabolics with Levi $\mathbf L$, the comparison of \cite[Theorem 2.27]{RuhstorferJordan} uses immersion $i$, an affine-fiber projection $\pi$ and shift $\mathrm{sh}$. Thus the map is
$\psi=(\pi^*)^{-1}i^*,\;
 \Theta_{\mathbf V,\mathbf U,s}
 =\psi_{\mathbf V,F(\mathbf U),s}\,\mathrm{sh}^*\,
                       \psi_{\mathbf U,\mathbf V,s}^{-1}.$
First $\Theta_{\mathbf V,\mathbf U,s}$ uses constant coefficients and restricts to $s$ series. Inverted maps $\psi$ are quasi-isomorphisms. Thus $\sigma$ gives
\refstepcounter{equation}\label{eq:A-geometric-coefficient-naturality}${}^\sigma\Theta_{\mathbf V,\mathbf U,s}
 =\Theta_{\mathbf V,\mathbf U,s^\sigma},$
with target $s^\sigma$ block. Moreover, for $s$, field, graph, inner transports are natural. $\Theta_{\mathbf V,\mathbf U,s}$ are the raw maps in \eqref{eq:A-geometric-coefficient-naturality}. However $\Theta$ composites require compatibility.

(ii) For an $\ell$-permutation lattice $V$ and $Q\leq D$, coefficient change preserves fixed points of $V$, transfers and its $\mathfrak m$ quotient. Hence $\Br_Q({}^\sigma V)\simeq{}^{\bar\sigma}\Br_Q(V)$. The corresponding geometric localization is \cite[Lemma 2.9]{RuhstorferJordan}, namely
$\Br_{\Delta Q}\bigl(G\Gamma_c(Y_{\mathbf U}^{\mathbf X},\mathcal O)\bigr)
 \simeq
 G\Gamma_c(Y_{C_{\mathbf U}(Q)}^{C_{\mathbf X}(Q)},k).$
Normalizer induction and block cuts respect $\sigma$, as do tensor products at $Q$. Thus squares share $\sigma$ transport. However $\sigma$ equality does not identify normalizing $K$ units, where $K=\operatorname{Frac}(\mathcal O)$.
\end{proof}

\begin{lemma}\label{lem:linear-geometric-relative-mixed}
Let $\ell$ be odd. For a semisimple block $s$, retain global and local models for $s$ and raw transports from Lemma~\ref{lem:linear-geometric-coefficient-naturality}. For $a$ on a multiplicity-one component, set $T_a^X=c_a^XT_a^{X,0}$ and $T_a^N=c_a^NT_a^{N,0}$, and put $h_a=c_a^X/c_a^N$. The relative mixed normalization is $\sigma(h_a)/h_{a,\sigma}$, where $h_{a,\sigma}$ belongs to the target. For pair $(\chi,\psi)$ in \eqref{eq:A-final-geometric-correspondence}, field and residue normalizations remove $r_a$. The corrected pair $(\chi,\psi)$ gives the Brauer block square on $\ell'$-Dade layers. Thus for $J$ intermediate, class sums yield relations.
\end{lemma}
\begin{proof}
Write $T_a=c_aT_a^0$ with $T_a^0$ the raw map corrected by inner $g_a$. For $T_a$, comparison is $\sigma(c_a)/c_{a,\sigma}$, where $c_{a,\sigma}$ normalizes the target label. Thus, if $\sigma$ moves the series, its denominator uses $\sigma$ target. For higher multiplicity, retain commutant $\mathcal C_a$ matrices or central units until $T_a$ comparison is scalar.

Put $h_a=c_a^X/c_a^N$ for comparison. The relative term is
\refstepcounter{equation}\label{eq:A-geometric-relative-normalization}$\frac{\sigma(h_a)}{h_{a,\sigma}}.$
For split sources use sign $\nu$ above. Nonsplit field operators are $Q_jA_j$, with runners from \eqref{eq:A-nonsplit-runner-identification}. The inner return $P^{e_0}$ stays a matrix. For $Q_jA_j$, use GG and graph signs for $a$ in odd periods. Even when $\sqrt q$ is fixed by $\mathcal H_\ell$, color values and corrections occur in $h_a$ in \eqref{eq:A-geometric-relative-normalization}.

Field and graph extensions for $s$ follow \cite[Theorems 5.8 and 5.11]{RuhstorferJordan}, with the $\ell'$ graph-order hypothesis when stated. The $h_a$ normalization remains in \eqref{eq:A-geometric-relative-normalization}. For source character $\theta$ of degree $1$, \cite[Theorem 5.4]{HuangLiZhangDescent} requires values in $\mathcal O$. Thus unipotent $\mathbb Z_\ell$ descent alone does not cover all $s$ colors. The common pair $(\chi,\psi)$ fixes $h_a$ in \eqref{eq:A-final-geometric-correspondence}. Its $h_a$ comparison in \eqref{eq:A-geometric-exact-field-comparison} survives Teichm\"uller lift $b$ of local Brauer-residue correction $\bar b$. The residual mixed quotient character satisfies $r_a^2=1$ by \eqref{eq:A-geometric-ratio-order-two} and has residue $1$. Since $\ell$ is odd, $r_a=1$. On cyclic $\ell'$-Dade layers, the corrected $(\chi,\psi)$ gives a Brauer block square. Each $J$ inherits it via class sums on $J$ and coefficient arguments for $(\chi,\psi)$.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-odd-generator}
Now let $q=p^F$ and $e$ be odd, with $p,\ell$ odd. Use Lemmas~\ref{lem:linear-nonsplit-field-operators}--\ref{lem:linear-nonsplit-source-transports}. For an $\ell'$-parameter $\lambda\in\operatorname{Irr}(L^\times)$, put $\eta=\lambda\circ\operatorname{Norm}_{E/L}$ and choose $b\in\{0,1\}$ with $\lambda(-1)=(-1)^b$. For nonzero $\ell$-color $\vartheta$, put $\Theta=\eta\vartheta$. Then the five generator comparisons for $\Theta$ agree in the GG models on $X,N$. For the zero-color packet of $\lambda$, the comparisons agree after the sign $(-1)^{b(e_0-1)/2}$. For odd $d$, no determinant-one normalization occurs. $Q_jA_j$ maps, runners and returns remain.
\end{lemma}
\begin{proof}
Now $q=p^F$ and $e$ are odd, with $p,\ell$ odd. For one semisimple orbit retain $d,e_0,k_0,u,f_0,m_*$ from the preceding construction. The integers $f_0,k_0,e_0$ are odd, so $d\equiv u\equiv m_*\pmod2$ and $(u,e_0)=1$. Let $\lambda$ be the original $\ell'$-parameter on $L^\times$, and put $\eta=\lambda\circ\operatorname{Norm}_{E/L}$. For a nonzero $\ell$-color $\vartheta$, the global cusp has rank $m_*$ and torus parameter $\Theta=\eta\vartheta$. The actual local cusp has rank $u$ over $q^{f_0}$ and uses the same $\Theta$. The $\ell$-power character $\vartheta$ is trivial on the $\ell'$-elements $-1,s_\sigma,i_0$ in the GG formulas. Since $e_0$ is odd, $\Theta(-1)=\eta(-1)=\lambda(-1)=(-1)^b$. For odd $d$, both ranks are odd. Thus by \cite[Lemma 3.12]{GMdraft}, $\Theta$ uses determinant-one GG models on $X,N$ without even-rank sign.

For even $d$, both ranks are even. For $\Theta$, use GG signs from \cite[Lemma 3.18]{GMdraft} in $\mathbb F_2$. Put
\[
 \mathsf P=(p-1)/2,\; \mathsf L=(\ell-1)/2,\;
 (-1)^{\mathsf R}=\left(\frac p\ell\right),\;
 (-1)^{\mathsf S}=\left(\frac\ell p\right),\;
 \mathsf S=\mathsf R+\mathsf P\mathsf L.
\]
Write $k_\sigma$ for the $\ell$-power exponent of $\sigma$ modulo two and $\delta(-1)=(-1)^{t_\delta}$. For a cusp of even rank $a$ over a field of absolute degree $F'$ the sign exponents are
\[
\begin{array}{c|c@{\;}c|c}
 \Sigma_\sigma\Phi&b\mathsf S k_\sigma&
 \Sigma_\sigma C_\delta&(a/2)F'\mathsf S k_\sigma t_\delta\\
 \Sigma_\sigma\Gamma&b\mathsf L k_\sigma&
 \Gamma C_\delta&(a/2)F'\mathsf P t_\delta\\
 \Gamma\Phi&b\mathsf P&&
\end{array}
\]
Use $(a,F')=(m_*,F)$ globally and $(u,Ff_0)$ locally. First three agree by $b$, and the last two by $(m_*/2)F=(u/2)(Ff_0)$.\label{eq:A-odd-period-degree-identity} The local determinant line is $\delta_{f_0}\circ\det_C$, where $\delta_{f_0}=\delta\circ\operatorname{Norm}_{K/\mathbb F_q}$. Since $f_0$ is odd, $\delta_{f_0}(-1)=\delta(-1)$. This value of $-1$ lies in the base group, whereas $-I$ has its own value in $C$. The torus coefficients $\Theta(s_\sigma)$ and $\Theta(i_0)$ retain their common values. Also $\Sigma_\sigma\Sigma_\tau$ and $\Gamma^2$ relations hold.

For zero color use $e_0$ cusps of rank $d$ with parameter $\lambda$ globally, and one rank-$u$ source with parameter $\eta$ locally. For $a\in\mathbb F_{p^2}\cap\mathbb F_{q^d}$, the norm gives $\eta(a)=\lambda(a)^{e_0}$ and $\eta(-1)=\lambda(-1)$. If $d$ is even, three signs occur $e_0$ times globally, once locally. Since $e_0$ is odd, the results agree. Then $e_0(d/2)F=(u/2)(Ff_0)$ handles the others. The norm compares $s_\sigma$ and $i_0$ values.

For graph normalization, the global $i^b$ product over its local counterpart equals $i^{be_0}/i^b=(-1)^{b(e_0-1)/2}$.\label{eq:A-odd-zero-graph-sign} Use this sign for packet graph $\Gamma$. This scalar has square $1$ and is coefficient-fixed, so $\Gamma$ retains five exchange relations. For odd $d$, the determinant-one model uses no $i$ normalization. Thus these give the odd-$e$ GG comparison. Orbit restoration uses $Q_jA_j$, runners \eqref{eq:A-nonsplit-runner-identification}, and returns \eqref{eq:A-nonsplit-field-returns}. Thus signs leave $Q_jA_j$ field periods undetermined.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-even-sign-table}
Let $q=p^F$ be odd, let $\ell\ne p$ be odd, and suppose $e=\operatorname{ord}_\ell(q)$ is even. For orbit $d_i$ with positive weight, put $g_i=(e,d_i)$, $c_i=v_\ell(d_i)$, $e_i=e/g_i$, $k_i=g_i\ell^{c_i}$, $u_i=d_i/k_i$, $f_i=e\ell^{c_i}$ and $D_i=d_ie_i=f_iu_i$. Let $\lambda_i(-1)=(-1)^{b_i}$, let $w_i=w_i^0+w_i^*$ split zero/nonzero colors, and put $\eta_i=\lambda_i\circ\operatorname{Norm}_{\mathbb F_{q^{D_i}}/\mathbb F_{q^{d_i}}}$. Put $\mathsf P=(p-1)/2$, $\mathsf L=(\ell-1)/2$, $(-1)^{\mathsf R}=(\frac p\ell)$ and $(-1)^{\mathsf S}=(\frac\ell p)$, with $\mathsf S=\mathsf R+\mathsf P\mathsf L$ in $\mathbb F_2$. For both models, GG signs for $i$ have exponents \eqref{eq:A-even-relative-GG-table}. The local sign is $\eta_i(-1)=(-1)^{e_ib_i}$.
\end{lemma}
\begin{proof}
Now suppose $q$ is odd and $e$ is even. For orbit $i$ retain
$g_i=(e,\allowbreak{}d_i),\allowbreak{}\; c_i=v_\ell(d_i),\allowbreak{}\; e_i=e/g_i,\allowbreak{}\;
 k_i=g_i\ell^{c_i},\allowbreak{}\; u_i=d_i/k_i,\allowbreak{} 
 f_i=e\ell^{c_i},\allowbreak{}\; D_i=d_ie_i=f_iu_i,\allowbreak{}\;
 \lambda_i(-1)=(-1)^{b_i}.$
Here every $f_i$ is even and $(u_i,e_i)=1$. For $\eta_i=\lambda_i\circ\operatorname{Norm}_{\mathbb F_{q^{D_i}}/\mathbb F_{q^{d_i}}}$, the actual local central sign is $\eta_i(-1)=(-1)^{e_ib_i}$. Write $w_i=w_i^0+w_i^*$, separating zero and nonzero $\ell$-colors. Since $f_i$ is even, a determinant line on $K_i=\mathbb F_{q^{f_i}}$ has value $1$ on $-1$.

For $i$, substitute ranks $D_i,u_i$ and field degrees $F,Ff_i$ in \cite[Lemmas 3.12 and 3.18]{GMdraft}, namely
\refstepcounter{equation}\label{eq:A-even-relative-GG-table}\[
\begin{array}{c|c}
 \Sigma_\sigma\Phi&B_i\mathsf S k_\sigma\\
 \Sigma_\sigma\Gamma&B_i\mathsf L k_\sigma\\
 \Gamma\Phi&B_i\mathsf P\\
 \Sigma_\sigma C_\delta&FE_i\mathsf S k_\sigma t_\delta\\
 \Gamma C_\delta&FE_i\mathsf P t_\delta
\end{array}
\;
\begin{gathered}
 B_i=(u_i\bmod2)(e_i\bmod2)b_iw_i,\\
 E_i=(D_i/2)\bigl(w_i^*+\mathbf1_{2\mid d_i}w_i^0\bigr).
\end{gathered}
\]
The relative terms in $t_\delta$ use $E_i$.

For $i$, three parity cases give it. If $u_i$ is even, then $e_i$ is odd and $k_i$ is even, so $4\mid d_i,D_i$ and all five signs vanish. If $u_i,e_i$ are odd, then $d_i$ is even and each packet contributes $b_i$ to the first three signs. Hence $B_i=b_iw_i$. If $u_i$ is odd and $e_i$ is even, the source sign is $1$. Thus zero-color signs cancel in $e_i$ copies, or odd-rank models apply. $\ell$ nonzero colors have central sign $1$. Remaining even-rank terms use $E_i$. Thus these give five signs for $i$. Their normalization uses \eqref{eq:A-geometric-relative-normalization} and \eqref{eq:A-geometric-exact-field-comparison}.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-even-torus}
Let $B_i,E_i$ be as in Lemma~\ref{lem:linear-nonsplit-even-sign-table} and \eqref{eq:A-even-relative-GG-table}. Now $\mathcal J$ is the mixed stabilizer of labels $(\chi,\psi)$ with restoring determinant lines $\delta$. Put $B=\sum_iB_i$ and $E=\sum_i(D_i/2)w_i$. For $a\in\mathcal J$, write $t_a$ for line parity and $\gamma_a$ for graph parity. Further, $m_a$ and $k_a$ are field and coefficient parities. For $B_i\ne0$, let $j_i(a)$ be its restoring exponent modulo $d_i$, and put $Q_a=\sum_iB_i j_i(a)$, $X_a=Bm_a+FQ_a$ and $K_a=X_a+EFt_a$. Then
\begin{itemize}
\item[(i)] $t_a\sum_{d_i\text{ odd}}(D_i/2)w_i^0=0$ and $t_a\sum_iE_i=Et_a$ in $\mathbb F_2$.
\item[(ii)] The torus comparison gives $\mathsf P K_a=B(\gamma_a+\mathsf Lk_a)+Et_a$, and the dimension arithmetic gives $E(\mathsf L+F\mathsf R)=0$ in $\mathbb F_2$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Thus $\mathcal J$ stabilizes paired labels and restoring lines $\delta$. Put $B=\sum_iB_i$ and $E=\sum_i(D_i/2)w_i$. If a transporter $a\in\mathcal J$ has restoring-line parity $t_a=1$, it flips $b_i$ on the odd-$d_i$ colors. Field, graph, coefficient actions preserve $b_i$, so the relevant odd-$d_i$ labels lie in even cycles. Each $a$ cycle has constant $D_i,w_i^0$. Therefore
\refstepcounter{equation}\label{eq:A-even-weight-stabilizer}$t_a\sum_{d_i\text{ odd}}(D_i/2)w_i^0=0,
 \; t_a\sum_iE_i=Et_a.$
Thus $E$ depends only on block weights for $\mathcal J$. No odd-rank $d_i$ zero packet counts as even.

(ii) Since $B_i\ne0$, both $u_i,e_i$ are odd and $d_i$ is even. Fix its $q$-orbit representative and restoring exponent $j_i(a)$ modulo $d_i$. Its parity is well-defined. For $m_a$ the $p$-field exponent and $k_a$ the coefficient exponent modulo two, put
$Q_a=\sum_i B_i j_i(a),\;
 X_a=Bm_a+FQ_a,\; K_a=X_a+EFt_a.$
The orbit-restoration composition rule makes $Q_a,X_a,K_a$ additive over $\mathbb F_2$ on $\mathcal J$. Moreover, actual field transport remains $Q_jA_j$. Thus $K_a$ records signs.

Put $Z=\prod_iZ_i$, where
$Z_i=\begin{cases}
 1,&u_i\text{ even},\\
 \eta_i(i_0)^{w_i},&u_i\text{ odd},\ d_i\text{ even},\\
 \eta_i(i_0)^{w_i^*},&u_i\text{ odd},\ d_i\text{ odd}.
 \end{cases}$
The parameter $\eta_i$ is defined over $\mathbb F_{q^{D_i}}$, so $\eta_i(i_0)$ is defined also for odd $d_i$. Moreover $Z^2=(-1)^B$. Field, graph and coefficient transport give $(-1)^{B\mathsf Pm_a}$, $(-1)^{B\gamma_a}$ and $(-1)^{B\mathsf Lk_a}$. By \eqref{eq:A-even-weight-stabilizer}, the actual norm of $i_0$ contributes $E(1+F\mathsf P)t_a$ to the exponent. Orbit restoration contributes $(-1)^{F\mathsf P Q_a}$. Comparing the product gives
\refstepcounter{equation}\label{eq:A-even-torus-identity}$\mathsf P K_a=B(\gamma_a+\mathsf Lk_a)+Et_a.$

Moreover, the remaining arithmetic identity is $E(\mathsf L+F\mathsf R)=0$ in $\mathbb F_2$.\label{eq:A-even-arithmetic-cancellation} Indeed $E=(e/2)\sum_i\ell^{c_i}u_iw_i$, so $4\mid e$ gives $E=0$. If $v_2(e)=1$, put $H_p=\operatorname{ord}_\ell(p)$. Since $e=H_p/(H_p,F)$, one has $v_2(H_p)=v_2(F)+1$. For $\ell\equiv3\pmod4$, this gives odd $F$ and $\mathsf R=\mathsf L=1$. For $\ell\equiv1\pmod4$, one has $\mathsf L=0$. If $\mathsf R=1$, the equality $v_2(H_p)=v_2(\ell-1)\geq2$ gives even $F$. Thus \eqref{eq:A-even-arithmetic-cancellation} holds for the actual dimensions $D_i=e\ell^{c_i}u_i$, including $\ell\mid d_i$.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-even-cochain}
For even period, retain stabilizer $\mathcal J$ of Lemmas~\ref{lem:linear-nonsplit-even-sign-table} and~\ref{lem:linear-nonsplit-even-torus}. Put $a_2=v_2(\operatorname{ord}_\ell(p))$. For odd $u_i$, use the normalized lift $v$ with $v^{D_i}=-I$ and put $A_i=v^{f_i}$ and $J_i=-A_i$. Choose $\tau_i$ to be a primitive $2^{a_2+1}$th root if $e_ib_i$ is odd, and $1$ otherwise. Then
\begin{itemize}
\item[(i)] $J_i^{u_i}=1$, $\Pi_i(A_i)=(-1)^{e_ib_i}\Pi_i(J_i)$, $\tau_i^{Ff_i}=(-1)^{e_ib_i}$ and $\sigma(\tau_i)/\tau_i=(-1)^{\mathsf R e_ib_i k_\sigma}$.
\item[(ii)] For $a,b\in\mathcal J$, put $G_2(a,b)=(\mathsf Sk_a+\mathsf P\gamma_a)K_b+B\mathsf Lk_a\gamma_b+Et_a\gamma_b$ and $H_2(a,b)=\mathsf Rk_aX_b$ for global and local exponents. If $k_{4,a}\in\mathbb Z/4\mathbb Z$ is the $\ell$-power exponent on $\mu_{\ell^4-1}$ and $i^2=-1$, then $c(a)=(-1)^{\mathsf P\gamma_aK_a}i^{B\gamma_a}(-1)^{B\mathsf L\binom{k_{4,a}}2}$ satisfies $(-1)^{G_2(a,b)+H_2(a,b)}=c(a)\sigma_a(c(b))/c(ab)$. Thus $c$ preserves determinant-fiber numbering and $q$-return.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For odd $u_i$, use the normalized lift of \cite[Lemma 3.15]{GMdraft} on $D_i$-dimensional active space. Write $v=U^F$ with $v^{D_i}=-I$, and set $A_i=v^{f_i}\in C_i$. Then $A_i^{u_i}=-I$, so $J_i=-A_i$ satisfies $J_i^{u_i}=1$. On the source, $\Pi_i(A_i)=(-1)^{e_ib_i}\Pi_i(J_i)$. Thus the scalar separates while matrix $\Pi_i(J_i)$ is retained.

Now put $a_2=v_2(\operatorname{ord}_\ell(p))$. Thus even period gives $v_2(Ff_i)=a_2$. If $e_ib_i\equiv1\pmod2$, fix a primitive $2^{a_2+1}$th root $\tau_i$. Otherwise take $\tau_i=1$. Then
$\tau_i^{Ff_i}=(-1)^{e_ib_i},\;
 \frac{\sigma(\tau_i)}{\tau_i}
       =(-1)^{\mathsf R e_ib_i k_\sigma}.$
For the coefficient statement, if $a_2<v_2(\ell-1)$ then $\ell\equiv1\pmod{2^{a_2+1}}$ and $\mathsf R=0$. If the valuations are equal, then $\ell\equiv1+2^{a_2}\pmod{2^{a_2+1}}$ and $\mathsf R=1$. Over packets, the quadratic contribution is $(-1)^{\mathsf Rk_aX_b}$. For $C_i$, Shintani, torus, Gram operators remain actual. $\tau_i$ alone does not establish normalization.

(ii) Thus $C_\delta\Phi^m\Gamma^\gamma\Sigma_\sigma$ is the normal order, with exponents
$G_2(a,\allowbreak{}b)=(\mathsf Sk_a+\mathsf P\gamma_a)K_b
       +B\mathsf Lk_a\gamma_b+Et_a\gamma_b,\allowbreak{} 
 H_2(a,\allowbreak{}b)=\mathsf Rk_aX_b.$
The term $Et_a\gamma_b$ is the reversal-permutation contribution. Full $D_i$ blocks have determinant $(-1)^{D_i/2}$, whereas local reversal over even $f_i$ adds none. Gram corrections for $\gamma_H$ remain matrices.

Now let $k_{4,a}\in\mathbb Z/4\mathbb Z$ be the $\ell$-power exponent on $\mu_{\ell^4-1}$. Thus define
\refstepcounter{equation}\label{eq:A-even-explicit-cochain}$c(a)=(-1)^{\mathsf P\gamma_aK_a}
         i^{B\gamma_a}
         (-1)^{B\mathsf L\binom{k_{4,a}}2}.$
The resulting sign identity is
$(-1)^{G_2(a,b)+H_2(a,b)}
   =\frac{c(a)\sigma_a(c(b))}{c(ab)}.$
Indeed, substituting $\mathsf S=\mathsf R+\mathsf P\mathsf L$, $X_b=K_b+EFt_b$ and \eqref{eq:A-even-torus-identity} reduces the exponent to
$\mathsf P(\gamma_aK_b+K_a\gamma_b)+B\gamma_a\gamma_b
   +B\mathsf Lk_a\gamma_b+B\mathsf Lk_ak_b 
 +E(\mathsf L+F\mathsf R)k_at_b.$
The last term vanishes by \eqref{eq:A-even-arithmetic-cancellation}. Write $\partial c(a,b)=c(a)\sigma_a(c(b))/c(ab)$. The three factors of \eqref{eq:A-even-explicit-cochain} then contribute
$\partial((-1)^{\mathsf P\gamma K})=(-1)^{\mathsf P(\gamma_aK_b+K_a\gamma_b)},\allowbreak{} 
 \partial(i^{B\gamma})=(-1)^{B\gamma_a\gamma_b+B\mathsf Lk_a\gamma_b},\allowbreak{} 
 \partial((-1)^{B\mathsf L\binom{k_4}{2}})=(-1)^{B\mathsf Lk_ak_b}.$
Here $\sigma(i)=(-1)^{\mathsf Lk_\sigma}i$, and $\binom{x+y}2=\binom x2+\binom y2+xy$ modulo two. Thus identity holds for $c$.

For a pure determinant self-twist, $\gamma=k_4=0$ and $c=1$. For the actual $q$-return $z=U^F$, use $m_z=F$ and $j_i(z)=1$. Then $Q_z=B$ and $K_z=BF+FB=0$, whence $c(z)=1$ and $c(az)=c(a)$. Thus $c$ preserves fiber numbering and the actual $q$-return. This gives GG comparison for $c$. The full source operators $W_j$ in \eqref{eq:A-nonsplit-actual-source-operator} pass through the geometric pair $(\chi,\psi)$ in \eqref{eq:A-final-geometric-correspondence}, retaining determinant-fiber numbering and $q$-return.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-mixed-source-models}
Now let $X=\mathrm{GL}_n(q)$ and $G=\mathrm{SL}_n(q)$ with $n\ge3$, let $\ell\ne p$ be odd, and put $e=\operatorname{ord}_\ell(q)>1$. Let $s$ be an $\ell'$-semisimple parameter with Jordan data $m_i=r_i+e_iw_i$ and $0\le w_i<\ell$, and let $D$ be the defect group. For $s$, use Shintani extensions and actual $N_X(D)$ coset models. Field returns for $s$ and graph transports follow lemmas. For $a=(\alpha,\sigma)$ on paired labels, representations $P,Q$ have comparison functions $\mu_a,\mu'_a$ satisfying $\mu'_a=\mu_a|_{\mathrm{local}}$. Central and centralizer scalars agree on $V$, the common multiplicity space for $s$, with matching source/color data.
\end{lemma}
\begin{proof}
Now $s$ is an arbitrary $\ell'$-semisimple element, with Jordan data $m_i=r_i+e_iw_i$ and $0\leq w_i<\ell$. Use global Green/Jordan $s$ labels and local $s$ labels. Keep runners $j_i$ via \eqref{eq:A-nonsplit-runner-identification}, using signed Shintani extension. Thus $s$ has unrestricted total weight. Global $P$ uses GG, HC, Hecke/Specht models. $Q$ uses local GG models. Thus $P,Q$ use function, tensor, induced spaces. For $s$, the multiplicity-one Whittaker operator uses $\beta_s$ by \cite[Lemma 1.3]{SilbergerZinkShintani}.

For $N_X(D)_{\varphi_0}$, use actual cosets of $N_X(D)$ for Clifford/Fong--Reynolds induction. If $\varphi_0$ is moved by the $\ell$-part of a $q$-phase, retain rational permutation matrices. Only $e_i$ stable colors use $\mu_{e_i}$, where $e_i\mid\ell-1$. Moreover both sides use inactive core $\kappa_i$ as tensor factor. Field lifts retain $Q_j$ and actual norms. Graph corrections use $s$ trace tower.

If $q$ is even, additive characters have values $\{1,-1\}$ and are coefficient-fixed. For $s$, the trace-orthonormal model of \cite[Lemma 3.9]{GMdraft} uses $M$, its actual field/graph/inner matrices. $\sigma$ sees both Shintani determinant signs equal $1$. If $e$ is even, all deleted active dimensions $D_iw_i$ are even. Thus $D_iw_i$ global/core crossings share parity. If $e$ is odd, $\mathcal H_\ell$ fixes $\sqrt q$. These facts give comparison in characteristic $2$.

For odd $q$ and odd $e$, use \eqref{eq:A-odd-period-degree-identity}, norms, graph \eqref{eq:A-odd-zero-graph-sign}. HC averages for $s$ add no coefficient sign because $\mathcal H_\ell$ fixes $\sqrt q$. The restoring determinant signs use $d_im_i=d_ir_i+D_iw_i$ and $D_i\equiv d_i\pmod2$. If a restoring line is $-1$ on $-1$, its affected odd-$d_i$ labels have even cycles. Thus $s$ has weighted global/core/active signs $\pm1$ whose product is $1$, by \cite[Proposition 3.14]{GMdraft}. The source permutation uses $D_i$-dimensional active block.

For odd $q$ and even $e$, use cochain \eqref{eq:A-even-explicit-cochain} for transports by $c(a)^{-1}$. All active $D_i$ are even, so HC adds no $\sqrt q$ comparison. For $\nu_i$ in zero color and its core $\kappa_i$, the exponent $d_i(K(\nu_i)-K(\kappa_i))$ is even. Either $d_i$ is even, or $e_i$ is even with removed even hooks. $D_i$ nonzero ranks are even. By \cite[Lemma 3.19]{GMdraft}, $D_i$ gives these parity facts.

Thus let $\mathcal J$ be the full mixed stabilizer. For $\mathcal J$, internal and braid relations hold on $P,Q$ function and induced spaces. For $P,Q$, exchange coefficients use comparisons on stabilizers. $a=(\alpha,\sigma)$ gives comparisons
$P^a=\mu_a S_a^{-1}PS_a,\;
 Q^a=\mu'_a T_a^{-1}QT_a,
 \; \mu'_a=\mu_a|_{\mathrm{local}}.$
Equality for $\mu_a,\mu'_a$ uses cross terms. Tensor cycles for $P,Q$ combine by \eqref{eq:A-source-tensor-cycle-trace}. The central value is $\prod_i\lambda_i(t)^{m_i}$ on $tI$, since the active $\ell$-colors are trivial on $\mathbb F_q^\times$. Centralizer scalars agree on multiplicity space $V$.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-transpose-duality}
Now let $X=\mathrm{GL}_n(q)$, let $\mathcal O$ be the coefficient ring, and let $D$ be a defect group. On $\mathcal OX$ let $*$ be the $\mathcal O$-linear anti-automorphism $g\mapsto g^{-1}$, let $\gamma(g)=g^{-T}$, and put $\mathfrak d=\gamma\circ *$. Then
\begin{itemize}
\item[(i)] $\mathfrak d(g)=g^T$, and $\mathfrak d$ fixes ordinary characters and blocks of $X$. At $D$, the inner-adjusted trace graph stabilizes $D$ and the duality commutes with $\operatorname{Br}_D$. Thus $D$ satisfies Brauer-pair compatibility in $X$ and Harris--Kn\"orr compatibility.
\item[(ii)] Let $\Phi$ be a field automorphism commuting with $\gamma$, extended by $\gamma(\Phi)=\Phi$. Then $\mathfrak d(\Phi)=\Phi^{-1}$. If a field-stable $\chi$ has its Shintani extension $\widetilde\chi$ with $\widetilde\chi(\Phi)\in\mathbb Z_{>0}$, then $\widetilde\chi^\gamma=\overline{\widetilde\chi}$ and $\widetilde\chi^{\mathfrak d}=\widetilde\chi$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For semisimple colors $s$, duality does not require reality. On $\mathcal OX$, let $*$ be the $\mathcal O$-linear anti-automorphism $g\mapsto g^{-1}$, and let $\gamma(g)=g^{-T}$. Then $\mathfrak d=\gamma\circ *$ satisfies $\mathfrak d(g)=g^T$ and is an involutory $\mathcal O$-linear anti-automorphism. On the center, $\mathfrak d$ is an algebra automorphism. Every $g\in X$ is conjugate to its transpose, so $\chi^\gamma=\overline\chi$ for every $\chi\in\Irr(X)$. Hence $\mathfrak d$ fixes ordinary characters and blocks of $X$. Complex conjugation need not preserve the $\ell$-adic place.

At defect group $D$, use a trace-graph transform of $\gamma$, so that $\gamma(D)=D$. The same duality acts on $N_X(D)$ and satisfies $\Br_D(\mathfrak d(z))=\mathfrak d(\Br_D(z))$. Indeed, $g\mapsto\gamma(g)^{-1}$ preserves centralizers and fixed points for $D$. Thus $D$ Brauer pairs and $X$ covering obey $\operatorname{Br}_D$ compatibility. Harris--Kn\"orr correspondence respects $D$.

(ii) Let $\Phi$ be a field automorphism commuting with $\gamma$, and extend $\gamma$ by $\gamma(\Phi)=\Phi$. Then $\mathfrak d(\Phi)=\Phi^{-1}$, so $\mathfrak d$ inverts quotient characters. For stable $\chi$, take its Shintani extension $\widetilde\chi$ with $\widetilde\chi(\Phi)\in\mathbb Z_{>0}$. Both $\widetilde\chi^\gamma$ and $\overline{\widetilde\chi}$ extend $\overline\chi$ and have identical values on $\Phi$. Thus the quotient is trivial, giving $\widetilde\chi^\gamma=\overline{\widetilde\chi}$ and $\widetilde\chi^{\mathfrak d}=\widetilde\chi$. For a nonstable character $\chi$, use this normalization in inertia group $I$ and induce. Comparison with mixed pair $(\chi,\psi)$ remains in block construction.
\end{proof}

\begin{proposition}\label{prop:linear-nonsplit-source-operators}
For $e=\operatorname{ord}_\ell(q)>1$, let a semisimple orbit of degree $d$ have positive weight $w$. In the fields below, let $A_j$ be the coefficientwise maps and $U_j$ the actual power maps. Then $U_j=Q_jA_j$. Thus $Q_j$ satisfies the cocycle identity \eqref{eq:A-double-Frobenius}. For $U_j$, graph and determinant data with $Q_jA_j$ returns give the common $U_j$ transport \eqref{eq:A-nonsplit-actual-source-operator}. For odd or even $e$, the mixed central relation uses \eqref{eq:A-geometric-relative-normalization} on $(\chi,\psi)$.
\end{proposition}

\begin{proof}
For $B$, take a positive-weight orbit of $s$. Retain its fields and basis, with $U_j=Q_jA_j$ and actual returns by Lemma~\ref{lem:linear-nonsplit-field-operators}. Thus $U_j$ has the strict cocycle. The phase $z_i$ and runner transport follow Lemma~\ref{lem:linear-nonsplit-shintani-runners}. For $U_j$, Lemma~\ref{lem:linear-nonsplit-determinant-graph} supplies $\det U_F$ and trace-graph identities. Lemma~\ref{lem:linear-nonsplit-source-transports} gives $D$ source operators and norm returns. For $Q\le D$, Lemma~\ref{lem:linear-geometric-coefficient-naturality} supplies coefficient transport for $Q$ on the raw global and local $D$ squares. The relative normalization $\sigma(h_a)/h_{a,\sigma}$ and its block-square transport for $D$ follow from Lemma~\ref{lem:linear-geometric-relative-mixed}.

For odd $e$, Lemma~\ref{lem:linear-nonsplit-odd-generator} gives the $e$ generator comparison, including graph normalization at $0$. For even $e$, use $e$ orbit/sign notation in Lemma~\ref{lem:linear-nonsplit-even-sign-table}. Its $e$-table gives relative generator exponents for $e$. By Lemma~\ref{lem:linear-nonsplit-even-torus}, its $D$ parities and torus identities follow. For $e$, Lemma~\ref{lem:linear-nonsplit-even-cochain} gives the $D$ root normalization and cochain. For $D$, Lemma~\ref{lem:linear-nonsplit-mixed-source-models} gives the mixed comparison for $D$ on fixed global and local $D$ models.

Finally $\det C_X(D)=\mathbb F_q^\times$ gives the same cyclic quotient on $X/G$ and $N_X(D)/N_G(D)$. By \cite[Lemma 3.4 and Proposition 3.5]{GMdraft}, the Hom construction pairs $G$ restriction constituents with local counterparts in $N_G(D)$. For $G$, it admits any self-twist order $m$. Actual coefficient action on eigenspace roots $\zeta$ remains. The field return on $F$ is $F\mapsto\rho(v)F\tau(v)^{-1}$, retaining the matrix $v$. Thus for $n\geq3$, odd $\ell$ and $e>1$, the mixed central relation holds. For $\Omega_B$ in \eqref{eq:A-final-geometric-correspondence}, ordinary identities hold for intermediate $B$ blocks. Its Brauer normalization for $\Omega_B$ retains the exact mixed comparison \eqref{eq:A-geometric-exact-field-comparison} for $\Omega_B$. The comparison uses transpose-duality for $X$ and local Brauer compatibility for $D$ from Lemma~\ref{lem:linear-nonsplit-transpose-duality}.
\end{proof}

\begin{lemma}\label{lem:A-duality-cover-torsor}
Now let $N\lhd Y$ with $Y/N$ cyclic of order prime to $\ell$, and let $b$ be a $Y$-stable block of $N$. Assume $\Irr(Y/N)$ acts freely and transitively on $b$ covers. Moreover suppose involutory duality $\mathfrak d$ preserves $b$ and satisfies $\mathfrak d(\lambda B)=\lambda^{-1}\mathfrak d(B)$. If $|Y/N|$ is odd, exactly one cover is $\mathfrak d$-fixed. In general any two $\mathfrak d$-fixed covers differ by a line $\lambda$ of order at most two.
\end{lemma}
\begin{proof}
Fix $B_0$ and write $\mathfrak d(B_0)=\alpha B_0$. For a covering block $\mu B_0$, the duality formula gives $\mathfrak d(\mu B_0)=\mu^{-1}\alpha B_0$. By freeness $\mu^2=\alpha$ exactly characterizes fixed covers. If $|Y/N|$ is odd, squaring is bijective on $\Irr(Y/N)$, giving one fixed block. If $B_1,B_2$ are both fixed and $B_2=\lambda B_1$, freeness gives $\lambda=\lambda^{-1}$.
For even $|Y/N|$, this compares existing fixed covers. Since $\mathfrak d$ is $\mathcal O$-linear, it applies to nonreal $b$ colors and commutes with coefficient change.
\end{proof}
\begin{lemma}\label{lem:linear-nonsplit-local-degree-lifting}
$\mathbf L$ is the connected-centralizer Levi. Arrange $V_{i,0},\ldots,V_{i,d_i-1}$ as ordered Frobenius-orbit spaces in
$\mathbf P=\mathbf L\mathbf U$. For each $\ell$-subgroup
$Q\leq\mathbf L^F$, put
$h_{i,t}(Q)=\dim\operatorname{Hom}_Q(V_{i,0},V_{i,t})$. Let
$\mathcal C$ be single-block, degree-normalized, with
$\mathcal M=H^0(\mathcal C)$. Then the following hold for $\mathcal C$.
\begin{itemize}
\item[(i)] Global and local dimensions for $\mathbf L$ are \eqref{eq:A-Levi-global-degree} and \eqref{eq:A-Levi-all-local-degrees}. Thus $Q$ dimensions survive ordinary transport.
\item[(ii)] Top $\mathcal M$ intertwiners and compositions lift by \eqref{eq:A-top-endomorphism-lift}. Its $D$-local model for $\mathcal M$ carries homotopy relations and naturality for $D$, with strictification on cyclic $\ell'$-Dade layers.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Write $\mathbf L$ as product on orbit spaces $V_{i,0},\ldots,V_{i,d_i-1}$, each of dimension $m_i$. Thus its finite points are $\prod_i\mathrm{GL}_{m_i}(q^{d_i})$. Arrange orbits in order and take $\mathbf P=\mathbf L\mathbf U$. Although $\mathbf P$ need not be $F$-stable, $F$ preserves orbit order. For $i$, its block permutation is a $d_i$-cycle, so
\refstepcounter{equation}\label{eq:A-Levi-global-degree}$\dim Y_{\mathbf U}^{\mathbf X}
 =\dim\mathbf U-\dim(\mathbf U\cap F(\mathbf U))
 =\sum_i(d_i-1)m_i^2.$
The spaces belong to algebraic $\mathbf L$. Active centralizers are $\mathrm{GL}_{u_i}(q^{f_i})$.

For any $\ell$-subgroup $Q\leq\mathbf L^F$, put $h_{i,t}(Q)=\dim\Hom_Q(V_{i,0},V_{i,t})$ for $0\leq t<d_i$. Since $\ell\ne p$, these $Q$-representations are semisimple. The $q$-coefficient twists give
$\dim\Hom_Q(V_{i,a},V_{i,b})=h_{i,b-a}(Q),\;
 h_{i,t}(Q)=h_{i,-t}(Q),$
with indices modulo $d_i$. First use Frobenius equivalence for $Q$. Moreover it uses inner products for $Q$. Count changing block roots in orbit $i$. Their dimensions in the $Q$-centralizer are Hom dimensions. Thus
\refstepcounter{equation}\label{eq:A-Levi-all-local-degrees}$d_Q(\mathbf U)=
 \dim Y_{C_{\mathbf U}(Q)}^{C_{\mathbf X}(Q)}
 =\sum_i\sum_{t=1}^{d_i-1}h_{i,t}(Q).$
Cross-orbit root spaces lie in $\mathbf U$ and $F(\mathbf U)$, so they cancel. For $Q=1$, this recovers \eqref{eq:A-Levi-global-degree}. The subgroup $Q$ need not be cyclic.

For $Q$, field, graph, Levi-normalizer transports permute $i$-orbit types. For $Q$, transport shifts orbit starts or twists $Q$ representations by common coefficient twist $\sigma$. Contragradients reverse. Thus inner maps give $Q$-module isomorphisms. Each operation preserves \eqref{eq:A-Levi-all-local-degrees}, using $h_{i,t}=h_{i,-t}$ for graph transport. Thus degrees for $Q$ agree under transport. Thus \cite[Corollary 3.4]{RuhstorferJordan} applies for $Q$. Choose actual representatives of $s$ and $\mathbf L$ together when applying it.

(ii) Over $k$, take
$\mathcal C=G\Gamma_c(Y_{\mathbf U}^{\mathbf X},k)b_{\mathbf L}
                  [\dim Y_{\mathbf U}^{\mathbf X}],\;
 \mathcal M=H^0(\mathcal C).$
By \cite[Theorem 2.28]{RuhstorferJordan}, $\mathcal C$ is splendid Rickard and $\mathcal M=H^0(\mathcal C)$ is Morita. For $Q$, Brauer cohomology has one degree. By \eqref{eq:A-Levi-global-degree}--\eqref{eq:A-Levi-all-local-degrees}, $\mathcal C$ transports are homotopy-stable. All $s$ target cuts apply on moves. Thus $\mathcal C$ and its Rickard inverse $\mathcal C^{-1}$ with top Morita equivalence identify
\refstepcounter{equation}\label{eq:A-top-endomorphism-lift}$\operatorname{End}_{\mathrm{Hob}}(\mathcal C)
 \simeq Z(k\mathbf L^F b_{\mathbf L})
 \simeq\operatorname{End}_{\mathrm{bimod}}(\mathcal M).$
Both arise from right $Z(k\mathbf L^Fb_{\mathbf L})$ action. Thus top intertwiners lift to $\mathcal C$. Take a homotopy isomorphism $f$ and correct its top on $\mathcal M$ by unit $z\in Z(k\mathbf L^Fb_{\mathbf L})^\times$. Injectivity in \eqref{eq:A-top-endomorphism-lift} lifts compositions. Thus $\mathcal C$ retains top operators and ordinary factors.

$\Delta D$-Brauer construction and normalizer induction give $\mathcal M_N^{\mathrm{Br}}$ via unique nonzero cohomology. On $D$, ordinary homotopy relations and $\sigma$ naturality hold. However on $\mathcal C$, coherent and strict actions differ. For $\ell'$-Dade cyclic layer $H$, average on induced complex $\mathcal I$ and split idempotents to strictify $H$ action. This does not treat field $\ell$-part or supply $H$ with integral ordinary extensions.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-dade-torsors}
For $B$, let $Y$ stabilize $B$ under field/graph actions, with centralizer $C_X(D)=D\times C_0$, $\theta=1_D\otimes\varphi_0$, source inertia
$E_\theta$ and signed Shintani extension $\beta$ as below. Then $\beta$ satisfies (1) and (2).
\begin{itemize}
\item[(i)] The source extension $\beta$ is invariant under source centralizer $C_Y^\theta$. The Dade group for $\theta$ is given by \eqref{eq:A-exact-Dade-group} and \eqref{eq:A-Dade-quotient-order}.
\item[(ii)] For each $X\leq V\leq Y[B]$, global covers of $B$ and local covers of $C$ have free twist actions in \eqref{eq:A-Dade-free-covering-blocks}.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Keep $B,D,N$ fixed, and let $Y$ contain $X$ and stabilize $B$ under ordinary field/graph actions. Then $Y/X$ lies in the field group of $X$ times its graph group for $X$, whereas the determinant auxiliary group of $X$ is separate. Thus write
\[
 C_X(D)=D\times C_0,\;
 \theta=1_D\otimes\varphi_0,\;
 E_\theta=N_\theta,\;
 E_\theta/C_X(D)=W=\prod_i(C_{e_i}\wr\mathfrak S_{w_i}).
\]
Here $\varphi_0$ is the specified defect-zero source, $W$ is an $\ell'$-group faithful on $D$, and the signed Shintani extension $\beta$ extends $\theta$ to $E_\theta$ and kills $D$. Put $C_Y^\theta=C_Y(D)_\theta$. Membership requires stability of the actual $\theta$, in addition to centralizing $D$.

For $c\in C_Y^\theta$, the extensions satisfy $\beta^c=\beta\epsilon_c$ for some $\epsilon_c\in\operatorname{Lin}(W)$. In the normal basis, entries of $Q_j$ and the Gram matrix belong to $\mathbb F_{q^{k_i}}$. Hence field and trace graph preserve $z_i=A_{Fk_i}$. Choose one compensating phase for identical $D$ coordinates. Thus their $D$ transpositions persist. A pointwise centralizer of $D$ cannot swap independent $D$ coordinates. The standard representatives differ from $c$ inside $C_X(D)$. Moreover inactive-core corrections for $D$ lie in the core subgroup of $C_X(D)$.

At $z_i$, $\beta$ takes positive Shintani degree $d_{\rm Sh}$ times fixed phase sign $s_i$ and the other coordinate degrees. For $w$ on identical coordinates, $\beta(w)$ has nonzero tensor-permutation trace $t_w$ with fixed permutation sign $s_w$. Evaluating $\beta^c=\beta\epsilon_c$ on these elements gives $\epsilon_c=1$ on generators of $W^{\mathrm{ab}}$, and
\refstepcounter{equation}\label{eq:A-beta-Dade-invariance}$\beta^c=\beta\;(c\in C_Y^\theta).$
Here coefficient Galois maps remain outside $Y$.

For each $c\in C_Y^\theta$, the cyclic extension of $\beta$ to $E_\theta\langle c\rangle$ restricts to an $E_\theta$-invariant extension of $\theta$ on $C_X(D)\langle c\rangle$. Thus the extension commutator pairing of $\theta$ in \cite[Theorem 3.13]{MuraiNormalBlocks} is trivial. Its converse gives $Y[B]=XC_Y^\theta$.\label{eq:A-exact-Dade-group} Here the canonical character is $\theta$ and the local inertia group is $E_\theta$. Thus \eqref{eq:A-exact-Dade-group} identifies the Dade group for $\theta$.

For $D$, let $K$ be the kernel on $D$, excluding field $\ell$-part, and put $K_Y=K\cap(Y/X)$. Then $K_Y$ is cyclic of $\ell'$-order. For $\phi^h\gamma^\varepsilon\in K_Y$, choose a compensating $j_i$ on each active coordinate modulo $f_i$ satisfying
\refstepcounter{equation}\label{eq:A-Dade-defect-congruence}$p^h(-1)^\varepsilon q^{j_i}\equiv1\pmod{\ell^{a_i}},
 \; a_i=v_\ell(q^e-1)+v_\ell(d_i).$
If $M_i$ is the $\ell'$-order of $\lambda_i$, equivalently of $\eta_i$, source stability requires
\refstepcounter{equation}\label{eq:A-Dade-source-congruence}$p^h(-1)^\varepsilon q^{j_i}
       \in\langle q^{f_i}\rangle
       \;\text{in }(\mathbb Z/M_i\mathbb Z)^\times.$
This is the $q^{f_i}$-orbit condition for cuspidal parameter of $\mathrm{GL}_{u_i}(q^{f_i})$. Changing $j_i$ by $f_i$ preserves the condition on $i$. Impose \eqref{eq:A-Dade-source-congruence} whenever $w_i>0$. Also stabilize the Green/core label $\lambda_{\mathrm{core}}$ of inactive coordinates.

For a generator $t$ of $K_Y$, let $r_i$ be the order of
$p^{h_t}(-1)^{\varepsilon_t}q^{j_i(t)}
       \langle q^{f_i}\rangle
 \;\text{in }(\mathbb Z/M_i\mathbb Z)^\times/
                              \langle q^{f_i}\rangle,$
and let $r_{\mathrm{core}}$ be the $t$-orbit length of $\lambda_{\mathrm{core}}$. Thus
\refstepcounter{equation}\label{eq:A-Dade-quotient-order}$Y[B]/X=K_s=\langle t^r\rangle,\;
 r=\operatorname{lcm}(r_{\mathrm{core}},r_1,\ldots,r_m).$
All orders divide $|K_Y|$. Thus $K_s$ retains source-parameter stability and the $D$-action condition.

(ii) Put $J=Y[B]$ and take $X\leq V\leq J$. Let $A_V=V/X$, a cyclic $\ell'$-group, and choose $c\in C_Y^\theta$ representing its generator in $A_V$. Thus the local group is $N_V(D)=N\langle c\rangle$. By \eqref{eq:A-beta-Dade-invariance}, choose an ordinary extension $\beta_c$ to $E_c=E_\theta\langle c\rangle$. Splitting the defect-zero $C_0$ matrix factor using $\beta_c$ gives the source algebra $\operatorname{Mat}_{\varphi_0(1)}(\mathcal O[E_c/C_0])$. Thus $\beta_c$ removes the crossed commutator factor for $E_c$.

The quotient $E_c/C_0$ has normal abelian Sylow $\ell$-subgroup $D$, and its $\ell'$-quotient contains the faithful normal group $W$. Since $c$ centralizes $D$, the action kernel $T_V$ and $W$ are normal and intersect trivially, giving $W\times T_V$, with $T_V\simeq A_V$. A Schur--Zassenhaus complement therefore gives $E_c/C_0\simeq(D\rtimes W)\times T_V$. The factor $D\rtimes W$ has one block, and $T_V$ is a cyclic $\ell'$-group. Thus there are $|A_V|$ covering blocks, regularly permuted by $\Irr(A_V)$. Fong--Reynolds induction preserves this for $N_V(D)$ above its specified block $C$. By Harris--Kn\"orr, correspondence respects $\Irr(A_V)$ twisting and gives
\refstepcounter{equation}\label{eq:A-Dade-free-covering-blocks}$|\operatorname{Bl}(N_V(D)\mid C)|
 =|\operatorname{Bl}(V\mid B)|=|A_V|,$
with free twists on both $V$ and its local side. Thus $V$ satisfies Lemma~\ref{lem:A-duality-cover-torsor}. This agrees with \cite[Proposition 3.9]{MuraiNormalBlocks} and $V=V[B]$.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-dade-correction}
In the setting of Lemma~\ref{lem:linear-nonsplit-dade-torsors}, put $J=Y[B]$ and fix the selected mixed pair $P,Q$.
\begin{itemize}
\item[(i)] The local extension differs from $Q$ by a line $\lambda\in\operatorname{Lin}(J/X)$, uniquely fixed by highest-layer $J$ blocks, invariant under mixed stabilizer actors $a$.
\item[(ii)] For finite coefficient action below, the $\lambda$ criterion is \eqref{eq:A-invariant-extension-criterion}.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Take $P,Q$ above $\rho\in\Irr_0(B)$ and $\tau\in\Irr_0(C)$. The cyclic quotient $J/X$ permits a genuine extension of $\rho$. Normalize $P$ and $Q$ on $J,N_J(D)$ by the same scalar cochain $u$. The common factors change identically under $u$ on both sides, as do $P,Q$ mixed comparisons. Thus $P,Q$ remain the same pair. Extend $u$ to the ordinary common quotient of $J$ if necessary.

By \cite[Theorem C(b)(2)]{KoshitaniSpathInduced}, extend this particular $\tau$ to $\eta$ on $N_J(D)$ in specified-bottom-character form, satisfying $\operatorname{bl}(\eta|_{N_V(D)})^V=\operatorname{bl}(P|_V)$ for $X\leq V\leq J$. Its Sylow condition holds on the $\ell'$-quotient. Thus Gallagher gives one line $\lambda\in\operatorname{Lin}(J/X)$ with $\eta=(Q|_{N_J(D)})\lambda$. Freeness in \eqref{eq:A-Dade-free-covering-blocks} determines $\lambda$ from the highest-layer blocks of $J$, and its restrictions apply to layers $V$.

For a mixed stabilizer element $a$, comparison functions give the same line $\mu_a$ on both sides. The characters $\eta^a$ and $\mu_a\eta$ share the actual global block of $P$ and differ by $\lambda^a/\lambda$. Freeness therefore forces $\lambda^a=\lambda$. Thus $\lambda$ is mixed-invariant on $J$. The criterion for $\lambda$ is \eqref{eq:A-invariant-extension-criterion}. By geometry, correction for $P,Q$ across the full quotient uses $P,Q$ ordinary models and Brauer residues in \eqref{eq:A-final-geometric-correspondence}.

(ii) $A$ denotes the ordinary quotient's $\ell'$-part and $T=J/X\leq A$. Suppose the finite coefficient image on $\mu_{\exp A}$ is generated by the $\ell^d$-power map, and put $M=\ell^d-1$. A $\mu_M$-valued extension exists exactly when
\refstepcounter{equation}\label{eq:A-invariant-extension-criterion}$\lambda|_{T\cap A^M}=1,\; A^M=\{x^M\mid x\in A\}.$
Necessity follows because such characters kill $A^M$. Conversely, if \eqref{eq:A-invariant-extension-criterion} holds, descend $\lambda$ to the image of $T$ in $A/A^M$ and extend there. Then $A/A^M$ has exponent dividing $M$. If $A=\langle a\rangle$ has order $t$, $T=\langle a^r\rangle$ and $g=(t,M)$, the criterion is $\lambda(a^r)^{g/(r,g)}=1$. Thus invariance on $T$ is distinct from extendibility on $A$. The geometric model corrects $A$, without deriving \eqref{eq:A-invariant-extension-criterion} from local invariance of $\lambda$ alone.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-general-linear-geometric-pair}
Now for $e>1$, use Lemmas~\ref{lem:linear-nonsplit-dade-torsors} and~\ref{lem:linear-nonsplit-local-degree-lifting} with $w_i<\ell$ for every Jordan factor $i$.
\begin{itemize}
\item[(i)] Then the geometric correspondence $\Omega_B$ in \eqref{eq:A-final-geometric-correspondence} is the indicated bijection on $\Irr_0(B),\Irr_0(C)$. Moreover it has common ordinary factor $\alpha$ and actual field/graph transports for $B$.
\item[(ii)] Moreover the same corrected pair $P_X,P_N$ has common mixed comparisons for $P_X,P_N$ and centralizer scalars. Further for intermediate $V$, its block relations retain every coefficient $c$ of the inverse factor.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $B$, use $\Omega_B=R_N\circ\Omega_{\mathbf L}\circ R_X^{-1}$.\label{eq:A-final-geometric-correspondence} By construction, $R_X$ is the actual top $B$ Jordan Morita correspondence. Its $R_N$ counterpart follows by $D$ Brauer localization and normalizer induction. For $\mathbf L$, the map $\Omega_{\mathbf L}$ tensors general-linear unipotent systems on $\mathbf L$, preserving the same pairs. For $e_i=1$, use the one-period $\mathrm{GL}$ system at $e_i$. The geometric degree sign of $\Omega_B$ uses graded tensor permutation on $\mathbf L$. By \eqref{eq:A-nonsplit-runner-identification}, runners for $\Omega_B$ are transported. The common defect $D$ and height preservation give $\Irr_0(B)\leftrightarrow\Irr_0(C)$. Use $\mathbf L$ cuspidal, signed Shintani, GG data for $\Omega_B$ source phases and actual returns.

For $R_X$, use ordinary top Morita extensions for $R_X$ from \cite[Proposition 5.7 and Theorems 5.8 and 5.11]{RuhstorferJordan}. Equip $R_X$ with Digne's field structure on $R_X$ by restriction of scalars on $R_X$. The graph has $\ell'$-order. For $\mathbf L$, source data retain actual lifts in $N_{\mathbf G}(\mathbf L)$ and inner returns for $\mathbf L$. Take the common source pair $\mathcal S$. Tensor genuine ordinary Morita actions with $\mathcal S$ to obtain $P_X,P_N$ with the same ordinary source factor $\alpha$.

Let $A$ be the common ordinary quotient and $A_f$ its field subgroup, so $|A/A_f|\leq2$. Digne's cyclic field structure on $A_f$ uses restriction-of-scalars permutation on $A_f$ and projection. Moreover on $A_f$, it uses raw parabolic comparison on $\mathbf L$, tensor product and induction. These $A_f$ operations have constant coefficients. Thus $A_f$ operations commute with series change and $D$-Brauer localization. By extension, the $A$ graph intertwiner also intertwines the $A_f$ field action. Thus each mixed actor $a$ in the stabilizer has integral comparisons $\mu_{X,a}|_{A_f}=\mu_{N,a}|_{A_f}$.\label{eq:A-geometric-exact-field-comparison} This includes the field $\ell$-part and uses integral structure for $A_f$ rather than reducing roots of $\ell$-power order.

Now on $D$, compare integral local Morita reduction with $\mathcal M_N^{\mathrm{Br}}$ from \eqref{eq:A-top-endomorphism-lift}. By actual fixed-point geometry, $D$ models agree over coefficient family $\mathcal F$. Their genuine actions differ by a $1$-cocycle $e_a$ of center units. Let $Z$ be local source center with residue $k$. Ordinary transport fixes $k$, so the residue of $e_a$ is a scalar character $\epsilon\in\operatorname{Hom}(A,k^\times)$. Since $A$ is finite and $k^\times$ has no nontrivial $\ell$-torsion, $\epsilon$ kills the $\ell$-part. Take the Teichm\"uller lift $\widehat\epsilon$, an ordinary character valued in $\ell'$-roots. Correct the local action with $\widehat\epsilon$ so its center residue agrees with $\mathcal M_N^{\mathrm{Br}}$. This correction on $A$ preserves ordinary relations for $A$.

For centralizer or action-kernel actors $g$, both models use one internal matrix $M_g$. Thus $\epsilon(g)=1$. It preserves common center scalars on $A$ and actual returns. For $A_f$, both models use Digne's construction, giving $\sigma(\epsilon(f))=\epsilon_\sigma(f)$ for $f\in A_f$ with the appropriate target family for $f$. Moreover ordinary graph conjugation on $A_f$ gives the same identity for $f$ under graph transport. The lift preserves $A_f$ identities, so the correction preserves \eqref{eq:A-geometric-exact-field-comparison}. No $A$ correction is assumed coefficient-fixed.

(ii) For $J/X$, the cyclic $\ell'$-Dade quotient, strictify its $J/X$ homotopy action by averaging on induced $\mathcal I$. After residue correction for $J/X$, local actions differ by cocycle in $1+\operatorname{rad}Z(kb_{\mathbf L,D})$. This is a nilpotent $\ell$-group, and its $H^1$ vanishes on $\ell'$-groups. Thus center units align $J/X$ action. Its intermediate-block squares on $J/X$ are Brauer squares of equivariant complex $\mathcal C$. Tensoring inverse-factor-set coefficients of $\mathcal C$ commutes with $\Omega_B$, so each retains its $\Omega_B$ block identity.

Primitive block idempotents for $B$ are determined by reduction. Thus on $J/X$ the cyclic argument gives assertions on $J/X$ lattices. Strict integral Rickard actions on $A_f$ are unnecessary. Then for layers $V/X$, normalize the common factor using cochain $u$ on both sides. Restore numbering on $V/X$. Dade vanishing of class sums outside $J$ and the criterion of \cite[Section 14.3]{Feitdraft} extend the $P_X,P_N$ intermediate-group identities to the ordinary $P_X,P_N$ stabilizer.

For a mixed stabilizer actor $a$, equality of the ordinary factor $\alpha$ makes $r_a=\mu_{X,a}/\mu_{N,a}$ a genuine character of $A$. By \eqref{eq:A-geometric-exact-field-comparison}, the preceding normalization gives $r_a|_{A_f}=1$. Since $|A/A_f|\leq2$, it follows that $r_a^2=1$.\label{eq:A-geometric-ratio-order-two} The coefficient relations of $\mathcal C$ pass to the Brauer image. For $r_a$, local normalization aligns scalar residues on $D$. On selected block centers of $B$, the unital Brauer map $\operatorname{Br}_D$ preserves scalar residue of $r_a$, so $\overline{r_a}=1$. Because $\ell$ is odd, $1$ and $-1$ have different residues. Hence $r_a=1$.

Thus the geometric pair $P_X,P_N$ in \eqref{eq:A-final-geometric-correspondence} combines the ordinary factor for $B$ with $B$ mixed comparison. Moreover centralizer scalars for $B$ and $V$ intermediate-block identities remain. The $A$ correction uses two ordinary models for $P_X,P_N$ and their Brauer residues. No invariant $\lambda$ extension is inferred merely from $\lambda$-invariance on the Dade layer.

Thus $P_X,P_N$ give general-linear correspondence for semisimple $\ell'$-parameters, any $q$, odd $\ell$, $e>1$ and $w_i<\ell$ in every factor $i$. The source systems for $P_X,P_N$ come from Sections~\ref{sec:linear-all-weights}, \ref{sec:linear-principal} and~\ref{sec:linear-norm}. The $P_X,P_N$ systems use homotopy for $\mathcal C$ and Brauer normalization at $s$. For nonsplit $s$, determinant grading adds auxiliary direction to $P_X,P_N$. By \eqref{eq:A-aux-raw-Sylow-field}, Lemma~\ref{lem:A-auxiliary-descent} applies to $P_X,P_N$.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-determinant-sylow-comparison}
Retain source $\mathcal S$, actual returns $u_D^r$ and geometric models of \ref{lem:linear-nonsplit-general-linear-geometric-pair}, with groups $H_X,H_N$ as determinant auxiliaries and common corner $f$.
\begin{itemize}
\item[(i)] The determinant grading $D_\delta$ and source-restoring lifts $u_D$ give geometric transport, retaining actual returns $u_D^r$.
\item[(ii)] Moreover, the fixed-corner mixed lift $\sigma^+$ and actual field-module comparison at $P_\ell$ give \eqref{eq:A-aux-raw-Sylow-field}. Tensor-cycle comparison retains $\beta_{\mathrm{src}}$ and all return values $h$.
\end{itemize}
\end{lemma}
\begin{lemma}\label{lem:linear-nonsplit-determinant-geometry}
For nonsplit source $\mathcal S$ and geometric models $\mathcal G$ of \ref{lem:linear-nonsplit-general-linear-geometric-pair}, raw parabolic comparisons preserve $Y_{\mathbf U}$ components indexed by determinant $a$. Source-restoring maps yield Morita intertwiners $I$, invertible at top. Actual internal return $u_D^r$ is retained before projective normalization of $I$ by \eqref{eq:A-nonsplit-restoring-return}.
\end{lemma}
\begin{proof}
Let $\mathbf L$ be $F$-stable and let $\mathbf P=\mathbf L\mathbf U$ be a parabolic as above. For $Y_{\mathbf U}=\{g\mathbf U\mid g^{-1}F(g)\in\mathbf U F(\mathbf U)\}$, both radicals have determinant $1$, so $\det F(g)=\det g$. The value $\det g\in\mathbb F_q^\times$ depends only on $g\mathbf U$. Therefore $Y_{\mathbf U}$ has finite discrete coordinate $a$, and its constant-coefficient complex $\mathcal C$ splits over its components.

For $\delta\in\Irr(\mathbb F_q^\times)$, let $D_\delta$ act on the component with determinant $a$ by the unit $\delta(a)$. With point action $(x,l)\cdot g\mathbf U=xgl^{-1}\mathbf U$, the identity $\det(xgl^{-1})=\det x\,\det g\,(\det l)^{-1}$\label{eq:A-nonsplit-variety-det} fixes global/source $\delta$ twists with right-opposite sign. Hence $D_\delta$ is integral on the actual complex $\mathcal C$.

Closed immersions and affine projections use $g_1^{-1}g_2$ in a product of radicals, so $\det g_1=\det g_2$. The shift replaces $g_1$ by $F(g_1)$, with determinant $\det g_1$. Hence comparison preserves the grading by $a$. Coefficient change gives $\sigma(D_\delta)=D_{\delta^\sigma}$, field and graph maps act by $a\mapsto a^p$ and $a\mapsto a^{-1}$. Brauer/normalizer maps give $D_\delta$ on fixed points. Thus $D_\delta$ is the auxiliary transvection operator.

Suppose $\delta$ has order $r\mid q-1$ and corresponds to a scalar $z$ for which $zs$ is conjugate to $s$. On a family of $t\mid r$ distinct $q$-orbits choose representatives $\alpha,z\alpha,\ldots,z^{t-1}\alpha$, with common orbit length $d$ and multiplicity $m$. Since $z^t$ preserves the first orbit, there is $j$ modulo $d$ with $\alpha^{q^j}=z^t\alpha$. The automorphism $q^j$ of $\mathbb F_{q^d}$ has order exactly $r/t$. Indeed, its $(r/t)$th power fixes $\alpha$, and a smaller order contradicts $|z^t|$. Identify each natural summand with $\mathbb F_{q^d}^m$. Move the summand indexed by $a>0$ to $a-1$ by identity and the summand at $0$ to $t-1$ by coordinatewise $q^j$-Frobenius. The resulting actual map $u$ satisfies
$usu^{-1}=zs,\; u^t=\operatorname{Frob}_{q^j},
 \; u^r=1.$
Take the direct sum over all $z$-orbit families. For $t=1$, the nonsplit orbit retains action $\operatorname{Frob}_{q^j}$, while $t=r$ gives a pure factor permutation.

Choose $x\in\mathbf L^F$ so that $u_D=xu$ normalizes the chosen $D$. Its actual return is
\refstepcounter{equation}\label{eq:A-nonsplit-restoring-return}$u_D^r=x\,u(x)\cdots u^{r-1}(x)\in N_{\mathbf L^F}(D).$
The element $u_D^r$ need not be central or equal $1$. Moreover, in the auxiliary group, for $t_j$ corresponding to $\delta$,
\refstepcounter{equation}\label{eq:A-nonsplit-aux-return}$t_ju_Dt_j^{-1}=\iota(\det u_D)^j u_D,\;
 (u_Dt_j)^r=\iota(\det u_D)^{jr(r-1)/2}u_D^r.$
After multiplication by $x$, the determinant of $u_D$ can be general. Thus the matrix $u_D^r$ in \eqref{eq:A-nonsplit-restoring-return} and central factor remain for $D$ globally and locally.

Composing $D_\delta$, restoring transport and comparison gives invertible $I$, a top Morita map. Also $I_f,I_g$ come from field/graph transport. Moreover $I,I_f,I_g$ multiply projectively. By \eqref{eq:A-Levi-all-local-degrees}, formula applies to $u_D$, a Levi normalizer, while $D_\delta$ only changes grading. Thus at $D$ their reductions share Brauer source $S$ and homotopy as in \eqref{eq:A-top-endomorphism-lift}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:linear-nonsplit-determinant-sylow-comparison}]
(i) By \ref{lem:linear-nonsplit-determinant-geometry}, use $D_\delta$ as determinant grading, with actual lift $u_D$ for restoring and top Morita intertwiners $I$.

(ii) Let $\mathcal A$ be the inertia quotient of pair $(\chi,\tau)$. In the usual $n\geq3$ environment, $\mathcal A$ embeds in $T\rtimes E_{\mathrm{fg}}$, where $T=C_{q-1}$ is the transvection group and $E_{\mathrm{fg}}$ is a field/graph group. Moreover $E_{\mathrm{fg}}$ is finite abelian, and returns $h$ with actual internal elements remain in $\mathcal P$. Put $K_H=\mathcal A\cap(T\rtimes(E_{\mathrm{fg}})_{\ell'})$. Thus it is a normal Hall $\ell'$-subgroup of $\mathcal A$ with cyclic $\ell$-group quotient. A Sylow $\ell$-subgroup $P_\ell$ is cyclic and maps isomorphically onto $\mathcal A/K_H$. Schur--Zassenhaus in $T\rtimes\pi(P_\ell)$ permits conjugation by $T$ into the pure field $\ell$-part. Transport the parent/source label $\eta$ under this conjugation, then return $\eta$, since transvection may move parent $\eta$. The grading $D_\delta$ gives the actual transport operator $U$.

Coefficient action can fix the corner $f$. If $u_\sigma$ is the exponent of $\sigma$ on $\mu_{q-1}$, define the genuine auxiliary automorphism
$\kappa_b(z)=z^b,\;\kappa_b(x)=x,
 \;\kappa_b(t_j)=t_{bj},$
and take the mixed lift $\sigma^+=(\kappa_{u_\sigma^{-1}},\sigma)$.\label{eq:A-aux-fixed-corner-Galois} It preserves the relation for $T$ and fixes $\xi$, $\eta$ and $f=e_\eta$, since $\sigma(\xi(z^{u_\sigma^{-1}}))=\xi(z)$. Its ordinary part is identity on $G$, so the corner recovers the original $\sigma$. Equivalently, transport all faithful $\xi$ at once. Thus $\kappa_b$ occur in paired lifts. The $\{\kappa_b\}$ family is not adjoined as ordinary $\mathcal A$ directions.

For a mixed stabilizer element $a$, choose $a_0\in\mathcal A$ so that $a'=a_0a$ normalizes $P_\ell$. Projection outside $T$ is injective on $P_\ell$ and has abelian mixed image. Hence $a'$ fixes $P_\ell$ pointwise in the quotient. Yet $a'$-lifts can have internal commutators $c$, whose matrices remain. Adjustment by $a_0$ has matching comparisons once ordinary factors $\alpha$ agree.

To compare on $P_\ell$, use the scalar-restriction product model $\mathcal V$ with field permutation $\tau$ and a $\tau$-stable parabolic. Moreover $a'$ has field/graph part commuting with $\tau$. Its determinant part is fixed on $P_\ell$, so grading operator $D_\delta$ commutes with $\tau$. Coefficient change commutes with geometry and $\tau$.

Let $v$ be a source-restoring lift. Thus $s$ is restored by both. For connected $C$ of general-linear type, $N_X(\mathbf L,e_s^{\mathbf L})=\mathbf L^F$, so the commutator of $v$ with field lift $\tau$ lies in source Levi $\mathbf L$ and is evaluated there. The rational $\widehat v$ satisfies $\widehat v^{-1}\tau\widehat v\in\mathbf L'\langle\tau\rangle$, so the transported parabolic is also $\tau$-stable. The raw comparison is $H$-equivariant by \cite[Lemma 3.1]{RuhstorferJordan}. With $\widehat v$, determinant grading $D_\delta$ and coefficient changes give $I$, a field-module intertwiner with $L$ as commutator. Thus $I$ is local via fixed points and $N$. Thus raw comparisons satisfy
\refstepcounter{equation}\label{eq:A-aux-raw-Sylow-field}$\mu^{\mathrm{raw}}_{X,a'}|_{P_\ell}
 =\mu^{\mathrm{raw}}_{N,a'}|_{P_\ell}.$
This integral identity includes all $\ell$-power phases and transports returns $h$ from \eqref{eq:A-nonsplit-aux-return}.

On source $\mathcal S$, use general-linear tensors with $e_i=1$ one-period factors. Thus restoring combines $q^j$-field maps and factor permutations. $\lambda_i$ and $\xi$ use actual section values on returns $h$. Thus associations share global/local factor $\beta_{\mathrm{src}}$. No genuine extension to $R$ or $\sigma$-fixity is assumed. Formula \eqref{eq:A-source-tensor-cycle-trace} combines $M$, line values $\lambda_i$ and returns $h$ into cycle product $C$, preserving block and mixed comparisons for $D$. Denote the common factor by $\beta_{\mathrm{src}}$. These general-linear systems for arbitrary $w$ are from \ref{sec:linear-all-weights}, with $e_i=1$ and Norm sources in \ref{sec:linear-principal} and~\ref{sec:linear-norm}.
\end{proof}

\begin{lemma}\label{lem:linear-nonsplit-projective-corner-descent}
For $D$, use Lemma~\ref{lem:linear-nonsplit-determinant-sylow-comparison} and its $P_\ell$ notation. Retain the $P_\ell$ Sylow-field comparison.
\begin{itemize}
\item[(i)] The $X,N$ projective Morita normalizations share ordinary factor $\alpha$ and equal comparison on the field $\ell$-part, retaining actual returns for $X,N$.
\item[(ii)] Moreover the mixed block system for $X,N$ descends through the common $D$-fixed corner $f$ to every special-linear restriction constituent $\chi$. It retains ordinary inverse-factor coefficients $c$.
\end{itemize}
\end{lemma}
\begin{lemma}\label{lem:linear-nonsplit-common-factor-normalization}
Use the auxiliary source models $\mathcal S$ and field comparison in \ref{lem:linear-nonsplit-determinant-sylow-comparison}. Moreover intertwiners $I_a$ admit a common finite $\ell'$-scalar factor $\alpha$, with source factor $\beta_{\mathrm{src}}$. The genuine $\ell$-primary line $\Lambda$ in \eqref{eq:A-aux-Sylow-line-matching} matches the field $\ell$-part, preserving ordinary coefficient blocks and $h$ returns.
\end{lemma}
\begin{proof}
Choose a splitting modular system $\mathcal O$, finite, large and complete, with residue $k$ finite. For a single-block bimodule $M$, its commutative complete local source center $R$ has maximal ideal $\mathfrak m_R$. Choose integral invertible $I_a$ for the ordinary auxiliary quotient $\mathcal A$. Dividing out actual return matrices $h$ gives Clifford factor $c(a,b)\in R^\times$ and $c\in Z^2(\mathcal A,R^\times)$. Moreover the ordinary action on $k$ is trivial. On $P_\ell$, use genuine Digne field action, so $c|_{P_\ell\times P_\ell}=1$.

Decompose $R^\times=\mu_{|k|-1}\times U_R$, where $U_R=1+\mathfrak m_R$ is an abelian pro-$\ell$ group. The Teichm\"uller residue $\alpha(a,b)=\operatorname{Teich}(\overline{c(a,b)})$ is a finite $\ell'$-scalar $2$-cocycle and is $1$ on $P_\ell$. Hence $d=c\alpha^{-1}$ is $U_R$-valued and restricts trivially on $P_\ell$. Restriction followed by corestriction multiplies by $|\mathcal A|/|P_\ell|$ on $H^2(\mathcal A,U_R)$. This $\ell'$-power is invertible on $U_R$ and cohomology. Thus restriction injects, so $d=\partial b$ for a normalized $U_R$-valued cochain $b$. Replace $I_a$ by $b(a)^{-1}I_a$ to obtain factor $\alpha$. Since $b$ is inflated from $\mathcal A$, matrices and returns $h$ are retained. No condition $b|_{P_\ell}=1$ is imposed.

Reductions of global $I_a$ lift by \eqref{eq:A-top-endomorphism-lift}, whose Brauer image gives $\bar c$. Choose integral local $I_a$ and correct residues by Teichm\"uller $1$-cochain $t$ so the residual factors agree. On $P_\ell$, raw construction takes the cochain as $1$. Thus both sides normalize to $\alpha$. The preliminary correction $t$ need only be a cochain. Since $t$ arises from possibly projective $\mathcal A$ actions, the source pair gives $\alpha\beta_{\mathrm{src}}$ by tensoring.

For invariant $\rho$, an ordinary source character, evaluate $b|_{P_\ell}$ through its central character. Since $\rho$ is $P_\ell$-invariant, cocycle identity gives multiplication at $\rho$. Finiteness of $P_\ell$ then gives $b_\rho\in\Hom(P_\ell,\mu_{\ell^\infty})$. The original cochain $b$ may be nonscalar or nontorsion.

For $(\rho,\tau)$, let $b_{X,\rho}$ and $b_{N,\tau}$ be these lines and put $\lambda=b_{X,\rho}/b_{N,\tau}$. Since $P_\ell\simeq\mathcal A/K_H$, there is a unique genuine character $\Lambda\in\operatorname{Hom}(\mathcal A,\mu_{\ell^\infty})$ killing $K_H$ and restricting to $\lambda$. Correct the local target by $\Lambda^{-1}$. On $P_\ell$, the two raw field modifications agree.
\refstepcounter{equation}\label{eq:A-aux-Sylow-line-matching}$\Lambda(p)^{-1}b_{N,\tau}(p)^{-1}
      =b_{X,\rho}(p)^{-1}.$
For $a'$ normalizing $P_\ell$, its quotient action is identity on $P_\ell$. Hence coefficient action on the common $b_{X,\rho}$ line agrees on both $X,N$ sides by \eqref{eq:A-aux-Sylow-line-matching}. With \eqref{eq:A-aux-raw-Sylow-field}, comparisons agree on $P_\ell$. Ordinary adjustment by $a_0$ uses the common $\alpha$ and gives the statement for $a$.

The line $\Lambda$ is genuine, so it preserves factor $\alpha$. Its reduction is trivial. Hence tensoring $\Lambda$ with ordinary coefficients preserves blocks at $V$. It is $1$ internally and on a new $\ell'$-central kernel, retaining returns $h$. Thus full coefficient action on $\ell$-power roots is used without $\mathcal H_\ell$ fixedness.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:linear-nonsplit-projective-corner-descent}]
(i) By Lemma~\ref{lem:linear-nonsplit-common-factor-normalization}, the common factor $\alpha$ and Sylow-field comparison hold. Keep $\Lambda$ and $\beta_{\mathrm{src}}$ for the resulting associated pair.

(ii) Let $\Omega$ be the finite $\ell'$-group generated by the values of $\alpha$, and take its central extension $\widehat{\mathcal A}$. Both projective Morita data on $\widehat{\mathcal A}$ become genuine, with $\omega\in\Omega$ acting by scalar $\omega$. For an ordinary coefficient $V$ of inverse factor $(\alpha\beta_{\mathrm{src}})^{-1}$, take $\widehat V(\omega,a)=\omega^{-1}V(a)$ on $\widehat{\mathcal A}$. Its remaining factor is $\beta_{\mathrm{src}}^{-1}$. For $\widehat V$, the source same-pair relation on $\widehat{\mathcal A}$ applies after transport as in \cite[Proposition 14.44]{Feitdraft}. Tensoring $\widehat V$ with genuine Morita bimodule cancels opposite $\Omega$-scalars and gives ordinary $\widehat{\mathcal A}$ target representation. The central $\ell'$ quotient and actual Brauer square preserve $\widehat V$ block identity.

For $\mathcal T$, cyclic Dade layers have $\ell'$-order. The field $\ell$-part acts faithfully on active $D$ data modulo internal phases. Transvections fix $X,D$. Moreover graph adds only a $2$-part on $D$. Thus neither cancels the field $\ell$-action. On each cyclic detecting layer $\mathcal T$, strictify homotopy action on $\widehat{\mathcal A}$ by averaging. Its $\mathcal T$ Brauer-local top shares $\alpha$ with the corrected local model. Their $\mathcal T$ radical-unit cocycle has trivial $H^1$ on the $\ell'$-layer. Thus block squares agree on $\mathcal T$. Apply the source relation to coefficients $V$ and descend opposite $\Omega$-scalars. For Dade detecting classes $\mathfrak C$, cyclic class-sum criterion of \cite[proof of Proposition 14.44, Step 2]{Feitdraft} on $\mathcal T$ and vanishing off $\mathfrak C$ give ordinary intermediate-block identities for $\mathcal T$. Since $\Lambda^{-1}$ reduces trivially, these identities remain for $P_X,P_N$.

For a mixed stabilizer element $a$, the comparison ratio $r_a$ is a genuine character of $\mathcal A$, since both ordinary factors are $\alpha\beta_{\mathrm{src}}$. Equation \eqref{eq:A-aux-Sylow-line-matching} gives $r_a|_{P_\ell}=1$, so its image has $\ell'$-order. For $r_a$, aligned residues via homotopy/Brauer give $\overline{r_a}=1$. Since $\ell'$-roots inject under reduction, $r_a=1$. The integral Sylow-field identity on $P_\ell$ is used before reduction and retains $\ell$-power phases.

For the system above $\xi\otimes\rho$ and $\xi\otimes\tau$, factor and comparison are common on $X$. Move nonstable parents over full $T$ transvection orbits on $X$. By \cite[Theorem 2.19]{ChenHTriples}, induce to $H_X,H_N$ via Fong--Reynolds/Clifford. For $\chi$, the bijections \eqref{eq:A-aux-Clifford-global}--\eqref{eq:A-aux-Clifford-local} include every $\mathrm{SL}_n(q)$ restriction constituent. By \eqref{eq:A-nonsplit-aux-return}, return gives $\chi$ Clifford coefficients.

Now take the common $f$-corner of Lemma~\ref{lem:A-auxiliary-descent}. The $D$-fixed matrix units $e_{ij}$ preserve primitive block idempotents for $G$ and tensor coefficients for each intermediate $K$. Thus actual normalizer Brauer square at $K$ remains. By \eqref{eq:A-aux-fixed-corner-Galois}, the lift gives $f$ coefficient action. Moreover GM Hom identifies $P_X,P_N$ fibers. By \cite[Proposition 14.44]{Feitdraft}, action-image transport moves $P_X,P_N$ to the ordinary environment for $G$, retaining common multiplicity-space returns for $P_X,P_N$.

Thus for $\mathrm{SL}_n(q)$, the specified semisimple $\ell$-abelian-defect branch is covered for $n\geq3$, arbitrary $q$, odd $\ell$, $e>1$, semisimple $\ell'$-parameters and $w_i<\ell$ in each Jordan factor $i$. It includes nonsplit orbits, $\ell\mid d_i$, unrestricted total weight $w$, cyclic self-twist fibers for $G$, intermediate groups for $G$ and ordinary coefficients. Thus for $G$, the conclusion uses source constructions for $G$ and common projective Morita normalization.
\end{proof}

\begin{proposition}\label{prop:linear-nonsplit-geometric-descent}
Let $n\geq3$ and let $\ell$ be odd. Put $e=\operatorname{ord}_\ell(q)>1$ and let $s$ be semisimple of $\ell'$-order. If each Jordan factor of $s$ has weight $w_i<\ell$, the geometric pair $\Omega_B$ with common projective Morita normalization of $\Omega_B$ in \eqref{eq:A-final-geometric-correspondence} and determinant auxiliary corner $f$ give full mixed block correspondence for $G=\mathrm{SL}_n(q)$. This includes nonsplit orbits and degrees $d_i$ divisible by $\ell$, with arbitrary total weight $w$, every self-twist constituent of $G$ and every inverse-factor coefficient $c$.
\end{proposition}
\begin{proof}
Keep $B,D,N$ fixed, and let $Y$ contain $X$ in ordinary field/graph stabilizer of $B$. Then $Y/X$ lies in the field group of $X$ times its graph group for $X$. For $X$, determinant auxiliary group is separate. Set $W$ by
\[
 C_X(D)=D\times C_0,\;
 \theta=1_D\otimes\varphi_0,\;
 E_\theta=N_\theta,\;
 E_\theta/C_X(D)=W=\prod_i(C_{e_i}\wr\mathfrak S_{w_i}).
\]
Thus $\varphi_0$ is the specified defect-zero source, $W$ is an $\ell'$-group faithful on $D$, and the signed Shintani extension $\beta$ extends $\theta$ to $E_\theta$ and kills $D$. Put $C_Y^\theta=C_Y(D)_\theta$. Then membership requires stability of $\theta$, in addition to centralizing $D$.

By Lemmas~\ref{lem:linear-nonsplit-dade-torsors} and~\ref{lem:linear-nonsplit-dade-correction}, $J=Y[B]$ has, for $X\le V\le J$, free twists by $\Irr(V/X)$ on global/local covering blocks. The $\lambda$ line is mixed-invariant, criterion \eqref{eq:A-invariant-extension-criterion}. Retain $J$ source and normalizer notation.

By Lemma~\ref{lem:linear-nonsplit-local-degree-lifting}, $\mathbf L$ and its ordered parabolic use notation $\mathcal C$, $\mathcal M$ and $\mathcal M_N^{\mathrm{Br}}$. Thus the dimension formulas for $\mathbf L$, the lifted intertwiners for $\mathbf L$ and the Brauer model for $\mathbf L$ apply.

Lemma~\ref{lem:linear-nonsplit-general-linear-geometric-pair} gives $\Omega_B$ as the general-linear pair for $B$ and block comparisons. By Lemma~\ref{lem:linear-nonsplit-determinant-sylow-comparison}, the $D$ source retains actual auxiliary returns for $\Omega_B$. Finally, with $D$ fixed, Lemma~\ref{lem:linear-nonsplit-projective-corner-descent} performs projective normalization of $\Omega_B$ on both sides and descent to $G$, including every restriction constituent $\chi$ and coefficient $c$.
\end{proof}

\section{Blocks of arbitrary weight}\label{sec:linear-all-weights}

\begin{lemma}\label{lem:linear-standard-defect-weight}
Let $\ell$ be odd, $e=\operatorname{ord}_\ell(q)>1$ and $a=v_\ell(q^e-1)$. For a unipotent block of $\mathrm{GL}_n(q)$ with $e$-core $\kappa$, $r=|\kappa|$ and $n=r+ew$, take standard defect $D=A\rtimes P$, where $A=((\mathbb F_{q^e}^\times)_\ell)^w$ and $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$. In the natural packet realization, $|D|=\ell^{aw+v_\ell(w!)}$. For $w\geq\ell$, this defect is nonabelian.
\end{lemma}
\begin{proof}
Let $\ell$ be odd, $e=\operatorname{ord}_\ell(q)>1$ and $a=v_\ell(q^e-1)$. Let the unipotent block have $e$-core $\kappa$, $r=|\kappa|$ and $n=r+ew$, with unrestricted weight $w$. For the active space, take
$C=(\mathbb F_{q^e}^\times)_\ell\simeq C_{\ell^a},\;
 A=C^w,\; P\in\operatorname{Syl}_\ell(\mathfrak S_w),
 \; D=A\rtimes P.$
Each $C$ acts by multiplication on an $e$-dimensional summand, and $P$ permutes coordinates and fixes the inactive $r$-space. The valuation $v_\ell(|\mathrm{GL}_{ew}(q)|)=aw+v_\ell(w!)$ identifies $D$ as the actual standard defect. If $w\geq\ell$, then $P$ acts nontrivially on $A$ and $D$ is nonabelian.
\end{proof}

\begin{lemma}\label{lem:A-characteristic-base-all-weights}
Among $D$-subgroups, only $A$ is abelian of maximal order. Thus $A$ is characteristic in $D$.
\end{lemma}
\begin{proof}
For an abelian $H\leq D$, let $U$ be its image in $P$ and $o(U)$ the number of $U$-orbits on the $w$ positions. Since $H$ is abelian, $H\cap A\leq A^U$ and $|A^U|=\ell^{ao(U)}$. The faithful action of $U$ on its separate orbits gives
$|H|\leq\ell^{ao(U)}|U|,
 \;
 v_\ell(|U|)\leq\sum_{\mathcal O}
                     \frac{|\mathcal O|-1}{\ell-1}
              =\frac{w-o(U)}{\ell-1}.$
Each $U$-orbit has $\ell$-power length, proving the inequality. If $U\ne1$, then $w-o(U)>0$. Since $a\geq1$ and $\ell$ is odd,
$v_\ell(|H|)\leq aw-
       \left(a-\frac1{\ell-1}\right)(w-o(U))<aw.$
If $U=1$, then $H\leq A$ and equality of orders forces $H=A$. Thus among $D$-subgroups, only $A$ is abelian of maximal order, so $D$ automorphisms fix $A$.
\end{proof}
\begin{proposition}\label{prop:linear-unipotent-arbitrary-weight}
For odd nondefining $\ell$, every unipotent $\ell$-block $B$ of $X=\mathrm{GL}_n(q)$ has common mixed block correspondence with $N_X(D)$, its actual normalizer, for weight $w$ and every period $e$. For $e>1$, its defect is $D=A\rtimes P$. The groups $N_X(D)$ and $C_X(D)$ are given by \eqref{eq:A-all-weight-actual-normalizer} and \eqref{eq:A-all-weight-centralizer}. For $B$, retain its core and all height-$0$ colors, with returns $h$ and ordinary coefficient spaces.
\end{proposition}
\begin{lemma}\label{lem:linear-unipotent-weight-normalizer}
For odd $\ell$, let $e=\operatorname{ord}_\ell(q)>1$, $a=v_\ell(q^e-1)$, and let a unipotent block of $X=\mathrm{GL}_n(q)$ have $e$-core $\kappa$, $r=|\kappa|$, $n=r+ew$ and standard defect $D=A\rtimes P$ as in Lemma~\ref{lem:linear-standard-defect-weight}. Put $T'=(\mathbb F_{q^e}^\times)_{\ell'}$ and $H_0=T'\rtimes C_e$. Then
\begin{itemize}
\item[(i)] $N_X(A)=\mathrm{GL}_r(q)\times[A\rtimes(H_0\wr\mathfrak S_w)]$, while $N_X(D)$ and $C_X(D)$ are given by \eqref{eq:A-all-weight-actual-normalizer} and \eqref{eq:A-all-weight-centralizer}. For $D$, the defect-zero source on $C_0$ is $\chi_\kappa\otimes1$.
\item[(ii)] After the trivial $\ell'$-torus component and the common $\chi_\kappa$ are selected, the source group is $Q=A\rtimes(C_e\wr\mathfrak S_w)$ and its local group is $J=N_Q(D)=A\rtimes[(C_e)^P\rtimes N_{\mathfrak S_w}(P)]$. Each has one $\ell$-block with Sylow defect $D$, and the local correspondence for $J$ is anchored at $N_X(D)$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) By Lemma~\ref{lem:A-characteristic-base-all-weights}, for $D$ gives a strict inequality for $\ell$ odd and applies to all weights $w$.

For $w$, put $T'=(\mathbb F_{q^e}^\times)_{\ell'}$ and $H_0=T'\rtimes C_e$, using the actual $q$-Frobenius of order $e$. Since $\operatorname{ord}_{\ell^a}(q)=e$, the $w$ nontrivial constituents for $A$ are distinct and irreducible of dimension $e$. Their common trivial constituent has dimension $r$. A normalizer of $A$ preserves $\mathbb F_q^r$ and permutes nontrivial $A$-summands. For each $A$-summand, the actual normalizer is $\Gamma\mathrm L_1(q^e)$. Hence $V=N_X(A)$ has
\[
 V=N_X(A)=\mathrm{GL}_r(q)\times
                 (\Gamma\mathrm L_1(q^e)\wr\mathfrak S_w)
 =\mathrm{GL}_r(q)\times[A\rtimes(H_0\wr\mathfrak S_w)].
\]
Here $V$ has raw Frobenius lift of order $e$. The GM lift retains inner return $h$.

By Lemma~\ref{lem:A-characteristic-base-all-weights}, $N_X(D)\leq V$. Modulo $A$, the subgroup $D$ has image $P$ and is its full preimage. For $(h,s)\in H_0\wr\mathfrak S_w$ normalizes $P$ exactly when $s\in N_{\mathfrak S_w}(P)$ and $h$ is constant on each $P$-orbit. Indeed, the coordinate part of $hph^{-1}p^{-1}$ is trivial for every $p\in P$ exactly then. This does not require $H_0$ to be abelian. Consequently
\refstepcounter{equation}\label{eq:A-all-weight-actual-normalizer}$N_X(D)=\mathrm{GL}_r(q)\times
       [A\rtimes(H_0^P\rtimes N_{\mathfrak S_w}(P))].$
Centralizing $A$ removes permutation and Frobenius parts. Centralizing $P$ makes its orbit coordinates constant. Thus $C_X(D)$ satisfies
\refstepcounter{equation}\label{eq:A-all-weight-centralizer}$C_X(D)=\mathrm{GL}_r(q)\times(\mathbb F_{q^e}^\times)^P,\allowbreak{}
 \; Z(D)=A^P,\allowbreak{} 
 C_X(D)=Z(D)\times C_0,\allowbreak{}\;
 C_0=\mathrm{GL}_r(q)\times(T')^P.$
For nonabelian $D$, the $\ell$-part in this decomposition is $Z(D)$. The defect-zero source on $C_0$ is $\varphi_0=\chi_\kappa\otimes1$.

(ii) Therefore take the normal $\ell'$-torus component for trivial character $1$ and retain $\chi_\kappa$. For the source group $Q$ and actual local quotient $J$, we have
\refstepcounter{equation}\label{eq:A-all-weight-source-local}$Q=A\rtimes(C_e\wr\mathfrak S_w)$ and $J=N_Q(D)=A\rtimes[(C_e)^P\rtimes N_{\mathfrak S_w}(P)]$.
Thus the source block calculation gives $Q,J$ one $\ell$-block each, with common Sylow defect $D$. For $J$, the subgroup $D$ is normal and $C_J(D)=Z(D)$. By Brauer correspondence, $J$-blocks match the unique block of $Z(D)$. Thus the height-zero characters have $\ell'$-degree. The core-tower correspondence for $D$ is anchored at the actual $N_X(D)$ for every weight.
\end{proof}
\begin{lemma}\label{lem:linear-weight-source-mixed-labels}
For source groups $Q,J$ and notation of Lemma~\ref{lem:linear-unipotent-weight-normalizer}, put $W=C_e\wr\mathfrak S_w$. Let $\theta\in\operatorname{Irr}(A)$ be $P$-fixed and $\eta\in\operatorname{Irr}_{\ell'}(W_\theta)$, with $\bigl(\lvert W\rvert/\lvert W_\theta\rvert\bigr)\eta(1)$ prime to $\ell$, let $\widehat\theta$ be trivial on $W_\theta$, and let $f_\theta$ be the core-tower correspondence on $W$ with wreath products. The induced characters $\gamma_{\theta,\eta}$ of $Q$ and $\delta_{\theta,\eta}$ of $J$ are in \eqref{eq:A-all-weight-source-character-pair}, with coefficient spaces for $Q,J$ admit Specht/core-tower models over $\mathbb Q(\zeta_{\ell-1})$, while the $\ell$-power values of $\theta$ are retained. For mixed stabilizer $S$ of $(\theta,\eta)$, the restoring permutations $w_t$ give genuine semilinear inertia models for $S$, with common ordinary factors and identical $S$-mixed comparisons.
\end{lemma}
\begin{proof}
For source labels, choose $P$-fixed $\theta\in\Irr(A)$ and $\eta\in\Irr_{\ell'}(W_\theta)$, where $W=C_e\wr\mathfrak S_w$. The corresponding characters are
$\gamma_{\theta,\allowbreak{}\eta}
 =\operatorname{Ind}_{A\rtimes W_\theta}^Q
                              (\widehat\theta\otimes\eta),\allowbreak{}$ \refstepcounter{equation}\label{eq:A-all-weight-source-character-pair}$\delta_{\theta,\allowbreak{}\eta}
 =\operatorname{Ind}_{A\rtimes N_{W_\theta}(P)}^J
                (\widehat\theta|\otimes f_\theta(\eta)),\allowbreak{}$
where $\widehat\theta$ is $1$ on $W_\theta$ and $f_\theta$ is the preceding source correspondence. The $\ell'$-degree condition on $\bigl(\lvert W\rvert/\lvert W_\theta\rvert\bigr)\eta(1)$ allows $P\leq W_\theta$. For each nonzero phase-color orbit $\mathcal O$, move it to a chosen representative $c_{\mathcal O}$, with multiplicity $m_{\mathcal O}$, and let $m_0$ be the zero-color multiplicity. Thus
$W_\theta=(C_e\wr\mathfrak S_{m_0})
                   \times\prod_{\mathcal O\ne0}\mathfrak S_{m_{\mathcal O}}.$
Use the same standard Sylow group $P_m$ on equally sized coordinate sets. The $\ell'$-degree condition groups linear colors of $W_\theta$ into no-carry Sylow packets within $m_0$ zero-color positions.

Thus $F_0=\mathbb Q(\zeta_{\ell-1})$ realizes both systems. Globally, $S^\lambda$ are rational Specht models for $\mathfrak S_m$, and $C_e$-lines lie in $F_0$. Locally, the normalizer factors use $Y=C_\ell\rtimes C_{\ell-1}$. Indeed, its linear characters lie in $F_0$, and its nonlinear character $\omega$ comes from rational augmentation on $\ell$ points. Hence $Q,J$-models over $F_0$ use core-tower $f_\theta$, tensoring, induction and genuine permutations \cite[Section 2]{BrunatNathAlternating}. Thus $\mathcal H_\ell$ fixes these matrices, while the $\ell$-power values of $\theta$ retain its action.

For a unit $v$ modulo $\ell^a$, let $\beta_v$ act on $A$ by the $v$th power and fix $W$. Work first in $Q\rtimes U$ for the required finite unit subgroup $U$. Field and trace graph have images $\beta_p,\beta_{-1}$. For a mixed element $(\beta_v,\sigma)$, put $t=v u_\sigma$. Label stability means $\mathcal O\mapsto t\mathcal O$ preserves multiplicities and labels. Hence $w_t$ uses identical position numbers and sends $(\mathcal O,k)$ to $(t\mathcal O,k)$ with phase $q^{j(t,\mathcal O)}c_{t\mathcal O}=t c_{\mathcal O}$. The phase is unique because nonzero $\ell$-power colors have free $C_e$-action. Hence $w_t$ fixes zero-color positions. Thus
\refstepcounter{equation}\label{eq:A-all-weight-restoring-homomorphism}$j(ts,\mathcal O)=j(t,s\mathcal O)+j(s,\mathcal O)\pmod e$, $w_tw_s=w_{ts}$ and $w_t\in N_W(P)$.
in the common coordinates. Both $Q,J$ use the same restoring element $w_t$ and actual return $h$.

Use common Specht/core-tower space $E$ with genuine tensor permutations $T_t,T'_t$ induced by $w_t$. They satisfy $T_tT_s=T_{ts}$ and $T'_tT'_s=T'_{ts}$ over $F_0$, and fix zero-color coefficient space $E_0$. The restored mixed element $w_t^{-1}(\beta_v,\sigma)$ fixes $\theta$. Thus ordinary and coefficient actions on $\widehat\theta$ cancel. Hence $Q,J$ obtain genuine semilinear inertia models $\mathcal P,\mathcal Q$ and fixed-coset induced models on $Q,J$, with ordinary factors $1$ and equal mixed functions on $S$. Formula \eqref{eq:A-all-weight-restoring-homomorphism} supplies the construction for $S$.
\end{proof}
\begin{lemma}\label{lem:linear-weight-source-block-comparison}
For $Q,J$ and the pair $(\gamma,\delta)$ of Lemmas~\ref{lem:linear-unipotent-weight-normalizer} and~\ref{lem:linear-weight-source-mixed-labels}, put $q=p^F$ and $e>1$. Put $W=C_e\wr\mathfrak S_w$, let $v_1,\ldots,v_w$ be its phase generators and set $h=v_1\cdots v_w$, so that $\beta_q=\operatorname{Int}(h)$. Then
\begin{itemize}
\item[(i)] On zero-color coefficient space $E_0$, the extra centralizer element $h^{-1}\beta_q$, where present, has common scalar $\omega$. The field/graph extension preserves $\omega$, prescribed return matrices $R$ and torus corrections $t$.
\item[(ii)] The same mixed pair $(\gamma,\delta)=(\gamma_{\theta,\eta},\delta_{\theta,\eta})$ gives $J=N_Q(D)$ ordinary block identities at each intermediate $V$ for each inverse-factor coefficient $S$. Thus quotient components for $Q,J$, tensored with the defect-$0$ model $\chi_\kappa$, give the relation at $N_X(D)$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $W$, use its zero-color phase. Let $h=v_1\cdots v_w\in W$ be the product of phases, so $\beta_q=\operatorname{Int}(h)$. If $\beta_v$ is inner, coordinate independence in $A$ forces $v=q^j$ with trivial permutation. Comparing on $W$ leaves only $A^W=1$, since $e>1$. Thus the additional centralizer kernel in $Q\rtimes U$ is generated, where defined, by $h^{-1}\beta_q$.

On zero-color space $E_0$, if the phase line $c$ has multiplicity $m_c$, its scalar is $\omega_0=\prod_c c(v)^{m_c}$. The local scalar is $\prod_c c(v)^{o(P_{m_c})}$. Each $P_{m_c}$-orbit has $\ell$-power length, so $m_c-o(P_{m_c})$ is divisible by $\ell-1$. As $e\mid\ell-1$, the scalars agree. At nonzero colors, $w_q$ contains the same full phase. Therefore $h^{-1}\beta_q$ has scalar $\omega=\omega_0^{-1}$ in both systems $Q,J$.

For the actual field extension retain $u^F=v_{\mathrm{all}}$ and any normalized even-period return $v_{\mathrm{all}}^e=-I$. The prescribed $\ell'$-torus corrections are coordinatewise equal and $P$-fixed. Hence $Q,J$ have common raw phase $\tau$ in their quotients. The element $-I$ acts trivially only in the trivial $\ell'$-torus component. Its relation remains. For $h^{-1}\beta_q$, common scalar $\omega$ gives genuine field/graph extension for $Q,J$ by \cite[Proposition 3.5]{GMdraft} and \cite[Proposition 14.44]{Feitdraft}. The $Q,J$ transport return roots and cross terms $c_{\mathrm{mix}}$ together.

(ii) By \cite[Theorem 4.4]{NavarroSpath}, use source environment $B_Q=Q\rtimes U_\gamma$ and its actual Sylow normalizer. Let $x$ be an $\ell'$-testing element with $D\in\operatorname{Syl}_\ell(C_Q(x))$. Then $x$ centralizes $D$ pointwise, in particular $A$. Since $C_Q(A)=A$ and $A$ is abelian, automorphisms of $Q$ fixing $A$ pointwise form an $\ell$-group. The map $\alpha\mapsto(g\mapsto g^{-1}\alpha(g))$ embeds them into the $A$-valued pointwise function group. The $x$-automorphism has $\ell'$-order, so it is trivial and $x$ centralizes $Q$.

Thus both representations take scalar $z$ on $x$. The cited traces are $|Q|_{\ell'}z$ and $|J|_{\ell'}z$. The index $\bigl(\lvert Q\rvert/\lvert J\rvert\bigr)$ is the number of Sylow $\ell$-subgroups of $Q$, so $\bigl(\lvert Q\rvert/\lvert J\rvert\bigr)\equiv1\pmod\ell$ and $Q,J$ have equal trace residues. For $S$ of inverse factor, the criterion gives $(\gamma,\delta)$ ordinary identities on intermediate $V$. Hence $Q$ retains block and coefficient comparison.

For $V,N_X(D)$, use integral quotients with idempotents $e_{(T')^w},e_{(T')^P}$
\[
 \mathcal OV e_{(T')^w}\simeq
       \mathcal O[\mathrm{GL}_r(q)\times Q],\;
 \mathcal ON_X(D)e_{(T')^P}\simeq
       \mathcal O[\mathrm{GL}_r(q)\times J].
\]
Tensor one integral defect-zero model $\chi_\kappa$ on $Q,J$, including field, graph and coefficient transports $T$. Hence $Q,J$ retain their block square. For $w$ and odd $\ell$ with $e>1$, the relation holds for $B$ with mixed comparisons. The global block $B$ connects to source models through the $w$-packet construction and block-trace identity \eqref{eq:A-all-weight-pure-field-block-trace}.
\end{proof}
\begin{lemma}\label{lem:linear-weight-global-mixed-packet}
$e>1$ is fixed. For matched labels $(\theta,\eta)$, retain notation of Lemmas~\ref{lem:linear-unipotent-weight-normalizer} and~\ref{lem:linear-weight-source-mixed-labels}. Let $\lambda_0$ be the zero-color partition with $e$-core $\kappa$ and $e$-quotient specified by $\eta_0$, and let $\nu_{\mathcal O}$ be the partition for nonzero orbit $\mathcal O$. Define $K(\lambda)=\binom{|\lambda|}{2}+\sum_{(i,j)\in\lambda}(j-i)$. Then
\begin{itemize}
\item[(i)] $K(\lambda_0)-K(\kappa)\in e\mathbb Z$, for every weight $w$. The packet uses HC labels for $\lambda_0,\nu_{\mathcal O}$ with height condition $\bigl(\lvert W\rvert/\lvert W_\theta\rvert\bigr)_\ell\eta(1)_\ell=1$.
\item[(ii)] With inactive core $\kappa$, actual source returns $h$, trace graph and torus corrections $t$, the global and source $w$-models give mixed central relation. For $q$ even, odd $e$ or even $e$, the ordinary relation for $w$ follows by pure-field comparison.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $B$, its packet has height condition $\bigl(\lvert W\rvert/\lvert W_\theta\rvert\bigr)_\ell\eta(1)_\ell=1$ and uses block classification. For $\lambda_0$, the zero-color partition has size $r+em_0$, $e$-core $\kappa$ and $e$-quotient given by the multipartition of $\eta_0$. For each nonzero color orbit $\mathcal O$, use a rank-$e$ cusp and partition $\nu_{\mathcal O}=\eta_{\mathcal O}$. For $\lambda_0,\nu_{\mathcal O}$, ordered labels give operator formulas \cite[Proposition 3.7 and Lemma 3.13]{GMdraft}. For $\ell=3$, use \cite[Theorem 7.1 and Proposition 7.3]{TangFurtherAM} for membership and exhaustion.

For $\lambda$, put $K(\lambda)=\binom{|\lambda|}{2}+\sum_{(i,j)\in\lambda}(j-i)$. If an $e$-rim hook extends a partition $\lambda$ of size $n_0$, its contents are $c,c+1,\ldots,c+e-1$. The binomial term changes by $en_0+e(e-1)/2$, while the new contents sum to $ec+e(e-1)/2$. Hence
\[
 \Delta K=en_0+e(e-1)/2+ec+e(e-1)/2
          =e(n_0+c+e-1).
\]
Consequently $K(\lambda_0)-K(\kappa)\in e\mathbb Z$ for every weight $w$, regardless of removed hooks or $|\kappa|$.

(ii) For even $q$, the global models have mixed factor $\alpha_\chi$, namely
\[
 \alpha_\chi(a,b)=\epsilon_{\sigma_a}^{L_\chi(b)+\gamma_bH_\chi},
 \; H_\chi=K(\lambda_0)+\sum_{\mathcal O}eK(\nu_{\mathcal O}),
 \; \epsilon_\sigma=\sigma(\sqrt q)/\sqrt q.
\]
The source core gives $\epsilon_{\sigma_a}^{\gamma_bK(\kappa)}$, and its active torus gives factor $1$. If $e$ is odd, then $\epsilon_\sigma=1$. For even $e$, each nontrivial cusp rank $r_i$ and shuffle weight $s_i$ are even, and $H_\chi-K(\kappa)$ is even by hook contents. For $w$, the mixed factors agree.

For odd $q$, a nontrivial $\ell'$-determinant line $d$ moves the unipotent block $B_{\rm uni}$. The source torus model $M_T$ moves freely under $d$. Thus $B_{\rm uni}$ admits no nontrivial restoring line. For $e$ odd, core $\kappa$ and actual odd-period models share $\mu$. For even $e$, nontrivial cusp parameters have $\ell$-power order and value $1$ on $-1$. The even-period sign quantities $B,Q_a,X_a,K_a$ and $t_\delta$ vanish. Their values on $s_\sigma,i_0$ remain in actual models and equal $1$. Thus $H_\chi-K(\kappa)$ and shuffles cancel root signs.

Use $u$, trace graph $\gamma$, inactive core $\kappa$ and actual torus corrections $t$ on global and source models $\mathcal P,\mathcal Q$. Thus $\operatorname{Hom}(\mathcal P,\mathcal Q)$ cancels ordinary and mixed factors \cite[Lemma 3.4 and Proposition 3.5]{GMdraft}, retaining $h$. The center scalar is $1$, since all active torus parameters have $\ell$-power order and $q-1$ is prime to $\ell$. Thus $w$ gives mixed central comparison from $X$ to $Q$. The ordinary block upgrade for $w$ uses the next pure-field calculation.
\end{proof}
\begin{lemma}\label{lem:linear-weight-pure-field-kernel}
$\ell\ne p$ is odd, $q=p^F$ and $e=\operatorname{ord}_\ell(q)>1$. For $h=\operatorname{ord}_\ell(p)$, write $F=\ell^s m$ with $\ell\nmid m$, $d=(h,m)$ and $t=m/d$. For characteristic active torus $A$ and source models in Lemma~\ref{lem:linear-weight-source-mixed-labels}, $K_0=\ker[C_F\to\langle p\rangle/\langle q\rangle]$ is the pure-field kernel, with $|K_0|=t$ and $(t,e\ell)=1$. A cyclic Dade field layer $L$ has order dividing $t$. On a layer of order $r_1\mid t$, let $u$ be the actual field lift, put $h_{\mathrm{ph}}=v_1\cdots v_w$, choose $j$ with $jr_1\equiv1\pmod e$, and set $c=u^{F/r_1}h_{\mathrm{ph}}^{-j}$ in the source quotient. Then $c$ centralizes $D$, satisfies $c^{r_1}=1$ and acts as identity on each $(\theta,\eta)$ source model. The inactive core $\kappa$ retains its field model and $u$'s actual internal returns.
\end{lemma}
\begin{proof}
Write $q=p^F$, let $h=\operatorname{ord}_\ell(p)$, and put
$F=\ell^s m,\;\ell\nmid m,\;
 d=(h,m),\; e=h/d,\; t=m/d.$
Then $(e,t)=1$. For $a=v_\ell(q^e-1)$, the lifting-the-exponent calculation gives $\operatorname{ord}_{\ell^a}(p)=h\ell^s$ and $\operatorname{ord}_{\ell^a}(q)=e$. The pure-field kernel on $A$ is therefore
\refstepcounter{equation}\label{eq:A-all-weight-pure-field-kernel}$K_0=\ker[C_F\longrightarrow\langle p\rangle/\langle q\rangle],
 \; |K_0|=t,\; (t,e\ell)=1.$
This kernel $K_0$ is the same for every $w$. For $A$, a field action corrected to centralize $A$ requires the same $q$-phase on each coordinate. Only permutation $1$ supplies this, and the phase centralizes $P$. Thus each cyclic field Dade layer $L$ has order dividing $t$.

Choose the source field roots $\eta_k\in\mu_{\ell-1}$ with $\eta_k^F=\zeta_e^k$, whose orders have only $e$-prime divisors. These exist because the $F$th-power image contains $\mu_e$, projection to the $e$-primary part preserves the equation. Each $\eta_k$ is fixed by $\mathcal H_\ell$.

On a layer of order $r_1\mid t$, choose $j$ with $jr_1\equiv1\pmod e$. Thus the actual compensated source representative $c$ is
$c=u^{F/r_1}h_{\mathrm{ph}}^{-j},\;
 h_{\mathrm{ph}}=v_1\cdots v_w,\; c^{r_1}=1.$
Its zero-color scalar is $\eta_k^{F/r_1}\zeta_e^{-jk}$. Its $r_1$th power is $1$ and its order has only $e$-prime divisors. By \eqref{eq:A-all-weight-pure-field-kernel}, the scalar is $1$. For nonzero $\mathcal O$, its single-coordinate model is $I_{\mathcal O}$. The phase $h_{\mathrm{ph}}^{-j}$ restores its parameter in $I_{\mathcal O}$ without extra coefficient phase. Every Specht $S^\lambda$ factor is fixed. Thus $c$ acts identically on each $(\theta,\eta)$ source model, while the inactive core $\kappa$ keeps its field model. The trivial $\ell'$-torus component is used. For return $-I$, normalized relations retain their internal matrices.
\end{proof}
\begin{lemma}\label{lem:linear-weight-degree-residue}
$\ell$ is odd, $e\ge1$, and $Q_0>1$ is a prime power. For $e>1$, let the global packet labels $\lambda_0,\kappa,\eta_0,\nu_{\mathcal O}$ and $m_0,w$ be as in Lemma~\ref{lem:linear-weight-global-mixed-packet}. For $e=1$, use the principal packet with $\kappa=\varnothing$ and $r=0$. Put $b(\lambda)=\sum_i(i-1)\lambda_i$, $P_\lambda(Q_0)=\prod_{h\in H(\lambda),\,e\nmid h}(Q_0^h-1)$ and $C=\binom n2-b(\lambda_0)-e\sum_{\mathcal O}b(\nu_{\mathcal O})-\binom r2+b(\kappa)$. Define $F_\chi(Q_0)=Q_0^C\allowbreak{} P_{\lambda_0}(Q_0)/(e^{m_0}P_\kappa(Q_0))\allowbreak{}\prod_h (Q_0^{eh}-1)/(h(Q_0^e-1))$, with $h$ a quotient or nonzero-orbit $\mathcal O$ hook. If $\operatorname{ord}_\ell(Q_0)=e$, then $F_\chi(Q_0)$ is an $\ell$-unit with residue $\delta_e(\lambda_0/\kappa)(-1)^{(e-1)(w-m_0)}$. Its residue is independent of primitive $e$th roots. For $e=1$ it is $1$.
\end{lemma}
\begin{proof}
Fix the packet labels $\lambda_0,\kappa,\nu_{\mathcal O}$ above, and write $b(\lambda)=\sum_i(i-1)\lambda_i$. For $Q_0$, Green's formula gives order/degree ratios $R_\chi,R_\tau$
\refstepcounter{equation}\label{eq:A-all-weight-generic-degree-ratios}
\[\begin{aligned}
 R_\chi(Q_0)
 &=Q_0^{\binom n2-b(\lambda_0)-e\sum_{\mathcal O}b(\nu_{\mathcal O})}
   \prod_{h\in H(\lambda_0)}(Q_0^h-1)
   \prod_{\mathcal O}\prod_{h\in H(\nu_{\mathcal O})}(Q_0^{eh}-1),
 \\
 R_\tau(Q_0)
 &=Q_0^{\binom r2-b(\kappa)}
   \prod_{h\in H(\kappa)}(Q_0^h-1)
   (Q_0^e-1)^w\frac{e^w w!}{\gamma(1)},
\end{aligned}\]
where $\gamma(1)=(|W|/|W_\theta|)\eta(1)$. By core/quotient hook data, $e^w w!/\gamma(1)$ is the product of $e^{m_0}$, $\prod_{k=0}^{e-1}\prod_{h\in H(\eta_0^{(k)})}h$ and $\prod_{\mathcal O}\prod_{h\in H(\nu_{\mathcal O})}h$, by the degree formula.
Now put $P_\lambda(Q_0)=\prod_{h\in H(\lambda),\ e\nmid h}(Q_0^h-1)$. The quotient of \eqref{eq:A-all-weight-generic-degree-ratios} is exactly
\refstepcounter{equation}\label{eq:A-all-weight-unit-ratio}$F_\chi(Q_0)=Q_0^C
       \frac{P_{\lambda_0}(Q_0)}{e^{m_0}P_\kappa(Q_0)}
       \prod_h\frac{Q_0^{eh}-1}{h(Q_0^e-1)},$
Here $C$ is the power difference, and $h$ indexes quotient, nonzero-color hooks.

If $\operatorname{ord}_\ell(Q_0)=e$, every last factor belongs to $1+\ell\mathbb Z_\ell$, even when $\ell\mid h$. Indeed, put $z=Q_0^e-1\in\ell\mathbb Z_\ell$. Then
$\frac{(1+z)^h-1}{hz}
 =1+\sum_{k\geq1}\frac{\binom h{k+1}}h z^k,
 \;
 \frac{\binom h{k+1}}h=\frac{\binom{h-1}k}{k+1}.$
Each summand after $1$ has valuation at least $k-v_\ell(k+1)\geq1$ for odd $\ell$. Thus \eqref{eq:A-all-weight-unit-ratio} is an $\ell$-unit, and these factors have residue $1$ without restricting hook lengths or weight $w$.

For a primitive $e$th root $\zeta$, fix a large beta-set. An $e$-rim hook moves a bead from $b$ to $b+e$. Let $c$ run over crossed beads, with number $L$, the leg length. Split $P_\lambda(\zeta)$ by hook divisibility. Its numerator $R$ adds the complete nonzero cycle valued $(-1)^{e-1}e$. Each crossed bead $c$ changes its denominator factor by $-\zeta^{-(c-b)}$. Hence $P_{\lambda'}(\zeta)/P_\lambda(\zeta)=e(-1)^{e-1+L}\zeta^{\sum(c-b)}$. For new row $i'$, the beta-set expression gives
\[
 b(\lambda')-b(\lambda)=e(i'-1)+\sum(c-b),\;
 \binom{n+e}2-\binom n2=en+e(e-1)/2.
\]
Using $\zeta^{e(e-1)/2}=(-1)^{e-1}$, combine these identities to obtain
$\zeta^{\Delta(\binom n2-b(\lambda))}
       \frac{P_{\lambda'}(\zeta)}{eP_\lambda(\zeta)}=(-1)^L.$
Adding the hooks gives the usual $e$-sign $\delta_e(\lambda_0/\kappa)$, independent of order. For rank-$e$ nonzero-color factors in \eqref{eq:A-all-weight-unit-ratio} gives
\refstepcounter{equation}\label{eq:A-all-weight-degree-residue}$\overline{F_\chi(Q_0)}=\varepsilon_\chi,
 \;
 \varepsilon_\chi=\delta_e(\lambda_0/\kappa)
             (-1)^{(e-1)(w-m_0)}\in\{1,-1\}.$
The right side is independent of $\zeta$. Thus $F_\chi(Q_0)$ has this residue over $\mathbb F_q$ and its relevant $e$-period fixed subfields. For $e=1$, $\kappa=\varnothing$ and the nondivisible product is $1$. Every $1$-hook has leg $0$, so $F_\chi(Q_0)\equiv1$ directly.
\end{proof}
\begin{lemma}\label{lem:linear-weight-pure-field-block-trace}
For the pair $(\chi,\tau)$ from Lemmas~\ref{lem:linear-weight-pure-field-kernel} and~\ref{lem:linear-weight-degree-residue}, take field layer $L$ of cyclic order $r_1\mid t$ and write $q=q_0^{r_1}$. Use the compensated representative $c$ from Lemma~\ref{lem:linear-weight-pure-field-kernel}, and let $\chi_0,\tau_0$ be Shintani descents with core $\kappa$ and transported partition labels. Then $c$ satisfies the following.
\begin{itemize}
\item[(i)] $\operatorname{ord}_\ell(q_0)=e$, $v_\ell(q_0^e-1)=v_\ell(q^e-1)$, and the chosen models for $\chi,\tau$ satisfy $\operatorname{tr}P_\chi(x)=\chi_0(\operatorname{Norm}(x))$ and $\operatorname{tr}P_\tau(x)=\tau_0(\operatorname{Norm}(x))$ for the stated field-layer elements $x$.
\item[(ii)] For an $\ell'$-test element $x$ with $D\in\operatorname{Syl}_\ell(C_X(x))$, the normalized $\chi,\tau$ traces agree modulo $\ell$ by \eqref{eq:A-all-weight-pure-field-block-trace}. For each inverse-factor coefficient $S$, the criterion gives ordinary relations on $L$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For a cyclic layer of order $r_1\mid t$, write $q=q_0^{r_1}$. Then $\operatorname{ord}_\ell(q_0)=e$ and $v_\ell(q_0^e-1)=a$. Choose the raw trace-model representative $c$ with $c^{r_1}=1$ centralizing $D$, by phase compensation. Its fixed group $X_0\simeq\mathrm{GL}_n(q_0)$ has the same standard defect data $D$. The determinant-one and normalized $c$-lifts differ by retained $\ell'$-torus matrices $T$. Their actual relations use $T$.

In the kernel, HC cusp label $\rho$ stays in its $q$-orbit without permuting cusps. For nonzero $e$-rank cusps, $(e,r_1)=1$ identifies the GG/Whittaker $\rho$ extension with canonical Shintani descent $\rho_0$. Rank-$1$ factors use the same normalization. The $0$-color principal series uses flag action $\mathcal F$ with identity on Hecke Specht multiplicity $E$. By \cite[Section 3.2, Theorem 4.3.1 and Lemma 4.3.2]{BonnafeShintani}, $\mathcal F$ respects induction and cyclic sublayers of $L$. Thus $P_\chi,P_\tau$ satisfy
\refstepcounter{equation}\label{eq:A-all-weight-Shintani-traces}$\operatorname{tr}P_\chi(x)=\chi_0(\operatorname{Norm}(x)),
 \;
 \operatorname{tr}P_\tau(x)=\tau_0(\operatorname{Norm}(x)).$
The descended characters retain core $\kappa$ and partitions $\lambda$, with torus parameters $\theta$ descended by norm. Thus $c$ fixes active source. Its core uses $\mathcal F$. For $c$, the fixed active torus is $\mathbb F_{q_0^e}^\times$. The original $q$-phase is the $r_1$th power of the $q_0$-phase. Since $(r_1,e)=1$, this identifies labels. Relabeling preserves $\gamma(1)$ and \eqref{eq:A-all-weight-degree-residue} unchanged.

For a testing element $x$ with inner part, \eqref{eq:A-all-weight-Shintani-traces} uses actual norm $\operatorname{Norm}(x)$. Core norms $k$ and $\ell'$-torus norms $t$ remain in factors. The source kills $t$. Thus centralizer correspondence preserves $D$ and Sylow data.

(ii) For $L$, let $x$ be the $\ell'$-element in \cite[Theorem 4.4]{NavarroSpath}, with $D\in\operatorname{Syl}_\ell(C_X(x))$, and put $y=\operatorname{Norm}(x)$. For $\chi_0,\tau_0$, base-block correspondence over $q_0$ gives
$\overline{u_{X_0}\chi_0(y)}
       =\overline{u_{V_0}\tau_0(y)},\;
 u_H=|H|_{\ell'}/\rho_H(1)_{\ell'}.$
The common height-zero defect gives $u_X/u_V=F_\chi(q)$ and $u_{X_0}/u_{V_0}=F_\chi(q_0)$. By \eqref{eq:A-all-weight-degree-residue}, $F_\chi(q),F_\chi(q_0)$ have equal residues. Thus \eqref{eq:A-all-weight-Shintani-traces} uses $u_{V_0}$ division and $u_V$ multiplication to give
\refstepcounter{equation}\label{eq:A-all-weight-pure-field-block-trace}$\overline{u_X\operatorname{tr}P_\chi(x)}
       =\overline{u_V\operatorname{tr}P_\tau(x)}.$
Thus the criterion gives each coefficient $S$ ordinary relations on pure-field $L$. The smaller-field characters $\chi_0,\tau_0$ retain core $\kappa$ and transported labels. Their blocks $B_0,b_0$ are matched base blocks for $D$ by classification and Brauer correspondence. No $L$ step uses AMN induction over $q_0$.
\end{proof}
\begin{lemma}\label{lem:linear-weight-field-graph-dade}
For $e>1$ and odd $\ell$, retain selected global/source/local $(\chi,\tau,\psi)$ models of Lemmas~\ref{lem:linear-weight-pure-field-kernel} and~\ref{lem:linear-weight-pure-field-block-trace}. For $K_0$, use the field/graph environment of $Q$.
\begin{itemize}
\item[(i)] For active base $A$, field/graph modulo inner phases sends $(k,\epsilon)$ to $p^k(-1)^\epsilon\bmod\langle q\rangle$. Its kernel $K$ is cyclic of $\ell'$-order. For even $e$, it is $K_0\times C_2$. For odd $e$, it is either $K_0$ or diagonal field/graph $K$ with $|K|=2|K_0|$. Actual Dade quotients lie in $K$.
\item[(ii)] The line $\lambda$ matching both blocks is trivial on $K_0$, extending as graph-sign power. Thus $\lambda$ preserves mixed pair $(\chi,\tau)$, central scalars and actual returns $h$. For each intermediate $V$ and inverse-factor coefficient $S$, the source/local composition over $V$ gives ordinary block identities on $V$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For active base $A$, field/graph modulo inner phases sends $(k,\epsilon)$ to $p^k(-1)^\epsilon\bmod\langle q\rangle$. Its kernel $K$ is cyclic of $\ell'$-order. If $e$ is even, $K=K_0\times C_2$, and $|K_0|$ is odd by $(|K_0|,e)=1$. If $e$ is odd, either $K=K_0$ or $K$ is diagonal cyclic with pure-field $K_0$ of index $2$. Actual Dade quotients lie in $K$ for every weight $w$, since representatives centralize $D$ after internal correction, hence $A$.

(ii) On a cyclic layer $C$, choose an actual $\ell'$-representative $x$ after removing common defect-$0$ core $\kappa$. The internal centralizer kernel is the $\ell$-group $Z(D)$, so Schur--Zassenhaus gives $x$. It fixes $A$ pointwise. By the pointwise-$A$ argument, $x$ acts trivially on $Q$. The active group is $Q\times C$, and locally it is $J\times C$. The defect-$0$ core block $B_\kappa$ has genuine cyclic extension $E$ and matrix factor $M$. Thus both sets $\mathcal B$ are free $\Irr(C)$-torsors. Harris--Kn\"orr and \cite[Proposition 3.9]{MuraiNormalBlocks} identify $C$-Dade layers and free covers.

Consequently $\lambda$ uniquely matches global/source extensions on $C$ at its highest layer. For sublayer $C'$, Brauer correspondence and twisting restrict $\lambda$ accordingly. By \eqref{eq:A-all-weight-pure-field-block-trace}, $\lambda|_{K_0}=1$. Thus $|K/K_0|\leq2$, so $\lambda$ extends as graph-sign power to $H$, the full field/graph environment.

Correct $\mathcal Q$ by genuine sign $\lambda$ valued in $\{1,-1\}$. Internally it is trivial. Each $\sigma$ from coefficient action fixes it. For $H$, the abelian field/graph quotient, $\lambda$ is invariant. Hence $\lambda$ preserves ordinary factor $\alpha$ and mixed comparisons of $(\chi,\tau)$, central scalars $z$ and actual returns $h$. The block identity holds on $C$ and its cyclic sublayers. Outside $C$, Dade vanishing and class sums on $C$ \cite[proof of Proposition 14.44]{Feitdraft} give the block relation on every $V$ for every coefficient $S$. Thus apply $\lambda$ on both $Q,J$ and compose block relations. Thus $(\chi,\tau)$ gives global-to-normalizer relation for $w$.
\end{proof}
\begin{lemma}\label{lem:linear-weight-one-period-principal}
Let $\ell$ be odd, with $\ell\mid q-1$ and $X=\mathrm{GL}_n(q)$. In the unipotent source for $e=1$, put $\kappa=\varnothing$, $r=0$, $w=n$, $A=((\mathbb F_q^\times)_\ell)^w$, $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$ and $D=A\rtimes P$. Then $Q=A\rtimes\mathfrak S_w$ and $J=A\rtimes N_{\mathfrak S_w}(P)$. The source/normalizer models for $D$ give the mixed correspondence at arbitrary $w$, with common centralizer scalars. For intermediate $V$, they satisfy ordinary block relations. Genuine $\ell'$-determinant twists retain values and returns $h$.
\end{lemma}
\begin{proof}
For later Jordan factors also take $e=1$. Here $\kappa$ is empty, $r=0$, $w=n$, $Q=A\rtimes\mathfrak S_w$ and $J=A\rtimes N_{\mathfrak S_w}(P)$. The maximal-abelian-subgroup argument for $A$ and actual calculation for $N_X(D)$ still apply for odd $\ell$. Moreover, colors have trivial phase group $1$. Over $K=\mathbb Q(\zeta_{\ell-1})$, use rational Specht and core-tower $K$-models. Thus identically numbered positions in $\mathfrak S_w$ give genuine restoring permutations in $N_{\mathfrak S_w}(P)$ and the same coefficient comparison.

For $w>0$, the subgroup $A^{\mathfrak S_w}$ is a nontrivial central $\ell$-subgroup. No nontrivial power automorphism of $A$ becomes inner, so the common $\theta$ gives identical global/local scalars on $A^{\mathfrak S_w}$. Thus the preceding $e>1$ assertion $A^W=1$ is not used here. The pointwise-$A$ automorphism group is still an $\ell$-group, so traces for $Q,J$ give their source relation. Moreover, in $X$, principal-block height-zero characters have $\ell'$-degree. The actual ordered model for $e=1$ supplies the mixed HC/Specht pair $(\chi,\tau)$. The unit ratio in \eqref{eq:A-all-weight-degree-residue} is $1$, and pure-field matching for $X$ and graph signs apply to $X$.

Thus all unipotent blocks of $X$, including the principal block for $e=1$, satisfy the mixed block relation for $w$ and odd nondefining $\ell$. Twist both models by genuine $\ell'$-determinant lines, with class values $v$ and actual returns $h$. Hence the correspondence for $X$ includes these twists and yields the $X$ correspondence used in Jordan construction for $X$. Special-linear descent for $\ell\mid q-1$ is carried out in Section~\ref{sec:linear-principal}.
\end{proof}

\begin{lemma}\label{lem:linear-weight-semisimple-centralizer}
Let $X=\mathrm{GL}_n(q)$ and $G=\mathrm{SL}_n(q)$, let odd $\ell$ be nondefining, and put $e=\operatorname{ord}_\ell(q)>1$ and $a=v_\ell(q^e-1)$. For a semisimple parameter with degrees $d_i$ and multiplicities $m_i=r_i+e_iw_i$, set $g_i=(e,d_i)$, $e_i=e/g_i$, $c_i=v_\ell(d_i)$, $a_i=a+c_i$, $f_i=e\ell^{c_i}$, $u_i=d_i/(g_i\ell^{c_i})$ and $R=\sum_i d_ir_i$. Let $A=\prod_i(C_{\ell^{a_i}})^{w_i}$ and $D=A\rtimes\prod_iP_i$, with $P_i\in\operatorname{Syl}_\ell(\mathfrak S_{w_i})$, in actual packet coordinates.
\begin{itemize}
\item[(i)] $D\le G$, and $A$ is the unique abelian subgroup of $D$ of maximum order. In particular, $A$ is characteristic in $D$.
\item[(ii)] $C_X(D)=\mathrm{GL}_R(q)\times\prod_i\prod_{\mathcal O\in\operatorname{Orb}(P_i)}\mathrm{GL}_{u_i}(q^{f_i})$ with the diagonal embeddings. If some $w_i>0$, then $\det C_X(D)=\mathbb F_q^\times$, $N_X(D)=N_G(D)C_X(D)$, and $N_X(D)/N_G(D)\cong\mathbb F_q^\times$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Return to $e>1$ and a semisimple parameter with degrees $d_i$ and multiplicities $m_i=r_i+e_iw_i$. For unrestricted $w_i$, use the source above. Put $a=v_\ell(q^e-1)$, $c_i=v_\ell(d_i)$, $a_i=a+c_i$, $A=\prod_i(C_{\ell^{a_i}})^{w_i}$ and $D=A\rtimes\prod_iP_i$, where $P_i\in\operatorname{Syl}_\ell(\mathfrak S_{w_i})$. These are defect groups for $X$ in packet coordinates. Since $\ell\nmid q-1$, the $\ell$-group $D$ lies in $\mathrm{SL}_n(q)$.

For unequal orders, the bound for $A$ still works. For abelian $H\leq D$ with image $U$, let $U_i$ be its image on the $i$th position set and $o_i$ its number of orbits. Then
$\log_\ell|H|\leq\sum_i a_io_i+\log_\ell|U|
       \leq\sum_i\left(a_io_i+
                         \frac{w_i-o_i}{\ell-1}\right).$
Indeed, $H\cap A$ is fixed by $U$, since $H$ is abelian and conjugation on $A$ depends only on image $U$. The $U_i$-fixed elements in the $i$th base are constant on its $o_i$ orbits, giving at most $\ell^{a_io_i}$ choices. The image $U$ embeds in $\prod_i U_i$. Moreover, on each orbit $\mathcal O$ of $U_i$, its image order divides $|\mathcal O|!$, so its valuation is at most $(|\mathcal O|-1)/(\ell-1)$. Summing on the orbits of $U_i$ bounds $|U_i|$ and hence $|U|$.

If $U\ne1$, at least one difference $w_i-o_i$ is positive. Since $a_i\geq1$ and $\ell$ is odd, the bound is below $\sum_i a_iw_i$. Otherwise $H\leq A$, with equality of orders only for $H=A$. Thus $A$ is the only abelian subgroup of $D$ of maximal order, so $A$ is characteristic in $D$. The estimate for $H$ requires no independence of images $U_i$.

(ii) For $g_i=(e,d_i)$, $f_i=e\ell^{c_i}$ and $u_i=d_i/(g_i\ell^{c_i})$, each active packet has dimension $f_iu_i=d_ie_i$. Hence centralizing $A$ and packet permutations gives
\refstepcounter{equation}\label{eq:A-general-weight-actual-centralizer}$C_X(D)=\mathrm{GL}_R(q)\times
     \prod_i\prod_{\mathcal O\in\operatorname{Orb}(P_i)}
                    \mathrm{GL}_{u_i}(q^{f_i}),
 \; R=\sum_i d_ir_i.$
Indeed, each active packet coordinate has $u_i$ copies of its irreducible $f_i$-dimensional module, with centralizer $\mathrm{GL}_{u_i}(q^{f_i})$. Distinct coordinates of $A$ act independently. Thus an $A$-centralizing map preserves packet summands. The $A$-fixed summand contributes $\mathrm{GL}_R(q)$. Commuting with $P_i$ forces identical matrices on each orbit $\mathcal O$. Thus \eqref{eq:A-general-weight-actual-centralizer} has diagonal embeddings. At $\mathcal O$, the factor acts diagonally with determinant $\operatorname{Norm}_{q^{f_i}/q}(\det_{q^{f_i}}g)^{|\mathcal O|}$. Norm and determinant are surjective, and $|\mathcal O|$ is an $\ell$-power, invertible on $\mathbb F_q^\times$. Any positive-weight orbit therefore gives $\det C_X(D)=\mathbb F_q^\times$.\label{eq:A-general-weight-det-surjective} Explicitly, for $c\in\mathbb F_q^\times$, choose $b$ with $b^{|\mathcal O|}=c$, then choose $g\in\mathrm{GL}_{u_i}(q^{f_i})$ whose determinant has norm $b$. Put this $g$ diagonally on $\mathcal O$ and identity elsewhere. This element of $C_X(D)$ has determinant $c$, and hence
$N_X(D)=N_{\mathrm{SL}_n(q)}(D)\,C_X(D),\;
 N_X(D)/N_{\mathrm{SL}_n(q)}(D)\cong\mathbb F_q^\times.$
For this centralizer the relevant central $\ell$-subgroup is $Z(D)=A^{\prod_iP_i}$, including when $D$ is nonabelian.
\end{proof}

\begin{lemma}\label{lem:linear-weight-semisimple-levi-transport}
Retain the semisimple packet, $D$ and $C_X(D)$ of Lemma~\ref{lem:linear-weight-semisimple-centralizer}, with unrestricted weights $w_i$. Let $\mathbf L^F=\prod_i\mathrm{GL}_{m_i}(q^{d_i})$, and use unipotent systems for $\mathbf L^F$ for all weights, including factors at $e_i=1$ and genuine determinant lines $\delta$.
\begin{itemize}
\item[(i)] For every finite $\ell$-subgroup $Q$ of $\mathbf L^F$, including nonabelian $Q$, the local-degree formula \eqref{eq:A-Levi-all-local-degrees} holds for $Q$, and lifting \eqref{eq:A-top-endomorphism-lift} applies to $Q$ under field/graph transports of $Q$ and Levi-normalizer transports. At $Q=D$ the local Morita comparison has endpoints $N_X(D)$ and $N_{\mathbf L^F}(D)$.
\item[(ii)] No field $\ell$-part enters a detecting layer $C$. Moreover, a correcting line $\Lambda$ and common finite central extension $E$ give identities on cyclic $\ell'$-layers at every intermediate $V$. The mixed pair $(\chi,\tau)$ has comparison with inverse-factor coefficient $T$ and coefficient action on $\ell$-power roots.
\end{itemize}
\end{lemma}
\begin{proof}
(i) The connected-centralizer Levi $\mathbf L$ has finite points $\prod_i\mathrm{GL}_{m_i}(q^{d_i})$. Therefore tensor the unipotent systems of $\mathbf L^F$ at arbitrary weights, including factors at $e_i=1$ with genuine determinant lines $\delta$. Thus restoration retains factor permutations and $\varphi$ field maps, with $h$ as internal one-dimensional returns. By \eqref{eq:A-source-tensor-cycle-trace}, $\mathbf L^F$ coefficients and mixed comparisons combine.

For $\ell$-subgroups $Q$ of this Levi, including nonabelian $Q$, formula \eqref{eq:A-Levi-all-local-degrees} holds, by semisimplicity away from $\ell$, coefficient twist and symmetric Hom multiplicities $\langle-,-\rangle$. These apply to arbitrary $Q$, and the formula for $Q$ is field/graph invariant on $Q$ and Levi-normalizers. Thus \eqref{eq:A-top-endomorphism-lift} holds for $Q$. Use Brauer-local Morita at $Q=D$, with endpoints $N_X(D)$ and $N_{\mathbf L^F}(D)$.

(ii) In the field/graph quotient $H$, use projective Morita normalization with group $1$ of transvections. By center residues, factor $\alpha$ has $\ell'$-order. Thus restriction to Sylow field $S$ removes units. The two $S$-field lines differ by $d$, which extends through the normal Hall $\ell'$-quotient as $\Lambda$. Thus $\Lambda^{-1}$ preserves blocks and coefficient action on $\ell$-power roots, restoring comparison.

The field $\ell$-part cannot enter a detecting layer $C$. Indeed, on characteristic $A$, internal compensation must meet the coordinate $\langle p\rangle/\langle q\rangle$ conditions independently. Increasing $a$ to $a_i$ and the phase period $e$ to $f_i$ leaves the same faithful field $\ell$-part in each coordinate quotient $C_i$. It cannot be removed by $N_X(A)$, and hence cannot be removed by $N_X(D)$. The cyclic detecting layers therefore have $\ell'$-order.

On the common extension for $\alpha$, average and split homotopy action on $C$. The Brauer square with radical-unit $H^1$ vanishing aligns actions. Thus opposite scalars $z$ cancel and coefficients descend. Thus $C$ satisfies class-sum block relations. After $\Lambda$, the mixed ratio is trivial on $S$ and hence $\ell'$-valued. Its residue is $1$ by Brauer theory, hence it is $1$. Thus the arbitrary-weight relation for $X$ uses the actual centralizer \eqref{eq:A-general-weight-actual-centralizer}.
\end{proof}

\begin{lemma}\label{lem:linear-weight-auxiliary-descent}
Retain $D$ and the semisimple packet, with $X=\mathrm{GL}_n(q)$ and $G=\mathrm{SL}_n(q)$ and mixed Levi pair $(\chi,\tau)$ of Lemmas~\ref{lem:linear-weight-semisimple-centralizer} and~\ref{lem:linear-weight-semisimple-levi-transport}, with $n\ge3$. Let $f$ be the corner of Lemma~\ref{lem:A-auxiliary-descent}, and $\Lambda$ be the line of Lemma~\ref{lem:linear-weight-semisimple-levi-transport}. Thus $D$ satisfies mixed block relation, including nonabelian $D$ via determinant coordinates and central extension $E$, with restoring. Its $D$-fixed matrix units and induction retain $\rho$ constituents, ordinary intermediate group $V$, inverse-factor coefficient $t$ and actual coefficient action. Thus $(\chi,\tau)$ transports through the common-center quotient $Z$.
\end{lemma}
\begin{proof}
Let $\alpha$ be the common finite $\ell'$-factor from Lemma~\ref{lem:linear-weight-semisimple-levi-transport}.
For the variety $Y$, its determinant coordinate and $D_\delta$ operators and raw comparisons apply for $D$, as do coefficient changes. For $D$, Brauer localization holds. Thus restoring for $D$ retains \eqref{eq:A-nonsplit-restoring-return}--\eqref{eq:A-nonsplit-aux-return}, possibly with noncentral $N_X(D)$ matrices. Thus the all-$Q$ degree formula gives homotopy stability for $D$ along restoring directions.

The group $T\rtimes E_{\mathrm{fg}}$ contains the inertia quotient, with $T$ of $\ell'$-order, a normal Hall $\ell'$-kernel and cyclic Sylow field quotient $F$. For $\mathbf L$, scalar restriction uses connected centralizer $C$ of general-linear type and commutator $L$. The source systems for $\mathbf L$ include field and permutation returns at $w$, and line returns. Thus $\alpha$, Sylow-line $\Lambda$ normalization and central $E$-extension block squares give $D$ its relation by residual mixed characters $\mu$.

By \eqref{eq:A-general-weight-det-surjective}, take $c_u\in C_X(D)$ for the matrix units $E_{uv}=c_ufc_v^{-1}$. They are $D$-fixed even for nonabelian $D$, so Brauer images give units $\overline E_{uv}$. Clifford induction on the full orbit $\mathcal O$ followed by the common $f$-corner retains every special-linear constituent $\rho$, ordinary intermediate group $V$ and inverse-factor coefficient $t$. The lift \eqref{eq:A-aux-fixed-corner-Galois} retains coefficient action on $f$. Finally transport $(\chi,\tau)$ through the action image and quotient $Z$.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:linear-unipotent-arbitrary-weight}.
For $e>1$, Lemmas~\ref{lem:linear-standard-defect-weight} and~\ref{lem:linear-unipotent-weight-normalizer} give defect $D$, normalizers and source groups. In particular $N_X(D)$ is the endpoint at every weight $w$. Lemma~\ref{lem:linear-weight-source-mixed-labels} supplies labels and mixed models $(\chi,\tau)$, while Lemma~\ref{lem:linear-weight-source-block-comparison} supplies the centralizer scalar $z$ and source-to-normalizer relation for $D$. By Lemma~\ref{lem:linear-weight-global-mixed-packet}, parameter $s$ has hook-content congruence for $(\chi,\tau)$ and labels for $s$, with the mixed relation. Kernel $K_0$ and source action follow by \ref{lem:linear-weight-pure-field-kernel}. For $F_\chi(q)$, \ref{lem:linear-weight-degree-residue} gives degree ratio and residue. By \ref{lem:linear-weight-pure-field-block-trace}, $C$ has Shintani/normalized trace comparison. By \ref{lem:linear-weight-field-graph-dade}, $e>1$ has correction yielding $N_X(D)$ relation, while $e=1$ uses source and genuine determinant twists $\delta$ from \ref{lem:linear-weight-one-period-principal}.

For a semisimple parameter $s$, Lemma~\ref{lem:linear-weight-semisimple-centralizer} gives the characteristic base $A$ and centralizer, including determinant surjectivity when $w>0$. Lemma~\ref{lem:linear-weight-semisimple-levi-transport} gives Levi transport and $\ell'$-Dade comparison. For $n\ge3$, Lemma~\ref{lem:linear-weight-auxiliary-descent} supplies the determinant corner $f$ and special-linear descent at weight $w$. Together with $e=1$, these comparisons give unipotent correspondence for $X$ with actual defect normalizer $N_X(D)$.
\end{proof}

\begin{proposition}\label{prop:linear-odd-nonsplit}
Let $n\geq3$, and let $\ell$ be odd with $\ell\nmid q(q-1)$. Then every $\ell$-block $B$ of $\mathrm{SL}_n(q)$, with defect group $D$, has full mixed correspondence with normalizer $N_{\mathrm{SL}_n(q)}(D)$. It includes every common central quotient $Z$.
\end{proposition}
\begin{proof}
For semisimple parameter $s$, use the unipotent blocks of $\mathrm{GL}_m(q^d)$ as source factors with determinant lines $\delta$. These include factors with $e_i=1$ and weights $w$. The base bound identifies normalizer $N_X(D)$, and \eqref{eq:A-general-weight-actual-centralizer} gives $C_X(D)$ without requiring abelian $D$. Thus local degrees for all $Q$ permit $\mathcal J$, Jordan complex with Brauer localization at $D$.

On each ordinary inertia group $I$, the common finite factor $\alpha$ and field-line correction $\Lambda$ give matching spaces. Each detecting layer $C$ has order prime to $\ell$, so its Brauer square gives $C$-block identities. The remaining mixed ratio $r$ has order prime to $\ell$ and residue $1$, hence $r=1$. The determinant operators and restoring returns $h$ retain these identities for $D$ in the auxiliary environment $A_0$, including block-moving determinant directions.

By \eqref{eq:A-general-weight-det-surjective}, $D$-fixed matrix units $E_{uv}$ are common. Apply \ref{lem:A-auxiliary-descent} to Clifford orbit $\mathcal O$. This retains every restriction constituent $\rho$ and inverse-factor coefficient $t$, so the conclusion holds on $N_{\mathrm{SL}_n(q)}(D)$. The same central character $\omega$ and action image give central quotients $Z$. For defect-$0$ and central-defect $D$ use the identity correspondence.
\end{proof}

\section{The principal block case}\label{sec:linear-principal}

\begin{lemma}\label{lem:linear-one-period-central-splitting-structure}
Let $n\geq3$, let $\ell$ be an odd divisor of $q-1$ with $\ell\nmid n$, and put $X=\mathrm{GL}_n(q)$, $G=\mathrm{SL}_n(q)$ and $Z=Z(X)_\ell$. For the one-period standard defect $D$, the following hold.
\begin{itemize}
\item[(i)] The $X$ splitting in \eqref{eq:A-one-period-central-splitting} is stable for $X$'s field and graph actions. Thus $D$ has the normalizer $N_X(D)$ split as below with canonical $Z$-trivial parent fibers.
\item[(ii)] Moreover, $A^0$ is the augmentation base, characteristic in $R$. Thus the stated $G$ determinant and normalizer data apply to $G$'s principal block.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Now assume $n\geq3$ and $\ell\nmid n$. Thus write $S=(\mathbb F_q^\times)_\ell$, $A'=(\mathbb F_q^\times)_{\ell'}$, $Z=Z(X)_\ell$ and $X^0=\det^{-1}(A')$. The determinant on $Z$ is the $n$th-power map onto $S$ and is an isomorphism because $\ell\nmid n$. Every $x\in X$ therefore has a unique central $z\in Z$ with $z^{-1}x\in X^0$. Thus $X$ has the actual stable splitting \refstepcounter{equation}\label{eq:A-one-period-central-splitting}$X=Z\times X^0, X^0/G\simeq A'$. For a block defect $D$ containing $Z$, put $R=D\cap G=D\cap X^0$. Then $D=Z\times R$ and $N_X(D)=N_X(R)=Z\times N_{X^0}(R)$. Each character of $G$ has a canonical $Z$-trivial parent fiber. For $Z$-character $\nu$, twist the parent by the unique $\ell$-power determinant line $\delta$ satisfying $\delta(z^n)=\nu(z)^{-1}$. Field, graph and coefficient actions transport $\delta$ naturally. Both systems preserve this common $Z$-fiber.

The central quotient preserves block $B$ and reduces its defect by $Z$. For intermediate groups, corrected actions on $Z$ and \eqref{eq:A-one-period-root-vector} preserve principal-block identities on $G$, as follows.

(ii) Write $D=A\rtimes P$ and $A^0=A\cap G$, so $R=A^0\rtimes P$. The central subgroup $Z$ lies in $A^U$ for every $U\leq P$, and its determinant maps onto $S$. Consequently $|(A^0)^U|=|A^U|/|Z|$ and $|A^0|=|A|/|Z|$. For abelian $H\leq R$ with nontrivial projection $U$, the earlier strict bound becomes $|H|\leq|(A^0)^U||U|=|A^U||U|/|Z|<|A|/|Z|=|A^0|$. For trivial projection, $H\leq A^0$ and equality of orders forces $H=A^0$. Thus $A^0$ is $R$'s unique largest abelian subgroup. $A^0$ is therefore characteristic. Removing $Z$ from $A^U$ and $A$ preserves strict inequality at arbitrary weight.

$C_X(D)$ orbit-diagonal determinants are $\ell$-power norms, surjective on $A'$. Thus removing the determinant $\ell$-part using \eqref{eq:A-one-period-central-splitting} gives $\det C_{X^0}(R)=A'$.\label{eq:A-one-period-residual-det} Thus auxiliary cyclic factors have order $|A'|$. Its character idempotent averages over an $\ell'$-group.

For principal blocks, take $A\simeq(C_{\ell^a})^n$, $a=v_\ell(q-1)$, and actual permutation $P\in\operatorname{Syl}_\ell(\mathfrak S_n)$. Let $D=A\rtimes P$, $R=A^0\rtimes P$, $N=N_X(D)$ and $N^0=N_{X^0}(R)$. The field and graph maps preserve $D,R,N,N^0$ and fix permutations. Thus $N\leq T\rtimes\mathfrak S_n$ by characteristic base for $T$, the full split torus.
\end{proof}
\begin{lemma}\label{lem:linear-one-period-root-vectors}
Let $n\geq3$, let $\ell$ be odd, let
$A=(\mathbb Z/\ell^a\mathbb Z)^n$, and let $A^0$ be its
coordinate-sum kernel. If $\pi\in\mathfrak S_n$ acts on $A^0$ as a
scalar $v\in(\mathbb Z/\ell^a\mathbb Z)^\times$, then $\pi=1$ and
$v=1$.
\end{lemma}
\begin{proof}
Identify $A$ with $(\mathbb Z/\ell^a\mathbb Z)^n$ and $A^0=\{x\in A\mid \sum_i x_i=0\}$. Thus the root-vector observation is
\refstepcounter{equation}\label{eq:A-one-period-root-vector}$\pi|_{A^0}=v\operatorname{Id}, 
 \pi\in\mathfrak S_n,  v\in(\mathbb Z/\ell^a\mathbb Z)^\times
  \Longrightarrow \pi=1, v=1.$
Indeed, every $e_i-e_j$ has support $\{i,j\}$, with opposite nonzero coefficients for odd $\ell$. Hence $\pi$ fixes every position when $n\geq3$, and the coefficients then give $v=1$. The argument uses $A^0$ before the scalar-line quotient.
\end{proof}
\begin{lemma}\label{lem:linear-one-period-coprime-rank-block}
For $G$, in the setting of Lemma~\ref{lem:linear-one-period-central-splitting-structure},
the $\ell\nmid n$ principal-block correspondence on $G$ has ordinary block relations for intermediate $J$ and inverse-factor coefficient relations for $V$ on the same mixed pair.
\end{lemma}
\begin{proof}
Now $\Gamma$ is actual field/graph inertia for $X$. Take the principal $X,N$ block pair $P_X,P_N$ on the $Z$-trivial fiber, common factors inflated from $Z$-quotient. For $\alpha\in\Gamma$, define $\alpha^\circ(z,x_0)=(z,\alpha(x_0))$ for $z\in Z$ and $x_0\in X^0$. This gives a genuine action on $Z\times X^0$. The original and corrected environments
$E^\circ=Z\times(X^0\rtimes\Gamma), 
 H^\circ=Z\times(N^0\rtimes\Gamma)$
have the same quotient by $Z$. Put the original matrices on $E^\circ/Z$. Both $P_X,P_N$ retain factors and mixed comparisons. Thus $G$ sees the same action. By \eqref{eq:A-one-period-root-vector}, corrected $D$ tests match the original tests. Thus $E^\circ,H^\circ$ satisfy block identities below.

For an $\ell'$-testing element $x\in H^\circ$ centralizing $D$, write $x=t\pi(\phi^h\gamma^\epsilon)^\circ$. On $A^0$ its action is the permutation $\pi$ times the scalar $v=p^h(-1)^\epsilon$. Equation \eqref{eq:A-one-period-root-vector} gives $\pi=1$ and $v=1$ modulo $\ell^a$. Thus the field/graph element fixes $Z$, so original and corrected actions on $X$ coincide for $x$ and its powers. For $x$, order, centralizer and Sylow condition match $X,N$ test data. Its associated matrices match $X,N$ tests. Hence
$\overline{\frac{|X|_{\ell'}\operatorname{tr}P_X(x)}{\chi(1)_{\ell'}}}
 =\overline{\frac{|N|_{\ell'}\operatorname{tr}P_N(x)}{\psi(1)_{\ell'}}}.$
Principal characters of $X,N$ have height zero and Sylow defect $D$. New centralizer-kernel elements centralize $D$, so their field/graph part fixes $Z$ and they lie in the original $X$ centralizer, sharing its scalar. For $E^\circ,H^\circ$, the unchanged ordinary factor and \cite[Theorem 4.4]{NavarroSpath} give $P_X,P_N$ the block identities for $G$ on this mixed pair.

Now $E^\circ$ has $Z$ as a central factor. Every intermediate $X$-containing group is $Z\times J_0$, and its actual normalizer of $D$ is $Z\times N_{J_0}(R)$. Thus its algebra is $\mathcal OZ\otimes_{\mathcal O}\mathcal OJ_0$. Since $\mathcal OZ$ has one block of defect $Z$, removing the common trivial $Z$ character preserves matrices and heights for $J_0$, with block-induction identity.

Centralizers are $Z\times C_{J_0}(R)$, and Brauer maps commute with $kZ$ augmentation. Each external ordinary coefficient $V$ is $Z$-trivial, so $V$ tensoring commutes with removing $Z$. The common quotient $X^0$ retains mixed coefficient action. Thus $X^0$ has corrected principal-block relations with $N^0$ as actual endpoint, including every intermediate $J$. Pointwise centrality of $Z$ permits simultaneous descent.

By \eqref{eq:A-one-period-residual-det}, $X^0=G C_{X^0}(R)$ and $R$ is Sylow in $X^0$. By Alperin--Dade \cite[Lemma 2.4]{RuhstorferSchaefferFryUnipotent}, principal blocks of $X^0$ and $G$ are in bijection. In the selected $Z$-trivial fiber, a nontrivial $A'$-determinant twist changes the $\ell'$-scalar semisimple label, so the parent $X^0$ block orbit is free. Thus every $\chi$ restriction is irreducible. Each $G$ principal-block character has a unique $X^0$ parent in this fiber.

Thus the $P$-orbit-constant $\ell'$-split torus shows surjectivity. An $\ell^k$ orbit gives the power map $u\mapsto u^{\ell^k}$ on $A'$, bijectively. Thus a nontrivial determinant line $\delta$ is nontrivial on the torus, moving $N^0$'s principal block. Since $N^0=N_G(R)C_{X^0}(R)$, the same theorem gives the $N^0$ local bijection.

For special-linear intermediate $J$ with $X^0\nleq J$, use \eqref{eq:A-det-auxiliary-groups} for $X^0/G=A'$. Choose cyclic $Z_{\mathrm{aux}}$ and an isomorphism $\iota\in\operatorname{Iso}(A',Z_{\mathrm{aux}})$, and let $T_{\mathrm{aux}}=\{t_j\}$ have order $|A'|$. Its action on $Z_{\mathrm{aux}}\times X^0$ is $t_j(z,x)=(z\iota(\det x)^j,x)$. Thus both auxiliary cyclic factors have $\ell'$-order. Now fix faithful $\xi\in\Irr(Z_{\mathrm{aux}})$ and $\eta\in\Irr(Z_{\mathrm{aux}}\times T_{\mathrm{aux}})$ with $\eta|_{Z_{\mathrm{aux}}}=\xi$ and $\eta|_{T_{\mathrm{aux}}}=1$. Global and local inertia groups are $(Z_{\mathrm{aux}}\times T_{\mathrm{aux}})\times G$ and $(Z_{\mathrm{aux}}\times T_{\mathrm{aux}})\times N_G(R)$, respectively. Local equality uses $\det C_{X^0}(R)=A'$. The $X^0$ parent-block orbit is free, so $T_{\mathrm{aux}}$ has trivial block stabilizer. For $T_{\mathrm{aux}}$, take the direct sum over whole $X^0$-block orbit. For the $T_{\mathrm{aux}}$ orbit, apply actual Fong--Reynolds induction. $t_j$ move components of $X^0$. Field/graph and coefficient actions move $t_j$ indices by actual determinant powers. Thus $t_j$ ordinary/mixed matrices transport jointly.

Put $f=e_\eta$ and choose $c_u\in C_{X^0}(R)$ with $\det c_u=u\in A'$ and $c_1=1$. As in \eqref{eq:A-aux-corner-base}--\eqref{eq:A-aux-matrix-algebras}, the conjugates $c_ufc_u^{-1}$ are pairwise orthogonal and sum to $e_\xi$. The elements $E_{uv}=c_ufc_v^{-1}$ satisfy $E_{uv}E_{st}=\delta_{v,s}E_{ut}$ and are fixed by $R$ on both sides. Thus $E_{uv}$ give the common $\operatorname{Mat}_{|A'|}$ factor. For any special-linear intermediate $J$, the auxiliary algebra and its $J$ local Brauer square have this factor. $f$-corners recover $J$'s group and local algebras, including $X^0\nleq J$, after upward induction over the whole $X^0$ parent-block orbit.

Taking the $f$ corner preserves all $G,M$ coefficients and mixed transports. Thus $\mathcal H_\ell$ action is recovered from $f$ by auxiliary Galois transport without requiring $\xi$ fixed separately. Since $Z$ acts trivially by conjugation on $G$, $X^0$ supplies the same diagonal action as $X$, and field/graph correction on $G$ is original. Thus usual $\mathrm{SL}_n(q)$ covers inherit principal-block relations for $n\geq3$, odd $\ell\mid q-1$ and $\ell\nmid n$.

The root-vector test, however, uses $A^0$ as the full split augmentation base. $A^0$ need not occur in semisimple sources. $\ell\mid n$, moreover, makes the determinant on $Z$ noninvertible. The later one-period $X$ sources and Norm-kernel methods address $\ell\mid n$ and general semisimple cases. Moreover, neither $X$ construction follows from $Z\times X^0$.
\end{proof}
\begin{lemma}\label{lem:linear-one-period-divisible-rank-normalizer}
Let $n\geq3$, let $\ell$ be an odd divisor of both $q-1$ and $n$,
and put $G=\mathrm{SL}_n(q)$. For $R$ and $Z(G)_\ell$, the following hold.
\begin{itemize}
\item[(i)] Outside \eqref{eq:A-Hessian-parameter}, $A^0$ is characteristic in $R$, with actual quotient \eqref{eq:A-augmentation-actual-local-quotient} for $N_G(R)$.
\item[(ii)] For every $n$ in these parameters, including \eqref{eq:A-Hessian-parameter}, the central $\ell$-scalars satisfy \eqref{eq:A-one-period-center-in-derived} in $R'$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Assume now $\ell\mid n$, still with $n\geq3$ and $\ell$ odd dividing $q-1$. Put $a=v_\ell(q-1)$ and use the split coordinates
\[
 A=(C_{\ell^a})^n, 
 A^0=\{(x_i)\in A\mid\sum_i x_i=0\}, 
 D=A\rtimes P,  R=A^0\rtimes P,
\]
where $P\in\operatorname{Syl}_\ell(\mathfrak S_n)$. Thus $\det|_Z$ is noninvertible and \eqref{eq:A-one-period-central-splitting} fails for $Z$.

For an abelian $H\leq R$, let $U$ be its projection to $P$ and $o$ the number of $U$-orbits. Since $H\cap A^0\leq(A^0)^U$, one has
$|H|\leq|(A^0)^U||U|, 
 v_\ell(|U|)\leq(n-o)/(\ell-1).$
If $U\ne1$ fixes a position, the sum on $A^U$ is surjective, so $|(A^0)^U|=\ell^{a(o-1)}$. Since $n-o>0$ and $\ell$ is odd, it follows that
$v_\ell(|H|)\leq a(o-1)+(n-o)/(\ell-1)<a(n-1).$
If $U$ fixes no position, each $U$-orbit has size at least $\ell$. Thus $n-o\geq n(\ell-1)/\ell$, and $|(A^0)^U|\leq\ell^{ao}$ gives
$v_\ell(|A^0|)-v_\ell(|H|)
 \geq\left(a-\frac1{\ell-1}\right)(n-o)-a.$
For $n=\ell$, this is at least $a(\ell-2)-1$, positive except for $\ell=3,a=1$. For $n>\ell$, divisibility by $\ell$ gives $n\geq2\ell$ and the bound is positive. Finally $U=1$ forces $H\leq A^0$, with equality of orders only for $H=A^0$. Thus $A^0$ is $R$'s unique largest abelian subgroup outside $(n,\ell,a)=(3,3,1)$.\label{eq:A-Hessian-parameter} It is therefore characteristic in $R$. The actual $R$ normalizer is treated below for $(n,\ell,a)=(3,3,1)$.

Moreover, on the natural space, $A^0$ has distinct coordinate weights. A vector $e_i-e_k$ with a third position $k$ distinguishes $i,j$. Hence $C_X(A^0)=T$ and $N_X(A^0)=T\rtimes\mathfrak S_n$. Outside \eqref{eq:A-Hessian-parameter}, the actual $N_G(R)$ lies in $M^0=(T\rtimes\mathfrak S_n)\cap G$. With $K=T_{\ell'}\cap G$, its principal source quotient is $M^0/K\simeq Q^0=A^0\rtimes\mathfrak S_n$. For odd $\pi$, a determinant $-1$ correction comes from $T_{\ell'}$ before quotienting. Its return lies in $K$.

An actual monomial $t\pi$ normalizes $R$ precisely when
$\pi\in N_{\mathfrak S_n}(P), 
 t_{\ell'}\in(T_{\ell'})^P,  t_\ell\in A^0,
  \det(t_{\ell'})\operatorname{sgn}(\pi)=1.$
The orbit lengths of $P$ are $\ell$-powers, so $(T_{\ell'})^P$ has surjective determinant on $(\mathbb F_q^\times)_{\ell'}$. Thus the correction works. Put $K_N=(T_{\ell'})^P\cap G$. The actual local quotient is
\refstepcounter{equation}\label{eq:A-augmentation-actual-local-quotient}$N_G(R)/K_N\simeq J^0=A^0\rtimes N_{\mathfrak S_n}(P)
                 =N_{Q^0}(R).$
Thus both $K,K_N$ are normal $\ell'$-groups. Thus trivial idempotents remove $K,K_N$. Moreover, the faithful $Q^0$ permutation action gives $C_{Q^0}(A^0)=A^0$, and the source calculation gives one $\ell$-block for each of $Q^0,J^0$.

(ii) Moreover, the central $Z(G)_\ell$ lies in the Sylow commutator. If $z$ has order $\ell^{\min(a,v_\ell(n))}$, every standard Sylow orbit of length $L=\ell^k$ has $Lz=0$. On that $L$-orbit, use its full cycle and $v=(0,z,2z,\ldots,(L-1)z)$. Its sum is $zL(L-1)/2=0$, so the vector belongs to $A^0$. Its cycle commutator is constant $\pm z$ per orbit. Multiplying orbits gives
\refstepcounter{equation}\label{eq:A-one-period-center-in-derived}$Z(G)_\ell\leq[A^0,P]\leq R'.$
Thus an $\ell'$-degree source or local character $\chi$ kills this center. Its scalar $\omega$ has $\ell$-power order, while $\chi(1)$ and determinant on commutators force $\omega$ to have $\ell'$-order. The global perfect $G$ has the same property. Moreover, at \eqref{eq:A-Hessian-parameter}, $R'=Z(R)$ and this still holds. Thus $G,R$ have the identified common character kernel.
\end{proof}
\begin{lemma}\label{lem:linear-one-period-affine-source-block}
$Q^0$ is the principal affine source for $R$ in Lemma~\ref{lem:linear-one-period-divisible-rank-normalizer}, outside \eqref{eq:A-Hessian-parameter}, with actual quotient $J^0$.
\begin{itemize}
\item[(i)] For $\theta\in\Irr(A^0)$, affine inertia and height-$0$ labels for $Q^0$ satisfy split and degree conditions, including $X$ parents of positive height.
\item[(ii)] Moreover, the $Q^0,J^0$ common mixed pair has $J$ ordinary intermediate-block and $V$ inverse-factor relations at $N_G(R)$.
\end{itemize}
\end{lemma}
\begin{lemma}\label{lem:linear-one-period-affine-inertia-degrees}
Retain $Q^0$ with notation from Lemma~\ref{lem:linear-one-period-divisible-rank-normalizer}, outside \eqref{eq:A-Hessian-parameter}. For $\theta=[c]\in\Irr(A^0)$, its $Q^0$ inertia splits as in \eqref{eq:A-affine-inertia-split}. For $\theta$, induced characters have displayed degrees. For $\theta$, positive-height $X$ parents and height-$0$ affine fibres satisfy translation-period bounds.
\end{lemma}
\begin{proof}
$A^0$ characters are tuples modulo constants, with $\Irr(A^0)\simeq(\mathbb Z/\ell^a\mathbb Z)^n/\langle(1,\ldots,1)\rangle$. For $\theta=[c]$, put $W_c=\{\pi\in\mathfrak S_n\mid\pi c=c+b_\pi(1,\ldots,1)\}$. For $\pi$, the unique $b_\pi$ defines a homomorphism onto translation subgroup $B$ preserving the color multiset. If $m_u$ is the multiplicity of color $u$, its kernel is $W_0=\prod_u\mathfrak S_{m_u}$. Let $|B|=r_1=\ell^b$. The $B$-orbits have equal multiplicities. Thus matching $m_u$ positions yields a section of order $r_1$. Thus $W_c=W_0\rtimes C_{r_1}$.\label{eq:A-affine-inertia-split} This section has determinant $1$ since $r_1$ is odd. The permutation correction for $W_c$ remains.

On each $B$-orbit, number positions of color $u$ by $1,\ldots,m_u$. A generator of $B$ sends $(u,j)$ to $(u+b,j)$. This permutation has order $r_1$ and conjugates $\mathfrak S_{m_u}$ to the factor at $u+b$. Thus \eqref{eq:A-affine-inertia-split} has odd $B$ cycles.

Extend $\theta$ canonically by one on $W_c$, writing $\widehat\theta(a\pi)=\theta(a)$. The corresponding character of $Q^0$ is
$\gamma_{\theta,\eta}
 =\operatorname{Ind}_{A^0\rtimes W_c}^{Q^0}
       (\widehat\theta\otimes\eta),  \gamma_{\theta,\eta}(1)=|\mathfrak S_n|/|W_c|\eta(1).$
Since $|W_c|=r_1\prod_u m_u!$, the induced source character has $\ell'$-degree exactly when its coefficient $\eta\in\Irr(W_c)$ has $\ell'$-degree and
\refstepcounter{equation}\label{eq:A-affine-degree-budget}$v_\ell(n!)-\sum_u v_\ell(m_u!)-v_\ell(r_1)=0.$
Clifford orbit lengths over $W_0$ are $\ell$-powers, so the $W_0$ Specht tensor is invariant under $C_{r_1}$. The coefficients have the form $\eta=\widehat\eta_0\otimes\xi$ for $\xi\in\Irr(C_{r_1})$, where $\widehat\eta_0$ is a genuine tensor-permutation extension. $B$-orbits therefore have identical Specht factors. $C_{r_1}$ permutation implements the section, returning $1$. Every $\xi$ is retained.

The $X$ monomial parent for $c$ has inertia $W_0$, since $c$ must be fixed. Its index is $r_1$ times the index for $W_c$. On $Q^0$, restriction splits into $r_1$ constituents indexed by $\xi$, with $r_1$ determinant self-twists. Thus for $r_1>1$, the $X$ parent has positive height. Its $Q^0$ constituents have $\ell'$-degree. These $X$ parents appear in \cite[Lemma 3.21 and Proposition 3.22]{GMdraft}.

Now suppose $b>0$ in \eqref{eq:A-affine-inertia-split}. Choose one representative per orbit $\mathcal O$ of multiplicity $m_{\mathcal O}$, and set
$M=\sum_{\mathcal O}m_{\mathcal O}, 
 S=\sum_{\mathcal O}s_\ell(m_{\mathcal O}),  n=\ell^bM.$
Thus each translation orbit contains $\ell^b$ colors of equal multiplicity. Legendre's $v_\ell(N!)=(N-s_\ell(N))/(\ell-1)$ applies to the index in \eqref{eq:A-affine-degree-budget}. Since $s_\ell(\ell^bM)=s_\ell(M)$, this gives
$v_\ell(n!)-\sum_u v_\ell(m_u!)
 =\frac{\ell^bS-s_\ell(M)}{\ell-1}.$
Thus the degree condition becomes $(\ell^b S-s_\ell(M))/(\ell-1)=b$. Since $s_\ell(M)\leq S$ and $S\geq1$, its left side is at least $S(1+\ell+\cdots+\ell^{b-1})$. For $b\geq2$ this exceeds $b$. For $b=1$ it forces $S=1$ and $s_\ell(M)=1$. Consequently the nontrivial-period case is
\refstepcounter{equation}\label{eq:A-affine-period-collapse}$r_1=\ell,  m=\ell^k,  n=\ell^{k+1},$
with one translation orbit of $\ell$ colors, each of multiplicity $m$. Translate the orbit to $B$, the unique subgroup of order $\ell$. Conversely these data satisfy \eqref{eq:A-affine-degree-budget}.
\end{proof}
\begin{proof}[Proof of Lemma~\ref{lem:linear-one-period-affine-source-block}]
(i) Lemma~\ref{lem:linear-one-period-affine-inertia-degrees} gives $W_c$ split inertia and degree conditions. Thus $r_1$ notation is retained for nontrivial period.

(ii) $W_c=\mathfrak S_m^\ell\rtimes C_\ell$ and $\eta_0=\chi_\lambda^{\otimes\ell}$. Moreover, $\ell'$-degree characters of $\mathfrak S_m$ with $m=\ell^k$ are exactly its $m$ hooks. Their $k$-level core tower has one box. $\binom{m-1}j$ hook degrees are prime to $\ell$ by Lucas' formula. For $k=0$, corresponding groups for $m$ and coefficient spaces are trivial. $n$ not a pure $\ell$-power implies trivial translation period for $\ell'$-degree labels.

Let $H_m=N_{\mathfrak S_m}(P_m)=P_m\rtimes C_m$ in the standard coordinates, where $C_m\simeq(C_{\ell-1})^k$ and $H_m/P_m'\simeq(C_\ell\rtimes C_{\ell-1})^k$. Now for nontrivial period choose $P=P_m^\ell\rtimes\langle c\rangle$. A base element normalizes $P$ precisely when its $\ell$ entries lie in $H_m$ and have the same $C_m$-coset. Its commutator with $c$ must lie in $P_m^\ell$. Therefore the actual normalizer $L_c$ and quotient are
\refstepcounter{equation}\label{eq:A-affine-true-normalizer}$L_c=N_{W_c}(P)=P\rtimes\Delta C_m,
   L_c/P'\simeq(H_m/P_m')\times C_\ell.$
The $L_c/P'$ map multiplies base coordinates in $P_m/P_m'$ and keeps top-cycle exponent. Its $P'$ kernel is generated by separate $P_m'$ and cycle commutators. Thus \eqref{eq:A-affine-true-normalizer} uses actual $L_c$.

Use fixed sign-compatible $F_m$ with $F_m(\chi_\lambda)=\beta_\lambda$. The coefficient pairing, including every $\xi$, is
$\widehat{\chi_\lambda^{\otimes\ell}}\otimes\xi
 \longmapsto
 \operatorname{Infl}_{L_c/P'}^{L_c}(\beta_\lambda\otimes\xi),
  \xi\in\Irr(C_\ell).$
For a matrix model $B_\lambda$ over $\mathbb Q(\zeta_{\ell-1})$, its local matrix at $((x_i),h,c^j)$ is
\refstepcounter{equation}\label{eq:A-affine-local-fiber-matrix}$\left(\prod_i B_\lambda(x_i)\right)B_\lambda(h)\xi(c)^j.$
Factorization through $P_m/P_m'$ makes base matrices commute. Thus $B_\lambda$ gives an ordinary representation for every $\xi$. Globally $c$ acts by $\xi(c)$ times genuine cyclic tensor permutation. Both $c$ actions have $c^\ell=1$ and use the same return.

For $t=v u_\sigma$, take a mixed power/coefficient transporter. $t$ multiplies the $\ell$ colors, fixing common positions and giving $w_t\in N_{\mathfrak S_n}(P)$ with
$w_tw_s=w_{ts},  w_tcw_t^{-1}=c^t,
   w_t|_{\Delta C_m}=1.$
Use the $w_t$ tensor permutation globally and identity on $B_\lambda$ locally. By \eqref{eq:A-affine-local-fiber-matrix}, its $B_\lambda$ base product is order-independent. Thus $\xi^{u_\sigma}$ arises first from coefficient action. Restoring $c$ gives $\xi^{u_\sigma/t}=\xi^{v^{-1}}$. Thus pure coefficient action preserves $\xi$ by compensation, without fixing individual $\ell$th roots. The other $\sigma$ matrices lie in $\mathbb Q(\zeta_{\ell-1})$. Both sides may take ordinary factor $1$ and share mixed comparisons.

For $r_1=1$, the affine restoring constant $b_t$ is unique and satisfies $b_{ts}=b_t+t b_s$. Moving $(u,k)$ by $u\mapsto tu+b_t$ gives strict $P$-restoring permutations in shared coordinates. Tensoring $F_{m_u}$ models on both sides gives the $Q^0,J^0$ genuine mixed construction. If two $P$-fixed colors are conjugate, Sylow $P$ conjugacy inside inertia picks $w\in N_{\mathfrak S_n}(P)$ connecting them. Hence the $P$-pairing is coordinate-independent.

For $Q^0$ in its ordinary power environment, an $\ell'$-testing element centralizing $R$ fixes $A^0$ pointwise. As $C_{Q^0}(A^0)=A^0$, preceding function-valued argument makes an $A^0$-pointwise automorphism an $\ell$-element. The testing element therefore centralizes $Q^0$. By \eqref{eq:A-one-period-root-vector}, an inner power action has $1$ as power and trivial internal permutation. $Q^0,J^0$ models use the same $\theta$ on the remaining center, and $Q^0,J^0$ share strict kernel action. Thus $z$ is their common scalar.

By \cite[Theorem 4.4]{NavarroSpath}, $|Q^0|_{\ell'}z$ and $|J^0|_{\ell'}z$ are normalized traces. Residues agree since $|Q^0|/|J^0|$, a Sylow number, is $1$ modulo $\ell$. Thus for intermediate $J$ and ordinary coefficients $V$, the $\theta$ pair satisfies ordinary $J$ block and $V$ inverse-factor conditions. For $Q^0,J^0$, inflation through trivial normal $\ell'$-torus components preserves $Q^0,J^0$'s actual Brauer square and $\beta_p,\beta_{-1}$ field/graph images. Outside \eqref{eq:A-Hessian-parameter}, the $Q^0,J^0$ source/actual-normalizer relation follows. For $\varepsilon$ a needed global graph sign, $Q^0,J^0$ use $\varepsilon$ simultaneously, preserving the relation.
\end{proof}
\begin{lemma}\label{lem:linear-one-period-parent-fiber-block}
Let $n\geq3$ and let $\ell$ be an odd divisor of $q-1$. Outside \eqref{eq:A-Hessian-parameter}, use the source and local $X,N$ systems of Lemmas~\ref{lem:linear-one-period-coprime-rank-block} and \ref{lem:linear-one-period-affine-source-block}, for $n$, as applicable. For $\chi,\tau$, the following hold.
\begin{itemize}
\item[(i)] Their principal-block $X$ parent construction retains the specified $X$ parents of positive height and all $X$ restriction fibers.
\item[(ii)] For every intermediate group $J$, the matched $\chi,\tau$ eigenspace models satisfy ordinary $J$ block relations and the $\chi,\tau$ inverse-factor relation for every coefficient $c$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Set $X^0=\det^{-1}((\mathbb F_q^\times)_{\ell'})$ for all $n$ in the one-period principal case. $\ell'$-torus elements constant on orbits give $\det C_{X^0}(R)=(\mathbb F_q^\times)_{\ell'}$, hence $X^0=G C_{X^0}(R)$. For $G$, Alperin--Dade restricts $X^0$ principal blocks bijectively. The cyclic $\ell$-group quotient $X/X^0$ has one block over that $X^0$ principal block. Thus every principal-block $\ell'$-degree character $\chi$ of $G$ has a principal-block parent $\widetilde\chi$ of $X$.

By \cite[Lemma 3.21]{GMdraft}, the $\widetilde\chi$ split-parent construction pairs it with $\widetilde\tau$ as specified monomial source parent. Thus $r_1$ is their determinant self-twist order. $\widetilde\chi,\widetilde\tau$ have complete restriction fibers with \refstepcounter{equation}\label{eq:A-one-period-parent-height}$\widetilde\chi(1)=r_1\chi(1), \widetilde\tau(1)=r_1\tau(1), r_1\in\{1,\ell\}$. The nontrivial $r_1=\ell$ case is \eqref{eq:A-affine-period-collapse}, with parent height $1$. For $\widetilde\chi,\widetilde\tau$, \cite[Proposition 3.22]{GMdraft} gives rank-one cusp formulas for $r_1=\ell$ and HC/Hom operator formulas. $\widetilde\chi,\widetilde\tau$ share the resulting mixed central relation. $r_1=1$ has the height-zero $X$ correspondence. For $r_1=\ell$, consider the ordinary block step.

For $Q_0\equiv1\pmod\ell$ and color partitions $\lambda_u$, the order-to-degree ratio is $F(Q_0)=Q_0^C\prod_u\prod_{h\in H(\lambda_u)}\frac{Q_0^h-1}{h(Q_0-1)}\in1+\ell\mathbb Z_\ell$. The expansion in \eqref{eq:A-all-weight-unit-ratio} proves the $F(Q_0)$ assertion for arbitrary hooks, including $\widetilde\chi,\widetilde\tau$ of height $1$. On a pure-field $q=q_0^d$ cyclic Dade layer, the $q$ rank-one cusp models and $q$ Specht models satisfy $q/q_0$ norm trace identities by \cite[Theorem 4.3.1]{BonnafeShintani}. The descended $\widetilde\chi,\widetilde\tau$ labels have height $1$.

Thus write $h=1$ for their common height, with $a_X(Q_0)=\frac{|X(Q_0)|_{\ell'}}{\ell^h\widetilde\chi_{Q_0}(1)_{\ell'}}$ and $a_V(Q_0)=\frac{|V(Q_0)|_{\ell'}}{\ell^h\widetilde\tau_{Q_0}(1)_{\ell'}}$. The factors $a_X,a_V$ need not be integral units, but $a_X/a_V=F(Q_0)$ and $a_V(q)/a_V(q_0)$ is a unit. By \cite[Lemma 4.3 and Theorem 4.4]{NavarroSpath}, $q_0$ has an integral trace identity. Multiply $a_V(q)/a_V(q_0)$ into it and use $F(q)/F(q_0)\equiv1$ with $q/q_0$ norm traces. Thus the $\widetilde\chi,\widetilde\tau$ parent trace identity over $q$ requires no division by $\ell$ in the residue equation for $q$.

The source cyclic covering blocks for $V$ remain free torsors independently of $h$. Their unique correction line $L$ is trivial on pure fields by $q/q_0$ trace identities. Thus $L$ restricts the full ordinary graph sign $\varepsilon$ elsewhere. Tensoring by $\varepsilon$ preserves mixed comparisons for $\widetilde\chi,\widetilde\tau$. By cyclic Dade, each intermediate $J$ has the parent block relation for $J$ and every coefficient $c$. The additional $X$ parents are the split height-one $\widetilde\chi,\widetilde\tau$ parents in \eqref{eq:A-one-period-parent-height}.
(ii) Let $\delta$ be a determinant line of order $r_1$, with self-twist operator $C$ normalized by $C\rho(g)C^{-1}=\delta(\det g)\rho(g)$ and $C^{r_1}=1$. Its $r_1$ eigenspaces afford restriction constituents for $G$. Suppose an $\ell'$-testing element $x$ stabilizes the parent and $\delta$, centralizes the full toral $A$, and satisfies $\delta(\det A)=\mu_{r_1}$. Then $P(x)CP(x)^{-1}=uC$ with $u^{r_1}=1$. The $\ell'$-order of $x$ also gives $u^{|x|}=1$, so $u=1$. $A$ elements commute with $P(x)$ and transitively move $C$ eigenspaces by self-twist. Hence their $x$ traces are equal, and \refstepcounter{equation}\label{eq:A-one-period-equal-fiber-traces}$\operatorname{tr}P_{\widetilde\chi}(x)=r_1\operatorname{tr}P_\chi^{\mathrm{raw}}(x)$. The source $\widetilde\tau$ has the same property. By \eqref{eq:A-one-period-parent-height} and $\ell^{\operatorname{ht}(\widetilde\chi)}=r_1$, this gives the characteristic-zero cancellation $\frac{\operatorname{tr}P_{\widetilde\chi}(x)}{\ell^{\operatorname{ht}(\widetilde\chi)}\widetilde\chi(1)_{\ell'}}=\frac{\operatorname{tr}P_\chi^{\mathrm{raw}}(x)}{\chi(1)}$. The factor $r_1$ cancels in characteristic zero before the $x$ modular trace comparison.
For $G$, each actual non-Hessian test $x$ has these properties. Write it in $V\rtimes\Gamma$ as $x=t\pi\phi^h\gamma^\epsilon$. Since $x$ centralizes $R$, its action on $A^0$ is trivial. Thus \eqref{eq:A-one-period-root-vector} forces $\pi=1$ and $p^h(-1)^\epsilon=1$ modulo $\ell^a$. Thus $x$ centralizes $A$ and $P$, hence the Sylow subgroup $D$ of $X$. $x$ fixes each color, partition and $\delta$ self-twist parameter, while $\delta(\det A)=\mu_{r_1}$. Thus apply \eqref{eq:A-one-period-equal-fiber-traces} to the $\widetilde\chi,\widetilde\tau$ parent identity and cancel its common $\ell'$-factor $|(\mathbb F_q^\times)_{\ell'}|$ from the $G,M^0$ group orders. This gives $\overline{\frac{|G|_{\ell'}\operatorname{tr}P_\chi^{\mathrm{raw}}(x)}{\chi(1)}}=\overline{\frac{|M^0|_{\ell'}\operatorname{tr}P_\tau^{\mathrm{raw}}(x)}{\tau(1)}}$. The final GM Hom model for $\chi,\tau$ can differ from both raw $\chi,\tau$ matrices by the same scalar $z$. The common $z$ is a finite-order unit. Thus $\chi,\tau$ satisfy the identity with fixed $\chi,\tau$ common factors, mixed comparisons and fixed $\chi,\tau$ centralizer scalars. For $J$, the sufficient direction of \cite[Theorem 4.4]{NavarroSpath} gives $J$ intermediate groups, including diagonal $\ell$-layers and every coefficient $c$. Composing with the $V$ affine source relation gives the $G$ mixed block relation outside \eqref{eq:A-Hessian-parameter}. This retains $X$ parents of height $>0$ and cyclic constituents.
\end{proof}
\begin{proposition}\label{prop:linear-principal-nonHessian}
Now let $n\geq3$ and let $\ell$ be an odd divisor of $q-1$. Outside \eqref{eq:A-Hessian-parameter}, the following hold for $G=\mathrm{SL}_n(q)$.
\begin{itemize}
\item[(i)] The principal block of $G$ has the mixed block correspondence with $N_G(D)$.
\item[(ii)] Moreover, the $G$ central splitting and characteristic $G$ augmentation base, and the $G$ affine source construction, retain full $G$ determinant fibers. These include positive-height $X$ parents with height-zero $G$ restriction constituents.
\item[(iii)] Thus the same associated $\chi,\tau$ pair satisfies every $J$ ordinary block and coefficient relation.
\end{itemize}
\end{proposition}
\begin{proof}
(i) Let $\ell\mid q-1$, with $\ell$ odd. The $X$ Jordan construction still uses arbitrary-weight $X$ unipotent sources and the common $X$ projective Morita argument without an auxiliary $X$ determinant group. Thus in its degree-$d_i$ factors the active parameters are $a_i=v_\ell(q-1)+v_\ell(d_i)$, $f_i=\ell^{v_\ell(d_i)}$ and $e_i=1$. The full field $\ell$-part remains faithful modulo internal phases. $X$ Dade detecting layers therefore have $\ell'$-order. The all-$Q$ local-degree and actual $X$ Brauer constructions remain available. Thus $X$ has the one-period correspondence. For $G$ descent, the construction below treats the $\ell$-part of $\mathrm{GL}_n(q)/\mathrm{SL}_n(q)$ through the $X$ central splitting \eqref{eq:A-one-period-central-splitting} and the $G$ corrected root-vector comparison \eqref{eq:A-one-period-root-vector}.
If $\ell\nmid n$, apply Lemmas~\ref{lem:linear-one-period-central-splitting-structure} and \ref{lem:linear-one-period-coprime-rank-block}. If $\ell\mid n$, use Lemmas~\ref{lem:linear-one-period-divisible-rank-normalizer} and \ref{lem:linear-one-period-affine-source-block}, outside \eqref{eq:A-Hessian-parameter}.

(ii) For $G$, Lemma~\ref{lem:linear-one-period-parent-fiber-block} gives the determinant fibers, including $X$ parents of positive height.

(iii) For $\chi,\tau$, apply Lemma~\ref{lem:linear-one-period-parent-fiber-block} to the actual $G$ tests of this mixed pair.
\end{proof}

\section{Blocks and Hessian subgroups}\label{sec:linear-hessian}

\begin{lemma}\label{lem:linear-hessian-extraspecial-normalizer}
At \eqref{eq:A-Hessian-parameter}, let $G=\mathrm{SL}_3(q)$ and $R\leq G$ be the clock-shift subgroup. Then $R$ is extraspecial of order $3^3$ and exponent $3$, and $N_G(R)$ is as in \eqref{eq:A-Hessian-actual-normalizer}.
\end{lemma}
\begin{proof}
Let $\zeta\in\mathbb F_q$ have order $3$ and define $C=\operatorname{diag}(1,\zeta,\zeta^2)$, $Y(e_i)=e_{i+1}$ and $R=\langle C,Y,\zeta I\rangle$. Then $R$ is extraspecial of order $3^3$ and exponent $3$, and is a Sylow subgroup of $G=\mathrm{SL}_3(q)$. The natural $R$ representation is absolutely irreducible, since $C$ has three distinct eigenspaces and $Y$ permutes them transitively. Therefore $C_{\mathrm{GL}_3(q)}(R)=\mathbb F_q^\times$. The commutator form on $R/Z(R)$ embeds the normalizer modulo scalars and $R$ in $\mathrm{SL}_2(3)$.

For the reverse inclusion put $t=\zeta-\zeta^2$, so $t^2=-3\ne0$, and use $\mathcal F=t^{-1}(\zeta^{ij})_{0\leq i,j\leq2}$ and $\mathcal U=\operatorname{diag}(1,\zeta,\zeta)$. Conjugation by $\mathcal F$ gives Fourier interchange, while $\mathcal U$ gives a nontrivial shear, generating $\mathrm{SL}_2(3)$ on $R/Z(R)$. The raw Fourier determinant is $-3t=t^3$, so $\det\mathcal F=1$, while $\det\mathcal U=\zeta^2$. Thus determinant modulo cubes maps $\mathrm{SL}_2(3)$ nontrivially to $C_3$, since $v_3(q-1)=1$. Its kernel is $Q_8$. A $Q_8$ lift can be rescaled to determinant $1$, and $C_G(R)=\mu_3=Z(R)$. Consequently \refstepcounter{equation}\label{eq:A-Hessian-actual-normalizer}$N_G(R)/R\simeq Q_8$, $N_G(R)\simeq R\rtimes Q_8$. Schur--Zassenhaus gives this $Q_8$ splitting. The displayed $\mathcal F,\mathcal U$ matrices need not give the chosen $Q_8$ complement. Moreover, characteristic $2$ is covered, and every field with $v_3(q-1)=1$ is treated. For $G$, compare \cite[Section 7.5]{TangFurtherAM} for a small-rank example.
\end{proof}

\begin{lemma}\label{lem:linear-hessian-equivariant-characters}
$R$ is as in Lemma~\ref{lem:linear-hessian-extraspecial-normalizer} for $G$.
\begin{itemize}
\item[(i)] Moreover, the global $G$ and local $N_G(R)$ principal blocks have six height-$0$ characters described below.
\item[(ii)] The $G,N_G(R)$ pairing has matching ordinary $G,N_G(R)$ and mixed models including $\Gamma_0$, the actual field--graph kernel.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $G$, split-parent classification and \eqref{eq:A-affine-period-collapse} yield $3'$-degree characters $1$, $U$, $\mathrm{St}$, $\chi_0,\chi_1,\chi_2$, with degrees $1$, $q(q+1)$, $q^3$, $d(q)$, $d(q)$, $d(q)$, where $d(q)=\frac{(q+1)(q^2+q+1)}3$. Moreover, the $1,U,\mathrm{St}$ have unipotent one-color parents. Meanwhile $\chi_0,\chi_1,\chi_2$ are restrictions of the $3d(q)$ parent of height $1$ with three distinct cubic colors, so $3'$ degree-budget possibilities are exhausted. Their $G$ block is principal by the unique $N_G(R)$ full-defect block, which gives the $G$ full-defect block by \eqref{eq:A-Hessian-actual-normalizer}. The $3'$-degree characters have that defect. Hence $Z(R)$ is killed by the $G$ characters by common-center reasoning.

Let $V_3=R/Z(R)\simeq\mathbb F_3^2$. All local $3'$-degree characters kill $Z(R)$ and arise from $V_3\rtimes Q_8$. Thus they comprise four linear $Q_8$ characters, its degree-$2$ character, and the degree-$8$ induction from the free $Q_8$ orbit on nonzero $V_3$ characters. Thus their degrees are $1,1,1,1,2,2^3$. Characters above nonlinear $R$ characters have degrees divisible by $3$ and are therefore excluded.

For $V_3^*$, the stabilizer in $Q_8$ of a nonzero element $v$ is trivial. Indeed, $-I$ is its central involution, and every $Q_8$ element of order $4$ has square $-I$. Thus nonzero characters in $V_3^*$ form a single regular $Q_8$ orbit and induce irreducibly with degree $8$. The trivial character of $V_3$ gives five inflated characters of $Q_8$. Thus these two $Q_8$ orbits account for the local list.

(ii) $R$ has ordinary finite action model $\Aut(R)\simeq V_3\rtimes\mathrm{GL}_2(3)$, with $|\Aut(R)|=2^4\cdot3^3$. Thus its actual inner image is $V_3\rtimes Q_8$ and its effective outer image is $\mathrm{GL}_2(3)/Q_8\simeq\mathfrak S_3$. Diagonal order $3$ permutes the $Q_8$ nontrivial quaternion lines, and an antisymplectic $\Gamma$ field/graph image interchanges two.

For $q=p^F$, write $\Gamma=\langle\phi\rangle\times\langle\gamma\rangle$ and \refstepcounter{equation}\label{eq:A-Hessian-field-kernel}$\Gamma_0=\{(h,\epsilon)\mid p^h(-1)^\epsilon\equiv1\pmod3\}$. The clock and shift $C,Y$ are fixed pointwise by $\Gamma_0$. To see that $\Gamma_0$ also fixes the normalizer, let an $N_G(R)$ automorphism act identically on $R$. For each $n\in N_G(R)$, its displacement from $n$ centralizes $R$ and hence belongs to $Z(R)$. These displacements are trivial on $R$ and, since $Z(R)$ is central in $N_G(R)$, define a homomorphism $N_G(R)/R\to Z(R)$. But $\Hom(Q_8,C_3)=1$, so the automorphism is the identity.

$3\nmid F$ follows from the valuation. If $p\equiv1\pmod3$, lifting the exponent in $p^F-1$ gives $v_3(q-1)=v_3(p-1)+v_3(F)$. If $p\equiv-1\pmod3$, then $F$ is even. The same calculation on $(p^2)^{F/2}-1$ gives $v_3(q-1)=v_3(p^2-1)+v_3(F/2)$. For $p\equiv1\pmod3$, one has $\Gamma_0=\langle\phi\rangle\simeq C_F$. For $p\equiv-1\pmod3$, one has $\Gamma_0=\langle\phi\gamma\rangle\simeq C_F$, with pure-field subgroup of index $2$. Thus $\Gamma_0$ is cyclic of $3'$-order.

The monomial group lacks $N_G(R)$ in \eqref{eq:A-Hessian-actual-normalizer}. Nevertheless, its $X$ GM split-parent Hom matrices determine $G$ character action. Removing the specified $3'$-torus and common center gives $E_{\mathrm{mon}}=V_3\rtimes B_2$, $|E_{\mathrm{mon}}|=2^2\cdot3^3$ and $\overline M=V_3\rtimes\langle-I\rangle$, where $B_2$ is the Borel subgroup of order $2^2\cdot3$ in $\mathrm{GL}_2(3)$ and $B_2/\langle-I\rangle\simeq\mathfrak S_3$. The $\overline M$ characters of degrees $1,1,2,2,2,2$ yield a $3$ orbit and three fixed characters for $B_2$. The degree-$2$ characters are indexed by four projective $V_3^*$ lines, one fixed and $B_2$ permutes the other three.

Each $\overline M$ character has an ordinary extension to $E_{\mathrm{mon}}$ inertia with coefficient-fixed values. The $\overline M$ linear characters extend through rational $B_2$ lines. For a projective $V_3^*$ line, choose $v\ne0$ from it. Its pair $\{v,-v\}$ gives the canonical pair-permutation extension. $\zeta_3,\zeta_3^{-1}$ values occur together, so its $E_{\mathrm{mon}}$ inertia character is rational. For $G$, GM Hom yields ordinary factor $1$ and $\mathcal H_3$ comparison $1$ for the genuine $G$ inertia extensions. On the cubic roots $\zeta_3$, coefficient action is compensated by $-I$ on the pair. The kernel $\Gamma_0$ has identity source matrices, whereas global $G$ pure-field matrices retain the canonical $q$ Shintani normalization.

The actual $N_G(R)$ characters have a $3$ orbit and three fixed points. Moreover, $1_{Q_8}$ extends trivially. The $Q_8$ degree-$2$ character restricts from a faithful degree-$2$ character of $\mathrm{GL}_2(3)$ with value field $\mathbb Q(\sqrt{-2})$. For degree $8$, the affine $9$-point permutation character minus the trivial $1$ gives a genuine extension to $V_3\rtimes\mathrm{GL}_2(3)$ with rational values. Each nontrivial $Q_8$ line has inertia $Q_8\rtimes C_2$ and a rational $Q_8$ linear extension via an order-$2$ antisymplectic lift whose true return is $1$.

By \cite{GroupNamesGL23}, faithful degree-$2$ values are $\pm\sqrt{-2}$ on $\mathrm{GL}_2(3)$ order-$8$ classes, with the stated $Q_8$ restriction. The full $\mathcal H_3$ fixes $\sqrt{-2}$, since its conductor is $8$ and $3$-Frobenius acts trivially on $\mathbb Q(\sqrt{-2})$. Thus these $\mathcal H_3$ extensions are coefficient-fixed. Pair three $G$ fixed characters with local degrees $1,2,8$, respectively, and the three $\chi_i$ with nontrivial $Q_8$ lines. Their $G$ outer stabilizers, ordinary factors and mixed $\mathcal H_3$ comparisons agree, as do common $Z(R)$ scalars. By \cite[Proposition 3.5]{GMdraft}, the $G$ Hom/action-image construction gives the $N_G(R)$ mixed central relation in \eqref{eq:A-Hessian-actual-normalizer}.
\end{proof}

\begin{lemma}\label{lem:linear-hessian-block-trace}
Let $G=\mathrm{SL}_3(q)$, $q=p^F$ and let $\Gamma$ be the field--graph group with $\Gamma_0$ as kernel in \eqref{eq:A-Hessian-field-kernel}. For paired $\chi,\tau$ of Lemma~\ref{lem:linear-hessian-equivariant-characters}, write $d(q)=(q+1)(q^2+q+1)/3$. Their explicit field models and rational $\varepsilon$ graph correction give the $G$ principal-block relation on the full $\mathrm{GL}_3(q)\rtimes\Gamma$ ordinary ambient, including diagonal $3$ layers and every inverse-factor coefficient $c$.
\end{lemma}
\begin{proof}
In $E=\mathrm{GL}_3(q)\rtimes\Gamma$, take a $3'$-testing element $x\in N_E(R)$ centralizing $R$. Now write $x=g\phi^h\gamma^\epsilon$. Fixing $\zeta I$ forces $(h,\epsilon)\in\Gamma_0$, so $\phi^h\gamma^\epsilon$ fixes $C,Y$. Hence $g\in C_{\mathrm{GL}_3(q)}(R)=\mathbb F_q^\times$, so $x$ lies in common scalar kernel times $\Gamma_0$. The global parents have scalar character $1$, including cubic-color parent $\widetilde\chi$ with color sum $0$. The $N_G(R)$ local model has scalar $1$ as well. Thus $\Gamma_0$ suffices for comparison.

For pure-field $\alpha\in\Gamma_0$ of order $d_1$, write $q=q_0^{d_1}$. Then $v_3(q_0-1)=1$. The three unipotent $G$ characters have canonical traces given by $q_0$ degree polynomials. For the height-one $\widetilde\chi$ parent, the trace is $3d(q_0)$. Its toral group centralizes $\alpha$ and transitively moves the three $\widetilde\chi$ restriction eigenspaces. Thus \eqref{eq:A-one-period-equal-fiber-traces} gives trace $d(q_0)$ in each constituent. The residues are $(1,q(q+1),q^3,d(q))\equiv(1,2,1,2)\pmod3$. The last follows integrally from $q=1+3t$, giving $d(q)=(2+3t)(1+3t+3t^2)$. The same residues hold at $q_0$, so the six normalized $G$ traces are $1$ modulo $3$. The $N_G(R)$ model is the identity on $\Gamma_0$, with normalized trace $1$ as well. Finally $|G|/|N_G(R)|\equiv1\pmod3$. Thus the $\chi,\tau$ pure-field trace criterion holds.

Since $N_G(R)\Gamma_0=N_G(R)\times\Gamma_0$, the local base $N_G(R)$ has one block. Its $\Gamma_0$ covering blocks form a free $\Irr(\Gamma_0)$-torsor. Brauer correspondence gives $G$ covering blocks and preserves $\Irr(\Gamma_0)$ twists. Hence the unique correction is $1$ on pure fields. If $p\equiv1\pmod3$ it is $1$ everywhere. Otherwise $\Gamma_0$ has a pure-field subgroup $\Gamma_0\cap\langle\phi\rangle$ of index $2$, and the correction line restricts $\varepsilon$. Apply $\varepsilon$ once locally. The sign $\varepsilon$ is genuine, coefficient-fixed and preserves $\chi,\tau$ ordinary factor, mixed comparison and $\Gamma_0$ common scalar kernel. For $G\Gamma_0$, the necessary trace criterion gives $\Gamma_0$ cyclic traces, and $\Gamma_0$ scalar tests give the sufficient $E$ criterion, including diagonal $3$ layers, intermediate groups and $c$ inverse-factor coefficients.
\end{proof}

\begin{proposition}\label{prop:linear-Hessian-block-pair}
Set $G=\mathrm{SL}_3(q)$ at \eqref{eq:A-Hessian-parameter}.
\begin{itemize}
\item[(i)] The clock and shift subgroup $R\leq G$ is extraspecial of order $3^3$ and exponent $3$, with normalizer $N_G(R)$ given by \eqref{eq:A-Hessian-actual-normalizer}.
\item[(ii)] The $\mathcal F$ Fourier and field operators, with rational $\varepsilon$ graph correction, give the $G$ principal-block relation on the full $\mathrm{GL}_3(q)\rtimes\Gamma$ ordinary ambient, including diagonal $3$ layers and every inverse-factor coefficient $c$.
\end{itemize}
\end{proposition}
\begin{proof}
(i) For $R$, apply Lemma~\ref{lem:linear-hessian-extraspecial-normalizer}.

(ii) Moreover, for $\chi,\tau$, Lemma~\ref{lem:linear-hessian-equivariant-characters} supplies the actual $\chi,\tau$ models, and Lemma~\ref{lem:linear-hessian-block-trace} gives their $G$ block relation on those $G$ layers.
\end{proof}

\begin{proposition}\label{prop:linear-principal-odd}
Now let $n\geq3$, let $\ell$ be an odd divisor of $q-1$, and let $D$ be a Sylow subgroup of $G=\mathrm{SL}_n(q)$. The principal $\ell$-block of $G$ has full mixed correspondence with $N_G(D)$, including common central quotients.
\end{proposition}
\begin{proof}
For $G$ outside \eqref{eq:A-Hessian-parameter}, use the $G$ characteristic augmentation base and affine $G$ source correspondence of Section~\ref{sec:linear-principal}. The $G$ height budget retains height-$0$ parents and height-$1$ parents with $\ell$ restriction constituents. By \eqref{eq:A-one-period-equal-fiber-traces}, the latter factor $\ell$ cancels in characteristic $0$ before residues. Thus $\chi,\tau$ satisfy the Hom-space $J$ trace identity on every ordinary $J$ intermediate group and all coefficient spaces $V$.

At \eqref{eq:A-Hessian-parameter}, the $R$ clock and shift and $\mathcal F$ Fourier operators give $N_G(R)$ as in \eqref{eq:A-Hessian-actual-normalizer}. Then $G$ field traces and rational $\varepsilon$ graph-sign correction establish the same $G$ block identities on its full $E$ ordinary ambient. This $\varepsilon$ preserves $\chi,\tau$ comparison and is coefficient-fixed. The $Z(G)$ central-kernel argument in Section~\ref{sec:linear-principal} covers $G$ in both cases. Thus $n,\ell$ and all restriction constituents are included.
\end{proof}

\section{Blocks of period one}\label{sec:linear-norm}

\begin{lemma}\label{lem:linear-norm-height-and-rank-one}
$\ell$ is an odd divisor of $q-1$. Let $B_s$ be a semisimple block of $X=\mathrm{GL}_n(q)$ with connected-centralizer source $L=\prod_i\mathrm{GL}_{m_i}(q^{d_i})$ and defect $D$. \begin{itemize}
\item[(i)] Moreover, the determinant norm on $D$ is \eqref{eq:A-one-period-general-defect-det}, and the $B_s$ parent-height budget has the stated $t=1$ and self-twist restrictions.
\item[(ii)] $K=\mathrm{SL}_2(Q_0)$ with $\ell\mid Q_0-1$ has the stated common mixed $K$ source pair with ordinary $K$-block comparison.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Indeed, $B_s$ is a general semisimple block of $X=\mathrm{GL}_n(q)$ at an odd prime $\ell\mid q-1$. Its $L$ connected-centralizer source has finite group $L=\prod_{i=1}^t\mathrm{GL}_{m_i}(q^{d_i})$, $n=\sum_i d_im_i$ and $\Delta=\det_X|_L=\prod_i\operatorname{Norm}_{q^{d_i}/q}\circ\det$. Moreover, its source block is genuine $\ell'$-linear twist of the $L$ principal block. Put $a=v_\ell(q-1)$ and $a_i=a+v_\ell(d_i)$. Thus the norm maps the $\ell^{a_i}$ cyclic Sylow torus onto the $\ell^a$ subgroup. Its packet multiplicity $d_i/\ell^{v_\ell(d_i)}$ is prime to $\ell$ and preserves surjectivity. For an actual $D\in\operatorname{Syl}_\ell(L)$ and $R=D\cap G$, this gives \refstepcounter{equation}\label{eq:A-one-period-general-defect-det}$\det D=(\mathbb F_q^\times)_\ell$, $|D|/|R|=\ell^a$. In the cyclic multiplicative group of $\mathbb F_{q^{d_i}}$, the norm is exponentiation by $(q^{d_i}-1)/(q-1)$. Its $\ell$-valuation is $v_\ell(d_i)$, while $v_\ell(q^{d_i}-1)=a+v_\ell(d_i)$. The image of the $\ell$-Sylow subgroup therefore has order $\ell^a$, as asserted.
The determinant image of $D$ is determined. However, its $D$ centralizer image remains separate. Let $\widetilde\chi\in\Irr(B_s)$ have Jordan constituent $\bigotimes_i\rho_i$, with $h_i=v_\ell(\rho_i(1))$, and full determinant self-twist order $r_1$. Put $b=v_\ell(r_1)$. Since cyclic restriction of $\widetilde\chi$ is multiplicity-free, its Jordan $B_s$ degree formula and \eqref{eq:A-one-period-general-defect-det} give $\operatorname{ht}_G(\chi)=\sum_i h_i-b$.\label{eq:A-one-period-general-height-budget} Indeed, if $\chi$ is a constituent of $\widetilde\chi|_G$, cyclic Clifford theory gives $\widetilde\chi(1)=r_1\chi(1)$. The upper-block height is $\operatorname{ht}_X(\widetilde\chi)=\sum_i h_i$. On passing from $X,D$ to $G,R$, the group and defect orders lose $\ell^a$. Thus height drops by $v_\ell(r_1)=b$, giving \eqref{eq:A-one-period-general-height-budget}. The $\ell'$-part of $r_1$ remains in the $\chi$ fiber preserving the height equality.
Moreover, $\delta$ is a determinant self-twist of $\ell$-power order $\ell^b$ and does not move the $\ell'$-semisimple orbits. On the $i$th Jordan factor it is $\lambda_i=\delta\circ\operatorname{Norm}_{q^{d_i}/q}\circ\det_{\mathrm{GL}_{m_i}(q^{d_i})}$, where $\delta$ generates its $\ell$-part. Since $\operatorname{Norm}_{q^{d_i}/q}$ is surjective, $\lambda_i$ has order $\ell^b$ and the self-twist fixes each $\rho_i$ individually. A character $\rho_i$ fixed by a line of order $\ell^b$ has degree divisible by $\ell^b$. Since $\rho_i$ restricts to the line kernel with $\ell^b$ distinct constituents of equal degree, $\ell^b$ divides $\rho_i(1)$. Thus $h_i\geq b$ for every $i$. If $t\geq2$ and $\chi$ has height $0$, \eqref{eq:A-one-period-general-height-budget} forces $b=0$ and all $h_i=0$.

If $t=1$ and $b>0$, the factor height equals $b$. Its full determinant $\ell$ self-twist order at most $\ell^b$, since it divides $\rho_1(1)$. Hence it equals $\ell^b$. Thus the principal $G$ classification gives $b=1$ and $m=\ell^{k+1}$, with one $m$ equal-multiplicity hook orbit. These $X$ parents have height $b>0$ and supply the $G$ one-period height-zero descent. Its $H_{m,d}=\ker(\operatorname{Norm}_{q^d/q}\circ\det)$ is the actual lower source for $\det$ on $\mathrm{GL}_m(q^d)$, containing $\mathrm{SL}_m(q^d)$. Determinant identifies its quotient by $\mathrm{SL}_m(q^d)$ with the kernel of $\operatorname{Norm}_{q^d/q}$ from $\mathbb F_{q^d}^\times$ to $\mathbb F_q^\times$. The latter has order $(q^d-1)/(q-1)$, whose $\ell$-part is $\ell^{v_\ell(d)}$. Thus $H_{m,d}$ retains the intermediate Norm constraint with $\ell$-part.
(ii) The source also requires $K=\mathrm{SL}_2(Q_0)$ for odd $\ell\mid Q_0-1$. Put $a_0=v_\ell(Q_0-1)$, and take its cyclic Sylow $P_0$, diagonal torus $T_0$ and $w=\begin{pmatrix}0&1\\-1&0\end{pmatrix}$, with $N_K(P_0)=T_0\langle w\rangle$ and $w^2=-I$. Moreover, the principal block kills $T_{0,\ell'}$, including $-I$, and its actual quotient is $C_{\ell^{a_0}}\rtimes C_2$. Thus its pairing is $1_K,\mathrm{St}_K,\chi_u\longleftrightarrow1,\operatorname{sgn},\operatorname{Ind}_{P_0}^{P_0\rtimes C_2}\theta_u$, with degrees $1,Q_0,Q_0+1$ and $1,1,2$. Moreover, nonzero $u$ is taken modulo inversion. The principal $\mathrm{GL}_2(Q_0)$ parents restrict irreducibly, since a determinant $\ell$-self-twist would divide $2$ and an $\ell'$-twist moves the block. Thus $1_K,\mathrm{St}_K,\chi_u$ labels are exhausted by $K$ cyclic-defect or one-core classification. $w$ gives actual inner graph action on $K$.
Moreover, $K$ two-color HC/Hom models share $K$ ordinary and mixed factors. The local $Q_0$ field action acts identically on fixed $\theta_u$ pairs and swaps exchanged $\theta_u$ colors. If $Q_0=p^F$, put $d_0=\operatorname{ord}_\ell(p)$. When $d_0$ is even choose a primitive $2^{v_2(d_0)}$th root $\eta$. When it is odd take $\eta=1$. Its order divides $\ell-1$, and $\eta^F=1$, $\eta^h=1$ if $p^h\equiv1\pmod{\ell^{a_0}}$, and $\eta^h=-1$ if $p^h\equiv-1\pmod{\ell^{a_0}}$. Use $\eta$ on the local two-color model. $\mathcal H_\ell$ fixes this genuine field line. Thus $G$ canonical normalization matches without changing $G$ mixed relation.
An $\ell'$-test has form $tw^\epsilon\phi^h$ with $p^h(-1)^\epsilon\equiv1\pmod{\ell^{a_0}}$. Its $\mathrm{GL}_2(Q_0)$ norm lies in $\mathbb F_{q_0}$, with $q_0=p^{(F,h)}$. For $\epsilon=0$ the norm torus splits with residues $(1,1,1)$. For $\epsilon=1$ it is nonsplit, since Steinberg takes $-1$ off the center and the $\mathrm{GL}_2(Q_0)$ cuspidal norm character takes $-2$, giving $(1,-1,-1)$. The local sign on $w$ and $\eta^h=-1$ give the latter residues. The $q_0$ central norm elements give $q_0$ degree values with the same $\ell$ residues. Moreover, the $\ell'$-torus part vanishes on the principal $K$ parameters. Thus the common $K$ Sylow index is $1$ modulo $\ell$. By \cite[Theorem 4.4]{NavarroSpath}, the $K$ models satisfy ordinary block relations. Thus $K$ has the split principal-block relation. $w^2=-I$ remains the actual return in $K$ action-image transport.
\end{proof}

\begin{lemma}\label{lem:linear-norm-kernel-source-pair}
For determinant norm $\Delta$ in Lemma~\ref{lem:linear-norm-height-and-rank-one}, put $H=\ker\Delta$ and $R=D\cap H$. Moreover retain source $\mathcal S$ and normalizers $N$.
\begin{itemize}
\item[(i)] The factor systems for $\mathcal S$ assemble on $H$ with common central kernel $Z$ and actual normalizer $N$.
\item[(ii)] Moreover, the same pair for $H$ refines through an $\ell$-solvable group $U$ and Clifford induction to $N_H(R)$, including all stated fibers.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $L$ and $\Delta$ as above define
$H=\ker\Delta$, $K=\prod_i\mathrm{SL}_{m_i}(q^{d_i})=H'$, $D_0=D\cap K$ and $R=D\cap H$.
The determinant maps identify $H/K$ with
$\left\{(z_i)\in\prod_i\mathbb F_{q^{d_i}}^\times\mid
             \prod_i\operatorname{Norm}_{q^{d_i}/q}(z_i)=1\right\}.$
Thus $H/K$ is the Norm kernel with possible $\ell$-part. Here $\mathrm{SL}_1$ is trivial. The nontrivial factors of $K$ are perfect at odd $\ell$, yielding $H'=K$.

For $m_i\geq3$, use principal-block correspondence with height-$1$ fibers and Hessian endpoint $E_{\mathrm{Hess}}$. For $m_i=2$, use the split proof, and for $m_i=1$ use the torus identity. Thus tensor $\mathcal S$ with actual cycle products $c$ and factor permutations $\pi$, as in \cite[Lemmas 1.7--1.8 and Proposition 1.9]{ChenHTriples} and \eqref{eq:A-source-tensor-cycle-trace}. Pull back $C$, the ambient centralizer, with common scalar $z$, retaining torus factors.

For $H$, take actual ambient in Frattini form $H N_A(R)$. Since $K$ is characteristic and $R\cap K=D_0$, the local normalizer preserves $D_0$. Apply \cite[Theorem 2.19 and Corollary 2.20]{ChenHTriples} upwards from $K$ to $H$, with initial local group $U=N_H(D_0)$. Thus the genuine quotient $H/K$, its $\ell$-part and coefficients remain. $R$ is common upper defect. Relative heights $h$ persist. Moreover, height-$0$ characters $\chi$ of principal blocks restrict to $\ell'$-degree principal constituents of $K$. Thus the constituents belong to $K$ correspondence, while induction $\operatorname{Ind}$ and gluing use \cite[Theorem 3.2]{ChenHTriples} for $K$.

(ii) The actual group $U$ is $\ell$-solvable. Indeed, $D_0\lhd U$ and $U/D_0$ embeds in product $Q$ of actual normalizer quotients. Outside $E_{\mathrm{Hess}}$, these have a normal $\ell'$-torus, then a cyclic determinant $\ell$-part, then an $\ell'$-symmetric Sylow-normalizer quotient $W$. Rank two uses torus $T$ and involution $w$, rank one is abelian. For $Q_{\mathrm{Hess}}$ in the Hessian case, a $3'$-scalar part is followed by $Q_8\lhd\mathrm{SL}_2(3)$ with quotient $C_3$. Thus $U$ has an $\ell$-solvable normal series. An $\ell'$-factor may be insoluble.

Accordingly, use $R(U)$ in the closed $\ell$-solvable class of \cite[Section 5 and Remark 5.5]{ChenReduction}. This $\ell$-solvable class is closed under subgroups $S$, quotients and finite central extensions $\widehat U$. Moreover its nonabelian simple sections are $\ell'$-groups. Thus \ref{prop:solvable-normalizer-refinement} refines the character to $N_U(R)=N_H(R)$ in the same ambient $H$. Thus $H$ has the principal Norm system. If $K=1$, the Norm torus has $N_H(R)=H$ and the construction is identity on $H$.

For one factor use toral base $A$. Its exponent is $A_0=a+v_\ell(d)$, and the Norm condition is $\sum x_i\in\ell^a C_{\ell^{A_0}}$. For an orbit projection with $o$ orbits and shortest orbit $\ell^u$, the characteristic-base estimate is $(A_0-1/(\ell-1))(m-o)-\min(a,u)$. With a fixed point $x$, it is positive. Otherwise use $m-o\geq\ell^u-1$. Its sole exceptional parameters have $m=\ell=3$ and $A_0=a=1$, where Sylow groups coincide. For rank $2$, use toral weights for $R_i$. Thus $N_H(R_i)=N_H(R)$ for a single factor $i$.

Finally apply upward Clifford theory from $H$ to $L$ and each intermediate inertia group $V$. Regular fibers above a height-zero $H$-character $\chi$ include height-$1$ parents from \eqref{eq:A-one-period-general-height-budget}. Tensor the actual $\ell'$-source line $\lambda$ on both sides with field values $\lambda_F$, permutations and restoring returns $h$. Thus $H$ has Norm-source correspondence for $L/H$, the full determinant quotient.
\end{proof}

\begin{lemma}\label{lem:linear-norm-graded-brauer-corner}
For $D$ in Lemma~\ref{lem:linear-norm-height-and-rank-one}, put $S=(\mathbb F_q^\times)_\ell$ and let $\pi_\ell$ be the
projection onto $S$. With $\Delta=\det_X|_L$, put
$X^0=\ker(\pi_\ell\det_X)$, $L^0=\ker(\pi_\ell\Delta)$ and
$R=D\cap\ker\Delta$. Then use the source block $b$ below.
\begin{itemize}
\item[(i)] Then block algebras $\mathcal A=\mathcal OXe_B,\mathcal B=\mathcal OLe_b$ and their Morita bimodule $\mathcal M$ carry compatible strong $S$-gradings. Then the identity parts of $\mathcal M$ give equivalence for $\mathcal A_1,\mathcal B_1$.
\item[(ii)] Moreover actual common defect $R$ and the normalizer endpoint for $N_{X^0}(R),N_{L^0}(R)$ remain in $\mathcal M$ Brauer construction and local square.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $S=(\mathbb F_q^\times)_\ell$ and $A'=(\mathbb F_q^\times)_{\ell'}$, and let $\pi_\ell$ be their product projection. Then put $X^0=\ker(\pi_\ell\det)$ and $L^0=\ker(\pi_\ell\Delta)$. A determinant $\ell$-power twist reduces to identity. Thus $k$-block idempotent $\bar e$ has fixed unique integral lift $\widetilde e$. If $e_B=\sum_g a_g g$ and $g\notin X^0$, choose such a line with $\delta(\det g)\ne1$. Over torsion-free $\mathcal O$, comparison gives $(\delta(\det g)-1)a_g=0$, so $a_g=0$. The same proof applies in $L$, giving $e_B\in\mathcal OX^0$ and $e_b\in\mathcal OL^0$. Choose coefficients containing the required $\ell$-power roots. Thus the $e_B$ support calculation precedes reduction. However $\delta(\det g)-1$ need not be invertible in $\mathcal O$. Hence torsion-freeness gives $a_g=0$.

Thus the complete block algebras $\mathcal A=\mathcal OXe_B$ and $\mathcal B=\mathcal OLe_b$ have strong $S$-gradings, with identity-degree parts $\mathcal OX^0e_B$ and $\mathcal OL^0e_b$. Indeed actual elements in determinant degree $u$ give homogeneous units in $\mathcal A_u$. Thus products have required degree in $S$, and returns lie in $X^0,L^0$.

For example, write $X_u=\{x\in X\mid\pi_\ell(\det x)=u\}$. Then $\mathcal A_u=(\mathcal OX_u)e_B$ and $\mathcal A=\bigoplus_{u\in S}\mathcal A_u$. If $x_u\in X_u$, the element $x_ue_B$ has inverse $x_u^{-1}e_B$ in the block algebra, and $\mathcal A_u=(x_ue_B)\mathcal A_1=\mathcal A_1(x_ue_B)$. Hence $\mathcal A_u\mathcal A_v=\mathcal A_{uv}$. The corresponding construction on $L$ uses $\Delta$ and $S$, retaining actual lift products in $L$.

The variety $Y_{\mathbf U}$ has the literal disjoint decomposition
$Y_{\mathbf U}=\coprod_{u\in S}Y_u,
 \; Y_u=\{g\mathbf U\mid\pi_\ell(\det g)=u\}.$
Thus the permutation complex $\mathcal C$ on $Y_{\mathbf U}$ and top bimodule $\mathcal M$ inherit integral direct-sum grading from $Y_{\mathbf U}$. Differentials of $\mathcal C$ preserve degrees. Moreover the raw $i,\pi,\mathrm{sh}$ comparisons preserve determinant on $S$. Field maps send degrees $u$ to $u^p$, graph acts on $S$ by inversion, and coefficient change preserves $Y_u$ components. Thus $S$ decomposition needs no Fourier projection by $|S|$.

For finite abelian strong $S$-grading, the identity part $\mathcal M_1$ gives Morita equivalence of $\mathcal A_1,\mathcal B_1$. Strong grading gives $\mathcal M_u=\mathcal A_u\mathcal M_1=\mathcal M_1\mathcal B_u$. Decompose right-module endomorphisms of $\mathcal M$ by degree and use the $\mathcal M$ graded double-centralizer isomorphism. For $\mathcal M$, projective splittings are graded via splitting $s$ and its identity component $s_1$, without averaging. With graded dual $\mathcal N$, evaluation preserves degrees and identifies
$(\mathcal M\otimes_{\mathcal B}\mathcal N)_1
       \simeq\mathcal M_1\otimes_{\mathcal B_1}\mathcal N_1,
 \;
 (\mathcal N\otimes_{\mathcal A}\mathcal M)_1
       \simeq\mathcal N_1\otimes_{\mathcal A_1}\mathcal M_1.$
Therefore the identity-degree evaluations for $\mathcal M_1,\mathcal N_1$ give inverse Morita data for $\mathcal A_1,\mathcal B_1$. The principal-component context for $S$ is also described in \cite[Proposition 4.2 and Corollary 4.3]{AbadieExelDokuchaevGraded}. Hence
\refstepcounter{equation}\label{eq:A-one-period-degree-one-Morita}$\mathcal OX^0e_B\simeq_{\mathrm{Morita}}\mathcal OL^0e_b.$
If $\mathcal A_1$ or $\mathcal B_1$ has several primitive components $e_j$, match them and retain their $S$-orbits and stabilizers. The source of $\mathcal B_1$ is the specified principal twist for $S$.

(ii) By norm surjectivity $D/R\simeq S$, so $R$ is the full source defect in $\mathcal B_1$ and corresponding global block. The diagonal $\Delta R$ action preserves each $Y_u$. Thus fixed points and transfers for $\mathcal C$ and residue quotients are calculated on $Y_u$ components, giving
\refstepcounter{equation}\label{eq:A-one-period-degree-Brauer}$\Br_{\Delta R}(\mathcal C_1)=\Br_{\Delta R}(\mathcal C)_1.$
Indeed for every $Q\leq R$, the $Q$-fixed submodule of $\mathcal C$ is the direct sum of $Q$-fixed component submodules. Each transfer for $Q$ preserves degree. Thus transfer quotients for $Q$ and the maximal ideal $\mathfrak m$ part commute with selecting $\mathcal C_1$. This includes nonabelian $Q$.

Thus the actual normalizer construction at $R$ gives the local square for $N_{X^0}(R)$ and $N_{L^0}(R)$. Its endpoint is formed at $R$. For every $Q$, Hom-degree stability on $\mathcal C_1$ and coefficient naturality follow.
\end{proof}

\begin{lemma}\label{lem:linear-norm-relative-descent}
Retain the $S$-grading and norm-source pair $(\chi,\tau)$ of Lemmas~\ref{lem:linear-norm-kernel-source-pair} and~\ref{lem:linear-norm-graded-brauer-corner}.
\begin{itemize}
\item[(i)] Relative diagonal $A$ and field $F$ actions admit the stated normalization for $(\chi,\tau)$, retaining their actual return matrices $M$.
\item[(ii)] Moreover, common central quotient $Z$ and determinant auxiliary construction transport $(\chi,\tau)$ to special-linear normalizer $N$, including all coefficient fibers.
\end{itemize}
\end{lemma}
\begin{lemma}\label{lem:linear-norm-relative-normalization}
Retain the $S$-graded norm-source model $\mathcal M$ from Lemmas~\ref{lem:linear-norm-kernel-source-pair} and~\ref{lem:linear-norm-graded-brauer-corner}. The diagonal $S=X/X^0$ action uses actual defect elements $l_u$ on both sides. For component stabilizer $S_B$, quotienting gives relative Morita normalization on $\mathcal M_1$ and Sylow-field matching retaining $k_{u,v}$ from \eqref{eq:A-one-period-relative-diagonal-return}. Thus the homogeneous corner and $S$-character fibres remain.
\end{lemma}
\begin{proof}
Keep the diagonal $\ell$-group $S=X/X^0$ separate from the field $\ell$-part. For $u\in S$, choose an actual $l_u\in D\leq L$ of determinant degree $u$. On $\mathcal M_1$ put $I_u(m)=l_um l_u^{-1}$, using one matrix on both $\mathcal M_1$ sides. Thus $I_u,I_v$ multiplication retains the internal return
\refstepcounter{equation}\label{eq:A-one-period-relative-diagonal-return}$I_uI_v(m)=k_{u,v}I_{uv}(m)k_{u,v}^{-1},
 \; k_{u,v}=l_ul_vl_{uv}^{-1}\in L^0.$
With this $L^0$ return, the remaining center-unit factor $c_{\mathrm{cent}}$ is $1$. Field and graph operations move $l_u$ by the same actual $L^0$ correction on both sides. Hence $l_u$ cross terms retain internal returns. Residual $A'$-transvections are trivial on the pure-$\ell$ determinant of $l_u$.

Now let $S_B$ stabilize the chosen component. Put $R_{\mathrm{rel}}=Z(\mathcal OL^0b_0)^{S_B}$. The Morita factor $c$ inflates from inertia quotient by $S_B$, with coefficients in $R_{\mathrm{rel}}^\times$. Indeed general-linear transports on $\mathcal M$ preserve identity degree and commute with $l_u$ on both sides. Thus $\mathcal M$ multiplication discrepancy is degree-preserving and $S_B$-invariant. Moreover $R_{\mathrm{rel}}$ is complete local with scalar residue $k$. Thus principal-unit cochains in $R_{\mathrm{rel}}$ preserve \eqref{eq:A-one-period-relative-diagonal-return} and determinant degrees for $S$.

Then after relative normalization for $S_B$, use the inertia quotient embedded in $T_{A'}\rtimes E_{\mathrm{fg}}$, where $T_{A'}$ is prime to $\ell$. Its normal Hall $\ell'$-subgroup and cyclic field Sylow $P_\ell$ admit common $\alpha$, principal-unit and $\Lambda$ construction. Therefore inflate corrections. They are $1$ on $S_B$, preserve mixed comparisons for $S$, retain actual diagonal returns for $S$, and correct coefficient action on $P_\ell$ lines. Thus the final mixed ratio $r_a$ is first trivial on $S_B$ and $P_\ell$. On the remaining quotient $r_a$ is $\ell'$-valued with residue $1$, hence $r_a=1$ without cyclicity assumptions on the combined $\ell$-product.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:linear-norm-relative-descent}]
(i) By Lemma~\ref{lem:linear-norm-relative-normalization}, the diagonal stabilizer $A$ retains its normalization and actual returns $M$.

(ii) Use only $A'$ in the determinant auxiliary groups for $X^0/G$ and $L^0/H$. A scalar stabilizing an $\ell'$-semisimple spectrum has $\ell'$-order, because a nontrivial $\ell$-power scalar changes the $\ell$-part of each eigenvalue $x$. Thus each block-restoring cycle $c$ has $\ell'$-order $r_0$. For its nonsplit restoring element $v$, remove the $\ell$-part of the determinant using $D$, and then remove the $\ell'$-part using $C_L(D)$. The resulting $v\in G\cap N_X(L,R)$ satisfies $v^{r_0}\in H$. The source is its block in $H\langle v\rangle$. Thus its Norm system $\mathcal S$ and upward Clifford theory include fibers $\mathcal F$. Moreover $\mathcal S$ remains for projective total centralizer $C$ when quasi-isolated in $G$, without assuming containment in a proper $G$-Levi.

The auxiliary lift retains
$(vt_j)^{r_0}
   =\iota(\det v)^{jr_0(r_0-1)/2}v^{r_0}.$
Here $\det v=1$, so the first factor is $1$, while the actual internal matrix $v^{r_0}\in H$ remains. Identity-degree geometry retains $v^{r_0}$, as do permutations $\pi$, source line values $\lambda$ and $N$ fixed points. For moving blocks $B$, first sum over auxiliary orbit $\Omega$, then apply common induction $I$. Thus Norm fibers and diagonal normalization $d$ give ordinary/mixed block system for $(\chi,\tau)$.

Residual determinant surjectivity occurs in $C_L(D)$. Indeed, an orbit-constant factor $g$ has determinant $b^{\ell^j}$ for finite-field norm $b$, and this power is surjective on $A'$. Choose the same $c_u\in C_L(D)$ for each $u\in A'$, with $\det c_u=u$ and $c_1=1$. These representatives belong to $L^0$ and $X^0$, and also centralize $R$ on both sides. Moreover, let $\xi$ be the faithful auxiliary character, let $\eta$ extend it trivially on transvection factor $T$, and put $f=e_\eta$. Thus the resulting matrix units are
$E_{uv}=c_ufc_v^{-1},\;
 E_{uv}E_{st}=\delta_{v,s}E_{ut},\;
 \sum_{u\in A'}E_{uu}=e_\xi.$
Hence the units $E_{uv}$ give the same $R$-fixed matrix factor $M$ in global/source/local algebras $\mathcal A_X,\mathcal A_S,\mathcal A_N$. Thus with \eqref{eq:A-det-auxiliary-groups} adapted to $X^0$ and $N_{X^0}(R)$, the base algebras $\mathcal A_X,\mathcal A_N$ identify with
$\mathcal OH_Xe_\xi\simeq
       \operatorname{Mat}_{|A'|}(\mathcal OG),
 \;
 \mathcal OH_Ne_\xi\simeq
       \operatorname{Mat}_{|A'|}(\mathcal ON_G(R)).$
Moreover the same units $E_{uv}$ give the matrix algebra over $\mathcal OJ$ for each ordinary intermediate group $J$. Since inverse-factor coefficients $V$ inflate from common quotient $Q$, tensoring commutes with the $f$-corner. Moreover, the same $R$-Brauer map retains units $E_{uv}$ on both sides, including square $B$ for local induction. Lift \eqref{eq:A-aux-fixed-corner-Galois} fixes $\xi$, $\eta$ and $f$ while retaining the original action of $\mathcal H_\ell$ on $G$. Moreover auxiliary Clifford fibers retain all $r_0$ and determinant-cycle components $c$.

Moreover $(\chi,\tau)$ have common central character $\omega$ with kernel $W=Z(G)\cap\ker\chi$. Here $W\leq Z(X)\cap L$, $\det W=1$ and $W_\ell\leq R$. Moreover, $W$ acts identically on both sides of $\mathcal M$. Use the same central ideal $I_W=\langle z-1\mid z\in W\rangle$ on both sides and put $\mathcal M_W=\mathcal M/I_W\mathcal M$. For inverse bimodule $\mathcal N$, balanced evaluation of $\mathcal M_W$ gives
\[
 \mathcal M_W\otimes_{\mathcal B/I_W\mathcal B}\mathcal N_W
       \cong\mathcal A/I_W\mathcal A,\;
 \mathcal N_W\otimes_{\mathcal A/I_W\mathcal A}\mathcal M_W
       \cong\mathcal B/I_W\mathcal B.
\]
Both use $W$ centrally, without inverting $|W_\ell|$. On the permutation complex take $W$-orbit coinvariants. Thus determinant $a$-grading and homotopies descend, since $\det W=1$. Field and graph need only normalize $W$, and therefore preserve $I_W$ without fixing $W$ pointwise.

Construct Norm-source system on $K/(K\cap W)$, using principal pairs and parent fibers $\chi$ killing $W$. Apply upward abelian Clifford theory to $H/W$ by \cite[Theorem 2.19 and Corollary 2.20]{ChenHTriples}, followed by \ref{prop:solvable-normalizer-refinement} in actual ambient $U$. The endpoint remains, since the $\ell$-part of $W$ lies in $R$ and the $\ell'$-part is central, so $R$ is the unique Sylow $\ell$-subgroup of $RW$. Consequently $N_G(RW)=N_G(R)W$ and $N_{G/W}(RW/W)=N_G(R)W/W$. Apply \eqref{eq:A-one-period-degree-one-Morita}--\eqref{eq:A-one-period-degree-Brauer} to quotient objects $\mathcal Q$, with relative diagonal data and corner $f$. Thus quotient pairs and descended $\mathcal M_W$ give block relation with coefficients $V$, central scalars $z$ and mixed comparisons.
\end{proof}

\begin{proposition}\label{prop:linear-common-Norm-source}
Let $\ell$ be an odd divisor of $q-1$ and let $B_s$ be a semisimple block of $\mathrm{GL}_n(q)$ with connected-centralizer source $L=\prod_i\mathrm{GL}_{m_i}(q^{d_i})$. Let $D$ be its chosen defect group.
\begin{itemize}
\item[(i)] Then $D$ satisfies the determinant-norm identity \eqref{eq:A-one-period-general-defect-det}.
\item[(ii)] Moreover $\mathcal M_1$, the degree-one Jordan bimodule, has $R$ Brauer localization. With $L$ norm-source construction, they transport full $\mathbb F_q^\times$ determinant fibres to $N$, the actual special-linear normalizer. Thus $(\chi,\tau)$ is the mixed block pair for $N$. It retains every ordinary coefficient $c$ and positive-height parent $\rho$. Moreover its central scalars and actual $k_{u,v}$ returns remain.
\end{itemize}
\end{proposition}
\begin{proof}
(i) Apply Lemma~\ref{lem:linear-norm-height-and-rank-one} to $D$.

(ii) Assemble $(\chi,\tau)$ by Lemma~\ref{lem:linear-norm-kernel-source-pair}. Then take Brauer corner $\mathcal M_1$ by Lemma~\ref{lem:linear-norm-graded-brauer-corner}, and apply Lemma~\ref{lem:linear-norm-relative-descent} to $(\chi,\tau)$.
\end{proof}

\begin{proposition}\label{prop:linear-odd-split}
Let $n\geq3$ and let $\ell$ be an odd divisor of $q-1$. Every $\ell$-block $B$ of the usual cover $G=\mathrm{SL}_n(q)$ with defect $R$ has full mixed block correspondence with $N_G(R)$, its actual normalizer. Moreover $G/Z$ is included for common central $Z$.
\end{proposition}
\begin{proof}
The source is the actual kernel $H=\ker(\prod_i\operatorname{Norm}_{q^{d_i}/q}\circ\det_i)$. For derived factors of $H$, use Proposition~\ref{prop:linear-principal-odd} and the split $\mathrm{SL}_2(q^{d_i})$ calculation. Use identity on $H$ torus factors. By upward Clifford, $H/K$ is retained with its $\ell$-part as full abelian quotient. The $\ell$-solvable refinement on $H$ sends the initial local group to $N_H(R)$. This uses principal blocks of $H$ factors without assuming semisimple $G$ block assertions.

By integral grading, $X^0,L^0$ satisfy \eqref{eq:A-one-period-degree-one-Morita}. Localization at $R$ is \eqref{eq:A-one-period-degree-Brauer}. The height formula for $R$ in \eqref{eq:A-one-period-general-height-budget} retains every regular parent $\rho$ needed for lower constituent $\chi$ of height $0$. Moreover the $1$-height case for one factor $i$ is included. Moreover relative diagonal $I_u$ operators retain $k_{u,v}$ in \eqref{eq:A-one-period-relative-diagonal-return}. Only after fixing operators $I_u$ normalize field quotient $\mathcal Q_f$ with common factor. Thus $\mathcal U$ is the residual auxiliary group of $\ell'$-order. Its source-restoring cycles, common $R$-fixed matrix units and $f$-corner Galois lift $\sigma^+$ give the ordinary block square on $V$ for every inverse-factor coefficient $c$. Thus the common corner $f$ gives the pair for $G$ and $N_G(R)$. The simultaneous central base change for $G$ and quotient Norm-source construction on $G$ apply to every common central quotient $G/Z$. In particular the determinant group's $\ell$-part is never inverted.
\end{proof}

\begin{lemma}\label{lem:linear-PSL34-two}
Let $X$ be the universal covering group of $S=PSL_3(4)$. For $X$, inductive Alperin--McKay--Navarro holds on $\Irr(X\mid\omega)$ for every central character $\omega$ at $p=2$, including the common central quotients of $X$.
\end{lemma}
\begin{proof}
For the exceptional covers of $S=PSL_3(4)$, let $X$ be the universal cover. Here $Z(X)\cong C_4^2\times C_3$ and $\operatorname{Out}(S)\cong D_{12}\cong S_3\times C_2$. By \cite{ModularAtlas,CTblLibJ4}, use block/character data for $X$. The center-preserving mixed normalizer pair $(\chi,\tau)$ comes from \cite[proof of Theorem 3.1]{GMdraft}, invoking \cite[Lemma 4.1(2)]{RuhstorferSchaefferFryIsaacsNavarro}. Below $(\chi,\tau)$ has intermediate-block identities for $X$. For $\chi\in\operatorname{Irr}(X)$, quotient by central-character kernel $W$. The faithful quotient $X/W$ has cyclic centre $Z(X/W)$. The quotients are $S$, $2.S$, $3.S$, the two types $4_i.S$, $6.S$ and the two types $12_i.S$, together with their outer conjugates under $\operatorname{Out}(S)$. Since kernel $W$ is stable under mixed stabilizer of $\chi$, quotient transport retains actual normalizer $N$, central scalar and mixed action.

For $Z(X)$ outer action use \cite[Proposition 5.17 and Remark 5.16]{Feitdraft}. Write $V=C_4^2$ additively, and take generators $u,v$ of $D_{12}$ with $u^6=v^2=1$ and $vuv=u^{-1}$. In that basis, the actions on $V$ are
$u=\begin{pmatrix}0&1\\-1&1\end{pmatrix},
 \;
 v=\begin{pmatrix}1&-1\\0&-1\end{pmatrix}
 \;\text{over }\mathbb Z/4\mathbb Z.$
The subgroup $\langle u\rangle$ centralizes the $C_3$ factor of $Z(X)$, whereas the other outer elements invert $C_3$. The matrices act on kernels $W$ of central characters. For six types $2.S$, $6.S$, $4_i.S$ and $12_i.S$, the quotient-kernel stabilizer has order $4$. The stabilizer of a faithful character $\omega$ can be smaller. It is $C_2^2$ for $2.S$, it is $C_2$ for $6.S$ and the two $4_i.S$, and it is $1$ for the two $12_i.S$. Thus preservation of $W$ need not preserve $\omega$. The distinction remains when Galois restores $\omega$.

For these cyclic-centre quotients $X/W$, blocks have full/central defect. Each $p'$-line $\omega$ has one full-defect block. At $p=2$, non-full blocks lie above $B_{\mathrm{St}}$ with central two-defect, whereas at $p=3$ non-full positive-defect blocks have $C_3$ defect. For $p=5,7$, a Sylow $p$-subgroup has order $p$, so positive-defect $B$ is full. On $X$, restore the central $p$-kernel to defect $D$. Thus these cases use identity for $D$.

At $p=2$, faithful degrees over nontrivial central $2$-lines in $2.S$, $6.S$, $4_i.S$ and $12_i.S$ are even. Thus full-defect $B$ has height-zero characters killing central $C_4^2$ and can be treated on $3.S=SL_3(4)$ before inflation. Each central $C_3$-line carries one full block. Put $H=PGL_3(4)=S.3$ and choose a Sylow two-subgroup $P$. The Borel torus $C_3^2$ acts faithfully on $P$ via both root coordinates, so $C_H(P)\leq P$. The principal block $B_0$ has a unique principal cover to $H$, and its full automorphism quotient over $H$ is $C_2^2$. Covers above $H$ and intermediate covers without the outer $3$-element are unique through extensions by $2$-groups. Thus $(\chi,\tau)$ supplies $\geq_c$ block relations.

For nontrivial central $\beta$ of $C_3$, the field and graph involutions $f,g$ both invert $\beta$, whereas $fg$ and the diagonal three-element $\delta$ fix $\beta$. Thus the ordinary outer stabilizer is $\langle\delta,fg\rangle\cong C_3\times C_2\cong C_6$. A mixed stabilizer can also contain $f$ or $g$ combined with a Galois automorphism inverting $\beta$. Moreover these returns are retained for $\beta$. On the ordinary $C_3$ layer, the cover set has size $1$ or $3$, and the cyclic-cover $C_3$ torsor matches both sides. For stable $B$, the cover is unique over the $C_2$ layer. If there are three $C_3$ covers, then $fg$ commutes with the regular $\operatorname{Lin}(C_3)$ action on $C_3$ covers, hence translates. Its order divides $2$, forcing trivial translation. Moreover the remaining $C_6$ subgroup is the two-layer, with $B$ as unique cover. Extend the chosen $C_3$ twist to the unique character of $C_6$ trivial on $C_2$. Both factors are characteristic in $C_6$, so the mixed stabilizer of $\beta$ preserves the twist. Block-butterfly preserves $M$ for every coefficient $M$ on the actual semidirect product.
\end{proof}

\begin{lemma}\label{lem:linear-PSL34-three}
Let $X$ be the universal covering group of $S=PSL_3(4)$. Moreover, at $p=3$, central-character fibers $\Irr(X\mid\omega)$ admit blockwise comparisons on normalizers $N$ and inertia layers $J$, with mixed action and $X$ quotient transport.
\end{lemma}
\begin{proof}
Thus use $(\chi,\tau)$ as center-preserving pair with $W$ notation from Lemma~\ref{lem:linear-PSL34-two}.

At $p=3$ on the trivial central line, let $P\in\operatorname{Syl}_3(S)$. The actual normalizers are $M=3^2\rtimes Q_8$ and $K=C_{2,t}\times(3^2\rtimes GL_2(3))$, where the graph-field involution $t$ centralizes $M$. Moreover the kernel of the $K$-action on $P$ is $P\times\langle t\rangle$. For each intermediate group $J$, quotient by $J\cap\langle t\rangle$. Its Sylow $3$-subgroup $\overline Q$ is normal and self-centralizing. Hence $\overline B$ is its unique $3$-block, and only a character of $\langle t\rangle$ labels a cover. When $J$ contains an outer $3$-element, a Sylow subgroup $Q$ above $P$ still satisfies $Q\cap S=P$, and Sylow correspondence transports label $\lambda$. The unique full-defect block $B$ of $S$ has height-zero degrees $1,20,35,35,35,64$. Moreover the base pair $(\chi,\tau)$ is blockwise. Involution $t$ fixes parents. Choose matching sign on $S.\langle t\rangle$ by index-two upgrade, extending to $\epsilon$ of $S_3\times C_2$ that is trivial on $S_3$. This sign $\epsilon$ is fixed by mixed stabilizer $I$ and supplies label $\lambda$ for each intermediate group containing $t$. The other layers have unique covers $B_J$. Moreover comparison retains coefficients for $D_{12}$.

Now let $\alpha$ be nontrivial on central $C_4^2$. The diagonal three-element $\delta$ permutes three nontrivial $2$-lines and kernels $W$ within either type. On fixed $4$-kernel $W$, the outer stabilizer is $V_4$. For each quotient type $X/W$, exactly one involution centralizes cyclic order-$4$ centre $Z$, while the others invert $Z$. The fixed-subgroup orders are $(2,2,4)$ and $(2,4,2)$. In each tuple the entry $4$ identifies the involution fixing faithful character $\alpha$. Thus its ordinary stabilizer is $C_2$, and a nontrivial $\beta$ can only shrink it. At $p=3$, each central $3'$-line has unique full-defect block $B$, so the pair $(\chi,\tau)$ is blockwise. Apply the upgrade to $X/W$, then transport and conjugate kernels $W$. Mixed returns in $(\chi,\tau)$ permit simultaneous inversion of $\alpha$ by Galois and outer $a$.

For the remaining $2$-line at $p=3$, take $X_0=2.S$ with central involution $z$ and the actual outer realization $Y/X_0\cong V_4$. Let $P\in\operatorname{Syl}_3(X_0)$, $M=N_{X_0}(P)$ and $K=N_Y(P)$. Modulo $z$, the centralizer of $P$ in $K$ is $P\times\langle t\rangle$. A lift centralizing $P$ modulo $z$ also centralizes $P$, since its commutator map belongs to $\operatorname{Hom}(P,C_2)=1$. Hence $C_K(P)=P\times R$, where $R$ is the unique Hall $3'$-subgroup of order $4$ and contains $z$. The group $R$ may be $C_4$ or $V_4$. Moreover its two characters faithful on $z$ give $R$ root labels.

Faithful height-$0$ degrees are $10,10,28,28,64,70$. In the three involutory outer directions $t_1,t_2,t_3$, $t_1$ exchanges both equal-degree pairs, $t_2$ exchanges the degree-$28$ pair, and $t_3$ exchanges the degree-$10$ pair. Thus each index-two direction $t_i$ has a moving parent $\chi_i$. By one-or-two-cover criterion, $t_i$ has unique global cover $B_i$. Locally $b_i$ is unique by Sylow correspondence. Thus $R$ has faithful labels in one orbit $\Omega$ on the layer containing $R$ and at the top. All three $2$-layers and the top $V_4$ layer have unique covers $B_J$. Thus the original pair $(\chi,\tau)$ keeps block conditions without new sign $\epsilon$ or dimension restriction. Mixed action on $v$ retains nonrational extension values.
\end{proof}

\begin{lemma}\label{lem:linear-PSL34-five-seven-trivial}
Let $X$ be the universal covering group of $S=PSL_3(4)$, and let $p\in\{5,7\}$. Moreover, on the trivial central fiber $\Irr(X\mid1_Z)$, the actual normalizer pair $(\chi,\tau)$ gives comparisons and block identities on $J$ inertia layers, retaining mixed returns $h$.
\end{lemma}
\begin{proof}
For $p=5,7$ on the trivial line, take $K=F\times S_{3,r}$, with $M=N_S(P)\unlhd F$ and $F/M=C_{2,u}$. At $p=5$, take $F=5\rtimes 4$ and $M=D_{10}$, at $p=7$, take $F=7\rtimes 6$ and $M=7\rtimes 3$. Maximal-subgroup data place them inside $A=\operatorname{Aut}(S)$ and show that $K$ maps onto the full outer group $D_{12}$. The local $M$-characters have $2$ and $3$ outer-fixed points for $p=5,7$, with one pair exchanged by $u$. For $p=5$ the fixed global degrees are $(1,64)$ and the exchanged pair has degrees $(63,63)$. For $p=7$ the fixed degrees are $(1,20,64)$ and the exchanged pair has degrees $(45,45)$.
The fixed parents $\chi$ have integer-valued upper extensions. For $p=5$, fixed local parents have extensions over $\mathbb Q(i)$. For $p=7$, their values lie in $\mathbb Q(\zeta_6)$. Both fields are fixed by $\mathcal H_p$. The moving parents have ordinary inertia $S.S_{3,r}$, and their actual extensions on the $C_3$ and $C_2$ layers use period rows of tables $T$. Thus locally tensor these extensions with $S_{3,r}$ characters. The pair $(\chi,\tau)$ retains action on $p$-power roots and resulting mixed returns $h$.

For intermediate covers choose $\delta$ of order $3$ in $S_{3,r}$ and an involution $r$. Over $H=S.\langle\delta\rangle$, the three covers are matched by $\operatorname{Lin}(C_3)$ labels by common Sylow correspondence. Choose $r$ sign on $S.\langle r\rangle$ by the index-two upgrade. Over $S.\langle\delta,r\rangle$, restriction and induction from the three $C_3$ covers connect trivial, sign and standard $S_3$ labels.

The layers generated by $u$ and $ur$ each have a unique cover $B$. Indeed, the involution exchanges bottom characters $\chi_1,\chi_2$, whereas two covers force $\chi_1,\chi_2$ fixed. Over $S.\langle\delta,u\rangle$, each $H$-cover has unique cover $B$. The two covers over $S.\langle u,r\rangle$ are distinguished by the $r$-label. For $S.\langle\delta,ur\rangle$, the fixed $C_3$-cover has unique upper $B'$, while two $C_3$-covers induce to one cover. At $A$, each cover from $S.\langle\delta,r\rangle$ has unique cover, since it contains $u$-exchanged characters. Therefore the same $\delta$-label, $r$-sign and cover steps treat $A$ subgroups and their conjugates. When $\mathcal H_5$ inverts the $\mu_3$ labels, both sides move together under $\mathcal H_5$.
\end{proof}

\begin{lemma}\label{lem:linear-PSL34-five-seven-central}
Let $X$ be the universal covering group of $S=PSL_3(4)$, and let $p\in\{5,7\}$. Moreover, on nontrivial fibers $\Irr(X\mid\omega)$, comparisons and identities hold at inertia $J$, retaining mixed returns and quotient transport $X/W$.
\end{lemma}
\begin{proof}
Thus use the center-preserving pair $(\chi,\tau)$ and notation $W$ from \ref{lem:linear-PSL34-two} and~\ref{lem:linear-PSL34-three}.

Return to central characters $(\alpha,\beta)$ of $C_4^2\times C_3$. If $\alpha$ has order $4$, the actual ordinary stabilizer of faithful $\alpha$ on fixed quotient $X/W$ is at most $C_2$. The blockwise cyclic-Sylow pair $(\chi,\tau)$, index-two upgrade and transport treat $\alpha$. Galois inversion of $\alpha$ values and mixed return remain in $(\chi,\tau)$. If $\alpha$ has order $2$ and $\beta\ne1$, the intersection of the $V_4$ stabilizer of $\alpha$ with the $C_6$ stabilizer of $\beta$ is generated by graph-field involution $t$. Thus index-two comparison applies to $\alpha$.

For $\alpha=1$ and $\beta\ne1$, work on $X_0=3.S=SL_3(4)$. Its ordinary outer stabilizer is $C_6=\langle\delta\rangle\times\langle t\rangle$, where $\delta$ has order $3$ and $t$ is graph-field. Moreover at $p=7$, the fixed $\beta$-line has height-zero degrees $15,15,15,45,45$. The diagonal element $\delta$ cycles the three degree-$15$ parents, while $t$ fixes them. The two degree-$45$ parents extend over $\langle\delta\rangle$ and are exchanged by $t$. Their inertia quotients are respectively $C_2$ and $C_3$. Retain the cyclic-Sylow pair $(\chi,\tau)$ and on inertia $I$ use index-two $c$ or cyclic-cover. Moreover returns use $T$ and actual action on period labels $\lambda$.

Moreover, at $p=5$, the same line $\beta$ has degrees $21,63,63,84$. The element $\delta$ fixes these parents, while $t$ exchanges the degree-$63$ pair and fixes other parents. Let $Y/X_0=C_6$ and $H/X_0=\langle\delta\rangle$. Moreover the base block has $1$ or $3$ covers in $H$. If there are three, then $t$ commutes with the regular $\operatorname{Lin}(C_3)$ action on the torsor of $H$ covers, hence translates with order dividing $2$. Thus $t$ fixes all three covers. Every $H$-cover contains characters above both degree-$63$ parents. A unique cover $B$ contains all extensions, while the regular $C_3$-torsor gives each parent one $H$ extension per cover. Thus involution $t$ exchanges these sets within every $H$-cover. Thus each $H$-cover has unique upper cover. Over $X_0.\langle t\rangle$, the cover is also unique. Also $21,84$ parents extend over $C_6$. Moreover extend the matching $C_3$ twist uniquely to a $C_6$-character trivial on $\langle t\rangle$. Moreover the characteristic factors of $C_6$ keep mixed comparison. Thus the degree-$63$ pair has ordinary inertia $H$ and uses $H$ torsor. Thus $H$-covers need not number $3$. All layers match.

For the order-$2$ central line with $\beta=1$, use the notation $X_0=2.S$, $z$, $Y$, $P$, $M$, $K$ and the order-four group $R$ from Lemma~\ref{lem:linear-PSL34-three} at $p=3$. At $p=5,7$, the actual centralizer is $C_K(P)=P\times R$, where $R$ has order $4$ and contains $z$. The two characters of $R$ faithful on $z$ are the local root labels. If $R\cong C_4$, these labels take the values $i$ and $-i$ on a generator. If $R\cong C_2^2$, both are rational. For odd $k$, $p^k$ acts on $C_4$ labels. At $p=7$ it exchanges them, while at $p=5$ it fixes them, whereas the $C_2^2$ labels are fixed. Retain $R$ root Galois action. Let $J_r/X_0=\langle r\rangle$ be the order-two direction containing $R$. The other two directions have centralizer $P\times\langle z\rangle$ and hence a unique full-defect $B$ on the faithful line.

For $p=5$, the quotient $K/P$ is a central $C_2$ extension of $C_4\times C_2$. If $x$ and $y$ lift both generators, then $[x,y]\in\langle z\rangle$ and $[x^2,y]=1$. Since $M/P=\langle z,x^2\rangle$, the group $R$ centralizes $M$. For $p=7$, one has $M/P=\langle z\rangle\times C_3$, and commutators vanish by $\operatorname{Hom}(C_3,C_2)=1$. Thus $R$ centralizes $M$ in both cases. Roots give $2$ covers on $MR$. At the top $K$, they form one orbit $\mathcal O$ or two fixed orbits. Choose $\epsilon$ on $J_r$ by index-two upgrade, extend to $V_4$, and apply it to $(\chi,\tau)$. The sign $\epsilon$ is mixed-action fixed. Other $2$-layers have unique covers $B_i$, while top covers depend on $R$ root orbits. Thus $\epsilon$ gives block relation at every layer $J$, retaining mixed comparison and coefficient spaces.
\end{proof}

\begin{proposition}\label{prop:linear-exceptional-three-four}
$X$ is the universal cover of $PSL_3(4)$. For every $p$, inductive Alperin--McKay--Navarro holds for $X$.
\end{proposition}
\begin{proof}
By \ref{lem:linear-PSL34-two} and~\ref{lem:linear-PSL34-three}, $p=2,3$ follow. For $p=5,7$, Lemmas~\ref{lem:linear-PSL34-five-seven-trivial} and~\ref{lem:linear-PSL34-five-seven-central} treat $\omega=1$ and $\omega\ne1$ fibers, respectively. Since $|X|=2^{10}3^3\cdot5\cdot7$, each other $p$ gives defect $0$ and the identity pair for $X$.

The two-primary central lines at $p=2$ are covered by Lemma~\ref{lem:a-two-exceptional-covers}. At odd $p$, root labels $\lambda$ and unique-cover arguments give $J$ block identities for the same pair $(\chi,\tau)$. By \ref{prop:index-two-block-upgrade}, index-two steps for $J$ and transport via \ref{prop:inner-central-butterfly} retain coefficients $V$ with inverse factors and $h$ central mixed returns. The quotients $X/W$ have cyclic centre and exhaust $X$ central characters. Hence $X$ satisfies it, as do required quotients $X/W$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family-linear}]
Write $S=\mathrm{PSL}_n(q)$ and use $X=\mathrm{SL}_n(q)$ as its usual cover. In characteristic $p\mid q$, apply Proposition~\ref{prop:linear-defining}. For $p=2$, use Theorem~\ref{thm:family-linear-unitary-two}. For odd $p\nmid q$ and $n\geq3$, the $p\nmid q-1$ and $p\mid q-1$ cases follow from Propositions~\ref{prop:linear-odd-nonsplit} and \ref{prop:linear-odd-split}. These $p$ cases cover all semisimple $s$ and weights, with $\chi,\tau$ giving ordinary and mixed relations on $N_X(R)$.

For $n=2$, Section~\ref{sec:linear-norm} treats odd $p\mid q-1$ and Proposition~\ref{prop:rankone-nonsplit-principal} treats odd $p\mid q+1$. For remaining $B$ with noncentral defect, apply Proposition~\ref{prop:rankone-nonprincipal}. These $n=2$ arguments use torus sources and $n=2$ operators, independently of the $\mathrm{SU}_n(q)$ family theorem. For defect-$0$ or central-defect $B$, use identity. If $p\nmid|S|$, no noncentral radical $p$ subgroup exists.

For exceptional $S$ multipliers, the isomorphisms $\mathrm{PSL}_2(4)\cong\mathrm{PSL}_2(5)\cong A_5$, $\mathrm{PSL}_2(9)\cong A_6$ and $\mathrm{PSL}_4(2)\cong A_8$ use Theorem~\ref{thm:family-alternating}. The group $\mathrm{PSL}_3(2)\cong\mathrm{PSL}_2(7)$ uses rank-one construction. For $\mathrm{PSL}_3(4)$, Proposition~\ref{prop:linear-exceptional-three-four} covers the universal group of $S$. Moreover, the $S$ constructions preserve central characters $\nu$ and all common central quotients. Ordinary $V$ coefficient spaces and mixed $\chi,\tau$ comparisons are retained. Thus $S$ satisfies the inductive conditions of Section~\ref{sec:preliminaries}.
\end{proof}

\chapter{Unitary groups}\label{sec:unitary}

\begin{theorem}\label{thm:family-unitary}
Let $S$ be a finite simple unitary group, and let $p$ be any prime.
Then $S$ satisfies the inductive Alperin--McKay--Navarro condition
at $p$.
\end{theorem}
\section{Blocks in defining characteristic}\label{sec:unitary-defining}
\begin{lemma}\label{lem:unitary-defining-centralizer}
$X=\mathrm{SU}_n(q)$ is in usual-cover range, with $q=p^f$ and $n\geq3$. Let $P$ stabilize a maximal isotropic flag. For $g$ of $p'$-order in the actual $X$ semilinear ambient, if $g$ centralizes $P$ then $g$ acts trivially on $X$. Hence the defining-characteristic $\chi,\tau$ pair satisfies common trace criterion on $\nu$ fibers and common central quotients. The $2f$ field period includes graph action.
\end{lemma}
\begin{proof}
Now $X$ uses the standard Hermitian form over $\mathbb F_{q^2}$ in antidiagonal coordinates. Let $P$ be the upper unitriangular Sylow $p$ subgroup stabilizing a maximal isotropic flag. $B=N_X(P)$. For $X$, the type-${}^2A$ data of \cite{RuhstorferDefining} treat both $p$ parities and retain the usual $X$ cover range, upper central character $\nu$ and same pair $(\chi,\tau)$. The centre $Z(X)$ consists of scalars $zI$ with $z^{q+1}=z^n=1$. Thus $|Z(X)|=(n,q+1)$ is prime to $p$. Outside the defect-$0$ Steinberg block, Section~\ref{sec:preliminaries} labels $X$ full-defect blocks by $\nu\in\operatorname{Irr}(Z(X))$. The local $B$ blocks have these same $\nu$ labels, preserved by \cite{RuhstorferDefining}. Thus $\chi,\tau$ lie in components selected by $e_\nu$, namely $B_\nu$ and its local Brauer correspondent $b_\nu$. For $B_\nu,b_\nu$, height-$0$ means $p'$-degree, while the field--graph $2f$ period remains in stabilizer data.

Write $E_i=E_{i,i+1}$. For nonadjacent reflected positions $i,n-i$, the stated elements of $P$ have first terms $tE_i-t^qE_{n-i}$, with $t\in\mathbb F_{q^2}$. Choose two parameters independent over $\mathbb F_q$. Their coefficient vectors are independent over $\mathbb F_{q^2}$, separating $E_i$ and $E_{n-i}$ in the linear span of $P-I$. If $n$ is even, a trace-zero $t\ne0$ gives the middle simple-root matrix $E_{n/2}$. In characteristic $2$, the trace-zero subspace is $\mathbb F_q$, so such $t$ exists.

For $n=2m+1$, the middle $P$ rank-one unitary root group contains $I+tE_m-t^qE_{m+1}+uE_{m,m+2}$ with $u+u^q=-t^{q+1}$. First use $t=0$ and a nonzero trace-zero $u$ to obtain $E_{m,m+2}$ in the span. Then subtract it. $t_1,t_2$ independent over $\mathbb F_q$ separate $E_m,E_{m+1}$. In characteristic $2$, the calculation has plus signs and $u+u^q=t^{q+1}$. It uses no division by $2$. Thus all $E_i$ lie in the $P-I$ span in either characteristic. Solving $E_i$ centralizer equations gives $C_{\mathrm{GL}_n(\mathbb F_{q^2})}(P)=\{aI+bE_{1n}\mid a\ne0\}$. Conversely, $aI+bE_{1n}$ centralizes the upper unitriangular group. Thus $\mathrm{PGU}_n(q)$ receives a $p$-group image from the unitary centralizer.

$\mathrm{PGU}_n(q)\rtimes\langle F_p\rangle$ is the ordinary unitary frame with $2f$ field period and graph word $F_p^f$. Moreover, the $P$ relative-root realization has an $\mathbb F_{q^2}$-valued coordinate taking every value, including $t$ for $n=3$. An upper normalizer $a$ scales this coordinate. Thus $g$ centralizing $P$ satisfies $ct^{p^j}=t$ for every $t\in\mathbb F_{q^2}$. The choice $t=1$ gives $c=1$, and the remaining parameters give $2f\mid j$. Hence $g$ has inner-diagonal action in the $p$-group image above. For a $p'$ actor its image is trivial. Thus $\chi,\tau$ share the same centralizer scalar $\kappa$. By Proposition~\ref{prop:defining-common-trace}, this $\chi,\tau$ pair has block relations on $X$ and its common central quotients. For $p=2$, retain field period $2f$ without an independent graph involution.
\end{proof}

\begin{proposition}\label{prop:unitary-defining}
Let $q=p^f$ and let $X=\mathrm{SU}_n(q)$, $n\geq3$, have simple central quotient $S$. The defining-characteristic $\chi,\tau$ pair has full mixed relation on $X$, including all common central quotients.
\end{proposition}
\begin{proof}
Now $2f$ is the actual field period. For $g$ of $p'$ order centralizing $P$, field and inner-diagonal images are $1$. Thus $\chi,\tau$ matrices from \cite{RuhstorferDefining} share centralizer scalar $\kappa$. The Sylow normalizer $N_X(P)$ has index $1$ modulo $p$, so Proposition~\ref{prop:defining-common-trace} gives $\chi,\tau$ ordinary block identities. Central $\nu$ labels distinguish full-defect blocks, and $\mathrm{St}_X$ block uses identity. Since $Z(X)$ has $p'$ order, the $\chi,\tau$ argument applies to $X/Z$ for each common $Z\leq Z(X)$.
\end{proof}

\section{The principal block case}\label{sec:unitary-principal}

\begin{proposition}\label{prop:unitary-one-period-source-traces}
Let $\ell$ be an odd divisor of $q+1$, $X=\mathrm{GU}_n(q)$ and $G=\mathrm{SU}_n(q)$. The $X$ field--graph ambient is cyclic by \eqref{eq:U-actual-field-graph}.
\begin{itemize}
\item[(i)] $\chi,\tau$ principal-block models have canonical global $\chi$ and local source $\tau$ norm traces \eqref{eq:U-one-period-canonical-norm} and \eqref{eq:U-one-period-source-norm}.
\item[(ii)] Moreover, the $\chi,\tau$ degree-unit comparison is \eqref{eq:U-one-period-Ennola-unit}.
\item[(iii)] For $W$ a common central kernel, the $(\chi,\tau)$ models with Hessian endpoint \eqref{eq:U-Hessian-actual-normalizer} give $W$-quotients and every regular determinant $\delta$-fiber the same $(\chi,\tau)$ block-trace relation.
\end{itemize}
\end{proposition}

For $q=p^F$, let $\phi$ be entrywise $p$-Frobenius in the unitary model. Let $T=(\mu_{q+1})^n$, let $A=T_\ell$ and $P\in\operatorname{Syl}_\ell(\mathfrak S_n)$, and set $D=A\rtimes P$ and $R=D\cap G$. The $K_0$ toral kernel is \eqref{eq:U-one-period-odd-field-kernel}. Moreover, retain $X,G$ source and action conventions of Proposition~\ref{prop:unitary-one-period-source-traces}.
\begin{lemma}\label{lem:unitary-one-period-field-hessian}
$a=v_\ell(q+1)$ and $d_0=\operatorname{ord}_\ell(p)$ in the preceding setup.
\begin{itemize}
\item[(i)] The $\Gamma=\langle\phi\rangle$ field--graph group and toral $K_0$ kernel have forms \eqref{eq:U-actual-field-graph} and \eqref{eq:U-one-period-odd-field-kernel}. Moreover, $K_0$ has odd $\ell'$-order and retains toral valuation $a$ on cyclic sublayers.
\item[(ii)] When $(n,\ell,a)=(3,3,1)$, the actual $N_G(R)$ normalizer is \eqref{eq:U-Hessian-actual-normalizer}, including $q=2$, and its $K_0$ extension is a direct product.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Indeed, $X=\mathrm{GU}_n(q)$, $G=\mathrm{SU}_n(q)$ and $q=p^F$. In the identity Hermitian model over $\mathbb F_{q^2}$, the equation $g^{qT}g=I$ gives \refstepcounter{equation}\label{eq:U-actual-field-graph}$\gamma(g)=g^{-T}=g^q=\phi^F(g)$, $\phi^{2F}=1$. Here $\phi$ is entrywise $p$-Frobenius, and the actual field actor $\Gamma=\langle\phi\rangle$ has order $2F$. Thus $\gamma=\phi^F$ in \eqref{eq:U-actual-field-graph}, without independent graph factors. On $X$ antidiagonal models, retain the actual $\gamma$ inner correction and corresponding returns.
Now $\ell$ is odd with $\ell\mid q+1$, and put $a=v_\ell(q+1)$. The diagonal torus $T=(\mu_{q+1})^n$ and its $\ell$-part $A$ give $D=A\rtimes P$, $R=A^0\rtimes P$ and $A^0=\{(x_i)\mid\sum_i x_i=0\}$, where $P\in\operatorname{Syl}_\ell(\mathfrak S_n)$ and $A^0$ is written additively. The $P$ permutation matrices are unitary, fixed by $\phi$, since $\ell$ is odd, the elements of $P$ have determinant $1$. Thus the above $A^0,P$ augmentation and affine-source calculations apply. $A^0$ finite modules use the same $P$ permutations. The exceptional $(n,\ell,a)=(3,3,1)$ parameters remain, and each nontrivial $\ell'$-degree affine period is $\ell$, with $n=\ell^{k+1}$. However, the $A^0,P$ finite-source identification alone gives no $X$ global unitary norm-trace formula.
Put $d_0=\operatorname{ord}_\ell(p)$ and $s=v_\ell(F)$. Since $p^F\equiv-1\pmod{\ell^a}$, the order $d_0$ is even and $v_2(d_0)=v_2(2F)$. Write $F=(d_0/2)m$ with $m$ odd. Thus lifting exponents gives $a=v_\ell(p^{d_0/2}+1)+v_\ell(m)$. Moreover $d_0$ is prime to $\ell$, so $v_\ell(m)=s$. Consequently $\operatorname{ord}_{\ell^a}(p)=d_0\ell^s$, and the actual toral kernel is \refstepcounter{equation}\label{eq:U-one-period-odd-field-kernel}$K_0=\ker[C_{2F}\longrightarrow(\mathbb Z/\ell^a\mathbb Z)^\times]$, $|K_0|=2F/(d_0\ell^s)$. This kernel has odd $\ell'$-order, since $d_0$ removes the entire two-part of $2F$, and $\ell^s$ removes its entire $\ell$-part. By $A^0$ root-vector support, a monomial-field $A^0$ centralizer has field projection in $K_0$ and trivial permutation. If a cyclic $K_0$ sublayer has order $c$, then $c\mid F$ because $c$ is odd and divides $2F$. Put $q_0=p^{F/c}$, so $q=q_0^c$. Now $q_0\equiv-1\pmod\ell$, and the odd $\ell'$-value of $c$ gives $v_\ell(q+1)=v_\ell(q_0^c+1)=v_\ell(q_0+1)+v_\ell(c)=v_\ell(q_0+1)=a$. Both $q,q_0$ fields retain unitary type and valuation $a$ on both toral bases.
(ii) For $n=\ell=3$ and $v_3(q+1)=1$, choose $\zeta\in\mu_{q+1}$ of order $3$. Moreover, the clock matrix $C=\operatorname{diag}(1,\zeta,\zeta^2)$, a three-cycle matrix $Y$ and $\zeta I$ define $R=\langle C,Y,\zeta I\rangle\cong3_+^{1+2}$. The natural $R$ representation is absolutely irreducible, with $C_X(R)=\mu_{q+1}$. Put $t=\zeta-\zeta^2$ and $\mathcal F_0=(\zeta^{ij})_{0\leq i,j\leq2}$. Then $t^q=-t$, $tt^q=3$, $\mathcal F_0^{qT}\mathcal F_0=3I$ and $\mathcal F=t^{-1}\mathcal F_0\in\mathrm{SU}_3(q)$. Indeed, the $(i,j)$ entry of $\mathcal F_0^{qT}\mathcal F_0$ is $\sum_{k=0}^2\zeta^{k(j-i)}$, equal to $3$ for $i=j$ and to $0$ otherwise. The identity $tt^q=3$ therefore gives $\mathcal F^{qT}\mathcal F=I$. Moreover, $\det\mathcal F_0=-3t=t^3$, and hence $\det\mathcal F=1$.
The unitary shear $\mathcal U=\operatorname{diag}(1,\zeta,\zeta)$ has determinant $\zeta^2$. Fourier interchange and shear generate $\mathrm{SL}_2(3)$ on $R/Z(R)$. Here $\zeta^2$ is not a cube in $\mu_{q+1}$ because $v_3(q+1)=1$. Consequently $\mathrm{SL}_2(3)$ determinant modulo cubes has nontrivial image $C_3$ and kernel $Q_8$. The $\mathcal F$ Fourier matrix has determinant $1$, and each $Q_8$ lift can be rescaled to determinant $1$. Since $C_G(R)=Z(R)$, we have $N_G(R)/R\simeq Q_8$. Thus the actual endpoint is \refstepcounter{equation}\label{eq:U-Hessian-actual-normalizer}$N_G(R)=R\rtimes Q_8$. This includes $q=2$, where $G=N_G(R)$ and the $G$ system is the identity. The standard $K_0$ fixes $R$ pointwise, and the kernel of pointwise-$R$ automorphisms on the normalizer embeds in $\Hom(Q_8,C_3)=1$. Hence $K_0$ fixes $N_G(R)$, so the extension by $K_0$ is a direct product. No independent $\gamma$ graph layer enlarges the odd cyclic $K_0$ kernel.
\end{proof}
\begin{lemma}\label{lem:unitary-one-period-norm-traces}
Now take $q=q_0^c$ as an odd $\ell'$ field sublayer, with actual $\alpha$ field generator and degree-one $X$ colour principal packet.
\begin{itemize}
\item[(i)] Moreover, the global $\chi$ has canonical norm trace \eqref{eq:U-one-period-canonical-norm}, with actual $\alpha$ return and aligned mixed model.
\item[(ii)] Local $\tau$ has canonical source norm trace \eqref{eq:U-one-period-source-norm}, with $\alpha$ generator and return.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Write $q=q_0^c$ for an odd $\ell'$-field layer. Thus entrywise $\alpha=\phi^{2F/c}$ has order $c$. The unitary Frobenius $F_0(g)=(g^{q_0T})^{-1}$ generates the same group, but equals $\alpha^{(c+1)/2}$ and need not equal $\alpha$. For actual $\alpha$ powers, use Gyoja norm $N_{i,t}$ with $ti\equiv(c,i)\pmod c$, as in \cite[Section 2]{ImaiTsushimaUnitaryWeil}. The $N_{i,t}$ torus norm and coefficient transport use $F_0,\alpha$ as identified.

The canonical extended $U_1,U_2$ Heisenberg--Weil source satisfies the $N_{i,t}$ all-powers norm identity of \cite[Theorem 7.1]{ImaiTsushimaUnitaryWeil}. Its $N_{i,t}$ identity is compatible with $U_1,U_2$ induction and restriction by \cite[Lemma 2.1]{ImaiTsushimaUnitaryWeil}. Inflation and $N_{i,t}$ product transport work. Apply these to $U_1,U_2$ and their common centre by \cite[Lemmas 3.47--3.48]{GMdraft}. Thus $\Gamma_\omega$ wave-front GG model receives $U_1,U_2$ norm traces via inflation and $U_1,U_2$ induction, while $U_1,U_2$ retain common central action by products. $p=2$ is included, and normalized $u^{2F}=a_0$ inner return is retained. Next compare $\chi$ single labels.
Moreover, the $K_0$ field kernel fixes $s$ in the degree-one $X$ principal packet. A label has partitions $\lambda_i$, with rational Specht coefficients for $W_s=\prod_i\mathfrak S_{|\lambda_i|}$. For $w_0$ the unitary longest element, use the $W_s$ rational extension. On $c$ field factors, the genuine cyclic $T_{\mathrm{cyc}}$ tensor permutation transports the $W_s$ coefficient with trace $\operatorname{tr}((A_1\otimes\cdots\otimes A_c)T_{\mathrm{cyc}})=\operatorname{tr}(A_1\cdots A_c)$. Moreover, the $T$ Lefschetz norm formula of \cite[Section 2, Proposition 2.2, and Section 8]{DigneMichelShintani1989} applies to $X$ type-$A$ linear/unitary uniform labels of \cite{DigneMichelLinearUnitary1987}. The $T_{\mathrm{cyc}}$ trace sends each $W_s$ Weyl coefficient to its $q_0$ smaller-field coefficient. Since $c$ is odd, the $\lambda_i$ label sign stays unchanged. The $N_{i,t}$ signed norm transports degree-one $T$ colours without another orbit permutation. By $\operatorname{Sh}$ isometry, $\operatorname{Sh}(\widetilde\chi)=\zeta_\chi\chi_0$ with the same $\lambda_i$ partitions. The $X$ uniform expansion includes cuspidal $\lambda_i$ labels, without assuming $X$ ordinary Borel Harish--Chandra membership of $\lambda_i$.
For $\chi$, GG normalization fixes $\zeta_\chi$ in this comparison. The wave-front $\Gamma_\omega$ satisfies $\langle\Gamma_\omega,\chi\rangle=1$. Its $q_0$ counterpart has multiplicity $1$ for $\chi_0$. Accordingly restrict the actual $\Gamma_\omega$ canonical GG operator to the unique $\chi$ summand. Moreover, the $\Gamma_\omega$ norm trace gives the $q_0$ GG character, whose $\chi_0$ coefficient is $1$. Distinct $\chi$ transported labels remain distinct, and $\operatorname{Sh}$ isometry makes other summands orthogonal to $\chi_0$. Hence the comparison gives $\zeta_\chi=1$ and \refstepcounter{equation}\label{eq:U-one-period-canonical-norm}$\operatorname{tr}P_\chi(x)=\chi_0(N_{i,t}(x))$. Only the $\chi$ multiplicity-one summand is used. No $\Gamma_\omega$ multiplicity-freeness is assumed. Moreover, the $N_{i,t}$ all-powers identity makes \eqref{eq:U-one-period-canonical-norm} compatible with $K_0$ cyclic sublayers and actual field return.
$\widetilde\chi$ degree-one parents in \cite[Proposition 3.46]{GMdraft} include $\ell$-divisible degrees. The $\widetilde\chi$ wave-front models use the same $U_1,U_2$ raw Heisenberg, Fourier and tensor operators. $\alpha$ raw canonical action and $K_0$ aligned mixed model differ by $\lambda$, a genuine character. Occupied degree-one $X$ orbits lack even-orbit Gauss correction. $2$-primary or $\ell$-primary normalization roots remain. Moreover, in $p=2$, the explicit $\sqrt2$ normalization carries the prescribed $2$-primary field correction. Since $|K_0|$ is odd and prime to $\ell$, the relative character is $\lambda=1$. Thus the $\chi,\tau$ aligned pair retains actual trace \eqref{eq:U-one-period-canonical-norm}.
(ii) For $x$ a source test centralizing $D=A\rtimes P$, the permutation is trivial with $K_0$ field projection. Its $W_s$ rational Specht coefficients are fixed, with $1$ as field operator. Thus the $T$ source calculation takes induced torus $x$ trace on actual fixed cosets, using $T$ surjective connected unitary norm and unique $\ell$ smaller-field parameter. Thus this gives \refstepcounter{equation}\label{eq:U-one-period-source-norm}$\operatorname{tr}P_\tau(x)=\tau_0(N_{i,t}(x))$. Moreover, the actual $P_\tau$ induced matrices use connected $T$ norm. The monomial normalizer of $T$ is disconnected, not assumed connected. The $\lambda_i$ partitions and $\tau$ source lines use $X$ unitary GM transpose convention. Thus the $N_{i,t}$ source identity \eqref{eq:U-one-period-source-norm} uses the same $\alpha$ field generator and return as \eqref{eq:U-one-period-canonical-norm}.
\end{proof}
\begin{lemma}\label{lem:unitary-one-period-unit-traces}
$h\in\{0,1\}$ is the common parent height for $X$ degree-one colours in Lemma~\ref{lem:unitary-one-period-norm-traces}.
\begin{itemize}
\item[(i)] Moreover, $F(q)$ has hook ratio \eqref{eq:U-one-period-Ennola-unit}, with $F(q)/F(q_0)\equiv1\pmod\ell$.
\item[(ii)] The $\chi,\tau$ norm traces give the normalized $\chi,\tau$ trace comparison and ordinary $J$ intermediate-block relations for the same $\chi,\tau$ mixed pair.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For degree-one $X$ colors put $N=\binom n2$ and $b(\lambda)=\sum_j(j-1)\lambda_j$. By the hook formula for $F(q)$, we have
\refstepcounter{equation}\label{eq:U-one-period-Ennola-unit}
\[
 F(q)=\frac{|\mathrm{GU}_n(q)|/\chi(1)}{|T\rtimes\mathfrak S_n|/\tau(1)}
 =q^{N-\sum_i b(\lambda_i)}
   \prod_i\prod_{h\in H(\lambda_i)}
                    \frac{q^h-(-1)^h}{h(q+1)}.
\]
With $z=-q$, the hook factor is $(-1)^{h-1}(z^h-1)/(h(z-1))$. For $\ell\mid h$ as well, write $z=1+y$ with $y\in\ell\mathbb Z_\ell$. The integral $z$ expansion from the linear calculation is $\frac{z^h-1}{h(z-1)}=1+\sum_{k=1}^{h-1}\binom{h-1}{k}\frac{y^k}{k+1}$. For odd $\ell$, each summand with $k\geq1$ has valuation at least $k-v_\ell(k+1)\geq1$. Thus the unsigned factor belongs to $1+\ell\mathbb Z_\ell$ for every hook length $h$, including multiples of $\ell$. Consequently $F(q)\equiv(-1)^{N-\sum_i b(\lambda_i)+\sum_i\sum_{h\in H(\lambda_i)}(h-1)}\pmod\ell$ and $F(q)/F(q_0)\equiv1$. The $F(q)$ sign can depend on $\lambda_i$ and need not be positive. Thus $q,q_0$ signs agree.
(ii) For common parent height $h=0$ or $1$, take $a_X=|X|_{\ell'}/(\ell^h\chi(1)_{\ell'})$ and $a_V=|V|_{\ell'}/(\ell^h\tau(1)_{\ell'})$. The $q_0$ base-block correspondence gives the normalized $\chi,\tau$ trace identity, integral for $h=1$ by \cite[Lemma 4.3]{NavarroSpath}. For $F=a_X/a_V$, comparison gives $\frac{a_X(q)}{a_X(q_0)}=\frac{F(q)}{F(q_0)}\frac{a_V(q)}{a_V(q_0)}$ and $\frac{F(q)}{F(q_0)}\equiv1\pmod\ell$. Multiply the $q_0$ integral identity by the unit $a_V(q)/a_V(q_0)$ and use \eqref{eq:U-one-period-canonical-norm} and \eqref{eq:U-one-period-source-norm}. Thus the $q$ normalized identity follows. At $h=1$ reduce the $\chi,\tau$ complete normalized traces without $\ell$ division in residue equations. Moreover, each $x$ test in the full ordinary ambient $E$ has field projection in $K_0$. The $N_{i,t}$ all-powers identities and $\chi,\tau$ integral trace comparison verify $x$ tests in \cite[Theorem 4.4]{NavarroSpath}. Hence the theorem gives $J$ intermediate-block relations for $\chi,\tau$ and all coefficients $c$. By \eqref{eq:U-actual-field-graph}, no separate $\gamma$ graph-sign test layer exists.
\end{proof}
\begin{lemma}\label{lem:unitary-one-period-regular-fibres}
Outside $(n,\ell,v_\ell(q+1))=(3,3,1)$, the $X$ principal-block parents and their $G$ regular determinant fibres give the $N_G(R)$ special-unitary trace criterion, retaining $\chi,\tau$ mixed comparisons and ordinary factors.
\end{lemma}
\begin{proof}
Thus $X$ principal block contains these parents. Let $X^0$ be the preimage of the $\ell'$ determinant subgroup $(\mu_{q+1})_{\ell'}$. Moreover, the orbit-constant $T$ centralizer gives determinant surjectivity for $G$ Alperin--Dade restriction. The cyclic $\ell$ quotient $X/X^0$ has a unique covering block. Since $\ell'$ determinant twists move the $X$ principal block, their common $r_1$ self-twist order lies in $\{1,\ell\}$. The latter requires $n=\ell^{k+1}$. Moreover, global $\widetilde\chi$ and source $\widetilde\tau$ have degrees $r_1\chi(1)$ and $r_1\tau(1)$.
Outside the $G$ Hessian parameters, the $A^0$ characteristic augmentation base puts $N_G(R)$ in $M=(T\rtimes\mathfrak S_n)\cap G$. A special-unitary test $x=t\pi\phi^h$ centralizes $A^0$, so root supports force $\pi=1$ and $p^h\equiv1\pmod{\ell^a}$. Thus $x$ centralizes the full $A$ and $P$, hence the Sylow subgroup $D$ of $X$. The $x$ test fixes all $X$ parent labels and common $\delta$ self-twist. Let $C$ be the corresponding operator. If $x$ changes $C$ by scalar $u$, the order of $u$ divides both $r_1$ and the $\ell'$ order of $x$, so $u=1$. Thus $x$ commutes with $C$, while $A$ transitively moves eigenspaces and commutes with $x$. Thus their $x$ traces coincide, giving $\operatorname{tr}P_{\widetilde\chi}(x)=r_1\operatorname{tr}P_\chi^{\mathrm{raw}}(x)$ and $\operatorname{tr}P_{\widetilde\tau}(x)=r_1\operatorname{tr}P_\tau^{\mathrm{raw}}(x)$. The height-one factor $r_1$ cancels in characteristic zero against $\widetilde\chi,\widetilde\tau$ height and degree. Cancel also common $|\mu_{q+1}|_{\ell'}$ from the two group orders. Hence $G$ has the trace criterion in the $\chi,\tau$ GM Hom model. The unit scalar $\omega$ is common to $\chi,\tau$ raw restrictions. Thus $\chi,\tau$ mixed comparisons and ordinary factors persist.
$N_G(R)$ receives the $M$ monomial source by finite $M$ affine calculation. Period $1$ has unique affine restoring cocycle. For $\ell$-period, the actual inertia normalizer quotient $(H_m/P_m')\times C_\ell$ occurs and the local coefficient is $\beta_\lambda\otimes\xi$. The coefficient action on $\xi$ is compensated by colour restoration. Thus $\ell'$ pointwise-augmentation automorphism testing is trivial. $\chi,\tau$ common-scalar normalized traces and $R$ Sylow-number congruence give ordinary $G$ block conditions. Inflate through the actual $\ell'$ normal torus and transport $G$ unitary returns. Thus $\chi,\tau$ global/source relation yields the $G$ principal-block correspondence outside $(n,\ell,a)=(3,3,1)$.
\end{proof}
\begin{lemma}\label{lem:unitary-one-period-hessian-quotients}
Retain $X,G$ principal-block matching and the $W$ common central kernel from Proposition~\ref{prop:unitary-one-period-source-traces}.
\begin{itemize}
\item[(i)] For $(n,\ell,v_\ell(q+1))=(3,3,1)$, the six Hessian $G$ fibres meet the trace criterion on $N_G(R)$, with identity endpoint for $q=2$.
\item[(ii)] For usual perfect $G$, the block relation passes to common $G$ central quotients. For small nonperfect $G$, identity correspondences remain identities.
\end{itemize}
\end{lemma}
\begin{proof}
(i) At $n=\ell=3$ and $v_3(q+1)=1$, the actual $N_G(R)$ endpoint is \eqref{eq:U-Hessian-actual-normalizer}. Moreover, global degrees are $1$, $q(q-1)$, $q^3$, $d_-(q)$, $d_-(q)$, $d_-(q)$, where $d_-(q)=\frac{(q-1)(q^2-q+1)}3$. These $G$ degrees arise from one-colour $X$ unipotent parents and three-colour $X$ height-one parent fibers. $N_G(R)$ local degrees are $1,1,1,1,2,8$. Moreover, the three fixed $G$ labels have local degrees $1,2,8$, while the $3$-orbit corresponds to the three nontrivial $Q_8$ linear characters. The $M$ fixed monomial Hom image has order $2^2\cdot3^3$, and the Hessian image has order $2^4\cdot3^3$. Genuine $Q_8$ rational inertia extensions and the degree-$2$ extension over $\mathbb Q(\sqrt{-2})$, fixed by $\mathcal H_3$, give common factor and mixed comparison $1$. The $G$ GM Hom operators transport the $2^4\cdot3^3$ image. Moreover, $K_0$ retains its canonical field model.
Here $p\equiv-1\pmod3$, $F$ is odd and prime to $3$, and $K_0=\langle\phi^2\rangle$ has order $F$. Thus every actual $3'$-test centralizing $R$ has field part in $K_0$. Its remaining unitary matrix centralizes $R$ and lies in the common scalar $\mu_{q+1}$. Thus on the sublayer $q=q_0^c$, canonical $G$ unitary traces and equal-trace $G$ parent fibers give six $q_0$ degree formulas. Their residues agree at $q$, since $(1,q(q-1),q^3,d_-(q))\equiv(1,2,2,1)\pmod3$. Thus each normalized global trace is $1$ modulo $3$. The $N_G(R)$ local group is fixed by $K_0$ and its extension has normalized trace $1$. The Sylow index is also $1$ modulo $3$. Thus the $x$ trace criterion holds for all $J$ and tests. No independent $\gamma$ graph layer occurs. At $q=2$, use the $G=N_G(R)$ identity endpoint instead of perfectness.
(ii) For $G$ usual and perfect, principal height-$0$ characters $\chi$ kill the central $\ell$-part by the determinant argument and $\ell'$-centre by principal-block membership. Locally $Z(G)_\ell\leq R'$ follows from augmentation commutators, while the $\ell'$-centre is killed on the same $T$ torus component. The common central kernel $W$ is normalized in the actual ambient $E$.

A quotient $\ell'$ test lifts to an $\ell'$ normalizer test on a $W_\ell$ preimage by Schur--Zassenhaus. $R$ is the unique Sylow $\ell$ subgroup of $RW$, giving normalizer equality. Suppose lifted $x$ acts trivially on $R/W_\ell$. Since $W_\ell$ is central, this $x$ automorphism fixes every commutator and fixes $W_\ell\leq R'$ pointwise. Such automorphisms embed in $\operatorname{Hom}(R/W_\ell,W_\ell)$, an $\ell$-group. The lift has $\ell'$-order and therefore centralizes $R$. Thus $x$ quotient trace tests lift to original $R$ tests. The $\chi,\tau$ degrees and heights are unchanged. Both $G,N_G(R)$ orders lose $|W_{\ell'}|$. Moreover, the $W$ kernel matrices and factors descend to $G/W$. Perfectness of $G$ prevents a commutator homomorphism into $W$ from creating discrepancy. By $G/W$ trace criterion, the $\chi,\tau$ block relation follows. Small nonperfect $G$ identity correspondences remain identities on common $G/W$ central quotients.
\end{proof}
\begin{proof}
For $X$, we prove Proposition~\ref{prop:unitary-one-period-source-traces}.
(i) For $\Gamma$, Lemmas~\ref{lem:unitary-one-period-field-hessian} and~\ref{lem:unitary-one-period-norm-traces} give $\chi,\tau$ two canonical norm traces in actual $\Gamma$ field ambient.

(ii) By Lemma~\ref{lem:unitary-one-period-unit-traces}, the $F(q)$ degree-unit comparison and $\chi,\tau$ normalized traces follow.

(iii) By Lemma~\ref{lem:unitary-one-period-regular-fibres}, the $\chi,\tau$ regular $G$ fibres are covered. Hessian $N_G(R)$ and common $W$ central quotients follow from \ref{lem:unitary-one-period-hessian-quotients}. Thus $\chi,\tau$ associated pair and $\chi,\tau$ mixed comparisons persist.
\end{proof}
\begin{proposition}\label{prop:unitary-principal-odd}
Let $n\geq3$, let $\ell$ be an odd divisor of $q+1$, let $G=\mathrm{SU}_n(q)$ and $R\in\operatorname{Syl}_\ell(G)$. Then the principal $\ell$-block of $G$ has full mixed correspondence with $N_G(R)$, including all common central quotients.
\end{proposition}
\begin{proof}
$K_0$ in \eqref{eq:U-one-period-odd-field-kernel} has odd order prime to $\ell$. The $\chi$ single-label passage uses uniform $W_s$ Weyl expansion, cyclic $T_{\mathrm{cyc}}$ tensor trace and the multiplicity-one $\Gamma_\omega$ wave-front summand to obtain $\chi$ norm trace \eqref{eq:U-one-period-canonical-norm}. Thus the $\chi,\tau$ mixed pair retains canonical $\alpha$ normalization. The actual $\tau$ induced source model gives \eqref{eq:U-one-period-source-norm} with $\alpha$ generator and inner return. Hence $F(q)$ unit ratio \eqref{eq:U-one-period-Ennola-unit} transfers normalized $\chi,\tau$ block traces from the fixed $q_0$ field.

For split $\chi$ restriction fibers, equal-trace cancels $r_1$ before reduction. This includes height-$1$ parents and gives affine source endpoint $N_G(R)$. At $(n,\ell,a)=(3,3,1)$, explicit $\mathcal F,\mathcal U$ Fourier and shear operators give $N_G(R)$ as in \eqref{eq:U-Hessian-actual-normalizer}. Thus the $q_0$ six field traces give normalized $\chi,\tau$ identity. As $\Gamma$ already contains graph action, $x$ tests exhaust the ordinary ambient. The $\chi,\tau$ trace criterion supplies every intermediate $J$ and inverse-factor coefficient $c$. Moreover, the $W$ central-kernel lifting gives common $G/W$ central quotients. At $G=\mathrm{SU}_3(2)$, the endpoint is $G$ and correspondence is identity.
\end{proof}
\begin{proposition}\label{prop:rankone-nonsplit-principal}
Let $q$ be a prime power, let $\ell$ be an odd divisor of $q+1$, and let $P_0\in\operatorname{Syl}_\ell(K)$ for the usual $K=\mathrm{SL}_2(q)$. Then the principal $\ell$-block of $K$ has full mixed correspondence with $N_K(P_0)$, retaining actual $u,w$ torus and field returns.
\end{proposition}

\begin{lemma}\label{lem:rankone-nonsplit-torus-return}
Let $K=\mathrm{SU}_2(q)\simeq\mathrm{SL}_2(q)$ with $q=p^F$, let $\ell$ be odd with $\ell\mid q+1$, and let $T_0$ be the norm-one torus with $P_0=(T_0)_\ell$.
\begin{itemize}
\item[(i)] The corrected field lift $u$ and its torus-normalizer return $w$ satisfy \eqref{eq:U-rank-one-nonsplit-return}.
\item[(ii)] Moreover, $N_K(P_0)=T_0\langle w\rangle$, and $1_K,\mathrm{St}_K,\chi_\theta$ have the principal pairing below. For $q=2$ the endpoint is $K$ and the pairing is identity.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $K$ in odd-degree source, the nonsplit $K$ principal correspondence is established below. Moreover, $Q_0=q=p^F$ and $K=\mathrm{SU}_2(Q_0)\simeq\mathrm{SL}_2(Q_0)$, where $\ell$ is odd, $\ell\mid Q_0+1$ and $a=v_\ell(Q_0+1)$. Regard the natural $K$-module as $\mathbb F_{Q_0^2}$ over $\mathbb F_{Q_0}$, and let $T_0$ be norm-one multiplication torus. Thus $P_0=(T_0)_\ell$. The raw $p$-power map $u_0$ satisfies $u_0^F=v$, where $v(x)=x^{Q_0}$ has determinant $-1$. Choose a multiplication correction $m_b$ so that the linear part of $u=m_bu_0$ has determinant $1$. The actual norm return is \refstepcounter{equation}\label{eq:U-rank-one-nonsplit-return}$u^F=m_Bv=w$, $\operatorname{Norm}(B)=-1$, $w^2=-I$ and $u^{2F}=-I$.
The return scalar is $B=b\,b^p\cdots b^{p^{F-1}}$. Since $u$ has determinant-one linear part, its $F$th power does too. Thus $\det(v)=-1$ gives $\operatorname{Norm}(B)=-1$. Moreover $vm_Bv^{-1}=m_{B^{Q_0}}$, and hence $w^2=m_{BB^{Q_0}}=-I$. These equations also hold in characteristic $2$, where $-I=I$. Thus the lift $w$ is the return of the chosen $u$. This is not an independent $T_0$ normalizer choice.

(ii) The map $u$ normalizes $T_0$ by the $p$-power action and commutes with $w$. The actual normalizer is $N_K(P_0)=T_0\langle w\rangle$. The principal-block model kills $(T_0)_{\ell'}$ and $-I$. When $Q_0=2$, the Sylow $3$ subgroup $P_0$ is normal, so $K=N_K(P_0)$ is the identity endpoint. For perfect $K$ in usual cases, use pairing $1_K,\mathrm{St}_K,\chi_\theta\longleftrightarrow1,\operatorname{sgn},\operatorname{Ind}\theta$, with respective degrees $1,Q_0,Q_0-1$ and $1,1,2$. Here $\theta$ runs over the nontrivial $\ell$-power torus characters modulo inversion. The $\mathrm{GL}_2(Q_0)$ cuspidal parents have central character $1$ and restrict irreducibly to $K$. Moreover, the field lift $u$ and the torus label $\theta$ remain distinct.
\end{proof}
\begin{lemma}\label{lem:rankone-nonsplit-mixed-traces}
Moreover, retain $u,w$ and the principal $K$ block pair from Lemma~\ref{lem:rankone-nonsplit-torus-return}.
\begin{itemize}
\item[(i)] Moreover, $\eta$ and two-colour swap on $\theta$ give normalization at each $x$ in the actual field kernel.
\item[(ii)] Normalized $\chi,\tau$ global/local traces agree on $x$ for every required test, giving ordinary $J$ block relations for cyclic mixed pair $(\chi,\tau)$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Put $d_0=\operatorname{ord}_\ell(p)$. Then $v_2(d_0)=v_2(F)+1$. A primitive $2^{v_2(d_0)}$th root $\eta$ satisfies $\eta^F=-1$, and its order divides $\ell-1$. Hence $\eta$ is fixed by the full $\mathcal H_\ell$ action. Use $\eta$ as the $u$ scalar on local sign $\operatorname{sgn}$, so $\eta^F=-1$ equals the required $w$ value. For a two-colour parameter $\theta$ of order $\ell^b$, the $u$ field inertia generator has exponent $\operatorname{ord}_{\ell^b}(p)/2$ and acts by actual swap. Its $F$th odd return is the $w$ matrix. Moreover, the $u,w$ choices retain \eqref{eq:U-rank-one-nonsplit-return} and full $\mathcal H_\ell$ action.
Thus $x=tw^\epsilon u^h$ centralizing $P_0$ satisfies $p^h(-1)^\epsilon=1$ modulo $\ell^a$. Put $d_a=\operatorname{ord}_{\ell^a}(p)$. The relation implies $h=(d_a/2)j$ and $\epsilon\equiv j\pmod2$. Hence the external kernel has order $2F/d_a$, odd and prime to $\ell$. Since the two-parts of $d_a$ and $d_0$ agree, the chosen $\eta$ satisfies $\eta^{d_a/2}=-1$. Thus the local sign value on $x$ is $(-1)^\epsilon\eta^h=(-1)^{\epsilon+j}=1$. For $\theta$ induced two-colour parameter, field and $w$ Weyl swaps cancel. Thus every $x$ in the field kernel has the $1$ local normalization, not just one generator.

(ii) $Q_0=Q_1^c$ is an odd field layer. Use $\mathrm{GL}_2(Q_0)$ cuspidal Shintani norm formula from \cite[Theorem 4.3.1]{BonnafeShintani}. Since $c$ is odd, rank $2$ is prime to $c$. Moreover, the $T_0$ norm is in the nonsplit $Q_1$ torus. Then Steinberg values $-1$ or $Q_1$ and cuspidal values $-2$ or $Q_1-1$ give normalized residue $1$, matching local identity. The torus $\ell'$-parts and actual $K$ central kernels are included. By $K$ Sylow-number congruence and \cite[Theorem 4.4]{NavarroSpath}, the cyclic $\chi,\tau$ mixed models of \cite[Proposition 2.9]{GMdraft} satisfy ordinary $J$ intermediate-block relations. Thus $K$ has principal-block correspondence.
\end{proof}
\begin{proof}
For $K$, Proposition~\ref{prop:rankone-nonsplit-principal} follows from both preceding lemmas.
$N_K(P_0)$ and actual $u,w$ field returns come from Lemma~\ref{lem:rankone-nonsplit-torus-return}, including $q=2$ identity endpoint. Lemma~\ref{lem:rankone-nonsplit-mixed-traces} gives $\chi,\tau$ mixed normalization and $J$ intermediate-block relations for this pair.
\end{proof}

\section{Blocks with semisimple sources}\label{sec:unitary-norm}

\begin{proposition}\label{prop:unitary-Norm-source-transport}
Let $\ell$ be an odd divisor of $q+1$ and let $s$ be a semisimple $\ell'$-parameter. Put $X=\mathrm{GU}_n(q)$, $G=\mathrm{SU}_n(q)$, $L=C_X(s)$ and $\Delta=\det_X|_L$. Now let $W$ be any common central kernel for $G$. Then the following hold for $s$.
\begin{itemize}
\item[(i)] The connected source of $s$ is a product of unitary factors $U_i$ of odd degree and general-linear $L_i$ of even degree. Maps $\Delta_i$ satisfy \eqref{eq:U-signed-source-norm}.
\item[(ii)] Thus paired regular fibers $\mathcal P$ are transported using common $\Delta$-norm kernels and comparison \eqref{eq:U-all-Q-local-degree} for each $\ell$-subgroup $Q\leq L^F$. This transport passes through Jordan bimodule $M_J$ and Brauer bimodule $M_B$ to the actual special-unitary normalizer $N$.
\item[(iii)] For $\mathcal P$, transport preserves ordinary coefficients and mixed $\mu$ functions, including common central quotients $G/W$.
\end{itemize}
\end{proposition}

For the following lemmas, put $X=\mathrm{GU}_n(q)$, $G=\mathrm{SU}_n(q)$ and $L=C_X(s)$. The factors of $L$ have primary data $d_i,m_i$ as in \eqref{eq:U-signed-source-norm}. Now let $\Delta=\det_X|_L$, $H=\ker\Delta$, $D\in\operatorname{Syl}_\ell(L)$ and $R=D\cap H$. The normal determinant-kernel product is $K=\prod_{d_i\text{ odd}}\mathrm{SU}_{m_i}(q^{d_i})\times\prod_{d_i\text{ even}}\mathrm{SL}_{m_i}(q^{d_i})$.

\begin{lemma}\label{lem:unitary-norm-source-fibres}
Now in this setup, let $a=v_\ell(q+1)$ and retain principal source systems for $L$.
\begin{itemize}
\item[(i)] The factor maps $\nu_i$ are surjective signed norms in \eqref{eq:U-signed-source-norm}, with $\ell$-valuations.
\item[(ii)] Moreover Sylow $R$, the common norm kernel $H/K$, and tensor/Clifford construction give pair $(\chi,\tau)$. It retains actual $L$ determinant and central fibres.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $s$ a semisimple $\ell'$-parameter in one-period unitary case, $L$, its connected centralizer, has mixed form
$L=\prod_{d_i\text{ odd}}\mathrm{GU}_{m_i}(q^{d_i})
          \times\prod_{d_i\text{ even}}\mathrm{GL}_{m_i}(q^{d_i}).$
For $\Delta=\det_X|_L$, the factor determinant maps $\nu_i$ are
\refstepcounter{equation}\label{eq:U-signed-source-norm}\[
 \nu_i(z)=
 \begin{cases}
 z^{(q^{d_i}+1)/(q+1)},&d_i\text{ odd},\ z\in\mu_{q^{d_i}+1},\\
 z^{-(q^{d_i}-1)/(q+1)},&d_i\text{ even},\ z\in\mathbb F_{q^{d_i}}^\times.
 \end{cases}
 \;\Delta=\prod_i\nu_i\circ\det_i.
\]
For odd $d_i$, Hermitian trace restriction for $\mathrm{GU}_{m_i}(q^{d_i})$ gives $\nu_i$. For even $d_i$, the factor acts on primary pair $V_i$ with determinant $\operatorname{Norm}_{q^{d_i}/q^2}(z)^{1-q}$, giving the negative exponent in \eqref{eq:U-signed-source-norm}. Both $\nu_i$ maps are surjective onto $\mu_{q+1}$. For each domain, the $\ell$-part has valuation $a+v_\ell(d_i)$, where $a=v_\ell(q+1)$.

For even $d_i$, the exponent calculation is $(1-q)(q^{d_i}-1)/(q^2-1)=-(q^{d_i}-1)/(q+1)$. Thus the inverse on $V_i$ in \eqref{eq:U-signed-source-norm} belongs to the determinant on $V_i$, the hyperbolic pair. For both parities, $\nu_i$ has cyclic domain of order $m$. Its exponent has absolute value $m/(q+1)$. This gives surjectivity. Since $\ell$ is odd and divides $q+1$, lifting the exponent gives $v_\ell(q^{d_i}+1)=a+v_\ell(d_i)$ for odd $d_i$, and $v_\ell(q^{d_i}-1)=a+v_\ell(d_i)$ for even $d_i$. Consequently each signed norm maps the $\ell$-part of its domain onto $\mu_{q+1,\ell}$.

(ii) Put $H=\ker\Delta=L\cap G$, take $D=\prod_iD_i\in\operatorname{Syl}_\ell(L)$ and let $R=D\cap H$. Then $\Delta(D)=\mu_{q+1,\ell}$, so $R$ is Sylow in $H$. Each $L$ factor up to a genuine $\ell'$-line lies in principal block $B_i$ of one period. Let $\ell^b$ be determinant self-twist part, and $h_i$ the height of the $i$th parent $\rho_i$. Thus the source-height budget is $\sum_i h_i=b$. Since $\nu_i$ is onto, determinant self-twists with $\ell^b$-order retain it on each factor $i$. By Sections~\ref{sec:linear-principal} and~\ref{sec:unitary-principal}, $h_i\geq b$. Thus multiple factors force $b=0$ and all factor parents have height $0$. The positive-height case has factor $i$ alone with $b=1$ and $m_i=\ell^{k+1}$. Moreover the $\ell'$-cyclic fibers for $s$ remain separate.

Now take normal subgroup
$K=\prod_{d_i\text{ odd}}\mathrm{SU}_{m_i}(q^{d_i})
          \times\prod_{d_i\text{ even}}\mathrm{SL}_{m_i}(q^{d_i}).$
Thus factor determinants identify $H/K$ with tuples $(z_i)$ in determinant groups for $L$ of unitary/general-linear type in $L$. Moreover they satisfy $\prod_i\nu_i(z_i)=1$. This is the Norm condition on $H/K$. It does not replace $H$ by the product of kernels from $L$ factors. In particular the $\ell$-part of $H/K$ remains in upward Clifford theory for $H$.

Use principal associated pairs in dimension $m_i$. These include higher-dimensional models for $L$, rank-two proofs for $L$ in split and nonsplit cases. Thus $L$ tori use identity. Moreover nonperfect factors $\mathrm{SU}_3(2)$ and $\mathrm{SU}_2(2)$ have normal Sylow $3$-subgroups and identity endpoints. For $K$, only ambient normality and abelianness of $H/K$ are required. The equality $K=H'$ is not imposed.

Thus tensor $L$ systems with signed $L$ norm returns and permutations. Put $D_0=D\cap K=R\cap K$ and apply upward Clifford theory from $K$ to $H$, initially with $U=N_H(D_0)$. Since $K$ is normal in the actual ambient, $N_H(R)\leq U$ and therefore $N_U(R)=N_H(R)$. The quotient $U/D_0$ embeds in factor-normalizer quotients for $L$. The monomial factors have normal $\ell'$-torus, cyclic determinant $\ell$-part and $\ell'$-Weyl quotient. The Hessian factors extend $\mathrm{SL}_2(3)$ by scalars. For $U$, rank-two and torus factors have $\ell$-solvable series. Hence $U$ is $\ell$-solvable. By \cite[Remark 5.5]{ChenReduction}, refine to $N_U(R)=N_H(R)$ using closed classes on $U$. Further upward Clifford theory to $L$ and its inertia layers retain regular $L$ fibres, including height-one parents $\rho$. Genuine source lines on $L$ are tensor factors on $L$ on both sides. Moreover the $L$ negative norm in \eqref{eq:U-signed-source-norm} remains in $L$ actual transports.
\end{proof}

\begin{lemma}\label{lem:unitary-norm-local-degree}
In the setup for $F$, let $\mathbf U$ be the ordered parabolic radical and $Q$ any finite $\ell$-subgroup of $L^F$. The following hold for $Q$.
\begin{itemize}
\item[(i)] The local dimension difference $d_Q(\mathbf U)$ is given by \eqref{eq:U-all-Q-local-degree}.
\item[(ii)] The formula for $d_Q(\mathbf U)$ includes the boundary cases for $Q$. Field, graph and source transports preserve $d_Q(\mathbf U)$, so the lifting comparison applies to $Q$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For the unitary Jordan complex, use $\mathrm{GL}_n$ with its unitary Frobenius $F$. Then order primary spaces in contiguous $F$-orbits $V_{i,0},\ldots,V_{i,d_i-1}$. The map $F$ cycles these indices, and $F$ reverses arrows by transpose duality. For $Q$ an $\ell$-subgroup $Q\leq L^F$, put $h_Q(a,b)=\dim\operatorname{Hom}_Q(V_a,V_b)$ over the algebraic closure. As $\ell$ differs from the defining characteristic, the $Q$-modules are semisimple. Thus $h_Q(a,b)=h_Q(b,a)$, and simultaneous twist and duality preserve $h_Q$.

Indeed, write $V_a\simeq\bigoplus_\rho m_{a,\rho}\rho$ and $V_b\simeq\bigoplus_\rho m_{b,\rho}\rho$, with $\rho$ running over the irreducible $Q$-modules. Then $h_Q(a,b)=\sum_\rho m_{a,\rho}m_{b,\rho}=h_Q(b,a)$. Simultaneously twisting $V_a,V_b$ or taking their duals permutes the $Q$-module labels in the $h_Q$ sum. Thus semisimplicity suffices without assuming $Q$ is abelian.

Define $T_Q=\sum_{\{a,b\},\ a\ne b}h_Q(a,b)$ and $I_Q=\sum_i\sum_{j=1}^{d_i-1}h_Q((i,0),(i,j))$. For the ordered parabolic radical $\mathbf U$ the actual local dimension is \refstepcounter{equation}\label{eq:U-all-Q-local-degree}$d_Q(\mathbf U)=\dim C_{\mathbf U}(Q)-\dim C_{\mathbf U\cap F(\mathbf U)}(Q)=T_Q-I_Q$. Indeed, $T_Q$ counts an arrow per pair, and $h_Q$ makes its direction immaterial. For orbit $i$, the cyclic $F$-permutation has split inversions. In $i$, one endpoint meets the other $d_i-1$ positions. No inversion links $i$ to another orbit, and $F$ reverses arrows, so $\dim C_{\mathbf U\cap F(\mathbf U)}(Q)=I_Q$ and the complement is $T_Q-I_Q$. Moving the starting point of orbit $i$ from $0$ to $k$ changes its contribution to $\sum_{j=1}^{d_i-1}h_Q((i,k),(i,k+j))$. Simultaneous $F$/duality transport, with symmetry of $h_Q$ when needed, identifies the $i$ contribution to $I_Q$ with this sum. Thus \eqref{eq:U-all-Q-local-degree} for $d_Q(\mathbf U)$ is origin-independent.

(ii) For $d_Q(\mathbf U)$, boundary cases follow. Length $1$ contributes nothing to $I_Q$. If a single orbit has length $2$, its only pair contributes equally to $T_Q$ and $I_Q$, so $d_Q(\mathbf U)=0$ for this $F$-stable parabolic. For $Q$, cases of \eqref{eq:U-all-Q-local-degree} need no further $Q$-hypothesis. The field actions $\sigma$ and graph actions $\gamma$ preserve $T_Q$ and $I_Q$, as do same-type factor permutations $\pi$. Also, $T_Q$ and $I_Q$ are invariant under primary permutations $\pi$ restoring determinants. Indeed, $\pi$ commutes with the signed $F$-orbit action. Origin changes leave $I_Q$ unchanged. Thus $d_Q(\mathbf U)$ in \eqref{eq:U-all-Q-local-degree} verifies stability in \cite[Corollary 3.4]{RuhstorferJordan} for every $Q$, including nonabelian $Q$. The specified top intertwiners $t$ and their centre-unit factors $z$ pass via the common isomorphism $\Phi$ from homotopy to top centre. Thus $B$, the actual normalizer Brauer model, inherits $t,z$. Consequently $t$ gives homotopy stability with top model $M$. For the complete field $\ell$-group, strict action on complex $C$ over integers is not asserted.
\end{proof}

\begin{lemma}\label{lem:unitary-norm-graded-morita}
For $L$, use signed norms and Lemma~\ref{lem:unitary-norm-local-degree}. Write $\mu_{q+1}=S\times C'$, with $S$ its Sylow $\ell$-subgroup, and put $X^0=\det^{-1}(C')$ and $L^0=\Delta^{-1}(C')$. Then the following hold for $S$.
\begin{itemize}
\item[(i)] The determinant $S$-grading gives the identity-degree bimodule $M_1$ and its inverse $M_1^{-1}$, with the Brauer-local construction at $R$.
\item[(ii)] Quotient and Sylow-field corrections for $M_1$ retain actual $\ell$-returns and full mixed comparison for $M_1$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Indeed, write $\mu_{q+1}=S\times C'$, with $S$ the Sylow $\ell$-subgroup, and put $X^0=\det^{-1}(C')$ and $L^0=\Delta^{-1}(C')$. On the actual variety $Y$, the element $g^{-1}F(g)$ is a product of unipotents. Thus $(\det g)^{-q}=\det g$ and $\det g\in\mu_{q+1}$. The literal components of $S$ give the integral determinant grading. Any $\ell$-power determinant twist fixes $e_B,e_b$ by reduction over $\mathcal O$ and torsion-free coefficient comparison. Consequently $e_B\in\mathcal OX^0$ and $e_b\in\mathcal OL^0$.

For $\Delta$, apply \eqref{eq:A-one-period-degree-one-Morita} using the signed determinant $\Delta$ in \eqref{eq:U-signed-source-norm}. The top bimodule $M$ and its inverse retain the $S$-grading, so the identity-degree component $M_1$ gives a Morita equivalence between $\mathcal OX^0e_B$ and $\mathcal OL^0e_b$. No inversion of $|S|$ is needed. Furthermore $R=D\cap X^0$ is the full defect, and $\mathcal C_1$ satisfies $\Br_{\Delta R}(\mathcal C_1)=\Br_{\Delta R}(\mathcal C)_1$. With \eqref{eq:U-all-Q-local-degree}, induction at $R$ gives the actual normalizer square at $N_{X^0}(R)$ and $N_{L^0}(R)$.

(ii) Accordingly, for $u\in S$, choose the same $l_u\in D$ of signed determinant $u$ on both sides, and let $I_u(m)=l_um l_u^{-1}$ on the identity-degree bimodule $M_1$. On both sides, the multiplication return $l_ul_vl_{uv}^{-1}\in L^0$ is the same internal matrix. Thus $M_1$ has field and graph transports of $l_ul_vl_{uv}^{-1}$, as do restoring terms. Also $M_1$ uses \eqref{eq:U-actual-field-graph} and actual field return. Now $S_B$ denotes the component stabilizer. Put $R_{\mathrm{rel}}=Z(\mathcal OL^0b_0)^{S_B}$. The degree-preserving centre factor $z$ commutes with $I_u$ and inflates from the $S_B$-quotient of ordinary inertia.

Then this $S_B$-quotient embeds in $T_{C'}\rtimes C_{2F}$, with $\ell'$-determinant group and cyclic field Sylow $P_F$. Thus apply the common $\alpha$, principal-unit normalization and discrepancy line $\Lambda$ for the Sylow field part in $R_{\mathrm{rel}}$. Hence inflate these corrections, which are $1$ on $S_B$ and preserve every diagonal $\ell$-return. The local $\Lambda^{-1}$ has trivial residue. Ordinary blocks $b$ are retained. Moreover $\Lambda^{-1}$ has fully matched coefficient action. Thus $r$ denotes the mixed ratio, trivial on $S_B$ and the field Sylow subgroup $P_F$. The common Brauer residue then eliminates $r$ on the residual $\ell'$-quotient. The diagonal and field $\ell$-groups need not have cyclic product $P$.
\end{proof}

\begin{lemma}\label{lem:unitary-norm-scalar-corners}
Now in the preceding setup for $G$, residual scalar cycles and actual $\ell'$-determinant corners transport the existing pair $\mathcal P$ to the special-unitary groups $G$ and actual local normalizers. The $\mathcal P$ transport retains ordinary coefficients and Galois $\Gamma$-action in full.
\end{lemma}
\begin{proof}
For $\mathcal P$, the residual scalar stabilizer of an $\ell'$-semisimple spectrum has $\ell'$-order $r_0$. Use actual isometry cycles on packets $V_i$, with Hermitian trace for odd $d_i$ and hyperbolic pairs for even $d_i$. Then, after conjugating the chosen defect $D$ into position, remove the determinant $\ell$-part through $D$ and correct the remaining part through $C_L(D)$. Thus obtain $v\in G\cap N_X(L,R)$ with $v^{r_0}\in H$. Its source is the corresponding $H\langle v\rangle$-block. The Norm-kernel system for $H$ and upward Clifford theory retain $H\langle v\rangle$-covering fibers. Accordingly, the return for $v$ is
$(vt_j)^{r_0}
   =\iota(\det v)^{jr_0(r_0-1)/2}v^{r_0}.$
Here $\det v=1$, but the actual internal matrix $v^{r_0}\in H$ remains. Take the full block orbit $\mathcal O$ under auxiliary elements $t$, then apply Fong--Reynolds induction to $\mathcal O$. This retains restoring cycles and nonsplit $V_i$-orbits, even if $C$ is the projective total centralizer and $C$ lies in no proper Levi $L'$ of special-unitary type.

For $X^0/G\simeq L^0/H\simeq C'$, take the actual $\ell'$-determinant auxiliary group with faithful character $\xi$. The signed norms are surjective on $C'$ and Sylow orbit lengths are $\ell$-powers, so choose $c_u\in C_L(D)$ with $\det c_u=u$ for every $u\in C'$. These representatives belong to $L^0$ and $X^0$ and centralize $R$ on both sides. Now let $\xi$ be the faithful auxiliary character, let $\eta$ extend $\xi$ trivially on the transvection factor. Put $f=e_\eta$. The matrix units $E_{uv}=c_ufc_v^{-1}$ coincide in the Brauer algebras $A_{\mathrm{glob}},A_{\mathrm{src}},A_{\mathrm{loc}}$, global, source and actual local. Thus $f$-corners give $\mathcal OG$, $\mathcal ON_G(R)$ and intermediate algebras. Since ordinary coefficients $a$ inflate from the quotient, tensoring with $a$ commutes with taking $f$-corners. The fixed-corner lift for $f$ in \eqref{eq:A-aux-fixed-corner-Galois} retains full coefficient action on $a$.
\end{proof}

\begin{lemma}\label{lem:unitary-norm-central-quotients}
For the paired regular fibres $\mathcal P$, passage through $W=Z(G)\cap\ker\chi$ preserves the block relation for $\mathcal P$, the actual quotient normalizer of $G/W$ and the common mixed comparison. For $G$, small nonperfect correspondences remain identities.
\end{lemma}
\begin{proof}
For $W=Z(G)\cap\ker\chi$, global and local systems share $W$ as kernel. Use the central ideal $I_W=\langle z-1\mid z\in W\rangle$ on algebras and bimodules. Then take $W$-coinvariants termwise on the permutation complex $\mathcal C$. The common left and right $W$-actions let the inverse bimodule $M^{-1}$ and evaluation maps descend. Moreover $\det W=1$, so the $S$-grading is retained. On $K/(K\cap W)$, retain tensor constituents with central character $\nu$ common to them, which kills $K\cap W$. The factor proofs yield pairs on $K/(K\cap W)$. Then apply \cite[Theorem 2.19 and Corollary 2.20]{ChenHTriples} upwards to $H/W$, retaining the abelian determinant quotient of $H/W$ and its full character fibers. For $H/W$, Proposition~\ref{prop:solvable-normalizer-refinement} refines the local endpoint $N$ in the same ambient. Since $W_\ell\leq R$ and $W_{\ell'}$ is central, $R$ is the unique Sylow $\ell$-subgroup of $RW$. Hence the actual endpoint satisfies $N_{G/W}(RW/W)=N_G(R)W/W$. Perform the identity-degree construction on $G/W$ with actual Brauer and common corners $f$. Thus the quotient pair $\mathcal P_W$ uses factor pairs and descended bimodule $M_W$. Retain the normalizer $N_{G/W}(RW/W)$, ordinary coefficients and mixed transport of $\mathcal P$.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:unitary-Norm-source-transport} for $L$.
(i) By Lemma~\ref{lem:unitary-norm-source-fibres}, signed norms for $L$ and common-kernel source data for $L$ follow.

(ii) For each finite $\ell$-subgroup $Q\leq L^F$, Lemmas~\ref{lem:unitary-norm-local-degree} and~\ref{lem:unitary-norm-graded-morita} give the comparison for $Q$. Transport uses the Jordan bimodule $M_J$ and Brauer bimodule $M_B$.

(iii) Then Lemma~\ref{lem:unitary-norm-scalar-corners} gives the endpoint for $G$ and ordinary coefficients. Finally, Lemma~\ref{lem:unitary-norm-central-quotients} carries $\mathcal P$ and mixed comparisons through central quotients $G/W$.
\end{proof}

\begin{proposition}\label{prop:unitary-odd-one-period}
Let $n\geq3$ and let $\ell$ be an odd divisor of $q+1$. Every $\ell$-block $B$ of $G=\mathrm{SU}_n(q)$ with defect group $R$ has full mixed block correspondence with $N_G(R)$, including all common central quotients.
\end{proposition}
\begin{proof}
For $B$, use the mixed source for $L$ with signed norms $\Delta$ from \eqref{eq:U-signed-source-norm}. For principal factors $\mathrm{GL}_m(q^d)$ and $\mathrm{GU}_m(q^d)$, apply Propositions~\ref{prop:linear-principal-odd} and \ref{prop:unitary-principal-odd}. For rank-one $J$, use the split calculation for split $J$ and Proposition~\ref{prop:rankone-nonsplit-principal} for nonsplit $J$. For a torus factor $T$, use identity. Small factors with normal $\ell$-Sylow subgroups do likewise. Thus $B$ needs no general semisimple $G$-family theorem. For $B$, upward Clifford theory and the $\ell$-solvable refinement retain the common $\Delta$-Norm constraint and end at $N_H(R)$.

The determinant grading removes its $\ell$-part integrally. For every $Q\leq R$, including nonabelian subgroups, \eqref{eq:U-all-Q-local-degree} supplies comparison at $Q$. The identity-degree Jordan bimodule $M_1$ and its Brauer localization use $R$. Relative diagonal operations retain internal matrices $l_ul_vl_{uv}^{-1}$ before common-factor/field-line normalization. $B$ thus retains all regular fibers $\mathcal F$ and positive-height parents $p_B$.

The remaining determinant group $C'$ has order prime to $\ell$. Its global, source and local units $E_{uv}$ are identical and $R$-fixed. Therefore the corner $f$ preserves the Brauer square at $R$ and ordinary intermediate groups $J'$. The $f$ lift retains every inverse-factor coefficient $V$ and its full action. Finally, for $W$, simultaneous base change for $W$ and quotient Norm-source construction for $G/W$ give the result.
\end{proof}

\section{Blocks of higher periods}\label{sec:unitary-periods}
\begin{proposition}\label{prop:unitary-higher-period-source-bounds}
Let $\ell$ be odd, $e=\operatorname{ord}_\ell(-q)>1$, and $w$ be an arbitrary weight.
\begin{itemize}
\item[(i)] For $w$, the unitary unipotent source has characteristic $A$ toral base in $D=A\rtimes P$, actual return \eqref{eq:U-multiperiod-actual-return} and centralizer \eqref{eq:U-multiperiod-unipotent-centralizer}.
\item[(ii)] $X,V$ norm traces give block comparison on $K_{2'}$ odd field kernel.
\item[(iii)] For even $e$, the unique $\lambda$ covering-block discrepancy has $2$-power order. The mixed stabilizer fixes $\lambda$. If $|\lambda|=2^b$ and $(|I|/|C|)_2=2^{a_2}$, the extension \eqref{eq:U-even-cyclic-fixed-extension} is coefficient-fixed whenever $a_2+b\leq v_2(\ell-1)$.
\item[(iv)] The bound $a_2+b\leq v_2(\ell-1)$ holds outside \eqref{eq:U-critical-range}. In the remaining $e$ range, global $\chi$ and core $\chi_\kappa$ models have common parity $\epsilon_\chi=\epsilon_\kappa$ in \eqref{eq:U-critical-common-parity}.
\end{itemize}
\end{proposition}

For the lemmas below, write $q=p^F$. Now let $\ell$ be odd with $e=\operatorname{ord}_\ell(-q)>1$, and let the unipotent block have $e$-core $\kappa$, $r=|\kappa|$ and $n=r+ew$. Put $a=v_\ell(q^e-(-1)^e)$, $A=(C_{\ell^a})^w$, $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$ and $D=A\rtimes P$. For this setup, retain $T_e$ packet torus, actual $u,v$ Lang lifts and field conventions.
\begin{lemma}\label{lem:unitary-higher-source-structure}
\begin{itemize}
\item[(i)] Moreover, $A$ is characteristic in $D$, and $T_e$ torus has odd/even forms.
\item[(ii)] Moreover, $u,v$ are actual Lang lifts and $V$ is the source, with return \eqref{eq:U-multiperiod-actual-return}, $D$ centralizer \eqref{eq:U-multiperiod-unipotent-centralizer} and $G$ determinant-fibre systems.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $e=\operatorname{ord}_\ell(-q)>1$, $\ell$ odd, with $e$-core $\kappa$, $r=|\kappa|$, $n=r+ew$. Put $a=v_\ell(q^e-(-1)^e)$ and use $D=A\rtimes P$, $A=(C_{\ell^a})^w$ and $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$. For an abelian subgroup $B\leq D$, let $U$ be its permutation image and let $o(U)$ be the number of $U$-orbits on the $w$ packets. The finite-group estimate gives $\log_\ell|B|\leq ao(U)+(w-o(U))/(\ell-1)$. If $U\ne1$, this bound is strictly smaller than $aw$. If $U=1$, then $B\leq A$. Thus $A$ is the unique largest abelian $D$ subgroup and is characteristic. The actual $T_e$ packet torus is $T_e=\mu_{q^e+1}$ for odd $e$, and $T_e=\mathbb F_{q^e}^\times$ for even $e$. For odd $e$, use Hermitian $q^e$ restriction of scalars. For even $e$, use a primary $T_e$ space and its conjugate $T_e$ dual in a hyperbolic pair.
(ii) $w_e$ is the cycle permutation in algebraic $\mathbf T$ diagonal torus model. Take Lang $g$ with $F_u(g)=gw_e$. Then $v=gw_e^{-1}g^{-1}$ is an actual unitary element, with $v^e=1$, acting on $T_e$ by the $-q$ power. For the actual lift $u=g\phi_pg^{-1}$, the identity $F_u^2=\phi_{q^2}$ gives \refstepcounter{equation}\label{eq:U-multiperiod-actual-return}$u^{2F}=v^2$ and $uv=vu$. In the $g$ Lang model, $F_u$ fixes $w_e$, giving $F_u^2(g)=g w_e^2$ and $u^{2F}=g\phi_{q^2}(g^{-1})=g w_e^{-2}g^{-1}=v^2$. The $p$-field map also fixes $w_e$, giving $uvu^{-1}=v$. Thus these identities hold for $u,v$ before quotients or matrix comparisons. Thus $w$ packets use the same construction, giving $u^{2F}=v_{\mathrm{all}}^2$, and retain the common core. The $\chi,\tau$ sides share actual inner matrices. For $\chi,\tau$, determinant or pinning corrections retain $v_{\mathrm{all}}^2$ field return and corrected norm products.
$V=N_X(A)=\mathrm{GU}_r(q)\times((T_e\rtimes C_e)\wr\mathfrak S_w)$ is the actual source. The specified $V$ component is trivial on the normal $\ell'$ torus and has quotient $\mathrm{GU}_r(q)\times Q$, where $Q=A\rtimes(C_e\wr\mathfrak S_w)$. Since $A$ is characteristic in $D$, the actual normalizer $N_X(D)$ lies in $V$. Its corresponding component has quotient $\mathrm{GU}_r(q)\times J$, with $J=A\rtimes[(C_e)^P\rtimes N_{\mathfrak S_w}(P)]$. The centralizer, for arbitrary nonabelian $D$, is \refstepcounter{equation}\label{eq:U-multiperiod-unipotent-centralizer}$C_X(D)=\mathrm{GU}_r(q)\times\prod_{\mathcal O\in\operatorname{Orb}(P)}T_e$. Indeed, $C_X(A)$ leaves the core and one $T_e$ torus per active packet. The nontrivial $C_e$ signed phases act nontrivially on cyclic $\ell$ coordinates, and no nontrivial permutation centralizes $A$ pointwise. Commuting with $P$ makes $T_e$ entries constant on $P$ orbits, giving diagonal $T_e$ embeddings in \eqref{eq:U-multiperiod-unipotent-centralizer}. Thus, the $D$ derivation covers nonabelian and abelian $D$.
On an orbit $\mathcal O$, the determinant on $\mathcal O$ is positive signed norm of exponent $|\mathcal O|(q^e+1)/(q+1)$ for odd $e$, and negative signed norm of exponent $-|\mathcal O|(q^e-1)/(q+1)$ for even $e$. Both norms are surjective onto $\mu_{q+1}$, since $|\mathcal O|$ is an $\ell$-power and $e>1$ implies $\ell\nmid q+1$. Thus $\det C_X(D)=\mu_{q+1}$. Moreover $D\leq\mathrm{SU}_n(q)$ because $\mu_{q+1}$ has $\ell'$-order.

The abstract $Q,J$ source systems use the actual $-q$ phase and the same $Q,J$ pair. Moreover, use the same $Q,J$ Sylow positions and coefficient models over $\mathbb Q(\zeta_{\ell-1})$. The mixed-power restorers $w_t$ lie in the common normalizer $N_{\mathfrak S_w}(P)$ and satisfy $w_tw_s=w_{ts}$. For zero colour, the scalar exponents $\sum k m_k$ and $\sum k o(P_{m_k})$ agree modulo $e$. Indeed, each $m_k-o(P_{m_k})$ is divisible by $\ell-1$, and $e\mid\ell-1$. Hence both sides have the same $v_{\mathrm{all}}$ scalar and the same scalar on $v_{\mathrm{all}}^2$. Tensor with the identical core $\chi_\kappa$ of defect zero and retain $v_{\mathrm{all}}^2$ from \eqref{eq:U-multiperiod-actual-return}. Thus common-scalar traces yield $V$-to-$N_X(D)$ block relation with coefficients. Compose this $V$-to-$N_X(D)$ relation with the global-to-$V$ comparison proved below with the same $\chi_\kappa$ core and field return in \eqref{eq:U-multiperiod-actual-return}, namely $u^{2F}=v_{\mathrm{all}}^2$.
\end{proof}
\begin{lemma}\label{lem:unitary-higher-field-kernel}
For the external toral field kernel $K$, $u,v_{\mathrm{all}}$ are actual Lang lifts from Lemma~\ref{lem:unitary-higher-source-structure}.
\begin{itemize}
\item[(i)] $|K|$ and $(e,|K|)$ are given by \eqref{eq:U-multiperiod-field-kernel}.
\item[(ii)] For $c$ the indicated sublayer order, set $z=u^{2F/c}v_{\mathrm{all}}^{-j}$. Then $z$ centralizes $D$ and $z^c=1$ by \eqref{eq:U-multiperiod-centralizing-lift}, with the same $c$ field phases and coefficient comparisons.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Write $h=\operatorname{ord}_\ell(p)$ and $F=\ell^s m$ with $\ell\nmid m$. By the lifting-the-exponent calculation, $\operatorname{ord}_{\ell^a}(p)=h\ell^s$. In the cyclic unit group, $p$ and $-q$ intersect in a group of order $(h,e)$. Modulo signed rotations, the external $K$ therefore satisfies \refstepcounter{equation}\label{eq:U-multiperiod-field-kernel}$|K|=2m(h,e)/h$, $\ell\nmid|K|$ and $(e,|K|)=(e,2)$. For the last equality, put $d=(h,m)$ and $t=h/d=\operatorname{ord}_\ell(q)$. Multiplying $q$ by $-1$ makes $e$ equal to $t$, $2t$ or $t/2$, according to the two-part of $t$. The relation $(t,m/d)=1$ gives the displayed gcd. Thus odd $e$ makes $K$ odd and prime to $e$. For even $e$, the common divisor of $e$ and $|K|$ is exactly $2$.
(ii) On a field sublayer of order $c$, choose the actual compensating phase $j$ so that $p^{2F/c}=(-q)^j$ on $A$. The resulting lift and return are \refstepcounter{equation}\label{eq:U-multiperiod-centralizing-lift}$z=u^{2F/c}v_{\mathrm{all}}^{-j}$ and $z^c=1$. Indeed, raising the phase equality to $c$ gives $p^{2F}=q^2=(-q)^{jc}$ on $A$. Since the signed phase has order $e$, one has $jc\equiv2\pmod e$. The two factors in $z$ commute, and \eqref{eq:U-multiperiod-actual-return} gives $z^c=v_{\mathrm{all}}^{2-jc}=1$. Field and phase powers cancel on $A$ and fix the chosen $P$ packet permutations pointwise. Thus $z$ centralizes $D$, with the retained core operator for $\chi_\kappa$.
For a zero-colour phase $k$, the $e$-primary GM field root satisfies $\eta_k^{2F}=\zeta_e^{2k}$. When $e\equiv2\pmod4$, choose $\eta_k$ of odd order. Otherwise use prescribed $\eta_k\in\mu_{\ell-1}$. These $\eta_k$ are coefficient-fixed, so active scalar $s_k(c)=\eta_k^{2F/c}\zeta_e^{-jk}$, with $s_k(c)^c=1$. Its order divides a power of $e$, and the chosen $\eta_k$ gives $s_k(c)^c=\eta_k^{2F}\zeta_e^{-jkc}=\zeta_e^{(2-jc)k}=1$. By \eqref{eq:U-multiperiod-field-kernel}, this scalar is $1$ for odd $e$ and belongs to $\{1,-1\}$ for even $e$. When $e\equiv2\pmod4$ and $\eta_k$ has odd order, its $2$-primary value is $(-1)^{jk}$. The core matrix for $\chi_\kappa$ and the $k\ne0$ restoring matrices remain actual operators. Thus $s_k(c)$ is bounded. The $X$ covering-block correction requires comparison.
\end{proof}
\begin{lemma}\label{lem:unitary-higher-ennola-unit}
For $V$, the unipotent source of Proposition~\ref{prop:unitary-higher-period-source-bounds}, $R_X(q),R_V(q)$ are positive degrees in \eqref{eq:U-all-weight-positive-degrees}. Moreover, the $F_U(q)$ integral ratio and residue are \eqref{eq:U-all-weight-Ennola-exact}, \eqref{eq:U-all-weight-Ennola-residue}, including $\ell$-divisible hooks.
\end{lemma}
\begin{proof}
Let $\lambda_0$ be the zero-colour partition with $e$-core $\kappa$ and weight $m_0$, so $|\lambda_0|=r+em_0$. The nonzero-colour partitions $\nu_{\mathcal O}$ have sizes $m_{\mathcal O}$ with $\sum_{\mathcal O}m_{\mathcal O}=w-m_0$. Write $H(\lambda)$ for the hook multiset and $b(\lambda)=\sum_i(i-1)\lambda_i$. For $\gamma(1)=\bigl(\lvert C_e\wr\mathfrak S_w\rvert/\lvert W_\theta\rvert\bigr)\eta(1)$, the positive degree formulas for $q$ are
\begin{align}
 R_X(q)&=q^{\binom n2-b(\lambda_0)-e\sum_{\mathcal O}b(\nu_{\mathcal O})}
 \prod_{h\in H(\lambda_0)}(q^h-(-1)^h)
 \prod_{\mathcal O}\prod_{h\in H(\nu_{\mathcal O})}(q^{eh}-(-1)^{eh}),\notag\\
 R_V(q)&=q^{\binom r2-b(\kappa)}
 \prod_{h\in H(\kappa)}(q^h-(-1)^h)
 (q^e-(-1)^e)^w\frac{e^w w!}{\gamma(1)}.
 \label{eq:U-all-weight-positive-degrees}
\end{align}
These are $R_X(q)=|X|/\chi(1)$ and $R_V(q)=|V|/\tau(1)$. The nonzero rational centralizers for odd $e$ are unitary, and for even $e$ they are general linear. Moreover, the $R_X,R_V$ factors retain both $e$ cases.
Let
$C_*=\binom n2-b(\lambda_0)-e\sum_{\mathcal O}b(\nu_{\mathcal O})
                           -\binom r2+b(\kappa),\allowbreak{} 
 B_*=C_*+\sum_{h\in H(\lambda_0)}h
       +e\sum_{\mathcal O}\sum_{h\in H(\nu_{\mathcal O})}h
       -\sum_{h\in H(\kappa)}h-ew.$
Apply $q^k-(-1)^k=(-1)^k[(-q)^k-1]$ term by term, and use $q^{C_*}=(-1)^{C_*}(-q)^{C_*}$. For the same formal $F_{\mathrm{GL}}(-q)$ linear-label quotient, this gives
\refstepcounter{equation}\label{eq:U-all-weight-Ennola-exact}$F_U(q)=R_X(q)/R_V(q)=(-1)^{B_*}F_{\mathrm{GL}}(-q).$
Put $Q_{\mathrm{lin}}=-q$ and $z=Q_{\mathrm{lin}}^e-1\in\ell\mathbb Z_\ell$. For each hook length $h$, the integral expansion is
$\frac{Q_{\mathrm{lin}}^{eh}-1}{h(Q_{\mathrm{lin}}^e-1)}
 =1+\sum_{k=1}^{h-1}\binom{h-1}{k}\frac{z^k}{k+1}.$
Every summand with $k\geq1$ has valuation at least $k-v_\ell(k+1)\geq1$. Thus the factor is in $1+\ell\mathbb Z_\ell$, including when $\ell$ divides $h$. The linear beta-set identity for $H(\lambda_0)$ and the remaining hooks gives
\refstepcounter{equation}\label{eq:U-all-weight-Ennola-residue}$\overline{F_U(q)}
 =(-1)^{B_*+(e-1)(w-m_0)}\delta_e(\lambda_0/\kappa).$
This sign of $\overline{F_U(q)}$ depends on packet labels, and invertible $e$ phase relabeling preserves it. Hence $F_U(q)/F_U(q_0)\equiv1\pmod\ell$ when the two fields have period $e$ and the same packet. Then $F_U(q)$ itself need not be $1$ modulo $\ell$. In the comparison, the residue of $F_U(q)$ transports the $q_0$ base-block identity to $q$. All-powers norm traces identify $\chi,\tau$ values on both sides.
\end{proof}
\begin{lemma}\label{lem:unitary-higher-odd-traces}
Now assume $e$ is odd. The specified $\chi,\tau$ pair concerns unipotent packets.
\begin{itemize}
\item[(i)] Moreover, the $\chi,\tau$ operators share ordinary and mixed $K$ models with actual $K$ return.
\item[(ii)] Thus the all-powers $K$ norm traces and the $F_U(q)$ degree-unit comparison give $K$ ordinary block comparisons on all odd $K$ layers.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For odd $e>1$, the occupied torus degrees are $1$ and $e$, both odd. A nontrivial determinant $\ell'$-line moves the unipotent block $B$. Thus the joint $B$ parent stabilizer has only $1$ as determinant-restoring line. Moreover, the $B$ GG, Fourier and assignment models and $B$ Specht model \cite[Propositions 3.39--3.40 and 3.43--3.45]{GMdraft} use $t_\delta=0$ and $\theta_{\mathcal O}(-1)=1$. Their coefficient-only $B$ compensators and common $\chi_\kappa$ core give the mixed factor for $w$. Moreover, the $V$ torus-source classification supplies parameters and $0$-height cut. Its $V$ final Sylow statement retains the $\ell'$-degree hypothesis.
Moreover, the $\chi,\tau$ models retain the actual relation $u^{2F}=v_{\mathrm{all}}^2$. Their $\chi,\tau$ ordinary parts are genuine, and $K$ relative field roots have $2\ell e$-supported orders. The $\chi,\tau$ common Hom model gives the $K$ mixed central relation, retaining $T_e$ coefficient action on parameters.

By \eqref{eq:U-multiperiod-field-kernel}, each $K$ field layer has odd order $c$ prime to $\ell e$, with $q=q_0^c$. In \eqref{eq:U-multiperiod-centralizing-lift}, the $-q,-q_0$ generate the same group. Use invertible $e$ phase power to label them. Hence $\operatorname{ord}_\ell(-q_0)=e$ and $v_\ell(q_0^e+1)=a$. The corresponding block in $\mathrm{GU}_n(q_0)$ has the same $D$ defect and torus source.
(ii) The $e$-orbit norm extends the degree-one $T_e$ construction. Index its geometric orbit by $\mathbb Z/e$ and the field factors by $\mathbb Z/c$. Coprimality preserves each diagonal factor of $T_e$ and each occupied label $\theta$. Apply the raw $T_e$ Lefschetz norm to summands. Then apply $\mathfrak S_w$ rational Specht tensor-cycle Weyl traces. $\theta$ is an active $\ell$-colour with smaller-field label $\theta=\theta_0\circ N_T$. The actual $N_T$ torus norm is surjective, so $\theta_0$ is unique. The zero-colour partition $\lambda_0$, the nonzero-colour partitions $\nu_{\mathcal O}$ and the core $\kappa$ are unchanged. The $c$th power preserves parity signs since $c$ is odd. Thus $\operatorname{Sh}(\widetilde\chi)=\zeta_\chi\chi_0$ is the single-label descent.

For $X$, all-powers Heisenberg--Weil norms and $X$ connected induction transport the $X$ wave-front GG character to $q_0$. The selected $\chi$ and $\chi_0$ have multiplicity $1$ in their GG models. Restricting the $\chi$ GG field operator to the $\chi$ summand and comparing its coefficient gives $\zeta_\chi=1$, as in \eqref{eq:U-one-period-canonical-norm}. For $q_0$, Shintani isometry separates other $q_0$ summands, though the full $q_0$ GG character may have multiplicities. The $q_0^e$ nonzero factor is unitary. Moreover, no $q_0^e$ ordinary Borel-series hypothesis is imposed.
$K$ has genuine relative ordinary normalization with $2\ell e$-supported roots. Since $|K|$ is prime to $2\ell e$, it is trivial. Hence the $K$ norm traces use aligned mixed matrices. $V$ source traces use connected $T_e$ norms and fixed actual cosets, with $\chi_\kappa$ core norm. The centralizing active scalar $s_k(c)$ is one. For each $K$ test, the two traces are $\chi_0(N(x))$ and $\tau_0(N(x))$.

Write $u_H(q)=|H(q)|_{\ell'}/\rho_H(q)(1)_{\ell'}$ for the height-zero $\rho_H(q)$. At $q_0$ the base-block identity is $\overline{u_X(q_0)\chi_0(N(x))}=\overline{u_V(q_0)\tau_0(N(x))}$. By \eqref{eq:U-all-weight-Ennola-residue}, the quotient $F_U(q)/F_U(q_0)$ is congruent to $1$. Multiplication by $u_V(q)/u_V(q_0)$ therefore gives the same equality at $q$ with the actual $\chi,\tau$ traces. All tests have $K$ field projection. Thus $\chi,\tau$ satisfy ordinary intermediate-block identities. The $V$-to-$N_X(D)$ source-normalizer relation for odd $e$ gives unitary correspondence of arbitrary weight $w$.
\end{proof}
\begin{lemma}\label{lem:unitary-higher-even-odd-kernel}
For even $e$, the actual field kernel $K$ has odd part $K_{\mathrm{odd}}$. The indicated $\chi,\tau$ global and source norm traces and $F_U(q)$ degree-unit comparison give the $\chi,\tau$ ordinary block comparison, retaining actual $e$ even-orbit normalization.
\end{lemma}
\begin{proof}
For even $e$, the odd part $K_{\mathrm{odd}}$ still has order prime to $2\ell e$. On a layer of odd order $c$, write $q=q_0^c$. The signed period $e$ and valuation $a$ are unchanged. Since $e$ is even, the congruence $jc\equiv2\pmod e$ forces $j$ to be even. The nonzero $e$ even-orbit centralizers are general linear. $q_0$ odd-extension norms use \cite[Theorem 4.3.1]{BonnafeShintani}. Moreover, the $\lambda_0$ unitary and odd-orbit components retain $T_e$ torus/Weyl/GG construction. Tensor-cycle $e$ traces preserve labels and phase.
Moreover, $e$ even-orbit normalization is retained. The $c_\Lambda$ correction is coefficient-only and equals $1$ on ordinary elements. The $c_G$ Gauss correction is $c_G=\prod_i r(\xi_{\pi(i)})^{-n_i(s_i\bmod2)}$. On this kernel $s_i=j$ is even, so the exponent is $0$. No root-of-unity assertion about $r(\xi)$ is needed. The nonzero parameters have $b_i=0$, determinant restoration is trivial, and $\lambda_0,\kappa$ have the same $2$-core after removing even hooks. Then $e$ coordinate and period corrections are $2$-primary, including the prescribed characteristic-$2$ basic model. Local phase scalar is $1$ on the odd $K_{\mathrm{odd}}$ layer. Therefore the relative genuine $K_{\mathrm{odd}}$ character is trivial by coprimality, and $K_{\mathrm{odd}}$ norm identities retain the same pair $\chi,\tau$.
The Ennola $F_U(q)$ degree-unit residues agree for $q,q_0$. Combine the preceding $\chi,\tau$ norm traces with matched $q_0$ base blocks. Thus all $K_{\mathrm{odd}}$ subgroups share normalized trace residues. Let $I$ be the ordinary inertia quotient in $C_{2F}$. On an actual cyclic Dade layer $C\leq I\cap K$, the active covering algebra has $C$ as direct factor with the $\chi_\kappa$ defect-zero core matrix factor. Its $C$ covering blocks form a free $\operatorname{Irr}(C)$-torsor, transported globally via $X$ by Harris--Kn\"orr. Thus $\lambda\in\operatorname{Irr}(C)$ is the unique difference line for $\chi,\tau$ covering blocks, with \refstepcounter{equation}\label{eq:U-even-difference-odd-trivial}$\lambda|_{C\cap K_{\mathrm{odd}}}=1$. Thus $\lambda$ has $2$-power order. Extend $\lambda$ to the full quotient. Then $\lambda^2=1$ for critical $e$ by Lemma~\ref{lem:unitary-critical-quadratic}.
\end{proof}
\begin{lemma}\label{lem:unitary-higher-even-covering-line}
For even $e$, retain actual $I$ ordinary inertia quotient and highest cyclic $C$ Dade layer from the construction. Write $|\lambda|=2^b$ for the covering-block discrepancy and $\bigl(\lvert I\rvert/\lvert C\rvert\bigr)_2=2^{a_2}$. Then the following hold.
\begin{itemize}
\item[(i)] The discrepancy $\lambda$ is mixed-stabilizer fixed and $b\leq v_2(\ell-1)$.
\item[(ii)] Moreover, the extension $\beta$ in \eqref{eq:U-even-cyclic-fixed-extension} is coefficient-fixed when $a_2+b\leq v_2(\ell-1)$ and gives block comparisons on cyclic $I$ sublayers.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For even $e$, GG/Fourier comparison for unipotent $B$ packets uses vanishing nonzero central signs, $2$-core of $\lambda_0,\kappa$. Moreover, it uses the paired characteristic-$2$ model and the actual $u^{2F}=v_{\mathrm{all}}^2$ return normalization from \cite[Corollary 3.41, Proposition 3.45 and Lemma 3.47]{GMdraft}. Thus $\chi,\tau$ have the mixed central relation on $I\leq C_{2F}$ before block correction.
Take $C$ as the highest Dade layer. With $\chi_\kappa$ core, active algebra gives a free $\operatorname{Irr}(C)$ torsor. By \eqref{eq:U-even-difference-odd-trivial}, the $\lambda$ matching line has order $2^b$. The raw $\chi,\tau$ models share mixed comparisons. Moreover, their $C$ matching on actual Brauer pairs uses $\chi,\tau$ Harris--Kn\"orr correspondence for $\operatorname{Irr}(C)$ covering-block torsor before \eqref{eq:U-even-difference-odd-trivial}. On $C$, coefficient change commutes with $\Br_D$, as does actual restoring conjugation on $D$. Moreover, the $D$ centralizer support is coefficient-fixed. Conjugate $D$ centralizers receive the support. Hence $\chi,\tau$ matching is equivariant. The common $\chi,\tau$ GG/Fourier mixed functions make the $\chi,\tau$ covering extensions acquire a common $C$ quotient line. Cancelling it, $\lambda$ and its transform give the same $C$ covering-block match. Thus the free $\operatorname{Irr}(C)$ torsor makes them agree. Choose $\ell$ coefficient action fixing the current $\ell$-power parameters and acting by the $\ell$-power map on $\ell'$-roots. It stabilizes $\lambda$, so $\lambda^\ell=\lambda$. With $L_2=v_2(\ell-1)$, it follows that $b\leq L_2$. Thus the specified $\ell$ action applies. Not all $\ell$-power roots need be fixed globally.
(ii) $\bigl(\lvert I\rvert/\lvert C\rvert\bigr)=2^{a_2}r_0$ with $r_0$ odd. Now a line $\lambda$ of order $2^b$ extends to $I$ with values in $\mu_{2^{a_2+b}}$. For $b>0$, choose a generator $t$ of $I$ and write $\lambda(t^{\bigl(\lvert I\rvert/\lvert C\rvert\bigr)})=\zeta_{2^b}^{v}$. Choose $u\equiv vr_0^{-1}\pmod{2^b}$ and put
\refstepcounter{equation}\label{eq:U-even-cyclic-fixed-extension}$\beta(t)=\zeta_{2^{a_2+b}}^u.$
Indeed, for $r=\bigl(\lvert I\rvert/\lvert C\rvert\bigr)=2^{a_2}r_0$, the choice of $u$ gives $\beta(t^r)=\zeta_{2^b}^{ur_0}=\lambda(t^r)$. Moreover $2^b\mid|C|$, so $2^{a_2+b}\mid|I|$ and \eqref{eq:U-even-cyclic-fixed-extension} defines a character of $I$ with its actual period. If $b=0$, take the trivial line.

If $a_2+b\leq L_2$, the roots in $\beta$ have order dividing $\ell-1$ and are fixed by every $\ell$-power action on $\ell'$-roots. Thus $\beta$ is fixed by $\mathcal H_\ell$. Tensoring the genuine ordinary $\beta$ line to source $V$ preserves the common $\chi_\kappa$ factor and $\chi,\tau$ mixed comparisons, internal matrices and actual $2F$th return. The $C$ block match restricts to each $C_0\leq C$ cyclic sublayer. By the $C_0$ Dade vanishing and $C_0$ cyclic class-sum criterion, obtain $\chi,\tau$ ordinary intermediate-group and coefficient relations. $\beta$ preserves the $V$-to-$N_X(D)$ relation.
\end{proof}
\begin{lemma}\label{lem:unitary-higher-critical-parity}
For the $K,I$ two-parts, see \eqref{eq:U-even-kernel-two-parts}. Moreover, the $K,I$ setup is that of Lemma~\ref{lem:unitary-higher-even-covering-line}.
\begin{itemize}
\item[(i)] $a_2+b\leq L_2$ holds outside \eqref{eq:U-critical-range}.
\item[(ii)] The actual $z$ centralizing generator has return in \eqref{eq:U-critical-range}, and $\epsilon_\chi=\epsilon_\kappa$ by \eqref{eq:U-critical-common-parity}.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Put $H_2=v_2(\operatorname{ord}_\ell(p))$, $T_2=v_2(F)$ and $E_2=v_2(e)$. The exact kernel gives
\begin{equation}\label{eq:U-even-kernel-two-parts}
 v_2(\bigl(\lvert \Gamma\rvert/\lvert K\rvert\bigr))=\max(H_2-E_2,0), 
 v_2(|K|)=1+T_2-\max(H_2-E_2,0).
\end{equation}
The $K$ direct-product covering-block count identifies $C$ as Dade image with restriction of $K$ to $I$. In particular use $C=I\cap K$ for the following bounds. For $4\mid e$, one has $H_2=T_2+E_2$, $v_2(|K|)=1$, $a_2\leq T_2$ and $b\leq1$. Consequently $a_2+b\leq T_2+1\leq H_2-1\leq L_2$. If $e\equiv2\pmod4$ and $H_2\leq1$, the index $\bigl(\lvert I\rvert/\lvert C\rvert\bigr)$ is odd, so $a_2=0$ and the same extension exists. Finally $T_2<L_2$ gives $a_2+b\leq v_2(|I|)\leq1+T_2\leq L_2$. These $a_2,b$ ranges satisfy the extension criterion, including $\ell=3$. Thus the remaining arithmetic range is
\refstepcounter{equation}\label{eq:U-critical-range}$e\equiv2\pmod4,  H_2\geq2,  T_2\geq L_2.$
There the stated bound $b\leq L_2-H_2+1$ suffices. In particular, quadratic $\lambda$ satisfies it because $H_2\leq L_2$. To obtain the $X$ block statement, compare the same normalized $\chi,\tau$ global and local operators.
(ii) In \eqref{eq:U-critical-range}, take $C=K_2$, the Sylow $2$-subgroup of the actual kernel $K$. If $I$ contains only a sublayer, restrict to $C\cap I$. The exact formulas give $|C|=2^{T_2-H_2+2}$, $h_C=2F/|C|$ and $v_2(h_C)=H_2-1\geq1$. Use the actual centralizing generator $z=u^{h_C}v_{\mathrm{all}}^{-j}$, with $z^{|C|}=1$. The equality $p^{h_C}=(-q)^j$ on $A$ makes $j$ odd, since the $2$-primary images coincide as involutions. Thus $C$ comparison uses even field powers on $C$ sublayers.

Every occupied nonzero parameter has $\ell$-power order, and $(-q)^{e/2}=-1$ on it. Thus inversion preserves each $e$ orbit and its partition. The global $\chi$ is real under unitary labels, as $\chi_\kappa$ is. However, the active source $\tau$ may be nonreal. Removing dominoes from $\lambda_0,\kappa$ gives their common $2$-core, while nonzero $e$ orbits contribute even wave-front parts. $\chi$ parity calculations in \cite[Lemmas 3.34 and 3.44]{GMdraft} give \refstepcounter{equation}\label{eq:U-critical-common-parity}$\epsilon_\chi=\epsilon_\kappa\in\{0,1\}$. For odd $p$, the parity is the original $K_\rho(-1)$ parity. For $p=2$, it counts unpaired basic $E_1$ components modulo $2$. The equality imposes no bound on $\kappa$ size or weight $w$.
\end{proof}
\begin{proof}
For $\chi,\tau$, prove Proposition~\ref{prop:unitary-higher-period-source-bounds} in four steps.

(i) For $V$, Lemmas~\ref{lem:unitary-higher-source-structure} and~\ref{lem:unitary-higher-field-kernel} give the actual source, $C_X(D)$ centralizer and $K$ field return.

(ii) On the odd $K$ field kernel, Lemmas~\ref{lem:unitary-higher-ennola-unit}, \ref{lem:unitary-higher-odd-traces} and~\ref{lem:unitary-higher-even-odd-kernel} give $\chi,\tau$ norm and block comparisons.

(iii) The $\lambda$ discrepancy is mixed-fixed, and $\beta$ is its coefficient-fixed extension under $a_2+b\leq v_2(\ell-1)$ by Lemma~\ref{lem:unitary-higher-even-covering-line}.

(iv) The $e$ parameter ranges and $\epsilon_\chi=\epsilon_\kappa$ residual parity follow from Lemma~\ref{lem:unitary-higher-critical-parity}.
\end{proof}

\section{Transport under antilinear automorphisms}\label{sec:unitary-antilinear}

\begin{lemma}\label{lem:unitary-critical-quadratic}
In \eqref{eq:U-critical-range}, the actual detecting group $C$ is cyclic. Now $\lambda$ denotes the matching line on $C$ for covering blocks. \begin{itemize}
\item[(i)] The matching line $\lambda$ has square $1$.
\item[(ii)] Then $\lambda$ extends to a coefficient-fixed line $\widetilde\lambda$ on the ordinary inertia quotient $I$. Thus $\lambda$ retains mixed comparison and field return $r_I$.
\end{itemize}
\end{lemma}

\begin{lemma}\label{lem:unitary-critical-common-antilinear}
In \eqref{eq:U-critical-range}, actual cyclic detecting layer $C$ has two-primary order. The model $V$ and core model $V_0$ have common parity \eqref{eq:U-critical-common-parity}. Then $C$ satisfies the following.
\begin{itemize}
\item[(i)] For odd $p$, their antilinear extensions have character $a_C$ as in \eqref{eq:U-critical-common-antilinear-character} on $C$, retaining the actual field return.
\item[(ii)] For $p=2$, paired rational model $V_{\mathrm{pair}}$ and unpaired rational model $V_{\mathrm{unp}}$ give the same identity on $C$. The aligned mixed normalization of $C$ introduces no extra high-order $\omega$-line.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For odd $p$, the critical range makes $F$ even, so $q\equiv1\pmod4$. Choose $i_p\in\mathbb F_{p^2}$ with $i_p^2=-1$. Since $2\mid F$, it lies in $\mathbb F_q$. For $\mathrm{GU}_n(q)$, Jordan-string conjugation compensation uses $a=-1$, $b=i_p$ and matrices $M_k$ given by
\[\begin{cases}
 \operatorname{diag}(a^{(k-1)/2},\ldots,a^{-(k-1)/2}),&k\text{ odd},\\
 b\operatorname{diag}(a^{k/2},\ldots,a^{1-k/2}),&k\text{ even}.
 \end{cases}\]
The matrices $M_k$ have Hermitian covariance, determinant $1$ and $ab^2=1$. Their entries lie in $\mathbb F_{p^2}$, and Jordan field correction on even $k$ is scalar. Thus the field automorphism $\varphi$ has even powers fixing $M_k$. The Heisenberg transport $\mathcal H_\rho$ of \cite[Proposition 3.24]{GMdraft} is parity-normalized. Then inducing $\mathcal H_\rho$ to the selected GG summand $\mathcal V_\rho$ gives an antilinear $J_\rho$ with
$J_\rho R_\rho(g)=R_\rho(g)J_\rho,
 \; J_\rho A_{u_J}^t=A_{u_J}^tJ_\rho\;(2\mid t).$
The square $J_\rho^2$ may be $-1$. Thus a real-valued $\rho$ need not admit a representation over $\mathbb R$.

Set $\widehat A=\omega^{\epsilon_\rho}A_{u_J}$, where $|\omega|=2^{T_2+2}$ and $\omega^{2F}=-1$. Antilinearity therefore gives
$J_\rho\widehat A^tJ_\rho^{-1}
      =\omega^{-2\epsilon_\rho t}\widehat A^t\;(2\mid t).$
Indeed, $J_\rho$ conjugates $\omega^{\epsilon_\rho t}$ to $\omega^{-\epsilon_\rho t}$ while commuting with $A_{u_J}^t$. Dividing by the original scalar leaves $\omega^{-2\epsilon_\rho t}$. This uses the prescribed root $\omega$ and retains the field return for $J_\rho$.

Another actual lift adds matrix $T$, which commutes with $J_\rho$. Rotation correction is treated similarly for $J_\rho$. By \eqref{eq:U-critical-common-parity}, the same character occurs on $C$ for the global and core extensions.
\refstepcounter{equation}\label{eq:U-critical-common-antilinear-character}$a_C(z)=\omega^{-2\epsilon_\chi h_C}
       =\omega^{-2\epsilon_\kappa h_C}.$
Its $|C|$th power is $1$ because $h_C|C|=2F$ and $\omega^{4F}=1$. The return $u^{2F}=v_{\mathrm{all}}^2$ is thus retained throughout.

(ii) Now for $p=2$, use \cite[Lemma 3.42 and Proposition 3.43]{GMdraft}. Its basic rational simple component $A_1$ is $M_{q/2}((-1,-1)_{\mathbb Q})$, with Frobenius matrix $T_1\in A_1$ and normalized $U=\alpha T_1^{-1}$, where $\alpha=\sqrt2\,\omega$ and $U^{2F}=1$. Thus its irreducible complex module $V_1$ has a commuting quaternionic antilinear operator $J_1$ with $J_1^2=-1$. Since $J_1$ commutes with $T_1$ and conjugates $\alpha$, the resulting identity is
$J_1U^tJ_1^{-1}=\omega^{-2t}U^t.$
The original field-stable subspace $V_{\mathrm{fs}}$ and induction reduce higher $E_a$ by pairs. Two $E_1$ components use rational induced paired model $V_{1,1}$. The field action on $V_{1,1}$ is a genuine coset permutation over $\mathbb Q$. Thus $V_{1,1}$ commutes with coefficient conjugation. Independently normalized $U\otimes U$ is not assumed rational.

Pairs contribute $1$ to the relative antilinear character $a_C$. By \eqref{eq:U-critical-common-parity}, unpaired global factors for $p=2$ have the parity of unpaired core $\kappa$ factors. Both use $U,J_1$. Induction to the unique summand $V_*$ and transport through actual inner matrices $T_*$ give \eqref{eq:U-critical-common-antilinear-character}. Now on $V_{1,1}$, field permutation $\pi$ and coefficient permutation $\sigma$ commute strictly. Unpaired factors use $U,J_1$ on both sides. Thus only $c$ changes the normalization. The cochain $c$ is ordinary, two-primary and fixes $\tau$, odd-kernel traces.

Now the $a_C$ identity requires aligned matrices for pair $\mathcal P$. For the present $\delta=1$ stabilizer, the coefficient-only compensators are $1$ on ordinary elements, all nonzero $b_i$ are $0$, and common parity for $\epsilon_\chi,\epsilon_\kappa$ makes bulk and root exponents $0$. Thus comparison adds no high-order $\omega$ line.
\end{proof}

\begin{lemma}\label{lem:unitary-critical-relative-duality}
In Lemma~\ref{lem:unitary-critical-common-antilinear}, the character $a_C$ is retained by actual Gauss normalizations $\mathcal N_G$ and source normalizations $\mathcal N_S$. Thus $a_C$ gives dualities \eqref{eq:U-critical-relative-block-duality} for blocks $\mathfrak B,\mathfrak b$. Neither source extension $E_s$ nor core extension $E_c$ is assumed real-valued.
\end{lemma}
\begin{proof}
For odd $p$, the remaining Gauss factor is $1$ if its restriction parameter $\xi$ on $\mathbb F_q^\times$ is trivial. A nontrivial restriction of $\xi$ occurs here only for $e=2$. The odd restoring shift then gives $\xi^{p^{h_C}}=\xi^{-1}$. Finite-field Gauss invariance gives $G(\xi)=G(\xi^{-1})$, while $G(\xi)G(\xi^{-1})=\xi(-1)q=q$. Hence $r(\xi)=G(\xi)/\sqrt q\in\{1,-1\}$ on this particular layer $C$. No assertion is made for arbitrary $r(\xi)$. The determinant coordinate factor is $1$. For general-linear regular factors $L_i$, Whittaker duality compensation on $L_i$ is defined over $\mathbb F_p$ and commutes with field action on $L_i$. Rational Specht/Pieri transports for $L_i$ use the same residual $J$. Choose model identifications for $J$ compatible with antilinear operators $J_1,J_2$. By Schur's lemma, common square yields $t/\overline t=c$. The finite-order field comparison on $C$ is a sign. For $p=2$, paired/unpaired models give signs on $C$. Thus normalizations preserve $a_C$ in \eqref{eq:U-critical-common-antilinear-character}. A compatible constant basis change $T$ transports the semilinear comparison by coboundary $dT$. This retains coefficient actions $A_{\mathrm{coeff}}$ and returns for $T$.

The active source can have nonreal $C_e$ labels. Nevertheless the centralizing $z$ acts on zero-colour coordinates by $\eta_k^{h_C}\zeta_e^{-jk}\in\{1,-1\}$. Other coordinates use common restoring matrices $T_{\mathrm{rest}}$. Thus the full active scalar $d_{\mathrm{act}}$ is real. The designated source block $b_0$ kills the $\ell'$-torus. The algebra uses matrix factor $A_0$ from common core extension and active $Q\times C$ block algebra. Its base block $b$ is unique and contains source character $\gamma$ and its dual $\gamma^\vee$, even if distinct. For source block $\mathfrak b$ and global block $\mathfrak B$, relative duality is
\refstepcounter{equation}\label{eq:U-critical-relative-block-duality}$\mathfrak b^\vee=a_C\mathfrak b,\;
 \mathfrak B^\vee=a_C\mathfrak B.$
The second identity uses global label $\chi$. Now $\chi$ is real-valued and its extension $\widetilde\chi$ has the antilinear relation on $C$. The comparison uses common core $\kappa$. Neither extension $E_s,E_c$ needs real-valuedness.
\end{proof}

\begin{lemma}\label{lem:unitary-critical-line-extension}
Now let $\lambda$ be the actual matching line on $C$ in Lemma~\ref{lem:unitary-critical-relative-duality}, for covering blocks.
\begin{itemize}
\item[(i)] For $C$, the $\Br$-compatible duality and free torsor give $\lambda^2=1$.
\item[(ii)] The cyclic extension $\widetilde\lambda$ in \eqref{eq:U-even-cyclic-fixed-extension} is coefficient-fixed. For every $I$, an actual inertia sublayer, the line $\widetilde\lambda$ retains block relations for $I$ and mixed comparison with field return $r_I$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) The integral anti-involution $g\mapsto g^{-1}$ gives contragredient duality on ordinary characters $\chi$. The actual Brauer map $\Br$ commutes with duality, since $g\mapsto g^{-1}$ preserves centralizer support. Hence duality on $\chi$ commutes with Harris--Kn\"orr matching $\operatorname{HK}$. Complex conjugation $\iota$ need not be an $\ell$-adic coefficient automorphism. If $\mathfrak b\lambda$ matches $\mathfrak B$, their duals match. By \eqref{eq:U-critical-relative-block-duality}, duals of $\mathfrak b\lambda,\mathfrak B$ are
$(\mathfrak b\lambda)^\vee
       =\mathfrak b^\vee\lambda^{-1}
       =a_C\mathfrak b\lambda^{-1},
 \;
 \mathfrak B^\vee=a_C\mathfrak B.$
Twisting both sides by $a_C^{-1}$ shows that $\mathfrak b\lambda^{-1}$ also matches $\mathfrak B$. Torsor freeness and uniqueness for $\lambda$ force
\refstepcounter{equation}\label{eq:U-critical-quadratic-line}$\lambda=\lambda^{-1},\; \lambda^2=1.$
The argument restricts to inertia sublayers $I$. The odd part of $\lambda$ was already trivial by \eqref{eq:U-even-difference-odd-trivial}.

(ii) Now $b\leq1$ and $H_2\leq L_2$. The cyclic index $2$-part is at most $2^{H_2-1}$, so \eqref{eq:U-even-cyclic-fixed-extension} requires roots of order $\leq2^{H_2}$, which divides $\ell-1$. The extension $\widetilde\lambda$ is fixed by full coefficient group $\Gamma$. Tensor $\widetilde\lambda$ to the source and local pair $\mathcal P$. Then matching on the highest layer $I$ and cyclic restrictions give relations for $\mathcal P$ at ordinary intermediate groups $J$, retaining mixed comparisons and actual returns. $\kappa$ gives common relative-duality character $a_C$ on covering blocks $\mathfrak b,\mathfrak B$. Thus \eqref{eq:U-critical-quadratic-line} applies on all inertia sublayers $I$.
\end{proof}

\begin{proof}
We prove Lemma~\ref{lem:unitary-critical-quadratic} for $C$ and $\lambda$.

(i) For $C$, Lemmas~\ref{lem:unitary-critical-common-antilinear} and~\ref{lem:unitary-critical-relative-duality} give relative duality for $C$. Lemma~\ref{lem:unitary-critical-line-extension} then gives $\lambda^2=1$.

(ii) For $\lambda$, Lemma~\ref{lem:unitary-critical-line-extension} gives coefficient-fixed extension $\widetilde\lambda$ on each actual inertia sublayer $I$. Thus $\lambda$ retains mixed comparison and field return $r_I$.
\end{proof}

\begin{proposition}\label{prop:unitary-unipotent-all-periods}
Let $\ell$ be an odd nondefining prime and $G=\mathrm{GU}_n(q)$. Every unipotent $\ell$-block $B$ of $G$ with defect group $D$ has full mixed block correspondence with $N_G(D)$ at every weight $w$ and period $e=\operatorname{ord}_\ell(-q)$. Thus genuine determinant twist $\theta$ of order prime to $\ell$ preserves the result.
\end{proposition}
\begin{proof}
For $e=1$, use global-to-monomial correspondence for $B$, norm traces for $G$ and source refinement for $B$ in Section~\ref{sec:unitary-principal}, before descent to $\mathrm{SU}_n(q)$. For $e>1$, the characteristic toral base $A$ and its actual normalizer $N$ are given in Section~\ref{sec:unitary-periods}. For weight $w$, Ennola units and traces $\tau$ from the odd field kernel make $\lambda$ trivial on the odd detecting subgroup $C_{\mathrm{odd}}$. Thus odd $e$ gives the required correction.

For even $e$ outside \eqref{eq:U-critical-range}, the bounds give extension $\widetilde\lambda$, coefficient-fixed, in \eqref{eq:U-even-cyclic-fixed-extension}. Otherwise for $e$, use Lemma~\ref{lem:unitary-critical-quadratic}. For each $e$, tensor its coefficient-fixed line $\lambda_e$ to the source and local pair $\mathcal P$ simultaneously. For $\mathcal P$, the highest cyclic identity restricts to $J$, and Dade's criterion on $V$ gives all ordinary block relations. For $\lambda_e$, mixed comparisons of $\mathcal P$ remain unchanged. Genuine determinant twists $\theta$ multiply both systems by line values $\theta(g)$, retaining these identities for $B$.
\end{proof}

\section{Blocks for odd primes}\label{sec:unitary-general}

\begin{proposition}\label{prop:unitary-semisimple-source-transport}
Let $n\geq3$ and let $\ell$ be an odd prime with $\ell\nmid q(q+1)$. For every semisimple $\ell'$ parameter $s$, mixed linear--unitary source works for $w_i$ of arbitrary weight. The $C_X(D)$ formulas \eqref{eq:U-general-odd-actual-centralizer}, \eqref{eq:U-general-even-actual-centralizer} identify the actual $D$ defect endpoint. Moreover, the common Jordan $s$ and determinant-corner maps, together with $D$ Brauer maps, give $\mathrm{SU}_n(q)$ mixed block correspondence. This retains every $\mathrm{SU}_n(q)$ restriction constituent, ordinary coefficient and common $D$ central quotient.
\end{proposition}
\begin{lemma}\label{lem:unitary-source-defect-centralizer}
For the connected source $L$ of Proposition~\ref{prop:unitary-semisimple-source-transport}, write $m_i=r_i+e_iw_i$ and retain actual standard defect $D$. Its toral base $A$ is characteristic in $D$. The actual centralizer $C_X(D)$ is given by \eqref{eq:U-general-odd-actual-centralizer} for odd $e$ and by \eqref{eq:U-general-even-actual-centralizer} for even $e$. If some $w_i>0$, both $C_X(D)$ and $C_L(D)$ have surjective determinant onto $\mu_{q+1}$.
\end{lemma}
\begin{proof}
Put $a=v_\ell(q^e-(-1)^e)$, $c_i=v_\ell(d_i)$, $g_i=(e,d_i)$ and
$a_i=a+c_i,  f_i=e\ell^{c_i}, 
 u_i=d_i/(g_i\ell^{c_i}),  R_0=\sum_i d_ir_i.$
The actual standard defect is $D=A\rtimes\prod_iP_i$, where $A=\prod_i(C_{\ell^{a_i}})^{w_i}$ and $P_i\in\operatorname{Syl}_\ell(\mathfrak S_{w_i})$. For an abelian subgroup $B\leq D$, let $o_i$ count permutation-image orbits on the $i$th position set. The linear $B$ estimate gives
$\log_\ell|B|\leq\sum_i\left(a_i o_i+\frac{w_i-o_i}{\ell-1}\right).$
If the permutation image of $B$ is nontrivial, one $i$ summand is strictly below $a_iw_i$ and none is larger. Thus $A$ is the unique abelian subgroup of $D$ of maximum order, so $A$ is characteristic. The $B$ bound uses $i$ positions without assuming independent images.

For $e$ odd, forget the $\ell'$-colours. Each $i$ cyclic coordinate has a self-dual $f_i$ signed orbit. Then original $\ell'$ even-degree pairs combine in $\ell$-primary centralizers. The actual formula is
\refstepcounter{equation}\label{eq:U-general-odd-actual-centralizer}$C_X(D)=\mathrm{GU}_{R_0}(q)\times
    \prod_i\prod_{\mathcal O\in\operatorname{Orb}(P_i)}
                          \mathrm{GU}_{u_i}(q^{f_i})
  (e\text{ odd}).$
For even $e$, the signed orbit has even $f_i$ length. Its conjugate-dual pair gives
\refstepcounter{equation}\label{eq:U-general-even-actual-centralizer}$C_X(D)=\mathrm{GU}_{R_0}(q)\times
    \prod_i\prod_{\mathcal O\in\operatorname{Orb}(P_i)}
                          \mathrm{GL}_{u_i}(q^{f_i})
  (e\text{ even}).$
For odd $e$, each cyclic $\ell$-coordinate has a self-dual signed $f_i$ orbit with multiplicity $u_i$. Its multiplicity space is unitary over $\mathbb F_{q^{2f_i}}$ relative to $\mathbb F_{q^{f_i}}$. For even $e$, the $f_i$ signed orbit has an $i$ primary space and its conjugate dual. $u_i$ multiplicity space is general linear over $\mathbb F_{q^{f_i}}$. For odd $e$, the $\ell$-primary decomposition forgets the original $\ell'$-colours. An original $\ell'$ even-degree pair can form an $\ell$ self-dual block. After centralizing $A$, commuting with $P_i$ forces equal matrices on each orbit $\mathcal O$. Thus these $C_X(D)$ diagonal factors appear in \eqref{eq:U-general-odd-actual-centralizer}, \eqref{eq:U-general-even-actual-centralizer}.

For $\mathcal O$, the orbit-diagonal determinant maps are
$z\longmapsto z^{|\mathcal O|(q^{f_i}+1)/(q+1)},
   z\longmapsto z^{-|\mathcal O|(q^{f_i}-1)/(q+1)}.$
Here $z$ is the determinant of the $u_i$ multiplicity matrix in a unitary or $\mathrm{GL}_{u_i}(q^{f_i})$ factor. For $z$, the second map is the $X$ hyperbolic determinant. Both norms surject onto $C_q=\mu_{q+1}$. Since $e>1$, the order of $C_q$ is prime to $\ell$. As $|\mathcal O|$ is an $\ell$-power, the corresponding power map on $C_q$ is an automorphism. Given $u\in C_q$, choose $b\in C_q$ with $b^{|\mathcal O|}=u$, then a matrix of signed norm $b$. Its orbit-diagonal embedding centralizes $D$ and has determinant $u$. Thus a positive-weight factor gives $\det C_X(D)=C_q$, and $D\leq G$.

The $C_L(D)$ source factor norms map onto $C_q$ after composition with \eqref{eq:U-signed-source-norm}. Thus $C_L(D)$ supplies determinant corrections. Both $C_X(D)$ formulas retain the actual nonabelian $D$ centralizer.
\end{proof}

\begin{proof}
For $s$, prove Proposition~\ref{prop:unitary-semisimple-source-transport}. Retain connected source
\[
 L=\prod_{d_i\text{ odd}}\mathrm{GU}_{m_i}(q^{d_i})
      \times\prod_{d_i\text{ even}}\mathrm{GL}_{m_i}(q^{d_i}),
   e_i=e/(e,d_i),  m_i=r_i+e_iw_i.
\]
This $L$ construction allows every weight $w_i$. If $e$ is odd, every $e_i$ is odd. The unitary $e_i$ factors use Proposition~\ref{prop:unitary-unipotent-all-periods}, or Proposition~\ref{prop:unitary-odd-one-period} when $e_i=1$. The general-linear $e_i$ factors use Section~\ref{sec:linear-all-weights}. If $e$ is even, only odd $d_i$ gives a unitary factor. Such $d_i$ factors preserve $v_2(e_i)=v_2(e)$ and $v_2(Fd_i)=v_2(F)$, while $\operatorname{ord}_\ell(p)$ and $v_2(\ell-1)$ remain unchanged. Thus the noncritical $e_i$ bounds and critical comparison \eqref{eq:U-critical-quadratic-line} apply to $e_i$ unitary factors. For even $d_i$, general-linear factors use the actual $e_i$ linear construction.

Small one-period $e_i$ factors use the principal $e_i=1$ correspondences. Moreover, $L$ torus factors use identity, and $w_i=0$ factors use the common $L$ defect-zero matrix model. Tensor genuine $s$ semisimple lines and actual same-type $L$ factor permutations with mixed systems. Their $L$ cycle products retain field, graph-field, $L$ internal returns. Thus $L$ source comparison uses associated $\chi,\tau$ pairs and ordinary coefficients. Lemma~\ref{lem:unitary-source-defect-centralizer} identifies $C_X(D)$. For $D$, choose determinant corrections in $C_L(D)$.

Use original determinant components of $X$ Jordan variety and mixed $L$ source. For $e>1$, the determinant quotient $C_q$ is prime to $\ell$, so no one-period diagonal-$\ell$ truncation is needed. The all-$Q$ formula \eqref{eq:U-all-Q-local-degree} applies to all finite $\ell$-subgroups and primary orbits, for either $e$ parity. Moreover, the actual $L$ field action preserves both $Q$ terms. Similarly, dual reversal and restoring $L$ isometries preserve them. The specified $L$ top intertwiners and $L$ common modular homotopy complex supply the $N_X(D)$ global/local Brauer square with $N_L(D)$.

In the auxiliary inertia quotient inside $T_{C_q}\rtimes C_{2F}$, use the common scalar $\alpha$, principal-unit and Sylow-field $\Lambda$ construction. For $\Lambda$, adjust mixed elements to normalize $\ell$ field Sylow subgroups. Retain actual $L$ Levi commutators on both sides. The $\ell$ action on characteristic cyclic base contrasts $e_i$ signed rotation. Moreover, the simultaneous $a_i,f_i$ changes retain the faithful relative field $\ell$-part. Thus the cyclic $\ell'$ Dade detecting layers suffice. Use $\ell'$ layer homotopy averaging. On the $\ell'$ layers of the common central extension, $D$ Brauer image on $\ell'$ layers gives ordinary block squares. Moreover, $D$ inverse-factor coefficients are retained. For $\Lambda$, adjustment leaves the discrepancy character $1$ on the Sylow-field subgroup. Its $C_q$ common centre residue eliminates the remaining $\ell'$ image, retaining the associated $\chi,\tau$ pair.

For $r_0\mid q+1$ scalar-restoring cycles, use actual $d_i$ isometry lifts on odd $d_i$ Hermitian-trace and even $d_i$ hyperbolic packets. A fixed even-degree $d_i$ primary orbit can induce $e_i$ general-linear graph-field action. Use $d_i$ actual linear $e_i$ transpose-dual and field operators, retaining $d_i$ common return in \eqref{eq:A-source-tensor-cycle-trace}. Then place its $D$ defect in the chosen position. Retain $v$ actual norm return
$v^{r_0}=x\,u(x)\cdots u^{r_0-1}(x)\in N_L(D).$
Then correct the determinant with $C_L(D)$ and retain the central factor in $(vt_j)^{r_0}$ in the auxiliary group. $r_0$ is prime to $\ell$, while $v^{r_0}$ need not be central. First use $L$ connected Jordan source and its actual $L$ extension by restoring elements. Apply $L$ upward Clifford theory. This retains the $L$ quasi-isolated projective cases. Moreover, no $G$ proper Levi is required.

Let $H_X=(Z\times X)\rtimes T_{C_q}$ and $H_N=(Z\times N_X(D))\rtimes T_{C_q}$, with $Z\simeq C_q$. For the same faithful normal $\eta$ auxiliary line, put $f=e_\eta$. Choose $c_u\in C_L(D)$ of determinant $u\in C_q$. Thus the matrix units $E_{uv}=c_ufc_v^{-1}$ are $D$-fixed in global and $L$ source and local algebras. They give
$\mathcal OH_Xe_\xi\simeq\operatorname{Mat}_{q+1}(\mathcal OG)$ and $\mathcal OH_Ne_\xi\simeq\operatorname{Mat}_{q+1}(\mathcal ON_G(D))$.
Moreover, the same $D$ matrix square holds at every $G$ ordinary intermediate group. In $H_X,H_N$, upward Clifford induction precedes the $f$ corner and retains every $G$ self-twist fiber. Moreover, the $D$ Brauer map and $E_{uv}$ coefficient tensors commute with units. $\sigma^+=(\kappa_{u_\sigma^{-1}},\sigma)$ fixes the $G$ corner and acts on $G$ via the original coefficient action. Thus $G$ constituents, central values, intermediate $G$ blocks and coefficients are transported together.

$W\leq Z(G)$ is a common central kernel. Then $|W|\mid q+1$ and $\ell\nmid|W|$. Take the identical integral central idempotent $|W|^{-1}\sum_{w\in W}w$ in both systems. Since $D$ is the unique Sylow $\ell$-subgroup of $DW$, the actual quotient endpoint is $N_G(D)W/W$. The ordinary, mixed and $D$ Brauer data descend in the common $W$ component. Thus transport gives the $G$ usual-cover environment.
\end{proof}

\begin{proposition}\label{prop:unitary-odd-higher-period}
Let $n\geq3$ and let $\ell$ be an odd prime with $\ell\nmid q(q+1)$. Every $\ell$-block of $\mathrm{SU}_n(q)$ has full mixed correspondence with $N_G(D)$ as actual defect normalizer, including all $Z(G)$ common central quotients.
\end{proposition}
\begin{proof}
For $L$, general-linear factors use arbitrary-weight $w_i$ construction of Section~\ref{sec:linear-all-weights}. Moreover, the unitary $L$ factors use Proposition~\ref{prop:unitary-unipotent-all-periods}. The parity of $d_i$ specifies each construction. Ordinary and mixed $L$ tensor operators retain actual $L$ cycle products and source lines. Thus $L$ Jordan factors have full block relations.

$A$ characteristic-base bound and formulas \eqref{eq:U-general-odd-actual-centralizer}--\eqref{eq:U-general-even-actual-centralizer} yield $D$ and centralizer $C_X(D)$. The $C_L(D)$ signed norms provide representatives shared by $X$ global and local algebras. The $Q$ all-subgroup dimension formula \eqref{eq:U-all-Q-local-degree}, common $D$ finite factor and $D$ Sylow-field line normalization give $D$ Brauer squares and mixed comparisons. For $D$, restoring isometries retain actual internal returns.

$\ell\nmid q+1$ makes matrix corner integral. Its full $G$ Clifford orbit retains every special-unitary $G$ constituent, $G$ intermediate groups and $s$ inverse-factor coefficients. Thus $N_G(D)$ is the actual Brauer endpoint. For $Z(G)$, the common center has $\ell'$-order. For $W\leq Z(G)$, identical central idempotents give the quotients. $\ell$ zero-defect and $D$ central-defect blocks use identity correspondence.
\end{proof}

\begin{proposition}\label{prop:unitary-four-two-cover}
$X$ is the universal cover of $PSU_4(2)$. For every $p$, inductive Alperin--McKay--Navarro holds.
\end{proposition}
\begin{proof}
Use $PSU_4(2)\cong PSp_4(3)$, with universal cover
$X=Sp_4(3)$, center $Z$ of order $2$ and outer group
of order $2$, as in \cite[Proposition 5.12]{Feitdraft}.
Its order is $2^7\cdot3^4\cdot5$, so only the primes
$2,3,5$ require consideration. At $2$ use
Lemma~\ref{lem:a-two-exceptional-covers}. Its central-$2$ inflation applies to $X$.

For $p=3$, use the defining-characteristic $Sp_4(3)$ correspondence of \cite{RuhstorferDefining} and its Borel subgroup $B$. In the $Sp_4(3)$ symplectic basis, an upper similitude has $B$ diagonal part
$\operatorname{diag}(a,b,c/b,c/a)$. Its multipliers on the $Sp_4(3)$ simple-root coordinates are $a/b$ and
$b^2/c$. Centralizing a Sylow three-subgroup forces
$a=b$ and $c=b^2$, so this part is scalar. The $\mathbb F_3$ field has no nontrivial automorphism. For $Sp_4(3)$, the image lacks graph automorphisms. Its $3$-power unipotent image remains. Thus the $3'$ test has trivial projective action. The $3$ common-scalar trace applies since $|X|/|B|\equiv1\pmod3$ by Proposition~\ref{prop:defining-common-trace}.
The two $Z$ characters label full-defect blocks. The $Sp_4(3)$ Steinberg block uses identity. Thus $X$ and its $Z$ quotient retain all ordinary coefficients and $X$ mixed comparison.

At $5$, let $P$ have order $5$. Its natural $4$-dimensional representation is irreducible, since $\operatorname{ord}_5(3)=4$.
The symplectic $C_X(P)$ centralizer is norm-one torus of $\mathbb F_{3^4}^{\times}$ over
$\mathbb F_{3^2}$, hence $C_X(P)\cong C_{10}$.
Its $C_X(P)$ two root blocks are distinguished by $\Irr(Z)$ and fixed by $N_X(P)$. Thus each $\Irr(Z)$ central line has exactly one $5$ block of full defect by $P$ Brauer correspondence. Other $5$-blocks have zero defect. For $P$, the central-preserving mixed pair of $N_X(P)$ in \cite[proof of Theorem 3.1]{GMdraft}, using \cite[Lemma 4.1(2)]{RuhstorferSchaefferFryIsaacsNavarro}, is blockwise on these $5$ blocks. For the ordinary outer inertia $I$, one has $|I|\leq2$. Proposition~\ref{prop:index-two-block-upgrade} gives intermediate-block identities for $\chi,\tau$, retaining their mixed comparison, including $\chi,\tau$ nonrational extension values. The common $Z$ idempotent treats the quotient.
\end{proof}

\begin{proposition}\label{prop:unitary-six-two-cover}
For $S=PSU_6(2)$, let $X$ be its universal cover. For every $p$, inductive Alperin--McKay--Navarro holds.
\end{proposition}

For $X$ lemmas, write $S=\operatorname{PSU}_6(2)$, $X=(2^2\times3).S$, $Z(X)=V\times C$ with $V\cong C_2^2$ and $C\cong C_3$, and put $H=S.3$ and $A=H.2$.

\begin{lemma}\label{lem:unitary-six-two-outer-data}
The following hold.
\begin{itemize}
\item[(i)] $S_3$ is the outer group, acting on $V$ nontrivial characters and on $C$ as specified below. Moreover, the $X$ full-defect comparison and $S$ block data are cited.
\item[(ii)] Moreover, matrices $h,t$ give an actual diagonal $3$ outer-layer representative, with intersection in $S$ as stated.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For exceptional $S=PSU_6(2)$ covers, let $X=(2^2\times3).S$, with $Z(X)=V\times C$, $V\cong C_2^2$ and $C\cong C_3$. Moreover, the outer group is $S_3$. Its element of order $3$ permutes the three nontrivial characters of $V$, while an outer involution inverts $C$. The $S$ full-defect central-preserving $X$ normalizer pair is from \cite[proof of Theorem 3.1]{GMdraft}, with $S$ exceptional covers in \cite[Lemma 4.1(2)]{RuhstorferSchaefferFryIsaacsNavarro}. Moreover, the $S$ block and character data use \cite{ModularAtlas,CTblLibJ4}. Proper $3$-blocks appear below.

(ii) Moreover, fix the $3$ diagonal outer direction as in \cite[Proposition 5.13]{Feitdraft}. Choose $\omega\in\mathbb F_4^\times$ of order $3$ and consider the unitary matrices
$h=\operatorname{diag}(\omega,1,1,1,1,1), 
 t=\operatorname{diag}(1,\omega,\omega^{-1},1,1,1).$
Their images in $PGU_6(2)$ generate $C_3\times C_3$. If $h^it^j$ is scalar, its last $3$ diagonal entries force scalar $1$ and then $i=j=0$ modulo $3$. Every scalar of $GU_6(2)$ has determinant $1$, whereas $\det h=\omega$ and $\det t=1$. Thus the image of $h$ lies outside $S$, the image of $t$ lies in $S$, and $\langle h,t\rangle\cap S=\langle t\rangle$. This fixes the actual $3$ diagonal outer representative.
\end{proof}

\begin{lemma}\label{lem:unitary-six-two-prime-two}
For $p=2$, full-defect and central-defect $X$ blocks have central-character-preserving $\chi,\tau$ comparison on actual mixed pair, including $X$ outer and Galois returns.
\end{lemma}
\begin{proof}
For $p=2$, the $2.S$ table has one full-defect block. $p=2$ has one central-defect block. Moreover, $X$ is the sixfold cover with two $C$ nontrivial full-defect blocks. Faithful $X$ two- and six-projective degrees are $2$-divisible. Transport by the outer $3$-element preserves these degrees, so $X$ full-defect height-zero characters kill $V$. Work on $3.S=SU_6(2)$, then inflate. The $X$ Steinberg covering block has central defect $V$, its normalizer is $X$, and it uses the $X$ identity pair.

On the trivial $C$-line, take $H=PGU_6(2)=S.3$, $A=H.2$ and $P\in\operatorname{Syl}_2(S)$. For $H$, the Borel torus $C_3^2$ acts faithfully on the two $\mathbb F_4$ additive coordinates in the $P$ simple-root quotient. Inner conjugation by $P$ is trivial on that quotient, so $C_H(P)\leq P$. The principal $S$ block has a unique cover to $H$, and then to $A$ and each $S.2$. Thus the $\chi,\tau$ full $\geq_c$ pair carries its intermediate $S,H,A$ block relation. For nontrivial $\beta$ in $\Irr(C)$, the ordinary outer inertia is $C_3$. An outer involution may combine with $\beta$-inverting Galois action, so the $C_3$ cyclic-cover torsor retains $C_3$ mixed return. Each $C$ line has one $C$ full-defect block. Thus the $\chi,\tau$ central-preserving base pair is blockwise.
\end{proof}

\begin{lemma}\label{lem:unitary-six-two-three-local}
$p=3$.
\begin{itemize}
\item[(i)] Full- and central-defect $X$ blocks have $V,C$ mixed relations on stated $V,C$ central fibres.
\item[(ii)] Moreover, $D=C\times D_0$ is a proper defect group with $N_X(D)$ actual normalizer and marked $V,C$ local roots, central fibres and $A$ outer-layer description.
\end{itemize}
\end{lemma}
\begin{proof}
(i) At $p=3$, the table gives one full-defect $V$ block per central line. The faithful $3$- and six-projective degrees are $3$-divisible, so full-defect $X$ height-zero characters kill $C$. Pass to the maximal $3'$-cover $2^2.S$ and then inflate. On the trivial $V$-line, the normal outer $3$-layer has unique cover. The $2$ top layer involves outer involution inverting $3$-quotient, giving the unique principal $X$ cover. Moreover, the same $2$ sign normalization handles $3$ intermediate two-layers. For a nontrivial $V$-line, the ordinary and mixed $V$ outer stabilizers have order at most $2$, and the unique $V$ full-defect block uses the index-$2$ upgrade. The outer $3$-element transports the result to the $V$ lines. For defect group $C$, use the identity pair.

(ii) $p=3$ proper blocks use $\omega\in\mathbb F_4^\times$ of order $3$ and let $D_0=\langle\operatorname{diag}(\omega,\omega^{-1},I_4)\rangle$ in $SU_6(2)$. Thus $N_X(D)$ and $D$ satisfy
$N_X(D)=V\times C\times S_3\times U_4(2), 
 D=C\times D_0.$
For each central line, the degree-$3^4$ Steinberg character of $U_4(2)$ gives the root. Tensor with $\Irr(S_3)$ to obtain local degrees $3^4,3^4,2\cdot3^4$. On each $C$-line, the block with trivial $V$-character has global parent degrees $3^5\cdot7\cdot11,3^5\cdot7\cdot11,2\cdot3^5\cdot7\cdot11$. For a nontrivial $V$-character, the corresponding degrees are $2^5\cdot3^5,2^3\cdot3^5\cdot7,2^3\cdot3^5\cdot11$ on each $C$-line.

For $1+1+4$ orthogonal decomposition, write $GU_4(2)$ scalar part as $C_3$ times $SU_4(2)$. The normalizer in $GU_6(2)$ is $(C_3^3\rtimes\langle s\rangle)\times U_4(2)$, where $s$ exchanges the first $2$ scalar coordinates. The $SU_6(2)$ condition on the three scalars is $abc=1$. The central $C$ is represented by $(\omega,\omega,\omega)$ and $D_0$ by $(\omega,\omega^{-1},1)$. These independent order-$3$ elements generate the order-$3^2$ scalar kernel of $abc$. The transposition $s$ fixes the $C$ central generator and inverts $D_0$. Thus the $SU_6(2)$ scalar-and-transposition factor is
\[
 \{(a,b,c)\in C_3^3\mid abc=1\}\rtimes\langle s\rangle
   =C\times(D_0\rtimes\langle s\rangle)
   \cong C_3\times S_3.
\]
$C\times S_3$ is the local factor, and $D_0$ is the cyclic subgroup normalized below.

$r\in PGU_6(2)$ is an additional diagonal element centralizing $S_3\times U_4(2)$. Now choose the graph involution $t$ with fixed group $Sp_6(2)$. On two eigenlines, $t$ exchanges coordinates and applies the $\mathbb F_4$ field automorphism. Thus $t$ centralizes the displayed $S_3$, induces the standard outer involution on $U_4(2)$, and inverts both $r$ and $C$. The actual $S$ outer normalizer is
$S_3\times\bigl((C_{3,r}\times U_4(2))\rtimes C_2\bigr),$
with normal outer three-layer
$S_3\times C_{3,r}\times U_4(2)$.
\end{proof}

\begin{lemma}\label{lem:unitary-six-two-three-trivial-c}
For the proper $3$-blocks and $D$ in Lemma~\ref{lem:unitary-six-two-three-local}, assume the $C$ central character is trivial.
\begin{itemize}
\item[(i)] For trivial $V$ character, $\chi,\tau$ global/local extensions, covering blocks give $S_3$ outer comparison.
\item[(ii)] For each nontrivial $V$ character, the $3$-point pair has index-$2$ block upgrade and outer transports.
\end{itemize}
\end{lemma}
\begin{proof}
(i) When $V,C$ central characters are trivial, global $X$ parent degrees are $3^5\cdot7\cdot11,3^5\cdot7\cdot11,2\cdot3^5\cdot7\cdot11$. The equal-degree $X$ parents take distinct values $-3^3\cdot43$ and $3^3\cdot53$ on class $2A$. Thus $X$ outer and Galois actions fix them. $X$ upper extensions use integer-valued rows $76,79,94$ of the upper table. Locally, extend $3^4$ Steinberg character to $U_4(2).2$ with integer values, tensor with $\Irr(S_3)$, and let $r$ act trivially. Thus these $3$ actual upper extensions are $\mathbb Z$-valued. For the outer $3$ layer, the extension is a $3$-group with unique cover. The $2$ top layer has local root model $S_{3,D_0}\times(C_{3,r}\rtimes C_2)$ with one $3$ block. Then transport the same maximal $D$ Brauer pair to the unique $X$ global cover. The index-$2$ sign normalization handles intermediate $C_2$ layers, while the normal $3$-layer and $2$ top cover stay fixed. Moreover, $S_3$ coefficient labels are retained throughout.

(ii) $V$ character $\alpha$ is nontrivial and $C$ character trivial. For ordinary outer inertia $I$, its order is $2$. The global degrees $2^5\cdot3^5,2^3\cdot3^5\cdot7,2^3\cdot3^5\cdot11$ are distinct. Their $X$ upper double-cover extensions are $\mathbb Z$-valued, as projective rows $12,17,20$. Moreover, locally $C_{2,z}\times S_3\times U_4(2)$ is the double cover. Moreover, $X$ splits over $Sp_6(2)$ as $V\times C\times Sp_6(2)$. Since $Sp_6(2)$ is perfect, the outer involution fixing $Sp_6(2)$ centralizes its unique perfect lift, preventing $S_3$ central shear. The actual $X$ lifted involution has square $1$. Indeed, a faithful degree-$2^3\cdot7$ projective extension has real nonzero trace $2^3\cdot3$ on it, whereas square $z$ would force eigenvalues $\pm i$ and a purely imaginary trace. Thus $X$ actual upper local group is $C_{2,z}\times S_3\times U_4(2).2$. Tensor $U_4(2)$ rational Steinberg extension with faithful $C_{2,z}$ line and the three $S_3$ characters. Thus the $2$ index upgrade applies to the $\chi,\tau$ three-point pair. The outer $3$-element transports to other nontrivial $V$-lines.
\end{proof}
\begin{lemma}\label{lem:unitary-six-two-three-faithful-c}
For $C$, let $\beta$ be a nontrivial central character of $C$ for the proper $3$-blocks and $D$ in Lemma~\ref{lem:unitary-six-two-three-local}.
\begin{itemize}
\item[(i)] On the trivial $V$ line, the $3$ source comparison retains the actual $3$-layer and mixed return inverting $\beta$.
\item[(ii)] Moreover, on each nontrivial $V$ line, the $3$-label blockwise $\chi,\tau$ have full mixed and $S_3$ intermediate-block relations, outer transports and $\mathcal H_3$ coefficient transports.
\end{itemize}
\end{lemma}
\begin{proof}
(i) $\beta$ is a nontrivial central character of $C$, and the outer involution sends $\beta$ to $\beta^{-1}$. For the trivial $V$-line, the ordinary stabilizer is diagonal $C_3$. The global parents of degrees $3^5\cdot7\cdot11,3^5\cdot7\cdot11,2\cdot3^5\cdot7\cdot11$ have extensions to $3.S.3$ with values in $\mathbb Q(\zeta_3)$. Locally, extend $\beta$ through the $C$ third scalar coordinate. Now distinguish $\mathbb F_4$ field and coefficient roots via $\mathbb F_4^\times\xrightarrow{\widehat\beta}\langle\zeta_3\rangle$ with $\widehat\beta(\omega)=\beta(\omega I_6)$ and send $(a,b,c)$ to $\widehat\beta(c)$. This character is fixed by $s$, restricts to $\beta$ on $C$, and is trivial on $D_0$. The latter has coordinates $(\omega,\omega^{-1},1)$, while $s$ only exchanges $a,b$. Moreover, tensoring $S_3$ characters with the $U_4(2)$ Steinberg root gives $\mathbb Q(\zeta_3)$ local extensions. The ordinary $3$-layer has unique block cover.

For $\beta\ne1$, retain the actual $\mathcal H_3$ action on $\zeta_3$. If the $V$ character is trivial, the group is $X/V=\mathrm{SU}_6(2)$. Proposition~\ref{prop:unitary-odd-one-period} applies with $q=2$ and $\ell=3$ to proper and principal $3$ blocks. Its $C$ Norm-source construction preserves $C$ central characters and actual $3$ diagonal returns and coefficient action. Thus $\chi,\tau$ compare three-extension labels, including $S_3$ outer involution combined with $\mathcal H_3$ action inverting $\beta$. Inflate through the common central $3'$ kernel $V$. The same $V$ integral central component preserves $D$ block and Brauer identities.

(ii) If both $\alpha\in\Irr(V)$ and $\beta\in\Irr(C)$ are nontrivial, their $S_3$ ordinary outer stabilizer is trivial. Indeed, $\alpha$ has stabilizer of order $2$, whereas $\beta$ has stabilizer of order $3$. The global degrees on this $V,C$ line are $2^5\cdot3^5$, $2^3\cdot3^5\cdot7$ and $2^3\cdot3^5\cdot11$, which are pairwise distinct. Thus $S_3$ mixed returns fix each $X$ character when preserving its $V,C$ block and line. Conversely $X$ character preservation forces its $V,C$ central line. Locally tensor $\alpha\otimes\beta$ with the rational Steinberg root and $\Irr(S_3)$. The lifted outer $2$ involution centralizes that factor and fixes $U_4(2)$ Steinberg character. Thus $S_3$ local labels share mixed stabilizers.

Pair $X$ labels blockwise with common $V,C$ central characters. In the actual $S_3$ action image, ordinary inertia is $1$. Thus $\chi,\tau$ are base representations with $1$ ordinary factors. $\chi,\tau$ mixed comparison functions are normalized to $1$ on the base group, hence equal $1$ on both sides. Hence the $G$ ordinary outer layer is absent. No $G$ inverse-factor coefficient needs matching. The $D$ implementing centralizer uses one scalar on $\chi,\tau$ by Proposition~\ref{prop:inner-central-butterfly}. The base $D$ blocks are Brauer correspondents, giving $\chi,\tau$ the full block relation. The outer $3$-element and $\mathcal H_3$ coefficient action transport the pair to $V$ nontrivial lines and both $C$ lines.
\end{proof}
\begin{lemma}\label{lem:unitary-six-two-prime-five}
For $p\in\{5,7,11\}$, retain actual blockwise $\chi,\tau$ cyclic-defect pair with $V,C$ central-character fibres.
\begin{itemize}
\item[(i)] Nontrivial $V,C$ central fibres have the stated index-$2$ or $C_3$ cyclic-cover reductions, retaining $V,C$ mixed returns.
\item[(ii)] Moreover, the $p=5$ trivial $V,C$ central line has $3$ blocks with $S_3$-layer comparison for $p$ and all intermediate coefficients.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $p=5,7,11$, every Sylow subgroup of $X$ has order $p$ and is disjoint from $V\times C$. Hence positive-defect $X$ blocks have full cyclic defect. Retain $\chi,\tau$ normalizer pair from \cite[Proposition 2.9]{GMdraft} on each $D$ Brauer correspondent, with $(\alpha,\beta)\in\operatorname{Irr}(V)\times\operatorname{Irr}(C)$ central character. If $\alpha\ne1$, the ordinary $S_3$ outer stabilizer has order at most $2$, so index-$2$ upgrade applies. If also $\beta\ne1$, outer $S_3$ involutions and Galois actions can invert $\beta$. Their mixed $\beta$ return remains in the comparison. If $\alpha=1$ and $\beta\ne1$, the ordinary $S_3$ outer stabilizer has order at most $3$. The cyclic-cover $C_3$ torsor handles stabilizer and subgroups with $\beta$ mixed return. This $V,C$ reduction requires no $V,C$ central-line block uniqueness.

(ii) Moreover, when $V,C$ central characters are trivial, outer $S_3$ can act. At $p=5$, let $P=C_5$, $F_{20}=C_5\rtimes C_4$, $M=N_S(P)=S_{3,0}\times F_{20}$ and $C_S(P)=S_{3,0}\times P$. The actual centralizer in $A=\operatorname{Aut}(S)$ has order $2^2\cdot3^2\cdot5$ and maps onto $A/S\cong S_3$. Since $\operatorname{Hom}(S_3,C_5)=1$, the group $S_{3,0}$ is the unique Hall $5'$-complement of $C_S(P)$ and is characteristic there. Its $S_{3,0}$ automorphisms are inner. Thus remove $S_{3,0}$ inner action to get $C_A(P)=S_{3,0}\times C_0$, with $C_0/P\cong S_3$. The subgroup $P$ is central in $C_0$. By Schur--Zassenhaus, the unique $S_{3,1}$ complement exists. Removing $S_3$ inner actions on both factors of $N_A(P)$ leaves $F_{20}$, and hence $K=N_A(P)=M\times S_{3,1}$.

The $S$ three $5$-blocks are indexed by $\operatorname{Irr}(S_{3,0})$, with five points each. All $3\cdot5$ global parents have $\mathbb Z$-valued actual upper extensions. The $X$ equal-degree parents of degree $3^5\cdot7\cdot11$ are distinguished by their values on $2A$. One set of $X$ upper-table rows is $1,4,7,10,22,30,45,48,57,67,73,76,79,91,94$. Locally the four linear $F_{20}$ characters have values in $\mathbb Q(i)$ and the degree-$4$ character is $\mathbb Z$-valued. Now tensor with the corresponding $S_{3,0}$ root and let $S_{3,1}$ act trivially. This gives $\mathcal H_5$-fixed actual upper extensions.

For $H=S.3$, each base block has $3$ covers labelled by $\operatorname{Lin}(C_3)$. At the top $S_3$ layer, $S_3$ labels are $1$, sign and standard. Moreover, $C_3$ nontrivial labels induce to the standard $S_3$ label. The $S_3$ fixed label has $2$ sign-related covers. For $P$, Harris--Kn\"orr correspondence matches $H$ labels, and index-$2$ sign normalization matches the $H$ fixed layer. Restriction and induction match $S_3$ top labels and $1,1,2$ coefficients. Moreover, the group $\mathcal H_5$ can invert $C_3$ third roots on both sides. The $S_3$ full coefficient characters are integer-valued.
\end{proof}
\begin{lemma}\label{lem:unitary-six-two-primes-seven-eleven}
$V,C$ central characters are trivial. For $p$, cyclic-defect pairs come from Lemma~\ref{lem:unitary-six-two-prime-five}.
\begin{itemize}
\item[(i)] $p=7$ actual normalizer and $S_3$ cover labels give intermediate-block comparisons.
\item[(ii)] $p=11$ has, moreover, actual upper normalizer $K$. Its $C_5$ square/nonsquare period labels give $S_3$ comparisons, with all $S_3$ outer--Galois returns and $S_3$ intermediate coefficients.
\end{itemize}
\end{lemma}
\begin{proof}
(i) $p=7$. The actual local groups are $M=N_S(P)=C_7\rtimes C_6$ and $K=N_A(P)=M\times S_3$. Moreover, $C_S(P)=P$ and $|C_A(P)|=2\cdot3\cdot7$. Thus the unique Hall $7'$ complement gives the direct product. The $S$ unique block has degrees
$1,2\cdot11,2^3\cdot5\cdot11,2^6\cdot5\cdot11,
 2^{10}\cdot11,2^{15},3^6\cdot5\cdot11,$
and all seven $S$ parents have integer-valued extensions to $A$. Moreover, the upper rows $1,4,16,39,67,91,97$ give these extensions in $S$ degree order. The $C_7\rtimes C_6$ six linear characters have values in $\mathbb Q(\zeta_6)$ and its degree-$6$ character is $\mathbb Z$-valued. All are fixed by $\mathcal H_7$. Match the seven $S$ parent points and extensions. Thus the $C_3$-cover torsor and $S_3$ coefficient labels as at $p=5$ supply the intermediate block conditions.

(ii) At $p=11$, the lower normalizer is $M=C_{11}\rtimes C_5$. For $H=S.3$, one has $C_H(P)=P\times C_3$ and $C_A(P)=C_H(P)$. An outer $2$ involution exchanges the two $11$ classes. The actual $K$ upper normalizer is $K=P\rtimes(C_5\times S_3)$, where $C_5$ acts on $P$ by quadratic residues and $S_3$ acts via sign inversion, using the $P$ complement and cyclic $\operatorname{Aut}(P)$.

The $S$ block has $5$ outer-fixed parents of degrees $1,2^2\cdot3^2\cdot7,2^4\cdot5\cdot7,2^7\cdot3^2\cdot7,2^{15}$ and an outer-exchanged $S_3$ pair of degree $3^6\cdot5\cdot7$. Moreover, locally the five fixed $C_5$ labels are linear. The other $2$ are degree-$5$ characters induced from nontrivial characters of $P$. Moreover, the outer $2$ involution exchanges them. The fixed $X$ parents have actual $\mathcal H_{11}$-fixed upper extensions. The needed nonintegral $X$ extension values lie in $\mathbb Q(\sqrt{-2})$, fixed because $11\equiv3\pmod8$. The fixed $C_5$ local extensions have values in $\mathbb Q(\zeta_5)$, fixed because $11\equiv1\pmod5$.

The moving $X$ global pair involves quadratic periods of $\zeta_{11}$, and the local $P$ pair is induced from nontrivial $P$ characters. The $\mathcal H_{11}$ defining condition does not force $\zeta_{11}$ fixed. For $C_5$, labels are square/nonsquare orbits of $P$ nontrivial characters, of which there are $2\cdot5$. Now choose a generator $x$ of $P$, put $\theta(x)=\zeta_{11}$ and write $Q=(\mathbb F_{11}^\times)^2$. The restrictions to $P$ of the two induced characters are
$\left.\operatorname{Ind}_{P}^{P\rtimes C_5}\theta\right|_P
    =\sum_{a\in Q}\theta^a, 
 \left.\operatorname{Ind}_{P}^{P\rtimes C_5}\theta^b\right|_P
    =\sum_{a\in Q}\theta^{ba},$
where $b$ is any nonsquare, changing $b$ within its coset only permutes the $Q$ summands. If $\sigma(\zeta_{11})=\zeta_{11}^{r}$, then $\sigma$ exchanges the $Q$ period labels precisely when $r$ is a quadratic nonresidue modulo $11$. The $2$ outer involution exchanges them, acting on $P$ by inversion with $-1$ nonsquare modulo $11$.

Use the blockwise $\chi,\tau$ normalizer pair with its actual $S_3$ label action and $\mathcal H_{11}$ outer--Galois returns. The $\chi,\tau$ moving pair has ordinary inertia $H$, and the cyclic-cover $C_3$ torsor matches its three $H$ covers. For a fixed parent, $D$ Brauer correspondence matches the $H$ unique outer-fixed cover. Moreover, the $C_3$ other two labels induce to $S_3$ standard coefficient at top. No $H$ further sign-related pair occurs on $H$ fixed cover. Indeed, the $H$ cover contains $2$ outer-exchanged degree-$3^6\cdot5\cdot7$ parents $\chi,\chi'$. The $S_3$ sign-torsor criterion would force both $\chi,\chi'$ individually outer-fixed. The $S.2$ intermediate case is identical. Thus $C_3$ torsor, period comparison and $S_3$ actual outer action give $\chi,\tau$ block conditions for all intermediate coefficients. $D$ zero-defect blocks use identity.
\end{proof}

\begin{proof}
For $X$, prove Proposition~\ref{prop:unitary-six-two-cover}. Lemma~\ref{lem:unitary-six-two-outer-data} fixes $X$ universal cover and actual $S_3$ outer action. Moreover, Lemma~\ref{lem:unitary-six-two-prime-two} treats $p=2$. Lemmas~\ref{lem:unitary-six-two-three-local}, \ref{lem:unitary-six-two-three-trivial-c} and~\ref{lem:unitary-six-two-three-faithful-c} treat $p=3$ full/proper-defect cases. For $p=5,7,11$, these cases follow from Lemmas~\ref{lem:unitary-six-two-prime-five} and~\ref{lem:unitary-six-two-primes-seven-eleven}.

$|PSU_6(2)|$ has no other prime divisors. For $Z(X)$, these central-character components include all $Z(X)$ central quotients. At $p=2$, use also Lemma~\ref{lem:a-two-exceptional-covers}.
\end{proof}
\begin{proposition}\label{prop:unitary-four-three-cover}
$X$ is the universal cover of $PSU_4(3)$. For every $p$, inductive Alperin--McKay--Navarro holds.
\end{proposition}

For $X$ lemmas, let $S=\operatorname{PSU}_4(3)$ and let $X$ be its universal cover, with $Z(X)\cong C_4\times C_3^2$ and $\operatorname{Out}(S)\cong D_8$. Retain actual action on each $Z(X)$ central-character fibre.

\begin{lemma}\label{lem:unitary-four-three-primes-two-three}
\begin{itemize}
\item[(i)] For $D_8$, the action on $Z(X)$ characters is as stated.
\item[(ii)] Moreover, $p=2$ full-defect and central-defect $X$ blocks admit $\chi,\tau$ mixed and intermediate-block comparison.
\item[(iii)] $p=3$. The defining-characteristic $\chi,\tau$ comparison has $Z(X)$ intermediate-block relations on each fibre.
\end{itemize}
\end{lemma}
\begin{proof}
(i) $S=\operatorname{PSU}_4(3)$ has universal cover $X$. Then $Z(X)\cong C_4\times C_3^2$ and $\operatorname{Out}(S)\cong D_8$. Passing to a $Z(X)$ character kernel gives cyclic central quotients $S$, $2.S$, $4.S$, $3_i.S$, $6_i.S$ and $12_i.S$, and their outer $D_8$ conjugates. The $X$ block data on $Z(X)$ lines come from \cite{ModularAtlas}.

Moreover, $Z(X)$ outer action is specified in \cite[Proposition 5.18]{Feitdraft}. The $D_8$ cyclic diagonal subgroup of order $4$ centralizes the $C_4$ factor, while the other $D_8$ elements invert it. Moreover, the $D_8$ central involution acts as $-I$ on $C_3^2$. The four subgroups of order $3$ form two outer $D_8$ orbits, each of length $2$. A central character of order $2^2\cdot3$ has $D_8$ trivial ordinary stabilizer, whereas order $3$ or $2\cdot3$ has stabilizer of order $2$. These are stabilizers of the $Z(X)$ characters themselves. An outer element changing $Z(X)$ character may have mixed $D_8$ stabilizer with compensating $\mathcal H_p$ action.

(ii) Moreover, for $p=2$, the first $4.S$ block has full defect. The $4.S$ other three blocks have defect $C_4$. On $12_1.S$, two further full-defect $3$ central lines occur, with $2$ blocks of central $2$ defect. Moreover, on $12_2.S$, two additional full-defect central $3$ lines occur. For $p=3$, each $3_i.S$ has a full-defect block. Its $C_3$ central-defect block occurs. Moreover, for $6_i.S$, its faithful $2$-line block and faithful $12_i.S$ $4$-line blocks have full defect. Thus $p=2,3$ cases have no $D$ proper noncentral defects. For a central $p'$ character, the $X$ full-defect block is unique. A $X$ central-defect block has normalizer $X$ and uses identity. Degrees on $C_4$ nontrivial lines are even. On $C_3^2$, nontrivial-line degrees are divisible by $3$. Thus $X$ full-defect height-zero characters at $p=2$ and $p=3$ have $C_4$ and $C_3^2$, respectively, in their kernels.

For $p=2$, pass to $3^2.S$ and use the central-character-preserving $\chi,\tau$ full $\geq_c$ pair from \cite[Proposition 3.49]{GMdraft}. Uniqueness on each central $C_3$ line makes this pair blockwise. The $D_8$ ordinary outer stabilizers and $D_8$ intermediate quotients are $2$-groups. Thus a stable $2$-block has unique cover in each $D_8$ intermediate extension. The $D$ Sylow normalizer and Brauer correspondence retain $D_8$ block relations at intermediate layers for $\chi,\tau$ and projective coefficients. An element of $\mathcal H_2$ may invert a central $C_3$ character and return it via $D_8$ outer action. Thus these $\mathcal H_2$ mixed returns remain in $\chi,\tau$ comparison. For $X$, central-kernel transport applies to $X$ and its relevant central quotients.

(iii) For $p=3$, put $X_0=\operatorname{SU}_4(3)=4.S$ and let $P$ be upper-triangular Sylow for $X_0$ antidiagonal Hermitian form. Now set $Y=\operatorname{GU}_4(3)\rtimes\langle F_3\rangle$ and let $Z=\mu_4$ be its scalar subgroup. The $Y$ induced outer action on $X_0$ has image $D_8$, and the $Y$ action kernel on $X_0$ is $Z$. A $\operatorname{GU}_4(3)$ Borel diagonal element is $d(a,b)=\operatorname{diag}(a,b,b^{-3},a^{-3})$, with $a,b\in\mathbb F_9^\times$. The $P$ simple-root action is $x\mapsto(a/b)x$ for $x\in\mathbb F_9$ and by $y\mapsto b^4y$ for $y^3=-y$. Thus a diagonal element centralizing $P$ has $a=b$ and $b^4=1$, and is scalar. The $P$ unipotent contribution is $Z(P)$. For an element involving $F_3$, the first coordinate acts as $x\mapsto cx^3$. This cannot be the identity on $\mathbb F_9$. Indeed, the choice $x=1$ forces $c=1$, after which any $x\notin\mathbb F_3$ gives a contradiction. Inner action by $P$ is trivial on the $P$ simple-root quotient, so $P$ cannot change this conclusion. Hence $C_Y(P)=Z\times Z(P)$, and the same equality holds for $C_J(P)$ whenever $X_0\leq J\leq Y$.

For fixed central character $\alpha$, the $C_J(P)$ centralizer has one root block. As $J/X_0$ is a $3'$-group, a block covering a $X_0$ full-defect block has $P$ defect. The unique $C_J(P)=Z\times Z(P)$ root block on the $\alpha$ line determines the $P$ unique maximal Brauer pair. Hence $J$ correspondence gives unique $J$ full-defect cover on the $\alpha$ line. This applies to every $J$ intermediate subgroup in the $J$ actual ordinary stabilizer. Use $\chi,\tau$ defining-characteristic full $\geq_c$ pair on these actual groups, retaining $\chi,\tau$ and coefficients at $J$ intermediate layers. Moreover, possible $\mathcal H_3$ inversion of $\alpha$ and $D_8$ simultaneous outer return remain in $\chi,\tau$ mixed comparison. Thus inflation through the $3$ central kernel returns to $X$ and quotients.
\end{proof}
\begin{lemma}\label{lem:unitary-four-three-primes-five-seven}
For $p\in\{5,7\}$ in the same setup, use $X$ positive-defect blocks and central characters $(\alpha,\beta)\in\Irr(C_4)\times\Irr(C_3^2)$.
\begin{itemize}
\item[(i)] Nontrivial $C_3^2$ fibres and faithful $C_4$ fibres use $D_8$ cyclic-defect and outer-stabilizer $\chi,\tau$ comparisons.
\item[(ii)] For $p=7$, actual normalizers and outer models give $\chi,\tau$ same-pair $Z(X)$ block relations on remaining fibres.
\end{itemize}
\end{lemma}
\begin{proof}
(i) At $p=5$ or $7$, write $(\alpha,\beta)$ with $\alpha\in\operatorname{Irr}(C_4)$ and $\beta\in\operatorname{Irr}(C_3^2)$. The Sylow subgroup has order $p$, so positive-defect $X$ blocks have full defect. The central $D_8$ involution $2_1$ acts by $-I$ on $C_3^2$ and lies in every outer $D_8$ subgroup of order at least $4$. Thus, if $\beta\ne1$, the ordinary $D_8$ central stabilizer has order at most $2$. Use the specified cyclic-defect $\chi,\tau$ pair on each $X$ block with index-$2$ comparison on its actual stabilizer $I$. Then transfer $\chi,\tau$ through central quotients and $D_8$ outer conjugates. The nontrivial $C_3$ line retains outer--Galois return. No $Z(X)$ full-centre inversion is required.

For $\beta=1$, let $\alpha$ be faithful on $C_4$. The ordinary outer stabilizer is diagonal $C_4$, realized by $H=\operatorname{GU}_4(3)$ over $X_0=\operatorname{SU}_4(3)$. At $p=5$, the full-defect parents have degrees $2^5\cdot7$ four times and $2^7\cdot7$ once. The $2^7\cdot7$ projective row for $U_4(3).4$ restricts to the sum of four $2^5\cdot7$ parents. Moreover, at diagonal index $2$, two $2^6\cdot7$ rows each combine a pair. Then $C_4$ diagonal generator cyclically permutes $X_0$ parents. The intermediate $2$-layer and top $C_4$ layer have one cover each. Indeed, $C_4$ generator exchanges the two $2^6\cdot7$ parents. The original cyclic-defect $\chi,\tau$ pair retains block conditions throughout the $C_4$ tower without a $2^7\cdot7$ separate fixed-value assumption.

(ii) At $p=7$, the $3+1$ decomposition of the $X_0$ unitary space gives
\[
 C_{X_0}(P)\cong C_{4\cdot7}, 
 C_H(P)\cong C_{4\cdot7}\times C_4, 
 N_{X_0}(P)\cong(C_7\rtimes C_3)\times C_4, 
 N_H(P)\cong(C_7\rtimes C_3)\times C_4^2.
\]
The $3$-element normalizing $P$ acts by a $\mathbb F_7$ quadratic residue and centralizes $2$ parts. The centre $Z(X_0)$ is primitive diagonal in $C_4^2$, with quotient $C_4$. For the chosen $\alpha$, the four local $C_4^2$ covering blocks use $C_4^2$ linear extensions. The intermediate $C_2$ layer has two restricted labels. The $X_0$ five global parents have degrees $2^2\cdot5,2^3\cdot3\cdot5,2^2\cdot3^3\cdot5,2^7\cdot5,2^7\cdot5$ and extend to $H$. By Brauer correspondence on the common $P$, match four global covers with $C_4^2$ local labels. Each $X_0$ parent has regular $\operatorname{Lin}(C_4)$-torsor, with one extension in each $H$ cover. Thus matching covers matches $C_4$ twisting labels and $\mathcal H_7$ mixed outer--Galois returns. Restriction gives $C_2$ intermediate-layer relation and retains $\mathcal H_7$ possible fourth-root inversion.

For $p=7$ remaining central lines, take $X_0=\operatorname{SU}_4(3)/W$, where $W=\mu_4$ gives $S$ and $W=\mu_2$ gives $2.S$. Put $H=\operatorname{GU}_4(3)/W$, $Y=H\rtimes\langle F_3\rangle$ and $R=(C_4\times C_4)/W_{\rm diag}$. For $X_0$, the unitary-space decomposition gives
\[
 N_{X_0}(P)=(C_7\rtimes C_3)\times Z(X_0), 
 N_H(P)=(C_7\rtimes C_3)\times R,  R/Z(X_0)\cong C_4.
\]
Combine $F_3$ field lift with a $3$ torus-normalizer element to obtain $f$ that inverts $P$ and $R$ and centralizes the $C_3$ complement. Its $R$ torus-coordinate actions are $3^3$ and $3$ powers, respectively. Hence $N_Y(P)=((C_7\rtimes C_3)\times R)\rtimes\langle f\rangle$. On the simple $R$ line, characters of $R$ are labelled by $(m,n)\in(\mathbb Z/4\mathbb Z)^2$ with $m+n=0$. On the faithful central line of $2.S$, the condition is $m+n=2$. Each line has four roots, and $f$ sends $(m,n)$ to $(-m,-n)$. Thus roots are fixed precisely when $m,n$ are both even. Each $Z(X_0)$ condition has $2$ fixed roots. Inversion pairs the other $2$. Thus four $H$ cover labels give three $Y$ cover orbits.

The $X_0$ character tables in \cite{CTblLibJ4} give $S$ parent degrees and outer actions. The $S$ five full-defect parents have degrees $1,2\cdot3^2\cdot5,3^6,2^7\cdot5,2^7\cdot5$, and the faithful $2.S$ line has degrees $2^2\cdot5,2^3\cdot3\cdot5,2^2\cdot3^3\cdot5,2^7\cdot5,2^7\cdot5$. Moreover, the first $3$ parents are $D_8$-fixed in each case. The $2$ degree-$2^7\cdot5$ parents have ordinary inertia $H$. Each extends to $H$, whereas $D_8$ reflection extensions combine them to degree $2^8\cdot5$. Each $H$ cover contains extensions of both $X_0$ moving parents. On an $f$-fixed $H$ cover, they remain exchanged, yielding unique $Y$ cover. Thus the two nonfixed $H$ covers induce to the third $Y$ cover. Reflection $D_8$ layers have one cover. Moreover, each $V_4$ layer has $2$ covers, each with unique $Y$ cover above. Thus the $H$ labels arise by restriction and $H$ orbit formation from the same $H$ four labels.

For $D_8$ three fixed parents, retain the $\chi,\tau$ cyclic-defect full $\geq_c$ pair. The local $P$ parent is one of $\Irr(C_7\rtimes C_3)$ linear characters. Use its $C_4$ central line. For an $f$-fixed root and sign, obtain an $N_Y(P)$ extension. For $Y$, the global parent extends. Restrict to $H$ and match covers through the common $P$ Brauer pair. The necessary local twist $\lambda\in\operatorname{Lin}(C_4)$ is fixed under inversion by $f$, so $\lambda=\lambda^f=\lambda^{-1}$ and $\lambda^2=1$. It extends linearly to $D_8$. This $\lambda$ aligns $C_4$ cover labels throughout the tower, retaining $\chi,\tau$ mixed comparison. Moreover, the degree-$2^7\cdot5$ moving pair uses the same $C_4$ torsor at inertia group $H$. Its comparison retains actual $\mathcal H_7$ action on $\zeta_7$ and period labels.
\end{proof}
\begin{lemma}\label{lem:unitary-four-three-five-remaining}
For $p=5$, the indicated $\chi,\tau$ ordinary cyclic-defect pair admits $Z(X)$ full mixed comparison on remaining fibres. $D_8$ intermediate-block relations include actual $D_8$ and $C_2^2$ inertia layers.
\end{lemma}
\begin{proof}
For remaining $p=5$ central lines, use the ordinary blockwise $\chi,\tau$ inductive Alperin--McKay pair from \cite{KoshitaniSpathCyclicDefect}. Its $\mathcal H_5$ action is compared, retaining intermediate $D_8$ block equalities. For $S$, put $A=\operatorname{Aut}(S)$, $P=C_5$ and $M=N_S(P)=C_5\rtimes C_4$. The $M$ action on $P$ is all of $\operatorname{Aut}(P)$, so every $D_8$ outer automorphism has a representative centralizing $P$. The image is $D_8$ with kernel $P$. Its Hall $5'$ complement is a normal copy of $D_8$. Consequently $N_A(P)=M\times D_8$. The five global parents have degrees $1,3\cdot7,3^3\cdot7,3^6,2^7\cdot7$ and possess integer-valued extensions to $A$. Their other $A$ extensions differ by $D_8$ rational linear characters. The five local $M$ parents are four $M$ linear characters and one degree-$4$ character, extended trivially across $D_8$. These extensions have values in $\mathbb Q(i)$ and are fixed by $\mathcal H_5$. The ordinary $\chi,\tau$ comparison has trivial $\mathcal H_5$ pure Galois action on $X$ actual extensions. The $\chi,\tau$ parents are also $\mathcal H_5$-fixed. Thus $\mathcal H_5$ mixed stabilizer retains $\chi,\tau$ ordinary and block equalities.

For $X_0=2.S$, the faithful $X_0$ full-defect parents have degrees $2^3\cdot7,2^3\cdot7,2^3\cdot3^2\cdot7,2^3\cdot3^2\cdot7,2^7\cdot7$ and are $\mathbb Z$-valued. The first $4$ have ordinary inertia $V\cong C_2^2$, and the degree-$2^7\cdot7$ parent has inertia $D_8$. The given $\chi,\tau$ pair has two $2$-point local orbits and one $P$ fixed point. Moreover, the quotient $N_{X_0}(P)/P$ is an abelian central $C_2$-extension of $C_4$. Moreover, the local $N_{X_0}(P)$ normalizer has $4$ faithful linear parents and one faithful $4$-degree parent. For a moving $P$ parent and involution in inertia, the $P$ centralizer is $P\times R_i$, with $|R_i|=4$ and the central involution in $R_i$. Faithfulness forces the commutator with $N_{X_0}(P)$ to be trivial. Thus local $\chi,\tau$ extensions use fourth roots and are $\mathcal H_5$-fixed. The $V$ global extensions in two $2$ generating-involution directions are fixed. One $V$ direction uses $i$ fourth roots, the other has $\mathbb Z$ values. The remaining $V$ direction follows by diagonal transport.

For $V$, use $\chi,\tau$ ordinary projective models on $V$ moving pairs. Their common $V$ factor can be normalized into $\{\pm1\}$, with square factor $1$ on two chosen generators $v_1,v_2$. This simultaneous $V$ normalization preserves ordinary block equalities. Moreover, $\chi,\tau$ Galois comparison functions are linear characters $\mu_\sigma,\nu_\sigma$ of $V$. For either $\langle v_i\rangle$, normalized models extend genuinely. Their $v_i$ fixed values give $\mu_\sigma(v_i)=\nu_\sigma(v_i)=1$ for $i=1,2$. Since $v_1,v_2$ generate $V$, both $V$ comparison functions are trivial. Retain $V$ common factor, extending the conclusion to $V$ higher-dimensional projective coefficients. For $D_8$ unique fixed parent of degree $2^7\cdot7$, compare ordinary models with the full $\geq_c$ models at the same $P$ local point. Align $D_8$ factors by scalar cochains. The relative $D_8$ linear character $\delta$ has values in $\{\pm1\}$ and is fixed by ordinary and $\mathcal H_5$ actions. Twisting the $\tau$ local model by $\delta$ retains $\chi,\tau$ mixed comparison and $D_8$ ordinary intermediate-block equalities. Transport $\chi,\tau$ through central quotients and actual $D_8$ outer action.
\end{proof}

\begin{proof}
For $X$, prove Proposition~\ref{prop:unitary-four-three-cover}. Lemma~\ref{lem:unitary-four-three-primes-two-three} treats $p=2,3$. Moreover, Lemma~\ref{lem:unitary-four-three-primes-five-seven} treats indicated $p=5,7$ central fibres and the remaining $p=7$ cases. For $p=5$, Lemma~\ref{lem:unitary-four-three-five-remaining} treats remaining cases.

Thus these $Z(X)$ central-character cases exhaust $X$ positive noncentral-defect blocks. The index-$2$ comparisons use Proposition~\ref{prop:index-two-block-upgrade}. For $X$, actual realization changes use Proposition~\ref{prop:inner-central-butterfly}. $X$ central-defect blocks use identity. For $Z(X)$, identical components give all required quotients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family-unitary}]
Write $S=\mathrm{PSU}_n(q)$, first with its natural cover $\mathrm{SU}_n(q)$. For $n\geq3$, Proposition~\ref{prop:unitary-defining} treats the defining characteristic for $S$. For an odd nondefining prime $p$, the cases $p\mid q+1$ and $p\nmid q+1$ are treated respectively for $S$ by Propositions~\ref{prop:unitary-odd-one-period} and~\ref{prop:unitary-odd-higher-period}. For $S$, sources cover every period and weight $w$. Moreover, Lemma~\ref{lem:unitary-critical-quadratic} supplies the critical $S$ comparison in even periods. For $p=2$, Theorem~\ref{thm:family-linear-unitary-two} applies.

In rank one, $\mathrm{PSU}_2(q)\cong\mathrm{PSL}_2(q)$, so Theorem~\ref{thm:family-linear} applies to $S$. The actual unitary action image of $S$ retains the field period for $S$. Its inner returns also persist for $S$, as described in Section~\ref{sec:a-two-rankone}. For $n>2$, Propositions~\ref{prop:unitary-four-two-cover}, \ref{prop:unitary-six-two-cover} and~\ref{prop:unitary-four-three-cover} treat exceptional multipliers of $S$. For each central character $\nu$, the arguments retain its line for $S$. Every common central quotient for $S$ is included. Furthermore, all pairs for $S$ retain ordinary factors. For coefficient space $V$, the mixed comparisons hold. For $V$, intermediate-block identities hold. For defect $0$ or central defect for $S$, use the identity. Thus $S$ satisfies the inductive condition for every $p$.
\end{proof}

\chapter{Linear and unitary groups at $2$}

\begin{theorem}\label{thm:family-linear-unitary-two}
Every finite simple linear or unitary group satisfies
the inductive Alperin--McKay--Navarro condition at the prime $2$.
\end{theorem}
\section{Blocks in defining characteristic}\label{sec:a-two-defining}
\begin{proposition}\label{prop:a-two-defining-central-fibers}
Let $q=2^F$ and let $G=\mathrm{SL}_n(q)$ or $\mathrm{SU}_n(q)$ be a simple-cover case with $n\geq3$. For standard Sylow subgroup $P$ and $B=N_G(P)$, positive-defect blocks of $G,B$ share central-character labels $\nu$. Every odd-order trace-test actor $x$ centralizing $P$ acts trivially on $G$, as in \eqref{eq:A2-defining-odd-centralizer}. Hence the pair on $G,B$ gives all intermediate-block relations on $\nu$-fibers and their common central quotients $G/W,B/W$ for common central kernels $W$.
\end{proposition}
\begin{proof}
Let $q=2^F$ and $G=\mathrm{SL}_n(q)$ or $\mathrm{SU}_n(q)$ in the usual cover range for $n\geq3$. Take a standard Sylow $2$-subgroup $P$ and put $B=N_G(P)$. The order of $Z(G)$ divides $q-1$ or $q+1$ and is therefore odd. For $G$, the classification in \cite[Proposition 8.1]{MalleNavarroHeightZero} gives Steinberg block $B_{\mathrm{St}}$ of defect $0$. Full-defect blocks have labels $\operatorname{Irr}(Z(G))$. Central and defect-zero cases of $G$ use the identity. For noncentral radical $Q$ outside block defects of $G$, Brauer's first main theorem gives $\mathcal X_Q=\varnothing$, for the relevant character sets $\mathcal X_Q$.

Now the local group $B$ has normal Sylow subgroup $P$ and $C_B(P)=Z(P)Z(G)$. Full-defect blocks share centre labels $\nu$ with $G$. By \cite[Theorem 1.3, Assumption 5.4 and Theorem 5.7]{RuhstorferDefining}, the construction for $G$ uses associated representations from GM model $\mathcal P$. It gives centre-preserving correspondence for $G,B$ of odd degree and full $\mathcal H_2$ central relation. The assumption allows $A,{}^2A$ families. For a full-defect block $b$, $\operatorname{Irr}_0(b)=\operatorname{Irr}_{2'}(b)$. The trace argument uses pair $\mathcal P$.

For linear $G$, simple-root coordinates of $P$ carry diagonal scalar action $\delta$ and field-power action $\phi$. Graph reversal is $\gamma$. For $n\geq3$, reversal persists despite sign collapse in $\mathbb F_q$. Thus a pointwise centralizer of $P$ has no graph component. If $t\mapsto t^{2^k}$ is scalar on all $\mathbb F_q$, then $t=1$ makes the scalar $1$, and varying $t$ gives $F\mid k$. The remaining inner-diagonal centralizer of $P$ is represented in $C_{\mathrm{GL}_n(q)}(P)=\{aI+bE_{1n}\mid a\in\mathbb F_q^\times,\ b\in\mathbb F_q\}$. Its projective image $T$ is a two-group. Thus odd $x$ in the ambient group centralizing $P$ acts trivially on $G$.

For $G=\mathrm{SU}_n(q)$, use the antidiagonal Hermitian model of $G$. Nonadjacent reflected roots occur as $tE_{i,i+1}+t^qE_{n-i,n-i+1}$, and two $\mathbb F_q$-independent parameters $t\in\mathbb F_{q^2}$ separate their matrix spans. For even $n$, its middle root has nonzero $\mathbb F_q$ trace-zero space. For odd $n$, the middle rank-two expression is $I+tE_m+t^qE_{m+1}+uE_{m,m+2}$ with $u+u^q=t^{q+1}$. First remove the quadratic root using $t=0$ and $u\in\mathbb F_q$. Then separate adjacent roots with independent $t$. Hence the span of $P-1$ contains all simple-root matrices of $G$ without division by $2$. The linear centralizer of $P$ has scalar-plus-corner form, and $T'$ is its projective image. Thus $T'$ is a two-group. Relative root $U$ includes an entire $\mathbb F_{q^2}$ coordinate. Thus field power $k$ acting as a scalar requires $2F\mid k$. Now the actual graph is the $F$th field power. Thus for $x$ in either form, \refstepcounter{equation}\label{eq:A2-defining-odd-centralizer}$x\in C_A(P),\ |x|\text{ odd}\Longrightarrow x\in C_A(G)$ in the chosen ordinary environment.

For $x$, the common centralizer scalar gives $P_\chi(x)=cI$ and $P_\psi(x)=cI$. Their height-zero normalized traces are $|G|_{2'}c$ and $|B|_{2'}c$, which agree in residue characteristic $2$ because both are odd. Factor $c$ and full mixed comparison for $\mathcal P$ give ordinary blocks $b$ and coefficients by \cite[Theorem 4.4]{NavarroSpath}. Let $W\le Z(G)$ be a common odd kernel. Then $N_{G/W}(PW/W)=N_G(P)W/W$, since $P$ is the unique Sylow $2$-subgroup of $PW$. Every odd quotient test $xW$ has an odd normalizer lift $x$. Thus a commutator with $P$ in both $P$ and $W$ is trivial. Equation \eqref{eq:A2-defining-odd-centralizer} applies to $x$ upstairs and in the quotient $G/W$, with the same scalar $c$ and common group-order divisor $d$. Thus the defining chain applies to $G$ and its quotients by $W$.
\end{proof}

\section{The case of regular Sylow subgroups}\label{sec:a-two-regular}

\begin{proposition}\label{prop:a-two-regular-source-traces}
Let $q=p^F$ be odd, write $F=2^T m$ with $m$ odd, and put $q_*=p^{2^T}$. Then the following hold for $q_*$.
\begin{itemize}
\item[(i)] For regular linear or unitary group $G$, a Sylow $2$-model $D$ over $q_*$ remains Sylow over $q$.
\item[(ii)] The actual normalizer of $D$ in \eqref{eq:A2-regular-actual-normalizer}, Gray sign labels $\eta$ in \eqref{eq:A2-Gray-sign-numbering} and common source operators for $D$ give regular mixed pair $\mathcal P$.
\item[(iii)] For $\mathcal P$, odd-field norm traces for $D$ give parent block relations on $\mathcal F$, all regular fibers, including parents $b$ of height $1$.
\end{itemize}
\end{proposition}

For the following lemmas, retain $q,p,F,T,m,q_*$ as above, let $X=\mathrm{GL}_n^\varepsilon(q)$ with $\varepsilon=1$ in the linear and $\varepsilon=-1$ in the unitary form, and put $Q=\varepsilon q$. Use the actual regular Sylow subgroup $D$ with field and graph returns.

\begin{lemma}\label{lem:a-two-regular-subfield-normalizer}
For $X$ the following hold.
\begin{itemize}
\item[(i)] The indicated Sylow $2$-model $D$ over $q_*$ remains Sylow over $q$ and $E$, the odd-field subgroup, fixes $D$.
\item[(ii)] Moreover the actual characteristic base $A$ and its normalizer $N_X(D)$ have packet forms on $T_1,T_2$ in dimensions $1,2$, including \eqref{eq:A2-regular-actual-normalizer}.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Now let $q=p^F$ be odd, write $F=2^T m$ with $m$ odd, and put $q_*=p^{2^T}$. For odd $c$ and odd $x$, the factorization $x^c-1=(x-1)(1+x+\cdots+x^{c-1})$ has an odd second factor. Hence $v_2(x^c-1)=v_2(x-1)$. For signed order factors this gives $v_2(q^j-(-1)^j)=v_2(q_*^j-(-1)^j)$. The argument applies to unsigned factors $q^j-1$. Determinant indices also have the same $2$-part. Thus one Sylow $2$-subgroup $D$ can be chosen over $q_*$ and remains Sylow over $q$. This applies to $\mathrm{GL}_n(q),\mathrm{GU}_n(q),\mathrm{SL}_n(q),\mathrm{SU}_n(q)$. The odd degree $m$ preserves the actual Hermitian embedding of $D$.

The odd field subgroup $E$ is generated by $\phi^{2^T}$ in the linear case and $\phi^{2^{T+1}}$ in the unitary case. They fix $X_*$, the subfield group and hence $D$ pointwise. Odd-field sublayers $E_0$ retain the type of $X_*$. Normalized rational $2$-adic degree units have residue $1$. Now retain characteristic-zero matrices for $D$. Torus $\mathbf T$ and Gray-labelled Specht construction give $\mathcal H_2$ comparison exactly. Then Frobenius-fixed normalization $\mathcal N$ gives odd-field norm traces $\tau$. Moreover determinant eigenspaces retain constituents $\chi_1,\chi_2$ of regular restriction. Thus computation for $\tau$ follows only after fixing associated pair $\mathcal P$.

(ii) Write $X=\mathrm{GL}_n^\varepsilon(q)$ with $\varepsilon=1$ for the linear and $-1$ for the unitary form, and $Q=\varepsilon q$. If $Q\equiv1\pmod4$, set $a=v_2(q-\varepsilon)\geq2$ and take
$D=A\rtimes P,\; A=(C_{2^a})^n,
 \; P\in\operatorname{Syl}_2(\mathfrak S_n),$
inside the actual torus monomial group $N_{\mathrm{mon}}$ in dimension $1$. The torus is $C_{q-1}$ in the linear form and $C_{q+1}$ in the unitary form.

If $Q\equiv3\pmod4$, put $a=v_2(q^2-1)\geq3$ and $n=2w+r$, $r\in\{0,1\}$. A two-dimensional packet has torus $T_2=C_{q^2-1}$ and full regular rotation $v$ with $v^2=1$ and action $t\mapsto t^Q$. Its Sylow is the semidihedral presentation
$S=C_{2^a}\rtimes\langle v\rangle,
 \; v_2(Q-1)=1,\; v_2(Q+1)=a-1.$
Then $P_w\in\operatorname{Syl}_2(\mathfrak S_w)$, and the actual Sylow is $D=(S\wr P_w)\times C_2^r$, with base $A=(C_{2^a})^w\times C_2^r$. Then the torus normalizer is $(T_2\rtimes C_2)\wr\mathfrak S_w$ times the residual one-dimensional torus $T_1$. The relation $v^2=1$ belongs to the full regular group $X$. Also retain lift square $\widetilde v^2$ for determinant-one $\widetilde v$ when it differs.

Now $A$ is abelian and normal in $D$, containing every abelian normal subgroup $H$ of $D$. Let $H\lhd D$ be abelian and let $x\in H$ act on $A$ by $M$. For $a_0\in A$, normality puts $[x,a_0]$ in $H\cap A$, and abelianness of $H$ makes $x$ centralize $[x,a_0]$. In additive coordinates the commutators are $(M-1)a_0$ and $(M-1)^2a_0$, so $(M-1)^2A=0$. A permutation cycle of length $\geq4$ gives an independent position with coefficient $u_0$, a unit. For a transposition, coefficient $-2u$ is off-diagonal and nonzero on $C_{2^a}$ of order $\geq4$. Without permutation, a nontrivial rotation on $T_2$ has $v_2((Q-1)^2)=2<a$. The residual $C_2$ coordinate is fixed by wreath group $P_w$. Thus every such $x$ lies in $A$, and every abelian normal subgroup of $D$ is contained in $A$. Consequently $A$ is characteristic. This uses normality of $H$, rather than maximum-order estimates for $A$ at odd prime $\ell$.

For $j\geq1$, the standard Sylow subgroup $P_j$ on $2^j$ positions has a characteristic central involution $z_j$ whose orbits are canonical pairs. Normalizer $N_j=N_{\mathfrak S_{2^j}}(P_j)$ lies in the pair wreath product $C_2\wr\mathfrak S_{2^{j-1}}$ and projects to the normalizer on $2^{j-1}$ positions. Induction gives $N_{\mathfrak S_{2^j}}(P_j)=P_j$, with base case $j=0$. Thus the binary orbits of $P$ have distinct sizes, so $P$-orbits cannot be exchanged. Hence $N_{\mathfrak S_n}(P)=P$ for every $n$.

The characteristic base puts $N_X(D)$ in its actual torus monomial normalizer $N_{\mathrm{mon}}$. An odd torus element $t$ normalizes $D$ exactly when fixed by $D$. Each binary orbit in dimension $1$ retains a copy of $C_{\mathrm{odd}}=(C_{q-\varepsilon})_{2'}$. For packet torus $T_2$, the rotation-fixed odd torus satisfies $t^{Q-1}=1$ and has the same order $|C_{\mathrm{odd}}|$. Packet permutations leave one copy per $P_w$-orbit, and residual line $T_1$ contributes one copy if $r=1$. Since $s_2(n)=s_2(w)+r$ for $n=2w+r$, the number equals the digit sum $s_2(n)$ in both cases. Odd factors centralize $D$ and intersect it trivially. Therefore
\refstepcounter{equation}\label{eq:A2-regular-actual-normalizer}$N_X(D)=D\times C_{\mathrm{odd}}^{s_2(n)},\;
 C_X(D)=Z(D)\times C_{\mathrm{odd}}^{s_2(n)}.$
The principal local block consists of $\operatorname{Irr}(D)\otimes1$. Its height-zero characters are precisely $\operatorname{Irr}(D/D')\otimes1$. For one-dimensional packets, write $n=\sum_j n_j2^j$ with $n_j\in\{0,1\}$. Each binary orbit gives base coinvariants $C_{2^a}$ and $P_j/P_j'\cong C_2^j$, so
$D/D'\simeq\prod_{n_j=1}(C_{2^a}\times C_2^j).$
For two-dimensional packets, $[S,C_{2^a}]=\langle t^2\rangle$ and hence $S/S'\cong C_2^2$. A binary packet orbit of dimension $2^{j+1}$ contributes $C_2^{j+2}$, with one residual $C_2$ if needed. Its height-zero characters $\operatorname{Irr}_0(D)$ are rational-valued. In dimension $1$, retain full coefficient action on $\mu_{2^a}$. For an odd orbit scalar $t$, its determinant is $t^{2^j}$. The power map is surjective on $C_{\mathrm{odd}}$. For $G$, Section~\ref{sec:a-two-principal} gives $N_{\mathrm{sp}}$ and the $2$-primary determinant image.
\end{proof}

\begin{lemma}\label{lem:a-two-regular-gray-packets}
In Lemma~\ref{lem:a-two-regular-subfield-normalizer}, let $\mathcal S$ be the regular source and $e$ its odd-torus principal component. 
\begin{itemize}
\item[(i)] For $D$, odd-degree colour/Specht packets $\Pi$ satisfy binary no-carry conditions for $D$.
\item[(ii)] Moreover the Gray numbering $g_j$ in \eqref{eq:A2-Gray-sign-numbering} and torus colours label $\Pi$ locally.
\end{itemize}
\end{lemma}
\begin{proof}
(i) At $e$, remove the normal odd torus. Dimension $1$ has source quotient $Q_1=A\rtimes\mathfrak S_n$. The two-dimensional quotient is $Q_2=A\rtimes(C_2\wr\mathfrak S_w)$, with the residual $C_2^r$ included in $A$ and fixed by the wreath group $P_w$. Each quotient $Q_i$ has normal self-centralizing $2$-base $A$. Its nonzero block Brauer idempotents at $A$ would be orthogonal in local algebra $kA$, so each quotient $Q_i$ has one $2$-block.

In $Q_1$, a colour/Specht packet has degree $n!\prod f_{\lambda_\theta}/\prod m_\theta!$. Odd degree forces each Specht degree $f_{\lambda_\theta}$ to be odd. Thus positive $m_\theta,m_{\theta'}$ for $\theta\ne\theta'$ have disjoint binary digits. In $Q_2$, an occupied torus colour $\theta$ must be fixed by rotation, so $\theta=\pm1$. Its rotation coefficient is also $\pm1$. Four colours have disjoint digits $m_\theta$ and odd Specht labels $\lambda_\theta$. Consequently a joint stabilizer fixes $\theta$. Indeed, exchanged colours with positive multiplicity $m$ share a binary digit.

Thus multiplicities $m_\theta$ satisfy no-carry in $n=\sum_\theta m_\theta$. Indeed, Legendre's formula gives
$v_2\!\left(\frac{n!}{\prod_\theta m_\theta!}\right)
   =\sum_\theta s_2(m_\theta)-s_2(n).$
This valuation is $0$ exactly if each bit $j$ occurs in at most one $m_\theta$. The Specht factors $f_{\lambda_\theta}$ are odd, since the degree formula $n!\prod f_{\lambda_\theta}/\prod m_\theta!$ has integral factors. In dimension $2$, an unfixed torus colour $\theta$ gives even inertia index. For $Q_2$, test the four pairs $(\pm1,\pm1)$ for no-carry.

(ii) For $\lambda_\theta$, recursion in \cite[Lemma 1]{AyyerPrasadSpalloneOdd} removes binary hook $h$, uniquely largest. For fixed flushed runners $R$, moving each highest bead gives legs $0,\ldots,2^j-1$ once. Thus each bit has label $L_j$ in that range. For $j\geq1$, let $P_j/P_j'\cong C_2^j$. Choose bottom transposition $s_0$ first. Then symmetric sign $\operatorname{sgn}$ is nontrivial only on $s_0$. Use
\refstepcounter{equation}\label{eq:A2-Gray-sign-numbering}$g_j(L)=L\mathbin{\mathrm{xor}}\lfloor L/2\rfloor,
 \; g_j(2^j-1-L)=g_j(L)\mathbin{\mathrm{xor}}2^{j-1}.$
Assign the highest Gray bit to $s_0$ and the rest in order. For $L$ with $j$ digits, partition conjugation gives $2^j-1-L$. Complementing the binary word for $L$ cancels in bit differences of $g_j$, except the top bit. Thus $s_0$ alone changes sign, giving $\beta_j(L^t)=\beta_j(L)\operatorname{sgn}|_{P_j}$. For $j=0$, only one label occurs, with $P_0$ trivial. Apply independently at occupied bit $j$ to obtain a character on $\prod_j P_j/P_j'$.

On a binary orbit, tensor colour $\theta$ with $\beta_j(L_j)$. For dimension $2$, use two base signs as $S/S'$ values, followed by binary label $\beta_j$ and residual sign. The resulting $D/D'$ pairing respects determinant sign $\det$ and transpose sign $\operatorname{sgn}$ for $\lambda\mapsto\lambda^t$. Specht and binary coefficient matrices for $D$ are rational, while torus colour $\theta$ in dimension $1$ retains $2$-power Galois action.
\end{proof}

\begin{lemma}\label{lem:a-two-regular-mixed-source}
Moreover, for $\Pi$, use Lemma~\ref{lem:a-two-regular-gray-packets} and its active source $Q_{\mathrm{src}}$, actual torus matrices $\mathcal T$ and field/graph returns on $Q_{\mathrm{src}}$. Then
\begin{itemize}
\item[(i)] The indicated Hom models $\mathcal M$ give ordinary factor $\alpha$, centralizer scalar and mixed comparison for $\Pi$, with block relation from $Q_{\mathrm{src}}$ to normalizer $N$.
\item[(ii)] Odd-field normalizations give the stated $\sigma$-fixed extensions on associated pair $\mathcal P$, without requiring irreducible lower restriction for $\mathcal P$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Use genuine induced torus spaces $V$, rational Specht matrices $S_\lambda$ and actual tensor permutations $\pi$ on source $Q_{\mathrm{src}}$, with preceding linear local models for $D$. The joint stabilizer fixes each colour $\theta$, so its $\theta$-coefficient and power transports agree on $L_\theta$. Gray numbering $g_j$ handles determinant sign twists on $\Pi$, and each internal return for $D$ uses actual torus and permutation matrices $\mathcal T$. For a linear packet of dimension $2$, $q\equiv3\pmod4$ forces $F$ odd. The return $u^F=v_{\mathrm{all}}$ has common scalar $\pm1$, an admissible coefficient-fixed period root $\xi$. For unitary packets, $u^{2F}=v_{\mathrm{all}}^2$, with scalar $1$ in the current active quotient $Q_{\mathrm{src}}$. The other carried corrections for $\Pi$ use the same internal matrices $\mathcal T$. Thus Hom model $\mathcal M$ gives common ordinary factor $\alpha$, centralizer scalar $c$ and exact mixed comparison for $\mathcal P$.

An automorphism of active source $Q_{\mathrm{src}}$ fixing $A$ pointwise acts trivially on $Q_{\mathrm{src}}/A$, since $C_{Q_{\mathrm{src}}}(A)=A$ and $Q_{\mathrm{src}}/A$ acts faithfully on $A$. Such automorphisms are described by $A$-valued cocycles on $Q_{\mathrm{src}}/A$ to the two-group $A$ and form a finite two-group $U$. An odd testing element $x$ centralizing $D$ therefore centralizes the active source $Q_{\mathrm{src}}$. For $\mathcal P$, each side has same-pair matrix $cI$, with normalized trace residue $c$ because odd group-order factors are $1$ in characteristic $2$. For pair $\mathcal P$, \cite[Theorem 4.4]{NavarroSpath} gives ordinary intermediate blocks $b$ and coefficients. Inflation through principal idempotents $e$ of the odd torus $T_{\mathrm{odd}}$ retains their actual Brauer images $\Br(e)$ and returns for $\mathcal P$. Thus the mixed system for $\mathcal P$ gives relation \eqref{eq:A2-regular-actual-normalizer}.

(ii) Choose $\sigma\in\mathcal H_2$ fixing current $2$-power roots. Further, $\sigma$ squares current odd-order roots $\zeta$. If $\chi$ is $\sigma$-fixed and two ordinary extensions of $\chi$ to an odd cyclic quotient are $\sigma$-fixed, their Gallagher difference line $\lambda$ satisfies $\lambda^\sigma=\lambda^2=\lambda$. Hence $\lambda=1$, so an extension of $\chi$ is unique if it exists.

For $\mathcal P$, use the same cochain $a$ to make ordinary factor $\alpha$ genuine on odd field subgroup $E$. If the common comparison there is $\mu_\sigma$, tensor both sides by quotient line $\mu_\sigma^{-1}$. Since $\sigma$ squares that odd-order line, both $\mu_\sigma^{-1}$-twisted extensions are $\sigma$-fixed. The ordinary inertia quotient $I$ for field/graph is abelian, so $I$ allows $\mu_\sigma^{-1}$ to extend uniquely with trivial $2$-primary part. However, $\mu_\sigma^{-1}$ may vary under a coefficient action $\tau$. However, both comparisons for $\mathcal P$ change by the same expression $h_\sigma$, remaining equal. Thus $\mathcal P$ includes parents of height $h>0$ without lower irreducibility.
\end{proof}

\begin{lemma}\label{lem:a-two-regular-odd-field-traces}
Under Lemma~\ref{lem:a-two-regular-mixed-source}, let $E_0\leq E$ be any odd cyclic sublayer. For $E_0$, use parent and source models.
\begin{itemize}
\item[(i)] On $E_0$, norm traces match aligned $\mathcal P$ extensions. Moreover, regular labels on $E_0$ and central data persist.
\item[(ii)] For $E_0$, parent block relations hold for $\mathcal P$ on all regular fibres, including height $1$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $E_0$, choose a $2$-power cyclotomic field $K$ containing its norm traces. Let $K$ also contain the character values of $T_{\mathrm{odd}}$. For $\mathcal C$, a field coset, its powers have $K$-valued traces. Hence they are $\sigma$-fixed. For linear $X$, degree-$1$ colours take canonical norms. For unitary $X$, use torus/Weyl/GG traces on $E_0$ from \eqref{eq:U-one-period-canonical-norm}. The $E_0$ all-powers identities hold. By uniqueness, $E_0$ extensions agree with aligned extensions for $\mathcal P$. Its ordinary norm trace remains.

For $X$, use parent construction of \cite[Theorem 5.1, Proposition 5.2 and Corollaries 6.5--6.6]{RuhstorferSchaefferFryTwo} on $\mathcal P$. The GM ordinary framework transports $\mathcal P$ upward to the actual image. For $\mathcal P$, retain the common centre. For $X$, retain determinant self-twists. The $\mathcal P$ torus-source mixed comparison persists. For $X$, let $s$ be the semisimple $2$-parameter of an odd-degree principal $X$-packet. By Jordan valuation, $s$ centralizes a Sylow $2$-subgroup. For occupied scalars, \eqref{eq:A2-regular-actual-normalizer} gives degree $1$. They are arbitrary $2$-power colours in dimension $1$ and $\pm1$ in dimension $2$. For the normal odd source torus $T_{\mathrm{odd}}$, take its trivial component. Thus its $\sigma$-fixed character values lie in $K$.

(ii) For $E_0$, the maximal $2$-power subfield has size $q_*$ and gives the same Sylow subgroup $D$ and labels. For linear $X$, degree-$1$ colours take canonical norms. For unitary $X$, use the odd norm on $E_0$ by torus/Weyl/GG. On $E_0$, either construction gives $\chi_0(N(x))$ and $\tau_0(N(x))$. Both are $\sigma$-fixed. By common normalization, $\mathcal P$ has aligned ordinary extensions. For $\mathcal P$, take rational coefficients and fixed cosets $C$ in the actual torus. For $C$, no connected theorem is invoked.

Let $x$ be an odd test above $E_0$. Its field projection is represented by $\alpha$, chosen to fix $D$. $x$ has no independent odd graph action. $x=t\alpha$ with $t\in C_X(D)$, since $x$ and $\alpha$ centralize $D$. The two-component of $t$ commutes with the other factors. Since $x$ has odd order, that component of $t$ is trivial. Thus $t$ lies in the actual odd torus $T_{\mathrm{odd}}$ of \eqref{eq:A2-regular-actual-normalizer}. The matrix norm for $x$ lies in the odd torus $T_0$ over the smaller field. Its $D$ Sylow-centralizer condition is retained. For $T_0$, base-block traces and odd normalized $\mathbb Q$-units $u_i$ give the $q$ block identity. For indicated intermediate groups $J$, the connected $\mathcal P$ principal relation holds for $J$ with coefficients.

For special-linear constituents $\varphi$ of odd degree, fibres may have $r_1=2$. The cited data give $r_1=1$ or $2$. If $r_1=2$, then $n=2^j$ with $j\geq2$ and opposite scalar halves for $\varphi$. A regular parent $\rho$ has $\rho(1)=r_1\varphi(1)$ and height $h=0$ or $1$.

Let $H$ be the odd determinant preimage in $X$. By Alperin--Dade, restrict to $H$. Its block has a unique $X$ cover since $X/H$ is a $2$-group. A principal parent $\rho$ retains regular correspondence and the same $2$-power value field. On $E_0$, height $h$ and self-twist order persist. By $\sigma$-fixed uniqueness, norm traces agree on $E_0$. By \cite[Lemma 4.3]{NavarroSpath}, the required traces divided by $2^h$ lie in the local integers. For $\mathbb F_{q_0}$, multiply its integral identity by $u$ before reduction. Here $u$ is the odd degree ratio. Thus $h=1$ is included for $\mathcal P$, without dividing by $2$ in a residue equation.
\end{proof}

\begin{proof}
For $G$, we prove Proposition~\ref{prop:a-two-regular-source-traces}. By Lemma~\ref{lem:a-two-regular-subfield-normalizer}, Sylow $2$-models over $q_*$ and $q$ coincide. That lemma also gives $D$ its normalizer. Lemma~\ref{lem:a-two-regular-gray-packets} provides Gray labels $\Pi$, while Lemma~\ref{lem:a-two-regular-mixed-source} gives regular mixed pair $\mathcal P$. Finally, Lemma~\ref{lem:a-two-regular-odd-field-traces} gives norm traces for $\mathcal P$ on odd-field layers $E$ and parent block relations at height $h$, including $h=1$.
\end{proof}

\section{The principal block case}\label{sec:a-two-principal}

\begin{proposition}\label{prop:a-two-special-principal-fibers}
Let $G=\mathrm{SL}_n^\varepsilon(q)$, with $q$ odd and $n\geq3$, in the usual-cover range. Thus $G$ satisfies the following.
\begin{itemize}
\item[(i)] The Sylow subgroup $R=D\cap G$ has endpoint \eqref{eq:A2-special-actual-endpoint}.
\item[(ii)] For $G$, the characteristic augmentation base $A\cap R$ and common self-twist matrices for $G$ give principal-block mixed correspondence for $G$ on every regular fiber of $G$. Moreover, degree-two parents for $G$ in \eqref{eq:A2-local-degree-two-parent} are included. Central quotients of $G$ retain the same pair.
\item[(iii)] For $G$, the principal $n=2$ source has its quaternion endpoint. Its $X$ embedding is linear or unitary for $G$.
\end{itemize}
\end{proposition}

For the following lemmas, let $X=\mathrm{GL}_n^\varepsilon(q)$ and $G=\mathrm{SL}_n^\varepsilon(q)$, with $q$ odd and $n\geq3$. Retain the actual Sylow two-subgroup $D$ and its toral base $A$ from Lemma~\ref{lem:a-two-regular-subfield-normalizer}. Put $R=D\cap G$ and $B=A\cap R$.

\begin{lemma}\label{lem:a-two-special-base-normalizer}
For this setup, the following hold.
\begin{itemize}
\item[(i)] $R$ is Sylow in $G$, and the augmentation subgroup $B$ is characteristic. Its packet descriptions for $B$ cover one and two dimensions.
\item[(ii)] For $R$, the normalizers and centralizers are \eqref{eq:A2-special-actual-endpoint}.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $G=\mathrm{SL}_n^\varepsilon(q)$, $n\geq3$, and put $R=D\cap G$ and $B=A\cap R$. The determinant on $D$ maps onto $(C_{q-\varepsilon})_2$, so $R$ is Sylow in $G$ and $D/R$ is the cyclic determinant quotient. For $R$, retain determinant-one permutation sections for $R$ and their square returns, without assuming $D/R$ splits. Now the base argument for $R$ uses $B$. In the one-dimensional case, $B=\{(x_i)\mid \sum x_i=0\}$ over $\mathbb Z/2^a$, with $a\geq2$. For an abelian normal subgroup of $R$, the induced action again satisfies $(M-1)^2B=0$. If the permutation $\pi$ has nontrivial square, reduction modulo $2$ acts as $\pi^2+1$ on the even-weight root module $W$ of $R$ nontrivially. If $\pi$ is a nontrivial involution, then $(M-1)^2=2(1-\pi)$ is nonzero modulo $4$ on a moved root vector for $\pi$. Thus $\pi=1$.

For two-dimensional packets in $R$, let a residual line exist. Then $B$ projects onto each active coordinate. For $R$, determinant determines it. Otherwise, $B=\{(x_i)\in(\mathbb Z/2^a)^w\mid \sum_i x_i\equiv0\pmod2\}$, where $a\geq3$ and $w\geq2$. Thus a moved permutation on $2e_i$ gives a nonzero coefficient of valuation $1$ or $2$. Moreover, a pure coordinate rotation has $(Q-1)^2$ of valuation $2$, detected on an unrestricted coordinate or $e_i+e_j$ in the parity kernel $B$. Hence its monomial action on $B$ is trivial. The quotient on $B$ is faithful, so $B$ is the unique largest abelian normal $R$-subgroup. Hence $B$ is characteristic.

For $B$, weights distinguish the torus. For $B$, the annihilator is the constant line $L$ in one dimension. Hence $n\geq3$ ensures distinct weights of $B$ have no nonzero constant difference. For $w$ two-dimensional packets, $B$ without a residual line has annihilator $\langle 2^{a-1}(1,\ldots,1)\rangle$. For primitive weights $\alpha,\beta$ on distinct coordinates, $B$ has an annihilator that cannot identify $\alpha,\beta$. Nor can it identify weights $1,Q$ on one coordinate, differing by valuation $1$. The residual order-two weight of $B$ is also distinct. Thus $C_X(B)$ identifies the same torus, and $N_X(B)$ the same monomial group.

(ii) For $R$, the monomial image is Sylow, since $A$ compensates. Symmetric Sylow self-normalization for $R$ and odd-torus calculation yield
\begin{equation}\label{eq:A2-special-actual-endpoint}
 N_X(R)=N_X(D),\; C_X(R)=C_X(D),\;
 N_G(R)=R\times C_{\mathrm{odd}}^{s_2(n)-1}.
\end{equation}
For $N_G(R)$, determinant on odd scalars maps onto $C_{\mathrm{odd}}$ with kernel $C_{\mathrm{odd}}^{s_2(n)-1}$. The principal local set of height $0$ for $R$ is $\operatorname{Irr}(R/R')$, tensored with the trivial character of $C_{\mathrm{odd}}^{s_2(n)-1}$. Thus \eqref{eq:A2-special-actual-endpoint} records its actual normalizers.
\end{proof}
\begin{lemma}\label{lem:a-two-special-local-parents}
For $D,R$ and $G$, we have the following.
\begin{itemize}
\item[(i)] Characters of $R$ of degree $1$ have degree-$1$ or degree-$2$ parents on $D$. For nonlinear parents on $D$, the actual half-swap is \eqref{eq:A2-local-degree-two-parent}.
\item[(ii)] Moreover, $Z(G)_2$ satisfies \eqref{eq:A2-special-center-derived}. The physical rank-two endpoint $n=2$ is excluded from the formula for $D$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Every linear character of $R$ has a degree-$1$ or degree-$2$ parent on $D$. For two-dimensional packets, the quotient $D/R$ has order $2$. With multiple binary orbits, a degree-$2$ parent has at most one nonlinear $D$ orbit. However, the determinant line on $D$ is nontrivial on each $D$ orbit. Thus determinant self-twists of $D$ parents are excluded. Hence, for $R$, linear characters have linear parents. For $P$ in one dimension, assume $P$ is not transitive. For a $P$-orbit $\mathcal O$, a coordinate outside $\mathcal O$ is fixed by permutations supported on $\mathcal O$. It compensates the coordinate sum on $\mathcal O$. Thus $[A,P]\leq[B,P]$ and the determinant action on $R/R'$ is trivial. In the transitive case $n=2^j$, $j\geq2$, the wreath-root commutators give $[2A,P]\leq[B,P]\leq R'$. Hence the squared determinant section centralizes $R/R'$. Thus $R$ Clifford orbits have length at most $2$.

For a nonlinear parent on $D$, write the halves as $D=(D_m\times D_m)\rtimes\langle s\rangle$, of physical half-dimension $m=n/2\geq2$, even. The parent is
\refstepcounter{equation}\label{eq:A2-local-degree-two-parent}\(\beta=\operatorname{Ind}_{D_m\times D_m}^{D}
                  (\beta_0\otimes\beta_0\delta),\)
where $\delta$ is the quadratic determinant line. The $D$ half-swap has determinant $1$ and satisfies $s^2=1$, so $\delta(s)=1$. The base subgroup of $R$ is $R_0=\{(x_0,x_1)\in D_m\times D_m\mid \det(x_0)\det(x_1)=1\}$. On $R_0$, both linear constituents have common value $\beta_0(x_0)\beta_0(x_1)\delta(x_1)$. Their extensions are distinguished by $\xi(s)=+1$ or $-1$, and both values label $R$ fibers. The relation $s^2=1$ holds for the chosen matrix when $m$ is even. For rank $2$, a quaternion endpoint may occur. Hence $n=2$ is excluded from the formula.

(ii) Put $Z=Z(G)_2$. If $n$ is odd, then $Z=1$. Otherwise every $D$-linear character kills $Z$. In one-dimensional packets, each orbit $\mathcal O$ has dimension divisible by $|Z|$. In two-dimensional packets, $-I$ lies in the semidihedral commutator of $D$. For a parent $\beta$ in \eqref{eq:A2-local-degree-two-parent}, the scalar of $z\in Z$ is $\beta_0(zI_m)^2\delta(z^m)=1$, using the full dimension $n$ and even $m$. These parents cover linear characters of $R$, giving \refstepcounter{equation}\label{eq:A2-special-center-derived}$Z(G)_2\leq R'.$
For $Z(G)_2$, the complete fiber calculation for $R$ gives it, not perfectness alone.
\end{proof}
\begin{lemma}\label{lem:a-two-special-height-one-source}
For $n\geq3$, retain the source setup for $G$.
\begin{itemize}
\item[(i)] For $G$ at $2$, determinant self-twists for $G$ and height budget determine the stated $G$ regular parents of heights $0,1$. For $G$, these are separate in packet dimensions $1,2$.
\item[(ii)] Moreover, actual half-flips on $D$ and source returns for $D$ yield the height-one relation at $N_G(R)$ by trace comparison for the same $G$ pair.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For source dimension $1$, let $2^b$ be the self-twist order. Set $M_{\mathcal O}$ for common multiplicity on translation orbit $\mathcal O$, put $S=\sum_{\mathcal O}s_2(M_{\mathcal O})$ and $M=\sum_{\mathcal O}M_{\mathcal O}$, and let $T_0\geq0$ sum the Specht valuations over orbits $\mathcal O$. By the lower odd degree, $2^bS-s_2(M)+2^bT_0=b$.
Each translation orbit has $2^b$ colours, so $n=2^bM$. Legendre's formula gives the multinomial contribution $v_2(n!/\prod_\theta m_\theta!)=\sum_\theta s_2(m_\theta)-s_2(n)=2^bS-s_2(M)$.
The Specht valuations on $\mathcal O$ repeat and contribute $2^bT_0$. The parent degree has two-part $2^b$ because its constituents on $R$ are odd. Its twist has order $2^b$.

Since $s_2(M)\leq S$ and the packet is nonempty, the $b$ budget is at least $(2^b-1)S$ with $S\geq1$. For $b\geq2$, this exceeds $b$, which is impossible. For $b=1$, equality forces $S=s_2(M)=1$ and $T_0=0$. Hence one colour pair has equal $2$-power multiplicities with the same hook $\lambda$ of odd degree. For $D$, the quadratic determinant line has value $1$ on $-1$ here, so it does not change $\lambda$ by a sign.

For dimension $2$, the determinant quotient has order $2$. It exchanges every linear base colour $(\theta,\beta)$ with $(-\theta,-\beta)$. A degree-$2$ base colour consumes height at least $1$. If fixed, its packet has height $1$ only at rank $2$. Moreover, exchanged pairs have height $\geq2$. A residual line excludes a $D$ self-twist. Thus for $n\geq3$, the additional parents for $D$ have exchanged linear colours $c,c'$ , with common multiplicity $2^j$ and common odd hook $\lambda$. Their physical dimension is a $2$-power.

(ii) Use the actual halves of $D$, the rational Specht tensor flip for $D$, and for $R$ the local two-line $R$ flip in \eqref{eq:A2-local-degree-two-parent}. By the Gray rule, $D$, the correspondence preserves determinant line of $D$. Thus the local halves are $\beta_0,\beta_0\delta$. Both flips square to $1$ and share $D$ torus and scalar returns. Moreover, on $D$ the swap restores full $D$ coefficient action on $D$ torus colours, including exchange. For dimension $2$, the linear packet retains its odd-$F$ return scalar $\pm1$, while the unitary packet retains $u^{2F}=v_{\mathrm{all}}^2$. Thus the height-one source for $R$ and local parents share the mixed $R$ pair.

An odd test centralizing $D$ also centralizes the source by $D$ pointwise-base argument. Parent matrices for $D$ have equal scalars. Thus $D$ normalized traces have equal residue modulo $2$. The trace criterion for $D$ supplies parent block identities. For $R$, a lower source test centralizes $R$ and hence $D$ by \eqref{eq:A2-special-actual-endpoint}. The self-twist operator on $R$ commutes with the odd test for $R$. Moreover, determinant representatives exchange eigenspaces for $R$ transitively. Their traces are equal for $R$. Thus over a field $K$ of characteristic $0$, parent height and degree cancel $2$. The Clifford/Hom model for $R$ retains both $\xi$ choices and mixed comparisons for $R$. Inflation through the odd torus for $R$ gives the principal source relation to $N_G(R)$.
\end{proof}
\begin{lemma}\label{lem:a-two-special-regular-descent}
For parents of height $0$ or $1$ in Lemma~\ref{lem:a-two-special-height-one-source}, retain regular and special $G$ embeddings and their representations. Then
\begin{itemize}
\item[(i)] For $R$, regular-to-special fibers yield the $G$ ordinary block relation at $N_G(R)$ via normalized traces and \eqref{eq:A2-special-actual-endpoint}, with $G$ mixed pair unchanged.
\item[(ii)] For $G$, common central quotients retain $G$ block relations and mixed factors. For $G$, coefficient spaces remain unchanged.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $G$, apply \cite[Theorem 5.1, Proposition 5.2 and Corollaries 6.5--6.6]{RuhstorferSchaefferFryTwo} to regular parents of heights $0$ and $1$. Moreover, the Clifford/Hom model for $G$ restricts their paired determinant eigenspaces to $G$ and $V\cap G$, giving the same-pair relation $G\to V\cap G$. For an odd $G$ block test, external parts $f,d$ are odd field/determinant parts of $G$. Choose representatives fixing $D$ using the maximal $2$-power subfield for $D$ and odd torus of $C_X(D)$. The remaining inner part centralizes $R$, and hence centralizes $D$ by \eqref{eq:A2-special-actual-endpoint}. Thus each lower test for $G$ is a parent test.

For $r_1=1$ or $2$, the parent $\rho$ self-twist commutes with odd test $x$. Its conjugation scalar has both $r_1$-power and odd order. Toral lifts $T$ of determinants act transitively on $r_1$ eigenspaces and commute with $x$. Hence $\operatorname{tr}P_\rho(x)=r_1\operatorname{tr}P_\chi(x)$ and $\rho(1)=r_1\chi(1)$ on each side. The factor $2^h=r_1$ cancels in characteristic $0$. Since determinant is surjective on source $V$, the two $G$ regular-to-special order ratios share $(q-\varepsilon)_{2'}$ as odd factor. For $G$, it also cancels. The matrices for $G$ use the actual $G$ regular-fiber/Hom model. Rescale ordinary $\chi,\rho$ matrices by common unit $u$ on both sides. Thus for $G$, the criterion gives the $G$ block relation for the unchanged mixed $G$ pair, intermediate groups and coefficients for $G$. Compose with the source system for $G$ to reach \eqref{eq:A2-special-actual-endpoint} at $N_G(R)$.

(ii) Take a common central kernel $W$. Remove the odd part of $W$ by one integral central idempotent for $G$ on both sides. For $W_2\leq Z(G)_2$, Schur--Zassenhaus lifts odd test $tW_2$ to an odd normalizer element. If $tW_2$ centralizes $R/W_2$, its lift acts trivially modulo $W_2$ and fixes commutators of $R$. By \eqref{eq:A2-special-center-derived}, it fixes $W_2$ pointwise. Such $R$ automorphisms embed in the two-group $\operatorname{Hom}(R/W_2,W_2)$, so the odd lift centralizes $R$. The quotient trace tests modulo $W_2$ lift to original tests. Their $G$ degrees and common odd factor $o$ stay unchanged. Moreover, kernel matrices and $W$ mixed factors descend. Moreover, perfectness of $G$ excludes a central commutator discrepancy for $G$. Thus every test modulo $W_2$ lifts to a test on $G$ with equal normalized traces for $G$. For each coefficient space $E$, \cite[Theorem 4.4]{NavarroSpath} gives block relations for the descended $G/W$ pair.

Thus for $G$, defining-characteristic and nondefining principal-$2$-block assertions hold for $n\geq3$ and usual linear and unitary covers $G$. The characteristic base $B$ identifies the actual normalizer $N_G(R)$. Moreover, Gray numbering fixes signs on $R$. The regular-fibre argument for $G$ retains positive-height parents of $G$. Thus odd lifts prove the $G$ central quotient assertion. General nonprincipal $2$-blocks and rank-two endpoints for $G$ use the Norm-source for $G$ and strict field/graph materials.
\end{proof}
\begin{lemma}\label{lem:a-two-special-rank-two-source}
Let $q$ be odd and let $G=\mathrm{SL}_2(q)\simeq\mathrm{SU}_2(q)$ with the indicated regular embedding $G\leq X$, linear or unitary for $G$. Then
\begin{itemize}
\item[(i)] The $G$ principal-block pair $(\chi,\psi)$ has endpoint $N$ and full coefficient action. The endpoint $N$ is toral or quaternion. For $q=3$, this is the $G$ identity.
\item[(ii)] Moreover, odd-field traces for $G$ and solvable refinement yield the principal-$2$ block relation on all $G$ regular fibres at actual $N_G(R)$, including central quotients.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $G=\mathrm{SL}_2(q)\simeq\mathrm{SU}_2(q)$ with $q$ odd, use the $2$ correspondence and associated representations of \cite[Theorem A and Section 5, $n=1$]{RuhstorferSchaefferFryLieTwo}. For $G$, the four odd-degree characters are $1$, $\mathrm{St}$ and two exceptional characters of degree $(q+\varepsilon)/2$, where $q\equiv\varepsilon\pmod4$. Retain their complete coefficient action. If $q\equiv\pm1\pmod8$, the intermediate endpoint for $G$ is the torus normalizer, and $R$ is generalized quaternion of order $\geq16$, with actual $N_G(R)=R$. If $q\equiv\pm3\pmod8$, then $R=Q_8$ and the actual endpoint is $\mathrm{SL}_2(3)$, with three linear and one degree-$3$ character. Both nontrivial cubic lines retain $\mathcal H_2$ permutation in its genuine form. For $q=3$, this is the identity system for $G$.

All four $G$ characters and local $R$ characters lie in principal blocks. The $R$ source has component $b_0$, the trivial odd-torus component. For $Q_8$, its normalizer has one block $b$, detected by $Q_8$, normal and self-centralizing in $N_G(R)$. In regular dimension $2$, the subgroup $R$ is absolutely irreducible and hence $C_X(R)=Z(X)=C_X(D)$. Its regular parents have restriction size $1$ or $2$ and height $0$ or $1$, with values in a $2$-power cyclotomic field. Use the same $G$ Frobenius-fixed normalization. For $X$, use canonical $X$ general-linear norm over odd subfields $\mathbb F_{q_0}$. For quaternion $R$, the field degree is odd, and $Q_8$ and its normalizer can lie in $\mathbb F_p$. Thus the $R$ model is constant after removing odd $X$ scalars.

(ii) Each odd test centralizing $R$ is a fixed-field representative times $X$ scalar. Thus remove it on both $G$ sides. In a sublayer $q=q_0^c$, the global parent trace for $G$ is its degree at $q_0$. Equal eigenspace traces for $G$ divide by restriction size over characteristic $0$. The lower traces are $1,q_0,(q_0+\varepsilon)/2$, all odd, so normalized residues are $1$ on both $G$ sides. The criterion for $G$ upgrades the central $(\chi,\psi)$ relation to $G$ block and coefficient relations. For $G$, the intermediate torus endpoint $N$ is solvable. For $R$, solvable-class refinement reaches actual $R$. The quaternion endpoint is actual for $G$.

Moreover, ascent to either regular embedding $\mathrm{GL}_2(q)$ or $\mathrm{GU}_2(q)$ retains fibers and period kernels for $G$. Its intermediate normalizer modulo $R$ is solvable. The first case for $G$ is torus/metacyclic. The second $R$ case extends cyclic scalars and a $2$-group by a subgroup of $\operatorname{Aut}(Q_8)/\operatorname{Inn}(Q_8)\simeq\mathfrak S_3$. Thus refinement for $G$ reaches the actual Sylow normalizer of $R$. The central involution lies in $R'$, so odd lifts give the strong $G$ central quotient. Thus $G$ has the rank-two principal-$2$ block relation on each $G$ regular fibre, including quaternion endpoint $\mathrm{SL}_2(3)$ in general $2$-block Norm construction. The full groups $\mathrm{GL}_2(q),\mathrm{GU}_2(q)$ remain distinct embeddings.
\end{proof}

\begin{proof}
For $G$, prove Proposition~\ref{prop:a-two-special-principal-fibers}.
(i) For $R$, Lemma~\ref{lem:a-two-special-base-normalizer} gives base $B$ and endpoint for $R$.

(ii) For $G$, Lemmas~\ref{lem:a-two-special-local-parents}, \ref{lem:a-two-special-height-one-source} and~\ref{lem:a-two-special-regular-descent} give $G$ parent and fibre comparisons, including degree-$2$ parents and common central quotients for $G$.

(iii) Moreover, for $G$, Lemma~\ref{lem:a-two-special-rank-two-source} supplies the $G$ rank-two principal source for each $X$ actual embedding, including its quaternion endpoint.
\end{proof}

\section{The case of general blocks}\label{sec:a-two-general}

\begin{lemma}\label{lem:a-two-common-Norm-fibers}
For odd semisimple parameter $s$ in linear or unitary group $X$, take its actual connected rational source $L$, with product determinant norm $\Delta$ onto $C$. Put $H=\ker\Delta$, take $D\in\operatorname{Syl}_2(L)$ and set $R=D\cap H$. Then every factor norm onto $C$ is surjective, including its Sylow $2$-part. Thus each regular determinant fiber $f$ of $L$ survives with odd-order source line $\lambda_s$ on both endpoints via the $\Delta$ norm-source construction. On actual section $A$, both sides have factor $\lambda_s(k_{a,b})$.
\end{lemma}
\begin{proof}
For $s$ as above, write its source as $L=\prod_i L_i$. For linear $X$, each factor $L_i$ is general-linear. For unitary $X$, each $L_i$ is unitary when its degree $d_i$ is odd, or general-linear when $d_i$ is even. Retain the actual determinant $\Delta$, with finite-field norms $N_i$. The unitary norms $N_i$ use either sign in \eqref{eq:U-signed-source-norm}. Thus $L_i\to C$ is surjective, including on Sylow $2$-part $S$. Put $H=\ker\Delta$, $D\in\operatorname{Syl}_2(L)$, $R=D\cap H$ and $K=\prod_i\ker\det_i$. Twist principal product $b_0$ by genuine odd-order determinant line $\lambda_s$ to obtain source block $b$. Normality of $K$ and abelianness of $H/K$ suffice for the construction on $L$. Thus small finite factors $F_i$ need not be derived subgroups.

For $m_i\geq3$ with factor dimension $m_i$, tensor principal systems for $\ker\det_i$ from Section~\ref{sec:a-two-regular}. These cover $\ker\det_i$ in linear and unitary cases. For $\ker\det_i$, include rank-two systems at $m_i=2$ and abelian identity systems for $m_i=1$. For the small solvable factor $\mathrm{SL}_2(3)$, use the normal-Sylow identity for $\mathrm{SL}_2(3)$. For $K$, retain actual field/graph returns $\gamma$ and factor-cycle returns. Put $D_0=D\cap K=R\cap K$. Since $K\lhd H$ and $H/K$ is abelian, the tensor system for $K$ ascends by \cite[Theorem 2.19 and Corollary 2.20]{ChenHTriples} to $H\to U=N_H(D_0)$. This retains the $2$-part of $H/K$ and ordinary inverse-factor coefficients for $H$. The quotient $U/D_0$ embeds into $\prod_i\mathcal N_i$, with $\mathcal N_i$ actual regular factor-normalizer quotients. For $m_i\geq3$, these use cyclic determinant $2$-groups and odd tori by \eqref{eq:A2-special-actual-endpoint}. Rank $2$ adds the solvable quaternion $\mathfrak S_3$ image and torus kernels, so $U$ is solvable. Since $K$ is normal, $N_H(R)\leq U$ and $N_U(R)=N_H(R)$. For $H$, use \cite[Remark 5.5]{ChenReduction} to refine the relation for $H$. Its closed solvable-class refinement gives $N_H(R)$ in the same ambient.

For $\nu$ a determinant self-twist of order $2^b$, on each factor $L_i$, it retains order $2^b$, so height $h_i$ is at least $b$ by the same norm calculation for $L_i$. A lower fiber of height $0$ has height sum $b$, and multiple factors force $b=0$. For one factor, Section~\ref{sec:a-two-regular} gives $b\leq1$ by the regular-fibre calculation for $L$. For positive height $h>0$, one has $b=1$. Its rank-two argument for $L$ retains the quaternion endpoint at rank $2$. Then ascend with all regular fibers $f$ to $L$ and its inertia layers, tensoring $\lambda_s$ on both sides. On actual section $A$, the possible projective line factor $\lambda_s(k_{a,b})$ is common to both sides. Thus $\lambda_s(k_{a,b})$ is retained without assuming $\lambda_s$ extends genuinely to the inertia group $I$.
\end{proof}

\begin{lemma}\label{lem:a-two-strict-geometry}
Let $X=\mathrm{GL}_n(q)$ or $\mathrm{GU}_n(q)$ with $q$ odd and $s$ an odd-order semisimple parameter. Write $I_2$ for the ordinary field--graph Sylow $2$-inertia of its Jordan source $L$. Then $I_2$ acts strictly on global Jordan model $M$ and Brauer-local model $M'$, with identical mixed comparisons. The $I_2$ action retains actual relative determinant returns $\mathcal R$ and, for unitary $X$, its full field period.
\end{lemma}
\begin{proof}
At $2$, use the full ordinary Sylow $2$-quotient $I_2$, which can be noncyclic for linear $X$. For $I_2$, obtaining graph involution $\gamma$ at $2$ avoids coefficient-order hypothesis in \cite[Theorem 5.8]{RuhstorferJordan}. Thus $I_2$-actions lie on one product variety $\mathcal V$.

Take $k=\mathbb F_{q_0}$ as required odd subfield, and spectrum $\Sigma$ rational and inverse-closed, with each $\lambda\in\Sigma$ of odd order. For $E/k$, take distinct reciprocal factors, let $s_0$ act by $\lambda$ and $\lambda^{-1}$, and take $B((x,y),(x',y'))=\operatorname{Tr}_{E/k}(x^ty'+x'^ty)$. This nondegenerate trace pairing $B$ is preserved by both actions of $s_0$. For degree $2d$ and a self-reciprocal factor, put $\bar x=x^{q_0^d}$ and $B(x,y)=\operatorname{Tr}_{E/k}\sum_i x_i\bar y_i$. Here $\operatorname{Tr}_{E/k}(x\bar y)=\operatorname{Tr}_{E/k}(y\bar x)$, while $\lambda\bar\lambda=1$ gives invariance under $s_0$. The trace pairing $B$ is again nondegenerate. Thus on the $1$-eigenspace choose any nondegenerate symmetric form $B_1$. There is no $(-1)$-eigenspace, since $s_0$ has odd order. Thus symmetric nondegenerate $B$ is their orthogonal sum over $k$ with $s_0^tBs_0=B$.

Put $\gamma_B(g)=B^{-1}g^{-T}B$ and $\phi=F_{q_0}$. Since $B^t=B$ and $B$ is defined over $k$, the automorphism $\gamma_B$ is an involution commuting with $\phi$. Moreover, $s_0^tBs_0=B$ gives $\gamma_B(s_0)=s_0$. For unitary $X$, transport the rational model $\mathcal M$ via Hermitian equivalence. Retain all lifts $\mathcal A$ for field, graph and determinant. For $g$ the original graph lift, actual differences $u$ are inner or diagonal. Thus $u$ retains square and commutator returns $\mathcal R_u$. Order the eigenspaces as $V_{\lambda_1},\ldots,V_{\lambda_t},V_1,V_{\lambda_t^{-1}},\ldots,V_{\lambda_1^{-1}}$, omitting $V_1$ when absent. Thus transpose-inverse reverses $V_\lambda$ order, while pairing by $B$ reverses it back. Thus upper parabolic $\mathbf P=\mathbf L\mathbf U$ satisfies $\gamma_B(\mathbf P)=\mathbf P$ and $\gamma_B(\mathbf U)=\mathbf U$. It need not be $\phi$-stable.

For field--graph two-part $T$, a noncyclic subgroup $J$ contains a pure graph involution $\gamma$, whose product with field subgroup $\Phi$ is $J$. Indeed, if a mixed coset $c\Phi$ doubles its field component order modulo $\Phi$, it generates a cyclic subgroup $J_0$. Otherwise a pure field element of $\Phi$ gives the graph involution $\gamma$. After transporting labels for $J$, write the noncyclic case as $\langle\phi\rangle\times\langle\gamma_B\rangle$, with $|\phi|=r$ and $q=q_0^r$. On $\mathrm{GL}(V)^r$, take cyclic shift $\tau$ and put $\boldsymbol F=\tau\phi$. Thus $X$ is its fixed group. The shift $\tau$ and diagonal $\gamma_B$ preserve $\mathbf U^r$ and commute on Deligne--Lusztig variety $\mathcal V$. Thus the top bimodule for $\mathcal V$ carries a strict $C_r\times C_2$ action without averaging by $2$. Projection through $\mathbf U\times\phi^{r-1}(\mathbf U)\times\cdots\times\phi(\mathbf U)$ and raw parabolic comparison link model $\mathcal M_{\mathrm{prod}}$ to the original. For cyclic $J$, use Steinberg-root cyclic shift $\tau$ for field or mixed field-graph $J$. The pure graph case has $r=1$.

For the unitary group put $F=\gamma_B\phi^r$ and define $\tau_B(g_0,\ldots,g_{r-1}) =(g_1,\ldots,g_{r-1},\gamma_B(g_0))$ on $\mathrm{GL}(V)^r$. Then $\tau_B^r=\operatorname{diag}(\gamma_B)$ and $\tau_B^{2r}=1$, while $\boldsymbol F=\tau_B\phi$ satisfies $\boldsymbol F^r=\operatorname{diag}(F)$. Projection identifies $(\mathrm{GL}(V)^r)^{\boldsymbol F}$ with the unitary group $X$, the inverse map sending $g$ to $(g,\gamma_B\phi^{r-1}g,\ldots,\gamma_B\phi g)$. On these fixed points, $\tau_B$ induces the inverse field action. Moreover, $\tau_B$ preserves $\mathbf U^r$ because $\gamma_B(\mathbf U)=\mathbf U$. Thus the resulting variety carries strict $C_{2r}$ action with the actual return $\tau_B^r=\operatorname{diag}(\gamma_B)$, including when $r=1$.

For projection, take the radical $\boldsymbol U_{\mathrm{proj}} =\mathbf U\times\gamma_B\phi^{r-1}(\mathbf U) \times\cdots\times\gamma_B\phi(\mathbf U)$. Under $\boldsymbol F=\tau_B\phi$, all coordinates of $\boldsymbol F(\boldsymbol U_{\mathrm{proj}})$ except the first match those of $\boldsymbol U_{\mathrm{proj}}$, while the first is $F(\mathbf U)$. Thus projection identifies the associated variety $\mathcal V_{\mathrm{proj}}$ with the original unitary variety $\mathcal V_0$. For $\mathcal V_{\mathrm{proj}}$, raw parabolic comparison relates projection model $\mathcal M_{\mathrm{proj}}$ to the $\tau_B$-stable $\mathbf U^r$ model, with graph/field returns $r_g,r_f$ on the same top bimodule $M_{\mathrm{top}}$.

The source Sylow $2$-subgroups form a set $\mathcal S$ of odd cardinality, so the ordinary $2$-group fixes a member $D$. Apply the $\Delta D$-Brauer construction, or the relative $\Delta R$-Brauer construction with $R=D\cap\ker\Delta$, to the same product complex $C^\bullet$. Then use actual normalizer induction for $D$ or $R$. The coordinate shift $\tau$, $\gamma_B$, fixed points $\mathcal F$ and coefficient base change share diagram $\mathcal D$. For $\sigma\in\mathcal H_2$, each odd spectral color $\lambda$ is raised to a $2$-power, preserving eigenspaces and inverses. Hence $\mathbf P$ stays attached to those spaces. For $a$ satisfying $a\gamma_Ba^{-1}=\operatorname{Int}(h_a)\gamma_B$, retain $h_a\in L$ on both sides. Since $h_a$ preserves the parabolics with Levi subgroup $L$, the raw comparison uses the actual $h_a$ action. In common diagram $\mathcal D$, the Sylow-two factor is $1$. Thus on $\mathcal D$, global/local mixed comparisons agree. For $Q\leq D$, the same construction transports $Q$ with its actual normalizer $N(Q)$. It does not replace literal returns $\mathcal R_{\mathrm{act}}$ by square-root normalization or modulo-$2$ relations.
\end{proof}

\begin{lemma}\label{lem:a-two-common-factor}
For whole ordinary inertia $I$, the strict systems of Lemma~\ref{lem:a-two-strict-geometry} for $I_2$ extend Jordan comparison to $I$ with common finite odd-order factor $\alpha$. Thus global and local systems on $I$ preserve source block relations for each $V$ with inverse factor. Mixed comparisons on $I$ agree.
\end{lemma}
\begin{proof}
Let the remaining ordinary quotient $A$ have normal Hall $2'$-subgroup $K_o$, and take $P_o\in\operatorname{Syl}_2(A)$. Then $P_o\cap K_o=1$ and $P_o\longrightarrow A/K_o$ is an isomorphism, without requiring $P_o$ cyclic. In the auxiliary application for $A$, transport $P_o$ by odd conjugacy into subgroup $T$ of field-graph type, carrying character $\chi$, source, idempotent and actual lifts $\mathcal A$. Thus the comparison on $P_o$ uses strict action.

For Morita bimodule $M$, write $\mathcal R=\operatorname{End}(M)$, finite, complete, commutative and local. Let $\mathfrak m$ be its maximal ideal and $k$ finite splitting residue field fixed by $A$. For $M$, choose integral intertwiners $t$, keeping actual internal return matrices $u$. The remaining unit factor $c\in Z^2(A,\mathcal R^\times)$ may be chosen with $c|_{P_o\times P_o}=1$ by the strict structure. Write $\mathcal R^\times=\operatorname{Teich}(k^\times)\times U$, where $U=1+\mathfrak m$, and put $\alpha=\operatorname{Teich}(\bar c)$ and $d=c\alpha^{-1}$. Then $\alpha$ has finite odd order, and $d$ is a $U$-valued cocycle trivial on $P_o\times P_o$. Restriction followed by corestriction on $H^2(A,U)$ is multiplication by the odd index $\bigl(\lvert A\rvert/\lvert P_o\rvert\bigr)$. Since odd powers act on $U$ as automorphisms of this pro-$2$ group, restriction to $P_o$ is injective. Hence $d=\partial b$ for a $U$-valued cochain $b$, and correction by $b^{-1}$ replaces $c$ with $\alpha$. Global and local intertwiners for $M$ choose $\alpha$ from their common Brauer residue on $M$. Their cochains are inflated from $A$ and retain the internal returns.

For $P_o$-fixed source character $\psi$, its central-character evaluation is $P_o$-invariant. Since $d|_{P_o\times P_o}=1$, evaluation of the corresponding cochain on $P_o$ is a genuine $2$-power line. Write lines $b_X$ and $b_N$ globally and locally, and put $\lambda=b_Xb_N^{-1}$. The isomorphism $P_o\cong A/K_o$ extends $\lambda$ uniquely to the line $\Lambda$ on $A$ which kills $K_o$. Tensoring locally with $\Lambda^{-1}$ makes the corrections agree on $P_o$, since $\Lambda^{-1}b_N^{-1}=b_X^{-1}$ there. This remains true when $\mathcal H_2$ moves the roots of $\Lambda$. Moreover, the reduction of $\Lambda$ is $1$, so ordinary blocks are preserved.

Take $\beta$ as source factor and odd group $\Omega$, finite and generated by values of $\alpha$. On the common central extension by $\Omega$, the Morita data are genuine for $M$. For ordinary intermediate group $J$ and coefficient $V$ with inverse target factor $(\alpha\beta)^{-1}$, define $\widehat V(\omega,a)=\omega^{-1}V(a)$. Its source factor is $\beta^{-1}$, so the source relation applies to $V$. Then tensor with Morita bimodule $M$, the two $\Omega$-scalars cancel, so the data for $V$ descend. Then transport the extension for $A$ under mixed action, even when $\mathcal H_2$ moves $\alpha$. The final comparison ratio $\rho$ is a genuine character of $A$, trivial on $P_o$ by strictness and common correction on $M$. Hence the image $\rho(A)$ is odd. Brauer coefficient square yields $\bar\rho=1$. Thus odd roots $\rho(A)$ reduce injectively, giving $\rho=1$.
\end{proof}

\begin{proposition}\label{prop:a-two-general-blocks}
Let $q$ be odd and $n\geq3$, with $G=\mathrm{SL}_n(q)$ or $\mathrm{SU}_n(q)$. For every $2$-block $b$ of $G$ with defect group $R$, the height-zero correspondence for $b$ with actual normalizer $N_G(R)$ satisfies the mixed block relation for $b$, including common central-kernel quotients $\pi_Z$ required in the inductive condition.
\end{proposition}

For $X=\mathrm{GL}_n(q)$ or $\mathrm{GU}_n(q)$ corresponding to $G$, the following lemmas use semisimple $s$ of odd order and regular block $B\subseteq\mathcal E_2(X,s)$, with covering block $B_s$ chosen during descent. Write $L=C(s)$ for its source, with common defect $D$, and put $R=D\cap G$.

\begin{lemma}\label{lem:a-two-general-jordan-grading}
From the preceding setup take $\mathcal C$ as original Jordan complex and $\Omega_L$ as actual source comparison. Then
\begin{itemize}
\item[(i)] For $N_X(D)$, global/local Jordan arrows and $\Omega_L$ give mixed block correspondence for coefficients $V$ at each intermediate group $J$, retaining actual returns $\mathcal R$.
\item[(ii)] Determinant grading of $\mathcal C$ and identity component $\mathcal C_1$ give Morita and Brauer-local comparisons $\mathcal M$ for $X^0,L^0$ and their actual normalizers at $R$.
\end{itemize}
\end{lemma}
\begin{proof} (1) Let $B\subseteq\mathcal E_2(X,s)$, with $s$ odd-order semisimple and $X$ linear or unitary. For linear $X$, the connected centralizer $L=C(s)$ has general-linear factors. For unitary $X$, its factors $L_i$ are general unitary in odd degrees $d_i$ and general linear in even $d_i$. By \cite[Proposition 1.5.2]{EnguehardJordanBlocks}, the source for $L$ is $b=\lambda_sB_0(L)$ and a common defect group is $D\in\operatorname{Syl}_2(L)$. The Mackey hypothesis holds for odd $q>2$ by the type-$A$ formula in \cite{BonnafeMichelMackey}. For $L$, tensor principal source systems over factors $L_i$, including rank-two fibers of $L_i$ and the same odd linear character $\lambda_s$. Thus the source correspondence is $\Irr_0(L,b)\xrightarrow{\Omega_L} \Irr_0(N_L(D),b_D)$. Its projective returns retain $\lambda_s(k_{a,b})$ when $\lambda_s$ does not extend.

Use original complex $\mathcal C$ for horizontal arrows. Its top bimodule $M$ gives $\Irr_0(X,B)\xrightarrow{\Phi_X}\Irr_0(L,b)$, while the $\Delta D$-Brauer construction of $\mathcal C$, followed by block truncation at $B_D$ and actual normalizer induction, gives $\Irr_0(N_X(D),B_D)\xrightarrow{\Phi_N}\Irr_0(N_L(D),b_D)$. Thus the global-local map is $\Omega_X=\Phi_N^{-1}\circ\Omega_L\circ\Phi_X$. Degree formulas and common defect $D$ identify height-zero characters along arrows $\Phi_X,\Phi_N,\Omega_L$. Both horizontal arrows arise from $\mathcal C$, with distinct endpoints. Thus local endpoint $N_X(D)$, without assuming $C_X(D)\leq L$. If $N_X(D)=X$, the identity case follows.

Apply $P_o$-strict actions, common odd factor $\alpha$ and correction line $\Lambda$ to both horizontal bimodules $M_X,M_N$. By integral crossed-product data on $M_X,M_N$ and Brauer data for $M_X,M_N$, intermediate block comparison holds for all $V$ with inverse factor, including characters $\chi$ that need not genuinely extend. Actual $k_{a,b}$ contributes the same $\lambda_s(k_{a,b})$ on the two sides. The center $Z$ acts via same left/right matrices $z_L,z_R$. For global inertia group $I$, take corresponding local inertia in $N_I(D)$. Defect conjugacy for $D$ gives common quotient upon transport of $I$ to the same action-image setting $S_I$. Thus these data retain endpoint $N_X(D)$ and the full $\mathcal H_2$ action for connected general $2$-block correspondence.

(ii) Let $G=\mathrm{SL}_n(q)$ or $\mathrm{SU}_n(q)$, with $n\geq3$, with corresponding regular group $X$. Then its cyclic determinant quotient is $C=X/G=S\times C_o$, where $S$ is Sylow $2$-subgroup. Choose regular block $B_s$ covering the specified $G$-block. If ordinary $2$-inertia moves $B_s$, replace it with fixed $B_s$ in the odd determinant-twist torsor $T$. The relevant $H^1$ vanishes because the acting group has $2$-power order and the cyclic group $\Theta$ underlying $T$ has odd order. Carry source $L$, character $\chi$ and mixed labels under twisting.

For $L=C(s)$ put $\Delta=\det_X|_L$, $H=\ker\Delta$, $X^0=\det^{-1}(C_o)$ and $L^0=\Delta^{-1}(C_o)$. For linear $X$, the factors of $\Delta$ are finite-field norms. For unitary $X$, they are signed norms for $\Delta$ with positive or negative sign. Thus $\Delta$ maps $L$ onto $C$ and $D\in\operatorname{Syl}_2(L)$ onto $S$. With $R=D\cap H=D\cap G$, we have $D/R\cong S$, and block-defect intersection identifies $R$ with complete compatible lower defect group $R_0$.

A determinant character $\theta$ of $2$-power order reduces to $1$, so for each primitive block idempotent $e$ its unique integral lift $\widetilde e$ is twist-fixed. Comparing coefficients of $\widetilde e$ in torsion-free group algebras places $e_{B_s}$ in $\mathcal OX^0$ and the source idempotent in $\mathcal OL^0$. Determinant components of Deligne--Lusztig variety $\mathcal V$ give integral strong grading for $S$ on block algebras and Morita bimodule $M$. The degree-$1$ parts of homogeneous splitting $P$ and its inverse evaluations $\epsilon$ give Morita equivalence $\mathcal E$ for $X^0,L^0$ without dividing by $|S|$. Matched primitive components $e_X,e_L$ are chosen under $\mathcal E$. For source data, the $\lambda_s$-twisted principal component on $L^0$ is $L$-stable. For arbitrary normal subgroup $N$ of $2$-power index, uniqueness is not asserted.

$\Delta R$-Brauer construction respects the decomposition of $\mathcal C$ into the same direct summands, giving $\Br_{\Delta R}(\mathcal C_1)=\Br_{\Delta R}(\mathcal C)_1$. Consequently degree-one local correspondence for $R$ uses actual normalizers $N_{X^0}(R)$ and $N_{L^0}(R)$, rather than replacing $D$ by $R$ in the preceding endpoints. For $u$ in diagonal stabilizer $S_B$, choose $l_u\in D$ with $\Delta(l_u)=u$ and let $I_u(m)=l_um l_u^{-1}$. The product $I_uI_v$ retains the internal return $l_ul_vl_{uv}^{-1}\in L^0$. Moreover, strict field and graph maps $\phi,\gamma$ preserve identity degree, with actual returns $r_{\phi,\gamma}$ across them. Over relative ring $Z(\mathcal OL^0b_0)^{S_B}$, the remaining cocycle $c$ and corrections inflate from the $S_B$-quotient. Thus common-factor construction uses $a$ as cochains equal to $1$ on $S_B$. For $J$ no cyclicity is assumed, with $J$ the combined field/graph quotient.
\end{proof}

\begin{lemma}\label{lem:a-two-general-corners-quotients}
For $L$ and paired regular fibers $\mathcal F$ from Lemma~\ref{lem:a-two-general-jordan-grading}, retain actual source returns $\mathcal R$. Then
\begin{itemize}
\item[(i)] Odd-determinant representatives $c_u$ and common auxiliary corner $f$ transport the same pair to $G,N_G(R)$ with full coefficient action on $\mathcal F$.
\item[(ii)] The common central-kernel quotient by $W$ preserves defect and heights of $\mathcal F$, mixed functions $\mu$ and intermediate-block relations.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $L$, Norm-source relation retains regular fibers $f$ and each required parent of height $1$. For odd determinant representatives, decompose $D$ into binary packets $P_i$. For packet $P_i$, its odd centralizer torus $T_i$ has determinant exponent $2^{a_i}$, its physical dimension. The power $2^{a_i}$ is invertible on $T_i$, and either signed norm maps onto $C_o$. Thus $\Delta(C_L(D)_{\mathrm{odd}})=C_o$. Choose $c_u$ in the common odd centralizer of $D$ with $\Delta(c_u)=u$ for each $u\in C_o$. The elements $c_u$ also centralize $R$, and their products retain actual returns $c_uc_vc_{uv}^{-1}$.

For the odd determinant corner of $G$, take auxiliary copies $Z_{\mathrm{aux}}$ and $T_{\mathrm{aux}}$ of $C_o$. Use actual determinant transvections acting on $X^0$ to form $A_X=(Z_{\mathrm{aux}}\times X^0)\rtimes T_{\mathrm{aux}}$ and $A_N=(Z_{\mathrm{aux}}\times N_{X^0}(R))\rtimes T_{\mathrm{aux}}$. Moreover, $T_{\mathrm{aux}}$ fixes $R$ pointwise. Choose a faithful character $\xi$ of $Z_{\mathrm{aux}}$, define $\eta(z,t)=\xi(z)$, and put $f=e_\eta$. Since $|C_o|$ is invertible in $\mathcal O$, the idempotent $f$ is integral. The elements $E_{uv}=c_ufc_v^{-1}$ are $R$-fixed and satisfy $E_{uv}E_{wx}=\delta_{v,w}E_{ux}$. The diagonal sum $\sum_uE_{uu}$ is the identity of component $e_\xi$. Thus these give matrix algebras over $\mathcal OG$ and $\mathcal ON_G(R)$. The same corner $f$ applies to ordinary intermediate algebras $\mathcal A_I$. Brauer and coefficient tensoring commute with $R$-fixed corner.

If $\sigma\in\mathcal H_2$ acts on the $|C_o|$-th roots by the exponent $u_\sigma$, use the mixed lift $\sigma^+=(\kappa_{u_\sigma^{-1}},\sigma)$, where $\kappa_b$ sends $z$ to $z^b$, fixes $X^0$ and sends $t_j$ to $t_{bj}$. Thus $\sigma^+$ fixes $\eta$ and $f$, while its ordinary action on $G$ is trivial. For a moving block $B$, first take its full orbit $\mathcal O_B$ then apply upward Clifford induction before $f$. It retains actual restoring returns $\mathcal R_{\mathrm{rest}}$ and constituents, plus full coefficient action $a_V$, including quasi-isolated scalar fibers $\mathcal F_{\mathrm{qi}}$.

(ii) For paired characters $\chi,\psi$, let $W$ be their common kernel in $Z(G)$. For central $z$, use identical matrices on $M_X,M_N$, so $W$ is common to both sides. Write $W=W_2\times W_{\mathrm{odd}}$. The group $W_2$ is cyclic and lies in $R$, because $Z(G)$ is cyclic. Take common idempotent $e_{\mathrm{odd}}$, integral and central for $W_{\mathrm{odd}}$. Then the central $2$-quotient gives block bijection for defect $R/W_2$ and unchanged character degrees. Since $\bigl(\lvert G\rvert/\lvert R\rvert\bigr)_2=\bigl(\lvert G/W_2\rvert/\lvert R/W_2\rvert\bigr)_2$, heights are unchanged for $G$.

For block tests, let odd-order $\bar x$ centralize $R/W_2$ and choose an odd-order lift $x$ in actual normalizer $N$ by Schur--Zassenhaus. As $\Aut(W_2)$ is a $2$-group, $x$ fixes $W_2$ pointwise. For $r\in R$ write $x(r)=rf(r)$ with $f(r)\in W_2$. Since $W_2$ is central, $f$ is a homomorphism killing $W_2$. These automorphisms form a $2$-subgroup of $\Hom(R/W_2,W_2)$, so the odd-order image of $x$ is trivial and $x$ centralizes $R$. Hence the original block test covers $\bar x$. Coefficients $V$ pull back along the same quotient $\pi$, while common-kernel matrices $z$ and mixed functions $\mu$ descend. The same factor $|W_{\mathrm{odd}}|$ is removed from normalized orders $o_1,o_2$ on both sides. Thus no condition $Z(G)_2\leq R'$ is required.

For $I_2$, Lemma~\ref{lem:a-two-strict-geometry} gives strict action. For $M$, Lemma~\ref{lem:a-two-common-factor} gives common factor $\alpha$ and all intermediate coefficients $V$. The actual Norm-source construction for $L$ supplies middle block relation $\mathcal B$. The determinant-$0$ and auxiliary-corner methods transport $\mathcal B$ to $N_G(R)$. After quotienting by $W$, the same relation $\mathcal B$ follows by central-kernel argument for $W$. Thus every odd semisimple head $s$, defect group $R$ and regular fiber of usual covers $\mathcal U$ is covered.
\end{proof}

\begin{proof}
For $G$, Proposition~\ref{prop:a-two-general-blocks} follows. The comparisons $\Omega_X,\Omega_L$ and identity-degree Brauer construction for $\mathcal C_1$ follow from Lemma~\ref{lem:a-two-general-jordan-grading}. Then by Lemma~\ref{lem:a-two-general-corners-quotients}, $f$ transports the same pair to $N_G(R)$, including common central-kernel quotients by $W$.
\end{proof}

\section{Groups of rank one}\label{sec:a-two-rankone}

\begin{lemma}\label{lem:a-two-rank-one-defining-traces}
Let $G=\mathrm{SL}_2(q)$ have simple central quotient, with $q$ of characteristic $p$, and let $B=N_G(U)$ for the upper unipotent Sylow $p$-subgroup $U$. The center-preserving $G,B$ pair in characteristic $p$ satisfies the normalized trace criterion, including $p=2$. Moreover, its positive-defect $G$-blocks share central labels with $B$-blocks, and the $G$ Steinberg block uses identity. Moreover, the $G$ relation descends through each common central $p'$-kernel.
\end{lemma}
\begin{proof}
Write $q=p^F$ and $G/Z(G)=\mathrm{PSL}_2(q)$. Put $u(t)=I+tE_{12}$, $U=\{u(t)\mid t\in\mathbb F_q\}$ and $B=N_G(U)$. By the defining-characteristic $G$ block classification recalled in \cite[Proposition 8.1]{MalleNavarroHeightZero}, the $G$ Steinberg block has defect $0$. The remaining $G$-blocks have full defect, indexed by $\Irr(Z(G))$. For defect $0$, use the identity at $N_G(1)=G$. Moreover, $|Z(G)|=\gcd(2,q-1)$, and $G,B$ blocks share central labels. Their $G,B$ center-preserving associated pair on $B$ for full-defect $G$-blocks is given by \cite[Theorems 5.7 and 7.4]{RuhstorferDefining}. The $G$ defining case also appears in \cite[Section 4]{TappSmallRank}.

Let $x$ be a $p'$-element of the actual ambient $I$, with $x$ centralizing $U$. Since $U$ fixes one projective point, the $x$ semilinear action has linear part $h=\left(\begin{smallmatrix}a&b\\0&d\end{smallmatrix}\right)$ and field part $t\mapsto t^{p^j}$. For every $t\in\mathbb F_q$, centralization gives $h u(t^{p^j})h^{-1}=u((a/d)t^{p^j})=u(t)$. Taking $t=1$ gives $a/d=1$, and varying $t$ then gives $F\mid j$. Therefore the projective image of $x$ is unipotent of $p$-power order. As $x$ has $p'$-order, this image is trivial, so $x\in C_I(G)$ for the actual ambient $I$. Scalar and action-image kernels of $I$ remain in $C_I(G)$.

For associated representations of a pair $\chi,\psi$, the common central-scalar condition gives $\mathcal P_\chi(x)=cI_{\chi(1)}$ and $\mathcal P_\psi(x)=cI_{\psi(1)}$. Their normalized block traces reduce to $|G|_{p'}c$ and $|B|_{p'}c$, respectively. These agree because $|G|/|B|=q+1\equiv1\pmod p$. Therefore $\chi,\psi$ satisfy this criterion for ordinary intermediate $J$. All inverse-factor coefficients for $J$ retain the $\chi,\psi$ mixed functions. For a common central $p'$-kernel $W$, an appropriate $p'$ lift of a quotient test normalizes $U$. Its commutator with $U$ lies in both $U$ and $W$, hence is trivial. Thus the $G/W$ calculation also applies for $p=2$.
\end{proof}

\begin{proposition}\label{prop:rankone-nonprincipal}
Let $G=\mathrm{SL}_2(q)$ have simple central quotient, and let $\ell$ be nondefining. Every nonprincipal $\ell$-block of $G$ with defect group $R$ has full mixed block correspondence with $N_G(R)$, its actual defect normalizer. Moreover, the $G$ correspondence includes common central quotients.
\end{proposition}
\begin{proof}
Let $q=p^F$, and let a nonprincipal positive-defect $G$-block be covered by a regular $B_s$ labeled by a semisimple $\ell'$-element $s$. If $s$ is scalar, then $B_s$ is a determinant twist of a $\mathrm{GL}_2(q)$ unipotent block. Here $\ell\mid q^2-1$, so the relevant nondefining period is $1$ or $2$, and the corresponding $\mathrm{GL}_2(q)$ unipotent block is principal, including for $\ell=2$. The principal block of $\mathrm{GL}_2(q)$ covers the stable principal $G$-block, while determinant twists vanish on $G$. Thus $s$ is noncentral for the nonprincipal $G$-block.

The connected source $L=C_{\mathrm{GL}_2(q)}(s)$ is a torus, with split case $L=\mathbb F_q^\times\times\mathbb F_q^\times$ and $\Delta(a,b)=ab$, while the nonsplit case has $L=\mathbb F_{q^2}^\times$ and $\Delta(a)=a^{q+1}$. Put $H=\ker\Delta$. Thus in the split case $H=\{(t,t^{-1})\mid t\in\mathbb F_q^\times\}\cong C_{q-1}$. For nonsplit $L$, the norm is onto $\mathbb F_q^\times$, and its kernel has order $(q^2-1)/(q-1)=q+1$. Hence $H\cong C_{q+1}$. The nontrivial Weyl element exchanges the $L$ split coordinates, and $a^q=a^{-1}$ on nonsplit $H$. Thus each acts by inversion on $H$. The chosen representative $w$ and its actual return $w^2=-I$ remain in the extension.

Let $D\in\operatorname{Syl}_\ell(L)$ and $R=D\cap H$, the compatible lower defect group. Since $H$ is abelian, $N_H(R)=H$, and the source correspondence on $H$ is the identity with twist $\lambda_s|_H$ on both sides. If $R=1$ or $R\leq Z(G)$, then $N_G(R)=G$ and the lower correspondence for $G$ is identity. For noncentral $R$, the global and Brauer-local $G$ Jordan correspondences use torus $H$ as middle vertical relation, ending at $N_G(R)$.

For a source label of $H$, use actual solvable ambient generated by $H$ and, when required, inversion of $H$. Clifford induction retains $w^2=-I$, actual field returns, and two exceptional $H$ constituents for a quadratic label. Required $i$ values keep their genuine $\mathcal H_\ell$ action. For determinant $\ell$-part, use the $G$ integral identity-degree construction and actual $\Delta R$ Brauer square. Each diagonal action on $m$ is represented by $m\mapsto l_um l_u^{-1}$, retaining internal products. Thus $w$ represents the graph internally, leaving the $G$ outer field image cyclic. For $\ell$ odd, use common-factor and $H$ field-line constructions. For $\ell=2$, use the strict model for $H$, with common odd factor.

Ordinary intertwiners, $\lambda_s(k_{a,b})$ and mixed coefficient maps share actual $G$ and $N_G(R)$ returns. For each inverse-factor coefficient $f$, the finite central extension handles $f$ for the common factor, including nonextendible $G$ characters. Moreover, $C_L(D)=L$, and $\Delta$ is onto on $L$ and its $\ell'$-part. Thus these source representatives give $R$-fixed auxiliary matrix units for lower $G$ constituents and $N_G(R)$. When $\mathcal H_\ell$ moves an $\ell'$-color, the construction transports $\lambda_s$, $e_s$ and their action image. For $G$ odd center, use common idempotent. For $2$ cyclic central kernel, use $G$ odd lifts.

The isomorphism $\mathrm{SU}_2(q)\cong\mathrm{SL}_2(q)$ identifies lower groups. Transport the actual $\mathrm{GU}_2(q)$ normalizer, field period and kernel via $\operatorname{Aut}(G)$ action image. Thus $\mathrm{GU}_2(q)$ preserves common scalar and inner $w$ graph return. The field return at $2F$ is retained. The source correspondence on $H$ is identity, so the argument for $G$ uses no higher-rank theorem. For $0$ or central defect, use identity at $N_G(R)=G$. \end{proof}

\begin{lemma}\label{lem:a-two-exceptional-covers}
For simple linear or unitary $S$, exceptional covers of $S$ satisfy the inductive condition at $2$.
\end{lemma}
\begin{proof}
The alternating isomorphisms for $S$ use Theorem~\ref{thm:family-alternating}. For the remaining $S$ exceptional multipliers in characteristic $2$, let $U$ be universal cover and write exceptional $2$-primary part as $V\leq Z(U)$. By block data for $U$ and central-character calculations on $Z(U)$ in Sections~\ref{sec:linear} and \ref{sec:unitary}, noncentral-defect $U$ characters lie in full-defect $U$-blocks. Their $U$ height-zero degrees are odd. As $U$ is perfect, this forces $V$ to act trivially by \cite[Lemma 5.1]{JohanssonDefining}. The $U$ central-defect blocks use identity.

On $U/V$, the defining pair in Section~\ref{sec:a-two-defining} has $U/V$ exceptional small parameters in \cite[Proposition 5.3]{JohanssonDefining}. Moreover, the $U/V$ central $2'$-character is unchanged. For inflation to $U$, an odd-order block-test actor $x$ centralizing a Sylow $2$-subgroup induces such an actor on $U/V$. The root-coordinate calculation for $U/V$ in Section~\ref{sec:a-two-defining} puts the image of $x$ in the base centralizer for $U/V$. Its action kernel injects into $\Hom(U,V)=1$, since $U$ is perfect. Hence the $U$ test matrices share scalar $\gamma$ from the base centralizer. Their $U$ odd normalized trace residues agree. Thus $U$ relation holds on common central quotients. $U$ mixed comparison is retained. Thus exceptional $2$-parts are covered for $\mathrm{PSL}_3(4)$ and $\mathrm{PSU}_6(2)$, together with all their central $2'$-lines.

For $\mathrm{PSU}_4(3)$ use central lines in Section~\ref{sec:unitary}. Kill $4$-part on full-defect $2$ height-zero characters, and work on $3^2.\mathrm{PSU}_4(3)$. The center-preserving mixed pair for $3^2.\mathrm{PSU}_4(3)$ is given in \cite[Proposition 3.49]{GMdraft}. Each central $3$-line has exactly one full-defect $2$-block, so the pair matches required $2$-blocks. Ordinary outer inertia is a $2$-group. For each intermediate $J$, every invariant lower $2$-block $b$ has a unique cover. Let $c$ be the local cover of $b$. The defect normalizer of $c$ lies in the local ambient. Thus $c$ induces to its global cover $B$. All coefficient twists lie in these $2$-block covers. Thus the pair for $3^2.\mathrm{PSU}_4(3)$ satisfies the block relation. For central-$4$ inflation use odd tests. For $2$ central defect use identity. Mixed $3$-line-moving returns remain.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family-linear-unitary-two}]
Let $S=\mathrm{PSL}_n(q)$ or $\mathrm{PSU}_n(q)$ be simple. For even $q$, Section~\ref{sec:a-two-defining} gives a center-preserving pair $\Pi$. For each full-defect $2$-block $B$, root-coordinate traces establish the $\Pi$ relation. For central or defect-zero $B$, use the identity. For odd $q$ and $n\geq3$, Proposition~\ref{prop:a-two-general-blocks} covers every $2$-block $B$ and its actual normalizer. The $B$ cases include central-kernel quotients.

For $q$ odd, the principal source systems $\mathcal T$ from Sections~\ref{sec:a-two-regular} and~\ref{sec:a-two-principal} have $0$- and $1$-height parents. The systems $\mathcal T$ include every determinant-fibre constituent. Thus $\mathcal N$, the Norm source for $S$, needs no other family conclusions. On $\mathcal P$, its pair, Lemmas~\ref{lem:a-two-strict-geometry} and~\ref{lem:a-two-common-factor} retain noncyclic $2$-inertia under field--graph actions on $\mathcal P$ and the unitary field return.

For $n=2$, the principal-block constructions for $S$ and quaternion constructions at $2$ use Section~\ref{sec:a-two-principal}. Moreover, Section~\ref{sec:a-two-rankone} supplies the $S$ toral Jordan construction. Together they give $S$ normalizer pairs. Moreover, the isomorphism $\mathrm{SU}_2(q)\cong\mathrm{SL}_2(q)$ transports the lower group $G_0$, retaining its specified regular action image $A$. Lemma~\ref{lem:a-two-exceptional-covers} handles exceptional universal covers of $S$. By Brauer correspondence, for radical $R$ outside block defects both sets at $R$ of exact defect are empty. For $\mathcal Q$ a constructed pair, central characters and $I$ are preserved, where $I$ is the full mixed stabilizer. For $\mathcal Q$, each intermediate-block comparison holds. Hence $S$ satisfies the inductive condition.
\end{proof}

\chapter{Odd-dimensional orthogonal groups}

\begin{theorem}\label{thm:family-odd-orthogonal}
Let $S$ be a finite simple odd-dimensional orthogonal group, and let $p$ be any prime.
Then $S$ satisfies the inductive Alperin--McKay--Navarro
condition at $p$.
\end{theorem}
\section{Blocks in defining characteristic}\label{sec:B-defining}
\begin{lemma}\label{lem:B-defining-trace-centralizer}
For split type $B_n$, take the usual simply connected group $X$ over $\mathbb F_q$, with characteristic $p$ and $n\geq2$, and assume the quotient $\bar X$ under consideration is simple. For $P\in\operatorname{Syl}_p(X)$, put $B=N_X(P)$. Every trace-test actor $x$ of order prime to $p$ centralizing $P$ acts trivially on $X$. Hence the center-preserving pair $(\chi,\psi)$ in defining characteristic $p$ satisfies block trace criterion for $X$ and common central quotients $X/W$.
\end{lemma}
\begin{proof}
For split $B_n$, the usual simply connected $X$ is over $\mathbb F_q$, with $q=p^f$, $n\geq2$ and simple quotient $\bar X$ under consideration. Put $B=TP=N_X(P)$ for the defining Borel, with $P\in\operatorname{Syl}_p(X)$. The center $Z(X)$ has order at most $2$ for odd $q$. For even $q$, $Z(X)$ is trivial on finite points. For $X$, the center-preserving pair $(\chi,\psi)$ comes from \cite[Theorem 5.7 and Section 7]{RuhstorferDefining}. For exceptional families $B_n(2)$ and $B_2(2^f)$ use \cite[Theorem 1.1, Theorem 3.8 and Proposition 4.3]{JohanssonDefining}. In particular, the unbounded family $B_n(2)$ is retained, with local endpoint $B$ for these correspondences.

Let $x$ be a $p'$-element of the actual ordinary ambient $I$ which centralizes $P$. Since $P$ determines split Borel $B$, the inner-diagonal action of $x$ has representative $tu$ in the Borel of regular embedding $\widetilde X$. Let $P_{\geq2}$ be generated by positive root groups $U_\alpha$ of height at least $2$. Then $P/P_{\geq2}\cong\prod_{\alpha\in\Delta}\mathbb F_q^+$ has independent simple-root coordinates $a_\alpha$. On this quotient, conjugation by $u$ is trivial, $t$ acts on coordinate $a_\alpha$ by multiplication by $\alpha(t)$, and a field map acts by $p^j$. Only this quotient is needed. For $P$, no equality with $P_{\mathrm{ab}}=P/[P,P]$ is assumed in bad characteristic.

For $B_n$, Dynkin graph permutations are trivial. When $n=2$ and $p=2$, the exceptional graph coset $\mathcal G$ exchanges simple-root coordinates $a_1,a_2$, possibly squaring one. Hence odd words $g\in\mathcal G$ cannot fix both pointwise. For lift $\gamma$, its square $\gamma^2$ is actual field action $\phi$, so an even word $g$ is handled via field action $\phi$ with that return retained. For each $\alpha\in\Delta$ and $a\in\mathbb F_q$, the remaining pointwise condition is $\alpha(t)a^{p^j}=a$. Taking $a=1$ gives $\alpha(t)=1$, and varying $a$ gives $f\mid j$. Hence $t$ is central in regular embedding $\widetilde X$, while the image is unipotent. Since $x$ has $p'$-order, that image is trivial and $x\in C_I(X)$. Thus Proposition~\ref{prop:defining-common-trace} has centralizer condition at $p$, including $p=2$.

For defining characteristic $p$, block classification gives Steinberg block $b_{\mathrm{St}}$ of defect $0$ and full-defect blocks indexed by $\Irr(Z(X))$, see \cite[Proposition 8.1]{MalleNavarroHeightZero}. For $b_{\mathrm{St}}$, use the identity at $N_X(1)=X$. Moreover, $C_X(P)=Z(X)Z(P)$, so central labels of $B$ and $X$ agree. Hence the center-preserving pair $\Omega$ matches blocks individually. For paired $p'$-degree characters $\chi,\psi$, the common scalar condition at $x\in C_I(X)$ gives normalized residues $|X|_{p'}c$ and $|B|_{p'}c$. These agree because $\bigl(\lvert X\rvert/\lvert B\rvert\bigr)\equiv1\pmod p$. The trace criterion for $\chi,\psi$ gives ordinary block conditions for all $V$ at intermediate groups $J$, retaining inverse factors and mixed functions $\mu$.

For common central kernel $W$, its order $|W|$ is prime to $p$. Take the same central idempotent $e_W$ on both sides. A quotient test $\bar x$ of $p'$-order lifts to a $p'$-element normalizing $P$, since $P$ is the unique Sylow $p$-subgroup of $PW$. If $\bar x$ centralizes the image of $P$, its commutators with $P$ lie in both $P$ and $W$, hence are trivial. Thus $\bar x$ uses the same scalar trace modulo $W$, dividing both group-order factors by $|W|$. The remaining noncentral radical subgroups $Q$ have empty character sets by reduction.
\end{proof}

\section{The case of the prime two}\label{sec:B-two}

\begin{proposition}\label{prop:B-two-block-source-systems}
Let $G$ be a usual group of type $B$ in odd characteristic and rank $n\geq3$. For each block considered, let $D$ be a defect group.
\begin{itemize}
\item[(i)] The principal $2$-block of $G$ has mixed correspondence at $N_G(D)$ by the principal construction for $G$. Furthermore, odd cyclic covering preserves $B_0(G)$.
\item[(ii)] Odd semisimple Jordan sources for $G$, with common norm factors, give the $2$-block relation in general at $N_G(D)$.
\item[(iii)] Moreover, associated $G$ models and coefficient spaces descend through $2$-kernels common to their centers.
\end{itemize}
\end{proposition}

\begin{lemma}\label{lem:B-two-odd-cyclic-covering}
Let $X\lhd Y$, with $C=Y/X$ cyclic of odd order. Choose $\sigma\in\mathcal H_2$ fixing relevant $2$-power roots and squaring $2'$-order roots.
\begin{itemize}
\item[(i)] Then $B_0(Y)$ is the unique $\sigma$-fixed block covering $B_0(X)$. A $\sigma$-fixed extension to $Y$ of a character in $B_0(X)$ is unique and lies in $B_0(Y)$.
\item[(ii)] Now consider the central relation $(I,X,\chi)\geq_c(J,M,\psi)$ with $I=XJ$, $M=X\cap J$, $D\in\operatorname{Syl}_2(X)$ and $N_X(D)\leq M$. Assume the actual ordinary inertia quotient $A$ has cyclic normal odd Hall subgroup $C$. Moreover, assume linear characters of $C$ extend to $A$ and its common genuine lift normalizes $D$. Let $\chi,\psi$ be $\sigma$-fixed principal-block characters, with $C_I(D)\leq J$. Moreover, required odd tests map to $C$. Then $C$ normalization yields intermediate-block relation for $(\chi,\psi)$ and cyclic coefficients, including mixed stabilizers $(a,\sigma)$ fixing both characters, with $a$ acting trivially on $C$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For principal $2$-blocks, consider an odd cyclic extension $X\lhd Y$, with $C=Y/X$ cyclic
of odd order, and put $b=B_0(X)$ and $\Lambda=\Irr(C)$. The
$\Lambda$-twists act transitively on $Y$ blocks covering
$b$. Indeed, the sum $e$ of primitive central idempotents in a $\Lambda$-orbit is twist-invariant. For nonidentity $C$-degree, some $\lambda\in\Lambda$ acts by a nontrivial root. Thus $\lambda$-twist invariance and torsion-freeness put $e$ in $\mathcal OXb$. Since
$e$ is central in $\mathcal OX$ and $b$ is primitive there,
$e=b$. Thus every block covering $b$ lies in this orbit.

Take $B_0(Y)$ as origin with stabilizer $\Lambda_0$. Then covering blocks are indexed by $\Lambda/\Lambda_0$. The
stabilizer $\Lambda_0$ need not be trivial. Choose
$\sigma\in\mathcal H_2$ fixing relevant $2$-power roots and squaring $2'$-order roots. Since $B_0(Y)$ contains the trivial
character, it is $\sigma$-stable, and $\sigma$ acts on the labels
by $\lambda\Lambda_0\mapsto\lambda^2\Lambda_0$. The only fixed
label is $\Lambda_0$. Hence $B_0(Y)$ is the unique
$\sigma$-fixed block above $b$. If $\chi\in\Irr(b)$ has a
$\sigma$-fixed extension to $Y$, that extension lies uniquely in $B_0(Y)$ by Gallagher's theorem.

(ii) For $(I,X,\chi)\geq_c(J,M,\psi)$, apply this observation, where $I=XJ$,
$M=X\cap J$, $D\in\operatorname{Syl}_2(X)$ and
$N_X(D)\leq M$. Assume that the ordinary inertia quotient $A$ has cyclic normal odd Hall subgroup $C$, that its linear characters
extend to $A$, and that $C$ has a common genuine lift normalizing
$D$. Moreover, assume that $\chi$ and $\psi$ are $\sigma$-fixed
principal-block characters, that $C_I(D)\leq J$. Moreover, required odd tests map to $C$. These conditions concern the actual $A$ action image and common $C$ lifts.

Thus one cochain makes the $C$ factor genuine on both sides, with $\mu_\sigma|_C$ the common comparison, linear on $C$. Extend its inverse to character $\nu$ of $A$ with trivial $2$-part, and tensor both sides by $\nu$. Under $\sigma$, squaring odd roots makes both extensions $\sigma$-fixed. Mixed comparisons for $(\chi,\psi)$ and common factors persist under $\nu$. Internal returns persist after tensoring by $\nu$. This normalization restricts to every $C_0\leq C$. Uniqueness places the extensions in $B_0(XC_0)$ and $B_0(MC_0)$. As $C_0$ normalizes $D$ and
$N_{XC_0}(D)=N_X(D)C_0\leq MC_0$, Brauer induction makes $B_0(XC_0)$ correspond to $B_0(MC_0)$. For any ordinary quotient coefficient $\omega$, cyclicity makes $\omega$ a linear twist. Thus $B_0(XC_0),B_0(MC_0)$ retain the relation for all.

For $x\in C_I(D)$ of odd order, its image in $A$ lies in $C$ and
the centralizer assumption gives $x\in J$. Dividing $x$ by its
common $C$-lift leaves an element of $N_X(D)\leq M$, whence
$x\in MC$. The normalized trace of $x$ is covered by the $C$-layer comparison. Therefore $I$ satisfies the intermediate-block condition for $(\chi,\psi)$ with all inverse-factor coefficients.
For $t=(a,\sigma)$, the mixed stabilizer argument applies if $a$ acts trivially on $C$ and $t$ fixes
$\chi$ and $\psi$. The principal blocks are $t$-stable and
$t$ acts on $\Lambda/\Lambda_0$ by squaring. Use the common comparison $\mu_t$ to retain diagonal compensation $a$ when $\sigma$ alone moves base characters. Moreover, $t$ retains chosen lifts' actual returns.
\end{proof}

\begin{lemma}\label{lem:B-two-principal-torus-labels}
Let $G=\operatorname{Spin}_{2n+1}(q)$, $n\geq3$, with $q$ odd. Retain the actual Sylow torus $T$, source $M=TV$, Weyl group $W=W(B_n)$ and Sylow subgroup $D=T_2V_2$ constructed below.
\begin{itemize}
\item[(i)] Then the actual normalizer $N_G(D)$ and each $W_2$-fixed torus label $\delta$ have the stated forms. Thus $\psi\in\Irr(M)$ of odd degree lies in $B_0(M)$.
\item[(ii)] For $W_2$-fixed $\delta$, packet maps and actual extensions yield $N_G(D)$ odd-degree labels. Their $M$ stabilizers and ordinary factors agree with $N_G(D)$ counterparts. Moreover, mixed returns agree.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $G=\operatorname{Spin}_{2n+1}(q)$ with $n\geq3$ and $q$ odd,
and put $d=\operatorname{ord}_4(q)$. Use the Sylow $d$-torus
model obtained by transporting $F$ to $vF$, with $v=1$ when
$q\equiv1\pmod4$ and $v$ the canonical longest-element lift for $q\equiv3\pmod4$. The latter $v$ is central in the Tits group. $v^2$ is retained. Moreover, field returns under $vF$ are retained. Let $T$ be the finite torus, $M=TV$ and
$W=W(B_n)=C_2\wr\mathfrak S_n$. For
$W_2\in\operatorname{Syl}_2(W)$, write $V_2$ for its actual
inverse image. Then $D=T_2V_2$ is a Sylow $2$-subgroup, and
\cite[Theorem 2.3, Corollary 2.4 and Lemma 2.9]{BroughRuhstorferMaxDefectTwo}
gives $N_G(D)\leq M$ and $N_G(D)=D\times K_o$, where
$K_o=(T_{2'})^{W_2}$. Principal height-zero local characters are $\Irr(D/D')\otimes1_{K_o}$.

Let $\epsilon\in\{1,-1\}$ satisfy $\epsilon q\equiv1\pmod4$ and
put $a_0=v_2(q-\epsilon)\geq2$. For the natural orthogonal model, $T_2$ has spinor-parity image in
$(C_{2^{a_0}})^n$, containing $2e_i$ and $e_i+e_j$. For $n\geq3$, these elements detect nontrivial permutations and $W$ sign changes. Roots are nontrivial on $T_2$'s image. Hence
$C_M(T_2)=T$ and $C_{M/T_{2'}}(T_2)=T_2$. The normal subgroup
$T_2$ lies in every block defect of $M/T_{2'}$, while its centralizer has one $kT_2$ block. Thus Brauer-image orthogonality yields $2$-block uniqueness for $M/T_{2'}$.
Let $\psi\in\Irr(M)$ have odd degree. Then its $W$ torus-label orbit is odd, containing $W_2$-fixed representative $\delta$. The full sign subgroup of $W_2$ and inversion give
$\delta^2=1$. Consequently $\delta$ kills $T_{2'}$ and
$\psi\in B_0(M)$. The representative $\delta$ is uniquely $W_2$-fixed. Indeed, in inertia $I_W(\delta)$, Sylow conjugacy reduces fixed cosets to $N_W(W_2)$, and $N_W(W_2)=W_2$.

In the dual projective symplectic torus, $\delta$ has coordinates $(a_1,\ldots,a_n)$ modulo common sign. Flips lie in $W_2$ and fix $\delta$. Since an unchanged coordinate forces scalar $1$, one has $a_i=a_i^{-1}$ for every $i$, giving the two colors $\pm1$.
Let their multiplicities be $a,b$ with $a+b=n$. For $a\ne b$,
the inertia is $W(B_a)\times W(B_b)$ and its index is
$\binom na$. This index is odd exactly when $a,b$ have disjoint binary supports. For $a=b>0$, the extra color swap gives
$W_\delta=(W(B_a)\times W(B_a))\rtimes C_2$ and index
$\frac12\binom{2a}{a}$. Legendre's formula gives its $2$-valuation
$s_2(a)-1$, where $s_2(a)$ counts the binary digits equal to $1$.
Hence odd index occurs exactly if $a$ is a power of $2$.

(ii) An irreducible character of $W(B_m)=C_2\wr\mathfrak S_m$ is
labeled by a bipartition $(\alpha,\beta)$. Its degree is odd exactly when $|\alpha|,|\beta|$ have disjoint binary supports and partitions $\alpha,\beta$ have odd degree. Number $\alpha,\beta$ binary packets by Gray-hook numbering. $W(B_m)$ packets retain signed base colors, while $\alpha,\beta$ transpose under symmetric sign and give $W(B_m)$ bottom-transposition sign. Base sign for $W(B_m)$ exchanges $\alpha$ and $\beta$. The central base involution acts by $(-1)^{|\beta|}$, determined by the corresponding local $2$-adic low bit. Thus the $W(B_m)$ packet map preserves linear twists and $(-1)^{|\beta|}$.

For $a\ne b$, tensor the packet maps on $W(B_a)\times W(B_b)$. For balanced colors an odd-degree $W_\delta$ character extends an equal tensor
$\eta_0\otimes\eta_0$. For distinct factors $\eta_1\ne\eta_2$, induction has even degree. Hence for $\eta_0\otimes\eta_0$, use actual tensor flip with same $\pm$ choice on both sides. Thus $m_\delta$ is the rational map $\Irr_{2'}(W_\delta)\xrightarrow{m_\delta}\Irr(W_2/W_2')$. It respects linear-character restriction. Moreover, $m_\delta$ preserves relevant central scalars.
Let $\Lambda(\delta)$ be the actual extension of $\delta$ to
$M_\delta$ in the torus construction. For
$\eta\in\Irr_{2'}(W_\delta)$, use
$\psi=\operatorname{Ind}_{M_\delta}^{M}(\Lambda(\delta)\eta)$
and $\beta=\Lambda(\delta)|_D\,m_\delta(\eta)$, with $K_o$ acting
trivially on $\beta$. Since $\delta^2=1$, the square of
$\Lambda(\delta)$ factors through $W_\delta$. The abelianization
of $W_\delta$ is a $2$-group. Thus the values of
$\Lambda(\delta)$ are $2$-power roots, and the rationality of
$\eta$ makes $\psi$ fixed by the chosen $\sigma$.

Actual field, diagonal or coefficient transport $a$ fixing $\delta$ changes $\Lambda(\delta)$ by a $2$-power Weyl line
$\kappa$. If $\eta\kappa=\eta$, taking determinants gives
$\kappa^{\eta(1)}=1$. As $\eta(1)$ is odd, $\kappa=1$. Linear compatibility of $m_\delta$ and injective restriction of lines to $W_2$ give the same local stabilizer. For $a,b$ transported representatives acting trivially on $W$, their multiplication return has central $W$ image with equal $\eta$ and $m_\delta(\eta)$ scalars. The common torus contribution is $\Lambda(\delta)(k_{a,b})$. Thus the actual returns for $a,b$ give matching ordinary factors under $\eta$ and $m_\delta(\eta)$, and matching mixed comparisons. For $\delta$ moving, Clifford induction on the orbit $\mathcal O_\delta$ uses its unique $W_2$-fixed representative.
\end{proof}

\begin{lemma}\label{lem:B-two-principal-odd-traces}
For $G$ in Lemma~\ref{lem:B-two-principal-torus-labels}, use the pair on $q_0$ odd-field sublayers.
\begin{itemize}
\item[(i)] Then the $q_0$ norm traces and source tests for $M$ give matching ordinary block comparisons.
\item[(ii)] The $G,M$ principal height-zero pair descends through $Z(G)$ and cyclic covering to the actual $N_G(D)$, with all cyclic coefficients. Moreover, mixed $G,M$ comparisons remain unchanged.
\end{itemize}
\end{lemma}
\begin{proof}
(i) $q=q_0^c$ with $c$ odd, and $q_0$ retains the $2$-primary field degree. Then
$v_2(q-\epsilon)=v_2(q_0-\epsilon)$, so the same $T_2$ and $D$
occur in the subfield model. For $q\equiv1\pmod4$, the
$q_0$-field lift fixes $T_2$ and the Tits matrices. For
$q\equiv3\pmod4$, use $v\widehat F_{q_0}$. It fixes $T_2$ and
$V$ in the transported model. Moreover, the $c$-step return is actual
$v^{c-1}$. In a short-root subgroup take $t^2=z$ and a Weyl lift
$w\in D$ with $wtw^{-1}=t^{-1}$. Then $[t,w]=z$ and
$Z(G)=\langle z\rangle\leq D'$. Thus the relevant odd models kill $z$ and central return $v^{c-1}$. On their common quotient, $v\widehat F_{q_0}$ is genuine and acts trivially on $M/T_{2'}$.
For the source, let $x$ have odd order and centralize $D$. Remove the common ambient scalar. The $x$ group component in $M/T_{2'}$ is a $2$-element. Moreover, odd field action fixes $M/T_{2'}$. Thus $x$ has trivial image $1$. The two associated $x$ matrices are equal scalars. Their normalized $x$ residues coincide. Thus trace criterion gives $M$ intermediate-block comparison for all coefficients $f$ of inverse factors. Inflate the $M$ odd torus components to reach $N_G(D)=D\times K_o$ and its common central quotient.

(ii) For $n\geq3$, \cite[Section 6]{RuhstorferSchaefferFryLieTwo} gives a full mixed $G,M$ central pair between odd-degree $G$ characters and actual source $M$ characters. Moreover, global $G$ characters are rational. Odd-degree $M$ characters
have $2$-power values by construction. Moreover, the $G$ principal-block count in \cite[Lemma 3.8]{BroughRuhstorferMaxDefectTwo}, together with $m_\delta$, identifies the same pair on $G,M$ principal height-zero sets using $M$ torus-extension parametrization. Its $G,M$ representations and mixed comparison are unchanged.
$Z(G)=\langle z\rangle$ gives the common quotient for $G,M$. Moreover, global odd-degree characters kill $z$. Source and local characters kill $z$ since $z\in D'$.
The quotient ordinary outer image $A$ has diagonal $2$-part and cyclic field part. The $A$ odd Hall subgroup $C$ is cyclic, with each $C$ line extending with trivial $2$-part. Moreover, field lifts normalize $T$ and $D$. Before quotienting, retain $v^{c-1}$ in negative torus model. By \cite[Corollary 2.4]{BroughRuhstorferMaxDefectTwo}, actual $N_G(D)$ inclusion gives centralizer condition for $G,M$, so odd cyclic covering applies to $C$. Common cochain and line normalization give $\sigma$-fixed extensions. For $C$, uniqueness gives the block relation on $G,M$ for all cyclic coefficients. Moreover, $C$-layers contain all odd tests. Thus $G,M$ satisfy the trace criterion. Their $G,M$ intermediate-block relation follows. The $M$ source relation composes to reach $N_G(D)=D\times K_o$ with unchanged mixed comparison.
\end{proof}

\begin{lemma}\label{lem:B-two-principal-rank-two}
Moreover, let $G=\operatorname{Spin}_5(q)\cong\mathrm{Sp}_4(q)$ with odd $q$ and $D\in\operatorname{Syl}_2(G)$. The $M$ source is toral or uses $K_1,K_2$ rank-one factors. Thus $G$ satisfies the principal $2$-block relation at actual $N_G(D)$. Nonreal cubic characters persist at quaternion $2$-local endpoints. Moreover, $(a,\sigma)$ compensation survives common central quotients.
\end{lemma}
\begin{proof}
For $n=2$, use $\operatorname{Spin}_5(q)\cong\mathrm{Sp}_4(q)$.
When $q\equiv1\pmod8$, use torus source $M$ and normalizer of \cite[Section 5, Case (1)]{RuhstorferSchaefferFryLieTwo}. Its principal $2$-block system uses torus construction. Otherwise $M=(K_1\times K_2)\rtimes\langle s\rangle$ is the source in \cite[Section 5, Case (2)]{RuhstorferSchaefferFryLieTwo}, with
$K_i=\mathrm{SL}_2(q)$ and $s^2=1$ acts by actual block swap. Take $R_i\in\operatorname{Syl}_2(K_i)$, so that
$D=(R_1\times R_2)\rtimes\langle s\rangle$ and
$N_G(D)\leq M$. Tensor rank-one systems at $2$ with one genuine flip. Induce to $M$ by Clifford theory. Then $U=N_M(R_1\times R_2)=N_{K_1}(R_1)\wr C_2$. Each $K_i$ normalizer factor is solvable, so $U$ is solvable. Thus $U$ closed-class relation reaches $N_U(D)=N_M(D)=N_G(D)$.
All coefficients and actual $M$ returns are retained. Moreover, $R_i$ quaternion normalizers retain nonreal cubic characters.

$M$ odd characters are two extensions of
$\mu\otimes\mu$ for an odd-degree $\mu$ of $K_i$. Both actual flip signs yield $B_0(M)$ extensions. For $G$, principal-block range follows by \cite[Remark 3.12 and Lemma 7.2]{BroughRuhstorferMaxDefectTwo}. If $\sigma$ does not fix a global character $\chi$, retain the
diagonal compensation $a$ from this model in actual regular $D$ normalizer. Matched characters are fixed by $t=(a,\sigma)$, acting trivially on odd field quotient $C$. Mixed covering uses common $\mu_t$,
without assuming either character is $\sigma$-fixed alone.
Finally, center element $z$ lies in commutators of quaternion $R_1,R_2$. The torus model uses $z$ as a short-root commutator. Thus $z$ quotient and inflation preserve factors. At $N_G(D)$, mixed functions persist.
\end{proof}

\begin{lemma}\label{lem:B-two-general-levi-source}
Moreover, let $G=\operatorname{Spin}_{2n+1}(q)$ have odd $q$. Let $s\ne1$ label a nonprincipal $2$-block, with $s$ odd semisimple in $G^*$.
\begin{itemize}
\item[(i)] Then $C_{G^*}(s)$ is connected. Its dual $L$ is a proper rational Levi with $b_L=\lambda_sB_0(L)$ as Jordan source and common defect $R\in\operatorname{Syl}_2(L)$.
\item[(ii)] Moreover, for $R$, factor correspondences and Clifford ascent reach $N_L(R)$ via solvable refinement, with common odd $\lambda_s$ and all ordinary coefficients.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $G=\operatorname{Spin}_{2n+1}(q)$ with $q$ odd, and let a
nonprincipal $2$-block have odd semisimple label
$s\in G^*=\mathrm{PSp}_{2n}$. If $s$ has order $m$, its two lifts
to $\mathrm{Sp}_{2n}$ differ by $-I$, and exactly one has
$m$th power $1$. Write $y$ for this lift. Uniqueness makes $y$ Frobenius-stable whenever $s$ is.
If a geometric element centralizes $s$, its lift sends $y$ to
$y$ or $-y$. $-y$ has even order, while $y$ has odd order. Thus $-y$ is not conjugate to $y$. Therefore $C_{G^*}(s)$ is the central quotient of
$C_{\mathrm{Sp}_{2n}}(y)$ and is connected.
This $y$ has no $(-1)$-eigenspace, and its
$1$-eigenspace is symplectically nondegenerate. Other $y$ eigenvalues occur in reciprocal $y$ packets, giving $C_{G^*}(s)^F$ general-linear or unitary factors.
For $s\ne1$, some $y$ packet is nonempty, giving residual rank $a<n$ in the symplectic factor. The dual $F$-stable Levi
$L\leq G$ is proper with root factors $B_a$ and $A$. By \cite[Proposition 1.5.2]{EnguehardJordanBlocks}, whose Mackey hypothesis holds for $G$ by \cite{BonnafeMichelMackey}, the Jordan source is $b_L=\lambda_sB_0(L)$ and a common defect group is
$R\in\operatorname{Syl}_2(L)$.

(ii) Take $K=[\mathbf L,\mathbf L]^F$, the $F$-fixed points of $[\mathbf L,\mathbf L]$. It is simply connected, so $K$ is the direct product of $\operatorname{Spin}_{2a+1}(q)$, omitted if $a=0$, and the special factors $K_i$ of linear or unitary type. Moreover, $L/K$ is abelian, although $K$ may differ from $L'$ in small cases. The embedding in $G$ retains actual $F$ signs, Clifford norm and $L$ common-center returns.
For each $K$ factor, use its principal-$2$ correspondence. Rank induction covers residual $B_a$, while Section~\ref{sec:a-two-regular} treats $A$ rank-one, linear and unitary $K$ factors with their regular fibres. Tensor $L$ systems in the actual embedding. Then $U=N_L(R\cap K)$ arises by Clifford induction, retaining $L/K$ ordinary fibers. Put
$D_0=R\cap K$ and let $R_i$ be its components in the factors
$K_i$. Each quotient $N_{K_i}(R_i)/R_i$ has odd order, hence solvable. The $L/K$ extra diagonal quotient is abelian and $C_L(K)$ is toral. Thus $U/D_0$ and hence $U$ are solvable. Closed-class refinement gives $N_U(R)=N_L(R)$. Finally tensor the same odd line $\lambda_s$ on both sides. If $\lambda_s$ does not extend, retain $\lambda_s(k_{a,b})$ as section factor. Thus $N_L(R)$ receives odd determinant line and all $L$ ordinary coefficient spaces.
\end{proof}

\begin{lemma}\label{lem:B-two-general-jordan-transfer}
For $G,L,R$ in Lemma~\ref{lem:B-two-general-levi-source}, retain Jordan complex $\mathcal C$ and the associated source pair.
\begin{itemize}
\item[(i)] $\Delta R$-Brauer and global $\mathcal C$ arrows give the block relation at $N_G(R)$ with actual diagonal-field action. For $I$ intermediate, all coefficients retain mixed comparison.
\item[(ii)] $W\leq Z(G)$ is the actual common kernel. Moreover, $W$ quotient retains both relations at $N_{G/W}(R/W)$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $\mathcal C$ be the Jordan splendid complex for $(G,B)$ and
$(L,b_L)$. The $\mathcal C$ global top bimodule sends $(G,B)$ to $(L,b_L)$ on the upper arrow. For $\Delta R$, apply Brauer construction to the same $\mathcal C$ and induce its block components to $N_G(R),N_L(R)$, the actual normalizers. Thus $\mathcal C$ gives
\[
 \begin{array}{ccc}
 \Irr_0(G,B)&\longleftrightarrow&\Irr_0(L,b_L)\\
 \downarrow&&\downarrow\\
 \Irr_0(N_G(R),B_R)&\longleftrightarrow&\Irr_0(N_L(R),b_R).
 \end{array}
\]
The right edge is from $L$ to $N_L(R)$. The left edge to $N_G(R)$ composes the other arrows. For $R$, degree formulas preserve height, while $G,L$ Clifford fibers retain regular parents at $N_G(R)$ and $N_L(R)$. No inclusion $C_G(R)\leq L$ is used.

In odd characteristic, type $B$ has no independent $G$ graph direction. For graph identity on $G$, \cite[Proposition 5.7 and Theorems 5.8 and 5.11]{RuhstorferJordan} give genuine $F$ and regular-Levi diagonal actions on $\mathcal C$ Morita data. Graph-order condition is $1$, including at $\ell=2$. Work in the actual regular embedding
$G\leq\widetilde G=\mathrm{GSpin}$ with
$\widetilde L=LZ(\widetilde G)$. Moreover, Let $\mathcal V$ be the product variety. The $F$ action cyclically shifts $\mathcal V$, while diagonal $\widetilde L$ uses matching matrices on both sides. $\nu(c)=c^2$ gives Clifford norm on central $c$. Moreover, section returns $k_{a,b}$ and diagonal-field cross relations are $\widetilde G$ elements. An element moving $B$ is transported over full orbit $\mathcal O_B$ before taking inertia.

For ordinary intermediate $I$ and inverse-factor coefficient $f$, tensor the source identity with integral $\mathcal C$ crossed-product Morita data. The common $\Delta R$-Brauer complex supplies actual correspondent. On $\mathcal C$, constant-coefficient change sends $e_s$ to $e_{s^{2^j}}$ and commutes with parabolic maps, $F$ shift and $\widetilde L$ diagonal action. The centralizers of $s$ and $s^{2^j}$ agree, so the same
$L$ and root decomposition persist. On $P_o$, the entire ordinary Sylow $2$-subgroup, both comparisons agree after every $L$ return, realized in $\widetilde G$.
The ratio $r_a$ is a genuine ordinary character with $r_a|_{P_o}=1$. Hence $r_a$ has odd-order image. The common $\Delta R$ Brauer object yields residue $1$, so odd-root reduction injectivity gives $r_a=1$. Transport $\lambda_s$ and its regular parents through full $L$ Clifford fibers. Do not assume $b_L$ fixed by principal-block Frobenius normalization.

(ii) $W\leq Z(G)$ is the actual common kernel. The $W$ scalar is common on $G,N_G(R)$ sides. In particular, $W=1$ for faithful Spin characters. For cyclic $W\ne1$, choose an odd lift $x$ of an odd quotient test. Since $\Aut(W)$ is a $2$-group, $x$ fixes $W$. If $x$ is trivial on $R/W$, its action belongs to a $2$-subgroup of $\Hom(R/W,W)$. Thus odd-order $x$ centralizes $R$. Under $W$, trace tests and all coefficients descend. $N_{G/W}(R/W)=N_G(R)/W$ is actual. Thus trace criterion gives $2$-block relation for descended pair at $N_{G/W}(R/W)$.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:B-two-block-source-systems} for $G$.
(i) The principal $2$-block relation at $N_G(D)$ follows from Lemmas~\ref{lem:B-two-principal-torus-labels}, \ref{lem:B-two-principal-odd-traces} and~\ref{lem:B-two-odd-cyclic-covering}. Moreover, $n=2$ source in Lemma~\ref{lem:B-two-principal-rank-two} is used in $G$ factor construction.

(ii) The $s$-source and its $L$ Jordan/Brauer transport follow for $s$ by Lemmas~\ref{lem:B-two-general-levi-source} and~\ref{lem:B-two-general-jordan-transfer}.

(iii) For $W\leq Z(G)$ a common kernel, Lemmas~\ref{lem:B-two-principal-odd-traces} and~\ref{lem:B-two-general-jordan-transfer} preserve $G$ paired models and all coefficients.
\end{proof}

\section{Sources at odd primes}\label{sec:B-parameters}

\begin{remark}\label{rem:B-symbol-source-notation}
Let $q=p^f$, and let $\ell$ be an odd prime not dividing $q$.
Put $d=\operatorname{ord}_{\ell}(q)$. Then
$e=\operatorname{ord}_{\ell}(q^2)=d/(d,2)$. Take
$\varepsilon=1$ for odd $d$ and $\varepsilon=-1$ for even $d$,
and write $A=v_\ell(q^e-\varepsilon)$. For the symbol calculation
let $G_n=\mathrm{SO}_{2n+1}(q)$ or $\mathrm{Sp}_{2n}(q)$, and let
$\Sigma$ be a symbol of rank $n$ and odd defect. Its relevant core
$\kappa$ is the $e$-hook core for $\varepsilon=1$ and the
$e$-cohook core for $\varepsilon=-1$. Put
$c=\operatorname{rank}(\kappa)$, $w=(n-c)/e$ and
$N=\lfloor n/e\rfloor$, with no restriction $c<e$. Accordingly, fix the core colors of $\Sigma$, whose quotient is a
$2e$-multipartition $\Lambda$ of total size $w$. Denote its
character of $C_{2e}\wr\mathfrak S_w$ by $\eta_\Lambda$. When
$w=0$, use its trivial character.

The $B,C$ block-core identification in
\cite[Assumption 2.1.2 and Proposition 2.1.7]{EnguehardJordanBlocks}
applies at $\ell=3$ and for even $q$.
Moreover, \cite[Theorem 6.7]{MalleRobinsonSimpleModules} records
the relative group as $C_{2d}\wr\mathfrak S_w$ for odd $d$ and
$C_d\wr\mathfrak S_w$ for even $d$. Both are
$C_{2e}\wr\mathfrak S_w$. For ordinary $G_n$ Harish--Chandra parameters use \cite[Section 3]{BroueMalleMichel}. Its large-$\ell$ block results are not extended to $\ell=3$.
\end{remark}

\begin{proposition}\label{prop:B-arbitrary-core-height}
For $\rho_\Sigma$, its degree and block height satisfy
$v_{\ell}(\rho_\Sigma(1))
 =A(N-w)+v_{\ell}(N!)-v_{\ell}(w!)+v_{\ell}(\eta_\Lambda(1)),\allowbreak{}$ $h_{B_\kappa}(\rho_\Sigma)=v_{\ell}(\eta_\Lambda(1)).$
The core character $\rho_\kappa$ has defect zero for residual $G_c$, even when $c\geq e$.
\end{proposition}
\begin{proof}
The factors $q^{2i}-1$ in $|G_n|$ contribute to its
$\ell$-part exactly when $e\mid i$. The odd-prime valuation
formula gives $v_\ell(q^{2em}-1)=A+v_\ell(m)$ and hence
$v_\ell(|G_n|)=AN+v_\ell(N!)$. The additional powers of $q$ and
$2$ in the symbol degree are $\ell$-units, including when $q$ is
even.
If $\varepsilon=1$, then $d=e$ is odd. Hooks contribute exactly at $em$, with contribution $A+v_{\ell}(m)$. Cross-row cohooks are prime to $\ell$. Therefore split each row into its $e$ residue-class runners. Removing an $e$-hook moves one bead on its $e$-runner by one position. Flushing yields $\kappa$, and the hooks of $\Lambda$ correspond to bead--gap pairs.

For $\varepsilon=-1$, use the crossed runners of \cite[Lemma 4.23]{GMdraft}. For $0\leq u<e$ and $\tau\in\{0,1\}$ set
$v\in B_{u,\tau}\;\Longleftrightarrow\;
 u+ev\text{ lies in row }\tau+v\pmod2\text{ of }\Sigma.$
An $e$-cohook removal changes $u+ev$ to $u+e(v-1)$ in the other row. Thus $v\mapsto v-1$ on that runner. For $m$ the bead--gap distance, even $m$ yields a same-row hook. Odd $m$ gives a cohook, with common factor
$q^{em}-(-1)^m,\;
 v_{\ell}\bigl(q^{em}-(-1)^m\bigr)=A+v_{\ell}(m).$
Equivalently, same-row lengths are $2er$ and cross-row lengths are $e(2r+1)$. Thus flushing gives $\kappa$ and the displacement partitions give $\Lambda$. A common beta-set shift leaves $\Lambda$ hooks unchanged. The display changes. Thus $\ell$-valuations in the denominator give
$Aw+\sum_{H\in\operatorname{Hooks}(\Lambda)}v_{\ell}(|H|)
 =Aw+v_{\ell}(w!)-v_{\ell}(\eta_\Lambda(1)),$
using $\eta_\Lambda(1)=w!/\prod_H|H|$. Subtracting this
denominator valuation from $v_\ell(|G_n|)$ gives the degree formula for $\rho_\Sigma$. Moreover, classification gives a defect group
$D=(C_{\ell^A})^w\rtimes P,\; P\in\operatorname{Syl}_{\ell}(\mathfrak S_w),
 \; |D|=\ell^{Aw+v_{\ell}(w!)}.$
Substituting the classified $D$ into $h_{B_\kappa}(\rho_\Sigma)
=v_\ell(\rho_\Sigma(1))-v_\ell(|G_n|)+v_\ell(|D|)$ cancels the $A$-terms and factorial terms, giving the $\rho_\Sigma$ height. For $\kappa$, no relevant hook or cohook contributes.
$v_{\ell}(\rho_\kappa(1))
 =A\lfloor c/e\rfloor+v_{\ell}(\lfloor c/e\rfloor!)
 =v_{\ell}(|G_c|).$
Thus $\rho_\kappa$ has defect zero for $G_c$.
\end{proof}

\begin{lemma}\label{lem:B-core-bound-relative-fields}
In Proposition~\ref{prop:B-arbitrary-core-height}, the height of $\rho_\Sigma$ is zero exactly when $\ell\nmid\eta_\Lambda(1)$. Moreover, its stronger prime-to-$\ell$ degree condition also requires $c<e$. The common $\rho_\kappa$ tensors unchanged to both sources. Since $2e\mid\ell-1$, the relative coefficients for $C_{2e}\wr\mathfrak S_w$ are $\mathcal H_\ell$-fixed. The Spin and field returns $\mathcal R$ remain in their actual operators.
\end{lemma}
\begin{proof}
For $\rho_\Sigma$, height zero means
$\ell\nmid\eta_\Lambda(1)$. Since $N=w+\lfloor c/e\rfloor$, the
stronger condition $\ell\nmid\rho_\Sigma(1)$ also forces $N=w$,
equivalently $c<e$. This $c<e$ bound applies to full-Sylow $\ell'$-degree cases, not arbitrary blocks. The $G_n$ proposition treats unipotent characters, whereas nontrivial $\ell$-elements $t$ in semisimple labels occur below. The $G_n$ canonical source uses $\rho_\kappa$ with trivial characters on $T$, the active-torus product. For both $\mathcal M$ models, use identical matrices for $\rho_\kappa$. Their field/Galois operators coincide on $\mathcal M$. For $\rho_\kappa$, the factor sets and comparison functions $\mathcal F$ are common tensor factors in $\mathcal M$. Defect zero for $\rho_\kappa$ does not make these functions $1$. For a central-product Levi $L$, first match its central character in $\mathcal M$ before quotienting.

For odd $q$, put $X=\mathrm{SO}_{2n+1}(q)$ and
$H=\Omega_{2n+1}(q)$, and let $\nu$ be the nontrivial linear
character of $X/H$. Tensoring by $\nu$ sends
$\mathcal E_\ell(X,1)$ to $\mathcal E_\ell(X,-I)$. Since
$\ell$ is odd, the $\ell'$-labels $1$ and $-I$ differ, and
$\nu$ moves the unipotent block $B$. By \cite[Lemma 4.27]{GMdraft}, the $X/H$ index-two argument identifies block algebras $\mathcal OHb$ and $\mathcal OXB$, and $X$ restriction to $H$ preserves defect and height. The $H$ cover
$\operatorname{Spin}_{2n+1}(q)\to H$ has central kernel of order $2$,
which is invertible in $\mathcal O$. Its trivial-central component gives $\mathcal OHb$. Thus unipotent characters lie in the $H$ component. The calculation passes from $H$ to the usual unipotent block of $\operatorname{Spin}_{2n+1}(q)$. Faithful central characters $\theta$ elsewhere retain separate Clifford data.
For $q$ even, use the finite isomorphism
$B_n(q)\cong\mathrm{Sp}_{2n}(q)$. Also $2e\mid\ell-1$. If $d$
is odd, then $d\mid\ell-1$ and $(\ell-1)/d$ is even, while for
even $d$ we have $2e=d$. For each relative character $\eta_\Lambda$, cyclic lines and $\mathbb Q$-Specht models give a model over $\mathbb Q(\mu_{2e})$. Hence $\eta_\Lambda$ is $\mathcal H_\ell$-fixed. For $\operatorname{Spin}_{2n+1}(q)$, actual lifts and field returns retain $2$-power or field-period roots in $\mathcal M$ matrices.
\end{proof}

\begin{lemma}\label{lem:B-characteristic-wreath-base}
Let $\ell\geq3$, $A\geq1$, and let the $\ell$-subgroup
$P\leq\mathfrak S_w$ act faithfully by coordinate permutations on
$Q=(C_{\ell^A})^w$. In $D=Q\rtimes P$, the subgroup $Q$ uniquely attains maximal abelian order $|Q|$. Thus $Q$ is characteristic in $D$ and $C_D(Q)=Q$. The product $\prod_iD_i$ of such groups also works for $A_i,w_i$ varying.
\end{lemma}
\begin{proof}
For the proof, let $H\leq D$ be abelian, and let $\Pi$ be its image in $P$.
Write $o$ for the number of $\Pi$-orbits on the $w$ coordinates.
Since $Q$ is abelian, a lift of $\pi\in\Pi$ acts by conjugation on
$Q$ as the permutation $\pi$. Thus $H\cap Q\leq Q^\Pi$, and
$|H\cap Q|\leq\ell^{Ao}$. The orbit lengths are
$\ell^{j_1},\ldots,\ell^{j_o}$, because $\Pi$ is an
$\ell$-group. Faithfulness of $\Pi$ on their union gives
$v_{\ell}(|\Pi|)\leq\sum_{a=1}^o v_{\ell}((\ell^{j_a})!)
 =\frac{w-o}{\ell-1}.$
Consequently,
$\log_{\ell}|H|\leq Ao+\frac{w-o}{\ell-1}
 =Aw-\left(A-\frac1{\ell-1}\right)(w-o).$
If $\Pi\ne1$, faithfulness gives $w>o$. Since $\ell\geq3$ and
$A\geq1$, the bound is strictly smaller than $Aw$. This includes
$\ell=3$. If $\Pi=1$, then $H\leq Q$, and equality of orders
forces $H=Q$. Thus $Q$ uniquely attains maximal abelian order $|Q|$ and is characteristic in $D$. Faithfulness also gives
$C_D(Q)=Q$.
For products $\prod_iD_i$, let $o_i$ count the orbits of
the $i$th projection of $\Pi$. The orbit estimates then give
$\log_{\ell}|H|\leq
 \sum_i\left[A_iw_i-\left(A_i-\frac1{\ell-1}\right)(w_i-o_i)\right].$
Any nontrivial projection $\Pi_i$ decreases its summand. No independence of $\Pi_i$ is required. Thus $w_i=0$ is covered.
\end{proof}

\begin{lemma}\label{lem:B-embedded-toral-centralizer}
For unipotent block weight $w$, use Proposition~\ref{prop:B-arbitrary-core-height} and Lemma~\ref{lem:B-characteristic-wreath-base} notation. Hence $Q$, the characteristic toral base, satisfies $N_G(D)\leq N_G(Q)$. Its algebraic centralizer $\mathbf L=C_{\mathbf G}(Q)$ is the residual classical Levi. $\mathbf L$ has active $\mathrm{GL}_1$ or $\mathrm{GU}_1$ tori. For weight $w$, the block torus $\mathbf S$ satisfies $N_G(Q)=N_G(\mathbf S)$.
\end{lemma}
\begin{proof}
Whenever the actual block defect group $D$ has this structure,
the characteristic subgroup $Q$ gives $N_G(D)\leq N_G(Q)$.
This inclusion for embedded $D$ needs no character correspondence. For $V$ use the orthogonal decomposition
\[
 V=V_{\mathrm{core}}\perp V_1\perp\cdots\perp V_w,
 \; \dim V_{\mathrm{core}}=2c+1,\;\dim V_j=2e.
\]
For each $V_j$, the active torus is $\mathrm{GL}_1(q^e)$ for $\varepsilon=1$ and
$\mathrm{GU}_1(q^e)$ for $\varepsilon=-1$. The $j$th coordinate
of $Q$ is the unique Sylow $\ell$-subgroup of its torus. Also, $q$ has order $d$ modulo $\ell^A$. Indeed, modulo
$\ell$ it has order $d$, and $v_\ell(q^d-1)=A$. Also, when $d$ is even,
the other factor $q^e-1$ is an $\ell$-unit. Thus every nontrivial $Q$ weight has the required $q$-Frobenius orbit length. Since $\ell$ is odd, no nontrivial $Q$ weight equals its inverse. Distinct $Q$ coordinates yield distinct characters.

Thus $\mathbf L=C_{\mathbf G}(Q)$ is the residual classical Levi. The $\mathbf L$ orthogonal model has finite-point factors
$\mathrm{SO}_{2c+1}(q)\times\prod_{j=1}^w
 \begin{cases}\mathrm{GL}_1(q^e)&\varepsilon=1,\\
 \mathrm{GU}_1(q^e)&\varepsilon=-1.\end{cases}$
For even $q$, use symplectic core dimension $2c$.
For $\operatorname{Spin}_{2n+1}(q)$, use the inverse-image Levi $\widetilde L$ with rational Frobenius $F$-gluing and Clifford returns.
Let $\mathbf S=Z^\circ(\mathbf L)_{\Phi_d}$ be the weight-$w$
block torus. Then $Q$ is the unique Sylow $\ell$-subgroup of
$\mathbf S^F$, and $C_{\mathbf G}(\mathbf S)=\mathbf L$. An
element of $N_G(Q)$ normalizes $\mathbf L=C_{\mathbf G}(Q)$ and
its characteristic $\Phi_d$ central torus $\mathbf S$. Conversely,
an element of $N_G(\mathbf S)$ normalizes the unique Sylow
$\ell$-subgroup $Q$ of $\mathbf S^F$. Hence
$N_G(Q)=N_G(\mathbf S)$, and the preceding characteristicity
places $N_G(D)$ inside this source normalizer. If $c\geq e$, the torus $\mathbf S$ need not be a Sylow $\Phi_d$-torus of $\mathbf G$. Its active rank equals $w$.
\end{proof}

\begin{proposition}\label{prop:B-embedded-isolated-source-labels}
Let $D$ be an $\ell$-block defect for odd $\ell$, with characteristic toral base $Q$ as in Lemma~\ref{lem:B-characteristic-wreath-base}. Then $N_G(D)\leq N_G(Q)$. In the isolated source realizations below, $L=C_G(Q)$, $N=N_G(Q)$ and $C_N(Q)=L$. Moreover, the source block $B$ over the orbit of $b_L(\lambda)$ is unique and has defect $D$, with $|D|=|Q||W_\lambda|_\ell$. Global and source characters share pairs $(\theta_t,\eta)$ modulo simultaneous $N$-conjugacy.
\end{proposition}
\begin{proof}
For the unipotent source $\mathcal S$, Lemma~\ref{lem:B-embedded-toral-centralizer} gives the $Q$ centralizer and normalizer.
In general series $\mathcal E$, nontrivial $Q$-weight orbits may have multiplicities $u_i>1$. Each orbit has factor $Y_i$ of type $\mathrm{GL}_{u_i}$ or $\mathrm{GU}_{u_i}$. For $Q$, the base lemma applies. The canonical $Y_i$ central-defect representation, actual extension and $\ell$-Brauer data are retained. For semisimple $s$, use the regular parent $\widetilde{\mathbf G}=\operatorname{GSpin}_{2n+1}$ with connected center and write
$G=\widetilde{\mathbf G}^F$ in this subsection. For even $q$, use the finite symplectic group and $Z$, a central torus. By Table 1 of \cite{BroughRuhstorferEquivariantAM}, $s$ is isolated exactly when $C_{\mathbf G^*}(s)^\circ$ lies in no proper Levi. Other $s$ are quasi-isolated with connected centralizer $C_{\mathbf G^*}(s)^\circ$ in a proper Levi. Their $G$ geometric transfer is deferred. For $b=b_G(L,\lambda)$ with semisimple $\ell'$-label $s$, put $Q=Z(L)_\ell$, $N=N_G(L)=N_G(Q)$ and
$W_\lambda=N_G(L,\lambda)/L$. Moreover, the actual rational Levi is $L$. Its common regular central torus $Z$ remains, including its $\ell$-part $Q_0$. Moreover, the residual core rank $c$ is unrestricted. Remove $Z$ and restrict to $\operatorname{Spin}_{2n+1}(q)$ fibers. The isogeny uses a $2$-primary kernel and finite-point index $i$. Thus splitting values $1$ or $2$ preserve the $\ell$-heights. For Spin fibers $\mathcal C$, retain actual diagonal/Galois actions on $\mathcal C$ for later descent.

Section 2 of \cite{BroughRuhstorferEquivariantAM} assumes
$\ell\geq5$. For odd $\ell$, use \cite[Theorem 5.2]{BroughSpathTypeA} and \cite[Assumption 2.1.2 and Theorem 1.4]{EnguehardJordanBlocks}. The former treats good $\ell$ with the stated ${}^3D_4$ exception at $3$. For the classical connected-center parent $\widetilde{\mathbf G}$, the latter gives $\ell$-Jordan block correspondence for $\widetilde{\mathbf G}$ and preserves $b$ heights where stated. The classical $\widetilde{\mathbf G}$ Mackey formula appears in Section 2.2.3. For $s$, its Jordan source gives
$\Irr_0(G,b)\subseteq
 \bigcup_{t\in Z(C_{L^*}(s))_\ell}\mathcal E(G,st).$
For $\ell=3$, the $s$ parameters and central-defect data follow \cite[Assumption 2.1.2 and Proposition 2.1.7]{EnguehardJordanBlocks}. $\mathcal E(G,s)$ uses ordinary Harish--Chandra parameters for $s$ from \cite[Section 3]{BroueMalleMichel}. For $\ell=3$, the inclusion follows within range.

For $s$ isolated, Table 1 gives the center equality $Z(C_{L^*}(s))_\ell=Z(L^*)_\ell$. For rational symplectic factors $H_1,H_2$, active packets are tori of order $q^e-\varepsilon$ and dimension one. For even period $r$, the exchanged pair agrees. For odd $r$, its centralizer packet has order $q^{2e}-1$. The ambient linear/unitary Levi $L$ has relevant central factor $q^e-\varepsilon$. The complementary factor $q^e+\varepsilon$ is an $\ell$-unit. Moreover, the residual symplectic centers $Z_{\mathrm{Sp}}$ and covering corrections $C$ are $2$-primary. The regular torus $Z$ is common to both sides. For $q$ even, the $1$- and $(-1)$-spaces coincide. Remaining reciprocal packets $\mathcal P$ lie in a proper Levi $L'$ of linear or unitary type. Modulo $Z_{\mathrm{sc}}$, the scalar torus, $s=1$.

By \cite[Proposition 2.1.11]{EnguehardJordanBlocks}, the source has central defect $Q$ and canonical character $\lambda$.
The center equality gives
$\Irr(b_L(\lambda))=\{\theta_t=\lambda\widehat t\mid 
 t\in Z(L^*)_\ell\}.$
Moreover, $\widehat t$ is a genuine linear character of $\ell$-power
order. Thus distinct $t$ yield distinct semisimple series, with $|Q|$ members. Thus $\Irr(b_L(\lambda))$ is the source set. For $G$, mixed comparison and descent are separate. $t$ is an $\ell$-element of $G^*$, the symplectic-similitude dual, with multiplier $\mu(t)$. Thus the $\ell$-primary square root $a$ of $\mu(t)$ is unique. Put
$u=a^{-1}t$ in the symplectic group. The element $u$ has odd order, hence no $(-1)$-eigenspace. Its algebraic centralizer is
$C_{\mathrm{Sp}}(u)=\mathrm{Sp}(V_1)\times
 \prod_{\{\alpha,\alpha^{-1}\}}\mathrm{GL}(V_\alpha).$
For Frobenius $F$, arrange the reciprocal factors of $C_{\mathrm{Sp}}(u)$ into rational linear/unitary packets. The $F$-stable Levi and central similitude torus $Z^*$ restore $C_{G^*}(t)$. Moreover, this applies in characteristic $2$. For projective $t$, the unique odd-order lift is $\widetilde t$. Its negative $-\widetilde t$ has even order, so $\widetilde t$ cannot be conjugate to $-\widetilde t$. The central $2$-cover then adds no component for $t$. Thus the $t$ Levi-centralizer assertion in \cite[Lemma 2.2]{BroughRuhstorferEquivariantAM} holds for $t$ of odd order, including characteristic $2$.

By \cite[Propositions 2.3.5--2.3.6]{EnguehardJordanBlocks}, the source argument gives
$\mathcal E(G,st)\cap\Irr_0(b)\subseteq
 \mathcal E(G,(L,\theta_t)),$
and the indicated $d$-Harish--Chandra series lies in $b$.
Twisting by $\widehat t$ preserves $d$-cuspidality. Put
$W_t=N_G(L,\theta_t)/L$. The canonical $\lambda$ is the unique character of $b_L(\lambda)$ trivial on $Q$, so an element stabilizing
$\theta_t$ stabilizes $\lambda$ and $\widehat t$ separately.
Consequently $W_t\leq W_\lambda$. With an ordinary extension map
$\Lambda$, the global and source labels are
$\chi(t,\allowbreak{}\eta)=R_L^G(\theta_t)_\eta,\allowbreak{}\; \eta\in\Irr(W_t),\allowbreak{}$ $\psi(t,\allowbreak{}\eta)=\operatorname{Ind}_{N_{\theta_t}}^N
                  (\Lambda(\theta_t)\eta).$
The source block $B$ covering the $N$-orbit of $b_L(\lambda)$ is
unique, using $Q\unlhd N$ and $C_N(Q)=L$. Moreover, its defect is the same
$D$ as that of $b$, with $|D|=|Q||W_\lambda|_\ell$. Thus $(\theta_t,\eta)$ are taken modulo simultaneous $N$-conjugacy. The ordinary source map remains $\Lambda$.
\end{proof}

\begin{proposition}\label{prop:B-full-t-height}
For isolated parameters $(t,\eta)$ as above,
$h_b(\chi(t,\eta))=h_B(\psi(t,\eta))
 =v_\ell(\bigl(\lvert W_\lambda\rvert/\lvert W_t\rvert\bigr))+v_\ell(\eta(1)).$
Consequently height zero holds exactly when $W_t$ contains a Sylow $\ell$-subgroup of $W_\lambda$ and $\eta$ has $\ell'$ degree. Their global/source $(t,\eta)$ parameterization gives the ordinary bijection.
\end{proposition}
\begin{proof}
For $\chi(t,\eta)$, the degree identity in \cite[Proposition 2.3]{BroughRuhstorferEquivariantAM} uses the $G$ classical Harish--Chandra parameters and the $s$ Jordan degree formula above. It is
$\chi(t,\eta)(1)_\ell
 =\frac{\bigl(\lvert G\rvert/\lvert L\rvert\bigr)_\ell\theta_t(1)_\ell\eta(1)_\ell}{|W_t|_\ell}
 =\frac{|G|_\ell\eta(1)_\ell}{|Q||W_t|_\ell}.$
Indeed, the second uses central defect
$\theta_t(1)_\ell=|L|_\ell/|Q|$. Clifford induction gives the local identity
$\psi(t,\eta)(1)_\ell
 =\frac{|N|_\ell\eta(1)_\ell}{|Q||W_t|_\ell}.$
For $\chi(t,\eta)$, insert the global identity and
$|D|=|Q||W_\lambda|_\ell$ into the height definition. This gives
$v_\ell(\eta(1))+v_\ell(|W_\lambda|)-v_\ell(|W_t|)$. The
calculation for $\psi(t,\eta)$ is identical with $|N|_\ell$ in
place of $|G|_\ell$, and $|Q|$ cancels on both sides. Thus both $h_b(\chi(t,\eta))$ summands are nonnegative. Vanishing means $W_t$ contains a Sylow $\ell$-subgroup of $W_\lambda$ and $\eta$ has $\ell'$ degree. For $N$-conjugacy, the $\chi$ labels come from disjoint $G$ Harish--Chandra series. For $N$, Clifford theory gives local labels $\psi$.
\end{proof}

\begin{lemma}\label{lem:B-primary-color-no-carry}
For an isolated Jordan source, write $W_\lambda=\prod_i(C_{m_i}\wr\mathfrak S_{w_i})$ with $m_i=2e_i\mid\ell-1$. The cyclic phases $C_{m_i}$ act freely on nonzero $\ell$-primary colors. Thus $W_t$ contains a Sylow $\ell$-subgroup of $W_\lambda$ precisely when the base-$\ell$ color multiplicities in each factor $i$ have no carries. Together with $\ell\nmid\eta(1)$, this is the $h_b(\chi(t,\eta))=0$ condition of Proposition~\ref{prop:B-full-t-height}.
\end{lemma}
\begin{proof}
Thus $t\in Z(C_{L^*}(s))_\ell$ does not force height zero. The $W_t$ Sylow condition is required. For isolated $s$, each rational symplectic factor is over $q_i=q$ or $q^2$. Put $e_i=\operatorname{ord}_\ell(q_i^2)$ and
$m_i=2e_i$, and let $w_i$ be its core weight. Then
$m_i\mid\ell-1$ and
$W_\lambda=\prod_i(C_{m_i}\wr\mathfrak S_{w_i})$. This $W_\lambda$ fixes $Q_0$, the common regular central factor. For $C_{m_i}$ on each remaining cyclic $\ell$-coordinate, nonzero colors have trivial $C_{m_i}$ stabilizer. Modulo $\ell$, its reduction already has
order $m_i$, whereas a stabilizer of a nontrivial $\ell$-primary
character $\theta$ acts trivially on its order-$\ell$ quotient. Let
$w_{i,0}$ count the zero color, and let $w_{i,\Omega}$ be the multiplicity of a nonzero $C_{m_i}$-orbit
$\Omega$. Choose $\Omega$ representatives and rotate coordinates. Thus
$W_t=\prod_i\left[(C_{m_i}\wr\mathfrak S_{w_{i,0}})
                  \times\prod_{\Omega\ne0}\mathfrak S_{w_{i,\Omega}}\right].$
As $\ell\nmid m_i$, the index satisfies
$v_\ell(\bigl(\lvert W_\lambda\rvert/\lvert W_t\rvert\bigr))
 =\sum_i\left(v_\ell(w_i!)-\sum_{\Omega}v_\ell(w_{i,\Omega}!)\right),$
where $\Omega=0$ is included. Write $s_\ell(a)$
for the sum of the base-$\ell$ digits of $a$. By Legendre's formula, the $i$ summand is
$\frac{\sum_\Omega s_\ell(w_{i,\Omega})-s_\ell(w_i)}
      {\ell-1}.$
It vanishes exactly when $w_i=\sum_\Omega w_{i,\Omega}$ has no carries. Thus $W_t$ contains a Sylow of $W_\lambda$ exactly when each $i$-factor has no carries, while $\ell\nmid\eta(1)$ is required for height zero. For $t$, actual field/Galois powers on $\ell$-primary colors are retained. Moreover, $m_i\mid\ell-1$ fixes relative $C_{m_i}$ label values, but not $t$ values.
For $t$, use one canonical source extension $\Lambda_0$. The next step retains $L\cap V$, the actual intersection with representatives $V$.
\end{proof}

\begin{lemma}\label{lem:B-odd-primary-extension}
Now suppose $L\unlhd N=LV$, with $H=L\cap V$ a $2$-group, and let
$\tau$ be an $\ell$-power-order linear character of $L$, where
$\ell$ is odd. Write $V_\tau=V\cap N_\tau$. Then
$\tau^+(lv)=\tau(l)$ for $l\in L$ and $v\in V_\tau$ defines
a genuine $\ell$-primary extension of $\tau$ to $N_\tau$. If
$(N_\tau/L)^{\mathrm{ab}}$ has $\ell'$ order, it is the unique
$\ell$-primary extension.
\end{lemma}
\begin{proof}
The character $\tau$ kills the $2$-group $H$. If $lv=l'v'$, then
$l^{-1}l'=vv'^{-1}\in H$, so both give the same $\tau$-value. Since $V_\tau$ fixes $\tau$, the product of $l_1v_1$ and
$l_2v_2$ has value
$\tau(l_1(v_1l_2v_1^{-1}))=\tau(l_1)\tau(l_2)$. Thus $\tau^+$
is multiplicative. Moreover $N_\tau=LV_\tau$, because $\tau$ is invariant under inner conjugation by $L$. The extension $\tau^+$ is the unique extension trivial on $V_\tau$. If
$(N_\tau/L)^{\mathrm{ab}}$ has $\ell'$ order, any two $\ell$-primary extensions differ by $1_{N_\tau/L}$.
\end{proof}

\begin{proposition}\label{prop:B-relative-source-and-torsor-transport}
For odd $\ell$, use the preceding source.
\begin{itemize}
\item[(i)] For odd $q$, use actual Spin lifts. For even $q$, use actual packet lifts. With $\Lambda_t$ primary extensions, these give the relative $W_\lambda$ character map \eqref{eq:B-relative-wreath-character-map}. For $\Lambda_t$, retain core, phase, permutation and $\phi$, the field returns.
\item[(ii)] For $\mathcal A$, the common associated pair, let $\Xi$ be a covering-extension map. Suppose $\Xi$ is equivariant for quotient lines $\nu$ and the mixed stabilizer $I$, and preserves the actual Brauer anchor $\beta$. Then $\Xi$ restricts to every ordinary intermediate group $J$ and every inverse-factor coefficient on $\mathcal A$.
\end{itemize}
\end{proposition}

\begin{lemma}\label{lem:B-relative-packet-extensions}
For odd $\ell$ in type $B$, use the preceding source.
\begin{itemize}
\item[(i)] For odd $q$, specified Tits lifts have their actual $L$ intersections and $W_\lambda$ wreath actions. For even $q$, packet realizations have their actual $L$ intersections and $W_\lambda$ wreath actions.
\item[(ii)] For $\theta_t$, canonical $\lambda$ source operators and the primary line $(\widehat t)^+$ define $\Lambda_t$, a genuine extension of $\theta_t$ retaining the original comparison.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For odd $q$, use actual Tits representatives from \cite[Sections 8--9]{BroughRuhstorferEquivariantAM}. The $A_1$ exceptional source uses $V',H'$ in Table 1. For other $L$ cases use its Remark 9.11. For each $L$, the actual intersection with $V$ or $V'$ is a $2$-group. Include $Z$ in $L$ and retain Spin-side lifts in $G$. No formal direct product replaces $G$.
For even $q$, the unipotent source uses positive packets $\mathbb F_{q^e}\oplus\mathbb F_{q^e}$ with trace pairing, $q$-Frobenius and interchange $\iota$ of the two halves. Since $e$ is odd, these give $C_{2e}$. A negative packet is $\mathbb F_{q^{2e}}$ with alternating form $B(x,y)=\operatorname{Tr}_{q^{2e}/q}(xy^{q^e})$. Its norm-one torus $T$ and $q$-Frobenius preserve $B$ and give $C_{2e}$ again. Moreover, packet permutations $\mathfrak S_w$ give the wreath action. The Chevalley $2$-kernel vanishes in characteristic $2$. These $C_{2e}$ packet rotations remain distinct from $\varphi$, the field operator at defining prime $p$. Moreover, its full period $r_\varphi$ is retained.

(ii) For odd $q$, take the ordinary extension $\Lambda_\lambda$ from \cite[Corollary 9.9 and Remark 9.11]{BroughRuhstorferEquivariantAM}. For the relevant $G$, use the regular-lift construction of $\lambda$ before Lemma 4.8. For even $q$, both source models $\mathcal M$ use the common core $\rho_\kappa$. Tensor with active-torus characters of $T_{\mathrm{act}}$. Use the same canonical $\lambda$ operators throughout. For even $q$, Section~\ref{sec:B-even} builds $\lambda$ operators for the unipotent source. For $q$ odd, Sections~\ref{sec:B-weil}--\ref{sec:B-case1} compute the $G$ Weil, negative-period and toral comparisons. $t$-adjunction retains their comparison function. Since $\theta_t=\lambda\widehat t$ stabilizers fix $\lambda$ and $\widehat t$ separately, define $\Lambda_t=(\Lambda_\lambda|_{N_{\theta_t}})((\widehat t)^+|_{N_{\theta_t}})$. This is a genuine extension of $\theta_t$, using
the same $\Lambda_\lambda$ for every $t$.
\end{proof}

\begin{lemma}\label{lem:B-relative-primary-field-returns}
Moreover, with $\Lambda_t$ from Lemma~\ref{lem:B-relative-packet-extensions}, use actual $W_t$ and field/section conventions.
\begin{itemize}
\item[(i)] The $\ell$-primary colour extension is unique on $W_t$ and adds no extra $t$ comparison. Moreover, Spin fibers $\mathcal C$ retain their separate qualification.
\item[(ii)] $\mathcal L$, the global/local line model for $f$, preserves actual field returns, including when $\ell\mid f$, and agrees with $t$ lower-rank/source transports.
\end{itemize}
\end{lemma}
\begin{proof}
(i) $W_t$ is the displayed color product. For $a\geq2$, the abelianization of
$C_m\wr\mathfrak S_a$ is $C_m\times C_2$. Commutators with
coordinate permutations identify the $a$ base coordinates, while $\mathfrak S_a$ contributes its sign. For $a=1$ the
abelianization is $C_m$, and for $a=0$ it is trivial. The $\mathfrak S_a$ factors contribute at most $C_2$. Since
$m\mid\ell-1$ and $\ell$ is odd, $W_t$ has no nontrivial
$\ell$-primary quotient line. By Lemma~\ref{lem:B-odd-primary-extension}, $(\widehat t)^+$ restricts to $N_{\theta_t}$ as the unique $\ell$-primary extension of $\widehat t$.

Let $h=(a,\sigma)$ fix the marked canonical source and
$\theta_t$. It fixes $\widehat t$, so the $h$-transform of
$(\widehat t)^+$ is another $\ell$-primary extension of $\widehat t$. Uniqueness gives $((\widehat t)^+)^h=(\widehat t)^+$,
and $a$ need not preserve the section. If
$\Lambda_\lambda^h=\nu_h\Lambda_\lambda$, it follows that
$\Lambda_t^h=(\nu_h|_{W_t})\Lambda_t$. The canonical $\nu_h$ comparison comes from Sections~\ref{sec:B-even} and \ref{sec:B-weil}--\ref{sec:B-case1}. Thus $t$ adds no comparison function. Keep $\nu_h$ rather than force $1$.
The equality $h(v)=l_{h,v}v_h$ records the section return. Thus $\beta_h(vL)=\sigma(\widehat t(l_{h,v}))$. It has $\ell$-power order and is trivial on $W_t$ by abelianization. The calculation applies to $W_t$, the regular-parent color product in $G$. Spin fibers $\mathcal C$ retain their separate descent. For index-$2$ subgroup $W'$ of a wreath group, an $\ell$-primary quotient may occur. For $X$ such a quotient, retain $\beta_h$ for general sources.

(ii) The field period $f$ may be divisible by $\ell$. Let $I_f$ denote the full inertia quotient. For $I_f$, avoid ordinary-source uniqueness. For $K$, the dual Levi corresponding to $C_{G^*}(t)$, use a common restriction in \cite[Proposition 4.42]{GMdraft}. The $K$ central parameter $t\in Z(K^*)$ defines a genuine $\ell$-primary line $\tau_K$ of $K$. For $K$, take $A_K=KB_K$, with $J=K\cap B_K$ and $A_K/K\cong B_K/J$. Choose an associated projective model $T$ for $\tau_K$ on $A_K$, of dimension $1$. Then set $T_{\mathrm{loc}}=T|_{B_K}$. Both models share quotient factor set $\alpha$ and common-centralizer scalar $c$.
If $T^h=\mu_hT$, restriction gives
$T_{\mathrm{loc}}^h=(\mu_h|_{B_K/J})T_{\mathrm{loc}}$. A field
relation $a^f=v$ consequently has the same actual return
$T(a)^f/T(v)$ on both sides, including when $\ell\mid f$.

When $J$ is the Levi-normalizer source in $K$, the restriction $\tau_K|_J$ is the extension in Lemma~\ref{lem:B-odd-primary-extension}, hence $\ell$-primary. Its restriction to $L$ is $\widehat t$, and uniqueness applies to the actual $W_t$. Thus the full-field model uses $\Lambda_t$. For an untwisted pair $P,P'$ of $K$, tensor with $T,T_{\mathrm{loc}}$, respectively. Their equal factor sets $\alpha_P$, scalars $c_P$ and mixed functions $\nu_{P,h}$ acquire identical factors. Thus $\gamma$, ordinary inverse-factor coefficients, do likewise. $(P,P')$ uses tensor/Clifford methods from \cite[Section 2]{Feitdraft}, \cite[Corollary 2.5]{GMdraft}.
If $t$ is central in $G^*$, use the global genuine line $\tau_G$ and its restriction. Otherwise $K$ is proper. The $K$ lower-rank canonical system applies. The $A$ linear/unitary systems at $q$ come from Sections~\ref{sec:linear} and \ref{sec:unitary}. For $\nu_h$, the computation follows below. For even $q$, compose with \eqref{eq:B-even-actual-defect-normalizer}. For odd $q$, use \eqref{eq:B-A1-source-final-DGN-step} for the $G$ nonlinear source, and \eqref{eq:B-toral-whole-source-corner} for the $G$ toral source. Section~\ref{sec:B-spin} carries them through $\mathcal C$, the Spin fibres.
\end{proof}

\begin{lemma}\label{lem:B-relative-wreath-colour-labels}
Let $\ell$ be odd, $m\mid\ell-1$, $W=C_m\wr\mathfrak S_w=A\rtimes\mathfrak S_w$ with $A=C_m^w$, and $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$. Then
\begin{itemize}
\item[(i)] The actual normalizer is $N_W(P)=C_A(P)\rtimes N_{\mathfrak S_w}(P)$. Restriction bijects $\Irr(A)^P$ with $\Irr(C_A(P))$ equivariantly. For $\kappa\in\Irr(A)$ with colour multiplicities $w_a$, its inertia is $A\rtimes\prod_a\mathfrak S_{w_a}$.
\item[(ii)] The symmetric core-tower maps $F_a$ give colour/Specht $\eta_a$ labels with equivariant transports.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $w$ arbitrary, put $W=C_m\wr\mathfrak S_w=A\rtimes\mathfrak S_w$, where
$A=C_m^w$, $m\mid\ell-1$, and
$P\in\operatorname{Syl}_\ell(\mathfrak S_w)$. Indeed, its actual normalizer is $N_W(P)=C_A(P)\rtimes N_{\mathfrak S_w}(P)$.
Indeed, if $a\pi$ normalizes $P$, then $\pi$ normalizes $P$ and
$ap(a)^{-1}=1$ for every $p\in P$, since $P\cap A=1$. Thus
$a\in C_A(P)$. Conversely, the same relations apply. For $P$ with $o$ orbits, $C_A(P)\cong C_m^o$ is diagonal on the $P$ orbits. A $P$-fixed $\kappa\in\Irr(A)$ is constant on each $P$ orbit, and conversely. If an orbit $O$ has size $\ell^j$,
restriction of its color $\kappa_O$ to the diagonal gives
$\kappa_O(x)^{\ell^j}=\kappa_O(x)$, since $m\mid\ell-1$.
Restriction therefore bijects the $P$-fixed colors with
$\Irr(C_A(P))$, compatibly with $N_{\mathfrak S_w}(P)$. This $\kappa$ identity holds over the character field $K_{\mathrm{ch}}$. It commutes with unit powers of $\kappa$ and coordinate/factor transports. Moreover, $\mathcal H_\ell$ fixes $\mu_m$. These $W$-source transports are geometric. For $\kappa$, let $w_a$ be the multiplicity of
$a\in\Irr(C_m)$ and put $S_\kappa=\prod_a\mathfrak S_{w_a}$.
The formula $\kappa^+(x\pi)=\kappa(x)$ gives a genuine linear
extension to $A\rtimes S_\kappa$. Consequently, the irreducible characters of $W$ have the form
$\chi(\kappa,\boxtimes_a\eta_a)
 =\operatorname{Ind}_{A\rtimes S_\kappa}^W
      (\kappa^+\boxtimes_a\eta_a),
 \;\eta_a\in\Irr(\mathfrak S_{w_a}),$
and have degree
$\chi(\kappa,\boxtimes_a\eta_a)(1)
=(w!/\prod_a w_a!)\prod_a\eta_a(1)$. This degree is prime to
$\ell$ precisely when the sum of the $w_a$ has no base-$\ell$
carries and every $\eta_a(1)$ is prime to $\ell$. For this degree, write $w=\sum_jb_j\ell^j$ and $w_a=\sum_jb_{a,j}\ell^j$. Thus the no-carry condition is $\sum_ab_{a,j}=b_j$ for each $j$. Assign
$b_{a,j}$ of the $P$-orbits of length $\ell^j$ to color $a$.
Then $P\leq S_\kappa$ and $P=\prod_aP_a$, where
$P_a\in\operatorname{Syl}_\ell(\mathfrak S_{w_a})$. Assignments with the same $b_{a,j}$ are identified by the permutation normalizer $N_{\mathfrak S_w}(P)$.

(ii) For each $a$, use the ordinary core-tower map $F_a$ given by $\Irr_{\ell'}(\mathfrak S_{w_a})\xrightarrow{F_a}
\Irr_{\ell'}(N_{\mathfrak S_{w_a}}(P_a))$ fixed in the alternating
and type-$A$ constructions. Let $r=w_a\bmod\ell$, with
$0\leq r<\ell$. The $\ell$-core of an $\ell'$-degree character
has size $r$. The zeroth core $\kappa_a$ is retained by $F_a$. Its positive tower levels map to $N_{\mathfrak S_{w_a-r}}(P_a)$ on remaining letters. The normalizer is
$N_{\mathfrak S_{w_a}}(P_a)=
\mathfrak S_r\times N_{\mathfrak S_{w_a-r}}(P_a)$, whose full-defect blocks keep the $\mathfrak S_r$ character label.
Global $\mathbb Q$ Specht models and local $\mathbb Q(\mu_{\ell-1})$ elementary Frobenius models are fixed by $\mathcal H_\ell$. Natural coordinate transport on $\mathfrak S_{w_a}$ is inner. For centerless $\mathfrak S_{w_a}$, use \cite[Lemma 6.1]{ChenReduction} on fixed labels/stabilizers. For $w_a\leq2$, use the abelian identity. For remaining $w_a$, use \cite[Remark 5.5]{ChenReduction} in small solvable cases. Equal $\mathfrak S_{w_a}$ factors use genuine tensor permutations. For $\mathfrak S_6$, coordinate transport is inner.
\end{proof}

\begin{lemma}\label{lem:B-relative-wreath-map-brauer}
For $\kappa$, use canonical color extensions and the $F_a$ core-tower maps from Lemma~\ref{lem:B-relative-wreath-colour-labels}.
\begin{itemize}
\item[(i)] The $\Omega$ map \eqref{eq:B-relative-wreath-character-map} is equivariant. For $W$, it is a bijection. The actual $W$ phase/permutation, central scalars and $\phi$ field returns remain.
\item[(ii)] Moreover, the $\kappa$ Brauer idempotents, symmetric corners and $R$ upper-defect actions preserve the $\mathcal A$ block relation and all $\gamma$ inverse-factor coefficients.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Put $\kappa_C=\kappa|_{C_A(P)}$. By exact restriction, the $\kappa_C$ permutation inertia is
$N_{S_\kappa}(P)=\prod_aN_{\mathfrak S_{w_a}}(P_a)$ inside
$N_{\mathfrak S_w}(P)$. Define
\refstepcounter{equation}\label{eq:B-relative-wreath-character-map}$\Omega\bigl(\chi(\kappa,\boxtimes_a\eta_a)\bigr)
 =\operatorname{Ind}_{C_A(P)\rtimes N_{S_\kappa}(P)}^{N_W(P)}
       \left(\kappa_C^+\boxtimes_aF_a(\eta_a)\right).$
By color restriction and Clifford theory, $\Omega$ is bijective. Its local inertia $C_A(P)\rtimes N_{S_\kappa}(P)$ contains $P$, so its index is prime to $\ell$. The characters
$F_a(\eta_a)$ also have $\ell'$ degree. Thus the map lands in
$\Irr_{\ell'}(N_W(P))$.

The pair in \eqref{eq:B-relative-wreath-character-map} uses $\kappa^+$ globally with chosen symmetric representations $D_a$, and $\kappa_C^+$ locally with $F_a$ partners. For $W$, use the same tensor/induction order $\mathfrak o$ for all quotient coefficients. An interchange $\pi$ uses a $0$-$1$ genuine matrix $T_\pi(v_1\otimes\cdots\otimes v_s)=v_{\pi^{-1}(1)}\otimes\cdots\otimes v_{\pi^{-1}(s)}$. These matrices satisfy $T_\pi T_\rho=T_{\pi\rho}$. Moreover, the $T_\pi$ matrices are Galois-fixed. Multiply $f_i$ symmetric-pair factors, central scalars $c_i$ and mixed functions $\nu_i$ in the same order. On $U$, the common quotient, functions match.

If $\kappa$ moves, carry its common orbit $O_\kappa$ under mixed transport. Use the same $W$ Clifford induction section. A $P$-orbit $O$ of length $\ell^j$ has color value $z$, whose return is $z^{\ell^j}=z$. Thus the local restriction has value $z$ as well. For $x$ common, the central element $(x,\ldots,x)$ has global scalar $\prod_a a(x)^{w_a}$. The local scalar contributes $a(x)$ per $P$-orbit colored $a$. Since every orbit length is $1$ modulo $m$, the scalars coincide. Tensor-place model $\mathcal T$ from \cite[Section 2]{Feitdraft} and comparison model $\mathcal B$ from \cite{GMdraft} are used.

(ii) Since $A$ is an $\ell'$-group, the color idempotent
$e_\kappa=|A|^{-1}\sum_{x\in A}\kappa(x^{-1})x$ is integral.
For $P$-fixed $\kappa$, $\Br_P$ retains the $C_A(P)$ terms and restricted color $\kappa_C$. Its coefficient is $|A|^{-1}$, whereas the
local idempotent $e_{\kappa_C}$ uses $|C_A(P)|^{-1}$. If the
orbit lengths are $\ell^{j_1},\ldots,\ell^{j_o}$, then
$|A|/|C_A(P)|=m^{w-o}$ and
$w-o=\sum_u(\ell^{j_u}-1)$ is divisible by $\ell-1$. Hence
$m^{w-o}\equiv1\pmod\ell$, and the reduced idempotents satisfy
$\Br_P(e_\kappa)=\overline e_{\kappa_C}$. For nonfixed $\kappa$, its nontrivial $P$-orbit sum has Brauer image $0$. Thus only $P$-fixed colors survive.

The genuine $\kappa^+$ identifies the global corner $\mathcal A_g=\mathcal OS_\kappa$, namely $\mathcal O(A\rtimes S_\kappa)e_\kappa\cong\mathcal OS_\kappa$. The local corner $\mathcal A_l=\mathcal ON_{S_\kappa}(P)$ uses $\kappa_C^+$ and $e_{\kappa_C}$. For $\mathcal A_g,\mathcal A_l$, Brauer blocks correspond by the $S_\kappa$ full-defect relation. Use $E$ as common matrix units. $\Omega$ tensors and induces from inertia for $\mathcal A_g,\mathcal A_l$, giving the block correspondence \eqref{eq:B-relative-wreath-character-map}.
For $J$ an ordinary intermediate group, retain $\mathcal A$ and the same corners. If $\omega$ is an outer factor, they share $\mathcal Q$, the twisted quotient algebra. $\zeta$ is any inverse-factor coefficient. On $M_g,M_l$, the symmetric quotient models, $\zeta$ agrees. Thus $J$ has the stated block relation.

For $\ell$-subgroup $R$ above, use its actual $C_m$ color action. The $C_m$ unit-power group satisfies $|\operatorname{Aut}(C_m)|<\ell$, so its $\ell$-subgroups fix color values. The remaining $\ell$-action permutes coordinates or equal factors. $R$-orbits of constant color have $\ell$-power length. For each $R$-orbit, the $\kappa$ restriction and Brauer idempotent calculations apply. $\mathcal A$ retains its upper Brauer data. For $\kappa$ moving, use synchronized Clifford matrix units $E$ and tensor model $\mathcal T$ as in \cite[Theorems 2.19 and 3.3]{ChenHTriples}.
For arbitrary $w$, odd $\ell$ and relative factors $W_t$, use $\Omega$ products with $W_t$ natural color/coordinate transports. The torus $\ell$-base, canonical core representation and nonlinear $A_1$ packets of the actual type-$B$ source retain their own matrices and $\phi$ field returns. The family construction reaches $N_G(D)$.
\end{proof}

\begin{lemma}\label{lem:B-relative-source-phase}
For $q$ odd, the model in \cite[Lemmas 4.23--4.24 and Proposition 4.25]{GMdraft} has $d=4j$ and $e=2j$. For residual rank $c$ and weight $w$ arbitrary, the residual contribution is common. $\eta_q(c_\sigma)^{jw}$ is the exchange-sign ratio. On $I_\sigma$, the field comparison is $\varepsilon_\sigma^{jw}$, where $I_\sigma$ denotes the specified common stabilizer.
\end{lemma}
\begin{proof}
For $q$ odd, use the model in \cite[Lemmas 4.23--4.24 and Proposition 4.25]{GMdraft}, with $d=4j$ and $e=2j$. The faithful series uses symplectic symbol $\Sigma$ of rank $a$ over $q^2$ and a linear or unitary
label $\lambda$ of size $b$, with $n=2a+b$. Let $\Sigma_0$ be
the $j$-cocore of rank $c$, so $a-c=jw$, and keep the same
$\lambda$ on the residual side. Neither $c<j$ nor the
prime-to-$\ell$ degree bound $2c+b<e$ is imposed here.
The $\lambda$ normalization in \cite[Proposition 4.25]{GMdraft} gives global exchange exponent $u(a,\lambda)=a+F_q(\lambda)$
modulo $2$. For $q\equiv1\pmod4$, use
$F_q(\lambda)=(b+K_t)/2$ with
$\operatorname{core}_2(\lambda)=\Delta_t$. For
$q\equiv3\pmod4$, use $F_q(\lambda)=K_b+m_\lambda$. The
quantities $K_t,K_b,m_\lambda$ retain the definitions in \cite{GMdraft}. For $F_q(\lambda)$, the residual source uses identical convention $u_{\mathrm{res}}=c+F_q(\lambda)$, so their difference is
$u(a,\lambda)-u_{\mathrm{res}}=jw$ modulo $2$. Thus $\eta_q(c_\sigma)^{jw}$ is the exchange-sign ratio. On $I_\sigma$, the field comparison is $\varepsilon_\sigma^{jw}$, where $I_\sigma$ denotes the specified common stabilizer.
$w$ active packets carry these phases.

For $w$ active packets, the normalization includes $\kappa_{\mathrm{act}}$ and the identities below.
\[
 k_l^{2e}=z^{e/2},\; \widehat\theta(k_l^2)=\beta=i^{e+1},
 \; \kappa_{\mathrm{act}}=\zeta_8^{w(w+e)},\;
 \nu_\eta^2=\eta(d_0)/\eta(1),\;
 \gamma=\kappa_{\mathrm{act}}\nu_\eta.
\]
Field scalar $\alpha$ satisfies $\alpha^f=\gamma^{-1}$. Put
$t=v_2(e)$ and $s=v_2(f)$. The $2$-part order of
$\alpha$ divides $2^{s+t+1}$ if $t\geq2$, and divides $2^{s+2}$
if $t=1$ and $w$ is even. The relevant bound divides $\ell-1$.
If $t=1$ and $w$ is odd, the $2$-part of $\gamma$ has order $8$
and that of $\alpha$ has order $2^{s+3}$. The comparison
$\varepsilon_\sigma^{jw}$ is retained in this case. Moreover, $\xi_{\mathrm{ret}}$ is the extra return root. The $\mathbb Q(\mu_{2e})$ field cannot remove $\xi_{\mathrm{ret}}$ alone. For $h=2c+b$, use the actual common-center quotient $(A_h\times\operatorname{Spin}_{2h+1}(q))/\langle(z,z)\rangle$. The $(z,z)$ action on the tensor product is $(-1)(-1)=1$. Thus $(z,z)$ lets both faithful actions descend. Use $\rho_0$, the residual representation, and $D_0$, its operator, on both sides. Moreover, $\iota$ is an outer exchange. Its signs $\epsilon_1,\epsilon_2$ multiply as both branches flip. Moreover, $\sigma_1,\sigma_2$ field operators use identical tensor order. $F_q(\lambda)$ cancels, leaving the active exponent $jw$. For $w=0$, retain only the common residual data $\mathcal R_0$. The relative phases $\eta_q(c_\sigma)^{jw},\varepsilon_\sigma^{jw}$ follow. For $G$, high-multiplicity source representations $M$ and subsequent block transport $T_{\mathrm{blk}}$ remain in their respective constructions.
\end{proof}

\begin{lemma}\label{lem:B-cyclic-extension-torsor}
Suppose $G\unlhd A=GB$, $G\cap B=M$ and $A/G\cong B/M=C$ is cyclic. Let $b,c$ have common defect $D$ with $c^G=b$ and $N_A(D)\leq B$. Moreover, let invariant extendible $\chi\in\Irr_0(b)$ and $\psi\in\Irr_0(c)$ have equal Galois stabilizers $S_\chi=S_\psi$. Suppose $F$ is an extension-fibre bijection. For $\Irr(C)$ twists and the relevant $\mathcal H_\ell$ action, it is equivariant. Moreover, $F$ preserves $C_A(G)$ scalars and induced blocks.
\begin{itemize}
\item[(i)] For $\widehat\psi=F(\widehat\chi)$, mixed comparison $\nu_\sigma$ and centralizer scalars agree.
\item[(ii)] For $G\leq J\leq A$, the block relation restricts to $J$ and every inverse-factor coefficient $\zeta$ on the same pair $\mathcal P$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For even $q$, take $G\unlhd A=GB$, $G\cap B=M$ and cyclic $A/G\cong B/M=C$. Blocks $b,c$ of $G,M$ have common defect $D$, with $c^G=b$ and $N_A(D)\leq B$. Moreover, characters $\chi\in\Irr_0(b)$ and $\psi\in\Irr_0(c)$ are invariant and extendible to $A,B$, respectively, with common Galois stabilizer $S$. For $F$, assume the extension-fibre bijection $\operatorname{Ext}_A(\chi)\xrightarrow{F}\operatorname{Ext}_B(\psi)$ is equivariant for $\Irr(C)$ twists and relevant $\mathcal H_\ell$. $F$ preserves induced blocks and $C_A(G)$ scalar equality.

For $F$, choose $\widehat\chi$ and put $\widehat\psi=F(\widehat\chi)$.
Let genuine $P,P'$ afford these extensions with ordinary factors $1$. If $\sigma$ fixes $\chi,\psi$, Gallagher theory gives a unique $\nu_\sigma\in\Irr(C)$ with
$\widehat\chi^\sigma=\widehat\chi\nu_\sigma$. The equivariances
of $F$ then give
$\widehat\psi^\sigma
 =F(\widehat\chi^\sigma)
 =F(\widehat\chi\nu_\sigma)
 =\widehat\psi\nu_\sigma.$
Thus $\nu_\sigma$ is shared. For $a\in B$, inner conjugation on $\widehat\chi,\widehat\psi$ gives the same mixed comparison for $(a,\sigma)$. The prescribed scalars on $C_A(G)$ give the central relation. Moreover, $\nu_\sigma$ may be nontrivial. The $P,P'$ representations retain actual field returns.

(ii) For $G\leq J\leq A$, put $B_J=B\cap J$,
$b_J=\operatorname{bl}(\widehat\chi|_J)$ and
$c_J=\operatorname{bl}(\widehat\psi|_{B_J})$. Since $J/G$ is a
subgroup of cyclic $C$, the subgroup $J$ is normal in $A$.
The restriction $\widehat\chi|_J$ is irreducible, because its restriction to $G$ is $\chi$, and is $A$-invariant. Thus $b_J$ is $A$-invariant. Since intermediate blocks under $\operatorname{bl}(\widehat\chi)$ form an $A$-orbit, $b_J$ is unique. Likewise $c_J$ is the unique covered local block. $R_J$ denotes an upper defect group of $c_J$ with $R_J\cap G=D$. Then $N_J(R_J)\leq N_J(D)\leq B_J$, so block induction is defined. For $R_J$, generalized Harris--Kn\"orr naturality gives $c_J^J=b_J$. It uses the unique covered $b_J,c_J$ blocks and $F$'s top induced-block identity. Moreover, $R_J$ remains the upper defect group.
Above $\chi$ in $J$, every character is $\widehat\chi|_J\xi$ for $\xi\in\Irr(J/G)$. Since $C$ is cyclic, $\xi$ extends to $\nu\in\Irr(C)$. Apply the same argument to $\widehat\chi\nu$ and $F(\widehat\chi)\nu$. For $\xi$, both restrictions are independent of which $\nu$ is chosen. $c_J^J=b_J$ holds for each ordinary coefficient on $\mathcal P$, the mixed-comparison pair. For $F$, any subsequent common twist $\omega$ retains its assumed torsor equivariances.
\end{proof}

\begin{proof}
For $\mathcal A$, prove Proposition~\ref{prop:B-relative-source-and-torsor-transport}.
(i) For $G$, Lemmas~\ref{lem:B-relative-packet-extensions} and~\ref{lem:B-relative-primary-field-returns} give actual packet extensions. $\Lambda_t$ gives the canonical source extension. For $\Omega$, Lemmas~\ref{lem:B-relative-wreath-colour-labels} and~\ref{lem:B-relative-wreath-map-brauer} give the map with $\operatorname{Br}$ compatibility. For $\phi$, Lemma~\ref{lem:B-relative-source-phase} retains its field phase.

(ii) For $\Xi$ satisfying its hypotheses, Lemma~\ref{lem:B-cyclic-extension-torsor} gives the $\mathcal A$ mixed comparison. For every ordinary intermediate $J$ and coefficient $\zeta$, the $J$ block relation holds on $\mathcal A$.
\end{proof}

\section{Groups in even characteristic}\label{sec:B-even}

\begin{proposition}\label{prop:B-even-source-Jordan-transport}
Let $q=2^f$, $G=B_n(q)\cong\mathrm{Sp}_{2n}(q)$, $n\geq3$, and let $\ell$ be odd. For any usual cover $H$ of $G$, let $b$ be a block with defect group $D$. The unipotent source system $\mathcal S$ and whole-block Jordan transport $\mathcal J$ give the mixed block correspondence for $b$ at its actual normalizer $N_H(D)$. The pair covers arbitrary cores, weights $w$, every height-zero primary parameter $t$ and every ordinary coefficient space $V$, including $q=2$ and $\ell=3$.
\end{proposition}
\begin{lemma}\label{lem:B-even-canonical-fiber}
Moreover, let $q=2^f$, $G=B_n(q)\cong\mathrm{Sp}_{2n}(q)$ with $n\ge3$, and let $\ell$ be odd. Let $(L,\lambda)$ be a unipotent $d$-cuspidal pair with block $b$, and put $Q=Z(L)_\ell$, $M=N_G(Q)=N_G(L)$, $E=\langle F_2\rangle$, $A=GE$ and $B=N_A(Q)$, with chosen defect group $D$. For source block $c$ covering the canonical $L$-block orbit, use fixed source extension $\Lambda(\lambda)$ and corresponding relative labels $\eta\in\operatorname{Irr}_{\ell'}(W_G(L,\lambda))$. Then
\begin{itemize}
\item[(i)] For canonical parameter $t=1$, the global label $\chi_\eta=R_L^G(\lambda)_\eta$ and indicated induced source label $\psi_\eta$ are field-invariant and $\mathcal H_\ell$-fixed. The source block $c$ has defect $D$, retains defect-zero core $\kappa$ and satisfies $c^G=b$.
\item[(ii)] On the fixed $\eta$-fiber, odd and $2$-primary field methods give block relation $\Omega_\eta$ of mixed type for the pair $(\chi_\eta,\psi_\eta)$ from $G$ to $M$, with common quotient lines $\mu$ and actual field return. For $d$ odd or $d$ even, use respective normalizations for coefficients $V$ and blocks $b$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) In the above setup, $E=\langle F_2\rangle\cong C_f$, and actual overgroups $A=GE$ and $B=N_A(Q)$ satisfy $A=GB$ and $G\cap B=M$. Since $Q$ is characteristic in chosen defect group $D$, one has $N_A(D)\leq B$. The source block $c$ covers the canonical $L$-block orbit, has defect $D$ and satisfies $c^G=b$. Its residual defect-zero core $\kappa$ remains in $c$, not necessarily full-Sylow in $M$.

For canonical parameter $t=1$, the common labels are $\chi_\eta=R_L^G(\lambda)_\eta$ and $\psi_\eta=\operatorname{Ind}_{M_\lambda}^M(\Lambda(\lambda)\eta)$, with $\eta\in\Irr_{\ell'}(W_G(L,\lambda))$. These labels $\chi_\eta,\psi_\eta$ are field invariant. Unipotent characters of $G$ are rational, while the source for $\psi_\eta$ uses rational core $\kappa$ and relative models over $\mathbb Q(\mu_{2e})$. Thus both base characters are $\mathcal H_\ell$-fixed at $t=1$. Nontrivial $\ell$-primary colors $\zeta$ retain their roots. Fix ordinary extension $\Lambda(\lambda)$ once for source $c$ as constructed below. Then every later $t$ uses the corresponding product $\Lambda_t$ with that choice.

(ii) The classical non-$D_4$ hypothesis of \cite[Theorem 8.10]{RuhstorferSchaefferFryUnipotent} applies here, with $\ell\nmid|Z(G)|$. For fixed $\eta$, use the extension-torsor map $T_\eta$ and block and Galois properties of $T_\eta$ from that proof. For $E_{\mathrm{odd}}$, the real global extension $\widetilde\chi$ and its real covering block $\widetilde b$ give the anchor for $\eta$. Use the canonical-source extension $\widetilde\psi$ with the same relative $\eta$. The normalizer covering block $\widetilde c$ is determined by its centralizing-$Q$ source. Then tensor same quotient lines $\mu$ on both sides to transport fixed $\eta$-fiber choice.

For even $d$, \cite[Theorem 7.6 and Section 8.A]{RuhstorferEtAlTowardsPublished} describes the $2$-primary field action of $E$. Its coefficient roots $\xi$ lie in $\mathbb Q_{f_2}$, where $f_2\mid\operatorname{ord}_\ell(2)$ and hence $f_2\mid\ell-1$. These roots are fixed by $\mathcal H_\ell$. Choose covering-block extensions for the $\eta$-fiber and tensor common quotient lines $\mu$. By Harris--Kn\"orr for $\mu$, compatibility retains the block correspondence. Local $\eta$ need not be real. Its $\mu_{2e}$ coefficients are nevertheless $\mathcal H_\ell$-fixed.

For odd $d$, \cite[Proposition 8.9]{RuhstorferSchaefferFryUnipotent} uses $R_\eta$ and common $Q$-Brauer pair $\mathcal P_Q$ to select the global extension $\widetilde\chi$ corresponding to canonical source $(L,\lambda)$. The local model in \cite[Theorem 8.10]{RuhstorferSchaefferFryUnipotent} is $\widehat\Lambda(\widehat\lambda)\eta^\circ$, with $\eta^\circ$ trivial on added centralizing-field quotient $E_Q$. It then transports common quotient lines $\mu$. This gives fixed-fiber comparison for $\eta$ without requiring all $2$-primary field roots to be $\mathcal H_\ell$-fixed. The characteristic-$2$ block assertion for $b$ follows from \cite[Remark 8.7 and Corollary 8.8]{RuhstorferSchaefferFryUnipotent}.

By \cite[Lemma 7.6]{RuhstorferSchaefferFryUnipotent}, odd and $2$-primary field parts combine on $E$ with the same cyclic quotient coefficient $\mu$ and actual return $r_F$. The resulting $F_\eta$ is defined on actual normalizer overgroup $B$. The preceding torsor argument for $\eta$ gives the mixed block relation from $G$ to $M$ for the same pair. Since $Z(G)=1$ and nontrivial field automorphism $\phi$ is not inner. Thus in $\overline I$ centralizer scalars are trivial. For $I$, pull back via action image $\overline I$ using \cite{Feitdraft,GMdraft}. For rank $2$, the field-only case for $F_\eta$ uses torsor map $T_\eta$ and trace argument. For rank $2$, retain exceptional graph-field action.
\end{proof}

\begin{lemma}\label{lem:B-even-monomial-source-normalizer}
For $G$, use the source of Lemma~\ref{lem:B-even-canonical-fiber} at $q=2^f$. Put $d=\operatorname{ord}_\ell(q)$, $e=d/(d,2)$, $\varepsilon=1$ for odd $d$ and $-1$ for even $d$, and $a=v_\ell(q^e-\varepsilon)$. Let $c$ be the core rank and $n=c+ew$, put $K=\mathrm{Sp}_{2c}(q)$, $T=C_{q^e-\varepsilon}$, $T'=T_{\ell'}$, $Q=(T_\ell)^w$, $m=2e$, $W=C_m\wr\mathfrak S_w$ and $D=Q\rtimes P$ for $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$, with core representation $\rho_\kappa$ of defect $0$ for $K$. Then
\begin{itemize}
\item[(i)] The relative generator has order $m$ on $T_\ell$, with $m\mid\ell-1$, acting freely on nontrivial characters of $T_\ell$. The actual source normalizer is $M=N_G(Q)=K\times(T^w\rtimes W)$. Its indicated trivial $\ell'$-torus/core component is $\operatorname{Mat}_{\rho_\kappa(1)}(\mathcal O)\otimes\mathcal O S$ for $S=Q\rtimes W$, and $S$ has one $\ell$-block.
\item[(ii)] Then $N_G(D)=K\times[((T')^P\times Q)\rtimes N_W(P)]$, where $N_W(P)=(C_m)^P\rtimes N_{\mathfrak S_w}(P)$. Moreover, the local component shares $\operatorname{Mat}_{\rho_\kappa(1)}(\mathcal O)$ as core factor and has $J=N_S(D)=Q\rtimes N_W(P)$, with Brauer-related component for $(T')^P$ and normalization in the proof.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $Q$, source construction retains every $\ell$-primary color. With core rank $c$ and $n=c+ew$, use $K=\mathrm{Sp}_{2c}(q)$, $T=C_{q^e-\varepsilon}$, $Q=(T_\ell)^w$, $W=C_m\wr\mathfrak S_w$ with $m=2e$, and $D=Q\rtimes P$ for $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$. Then the trace-form packets for $Q$ give actual finite normalizer $M=N_G(Q)=K\times(T^w\rtimes W)$. In characteristic $2$ there is no Spin central $2$-kernel in this model.

For $Q$, choose relative cyclic generator $\gamma$ to act on each coordinate of $Q$ with exponent $u=-q$ when $\varepsilon=1$, and $u=q$ when $\varepsilon=-1$. Its order modulo $\ell^a$ is $m$. Indeed, in the positive case $q$ has odd order $e$, so multiplication by $-1$ doubles that order. If $\varepsilon=-1$, then $q$ already has order $2e$. In both cases $m\mid\ell-1$, and the action on nonzero $\ell$-primary colors is free.

Let $T'=T_{\ell'}$, with fixed core representation $\rho_\kappa$ of defect $0$ for $K$. Now the source component has trivial $(T')^w$-action, with algebra \refstepcounter{equation}\label{eq:B-even-source-monomial-algebra}$\mathcal OMe_{(T')^w}e_\kappa\cong\operatorname{Mat}_{\rho_\kappa(1)}(\mathcal O)\otimes\mathcal OS$ for $S=Q\rtimes W$. For $W$, the action on $Q$ is faithful and $C_S(Q)=Q$. Thus normal $\ell$-subgroup $Q$ is self-centralizing in $S$, and the monomial source has one $\ell$-block. Its height-zero characters are $\Irr_{\ell'}(S)$. Tensoring with the defect-zero $\rho_\kappa$ factor preserves height.

(ii) Since $Q$ is characteristic in $D$, the actual $N_G(D)$ lies in $M$. The core factor $K$ centralizes $D$. A torus element of $(T')^w$ normalizes $D$ exactly when fixed by $P$, and its relative part lies in $N_W(P)$. Therefore \refstepcounter{equation}\label{eq:B-even-actual-defect-normalizer}$N_G(D)=K\times[((T')^P\times Q)\rtimes N_W(P)]$ and \refstepcounter{equation}$N_W(P)=(C_m)^P\rtimes N_{\mathfrak S_w}(P)$. The local component trivial on $(T')^P$ is $\operatorname{Mat}_{\rho_\kappa(1)}(\mathcal O)\otimes\mathcal OJ$, where $J=Q\rtimes N_W(P)=N_S(D)$. Since $D$ acts trivially on $K$, the Brauer map leaves core idempotent $e_\kappa$ unchanged and sends $e_{(T')^w}$ to the trivial component of $(T')^P$. The normalization factor is $|T'|^{w-o(P)}$, with residue $1$ because $w-o(P)$ is a sum of terms $\ell^j-1$. Thus source and local components for $M,J$ are actually Brauer-related.
\end{proof}

\begin{lemma}\label{lem:B-even-monomial-mixed-field}
For $Q$, use the source of Lemma~\ref{lem:B-even-monomial-source-normalizer} with $\gamma$ as relative generator. It acts by $u=-q$ on $Q$ when $\varepsilon=1$, and by $u=q$ when $\varepsilon=-1$. For prescribed height-zero labels, take $P$-fixed $\theta\in\operatorname{Irr}(Q)$ and $\eta\in\operatorname{Irr}_{\ell'}(W_\theta)$. The fixed core-tower maps for $\eta$ and wreath maps give mixed models $\mathcal M_S,\mathcal M_J$ on $S,J$, using the same restoring elements $w_r$ and their actual returns. Let $h$ be the packet generator product. Then $\beta_2^f=\operatorname{Int}(h^k)$ for defining-prime field $\beta_2$, with $k\equiv e+1\pmod{2e}$ for $\varepsilon=1$ and $k=1$ for $\varepsilon=-1$. Global/local zero-color scalars of $h^k$ agree. The core field matrix $R_\kappa$ remains common with Galois comparison.
\end{lemma}
\begin{proof}
For $m$ the cyclic length, use the type-$A$ monomial same-pair construction with exponent $u$. The required properties are $m\mid\ell-1$, free action on nonzero $\ell$-primary colors, faithfulness on $Q$ and the common internal return for $Q$. By Lemma~\ref{lem:B-even-monomial-source-normalizer}, both signs of $\varepsilon$ satisfy these. The labels use $P$-fixed $\theta\in\Irr(Q)$, with $W_\theta=(C_m\wr\mathfrak S_{w_0})\times\prod_{\Omega\ne0}\mathfrak S_{w_\Omega}$ and $\eta\in\Irr_{\ell'}(W_\theta)$, and multiplicities add without carry. For $\eta$, apply fixed symmetric core-tower map $\mathcal T$ and relative wreath maps $\mathcal W$. For mixed color multiplier $r$, choose the same representatives $c_\Omega$ with identical position numbering on $S,J$. The restoring exponents and elements satisfy $u^{j(r,\Omega)}c_{r\Omega}=r c_\Omega$, $j(rs,\Omega)=j(r,s\Omega)+j(s,\Omega)\pmod m$, $w_rw_s=w_{rs}$ and $w_r\in N_W(P)$. Thus use actual $w_r$ and identical tensor-place matrices for $\mathcal M_S,\mathcal M_J$. The relative matrices lie over $\mathbb Q(\mu_{\ell-1})$, while common $\theta$ retains the Galois action on its $\ell$-primary color values.

For $h$ the packet generator product, $\beta_2$ is the field automorphism on $Q$ and fixes relative lifts. Its $f$th power acts by $q$, giving $\beta_2^f=\operatorname{Int}(h^k)$ with $k=e+1\pmod{2e}$ for $\varepsilon=1$ and $k=1$ for $\varepsilon=-1$. In the first case, $(-q)^{e+1}=q\pmod{\ell^a}$ because $e$ is odd. For $\varepsilon=-1$, this follows from $u=q$. With $F'=\operatorname{Int}(v)F_q$, take $v=h^{-k}$. Then the actual field lift satisfies $A_F^f=v^{-1}=h^k$. Any prime-to-$\ell$ torus carry evaluates trivially in components $\mathcal C_S,\mathcal C_J$, while internal return $h^k$ remains in the models.

For $\mathcal M_0$ the zero-color relative model, $h$ has global scalar $\prod_b b(x)^{w_b}$ and the local scalar is $\prod_b b(x)^{o(P_b)}$. By color restriction, scalars for $h$ agree, and so do their $k$th powers. Use return $h^k$ in actual action-image transport for $S,J$. The common core field matrix $R_\kappa$ has potentially nontrivial Galois comparison $\gamma_\kappa$ as common tensor factor.
\end{proof}

\begin{lemma}\label{lem:B-even-monomial-source-block}
Moreover, retain $S,J$ as source groups, with defect group $D$, core model $\rho_\kappa$ and matched mixed pair $(\chi,\psi)$ from Lemmas~\ref{lem:B-even-monomial-source-normalizer} and~\ref{lem:B-even-monomial-mixed-field}. Then
\begin{itemize}
\item[(i)] For $S,J$, pair $(\chi,\psi)$ satisfies ordinary block relation $\Omega_{S,J}$ for every inverse-factor coefficient $V$. Restoring core model $\rho_\kappa$ and actual torus components $e_T$ gives source-to-$N_G(D)$ relation for each source color $t$.
\item[(ii)] If genuine field extensions for $\Omega_{S,J}$ and canonical series $\mathcal E$ differ by Gallagher line $\nu$, a common twist by $\nu$ aligns both models, preserving mixed comparisons $\mu_\sigma$ and block induction. Thus at $N_G(D)$ composition uses this model.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $S,J$, use \cite[Theorem 4.4]{NavarroSpath} for normalized traces. A testing $\ell'$-element $x$ centralizing $D$ fixes $Q$ pointwise. For an automorphism $\varphi$ of $S$ fixing $Q$ pointwise, faithfulness of $W$ on $Q$ forces $\varphi$ to act trivially on $S/Q$. The remaining differences are $Q$-valued cocycles and form an $\ell$-group. Since $x$ has $\ell'$ order, its induced action on $S$ is trivial. The matrices for $(\chi,\psi)$ have the same scalar $\zeta$.

The normalized traces are $|S|_{\ell'}\zeta$ and $|J|_{\ell'}\zeta$. Because $J=N_S(D)$, the index $|S|/|J|$ counts Sylow $\ell$-subgroups of $S$ and is $1$ modulo $\ell$. Thus the trace criterion gives $\Omega_{S,J}$, the ordinary block relation for every $V$ with inverse factor, on pair $(\chi,\psi)$ and mixed comparison $\mu$.

After restoring $K$, the element $x$ need not act trivially on $K$. Both models use $R_\kappa(x)$, so normalized traces acquire common factor $|K|_{\ell'}\operatorname{Tr}R_\kappa(x)/\rho_\kappa(1)_{\ell'}$. The defect-zero property of $\rho_\kappa$ supplies unit ratio $u_\kappa$ and normalized integrality, preserving congruence modulo $\ell$. For $S$, use actual torus components of $M$ and $N_G(D)$ in \eqref{eq:B-even-source-monomial-algebra} and \eqref{eq:B-even-actual-defect-normalizer} for the source-to-$N_G(D)$ relation at each color $t$.

(ii) For canonical global series $\mathcal E$, align middle source models $U_1,U_2$. If genuine field extensions of $U_1,U_2$ differ by Gallagher line $\nu$, tensor both models by $\nu$. Their Galois comparisons acquire common factor $\nu^\sigma/\nu$, and block induction commutes with common $\nu$-twists. Thus on $U$ mixed and ordinary data compose for $\mathcal E$ at endpoint $N_G(D)$. Passage to all global $t$-parameters uses Dade construction for block $b$, distinguishing the whole block from individual $\ell$-element series.
\end{proof}

\begin{lemma}\label{lem:B-even-whole-block-dade-field}
Moreover, retain unipotent $b=b_G(L,\lambda)$ with defect group $D$ in even characteristic. Its source block $c_M$ lies in $M=N_G(Q)$, with data from Lemmas~\ref{lem:B-even-canonical-fiber} and~\ref{lem:B-even-monomial-source-normalizer}. Put $d=\operatorname{ord}_\ell(q)$, $e=d/(d,2)$, $\varepsilon=1$ for odd $d$ and $-1$ for even $d$, and $a=v_\ell(q^e-\varepsilon)$. If weight $w>0$, let $C$ be a cyclic $\ell'$ field subgroup, put $A=GC$ and $B=N_A(Q)$, and take $u=-q$ for odd $d$ and $u=q$ for even $d$. Then the following properties hold for $b$.
\begin{itemize}
\item[(i)] The common Dade image $A[b]/G=B[c_M]/M\le C$ follows for $b$ from generalized Harris--Kn\"orr. Moreover, $\beta_{2^j}$ belongs to this image exactly when $2^j\in\langle u\rangle\pmod{\ell^a}$, retaining the common core of $b$ with its field extension.
\item[(ii)] For nontrivial $2$-power step $q=q_0^{f_0}$, the two-primary Dade image for $b$ is trivial when $d$ is even. For odd $d$, the possible orders $\operatorname{ord}_\ell(q_0)$ are $d$ and $2d$. On the maximal nontrivial layer for $b$, a representative $y$ satisfies $y^{f_0}=F_q$, centralizes $D$, is $G$-conjugate to $F_{q_0}$, and the fixed groups of $y^i$ are connected and classical.
\end{itemize}
If $w=0$, the defect of $b$ is zero and its system on $G$ is the identity.
\end{lemma}
\begin{proof}
(i) Continue with $q=2^f$, $n\geq3$ and an arbitrary unipotent block $b=b_G(L,\lambda)$. If its weight $w=0$, the defect of $b$ is zero and its system on $N_G(1)=G$ is the identity. Suppose $w>0$ below, so the whole blocks $b$ and $b_L$ supply integral idempotents instead of individual $\ell$-element series as a projector of $b$.

Let $C$ be a cyclic $\ell'$ field subgroup, $A=GC$ and $B=N_A(Q)$. The global block $b$ and source block $c_M$ have the same Brauer correspondent. For $b$, generalized Harris--Kn\"orr gives their $\Irr(C)$-compatible covering-block correspondence for $b$. The restrictions to $G$ and $M$ required by \cite[Corollary 7.5]{RuhstorferSchaefferFryUnipotent} are irreducible. For $C$, its annihilator description gives the $\Irr(C)$ stabilizer, yielding the common Dade image $A[b]/G=B[c_M]/M\leq C$.

After the common core matrix factor, $\beta_{2^j}$ acts by monomial powers. Thus, if $\beta_{2^j}$ is in the Dade subgroup, then $\operatorname{Irr}(c_M)$ is fixed. Thus a primitive nonzero $Q$-color forces $2^j\in\langle u\rangle\pmod{\ell^a}$, where $u=-q$ for odd $d$ and $u=q$ for even $d$. Conversely, this makes $\beta_{2^j}$ a uniform diagonal rotation in the $c_M$ model. Removing it leaves an $\ell'$ action fixing $Q$ pointwise, and the $Q$-cocycle argument makes it trivial. Let $K$ be the common matrix core. Thus $K$ retains its genuine field extension. For $b$, quotient lines transport covering blocks, so $b$ has the Dade layer by \cite[Theorem 7.4]{RuhstorferSchaefferFryUnipotent}.

(ii) Suppose $q=q_0^{f_0}$ for a nontrivial field step of $2$-power degree with $d$ even. Then $\operatorname{ord}_\ell(q_0)=df_0$, so $q_0\notin\langle q\rangle$ and the Dade image of $b$ has trivial two-primary part. If $d$ is odd, the power condition permits $\operatorname{ord}_\ell(q_0)=d$ or $2d$. As $f_0$ is prime to $\ell$, the same distinction holds modulo $\ell^a$. By \cite[Lemma 8.5]{RuhstorferSchaefferFryUnipotent}, these alternatives hold for $q_0$.

Thus the maximal Dade layer for $b$ requires odd $d$. Use the whole-block construction for $b$ based on \cite[Lemmas 8.5--8.6 and Remark 8.7]{RuhstorferSchaefferFryUnipotent}. In characteristic $2$, the Tits $2$-kernel is trivial. Hence, for $Q$, the norm-one Lang construction yields $y$ in the standard model with $y^{f_0}=F_q$ and $[y,Q]=1$, which is $G$-conjugate to $F_{q_0}$. Under restriction of scalars, $y$ is the genuine cyclic shift, and $y^i$ has corresponding pure-field conjugacy, so $y^i$ is quasi-semisimple. Over smaller fields, $y^i$ has connected classical fixed groups.

Moreover, $y$ can be chosen to centralize $D$. The uniform diagonal rotation normalizes $P$, while removing it leaves an $\ell'$ action $\gamma$ fixing $Q$ pointwise. The monomial action of $\gamma$ is trivial. For $y$, remove the residual $\ell$-kernel carry simultaneously by its unique $f_0$th root, retaining internal return for $y$ in primal, dual and matrix models.
\end{proof}

\begin{lemma}\label{lem:B-even-whole-block-anchor}
$J=\mathbf J^F$ is a relevant $E_{q,\ell}$-split Levi in Lemma~\ref{lem:B-even-whole-block-dade-field}, such as $L$ or the centralizer Levi $K_t$ of a height-zero parameter, with $J=C_{\mathbf G}(Z^\circ(\mathbf J)_\ell)^F$ and $Z(J)_\ell\le D$. For a nontrivial $2$-primary Dade layer, let $y$ be its representative and set $\mathbf T=Z^\circ(\mathbf J)$. Then
\begin{itemize}
\item[(i)] we have $Z(J)_\ell\le(\mathbf T^y)^\circ$ and $\mathbf J=C_{\mathbf G}((\mathbf T^y)^\circ)$. The stable-parabolic conditions apply to $L$ and relevant $K_t$. For $L$ and $K_t$, the fixed groups for $y$ are connected classical.
\item[(ii)] For $b$, assume the stated Dade-fullness. For $L$, assume the stable-parabolic hypotheses. Let $\widehat G,\widehat L$ be the layer overgroups and let $\widehat\lambda$ extend the fixed canonical source, so $B_{\widehat\lambda}$ is determined by \eqref{eq:B-even-whole-block-anchor} including nontrivial $t$. The odd and $2$-primary $\ell'$ layers share a quotient coefficient. For $b$, field returns agree, and the normal $\ell$-part has one covering block.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $J$ be a relevant $E_{q,\ell}$-split Levi, such as $L$ or the centralizer Levi $K_t$ for a height-zero parameter, with $J=C_{\mathbf G}(Z^\circ(\mathbf J)_\ell)^F$ and $Z(J)_\ell\leq D$. Put $\mathbf T=Z^\circ(\mathbf J)$. Since $y$ centralizes $D$, it fixes $Z(J)_\ell$ pointwise. The component group of $\mathbf T^y$ has no odd-primary part under $y$. Thus $Z(J)_\ell\leq(\mathbf T^y)^\circ$ and $\mathbf J=C_{\mathbf G}((\mathbf T^y)^\circ)$. The stable-parabolic construction for $J$ uses these conditions for $J$, retaining both actual Frobenius actions for $J$ as in \cite[Lemma 7.13]{RuhstorferSchaefferFryUnipotent}.

On $K_t$, primary decomposition gives an action $\varphi$ of one of three forms. Thus $\varphi$ is a smaller-field map, or $\mathcal U$ is a linear or unitary packet. $\varphi$ then acts on $\mathcal U$ by a signed field map. Alternatively, $\varphi$ may cyclically permute equal factors. For $\varphi$, the connected fixed group is classical. $K_t$ has no separate rank-$2$ factor on which $\varphi$ introduces the exceptional graph automorphism. For $K_t$, these properties of $\varphi$ replace the prime-to-characteristic-$2$ step of \cite[Lemma 7.15]{RuhstorferSchaefferFryUnipotent}. For $b$, assume Dade-fullness. For $K_t$, assume the stable-parabolic hypotheses. Then $K_t$ admits generalized decomposition. For $K_t$, basic-set argument in Proposition 7.11 gives $b$ a whole-block anchor. Thus $b$ admits the cyclic-product comparison.
(ii) Let $\widehat G,\widehat L$ be Dade-layer overgroups, and let $\widehat\lambda$ extend canonical source, with covering anchor $B_{\widehat\lambda}$ with $(1,B_{\widehat\lambda})\leq(Q,b_{\widehat L}(\widehat\lambda))$. By \cite[Theorem 7.16]{RuhstorferSchaefferFryUnipotent}, the unipotent extensions for $B_{\widehat\lambda}$ appear among the constituents of $R_{\widehat L}^{\widehat G}(\widehat\lambda)$. By \cite[Theorem 7.4]{RuhstorferSchaefferFryUnipotent}, Dade-fullness for $b$ places distinct extensions $\widehat\lambda_1,\widehat\lambda_2$ in distinct covering blocks.

Now let $\chi\in\Irr_0(b)\cap\mathcal E(G,t)$ and put $J=K_t$. The corresponding unipotent block $b_J$ has the same defect $D$ and canonical source $(L,\lambda)$ by the height calculation for $J$. The fixed-torus conditions apply to $J$, and Dade-fullness fixes $\Irr(b_J)$. The central $\ell$-primary line $\tau_t$ preserves $b_J$. Its series is therefore stable and $t$ is fixed. The cyclic $\ell'$ layer gives the unique $\ell$-primary extension $\widehat\tau_t$. This extension is $1$ on every $\ell'$-element, so $d_1(\widehat\tau_t)=1$ and $b_{\widehat L}(\widehat\lambda\widehat\tau_t|_{\widehat L})=b_{\widehat L}(\widehat\lambda)$.
Generalized Lusztig induction on $\widehat G$ commutes with decomposition. For $\widehat\tau_t$, transitivity gives \refstepcounter{equation}\label{eq:B-even-whole-block-transitivity}\(R_{\widehat J}^{\widehat G}\left(\widehat\tau_t R_{\widehat L}^{\widehat J}(\widehat\lambda)\right)=R_{\widehat L}^{\widehat G}(\widehat\lambda\widehat\tau_t|_{\widehat L}).\) For quasi-semisimple $y$, the characteristic-$2$ connection uses \cite[Lemma 7.17]{RuhstorferSchaefferFryUnipotent}. Dade-fullness for $b$ retains the covering block $B_{\widehat\lambda}$ selected by each extension. For $b$, the anchor is
\refstepcounter{equation}\label{eq:B-even-whole-block-anchor}\[
 \Irr_0(B_{\widehat\lambda})=\bigl\{\widehat\chi\in
 \Irr(\widehat G\mid\Irr_0(b))\mid
 \langle\widehat\chi,R_{\widehat L}^{\widehat G}(\widehat\zeta)\rangle\ne0
 \text{ for some }\widehat\zeta\in
 \Irr(b_{\widehat L}(\widehat\lambda))\bigr\}.
\]
The anchor for $b$ includes the whole integral block and $t\ne1$, under the stated characteristic-$2$ connection.

The odd-order $\ell'$ Dade layer satisfies the prime-to-$\{2,\ell\}$ assumptions for Theorem 7.16 and Lemma 7.17. For $b$, both layers share quotient coefficient $c_{\mathrm{quot}}$. The same field return with $c_{\mathrm{quot}}$ glues the layers for $b$ by Lemma 7.6. By \cite{MuraiNormalBlocks}, for $C$ the cyclic class-sum criterion for $b$ gives zero outside its image. Write $I$ for the common Dade image and $\mathcal A$ for its annihilator. Then $I$ and $\mathcal A$ pass the anchor through the full $\ell'$ field layer. For a normal $\ell$-group quotient, the field quotient's $\ell$-part has one covering block.
\end{proof}

\begin{lemma}\label{lem:B-even-height-zero-primary-source}
For $b$ and $D$, use Lemmas~\ref{lem:B-even-monomial-source-normalizer} and~\ref{lem:B-even-whole-block-anchor}. For $\ell$-primary parameter $t$ of height zero, let $w_0$ be the zero-color multiplicity, let $w_\Omega$ be the multiplicity of each nonzero $C_m$-orbit, and let $K_t$ be its actual centralizer Levi. Then
\begin{itemize}
\item[(i)] $K_t$ has the actual characteristic-$2$ factorization in \eqref{eq:B-even-t-Levi}, with residual factor $B_{c+ew_0}(q)$ and linear factors when $\varepsilon=1$ or unitary factors when $\varepsilon=-1$. Its relevant unipotent block has defect $D$. If $t\ne1$, its residual $B$-rank is less than $n$.
\item[(ii)] Put $M_t=N_{K_t}(Q)=M\cap K_t$. Tensor lower-rank canonical pairs as $\chi_t\leftrightarrow\psi_t^0$, and let $\tau_{K_t}$ be the central $\ell$-primary line of $K_t$. Thus the height-zero correspondence gives $\chi=\pm R_{K_t}^G(\tau_{K_t}\chi_t)$ and $\psi=\operatorname{Ind}_{M_t}^M((\tau_{K_t}|_{M_t})\psi_t^0)$, with the same relative label $\eta$ and the actual source restriction $\tau_t^+$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For a height-zero parameter $t$, let $w_0$ be the zero-color multiplicity and $w_\Omega$ the multiplicities of nonzero $C_m$-orbits. The eigenvalue orders divide $\ell^a$, and $\operatorname{ord}_{\ell^a}(q)=d$, so $t$ adds no Frobenius orbit length, and $K_t$ is \refstepcounter{equation}\label{eq:B-even-t-Levi}\(K_t\cong B_{c+ew_0}(q)\times\begin{cases}\displaystyle\prod_{\Omega\ne0}\mathrm{GL}_{w_\Omega}(q^e)&\varepsilon=1,\\\displaystyle\prod_{\Omega\ne0}\mathrm{GU}_{w_\Omega}(q^e)&\varepsilon=-1.\end{cases}\) These factors of $K_t$ occur in the characteristic-$2$ embedding. Thus the unipotent block of $K_t$ has the same residual core block $b_{\rm core}$ and principal blocks on indicated factors $H_\Omega$. The no-carry condition for $t$ permits the same actual defect $D$. If $t\ne1$, a nonzero color occurs, so residual $B$-rank $c+ew_0$ is smaller than $n$.

(ii) The characters needed on $K_t$ are unipotent. For residual $B$, at rank $0$ use identity, and rank $1$ uses its rank-one correspondence. For $B$, use canonical-series correspondence above. For $H_\Omega$, apply unipotent constructions from \ref{sec:linear-all-weights} and \ref{sec:unitary-periods}. On $K_t$, field and graph transports act. On $K_t$, signed field transports act on $\mathrm{GL}_{w_\Omega}(q^e)$ or $\mathrm{GU}_{w_\Omega}(q^e)$, and $K_t$ permutes equal packets. Thus tensor for $K_t$ the common trace and Norm models.

$M_t=N_{K_t}(Q)=M\cap K_t$ is the inertia group of $\theta_t$ in $M$. Write $\chi_t\leftrightarrow\psi_t^0$ for their canonical pair, and let $\tau_{K_t}$ be the central $\ell$-primary line of $K_t$. For $\chi_t,\psi_t^0$, define \refstepcounter{equation}\label{eq:B-even-full-t-character-map}\(\chi=\pm R_{K_t}^G(\tau_{K_t}\chi_t), \psi=\operatorname{Ind}_{M_t}^M((\tau_{K_t}|_{M_t})\psi_t^0).\) The map for $\chi$ uses superregular ordinary Jordan correspondence. For $\psi$, Clifford correspondence uses $\theta_t$ on the normal Levi. Each uses $\eta\in\Irr(W_t)$, and primary uniqueness identifies $\tau_{K_t}|_{M_t}$ with $\tau_t^+$. For $\chi$, the height formula gives height-$0$ source parameters by simultaneous conjugacy.
\end{proof}

\begin{lemma}\label{lem:B-even-primary-line-mixed-induction}
Retain $(\chi,\psi)$, $K_t$, $M_t$ and central $\ell$-primary line $\tau_{K_t}$ from Lemma~\ref{lem:B-even-height-zero-primary-source}. For $\chi$, ordinary inertia has cyclic field quotient $C_\chi$. Then $\tau_{K_t}$ extends to an $\ell$-primary line $T$ on that inertia. Moreover, over cyclic $\ell'$ layers, the restriction of $T$ is the unique primary extension. Let $z$ be the prescribed restoring element. Use $T$ restricted to the local overgroup, with $z$ and geometric/Clifford models of multiplicity $1$. For $(\chi,\psi)$, projective factors and central scalars agree. $T$ yields common returns. For $(\chi,\psi)$, the mixed functions agree. The $t$-projector is used only on cohomology $H$ in characteristic zero.
\end{lemma}
\begin{proof}
For $\chi$, the previously fixed restoring element returns $t$, its source and $\eta$ together, and the remaining field quotient $C_\chi\leq C_f$ is cyclic. Extend $\tau_{K_t}$ to an $\ell$-primary line $T$ there. For a lift satisfying $a^r=k_0$, choose an $\ell$-primary root $\alpha$ with $\alpha^r=\tau_{K_t}(k_0)$ and put $T(a)=\alpha$. Such a root exists also when $\ell\mid r$, though $\alpha$ may lack uniqueness or Galois-invariance. $T$ locally gives matching factors and scalars. $(\chi,\psi)$ thus share returns and mixed differences. $\ell'$ cyclic layers have unique primary extension $T$.

For ordinary and mixed transport of $R_{K_t}^G$, take an auxiliary cohomology prime $r_0$ coprime to relevant finite orders. The $t$-projector $e_t$ acts in characteristic-zero cohomology $H$. By \cite[Section 2.10]{RuhstorferJordan}, $H$ is concentrated. For $H$, product-variety and Hom constructions yield $E$ by \cite[Proposition 4.41 and Corollary 2.5]{GMdraft}, with $E$ a fiber-product model. The model $E$ has multiplicity one and internal returns. $e_t$ has a Galois power target. Thus $z$ restores it. For $(\chi,\psi)$, local Clifford induction uses source model $\mathcal M$, shared globally, and common quotient coefficient $\kappa_{\mathrm{quot}}$. Thus \eqref{eq:B-even-full-t-character-map} gives common factors for $(\chi,\psi)$ and central scalars for $(\chi,\psi)$. Mixed functions need no integral $\ell$-element Morita projectors.
\end{proof}

\begin{lemma}\label{lem:B-even-primary-whole-block-relation}
Moreover, use $(\chi,\psi)$ from Lemma~\ref{lem:B-even-height-zero-primary-source}. Use its mixed model $\mathcal J$ and line $T$ from Lemma~\ref{lem:B-even-primary-line-mixed-induction}, and use anchor for $b$ from Lemma~\ref{lem:B-even-whole-block-anchor}. Then on the maximal $\ell'$ Dade layer the selected extensions $\widehat\chi,\widehat\psi$ satisfy $\operatorname{bl}(\widehat\psi)^{\widehat G}=\operatorname{bl}(\widehat\chi)$. For each ordinary intermediate group $H$, compare cyclic class sums. The normal-$\ell$ covering block is unique. For $(\chi,\psi)$, it extends the relation with coefficient $\gamma$ of inverse-factor type. For $t$ of height zero and $\ell$-primary, a common Gallagher adjustment at $N_G(D)$ composes the entire-source relation for $b$.
\end{lemma}
\begin{proof}
On the maximal $\ell'$ Dade layer, let $\widehat\lambda$ extend the fixed canonical source, and $T$ restricts to the unique primary extension. $\widehat\zeta_t$ is the source character $\widehat\lambda T|_{\widehat L}$, and $d_1(T|_{\widehat L})=1$. The canonical Levi pair puts $\widehat\chi_t$ in the covering block indexed by $\widehat\lambda$. By transitivity in \eqref{eq:B-even-whole-block-transitivity}, the raw induced $\widehat\chi$ occurs among the corresponding constituents of $R_{\widehat L}^{\widehat G}(\widehat\zeta_t)$.

The anchor \eqref{eq:B-even-whole-block-anchor} applies to $(\widehat\chi,\widehat\psi)$. The local $\widehat\psi$ uses the same $\widehat\zeta_t$ and $\eta$, giving $\operatorname{bl}(\widehat\psi)^{\widehat G}=\operatorname{bl}(\widehat\chi)$. For $(\widehat\chi,\widehat\psi)$, use common linearization or Gallagher adjustment. $\widehat\psi$ needs no separate local anchor.

Now $I$ denotes the Dade image. Outside $I$, the cyclic class-sum criterion for $I$ and its annihilator give quotient coefficient $\xi$ the same covering block $B_\xi$. By uniqueness of $B_\xi$ over normal $\ell$-group quotients, ascend the cyclic $\ell$-part. At an ordinary intermediate group $H$, let $\widehat\vartheta$ be the selected genuine extension. Then $\widehat\vartheta|_H$ remains irreducible and invariant. Since $Q$ is characteristic in $D$, Harris--Kn\"orr naturality gives for $(\chi,\psi)$ the corresponding induced-block identity over $H$. For $H$, common cyclic quotient lines have $\ell$-primary parts preserving blocks. Thus $(\chi,\psi)$ retains its mixed functions. Compose via $N_G(D)$ using \eqref{eq:B-even-actual-defect-normalizer}. If genuine middle extensions $\widehat\vartheta_1,\widehat\vartheta_2$ differ by a line $\nu$, tensor source and local models by $\nu$. Thus $b$ satisfies its unipotent-block relation for $\ell$ odd, all cores and weights, and $n\geq3$. For $t\ne1$, the factors of $K_t$, the unique primary source line $T$ and \eqref{eq:B-even-whole-block-anchor} give the same pair $(\chi,\psi)$, covering every height-zero parameter. Rank $2$ uses field-only construction on $B_2(q)$. The exceptional graph-field action $\sigma$ is retained separately.
\end{proof}

\begin{lemma}\label{lem:B-even-jordan-top-field}
Moreover, let $X=\mathbf X^F$ be finite reductive in characteristic $2$, let $\ell$ be odd, let $L=\mathbf L^F$ be an actual $F$-stable Levi and let $s$ be a semisimple $\ell'$-element with $C_{X^*}(s)\le L^*$. For $s$, fix corresponding whole blocks $b,c$ with common defect $D\le L$, put $N=N_X(D)$ and $N_0=N_L(D)$, and suppose $\theta\in\operatorname{Irr}_0(L,c)$ and $\beta\in\operatorname{Irr}_0(N_0,c_D)$ form a pair $(\theta,\beta)$ with full mixed block relation over $L,N_0$. The external ordinary action image $A_{\mathrm{out}}$ is cyclic field, with representative $a=xF_0^j$ and actual return $a^r=v\in L$. Then
\begin{itemize}
\item[(i)] The top Morita bimodule $M_X$ arises from whole-block cuts, and $M_N$ is its local counterpart. At $N,N_0$, use the specified splendid complex. For $\mathbb K$ a characteristic-zero splitting field, $M_X$ has decomposition \eqref{eq:B-Jordan-top-decomposition} with multiplicity $1$. The source pair $(\theta,\beta)$ defines the local component in $M_N$.
\item[(ii)] For the product variety of $X$, the restriction-of-scalars shift $\tau$ transports the same field action on $M_X,M_N$. For $a$, the return $v$ and conjugation returns are retained. $a$ retains left and right actions on $M_X,M_N$ as actual Levi multiplications, including $\ell\mid r$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Now, with $X,L,s$ and whole blocks $b,c$ as above, take $D\le L$, $N=N_X(D)$ and $N_0=N_L(D)$. For cyclic field image $A_{\mathrm{out}}$, the source pair $(\theta,\beta)$ has full mixed block relation, and $a=xF_0^j$ has $a^r=v\in L$, retaining $v$. The Jordan arrows transport $(\theta,\beta)$ to characters of $X,N$, with $N$ the actual local endpoint.

Start with $C_U=\mathrm G\Gamma_c(Y_U^X,\mathcal O)_{\mathrm{red}}e_s^L$ and its whole-block cuts by $b,c$. Since $s$ has $\ell'$ order, cuts are integral for $b,c$. By \cite[Theorem 2.28]{RuhstorferJordan}, its top Morita bimodule is $M_X$. By \cite[Theorems 3.10 and 5.11]{RuhstorferJordan}, $M_N$ is the local top module at $N,N_0$. For parabolics $P$, use the shifted convention $R\Gamma_c(Y)[\dim Y]$ from \cite[Notation 2.24 and Theorem 2.27]{RuhstorferJordan}. Thus top terms of $C_U$ match in degree. Euler signs of $C_U$ are accounted for in $M_X,M_N$ as actual modules.

For $\mathbb K$, the Morita decomposition of $M_X$ is \refstepcounter{equation}\label{eq:B-Jordan-top-decomposition}\(\mathbb K\otimes M_X=\bigoplus_{\theta\in\Irr(c)}V_{R(\theta)}\boxtimes V_\theta^\vee,\) with multiplicity $1$ for each summand. For $\chi=R(\theta)$, the right-$\theta$ component $E_{\chi,\theta}=(\mathbb K\otimes M_X)e_\theta$ restricts to $\chi\boxtimes\theta^\vee$ on $X\times L$. Define $E_{\psi,\beta}$ locally from $M_N$ in the same way. The idempotents $e_\theta,e_\beta$ select characteristic-zero components. For $b,c$, use integral whole-block idempotents. For $D$, later comparison uses Brauer idempotents. Both $E_{\chi,\theta},E_{\psi,\beta}$ retain top bimodule actions.

(ii) For $F_0^r=F$, put $\underline{\mathbf X}=\mathbf X^r$ and use restriction of scalars \cite[Sections 5.2--5.3]{RuhstorferJordan}. Define $\tau$ and $\operatorname{pr}^{-1}$ by
\[
 \tau(x_0,\ldots,x_{r-1})=(x_1,\ldots,x_{r-1},x_0),\,
 \operatorname{pr}^{-1}(g)=(g,F_0^{r-1}g,\ldots,F_0g).
\]
The product parabolic $P^r$ and radical $U^r$ are $\tau$-stable, and the finite shift is $F_0^{-1}$ on the associated variety. For $M_X$, \cite[Proposition 5.7]{RuhstorferJordan} transports shift through \cite[Proposition 5.3 and Corollary 5.5]{RuhstorferJordan} and parabolic comparison. $M_N$ uses the same shift $F_0^{-1}$ and diagonal defect $D$ via \cite[Corollary 5.4 and Proposition 5.10]{RuhstorferJordan}. Restriction to $a=xF_0^j$ retains $a^r=v$ and conjugation returns. Thus $a$ retains actual left and right $L$-actions. The independent graph automorphism $\delta$ in \cite[Theorems 5.8 and 5.11]{RuhstorferJordan} is the identity. For $\delta$, the required invertible order is $1$, including $\ell\mid r$.
\end{proof}

\begin{lemma}\label{lem:B-even-jordan-mixed-top}
Retain the source pair $(\theta,\beta)$, top modules $M_X,M_N$, and field section $a$ with return $v$ from Lemma~\ref{lem:B-even-jordan-top-field}. Let $\chi=R(\theta)$ have prescribed local image $\psi$. For a marked mixed stabilizer $h=(b,\sigma)$, with ordinary actor $b$, coefficient transport sends $s$ to a coprime power $s^k$ and $C_{X^*}(s^k)=C_{X^*}(s)$. The product-variety coordinate restoration for $a$ preserves the boundary return $v$. For $(\chi,\theta,\beta,\psi)$, projective factors $\alpha_\chi=\alpha_\theta=\alpha_\beta=\alpha_\psi$ and mixed functions $\mu_\chi=\mu_\theta=\mu_\beta=\mu_\psi$ agree, with common centralizer scalars. For $(\chi,\theta,\beta,\psi)$, top-bimodule components $E_{\chi,\theta},E_{\psi,\beta}$ are multiplicity one, without forcing $\theta$ to occur once in $\chi|_L$.
\end{lemma}
\begin{proof}
For marked mixed stabilizer $h=(b,\sigma)$, coefficient Galois sends $s$ to a coprime power $s^k$ of the same order, so $C_{X^*}(s^k)=C_{X^*}(s)$. On the product variety for $X$, use coordinate restoration from \cite[Proposition 4.41]{GMdraft}. Let $a$ be the ordinary section and $B^\circ$ the zero-field-degree part. Then $h_j=a^jba^{-j}b^{-1}\in B^\circ$, $Z_j=K_{h_j}Z$, and $Z_\bullet=(Z_0,\ldots,Z_{r-1})$. For the diagonal product-variety action $D(t)$ and $t\in B^\circ$, the actual identities are \refstepcounter{equation}\label{eq:B-Jordan-coordinate-return}$Z_\bullet D(t)=D(btb^{-1})Z_\bullet$ and \refstepcounter{equation}$Z_\bullet\tau=D(bab^{-1}a^{-1})\tau Z_\bullet$. The boundary correction from $a^r=v$ is retained. The parabolics with radicals $U^r$ and $(ZU)^r$ are product parabolics stable under $D(t)$. By \cite[Lemma 3.1]{RuhstorferJordan}, parabolic comparison respects $D(t)$. Locally use \cite[Theorem 5.2]{RuhstorferJordan} and the same $C_U(D)$.

For $\sigma$, geometric embeddings commute with Galois. $\sigma$ commutes with projections and shifts. $\sigma$ commutes with block cuts. Moreover, $e_s$ is sent to $e_{s^k}$. For $s$, equality ensures regularity. Raw Euler trace $T_{\mathrm{raw}}$ uses constant coefficients. For $T_{\mathrm{raw}}$, the coordinates restore its marked component. $T_{\mathrm{raw}}$ matches the top component over $\mathbb K$ by cohomology concentration and \eqref{eq:B-Jordan-top-decomposition}. For $E_{\psi,\beta}$, use \cite[Proposition 4.11]{BonnafeDatRouquierII}, and normalizer induction for $N$ retains concentration by \cite[Lemma 2.14]{RuhstorferAMJordan}. Then, for $h$, the fiber-product comparison with \eqref{eq:B-Jordan-coordinate-return} gives $(\operatorname{Tr}E_{\chi,\theta})^h=\operatorname{Tr}E_{\chi,\theta}$ and $(\operatorname{Tr}E_{\psi,\beta})^h=\operatorname{Tr}E_{\psi,\beta}$.

For $P_\theta$, the invariant-tensor formula is $P_\chi(x)=\left.(E_{\chi,\theta}(x,a)\otimes P_\theta(a))\right|_{(E_{\chi,\theta}\otimes V_\theta)^L}$ by \cite[Corollary 2.5]{GMdraft}. Locally use $E_{\psi,\beta}$ and $P_\beta$ in the same formula. Since $(\theta,\beta)$ shares factors and mixed functions, \refstepcounter{equation}\label{eq:B-Jordan-common-mixed-chain}$\alpha_\chi=\alpha_\theta=\alpha_\beta=\alpha_\psi$ and $\mu_\chi=\mu_\theta=\mu_\beta=\mu_\psi$, with common centralizer scalars. The decomposition in \eqref{eq:B-Jordan-top-decomposition} and its local Morita counterpart give multiplicity one for $E_{\chi,\theta}$ and $E_{\psi,\beta}$. For $\chi|_L$, this does not force $\theta$ to occur with multiplicity one.
\end{proof}

\begin{lemma}\label{lem:B-even-jordan-cyclic-block-squares}
Retain $(\theta,\beta)$, its actual Jordan components $E_{\chi,\theta},E_{\psi,\beta}$, and the mixed comparison for each $h$ from Lemmas~\ref{lem:B-even-jordan-top-field} and~\ref{lem:B-even-jordan-mixed-top}. Now let $C_0$ be an ordinary intermediate quotient. Assume $C_0$ cyclic, with Hall $\ell'$ subgroup $C_0'$ and selected genuine extensions $\widehat\chi,\widehat\psi$. Then
\begin{itemize}
\item[(i)] On $C_0'$, the whole-block splendid complex $\mathcal R$ gives the actual Brauer square for $D$. $\operatorname{bl}(\widehat\psi|_{N_{XC_0'}(D)})^{XC_0'}=\operatorname{bl}(\widehat\chi|_{XC_0'})$ for every common quotient coefficient $\gamma$.
\item[(ii)] For the normal $\ell$-group quotient $C_0/C_0'$, invariant lower blocks have unique covers. $N_X(D)$ is the endpoint. For $(\widehat\chi,\widehat\psi)$, ordinary intermediate-block identities hold for $\gamma$ arbitrary. The extended splendid complex for $C_0'$ uses only the Hall $\ell'$ layer. For $C_0$, the remaining $\ell$-part uses genuine top actions on $M_X,M_N$ and unique block covering.
\end{itemize}
\end{lemma}
\begin{proof}
(i) By hypothesis, $C_0$ is an ordinary intermediate quotient. Assume $C_0$ cyclic, with Hall $\ell'$ subgroup $C_0'$. The genuine $C_0'$ action uses the product complex over $\underline{\mathbf X}$ with whole-block cuts. Since $|C_0'|$ is a unit in $\mathcal O$, for the Rickard model $\mathcal R$ average inverse and evaluation homotopies for $C_0'$-equivariance. For each $\ell$-subgroup $R$ in the enlargement, the base contains $R$, so the diagonal defect condition for $D$ is unchanged. By \cite[Lemma 1.20 and Remark 1.21]{RuhstorferJordan}, layer $C_0'$ gives the actual Brauer square for $(\widehat\chi,\widehat\psi)$.

The source identity for $(\theta,\beta)$ transfers by both top functors to \refstepcounter{equation}\label{eq:B-Jordan-layer-block-square}$\operatorname{bl}(\widehat\psi|_{N_{X C_0'}(D)})^{X C_0'}=\operatorname{bl}(\widehat\chi|_{X C_0'})$. By \cite[Lemma 2.14]{RuhstorferAMJordan}, Harris--Kn\"orr compatibility for $E_{\chi,\theta},E_{\psi,\beta}$ uses actual Brauer components. $\gamma$ is a common quotient coefficient with $\gamma|_D=1$. For $D$, tensoring $\gamma$ preserves the square on both sides. $C_0'$ has it for every coefficient.

(ii) Since $C_0/C_0'$ is an $\ell$-group, use genuine top extensions $\widehat\chi,\widehat\psi$. Their restrictions $\chi',\psi'$ are irreducible and invariant, with $C_0$-invariant blocks. Thus over $C_0'$, unique covering lifts the identity to $C_0$. Apply this for every $C_0$ and each common quotient line. The $\ell'$ coefficients use the Brauer square, while $\ell$-primary coefficients leave blocks unchanged. Thus $(\chi,\psi)$ satisfies ordinary intermediate identities of \eqref{eq:B-Jordan-common-mixed-chain}.

On $\ell'$ Hall layers $C_0'$, use the extended splendid complex. For $C_0$, genuine top actions on $M_X,M_N$ and unique covering handle $C_0$. For $C_0$, no full-field extended splendid complex $\mathcal C$ as in \cite[Remark 5.12]{RuhstorferJordan} is needed. $N_X(D)$ is the local endpoint with source $N_L(D)$. Pullback from cyclic image $A_{\mathrm{out}}$ retains common kernel scalars by \cite{Feitdraft,GMdraft}.
\end{proof}

\begin{lemma}\label{lem:B-even-semisimple-levi-source}
Let $q=2^f$, $G=B_n(q)\cong\mathrm{Sp}_{2n}(q)$ with $n\ge3$, and let $\ell$ be odd. Let $s\ne1$ be a semisimple $\ell'$-label of a block of $G$, and let $L$ be the actual $F$-stable Levi dual to $C_{G^*}(s)$. Then
\begin{itemize}
\item[(i)] The connected centralizer $C_{G^*}(s)$ is a proper Levi with factor $\mathrm{Sp}_{2a}(q)$ and general linear or unitary packets. $a<n$. The actual dual Levi $L$ has factorization \eqref{eq:B-even-nonunipotent-Levi}. Thus its central label $s$ defines a genuine $\ell'$-line $\lambda_s$ of $L$. The product $c_0=c_B\otimes\bigotimes_i c_i\otimes\bigotimes_j c_j$ tensors unipotent factor blocks. Thus $c=\lambda_s c_0$ has actual product defect group $D$.
\item[(ii)] Tensor the whole-unipotent $B_a(q)$ correspondence with linear/unitary correspondences on $L$. This gives the source relation at $N_L(D)$, retaining actual field and graph returns. $L$ moreover retains actual determinant returns. For $L$, retain factor-permutation returns. $L$ carries $\lambda_s$ with a genuine $\ell'$-primary extension $T$ on cyclic field inertia. For $T$, local restriction gives common factors. For $T$, mixed comparisons match on both sides.
\end{itemize}
\end{lemma}
\begin{proof}
(i) $G$ has each block labeled by $\ell'$ semisimple parameters $s$. If $s=1$, use the unipotent-block construction above. $s\ne1$ from now on. In characteristic $2$, the central kernel $\mu_2$ of $\mathrm{Sp}\to\mathrm{PSp}$ is trivial on algebraically closed points. $H^1(\mathbb F_q,\mu_2)=\mathbb F_q^\times/(\mathbb F_q^\times)^2=1$. Thus on natural symplectic module $V$, finite-point data of $s$ has a unique realization.

Since $s$ has odd order and $-1=1$, one symplectic residual space occurs at $1$. Other eigenvalues $\zeta$ belong to reciprocal pairs or $F$-packets which are self-reciprocal. Thus $C_{G^*}(s)^F$ has factors
\[
 C_{G^*}(s)^F\cong\mathrm{Sp}_{2a}(q)
 \times\prod_i\mathrm{GL}_{m_i}(q^{d_i})
 \times\prod_j\mathrm{GU}_{m_j}(q^{d_j}),\, a<n.
\]
The geometric centralizer $C_{G^*}(s)$ is connected and a proper $F$-stable Levi. Its dual actual Levi $L\le G$ has factors \refstepcounter{equation}\label{eq:B-even-nonunipotent-Levi}\(L\cong B_a(q)\times\prod_i\mathrm{GL}_{m_i}(q^{d_i})\times\prod_j\mathrm{GU}_{m_j}(q^{d_j}).\) Use the selected $L$ embedding. $L$ retains field and determinant returns. Moreover, $L$ retains factor-permutation returns. The characteristic-$2$ isogeny and square calculation for $L$ account for finite-point realization on $V$.

Since $L^*=C_{G^*}(s)$, the parameter $s$ is central in $L^*$ and defines a genuine $\ell'$ line $\lambda_s$ of $L$. On residual $B_a(q)$, the restriction $\lambda_s|_{B_a(q)}=1$. On each linear or unitary packet $H$, the restriction $\lambda_s|_H$ is a determinant or Norm line. $\lambda_s$ thus matches the integral series for $s$ with the unipotent component. $c=\lambda_s c_0$ has $c_0=c_B\otimes\bigotimes_i c_i\otimes\bigotimes_j c_j$, where $c_B,c_i,c_j$ are arbitrary unipotent blocks. Thus $\lambda_s$ preserves defect. Choose $D$ as the actual product defect of $c_0$.

(ii) For residual $B_a(q)$, use whole-unipotent correspondence. Thus $a=0$ uses identity, and $a=1$ uses rank-one correspondence. For $\mathrm{GL}_{m_i}(q^{d_i})$ and $\mathrm{GU}_{m_j}(q^{d_j})$, use unipotent constructions from \ref{sec:linear-all-weights} and \ref{sec:unitary-periods}. Write $A_L$ for the root-preserving action image. $L$ uses inner and field actions. For $H$, signed field and graph transports act. $A_L$ comprises these and equal-factor permutations. $B_2$ has no exceptional graph direction. For $N_L(D)$, tensor the actual Norm model $M_{\mathrm{Norm}}$ with actual common-place model $M_{\mathrm{cp}}$. The source relation for $N_L(D)$ uses the same coefficient matrices $A$ and actual returns for $H$.

For cyclic field inertia, extend $\lambda_s$ to a genuine $\ell'$ line $T$. For $a^r=v$, choose an $\ell'$ root $\alpha$ with $\alpha^r=\lambda_s(v)$ and set $T(a)=\alpha$. The group $\Omega_{\ell'}$ of prime-to-$\ell$ roots is divisible, so $\alpha$ exists. $\alpha$ may lack uniqueness or Galois-invariance. $T$ is restricted locally. If $h=(b,\sigma)$ stabilizes the marked source, then $s$ and $\lambda_s$ are fixed. Tensor both models by $T$ and its restriction. Both have comparison $T^h/T$, with common factor and return. For $u$ moving, use common geometric orbit transport.
\end{proof}

\begin{lemma}\label{lem:B-even-nonunipotent-block-transfer}
$s\ne1$ is the $\ell'$ label of Lemma~\ref{lem:B-even-semisimple-levi-source}, with actual Levi $L$, source block $c$, defect group $D$ and common line $T$. For cyclic quotient $C_0$, top modules $M_X,M_N$ follow Lemmas~\ref{lem:B-even-jordan-top-field}--\ref{lem:B-even-jordan-cyclic-block-squares}. The same lemmas give $(\chi,\psi)$ block-square transport. For $s$, integral whole-block cuts of $b,c$ give global/local Morita square \eqref{eq:B-even-nonunipotent-square} at $N_G(D)$. Height and mixed comparison for $(\chi,\psi)$ are preserved. For intermediate groups $H$, Hall $\ell'$ and cyclic normal $\ell$ layers give ordinary block identities for $(\chi,\psi)$ with the same coefficients, including $\ell\mid f$. The integral cut uses $s$ and retains each height-zero $\ell$-element label $t$ without separate integral $e_t$.
\end{lemma}
\begin{proof}
For $\ell'$ label $s$, use integral series complex $C_U$ and whole-block cuts of $b,c$. At $N_G(D)$, the $\Delta D$-Brauer complex and block cuts give $M_N$ by actual normalizer induction. Global $M_X$ with $M_N$ gives the square for $(b,c)$
\refstepcounter{equation}\label{eq:B-even-nonunipotent-square}\[
 \begin{array}{ccc}
 \Irr_0(G,b)&\longleftrightarrow&\Irr_0(L,c)\\
 \downarrow&&\downarrow\\
 \Irr_0(N_G(D),b_D)&\longleftrightarrow&\Irr_0(N_L(D),c_D).
 \end{array}
\]
Thus the right edge for $N_L(D)$ is the source relation. On $N_G(D)$, the left edge composes remaining arrows. $D$ and degree identities for $M_X,M_N$ thus preserve height. $D=1$ uses the identity system on $G=N_G(D)$.

For $M_X,M_N$, field action follows \cite[Propositions 5.7 and 5.10 and Theorems 5.8 and 5.11]{RuhstorferJordan}, with stable Levi $L$ and its idempotent $e_L$ from \cite[Proposition 4.9]{RuhstorferJordan}. The independent graph action is $1$, and field action permits $\ell\mid f$. The common-component construction for $(\chi,\psi)$ gives \eqref{eq:B-Jordan-common-mixed-chain} for characters of \eqref{eq:B-even-nonunipotent-square}. For $(M_X,M_N)$, the Brauer square on $C_0'$ gives \eqref{eq:B-Jordan-layer-block-square} with the same coefficients. Cyclic $\ell$-direction uses unique covering. $A_{\mathrm{out}}$ pullback retains the actual normalizer $N_G(D)$ and kernel scalars.

Moreover, the $\ell'$ label $s$ drives integral transfer. Unipotent source blocks $c_0$ include variable $\ell$-element labels $t$. Thus whole-block construction retains $t$ without a separate integral $e_t$. Coefficient Galois sends $s$ to $s^k$, with $(k,|s|)=1$ and $C_{G^*}(s^k)=C_{G^*}(s)$. Then ordinary restoration uses marked Levi $L$ and actual return in $T$. For the mixed parameter $(s,t)$, transport the square over its orbit.

$G=B_n(q)$ satisfies the assertion for odd $\ell$, using source relation and square \eqref{eq:B-even-nonunipotent-square}. For $n\ge3$, include $q=2$ and $\ell=3$. Odd-characteristic Spin fibers and nonlinear $A_1$ packets retain separate constructions. For rank $2$, exceptional graph-field action $\sigma_{\mathrm{exc}}$ retains a separate construction.
\end{proof}

\begin{proof}
For $G=B_n(q)$, prove Proposition~\ref{prop:B-even-source-Jordan-transport}. On $t=1$, use Lemma~\ref{lem:B-even-canonical-fiber} for source block $c$, defect $D$ and the fixed canonical extension. For $Q$, Lemma~\ref{lem:B-even-monomial-source-normalizer} gives the actual $N_G(Q)$. Lemma~\ref{lem:B-even-monomial-mixed-field} supplies common mixed source models $(\chi,\psi)$ with their actual field return. For $(\chi,\psi)$, Lemma~\ref{lem:B-even-monomial-source-block} gives the block relation at $N_G(Q)$ and canonical-series composition.

For $\ell$-primary $t$ of height zero, Lemma~\ref{lem:B-even-whole-block-dade-field} gives $I$ as the pure-field Dade image. $y$ denotes a representative when the $2$-primary layer is nontrivial. $t$ uses Lemma~\ref{lem:B-even-whole-block-anchor} for $B_{\widehat\lambda}$, its whole-block field anchor. Thus $K_t$ satisfies its stable-Levi conditions. For $t$, Lemma~\ref{lem:B-even-height-zero-primary-source} gives the actual factors of $K_t$ and global/source map. By Lemma~\ref{lem:B-even-primary-line-mixed-induction}, $t$ has common primary extension $T$ and mixed induction transport. For $t$, Lemma~\ref{lem:B-even-primary-whole-block-relation} supplies the whole-block relation.

$s\ne1$ uses Lemma~\ref{lem:B-even-jordan-top-field} for $M_X,M_N$ with actual field returns. By Lemma~\ref{lem:B-even-jordan-mixed-top}, $E_{\chi,\theta},E_{\psi,\beta}$ transport factors and mixed functions for $(\chi,\psi)$. Their centralizer scalars also agree. For $N_G(D)$, Lemma~\ref{lem:B-even-jordan-cyclic-block-squares} gives ordinary block identities on $(\chi,\psi)$. For $s$, Lemma~\ref{lem:B-even-semisimple-levi-source} supplies actual factors of $L$, source systems and common line $\lambda_s$. By Lemma~\ref{lem:B-even-nonunipotent-block-transfer}, the $s$-source relation for $(\chi,\psi)$ passes the actual whole-block square. $s=1$ follows from Lemma~\ref{lem:B-even-primary-whole-block-relation}. Thus $G$ satisfies the result, including $q=2$ and $\ell=3$.
\end{proof}

\section{Blocks with Weil sources}\label{sec:B-weil}

\begin{lemma}\label{lem:B-nonlinear-Weil-parity-period}
Let $q=r^f$ and $e$ be odd, and suppose $\ell$ is odd with $\operatorname{ord}_\ell(q)\in\{e,2e\}$. Put $\mathsf Q=q^e$, and take $\varepsilon=1$ or $-1$ when the order is $e$ or $2e$, respectively. For $V_\delta$, use the split Weil model. When $\varepsilon=-1$, use its special-unitary realization. Then
\begin{itemize}
\item[(i)] $\chi=\chi_{-\varepsilon,\pm}$ has defect zero on derived $\mathrm{SL}_2(\varepsilon\mathsf Q)$. For $\chi$, branch labels and field comparisons follow.
\item[(ii)] $V_\delta$ parity traces arise via Shintani norm $N_j$ in odd degree, with field trace $(q^{\gcd(e,j)}+\delta)/2$ for $0\leq j<e$.
\item[(iii)] For $\chi=\chi_{-\varepsilon,\pm}$, a genuine extension over $C_e$ gives the $\chi$ matrix algebra and covering-block labels.
\end{itemize}
\end{lemma}
\begin{proof}
(i) $q=r^f$ and $e$ are odd, with
$d=\operatorname{ord}_\ell(q)$ equal to $e$ or $2e$. Put
$\varepsilon=1$ or $-1$, respectively, and write $\mathsf Q=q^e$. By \cite[Table 1]{BroughRuhstorferEquivariantAM}, isolated source has nonlinear factor $\mathrm{SL}_2(\varepsilon\mathsf Q)$ in the exchanged-factor case. For $\varepsilon=-1$, take the special-unitary realization.

For $\varepsilon=1$, let $\omega_{\mathsf Q}$ be the Weil
representation on $\mathbb C[\mathbb F_{\mathsf Q}]$ associated
with $\psi_{\mathsf Q}(x)=
\zeta_r^{\operatorname{Tr}_{\mathsf Q/r}(x)}$. Put
$(Rv)(x)=v(-x)$ and $V_\delta=\ker(R-\delta I)$ for
$\delta\in\{1,-1\}$. The two additive square classes give $V_\delta$ irreducible characters $\chi_{\delta,+},\chi_{\delta,-}$ on
each parity space. With $\eta_{\mathsf Q}$ the quadratic
character, their degrees are
$\chi_{\delta,\pm}(1)=(\mathsf Q+\delta)/2$, and the central
element acts by
$\omega_{\mathsf Q}(-I)|_{V_\delta}
=\delta\eta_{\mathsf Q}(-1)I$.

The canonical central-defect packet takes
$\delta=-\varepsilon$. As $\ell$ is odd and divides
$\mathsf Q-\varepsilon$, the other factor
$\mathsf Q+\varepsilon$ is an $\ell$-unit. Consequently
$v_\ell(\chi_{-\varepsilon,\pm}(1))
=v_\ell(\mathsf Q-\varepsilon)
=v_\ell(|\mathrm{SL}_2(\mathsf Q)|)$.
Thus $\chi_{-\varepsilon,\pm}$ have defect zero on derived $\mathrm{SL}_2(\varepsilon\mathsf Q)$. The actual Levi retains its central $\ell$-torus in the source.

For $\chi$, \cite[Lemma 4.12]{GMdraft} gives the half-degree field
$\mathbb Q(\sqrt{\eta_{\mathsf Q}(-1)\mathsf Q})$. Since $e$ is
odd, $\eta_{\mathsf Q}(-1)=\eta_q(-1)$, and the $\mathsf Q$ square root differs from its $q$ counterpart by the rational factor
$q^{(e-1)/2}$. For $\sigma(\zeta_r)=\zeta_r^{c_\sigma}$, the
branch-exchange sign is
$\eta_{\mathsf Q}(c_\sigma)=\eta_q(c_\sigma)$. Hence the packet and residual $\chi$ labels agree.

Let $P_rv(x)=v(x^{r^{-1}})$ in the function basis, where
$x\mapsto x^{r^{-1}}$ is inverse Frobenius on
$\mathbb F_{\mathsf Q}$. Then $P_r^{fe}=1$, $P_q=P_r^f$ and
$P_q^e=1$. If a coefficient automorphism $\sigma$ stabilizes the selected branch, odd $e$ allows a choice
$s\in\mathbb F_q$ with $s^2=c_\sigma$. Put $D_sv(x)=v(sx)$.
The Weil generator formulas give
$D_s\omega_{\mathsf Q}(g)D_s^{-1}=\omega_{\mathsf Q}(g)^\sigma$ and $[D_s,R]=[D_s,P_q]=1$.
For the full prime-field matrix, $s^r/s=\pm1$ and
$D_{-s}=\delta D_s$ on $V_\delta$. If $f$ is even, choose
$s\in\mathbb F_{r^2}$. Then $s^r/s=(c_\sigma/r)$. Thus standard-branch comparison is $1$ for $\delta=1$ and
$\epsilon_\sigma=(c_\sigma/r)$ for $\delta=-1$. If $f$ is odd,
branch stability forces $c_\sigma$ to be a square in
$\mathbb F_r$, and both comparisons are $1$. For the other branch, use a $\mathbb F_q$ nonsquare, which remains
nonsquare over $\mathbb F_{\mathsf Q}$. Retain diagonal correction \cite[Lemma 4.11]{GMdraft}, whose field scalar $\alpha$ satisfies
$\alpha^{fe}=\omega_\chi(-I)^{-1}$. Thus the ambient $f$-period return is retained separately.

(ii) For $\Phi=F_q$, $0\leq j<e$ and $s=\gcd(e,j)$, the canonical extension in \cite[Theorem 4.1 and Section 4]{HenniartWangWeilShintani} on the $\mathbb F_{\mathsf Q}$ function basis satisfies
$\operatorname{Tr}(\omega_{\mathsf Q}(g)P_q^j)
=\operatorname{Tr}\omega_{q^s}(N_j(g\Phi^j))$,
where $N_j$ is the Gyoja--Shintani norm. For $V_\delta$ parity, use the projector $(I+\delta R)/2$ and
$R=\eta_{\mathsf Q}(-1)\omega_{\mathsf Q}(-I)$. Thus
\[
 \operatorname{Tr}_{V_\delta}(\omega_{\mathsf Q}(g)P_q^j)
 =\tfrac12\left[
 \operatorname{Tr}(\omega_{\mathsf Q}(g)P_q^j)
 +\delta\eta_{\mathsf Q}(-1)
 \operatorname{Tr}(\omega_{\mathsf Q}((-I)g)P_q^j)\right].
\]
Since $e/s$ is odd, the norm of $-I$ is $-I$ and
$\eta_{\mathsf Q}(-1)=\eta_{q^s}(-1)$. Applying the full trace
identity to $g$ and $(-I)g$ yields the half-degree identity
$\operatorname{Tr}_{V_\delta}(\omega_{\mathsf Q}(g)P_q^j)
=\chi_{\delta,q^s}(N_j(g\Phi^j))$.

On the pure field coset, $P_q^j$ fixes $q^s$ function-basis
points, while $RP_q^j$ fixes only $0$ because $e/s$ is odd.
Hence $\operatorname{Tr}_{V_\delta}(P_q^j)=(q^s+\delta)/2$.
Thus the positive $V_\delta$ trace fixes the phase. Odd $e/s$ is essential, since even degree yields $1$ as the norm of $-I$.

(iii) Restore the nonsquare branch over $q$. Choose subsequent square-root dilation over $q$ as well. Both then commute with $P_q$. Thus the mixed stabilizer on $C_e$ uses base-branch comparison for $\chi$. The derived factor and genuine $\chi$ extension give
$\mathcal O[\mathrm{SL}_2(\mathsf Q)\rtimes C_e]e_{\chi}\cong\operatorname{Mat}_{\chi(1)}(\mathcal O)\otimes\mathcal OC_e$.
Each quotient line of $C_e$ labels a distinct defect-$0$ covering block, with $\mu_e$ values fixed by $\mathcal H_\ell$. This concerns the derived factor and $C_e$. Below, retain actual Tits rotation for $C_e$ and the central torus.
\end{proof}

\begin{lemma}\label{lem:B-nonlinear-rotation-permutation}
For odd $e$, use the model in Lemma~\ref{lem:B-nonlinear-Weil-parity-period}. Let $K=L_0H'$ be the case-$2$ source with active factors $L_i\cong\mathrm{SL}_2(\varepsilon q^e)$, and let $c_i'$ be the actual paired rotations of $K$. On the equal-branch $K$ packet model, the $C_i$ implement rotations, extending it from $K$ to $KC'$. Thus the $C_i$ traces and center returns satisfy \eqref{eq:B-A1-all-rotation-traces}. The $K$ tensor flips satisfy \eqref{eq:B-A1-permutation-square} and extend to $(KV')_{\lambda_K}$.
\end{lemma}
\begin{proof}
Use the groups and $K$ Chevalley identifications of
\cite[Sections 8--9]{BroughRuhstorferEquivariantAM}, so
$L_0=L_1\times\cdots\times L_t\times B_m(q)$ and $K=L_0H'$,
where $L_i\cong\mathrm{SL}_2(\varepsilon\mathsf Q)$ and $t$ counts active packets. Let $z=h_0$ be the ambient Spin
center and $z_i=-I\in L_i$ the center of $L_i$. For the canonical $K$-character put
$\zeta=\omega_{\lambda_K}(z)\in\{1,-1\}$ and
$\varrho_i=\omega_{\chi_i}(z_i)=-\varepsilon\eta_q(-1)$.
The character fixes both scalars, with $z$ and
$z_i$ kept distinct.

The actual paired rotations $c_i'$ satisfy
$[c_i',c_j']=1$ and $(c_i')^{2e}=z$ by
\cite[Lemma 8.3]{BroughRuhstorferEquivariantAM}. They centralize
$H'$, and each $c_i'$ acts on $L_i$ while centralizing other factors and the $B_m(q)$ core.

Let $w=\left(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\right)$.
Then $w^2=z_i$, and transpose-inverse on $\mathrm{SL}_2$ is
$\operatorname{Int}(w)$. In the unitary realization the natural
$F_q$ satisfies $F_q^e=\operatorname{Int}(w)$. Choose $B$ by Lang
transport with $B^{-1}F_q(B)=w$, identifying
$\operatorname{Int}(w)F_q$ with split Frobenius. The transported
$BwB^{-1}$ is rational and has square $-I$. Thus a rational inner conjugation restores $w$. Under this transport,
$\operatorname{Int}(w)^bF_q^a$ has split inner bit
$b+a\pmod2$ and field exponent $a\pmod e$. Thus the bit for unitary $F_q$ remains.

The Tits twist is $v=(v')^{k_\varepsilon}$, where
$k_\varepsilon=2$ for positive period and $k_\varepsilon=1$ for
negative period. By \cite[Lemma 9.5]{BroughRuhstorferEquivariantAM},
the element $x=v'(\prod_i c_i')^{-1}$ centralizes the active
factors. Since $\operatorname{Int}(v)F_q$ is the chosen
Frobenius, the action $U_i$ of $c_i'$ satisfies
$U_i^{k_\varepsilon}=F_q^{-1}$. In positive period it also has
$U_i^e=\operatorname{Int}(w)$. In split coordinates, left-conjugation gives
\refstepcounter{equation}\label{eq:B-A1-correct-rotation-exponent}$U_i=\operatorname{Int}(w)\Phi_q^{s_\varepsilon},
 s_\varepsilon=\begin{cases}(e-1)/2&\varepsilon=1,\\-1&\varepsilon=-1.
 \end{cases}$.
For negative period this is the $q$-compatible framing. In the
positive case $2s_\varepsilon\equiv-1\pmod e$, using the same convention for $F_q$ returns.

Thus in split case put $C_{i,0}=\omega_i(w)P_q^{s_\varepsilon}$.
The operators $P_q$ and $\omega_i(w)$ commute, and $e$ is odd.
Hence $C_{i,0}^{2e}=\varrho_i I$. Put
$\gamma_i=\zeta\varrho_i^{-1}$ and choose
\refstepcounter{equation}\label{eq:B-A1-rotation-fourth-root}\(\beta_i=\begin{cases}1&\gamma_i=1,\\i&\gamma_i=-1,
 \end{cases}\; C_i=\beta_i C_{i,0}.\)
Since $e$ is odd, $\beta_i^{2e}=\gamma_i$ in both cases.
Consequently $C_i^{2e}=\zeta I$, matching the actual relation
$(c_i')^{2e}=z$. Place $C_i$ in its tensor position, retaining the $H'$ character. Thus the $C_i$ commute, implement prescribed conjugations and share $z$ power. With
the actual intersection $C'\cap K=\langle z\rangle$, they extend the selected $K$-model genuinely to $KC'$.

The centralizing element $k_i=(c_i')^ew^{-1}$ satisfies
$k_i^2=zz_i^{-1}$ and acts by
$\omega(k_i)=\beta_i^e\varrho_i^{(e-1)/2}$. The factor
$\varrho_i^{(e-1)/2}$ records the actual value of
$\omega_i(w)^{e-1}$. Any two choices of $\beta_i$ differ by a
$2e$th root, fixed by $\mathcal H_\ell$ because
$2e\mid\ell-1$. Thus the new coefficient comparison is $1$ if
$\gamma_i=1$, and $\sigma(i)/i=i^{\ell^j-1}$ if $\gamma_i=-1$
and $\sigma$ acts on $\ell'$ roots by the $\ell^j$th power.
In particular, $i$ can move when
$\ell\equiv3\pmod4$.

For any integer $k$ and $g\in L_i$, use the preceding odd $N_j$ norm. Since $P_q$ commutes with $\omega_i(w)$, the actual inner
matrix $w^k$ remains in the trace, namely
\begin{equation}\label{eq:B-A1-all-rotation-traces}
 \operatorname{Tr}_{V_{\delta_i}}(\omega_i(g)C_i^k)
 =\beta_i^k\chi_{\delta_i,q^h}
       (N_j(gw^k\Phi^j)),\;
 h=\gcd(e,k),\; j\equiv s_\varepsilon k\pmod e.
\end{equation}
Here $\gcd(s_\varepsilon,e)=1$. For $j=0$, use $h=e$ and the
identity norm. Replacing $k$ by $k+2e$ multiplies the trace by
$\beta_i^{2e}\varrho_i=\zeta$, matching the $z$ return.
For several packets use this $K$ tensor model. The character
$\lambda_K$ has defect zero and $KC'/K\cong(C_{2e})^t$ is
$\ell'$ abelian, so the genuine $\lambda_K$ extension linearizes the crossed block algebra. $\Irr((C_{2e})^t)$ labels describe covering blocks. Their affine $\mathcal H_\ell$ change is \eqref{eq:B-A1-rotation-fourth-root}.

Thus the $P'$ squares retain both centers. Put
$h_k=\prod_{a\in O_k}h_{e_a}(\varpi)$, where $\varpi^2=-1$.
Consequently, the Spin cocharacter identity is
$h_{e_a}(\varpi)h_{e_b}(\varpi)=h_{e_a-e_b}(-1)z$. Short and long coroots differ by $2e_b$, and
$h_{e_b}(-1)=z$. Multiplication over the $e$ coordinates of a
packet gives $z_i=h_{2i-1}h_{2i}z^e=h_{2i-1}h_{2i}z$,
since $e$ is odd. For unitary action, $h_\alpha(-1)=h_{-\alpha}(-1)$ for a reversed long root.
Thus $p_i'$ lifts satisfy
\refstepcounter{equation}\label{eq:B-A1-permutation-square}$(p_i')^2=h_{2i-1}h_{2i}h_{2i+1}h_{2i+2}=z_i z_{i+1}$.
All canonical $\varrho_i$ agree, so $\lambda_K((p_i')^2)=1$,
including when $\zeta=-1$. These squares generate the kernel, hence $\lambda_K$ kills it. The common Spin center $z$ remains present. Thus the type-$A$ braids are Tits relations. Distant $K$ commutations also have Tits relations. Hence $K$ tensor flips satisfy braids, squares, and $C_i$ conjugations. Equal factors have the same $\beta_i$,
so no permutation scalar appears. The $K$ packet model extends to $(KV')_{\lambda_K}$, with $V'=C'\rtimes P'$.
For other orbits, transport the $K$ tensor positions. The $K$ calculation asserts nothing for unequal $\varrho_i$.
\end{proof}

\begin{lemma}\label{lem:B-nonlinear-field-return}
Assume the odd-period case-$2$ source and the equal-branch $K$ model of Lemma~\ref{lem:B-nonlinear-rotation-permutation}. For each label $\eta$ and actual field inertia generated by $F_r^u$, the operators give a genuine $F_r^u$ extension. Its return is \eqref{eq:B-A1-positive-field-return} or \eqref{eq:B-A1-negative-field-return}. For $\eta$, \eqref{eq:B-A1-pure-field-comparison} retains core and root terms, plus $\eta$ self-twists.
\end{lemma}
\begin{proof}
Use $z,\zeta,z_i,\varrho_i,c_i',C_i$ and $V'=C'\rtimes P'$ from Lemma~\ref{lem:B-nonlinear-rotation-permutation}. For equal branches set $\varrho=\varrho_i$ and $\beta=\beta_i$. Use the field operators $P_r,P_q$ of Lemma~\ref{lem:B-nonlinear-Weil-parity-period}.

For the full $F_r$ return, retain the source Tits element
$v'=(v_{l,0})^{2t},  v=(v')^{k_\varepsilon},
   x=v'(c_1'\cdots c_t')^{-1}.$
By the preceding central identities, $x\in K$, $x^2=1$, and $x$ is scalar on this model. Put $\xi=\omega_{\lambda_K}(x)\in\{1,-1\}$. For example, if $x=z^a(h_1\cdots h_{2t})^b$, then $\xi=\zeta^a(\varrho\zeta)^{bt}$. Thus $\xi$ is the value, with group return
\refstepcounter{equation}\label{eq:B-A1-full-Tits-return}$v=x^{k_\varepsilon}(c_1'\cdots c_t')^{k_\varepsilon}.$

Choose the regular $F_r$-stable transversal of \cite[Lemma 9.6]{BroughRuhstorferEquivariantAM}, with common preferred $L_i$ additive branch. Clifford theory restores other $K$ Levi and regular fibers. For canonical $\Lambda$ on $KV'$, take a relative label $\eta$ of $W=V'/H'\cong C_{2e}\wr\mathfrak S_t$, and put $\overline c=(c_1'\cdots c_t')H'\in Z(W)$ and $\gamma_\eta=\eta(\overline c)/\eta(1)\in\mu_{2e}$.
The field automorphism fixes actual $V'$ relative lifts and fixes the $\eta$-space pointwise. Thus $\eta$ is unrestricted. Impose height zero via $\eta$ and the height formula.

Suppose $F_r^u$ generates the actual ordinary core inertia, $u\mid f$, and put $F_1=f/u$. Then choose its existing core intertwiner $T_\kappa$ with $T_\kappa^{F_1}=1$ and retain its Galois comparison. For $\varepsilon=1$ put $s=(e-1)/2$. Then the packet matrix satisfies
$C_i^{-2}=\beta^{-2}\varrho^{-1}P_q^{-2s}=\zeta P_q.$
For $S_u=(\bigotimes_iP_r^u)\otimes T_\kappa\otimes I_\eta$, equation~\eqref{eq:B-A1-full-Tits-return} consequently gives
\refstepcounter{equation}\label{eq:B-A1-positive-field-return}$\rho_\eta(v^{-1})=\Gamma_+ S_u^{F_1}, 
 \Gamma_+=\zeta^t\gamma_\eta^{-2}.$
Since $P_r^f=P_q$ and $T_\kappa^{F_1}=1$, the $F_1$-st
power of $S_u$ is $(\bigotimes_iP_q)\otimes I$. Choose one
$\alpha$ with $\alpha^{F_1}=\Gamma_+$ and set $A=\alpha S_u$.
Then $A^{F_1}=\rho_\eta(v^{-1})$ is the actual field return.
When $\zeta=-1$ and $t$ is odd, retain the two-primary $\alpha$ root.

For negative period, use an $r$-compatible unitary framing for
every $f$. The connected one-dimensional torus
$\mathbf T=C_{\mathrm{SL}_2}(w)$ has surjective norm, so choose $t_0\in\mathbf T(\mathbb F_{\mathsf Q})$ with
$N_{\mathsf Q/r}(t_0)=w^{-1}$. The split transported field map is $\operatorname{Int}(t_0)F_r$.
Any $t_0$ choices differ by norm one. Thus $\mathbf T$ Hilbert--90 gives a coboundary. Use $t_0$ transport on both sides, without requiring $f$ odd or $\ell\nmid f$.

Thus put $B_0=\omega(t_0)P_r$. The norm
condition gives $B_0^{fe}=\omega(w^{-1})$. Thus set
$C_i=\beta B_0^{-f}$ with $\beta^{2e}=\zeta\varrho$. Then
$C_i^{2e}=\beta^{2e}B_0^{-2fe}=\zeta I$. Since $C_i$ is a scalar multiple of a $B_0$ power, field commutation holds on $c_i'$. Equal packets use the same $B_0$, so their tensor flips commute with $F_r$.
For $S_u=(\bigotimes_iB_0^u)\otimes T_\kappa\otimes I_\eta$,
the actual return becomes
\refstepcounter{equation}\label{eq:B-A1-negative-field-return}$\rho_\eta(v^{-1})=\Gamma_-S_u^{F_1}, 
 \Gamma_-=\xi^{-1}\beta^{-t}\gamma_\eta^{-1}.$
Choosing $\alpha^{F_1}=\Gamma_-$ and putting $A=\alpha S_u$
gives $A^{F_1}=\rho_\eta(v^{-1})$. The factors $\xi$, $\beta$,
and $\gamma_\eta$ are factors for the same $\rho_\eta$ and actual group. In particular, $\xi$ and $\beta$ are not set to $1$.

To compare the $q$-compatible rotation framing with the
$r$-compatible framing, first transport the $K$ branch by inner-diagonal action. The $c_i'$ intertwiners then
differ by $\nu_i\in\mu_{2e}$, since their $2e$-th powers agree.
Their product $\nu$ enters the relative central label. The $\Delta$ full-field correction satisfies $\Delta^{F_1}=\nu^{-k_\varepsilon}$ and can be chosen $\mathcal H_\ell$-fixed. Indeed, with
$h=\operatorname{ord}_\ell(r)$ and $d=h/(h,f)$, every odd prime
$a\mid e$ satisfies $v_a(h)=v_a(f)+v_a(e)$. Odd-primary roots have order dividing $h\mid\ell-1$.
For positive period, $k_\varepsilon=2$ kills the two-part of
$\nu$. For negative period, $d=2e$ gives
$v_2(h)=v_2(f)+1$, which also admits the required $2$-primary root. Thus only the $\nu$ framing difference is removed. Not every $\Gamma_\pm$ root becomes
$\mathcal H_\ell$-fixed.

For $\Gamma_\pm$, separate odd and $2$-primary parts. Choose an $\mathcal H_\ell$-fixed odd-primary root. Put $\Gamma_2=\zeta_{2^b}^c$ with $c$ odd.
Indeed, $b\leq1$ in positive period and $b\leq2$ in negative
period, namely $\xi$ is a sign, $\beta$ has order at most $4$, and
the two-part of $\gamma_\eta$ is a sign. Thus write
$F_1=2^aF_o$, with $F_o$ odd, and choose compatible roots. For $\sigma\in\mathcal H_\ell$ acting on
$\ell'$-roots by the $\ell^j$ power, take
\refstepcounter{equation}\label{eq:B-A1-explicit-field-two-root}$\alpha_2=\zeta_{2^{a+b}}^{\,c(F_o^{-1}\bmod 2^{a+b})},
   \frac{\sigma(\alpha_2)}{\alpha_2}=\alpha_2^{\ell^j-1}.$
Thus $\alpha_2^{F_1}=\Gamma_2$. When $\Gamma_2=1$, take
$\alpha_2=1$. Use the resulting same $\alpha$ on both sides,
without an independent $\mu_{F_1}$ adjustment. In negative
period, $2^{a+1}\mid\ell-1$, so the displayed ratio is $1$
for $b\leq1$. For $b=2$ it is also $1$ if
$2^{a+2}\mid\ell-1$. In the remaining critical case
$v_2(\ell-1)=a+1$, it equals $(-1)^j$. For positive period, retain the $\alpha_2$ ratio without an extra $2$-valuation bound.

For pure coefficient $\sigma$ in the actual stabilizer, comparison gives
\refstepcounter{equation}\label{eq:B-A1-pure-field-comparison}$\mu_\sigma(F_r^u)
 =\frac{\sigma(\alpha)}{\alpha}\,
 r_W(\sigma)^{ut}\,\mu_{\kappa,\sigma}(F_r^u),$
where $r_W(\sigma)=(c_\sigma/r)$ for negative-parity Weil factors when $f$ is even, and $r_W(\sigma)=1$ otherwise. Here
$\sigma(\zeta_r)=\zeta_r^{c_\sigma}$, as in \cite[Lemma 4.12]{GMdraft}. Thus common inner matrix $\omega(t_0)$ uses the full $L_i$ intertwiner without separate phase. The $\mu_{\kappa,\sigma}(F_r^u)$ term is the core comparison, not $1$.

Although ordinary $\eta$ models have $\mathcal H_\ell$-fixed values, extension values on $c_i'$ can change by
$\delta_\sigma(c_i')=\sigma(\beta)/\beta$. Thus stability of
$\rho_\eta$ requires the actual self-twist
$\eta\otimes\delta_\sigma\cong\eta$. It does not require $\Lambda$ and $\eta$ separately stable. Thus the $\eta$ intertwiner commutes with $F_r$, which is identity on the $\eta$ space. On $\overline c$, the
self-twist gives $\delta_\sigma(\overline c)=1$, matching the field return. Thus the $K$ construction recovers diagonals and Levi fibers. $\sigma$ comparison alone yields neither.
\end{proof}

\begin{lemma}\label{lem:B-nonlinear-Levi-Clifford}
For $e$ odd, use case-$2$ source $K$ and its canonical character. The ordinary $K$ normalizer model comes from Lemma~\ref{lem:B-nonlinear-rotation-permutation}. For $K$, use Lemma~\ref{lem:B-nonlinear-field-return} for field action. Take $I$ and central characters as below. For $I$, identity \eqref{eq:B-A1-Levi-inertia-central-product} holds. The $K$ fibers satisfy \eqref{eq:B-A1-Levi-all-fibers}, and $B_I$ satisfies \eqref{eq:B-A1-inertia-return-comparison} on actual groups. Moreover, the $I$ Clifford correspondents are genuine. Also $F_r$ extensions are ordinary and genuine. Thus $I$ mixed comparison passes through induction.
\end{lemma}
\begin{proof}
Retain $K$ and put $A_1^{\mathrm{act}}=L_1\times\cdots\times L_t$, $B_0=B_m(q)$, $K_0=A_1^{\mathrm{act}}\times B_0$, $K=K_0H'$, $M=KV'$, $N=LM$, and $L\cap M=K$.
Thus $A_1^{\mathrm{act}}$ is the rank-one product, with $H'\leq Z(L)$. For this choice, on $K_0$ the selected
$\chi_K$ restricts as $\chi_A\otimes\kappa$, with the same $L_i$ preferred half-Weil branch. Keep the $H'$ character and the value
$\zeta=\omega_{\chi_K}(z)$, including $\zeta=-1$. By \cite[Lemma 9.6]{BroughRuhstorferEquivariantAM}, the regular $F_r$-stable transversal supplies $K$ source and field transport. Yet $L_i$ branch stability is not asserted universally.

$I=L_{\chi_K},  C=C_L(A_1^{\mathrm{act}}), 
 C_\kappa=\{c\in C\mid \kappa^c=\kappa\}.$
Then an element $l\in L$ acts inner-diagonally on each $L_i$ and preserves derived components. The $L_i$ branches correspond to square classes. Thus $L_i$ branch stability means square determinant. For $l\in I$, choose $a_i\in L_i$ inducing
the same action as $l$ on $L_i$, and put $a=\prod_i a_i$.
Then $a^{-1}l$ centralizes $A_1^{\mathrm{act}}$ and stabilizes
$\kappa$, so it lies in $C_\kappa$. The reverse inclusion is immediate, so $I$ satisfies
\refstepcounter{equation}\label{eq:B-A1-Levi-inertia-central-product}$I=A_1^{\mathrm{act}}C_\kappa, 
 [A_1^{\mathrm{act}},C_\kappa]=1, 
 A_1^{\mathrm{act}}\cap C_\kappa=Z(A_1^{\mathrm{act}}).$
The active diagonal images lie in $(C_2)^t$, and the core image has order $1$ or $2$. Consequently $\bigl(\lvert L\rvert/\lvert I\rvert\bigr)$
is a power of $2$ and is an $\ell$-unit. Several active factors mean that $|L|/|I|$ need not be at most $2$.

Writing $Z_C=Z(C)$, the core centralizer has
$C/(B_0Z_C)\hookrightarrow\operatorname{Outdiag}(B_0),
   |C/(B_0Z_C)|\leq2.$
Indeed, if $c\in C$ acts inner on $B_0$, multiply by a matching $B_0$ inverse. The result centralizes
both $A_1^{\mathrm{act}}$ and $B_0$, so it is central in $L$
and lies in $Z_C$. For $m=0$, use the abelian $C$ case. For rank-one $B_0$, use Section~\ref{sec:a-two-regular} or the odd-prime $B_0$ construction, as dictated by $\ell$. For solvable $B_0$, use \cite[Remark 5.5]{ChenReduction}.

Extend the actual character on $K\cap Z_C$ to
$\vartheta\in\Irr(Z_C)$, and retain all extensions, including their $\ell$-primary parts. Then define
$\tau_0(bz)=\kappa(b)\vartheta(z)$ on $B_0Z_C$. Well-definedness follows from agreement on $B_0\cap Z_C$.
It is $C_\kappa$-invariant and extends genuinely, since
$C_\kappa/(B_0Z_C)$ is cyclic of order $1$ or $2$. The $C_\kappa/(B_0Z_C)$ characters label extensions. Any irreducible $\tau$ over $\kappa$ with central character
$\vartheta$ is one such extension, of degree $\kappa(1)$. Thus central character and sign give $\kappa$ fibers, without assuming separately $\mathcal H_\ell$-fixed labels.

For an extension $\tau$ as above, define
$\rho_I(ac)=\rho_A(a)\rho_\tau(c)$ on
\eqref{eq:B-A1-Levi-inertia-central-product}. By $\vartheta$, factors descend through their center. Thus $\rho_I$ restricts to the
selected $\chi_K$ and has degree $\chi_K(1)$, giving a genuine $I$ extension. Clifford theory gives
\refstepcounter{equation}\label{eq:B-A1-Levi-all-fibers}$\theta=\operatorname{Ind}_I^L\rho_I, 
 \theta|_K=\sum_{l\in L/I}\chi_K^l.$
Every $K$-constituent of $\theta$ appears once, and all
$L$-characters above the selected $K$-orbit arise from the
indicated $\vartheta$ and sign labels. Moreover, $L$ inner transport handles regular conjugates. The $L$ source block's $\ell'$-central idempotent selects the appropriate
$\vartheta$, while all central $\ell$-twists remain. Thus distinct central $L$ fibers need not share blocks. The $L$ argument omits regular-to-Spin descent.

$T_K$ is the genuine ordinary model for $K$ normalizer and field action. Thus $N_{\chi_K}=IM_{\chi_K}$ by \cite[Proposition 9.8]{BroughRuhstorferEquivariantAM}. Adjoining field inertia gives $I\mathcal M$.
For $b\in\mathcal M_{\rho_I}$, the matrix $T_K(b)$ already
intertwines on $K$. Since $\rho_I|_K$ is irreducible and
$\rho_I^b\cong\rho_I$, Schur's lemma identifies this as an $I$ intertwiner up to scalar.

Put $B_I=I\mathcal M_{\rho_I}$ and define
$\Phi(ib)=\rho_I(i)T_K(b)$. The two models agree on
$I\cap\mathcal M=K$, and the cross relations with the $T_K$ product law make $\Phi$ genuine. Thus the same $T_K$ root and actual ordered returns remain. $LB_I$ is ordinary inertia of $\theta$ by Clifford conjugacy, with $L\cap B_I=I$. Therefore
$\widehat\theta=\operatorname{Ind}_{B_I}^{LB_I}\Phi$ extends $\theta$ genuinely, including corrected field representative $mF_r^u$. For $\eta$, use $W$ quotient, inverse common factor of \cite[Lemma 4.8]{GMdraft} and $\gamma_\eta$ as central return.

Use $\chi^{d\sigma}(g)=\chi(dgd^{-1})^\sigma$. A marked mixed-stabilizer intertwiner satisfies
$S_K\rho_K(k)^\sigma S_K^{-1}=\rho_K(d^{-1}kd).$
First correct a stabilizer $h=(d,\sigma)$ of $\theta$ by an actual $L$ element, fixing both $\chi_K$ and its Clifford correspondent $\rho_I$. Because $\rho_I|_K$ is irreducible, the same restriction makes $S_K$ an intertwiner on $I$. However, $d$ need not
normalize the smaller supplement $\mathcal M$. For
$b\in\mathcal M_{\rho_I}$ use the actual decomposition
$d^{-1}bd=i_{h,b}b_h$, with $i_{h,b}\in I$ and
$b_h\in\mathcal M_{\rho_I}$. The comparison on the fixed $T_K$ model is
\refstepcounter{equation}\label{eq:B-A1-inertia-return-comparison}$S_KT_K(b)^\sigma S_K^{-1}
 =\delta_h(bI)\rho_I(i_{h,b})T_K(b_h).$
The matrix $\rho_I(i_{h,b})$ records the actual $I$-return.
Moreover, another decomposition inserts a $K$ element where both models agree. Thus $T_K$ comparison is unchanged. By genuine $B_I$ product laws and Schur's lemma, $\delta_h$ is a character of $B_I/I$. Thus this applies on $\rho_I$ inertia.

Then use the actual $L/I$ transversal for induction.
The $h$ action permutes representatives and inserts corresponding $\rho_I(i_{h,b})$ entries. Thus \eqref{eq:B-A1-inertia-return-comparison} induces the same $LB_I/L\cong B_I/I$ function.
Since $L\triangleleft LB_I$ and $L\cap B_I=I$, Mackey restriction gives $\widehat\theta|_L=\operatorname{Ind}_I^L(\Phi|_I)=\operatorname{Ind}_I^L\rho_I=\theta$. Thus $\theta$ occurs with multiplicity one in this restriction. The comparison on $LB_I/L\cong B_I/I$ is therefore the one obtained from the same induced model, without a separate choice of extension.
\end{proof}

\begin{lemma}\label{lem:B-nonlinear-mixed-diagonal-return}
Moreover, use the $K$ setting of Lemma~\ref{lem:B-nonlinear-Levi-Clifford}, and let $h=(d,\sigma)$ be a marked mixed stabilizer. Its $d$ and field returns are actual. For $h$, Weil identity \eqref{eq:B-A1-whole-mixed-Weil} and inner-field \eqref{eq:B-A1-general-inner-field-Weil} give $I$ inertia return \eqref{eq:B-A1-explicit-mixed-return} and $F_r$ return \eqref{eq:B-A1-field-mixed-return}. For $h$, packet flips have stated central return. $h$ central returns are two-primary. The $h$ whole-source Spin norm retains the $F_r$ return after extension-coordinate changes.
\end{lemma}
\begin{proof}
For $d$, marked regular diagonal transport centralizes the $B_0$ core on active factors. Align $d^{-1}$ by actual inner conjugation. Write $D=\operatorname{diag}(a,1)$ on the split packet, where
$a\in\mathbb F_{\mathsf Q}^\times$. If
$\sigma(\zeta_r)=\zeta_r^c$, the mixed branch condition is
$\eta_{\mathsf Q}(a)=\eta_{\mathsf Q}(c)$. Choose $s^2=a/c$
and set $D_sv(x)=v(sx)$. This $D_s$ preserves both parity spaces. By \cite[Lemma 4.12]{GMdraft}, $D_s$ satisfies the normalized Weil identity
\refstepcounter{equation}\label{eq:B-A1-whole-mixed-Weil}$D_s\omega(g)^\sigma D_s^{-1}=\omega(DgD^{-1}).$
On the unipotent generators, $D_s$ changes the coefficient
$c$ to $cs^2=a$. The $D_s$ torus action is compatible. On the $w$ Fourier matrix, Gauss normalization changes by $\eta_{\mathsf Q}(c)$, whereas diagonal
conjugation contributes $\eta_{\mathsf Q}(a)$. For $w$, cancellation yields the identity. Put
$T_n=b_n\omega(g_n)P_r^J,  g_n\in\mathrm{SL}_2(\mathsf Q),  J\geq0$ for ordinary packets, modulo $fe$ for negative powers. Then $T_n$ returns change together with it. Thus $d$ gives commutator image $l_n=Dg_nF_r^J(D^{-1})g_n^{-1}$, with $r_n=a^{(1-r^J)/2}$ and $u_n=r_n^{-1}l_n\in\mathrm{SL}_2(\mathsf Q)$.
Put $e_J=c^{(r^J-1)/2}=(c/r)^J\in\{1,-1\}$. Then the dilation ratio $b=s/s^{r^J}$ is square and equals $e_Jr_n$. Hence
$\omega(h(b))=\eta_{\mathsf Q}(b)D_b=D_b$. Applying the
whole Weil identity to $g_n$ and commuting $P_r^J$ past
$D_s^{-1}$ gives
$D_sT_n^\sigma D_s^{-1}
 =\sigma(b_n)\omega(Dg_nD^{-1})D_bP_r^J$.
Thus the matrix identity
$Dg_nD^{-1}h(b)=e_Ju_ng_n$
gives the general inner-field formula
\refstepcounter{equation}\label{eq:B-A1-general-inner-field-Weil}$D_sT_n^\sigma D_s^{-1}
 =\frac{\sigma(b_n)}{b_n}\,
   \varrho^{(1-e_J)/2}\omega(u_n)T_n.$
The formula applies to any $g_n$, including unitary norm-torus matrices, without $f$ parity conditions.

Keep the $I$ commutator in actual Spin. Then put
$\ell_n=d^{-1}ndn^{-1}\in I$ and choose the root-embedded
lift $u_n^\#$ of $u_n$. Thus the quotient $c_n=\ell_n(u_n^\#)^{-1}$ centralizes active factors. Since $B_0$ is also centralized,
$c_n\in Z_C$, and the common central character gives
$c_n=\ell_n(u_n^\#)^{-1}\in Z_C, 
 \rho_I(\ell_n)=\vartheta(c_n)\omega(u_n).$
Substitution in \eqref{eq:B-A1-inertia-return-comparison} yields
\refstepcounter{equation}\label{eq:B-A1-explicit-mixed-return}$\delta_h(nI)=\frac{\sigma(b_n)}{b_n}\,
    \varrho^{(1-e_J)/2}\vartheta(c_n)^{-1}.$

A central change of $u_n^\#$ alters its representation value and $\vartheta(c_n)$ oppositely via their central character. For $L_i$ packets, multiply active terms, retaining the $h$ core comparison. Use the $nI$ formula on admissible inertia elements. For $n$ outside inertia, use the actual $n$-return word to the marked fiber.

$b_n=\beta$ and
$J=f(e-1)/2$ for a positive-period rotation, so $e_J=\eta_q(c)^{(e-1)/2}$. In negative
period, write $\beta B_0^{-f}$ as
$\beta\omega(g_n)P_r^{fe-f}$ using the same fixed scalar
$\beta$. Its exponent $J=f(e-1)$ is even, and hence $e_J=1$.
Both cases use actual $\beta$ and central return in \eqref{eq:B-A1-explicit-mixed-return}.

For $a=F_r^u$ field inertia with operator $\alpha S_u$, the comparison is
\refstepcounter{equation}\label{eq:B-A1-field-mixed-return}$\delta_h(aI)=\frac{\sigma(\alpha)}{\alpha}
 \prod_i\varrho_i^{(1-(c/r)^u)/2}
 \vartheta(c_a)^{-1}\mu_{\kappa,h}(a).$
Root $\alpha$ comes from \eqref{eq:B-A1-positive-field-return} or \eqref{eq:B-A1-negative-field-return}. For $g_n$, the formula includes $\omega(t_0)$ without extra unitary phase. The $\mu_{\kappa,h}(a)$ term remains the common core comparison. $\sigma$ pure uses identity diagonal action. If $\sigma$ exchanges half-Weil branches, use the $h$ restoration before comparison.

For $F_{ij}$ packet flips use $s_i^2=a_i/c$, $s_j^2=a_j/c$ and $b=s_i/s_j$. Thus $F_{ij}$ satisfies
\[
 (D_{s_i}\otimes D_{s_j})F_{ij}
 (D_{s_i}\otimes D_{s_j})^{-1}
 =(D_b\otimes D_{b^{-1}})F_{ij}
 =(\omega(h(b))\otimes\omega(h(b^{-1})))F_{ij}.
\]
Their quadratic factors multiply to $1$. Removing the $h(b)$ matrices from the actual commutator leaves $c_p\in Z_C$,
and $\delta_h(p_i'I)=\vartheta(c_p)^{-1}$. For $p_i'$, this agrees with \eqref{eq:B-A1-permutation-square} and braids. For $P'$, admissible permutations use actual $P'$ words and tensor entries. No extra $P'$ sign occurs.

Then choose marked $d$ in the regular torus two-part. $C'$, $P'$, and field sections normalize it. Thus $d$ commutators with these sections are $2$-elements. For $\ell_n=u_n^\#c_n$, the factors commute and intersect in $Z(A_1^{\mathrm{act}})$, a two-group. An odd $c_n$ part would match the inverse odd $u_n^\#$ part. Hence $Z(A_1^{\mathrm{act}})$ contains this odd part, a contradiction. $c_n,c_p,c_a$ are two-primary. Since $\ell$ is odd, every genuine $\ell$-primary source line $\tau_t$ kills them. Thus no new $t$-dependent return comparison arises. $T$ remains the central-twist field line.

$H=N_X(Q)$ is used for Spin norm. Then $d$ is chosen regular diagonal with nonsquare $b$ as norm. Then put $\phi=F_r^u$, $r_0=r^u$ and $F_1=f/u$, with
$\phi^{F_1}=\operatorname{Int}(v^{-1})$. Thus define
$c_0=b^{(r_0-1)/2}$ and $h_0=c_0d\phi(d)^{-1}$. Its norm
is $c_0^2b^{1-r_0}=1$. Since $h_0$ also normalizes $Q$, it lies in $H$. The ordered product is
$h_0\phi(h_0)\cdots\phi^{F_1-1}(h_0)
 =z d v^{-1}d^{-1}v,$
because the scalar norm is $b^{(q-1)/2}=-1$. Hence $A^d$ and its return satisfy
$A^d=\alpha_{\mathrm{diag}}\rho(h_0)A, 
 \alpha_{\mathrm{diag}}^{F_1}=\omega_\rho(z)^{-1}.$
By \cite[Lemma 4.11]{GMdraft}, inverse scalar $c=b^{(1-r_0)/2}$ gives the same element
$h_0=c^{-1}d\phi(d)^{-1}$. Its norm fixes the inverse $c$ convention. Thus conventions give the same $F_r^u$ return. Thus \eqref{eq:B-A1-field-mixed-return} uses different coordinates, transporting $\eta$ with common cochain on both sides. $\vartheta(c_a)$ receives no unrelated correction. Thus $h$ stabilizers, center and sign labels, and $\eta$ affine self-twists persist under the $h$-compatible common induced model, including when $f$ is even or $\ell=3$.
\end{proof}

\begin{lemma}\label{lem:B-nonlinear-normal-section-DGN}
For odd-period case-$2$, use the canonical $K$ source and field models in \ref{lem:B-nonlinear-rotation-permutation}, \ref{lem:B-nonlinear-field-return}. Put $Q=Z(L)_\ell$, let $P$ be the actual permutation Sylow $\ell$-subgroup and set $D=Q\rtimes P$ and $V=KD$. The block of $V$ above the canonical defect-zero block $b_K$ has defect group $D$, and $N_V(D)=C_K(D)\times D$ as in \eqref{eq:B-A1-KD-actual-normalizer}. Thus the central-defect $K$ DGN pair retains the full $V$ section. Its common cochain preserves the $K$ central scalars and the $F_r$ field model.
\end{lemma}
\begin{proof}
Now $\chi_K$ is the nonlinear canonical $K$ character on the normal section. Put $Q=Z(L)_\ell$, and let $P$ be the actual permutation Sylow $\ell$-subgroup with $D=Q\rtimes P$. Moreover, each $\chi_K$ half-Weil factor and residual core $\kappa$ has defect zero. The $H'$ and common-center gluing are $2$-primary. Hence $b_K=\operatorname{bl}_K(\chi_K)$ has defect zero. The group $Q$ centralizes $K$ and meets its $2$-primary center trivially. Also $P\cap K=1$, since $V'\cap K=H'$ is a two-group. Thus $K\cap D=1$ and $V/K\cong D$ for $V=KD$. The action of $P$ on $\chi_K$ permutes equal tensor factors, while $Q$ acts trivially. Consequently $\chi_K$ is $D$-invariant, with canonical extension restricted to $V$.

There is a unique block of $V$ covering $b_K$, because $V/K$ is an $\ell$-group. To identify its specified defect $D$, use tensor Brauer computation. The group $Q$ centralizes $K$, so the $D$-Brauer image of $b_K$ is its $P$-Brauer image. On a $P$-orbit of length $\ell^j$, write the factor idempotent as $b_i=\sum_g a_g g$. The $P$-fixed diagonal tensor idempotent has coefficient $a_g^{\ell^j}$. Thus Frobenius maps the nonzero primitive $b_i$ idempotent in the residue field. The $\ell^j$-power Galois conjugate gives the ordinary $\ell'$-root values, while the $\kappa$ core idempotent is unchanged.

Moreover, the $P$-fixed common-center quotient surjects. Its $2$-kernel has first cohomology containing the $P$ obstruction, and that group vanishes. Thus $P$ tensor Brauer blocks descend through central $2$-gluing. Their $2$ signs remain odd-Frobenius fixed, so $\Br_D(b_K)\ne0$. Covering-block defect groups meet $K$ trivially because $b_K$ has defect zero. Hence $|V/K|=|D|$ bounds their order. Thus $D$ lies in a defect group by $\Br_D(b_K)\ne0$. Hence $D$ itself is a defect group.

Put $K'=C_K(D)=C_K(P)$, using $[K,Q]=1$. If $k\in K$
normalizes $D$, its commutators with $D$ lie in both $K$ and
$D$, hence are trivial. Therefore
\refstepcounter{equation}\label{eq:B-A1-KD-actual-normalizer}$N_K(D)=K',  N_V(D)=K'D=K'\times D.$
The canonical defect-zero $\chi_{K'}$ comes from orbit-diagonal factors. Thus $\chi_{K'}$ may use the Frobenius-conjugate $\chi_K$ branch. The actual $\chi_{K'}$ branch label is retained. Its Spin $\zeta$ value is unchanged. In particular, $D=Q\rtimes P$ and its nontrivial $Q$-characters remain in the normalizer.

In $\widehat S$, use source, field and diagonal actions. $S_D=N_{\widehat S}(D)$ and $A=KS_D$. Thus both $K$ and $V=KD$ are normal in $A$. Moreover, $S_D$ stabilizes $K$ and $D$, while $K$ normalizes $KD$. Moreover, $A=VS_D$, $N_A(D)=S_D$, and $V\cap S_D=K'\times D$. If needed, use the $\mathcal H_\ell$ orbit's ordinary stabilizer. For normal $K$, apply \cite[Theorem A and Corollaries 7.3--7.4]{ChenCentralDefectDGN} to the $\ell$-section $V$ and central defect $1$. The $V/K$ quotient is an $\ell$-group, $b_K$ has defect zero, $\chi_K$ is $D$-invariant, and $D$ is the actual defect group. Thus $K,V,D$ facts and normality provide the hypotheses. $V$ height-zero characters above $\mathcal H_\ell\cdot\chi_K$ pair with $K'\times D$ characters above $\mathcal H_\ell\cdot\chi_{K'}$. Thus the $K$ correspondence retains factors and central scalars. $A$ mixed functions remain, as do $A$ intermediate-block coefficients.

$V$ characters over $\chi_K$ are the genuine extension tensored by $\Irr(D)$. Since $b_K$ has defect zero, height-zero $V$ labels are linear $\Irr(D)$ characters, retaining every $Q$ fiber. They have the form $\nu(qp)=\tau(q)\lambda(p)$, with $\tau\in\Irr(Q)^P$ and $\lambda\in\Irr(P/P')$.
Thus the actual $\ell$-primary Galois action on these $D$ characters is retained. A relative $\eta$ is not replaced by degree-$1$ constituents of its $P$ restriction. The full $\eta$ coefficients come after wreath construction.

Now $(P_0,Q_0)$ is the DGN pair. $\mathcal P$ is the source model for $\chi_K$, preserving the original field model. Then $\mathcal P(a)=c(aV)P_0(a)$ after fixed base equivalence, with $c(1)=1$. Multiply the local model by $c$ via $A/V\cong S_D/(K'\times D)$. Both $P_0,Q_0$ factors acquire the same $c$-coboundary. Thus mixed functions use the $c$ ratio. Moreover, the $c$ operation transports central scalars together. Thus $c^{-1}$ on inverse factors leaves ordinary $A$ tensor modules and block identities unchanged. $c$ need not be $\mathcal H_\ell$-fixed.
In particular, the chosen $\beta$,
$\alpha^{F_1}=\Gamma_\pm$, the $\vartheta$ returns and the
actual $v^{-1}$ share the source model.
\end{proof}

\begin{lemma}\label{lem:B-nonlinear-relative-affine}
For $S=Q\rtimes W$ in the actual odd-period case-$2$ source, let $W=C_m\wr\mathfrak S_w$, with $m\mid\ell-1$, the action on each $Q$ coordinate of exact order $m$, and $D=Q\rtimes P$ for the indicated Sylow $\ell$-subgroup $P$. Moreover, the $S$ correspondence respects marked affine $\delta_h$ mixed transport, where $\delta_h$ is the actual quotient line. The $S$ pair retains ordinary intermediate-block identities. $Q$ colors and $F_r$ returns retain their actual values. Moreover, $S$ inverse-factor coefficients remain.
\end{lemma}
\begin{proof}
$S=Q\rtimes W$, $W=C_m\wr\mathfrak S_w$, $m\mid\ell-1$, $D=Q\rtimes P$, and $J_S=N_S(D)$. Moreover, cyclic action on each $Q$ coordinate has exact order $m$. Now use the existing $S$ correspondence and marked transport $\rho\mapsto\rho^h\otimes\delta_h$, where $\delta_h$ comes from the canonical nonlinear $K$ matrix. Moreover, it is trivial on $Q$ and has $\mathcal H_\ell$-fixed $\ell'$-root values. For $S$, geometric power transport remains as specified. $Q$ colors and positions keep transport with $\delta_h$.

Uniform $C_m$ lines translate colors via identical $0$-$1$ position matrices on both sides. Moreover, $W$ permutation sign transposes Specht partitions. For $\lambda\ne\lambda^t$, choose a sign intertwiner, inverted for $\lambda^t$. For self-conjugate $\lambda$, take the previously assembled type-$A$ models $U_\lambda,U'_\lambda$ with $U_\lambda^2=(U'_\lambda)^2=a_\lambda I$. Divide both by the same chosen $\sqrt{a_\lambda}$. Their squares are $1$, while their Galois ratios gain $\sqrt{a_\lambda}/\sigma(\sqrt{a_\lambda})$. The $\sqrt{a_\lambda}$ root need not be fixed. For $Q$, color shifts change positions but retain $\lambda$ type. Hence both models have equal $h$ word returns. Apply $W_\theta$ choices factorwise and common Clifford induction. $F(\eta\otimes\delta)=F(\eta)\otimes\delta|_{N_{W_\theta}(P)}$ holds at model level. Thus for $F$, factors and central scalars agree. Moreover, $h$ mixed functions also agree.

Choose $\ell'$-group $Z$ finite, central and cyclic, containing all $\delta$ values. Define $t_\delta(s,z)=(s,z\delta(s))$ on $S\times Z$. On a faithful $Z$ central-character fiber, $t_\delta$ realizes tensoring by $\delta$. It fixes $Q\times Z$. Genuine $W$ power and position transports obey the $\delta$ semidirect-product rules. $S\times Z$ is realized by common intertwiners. $Z$ scalars persist on pullback to actual $S$ action image. Thus $W$ quotient-line restriction is injective.
\refstepcounter{equation}\label{eq:B-A1-affine-line-restriction}$\delta\in\Irr(W/W'), \delta|_{N_W(P)}=1\Longrightarrow\delta=1.$
On a diagonal $C_m$ of a $P$-orbit of length $\ell^j$, the uniform cyclic line has value $\omega^{\ell^j}=\omega$, because $m\mid\ell-1$. Thus $C_m$ restriction determines the cyclic part. The $W$ permutation sign remains. If $P=1$ and $w\geq2$, a transposition detects it. Otherwise $W$ uses a common primitive multiplier on $\ell$-cycles at bottom in a standard $P$-orbit of size $\ell^j$. It commutes with upper $P$ block permutations and normalizes $P$. The $\ell^{j-1}$ bottom $P$ block count is odd. Moreover, the $\mathbb F_\ell^\times$ multiplier is primitive, with Legendre sign $-1$. Hence the total sign is $-1$. For $w\leq1$, sign is trivial. The actual full $W_\theta$ wreath or symmetric factors admit this $P$ argument factorwise.

For normalized trace use $x$, an $\ell'$-element centralizing $D$. Thus $x$ fixes $Q$ pointwise. Modulo the common central group, $x$ acts trivially on $S$ by the faithful-$Q$ cocycle argument. Only central twist $\delta$ may remain. If $\delta\ne1$ stabilizes $\rho$, an intertwiner $T$ satisfies $T\rho(s)T^{-1}=\delta(s)\rho(s)$. Choose $s$ with $\delta(s)\ne1$. Taking traces gives $\operatorname{Tr}(T)=\delta(s)\operatorname{Tr}(T)=0$. By \eqref{eq:B-A1-affine-line-restriction}, local $\delta$ has nontrivial twist with zero trace. $\delta=1$ makes both operators equal $z_x$. The normalized traces are $|S|_{\ell'}z_x$ and $|J_S|_{\ell'}z_x$. They agree modulo $\ell$ because $\bigl(\lvert S\rvert/\lvert J_S\rvert\bigr)$ is a Sylow number. The common $Z$ central factor cancels.

Thus by \cite[Theorem 4.4]{NavarroSpath}, the $S$ pair has ordinary intermediate-block identities. $S$ affine inverse-factor coefficients also agree. $\delta\ne1$ uses zero traces. A nonzero $Q$ color uses the same actual $N_W(P)$ restoring element and then the $\delta$ affine relative intertwiner. Every $P$-orbit length is $1$ modulo $m$. Thus the common $C_m$ rotation has equal scalars, retaining its $F_r^u$-return and common root.
\end{proof}

\begin{lemma}\label{lem:B-nonlinear-whole-source-first-step}
For $L=C_G(Q)$ in the odd-period case-$2$ source, let $X=N_G(Q)=N_G(L)$, $Q=Z(L)_\ell$, and $D=Q\rtimes P$. For inertia $T=X_{\chi_K}$, \eqref{eq:B-A1-whole-source-matrix}--\eqref{eq:B-A1-integral-whole-source-corner} give the $T$ mixed relation \eqref{eq:B-A1-first-whole-source-step} to $KN_T(D)$. The actual $D$ defect and full $T$ coefficient spaces are retained. The $F_r$ returns and central fibers remain.
\end{lemma}
\begin{proof}
For $K$, use models and comparisons in \ref{lem:B-nonlinear-Levi-Clifford}, \ref{lem:B-nonlinear-mixed-diagonal-return}, \ref{lem:B-nonlinear-normal-section-DGN}, \ref{lem:B-nonlinear-relative-affine}. Then $q,e$ are odd in case $2$ of the source classification, with $L=C_G(Q)$, $X=N_G(Q)=N_G(L)$, $Q=Z(L)_\ell$, and $D=Q\rtimes P$. Keep actual $K$, canonical $\chi_K$, its defect-zero block and central $2$-gluing. Thus $W_\lambda=C_{2e}\wr\mathfrak S_t$ is canonical. By \cite[Section 6.5]{BroughRuhstorferEquivariantAM}, the regular $\mathbb F_{q^2}$ dual connected centralizer is symplectic. $W_\lambda$ arises from its active torus, and $\kappa$ remains fixed. For $\theta$, the usual Spin layer gives $W(\theta)=W(\widetilde\theta)$ by \cite[Lemma 6.1 and Remark 6.2]{BroughRuhstorferEquivariantAM}. Hence $\lambda$ is $X$-invariant. The $X$ structural claims retain the cited $\ell$ range. For odd $\ell$, use prior height formulas and the $K$ central-defect results.

Set $I=L_{\chi_K}$ and $T=X_{\chi_K}$. The actual $T$ inertia decomposes as $T=IM$, where $M=KV'$ and $I\cap M=K$. Moreover, the $\rho_I$ Clifford correspondent of $\lambda$ extends genuinely, with $\lambda=\operatorname{Ind}_I^L\rho_I$. Because $\lambda$ is $X$-invariant, Clifford uniqueness makes $\rho_I$ invariant under $M$. Consequently fixed canonical matrices glue to $R$, a genuine extension, with \refstepcounter{equation}\label{eq:B-A1-whole-source-matrix}$R(im)=\rho_I(i)\Lambda_K(m), i\in I, m\in M$. Its quotient is $T/K=(I/K)\rtimes W_\lambda$, where $U=I/K$ is abelian and $U_\ell=Q$. Linearize the Clifford crossed product by $R$, using the full matrix order of $b_K$. Then take the trivial $U_{\ell'}$ idempotent. The $T$ integral source corner becomes \refstepcounter{equation}\label{eq:B-A1-integral-whole-source-corner}$\mathcal OTc_T\cong\operatorname{Mat}_{\chi_K(1)}(\mathcal O)\otimes\mathcal OS$, with $S=Q\rtimes W_\lambda$. Choose a $T$-stable $\chi_K$ lattice, giving integral linearization. Moreover, actual $z,\zeta,\beta,\vartheta$ and field returns remain in $R$. Thus the height formula is $h(\operatorname{Tr}(R\otimes\xi))=v_\ell(\xi(1))$. Thus $T$ height-zero characters correspond to $\Irr_{\ell'}(S)$ in this corner. Actual $K$ Clifford induction restores the indicated $X$ block fibers.

Put $a_0=v_\ell(q^e-\varepsilon)$. The paired cyclic generator acts on $Q$ with exponent \refstepcounter{equation}\label{eq:B-A1-whole-source-power-exponent}$u=\begin{cases}-q^{(e-1)/2}&\varepsilon=1,\\q^{-1}&\varepsilon=-1.\end{cases}$ Thus modulo $\ell^{a_0}$, positive period has $u^2=q^{-1}$ and $u^e=-1$. Similarly, negative period has $u^e=-1$. Thus its exact order modulo $\ell^{a_0}$ is $2e\mid\ell-1$, including $e=1$. Now the relative rotation product is $\overline h$. Its actual quotient field return is \refstepcounter{equation}\label{eq:B-A1-whole-source-field-carry}$a_F^f=\overline h^{-k_\varepsilon}, u^{-k_\varepsilon}=q$. For this paired source, $\Gamma_+=\zeta^t\gamma_\eta^{-2}$ and $\Gamma_-=\xi^{-1}\beta^{-t}\gamma_\eta^{-1}$ are canonical matrix parts, respectively. The $S$ monomial model supplies the same $\overline h$ return. Since each orbit length satisfies $\ell^j\equiv1\pmod{2e}$, the $\overline h$ central scalar agrees on $J_S$. Both use the same field root $\alpha$.

In a marked mixed stabilizer restore $\chi_K$ and $\lambda$. The $R$ matrix comparison $\delta_h$ is trivial on $I$, because $\rho_I$ is the unique $\chi_K$-Clifford correspondent there. Hence $\delta_h$ inflates from $W_\lambda$. $\delta_h$ has rotation and field ratios. Moreover, $\vartheta(c_n)^{-1}$ and quadratic signs are included. Thus $\xi\mapsto\xi^h\otimes\delta_h^{-1}$ acts on quotient labels. Then $f$ is the preceding same-pair map $\Irr_{\ell'}(S)\xrightarrow{f}\Irr_{\ell'}(J_S)$, with $J_S=N_S(D)$. Moreover, all $Q$ colors, positions and core towers remain.  $h$ self-twist matrices for $\xi$ and actual returns remain.

Now put $H_T=N_T(D)$ and $U_T=KH_T$. The projection to $T/K$ has kernel $K'$ on $H_T$ and image $N_{T/K}(\overline D)$. Indeed, a representative normalizing $\overline D$ stabilizes $KD$ and its unique block over $b_K$. The defect group $D$ and its conjugate lie in $KD$. They are $K$-conjugate, restoring $D$. For $U_T$, the trivial torus component has quotient $J_S=Q\rtimes N_{W_\lambda}(P)$. The corresponding normal $\ell'$-torus is $U_{\ell'}^P$. Counting $P$-orbits gives $|U_{\ell'}|/|U_{\ell'}^P|\equiv1\pmod\ell$.

Then use $R\otimes P_\xi$ on $T$ and $R|_{U_T}\otimes P_{f(\xi)}$ on $U_T$. Thus $R$ factors and mixed functions multiply identically. $x$ is an ordinary testing $\ell'$-element centralizing actual $D$. For nontrivial $x$ affine twists, both traces vanish. Trivial $x$ twists match normalized traces. Both use $R(x)$. Thus normalized traces acquire common multiplier $C_K(x)=|K|_{\ell'}\,\operatorname{Tr}R(x)/\chi_K(1)_{\ell'}$. In the chosen modular system $C_K(x)$ is integral. Indeed $\chi_K(1)_{\ell'}$ is an $\ell$-unit, and $R$ acts on a finite central extension. $\ell'$ tori supply the congruent units. Thus $S$ trace gives the full identity without $x$ centralizing $K$. For the same $R$ pair, the trace criterion yields \refstepcounter{equation}\label{eq:B-A1-first-whole-source-step}$T\longrightarrow K N_T(D)$. The $T$ mixed block relation holds throughout. All $T$ intermediate ordinary groups are retained. Moreover, $T\to KN_T(D)$ retains all inverse-factor coefficients. By $KD$ Brauer calculation and torus idempotents, actual $D$ defects follow. The common $K$ matrix $R$ is used on both sides.
\end{proof}

\begin{proposition}\label{prop:B-nonlinear-Weil-source-normalizer}
For $q=r^f$ and $e$ odd, let $d=\operatorname{ord}_\ell(q)$ equal $e$ or $2e$. Put $\varepsilon=1$ when $d=e$ and $\varepsilon=-1$ when $d=2e$. Then, in the case-$2$ isolated source, the nonlinear factor $\mathrm{SL}_2(\varepsilon q^e)$ uses split or unitary Weil models. $F_r$ field and Tits returns thus persist. $D$ corner and Clifford and DGN $D$ steps \eqref{eq:B-A1-first-whole-source-step}--\eqref{eq:B-A1-source-final-DGN-step} give the $D$ block relation to $N_G(D)$. Moreover, indicated central primary fibers for $D$ and common central $2$-kernel quotients are included.
\end{proposition}
\begin{proof}
Put $\mathsf Q=q^e$. By \cite[Table 1]{BroughRuhstorferEquivariantAM}, the exchanged source factor is $\mathrm{SL}_2(\varepsilon\mathsf Q)$, with actual special-unitary realization for $\varepsilon=-1$. For the canonical $K$ character $\chi_K$, put $\zeta=\omega_{\chi_K}(z)$ as common Spin central value. For $\chi_K$, Lemma~\ref{lem:B-nonlinear-Weil-parity-period} gives a defect-$0$ half-Weil packet. The actual $V'=C'\rtimes P'$ Tits and permutation operators and $F_r$ field returns follow by \ref{lem:B-nonlinear-rotation-permutation} and~\ref{lem:B-nonlinear-field-return}. For $h$ a mixed stabilizer, \ref{lem:B-nonlinear-Levi-Clifford} and~\ref{lem:B-nonlinear-mixed-diagonal-return} give $\chi_K$ Levi fibers, mixed comparisons and actual $h$ diagonal returns.

Put $L=C_G(Q)$, $Q=Z(L)_\ell$, $X=N_G(Q)=N_G(L)$, $D=Q\rtimes P$, $V=KD$, $K'=C_K(D)$ and $T=X_{\chi_K}$, with $P$ the actual permutation Sylow $\ell$-subgroup. By Lemma~\ref{lem:B-nonlinear-normal-section-DGN}, the defect is $D$, $K\cap D=1$, and the DGN local group is $K'\times D$. Lemma~\ref{lem:B-nonlinear-relative-affine} supplies the relative correspondence $f$, retaining every wreath label and coefficient. $R$ comes from Lemma~\ref{lem:B-nonlinear-whole-source-first-step} and gives \eqref{eq:B-A1-first-whole-source-step} from $T$ to $KN_T(D)$, including central fibers and $F_r$ returns.

For finite ordinary ambient $A$ with $X\unlhd A$, put $C_D=N_A(D)$, $Y=KN_X(D)$ and $E=KC_D$. Take the $D$-adapted $K$-constituents in mixed orbits of the $X$ source-block family. Thus each $K$ constituent has inertia group $T$ and subgroup $KN_T(D)$ carrying the pair in \eqref{eq:B-A1-first-whole-source-step}. Apply the $T$ pairs using \cite[Theorem 3.3]{ChenHTriples}, with $K\unlhd X\unlhd A$ and $K\cap D=1$. Moreover, when a representative changes, actual $N_X(D)$ corrections synchronize the induced models. Thus $X$ orbitwise application gives \refstepcounter{equation}\label{eq:B-A1-source-Clifford-step}$X\longrightarrow Y=KN_X(D)$. Thus $X$ retains indicated Levi and regular fibers. $T$ Clifford indices can differ.

Next, $V=KD\unlhd E$ and $Y\unlhd E$, with local section $K'\times D$. Here $\lvert X\rvert/\lvert T\rvert$ is a power of $2$ and $\overline D$ is Sylow in $X/K$, so $Y/V$ has $\ell'$-order. An adapted $V$ constituent of a height-zero $Y$ character therefore has height zero. For $V$, apply the DGN pair to all $V$ ordinary quotient coefficients. Use the graded $V$ corner from \cite[Proposition 4.2 and Section 4.4]{ChenCentralDefectDGN}. Then \cite[Theorem 2.19]{ChenHTriples} lifts the $V$ section relation to $Y$, whose local subgroup is $N_X(D)$. Since $Y/V$ is an $\ell'$-group, the upper defects remain $D$. This gives \refstepcounter{equation}\label{eq:B-A1-source-final-DGN-step}$Y\longrightarrow N_X(D)$. Thus $f$ moves wreath labels to the normalizer. $D$ uses every graded coefficient space. $\eta|_P$ retains all its constituents.

If $Y$ models differ, use the $Y$ common-cochain adjustment after \eqref{eq:B-A1-KD-actual-normalizer} on both $Y$ sides. Thus the $Y$ mixed change and inverse-factor $Y$ coefficients travel together. The $Y$ cochain may fail Galois invariance, so $X\to Y$ and $Y\to N_X(D)$ use one compatible $Y$ pair system through \eqref{eq:B-A1-source-Clifford-step} and \eqref{eq:B-A1-source-final-DGN-step}. Since $Q$ is characteristic in $D$, $N_G(D)\leq N_G(Q)=X$, and the endpoint is $N_X(D)=N_G(D)$.

For the specified odd-period case $2$, the source endpoint has indicated central $t$ parameters, weights and odd primes, including $\ell=3$. The first step retains $\zeta$ in $R$, while odd-orbit Frobenius retains its $\zeta$ sign in DGN. Moreover, common central $2$-kernel quotients use invertible idempotents. $D$ Brauer transport is shared, and $D$ is the unique Sylow $\ell$-subgroup of the corresponding central-$2$ enlargement. For $G$, Section~\ref{sec:B-spin} gives global/source comparison. For $G$, it gives regular-to-Spin fibers.
\end{proof}

\section{Blocks with spin sources}\label{sec:B-spin}

\begin{proposition}\label{prop:B-case2-positive-Spin-pair}
Let $q$ be odd, let $\ell$ be odd, and let $d=\operatorname{ord}_\ell(q)=e$ be odd. For the case-$2$ source, take positive active weight $w$.
\begin{itemize}
\item[(i)] The regular-to-Spin corner $\mathcal K$ in \eqref{eq:B-case2-actual-matrix-corner} retains full $\operatorname{Spin}_{2n+1}(q)$ block fibers. Its $\mathcal K$ Brauer square preserves those fibers.
\item[(ii)] For $J$ ordinary intermediate, the $d$ extension torsors and Dade-block comparison $\mathcal D$ give block relations and all coefficients $\zeta$ on the mixed pair $\mathcal P$, including $d=1$. Composing with nonlinear source relation $\mathcal N$ gives actual endpoint $N_G(D)$.
\end{itemize}
\end{proposition}

\begin{lemma}\label{lem:B-case2-spin-block-branches}
Moreover, let $q,\ell$ be odd and use the case-$2$ source with odd $e$ and positive active weight. Put $G=\operatorname{Spin}_{2n+1}(q)$, $\widetilde G=\operatorname{GSpin}_{2n+1}(q)$, $Z=Z(\widetilde G)$ and $H=GZ$. Moreover, let $b$ be the indicated Spin block and $c$ its actual source block at $M=N_G(Q)$. Then
\begin{itemize}
\item[(i)] The regular block inertia is $(\widetilde G)_b=H$. The source inertia is $N_{\widetilde G}(Q)_c=MZ$ by \eqref{eq:B-case2-Spin-block-inertia}. Thus $c$ has two branches.
\item[(ii)] For $\ell=3$, the $c$ branch identification uses half-Weil exchange $\omega$ and all-good-prime source classification $\mathcal C$. The global ordinary theorem remains within $\ell\geq5$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $q$ odd, define $G$ by
\[
 G=\operatorname{Spin}_{2n+1}(q),\;
 \widetilde G=\operatorname{GSpin}_{2n+1}(q),\;
 Z=Z(\widetilde G),\; Z_0=G\cap Z=\langle z\rangle,
 \; H=GZ.
\]
Continue with odd $e$, case $2$, and positive active weight $w$. Let $b$ have actual defect $D$, with source $c$ at $M=N_G(Q)$. The same construction uses $M=N_G(D)$ and Brauer correspondent of $b$. Moreover, the quotient $\widetilde G/H$ has order $2$. By \cite[Lemma 6.1, Remark 6.2 and Corollary 4.3(c)]{BroughRuhstorferEquivariantAM}, the stabilizer statements are
\refstepcounter{equation}\label{eq:B-case2-Spin-block-inertia}$(\widetilde G)_b=H,\;
 N_{\widetilde G}(Q)_c=MZ.$
Thus $c$ has two branches with inertia $MZ$ under the regular local normalizer.

(ii) For $\ell=3$, use half-Weil branch exchange $\omega$ and $\lambda$ central-defect source uniqueness. For $\ell$ good odd, $\mathcal C$ gives the cuspidal block-orbit argument. $\omega$ identifies the two actual $c$ branches. Uniqueness for $\lambda$ fixes their inertia. Thus $\ell=3$ uses the all-good-prime classification $\mathcal C$, while $\ell\geq5$ is the range used for $b$ in the global ordinary theorem. $b$ determines the branch, so each $\chi$ gets no independent sign.
\end{proof}

\begin{lemma}\label{lem:B-case2-diagonal-transport}
Let $q,\ell$ be odd. For the case-$2$ source with positive active weight $w$ and actual odd-order defect group $D$, let $Q$ be characteristic in $D$. Put $G=\operatorname{Spin}_{2n+1}(q)$, $\widetilde G=\operatorname{GSpin}_{2n+1}(q)$, $Z=Z(\widetilde G)$ and $H=GZ$.
\begin{itemize}
\item[(i)] For $\varepsilon\in\{\pm1\}$ and $v$ chosen below, $\operatorname{diag}(v,1)$ has nontrivial spinor norm.
\item[(ii)] Its lift $a\in C_{\widetilde G}(D)\setminus H$ is rational and serves both endpoints.
\end{itemize}
\end{lemma}
\begin{proof}
(i) \phantomsection\label{eq:B-case2-centralizing-diagonal}$a\in C_{\widetilde G}(D)\setminus H$ is common for orbit transport. For $P$, take an orbit $\Omega$ of active packets with odd length $\ell^j$. Put the same $g$ on each multiplicity space in $\Omega$. Take $1$ on remaining packets and core. For $\varepsilon=1$, choose $g=\operatorname{diag}(v,1)\in\mathrm{GL}_2(q^e)$ with nonsquare determinant $v$. Its spinor norm is $[N_{q^e/q}(v)]$. Since $N_{q^e/q}$ maps generators to generators, nonsquare $v$ has nontrivial norm class. Hence odd $|\Omega|$ preserves nontriviality.

For $\varepsilon=-1$, choose $g=\operatorname{diag}(v,1)\in\mathrm{GU}_2(q^e)$, with $v$ generating the norm-one torus $T$ of order $q^e+1$. On $T$, spinor norm is the character $\chi_T$ of order $2$. Moreover, the Spin torus maps onto $T^2$, of index $2$. The scalar-restriction norm sends $[v]$ to a nontrivial square class in $\mathbb F_q$. Odd $|\Omega|$ preserves this class. For $T$, use the spinor-norm calculation of \cite[Section 6]{GMdraft}.

(ii) $g$ centralizes $\overline D$, the image of $D$. It centralizes the scalar action of $Q$ and commutes with $P$ because $g$ is constant on $\Omega$. Take its rational regular lift $a$. For $d\in D$, $[a,d]\in Z_0$. The resulting homomorphism $D\to Z_0$ is trivial because $D$ has odd order and $Z_0$ is a central $2$-group. Hence $a$ centralizes $D$, and nontrivial spinor norm gives $a\notin H$. Since $Q$ is characteristic in $D$, the same $a$ lies in $N_{\widetilde G}(Q)$ and serves both local endpoints. At $w=0$, use the defect-zero identity.
\end{proof}

\begin{lemma}\label{lem:B-case2-spin-matrix-corner}
For $b$ from Lemma~\ref{lem:B-case2-diagonal-transport}, let $a$ be its centralizing orbit lift. Decompose $Z=Z_\ell\times Z_{\ell'}$, choose a central $\ell'$-character $\lambda$ extending the common $Z_0$-character of $b$, and use $f_\lambda$ and $e=bf_\lambda$ as below. Then
\begin{itemize}
\item[(i)] $\mathcal F$ is the actual central fibre in \eqref{eq:B-case2-central-fiber-algebra}. $\mathcal K$ is the Fong--Reynolds corner \eqref{eq:B-case2-actual-matrix-corner}.
\item[(ii)] Moreover, $\widetilde D=D\times Z_\ell$ fixes $E_{ij}$, which preserve every $\Br_R$ subpair for $R\leq\widetilde D$ and heights. The $b$-marked Spin corner selects a unique $b$ constituent.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Decompose $Z=Z_\ell\times Z_{\ell'}$. For $b$, let $\epsilon$ be the common $Z_0$-character, and choose
$\lambda\in\Irr(Z_{\ell'})$ extending it. Since
$|Z_{\ell'}|$ is invertible in $\mathcal O$, the central $\lambda$ idempotent is integral, namely
$f_\lambda=\frac1{|Z_{\ell'}|}
       \sum_{u\in Z_{\ell'}}\lambda(u^{-1})u.$
The actual central product identifies its $\lambda$-component
with the Spin block, while $H=(GZ_{\ell'})\times Z_\ell$.
More precisely, $gbf_\lambda\mapsto gb$ identifies the
$\lambda$-component of $\mathcal O(GZ_{\ell'})b$ with
$\mathcal OGb$. Therefore
\refstepcounter{equation}\label{eq:B-case2-central-fiber-algebra}$\mathcal OHbf_\lambda
 \cong\mathcal OGb\otimes\mathcal OZ_\ell.$
The group algebra $\mathcal OZ_\ell$ is local and kept whole, so $e=bf_\lambda$ is a block idempotent of $H$.
A character $\nu\in\Irr(Z_\ell)$ labels an ordinary character fiber. The $\nu$ ordinary fiber has characteristic-zero projector $p_\nu$. For integral blocks, do not use $p_\nu$ as an idempotent.

Since $b^a\ne b$, the idempotents $e$ and $e^a$ are
orthogonal. Their sum $B=e+e^a$ is the Fong--Reynolds
block of $\widetilde G$ covering the orbit. Put $a_0=1$,
$a_1=a$ and $E_{ij}=a_i e a_j^{-1}$ for $i,j\in\{0,1\}$.
Because $eae=0$, multiplication gives
$E_{ij}E_{kl}=\delta_{jk}E_{il}$, also
$E_{00}+E_{11}=B$. These identities retain the actual
$a^2\in H$. Consequently
\refstepcounter{equation}\label{eq:B-case2-actual-matrix-corner}$\mathcal O\widetilde G B
 \cong\operatorname{Mat}_2(\mathcal OHe)
 \cong\operatorname{Mat}_2(\mathcal OGb\otimes\mathcal OZ_\ell).$
For $a$, both local endpoints use the idempotent $cf_\lambda$. The $E_{ij}$ use the actual group elements $a_i$. Moreover, no independent square root of $a^2$ is required.

(ii) The regular defect is $\widetilde D=D\times Z_\ell$. Since
$a$ centralizes $D$ and $Z_\ell$ is central, every $E_{ij}$
is $\widetilde D$-fixed. For $R\leq\widetilde D$, the fixed-point map $\Br_R$ is multiplicative. Thus
\refstepcounter{equation}\label{eq:B-case2-matrix-corner-Brauer}$\Br_R(E_{ij})=a_i\Br_R(e)a_j^{-1}.$
Thus $E_{ij}$ transport the actual Brauer subpairs. For $\chi$, a Spin character, induction has degree $2\chi(1)$. Moreover,
$|\widetilde G|_\ell=|G|_\ell|Z_\ell|$ and
$|\widetilde D|=|D||Z_\ell|$, so every ordinary $\nu$ fiber has the same height.

For $\widetilde V$ a regular irreducible module in the $\lambda$ central fiber, take $V=e\widetilde V$. Clifford
theory gives $\widetilde V=\operatorname{Ind}_H^{\widetilde G}V$,
with the prescribed central actions, and $V|_G$ is irreducible
in $b$. Thus $b\widetilde V$ selects the unique $b$ constituent. The other lies in $b^a$. Global/local blocks use $a$ with common numbering.
\end{proof}

\begin{lemma}\label{lem:B-case2-spin-corner-comparison}
For actual pair $P,P'$, retain coherent common linear-twist operators $T_\nu$ and matrix units $E_{ij}$ from Lemma~\ref{lem:B-case2-spin-matrix-corner}.
\begin{itemize}
\item[(i)] The marked $e$ corner retains mixed comparison $\mu_h$ and quotient factor $\alpha$, including moving $\lambda,\nu$ fibers and central returns for $h$.
\item[(ii)] Moreover, $\mathcal K$ corners preserve intermediate-block identities. When $Z_\ell\ne1$, integral corners treat the action before $\mathcal F$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) If $h=(x,\sigma)$ fixes a Spin character $\chi$, it fixes its block $b$. The separate $x$ and $\sigma$ actions may both swap $b,b^a$. For the combined intertwiner $S_h$, transport full central fiber before taking $e$, the marked corner. For a fixed $\chi$ fiber, $S_he^\sigma S_h^{-1}=e$. Restricting the regular comparison $S_h\widetilde P(y)^\sigma S_h^{-1}=\mu_h(y)\widetilde P(x^{-1}yx)$ to the corner keeps quotient factor $\alpha$ and $\mu_h$. Both endpoints share the $h$ orbit restoration. For $U$ inflated from the common quotient, $e$ commutes with tensoring, namely $e(\widetilde V\otimes U)=(e\widetilde V)\otimes U$. Under $h$, $\lambda,\nu$ may move and are transported with $h$ through the whole family. Neither $\lambda$ nor $\nu$ is assumed Galois fixed. For $\chi$, coherent $T_\nu$ twists identify different regular extensions of $\chi$.

For a fixed common central $\ell'$-extension, retain factors and choose lifts $y_j$ with $y_jy_k=c(j,k)y_{jk}$ in the removed central kernel. Normalize $\widetilde P$ to act genuinely with kernel character $\lambda$. Thus the descended model $P(j)=\widetilde P(y_j)$ has $\alpha_{\mathrm{down}}(j,k)=\alpha_{\mathrm{up}}(y_j,y_k)\lambda(c(j,k))$. The same $\lambda$ and $y_j$ give identical factors. Mixed changes of $y_j$ have identical central returns, even at $\ell'$-order. For block descent, $\Br_R$ squares and integral corners are required. $P$ factor calculation alone cannot establish $b$ block descent.

(ii) For an ordinary intermediate $J$ stabilizing $b$, use the regular ambient $\widetilde GJ$. Moreover, its $b$-inertia subgroup is $HJ$, of index $2$. If the central fiber $\mathcal F$ is stable, the matrix units $E_{ij}$ in \eqref{eq:B-case2-actual-matrix-corner} take coefficient modules to their $e$-corners. Moreover, \eqref{eq:B-case2-matrix-corner-Brauer} preserves the actual $J$ induced-block identity. If $\mathcal F$ moves, use its inertia corner for $b$-orbit induction, retaining its ordinary $b$-orbit modules.

On the $Z_{\ell'}$ fiber, use integral idempotent $f_\lambda$ to remove the central extension of $G$. Then identify the Spin models of $G$ and the $Z$ scalars, then transport to common image $\mathcal A$. If $\ell\nmid q-1$, then $Z_\ell=1$, so the corners for $G$ are integral Spin block corners. Nontrivial $Z_\ell$ can occur only for $d=1$. However, the bottom-group factor $\mathcal OZ_\ell$ in \eqref{eq:B-case2-central-fiber-algebra} does not imply $G$ deflation in field semidirect products, as $Z_\ell$ may have nontrivial field action. Use $Z_\ell$ corners \eqref{eq:B-d1-source-full-corner} and \eqref{eq:B-d1-inner-crossed-product}. Their Dade image retains $Z_\ell$ by \eqref{eq:B-d1-common-Dade-image}. Moreover, the covering blocks $B_{\widehat\lambda}$ in \eqref{eq:B-d1-whole-two-field-anchor} contain canonical global and source $d=1$ extensions on both sides. Thus $Z_\ell$ field action is treated before $\mathcal F$.
\end{proof}

\begin{lemma}\label{lem:B-case2-d1-source-dade-image}
Let $q=r^f$ and $\ell$ be odd with $\ell\nmid q$ and $\operatorname{ord}_\ell(q)=1$. For the preceding case-$2$ Spin setup, let $b$ have $w>0$ active packets and defect $D$, with source $c$ at $M=N_G(Q)$ and $Q=(C_{\ell^a})^w$, $a=v_\ell(q-1)$. Let $A$ lift the cyclic block inertia, set $E=A/G$, $B=N_A(Q)$, and let $C\leq E$ be its Hall $\ell'$-subgroup. For $x\in C$, write its field exponent as $j(x)$. Then
\begin{itemize}
\item[(i)] The source corner $\mathcal OMc$ has form \eqref{eq:B-d1-source-full-corner}, while the inertia $E$ is cyclic with its indicated $B$ source action.
\item[(ii)] The Dade image $C_{\mathrm{Spin}}$ is \eqref{eq:B-d1-exact-Spin-Dade-image}. For $C_0=\langle x\rangle$ with $r^{j(x)}\equiv\pm1\pmod{\ell^a}$, integral crossed products have form \eqref{eq:B-d1-inner-crossed-product}.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $d=1$, retain the global/source construction for $q=r^f$ odd, odd $\ell\nmid q$ and $d=\operatorname{ord}_\ell(q)=1$. Write $a=v_\ell(q-1)$ and let the case-$2$ block have $w>0$ active rank-one packets, with source $c$ at $M=N_G(Q)$. By the specified normal $\ell'$-torus cut, $c$ has the integral canonical corner
\begin{equation}\label{eq:B-d1-source-full-corner}
 \mathcal OMc\cong\operatorname{Mat}_h(\mathcal OS),\;
 S=Q\rtimes W,\; Q=(C_{\ell^a})^w,\;
 W=C_2\wr\mathfrak S_w.
\end{equation}
Here $h$ includes nonlinear matrices and Clifford indices. $W$ acts faithfully on $Q$ by coordinate inversions and permutations, so $C_S(Q)=Q$. The monomial group $S$ has its single block, whose center $Z(\mathcal OS)$ is complete local. Moreover, the $\mathcal OMc$ field model retains actual $\beta,\vartheta,\Gamma$ and actual core returns. After separation, $S$ has power and position actions.

For $B_n$, the outer group has diagonal factor $C_2$ and cyclic field factor. The diagonal $C_2$ meets case-$2$ inertia trivially by \eqref{eq:B-case2-Spin-block-inertia}, so $E$ projects faithfully to the field, hence $E$ is cyclic. A generator of $E$ may mix diagonal and field, while $a$ in \eqref{eq:B-case2-centralizing-diagonal} centralizes $D$ and leaves the field exponent on $Q$ unchanged.

Let $G\unlhd A$ lift this inertia, with cyclic quotient $E=A/G$, and put $B=N_A(Q)$. Since $Q$ is characteristic in $D$, source transport gives $A=GB$ and $G\cap B=M$, while $N_A(D)\leq B$. Let $C$ be the Hall $\ell'$-subgroup of $E$. If $x\in C$ projects to $F_r^{j(x)}$, its action on $Q$, modulo fixed internal recovery, has exponent $v_x=r^{j(x)}\pmod{\ell^a}$. These matrices retain the carry in $A$.

(ii) An automorphism $\alpha$ of $S$ fixing $Q$ pointwise induces the identity on $W$, since $W$ acts faithfully on $Q$. Thus $\alpha(w)=z_ww$ with $z_w\in Q$, and the maps $w\mapsto z_w$ are crossed-homomorphisms. The maps $w\mapsto z_w$ and their outer image form $\ell$-groups, even when $\ell\mid|W|$. The relative outer class of an $\ell'$-field element has $\ell'$-order and inner carry, vanishing at $v_x=1$. If $v_x=-1$, first remove the product of all $C_2$ rotations, whose product is central in $W$, so the same argument applies. Thus $v_x=\pm1$ acts inner on the source corner $\mathcal OMc$.

For $C_0=\langle x\rangle$ of order $n$ and $v_x=\pm1$, choose an integral source unit $u$ implementing this inner action. If $t_x$ is the actual graded lift, then $y=u^{-1}t_x$ centralizes the source algebra and $y^n=z\in Z(\mathcal OMc)^\times$. The unit $z$ retains the original field return. Since $n$ is an $\ell$-unit, enlarge the splitting system so $z$ has residue with an $n$-th root. Hensel lifting yields $w_0$ in the complete local center with $w_0^n=z$. For $y_0=w_0^{-1}y$ the crossed product becomes
\refstepcounter{equation}\label{eq:B-d1-inner-crossed-product}$\mathcal O(MC_0)c\cong\mathcal OMc\otimes\mathcal OC_0.$
Here $MC_0$ is the inverse image and gives $n$ covering blocks, freely twisted by $\Irr(C_0)$. By \cite[Theorem 7.4]{RuhstorferSchaefferFryUnipotent}, this layer lies in $C_{\mathrm{Spin}}$. The root $w_0$ is not asserted Galois fixed, nor $w_0=\omega$, where $\omega$ denotes the matched root.

Conversely, take $\theta\in\Irr(Q)$ primitive on one $Q$ coordinate and trivial elsewhere. The $W$-orbit permutes or inverts coordinates. If $v_x\not\equiv\pm1\pmod{\ell^a}$, the character $\theta^x$ is outside that orbit. Extend $\theta$ trivially over its color inertia quotient $I$, then induce to $S$. The resulting irreducible character $\chi$ is moved by $x$. Although $\chi$ may have positive height, Dade includes $S$-characters and excludes $x$. Together with the sufficient condition,
\refstepcounter{equation}\label{eq:B-d1-exact-Spin-Dade-image}$C_{\mathrm{Spin}}=\{x\in C\mid r^{j(x)}\equiv\pm1\pmod{\ell^a}\}.$
This test applies at every weight $w$.
\end{proof}

\begin{lemma}\label{lem:B-case2-d1-common-dade-image}
Moreover, retain the common Brauer endpoint $N_A(D)$ from Lemma~\ref{lem:B-case2-d1-source-dade-image} and regular central factor $Z_\ell$ when present.
\begin{itemize}
\item[(i)] The covering bijection identifies $C_{\mathrm{Spin}}$ in \eqref{eq:B-d1-common-Dade-image}.
\item[(ii)] Moreover, $C_Z$ is \eqref{eq:B-d1-central-factor-Dade-image}, with fibers adding at most $C_{\mathrm{Spin}}/C_Z\hookrightarrow C_2$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) At an ordinary $\ell'$-layer, blocks covering $b$ or $c$ have respective defect sizes of $b,c$ by the $\ell'$ index result in \cite[Lemma 3.4]{KoshitaniSpathInduced}. Fix defect $D$. Both groups contain $N_A(D)$. Hence Brauer correspondence and induction give $\operatorname{Bl}(B\mid c)\longleftrightarrow\operatorname{Bl}(A\mid b)$. This bijection uses the fixed defect $D$ and common Brauer endpoint $N_A(D)$. Quotient lines restrict identically to $N_A(D)$, so twists preserve the bijection.

For $\rho$, take invariant global canonical character or $b$'s unique corner, with invariant $R\otimes1$ at the source. Moreover, $\rho$ and $R\otimes1$ extend over cyclic inertia $E$, and twists by $\Irr(E)$ reach the covering blocks. For $A$ and $B$, Corollary 7.5 of \cite{RuhstorferSchaefferFryUnipotent} gives Dade image $\operatorname{Ann}(T)$ for its twist stabilizer $T$. The common Brauer bijection identifies $T$ on both sides, so
\refstepcounter{equation}\label{eq:B-d1-common-Dade-image}$A[b]/G=B[c]/M=C_{\mathrm{Spin}}$
on the $\ell'$-field layer. The mixed model for $Q$ follows below.

(ii) The image of the $\ell'$-action on $Q$ has order prime to $\ell$. The kernel of reduction from $(\mathbb Z/\ell^a\mathbb Z)^\times$ to $(\mathbb Z/\ell\mathbb Z)^\times$ is an $\ell$-group, so reduction is injective. Hence $v_x=\pm1$ can be tested modulo $\ell$. If the reduced image has order $g$, its intersection with $\{1,-1\}$ has order $(2,g)$, and $|C_{\mathrm{Spin}}|=|C|(2,g)/g$.

Restore the regular parent's central factor $Z_\ell\cong C_{\ell^a}$, on which the field exponent is $v_x$. If $v_x\ne1$, a primitive character of $Z_\ell$ moves under $x$, so $x$ does not fix block characters. If $v_x=1$, the argument persists after tensoring with $\mathcal OZ_\ell$. Therefore $C_Z$ is the Dade image.
\begin{equation}\label{eq:B-d1-central-factor-Dade-image}
 C_Z=\{x\in C\mid r^{j(x)}\equiv1\pmod{\ell^a}\},\;
 C_Z\leq C_{\mathrm{Spin}},\; C_{\mathrm{Spin}}/C_Z\hookrightarrow C_2.
\end{equation}
For $C_Z$, the same Brauer correspondence uses $D$ globally. For a regular central $\ell'$-fiber, restrict to actual inertia before $e$ matrix corner. Thus removing the central $\ell$-factor adds at most $C_{\mathrm{Spin}}/C_Z$, without asserting block-preserving deflation for $Z_\ell$ in a field semidirect product.
\end{proof}

\begin{lemma}\label{lem:B-case2-d1-two-primary-anchor}
For $C_{\mathrm{Spin}}$ in Lemmas~\ref{lem:B-case2-d1-source-dade-image} and~\ref{lem:B-case2-d1-common-dade-image}, take $A_2$ as actual inverse image of its $2$-part. Use $(Q,b_L)\leq b$ as source pair.
\begin{itemize}
\item[(i)] The Levi $L$ admits a stable disconnected extension for $Q$. Moreover, the $\ell'$-series anchor gives $(Q,b_{\widehat L}(\widehat\lambda))$ in the induction block.
\item[(ii)] Blocks over $b$ in $A_2$ have labels $B_{\widehat\lambda}$ indexed by extensions $\widehat\lambda$ of the canonical source character $\lambda$. Moreover, the source normalizer preserves the $B_{\widehat\lambda}$ labels.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $A_2$ lift the maximal two-part of $C_{\mathrm{Spin}}$ in \eqref{eq:B-d1-exact-Spin-Dade-image}. The quotient $A_2/G$ need not have order $2$. If $A_2/G$ is nontrivial, Dade-fullness gives $A_2=GC_{A_2}(D)$. Choose $y\in C_{A_2}(D)$ projecting to a generator, and replace $y$ by its two-part, still generating $A_2/G$. Thus $y$ has two-power order, prime to $r$ and $\ell$. In the actual scalar-restriction model, $y$ is quasi-semisimple, retaining inner return $u_y$ at the source.

For $(Q,b_L)\leq b$, take $L=C_G(Z^\circ(\mathbf L)_\ell)$. By \cite[Lemma 7.15]{RuhstorferSchaefferFryUnipotent}, the block-generic argument gives $L$ and a stable parabolic with $\widehat L^\circ=L$, $\widehat LG=A_2$, $\widehat L=C_{A_2}(Q)$ and $\widehat L[b_L]=\widehat L$. Geometrically, $y$ fixes $Q$ in the $y$-stable central torus $\mathbf T=Z^\circ(\mathbf L)$. The component group of $\mathbf T^y$ is two-primary, and since $Q$ has odd order, $Q\leq(\mathbf T^y)^\circ$. Thus the stable parabolic exists for $Q$. Every odd prime $\ell$ is good. Moreover, relevant disconnected centers $\mathcal Z$ are two-primary, even for $\ell=3$.

The source block has central defect $Q$ and character $\lambda\in\mathcal E(L,s)$, with $s$ of $\ell'$-order. Since $\lambda$ is trivial on $Q$ up to degree, the block $b_L/Q$ has defect zero and unique $\varphi$ as irreducible Brauer character. Then $\varphi$ satisfies
\refstepcounter{equation}\label{eq:B-d1-singleton-source-basic-set}$\Irr(b_L)=\{\lambda\tau_t\mid t\in Z(L^*)_\ell\}$ and $d_1(\lambda\tau_t)=d_1(\lambda)=\varphi$.
In the cyclic $\ell'$ Dade overgroup, the unique extension of $\lambda$ is $\widehat\lambda$ in each source cover. Its reduction $d_1(\widehat\lambda)$ is the singleton basic set. For $t\ne1$, the characters have nontrivial semisimple $\ell$-part. Thus the $\ell'$-series contribution in the cover is $\widehat\lambda$. The original normalizer/field extension of $\lambda$ makes each $\widehat\lambda$ invariant under its source normalizer $B$. Quotient twists retain $\widehat\lambda$ labels.

For the central-defect $\ell'$-series anchor, let $\widehat\chi$ be a constituent of $R_{\widehat L\subseteq\widehat P}^{A_2}(\widehat\lambda)$ lying above the $\ell'$-series. The required conclusion is that $(Q,b_{\widehat L}(\widehat\lambda))$ is a Brauer pair of the $\widehat\chi$ block. For $Q$, follow rank-centralizer induction in \cite[Proposition 7.11]{RuhstorferSchaefferFryUnipotent}, using $\{\varphi\}$ as central-defect basic set and $\ell$-central kernel calculation.

Lusztig restriction of $\widehat\chi$ preserves its geometric series. Projection to $b_{\widehat L}(\widehat\lambda)$ kills all $t\ne1$ terms, and singleton reduction in \eqref{eq:B-d1-singleton-source-basic-set} gives $b_{\widehat L}(\widehat\lambda)d_1({}^*R_{\widehat L}^{A_2}(\widehat\chi))=m\,d_1(\widehat\lambda)\ne0$. Since the inner product gives $m\ne0$, singleton reduction of $\widehat\lambda$ leaves no multiple columns in the $b_{\widehat L}(\widehat\lambda)$ basic-set projection.

Second, for $L\ne G$ choose $x\in Q$ noncentral in $G$. Its proper connected centralizer $C_{\mathbf G}^\circ(x)$ is a Levi with derived group $[C_{\mathbf G}^\circ(x),C_{\mathbf G}^\circ(x)]$ simply connected. Thus induction applies to $C_{\mathbf G}^\circ(x)$, whose relevant constituents lie in $\ell'$ geometric series. Since $x$ is a central $\ell$-element, their central characters kill $x$. This supplies the unipotent step for $x$. By Lemma 7.2 and adjunction, $d_x(\widehat\chi)$ has nonzero projection to centralizer block $b_x$. Brauer's second main theorem gives a $Q$-pair by transitivity. For $L=G$, use identity case.

(ii) Using common endpoint $N_A(D)$, Dade counts label global blocks by $\widehat\lambda\mapsto B_{\widehat\lambda}$, for $\widehat\lambda\in\Irr(\widehat L\mid\lambda)$. The normalizer/field extension of $\lambda$ supplies one $\widehat\lambda$. The other $\widehat\lambda$ differ by quotient lines inflating to $B$. Thus $B$ does not merge labels, so $B_{\widehat\lambda}$ contains a unique extension of $\chi$ for each canonical-series base character $\chi$. Identify it through induction constituent $\widehat\chi_\chi$. These are ordinary positions. Moreover, mixed $\widehat\lambda$ comparison uses the models below.
\end{proof}

\begin{lemma}\label{lem:B-case2-d1-all-colour-anchor}
For $t$-fibers of height zero, Lemma~\ref{lem:B-case2-d1-two-primary-anchor} supplies $B_{\widehat\lambda}$ labels satisfying \eqref{eq:B-d1-whole-two-field-anchor} and including the possible $Z_\ell$ layer \eqref{eq:B-d1-central-factor-Dade-image}.
\end{lemma}
\begin{proof}
For $\chi(t,\eta)\in\Irr_0(b)$, take the actual Levi $K_t$ dual to $C_{G^*}(t)$. The height calculation gives defect $D$, source $(L,\lambda)$ and a character $\chi_t\in\mathcal E(K_t,s)$ such that $\chi(t,\eta)=\pm R_{K_t}^G(\tau_t\chi_t)$. As established earlier, the centralizer of $t$ is a Levi for every odd $\ell$. Its central $\ell$-subgroup $R_t$ lies in $D$ and gives the corresponding Brauer pair $(R_t,b_{R_t})$. Thus, for $R_t$, block-generic stable-Levi construction on $(R_t,b_{R_t})$ gives actual disconnected $\widehat K_t$ with $\widehat L\leq\widehat K_t$ and actual field return.

The central $\ell$-primary line $\tau_t$ restricts to $L$ as determined by its values on $Q$. The source-centralizing representative fixes $Q$, so $\tau_t$ is stable and has a unique $\ell$-primary extension $\widehat\tau_t$ in the cyclic $\ell'$-layer. Its reduction is $d_1(\widehat\tau_t)=1$. First apply the anchor to the $\ell'$-series of $\widehat K_t$, then tensor $\widehat\tau_t$. By generalized decomposition for $\widehat\tau_t$ and induction transitivity, induced constituents $\widehat\chi$ lie in $B_{\widehat\lambda}$, as in \cite[Lemma 7.17]{RuhstorferSchaefferFryUnipotent}.

The intermediate $K_t$ keeps $t$ central during comparison, while projecting arbitrary $st$-series restrictions in $G$ could mix Weyl-conjugate $t$-colors with identical reductions. Thus, for $t$, the singleton-column argument removes central $\widehat\tau_t$ inside $\widehat K_t$. Combining both inclusions gives the $B_{\widehat\lambda}$ height-zero description
\begin{equation}\label{eq:B-d1-whole-two-field-anchor}
 \begin{split}
 \Irr_0(B_{\widehat\lambda})=\bigl\{\widehat\chi\in
 \Irr(A_2\mid\Irr_0(b))\mid \ &
 \langle\widehat\chi,R_{\widehat L}^{A_2}(\widehat\zeta)\rangle\ne0\\
 &\text{ for some }\widehat\zeta\in
 \Irr(b_{\widehat L}(\widehat\lambda))\bigr\}.
 \end{split}
\end{equation}
For $\chi$, Dade-fullness places distinct extensions of $\chi$ in different covering blocks. Conversely, for $Q$, central-defect source characters use $\widehat\lambda$ and their $\ell$-primary lines. Thus induction yields $B_{\widehat\lambda}$ reverse inclusion. The source normalizer uses $\widehat\lambda$ block, which the Brauer endpoint $N_A(D)$ induces to $B_{\widehat\lambda}$. This includes the possible $Z_\ell$ layer in \eqref{eq:B-d1-central-factor-Dade-image} and every height-zero $t$-fiber. Next compare $B_{\widehat\lambda}$ global/source models.
\end{proof}

\begin{lemma}\label{lem:B-case2-d1-positive-hecke}
In the $d=1$ case of Lemma~\ref{lem:B-case2-d1-all-colour-anchor}, retain actual source $c$ at $M=N_G(Q)$ and write $n=m+2w$ with positive weight $w$.
\begin{itemize}
\item[(i)] Moreover, global/source parameters $(\theta_t,\eta)$ share height $h_b(\chi)=h_c(\psi)$, and their $\eta$ Hecke/Galois labels specialize rationally for $W_t$.
\item[(ii)] The positive normalization \eqref{eq:B-d1-positive-Hecke-normalization} yields $\Lambda_+$ in \eqref{eq:B-d1-positive-extension-map}. Thus $W_t$ has trivial reflection difference. Moreover, $G,M$ share mixed stabilizers and recoveries for $w>0$.
\end{itemize}
\end{lemma}
\begin{proof}
(i) In case-$2$ write $n=m+2w$. The Levi has actual derived factors $B_m(q)\times\mathrm{SL}_2(q)^w$ and central defect $Q=(C_{\ell^a})^w$. Moreover, the canonical dual core has $m/2=h(h+1)$ for $h\geq0$. If $w=0$, use the defect-zero system. For $w>0$, put $\theta_t=\lambda\tau_t$ and $W_t=(C_2\wr\mathfrak S_{w_0})\times\prod_{\Omega\ne0}\mathfrak S_{w_\Omega}$, where each nonzero color $\Omega$ is an inverse pair. For $t$, simultaneous actual conjugacy identifies $(t,\eta)$. Source extension map $\Lambda$ gives characters $\chi,\psi$ and their common height as
\[
 \chi(t,\eta)=R_L^G(\theta_t)_\eta,\;
 \psi(t,\eta)=\operatorname{Ind}_{M_{\theta_t}}^M
                  (\Lambda(\theta_t)\eta),\;
 h_b(\chi)=h_c(\psi)
 =v_\ell(\bigl(\lvert W_\lambda\rvert/\lvert W_t\rvert\bigr))+v_\ell(\eta(1)).
\]
For $\chi,\psi$, the no-carry condition on $t$ colors and the $\ell'$-degree condition on $\eta$ select height zero. Models for $(t,\eta)$ precede selection.

By \cite[Theorem 3.8]{SchaefferFryHarishChandraGalois}, the formula gives $\chi(\theta,\eta)^\sigma=\chi\bigl(\theta^\sigma,\gamma_{\theta,\sigma}(\delta'_{\theta,\sigma})^{-1}\eta^{(\sigma)}\bigr)$ and $\Lambda(\theta)^\sigma=\delta_{\theta,\sigma}\Lambda(\theta^\sigma)$. Here $\delta'$ is the extension difference on reflections, $\gamma$ is the square-root contribution, and $\eta^{(\sigma)}$ is the Hecke action. Compare $\delta',\gamma,\eta^{(\sigma)}$ on $\Lambda$. Since $\ell\mid q-1$, the group $\mathcal H_\ell$ fixes $\sqrt q$. For even $f$ it is rational, while for odd $f$ the congruence $r^f\equiv1\pmod\ell$ gives the quadratic-residue action. Hence $\gamma_{\theta,\sigma}=1$ and positive $q$ half-powers are fixed.

Regular parent $\widetilde G$ has dual centralizer $C_{n/2}(q^2)$ with cuspidal core in $C_{m/2}(q^2)$. The common Jordan degree factor $J$ leaves $G$ degree ratios unchanged. For zero-color $B_{w_0}$ factor they give Hecke parameter $q^2$ on long nodes and $(q^2)^{2h+1}$ on the short node. Each factor $A_{w_\Omega-1}$ of nonzero color has parameter $q^2$. These parameters are all greater than $1$. Moreover, the Spin relative stabilizers $W_t$ agree. Equal-degree block constituents preserve $G$ ratios. Thus $W_t$ is full actual reflection part. Rational $W_t$ Specht and bipartition models for $\eta$ retain Tits-deformation labels and satisfy $\eta^{(\sigma)}=\eta^\sigma$. Moreover, ordinary $W_t$ characters are rational as well.

(ii) Retain $\Lambda_{\mathrm{raw}}$ with actual central/field returns. For $s$ on simple-reflection support, let $B_{s,\theta}$ be its raw intertwiner and let $p_s$ be the positive Hecke parameter. For $q$-power positive index $\operatorname{Ind}(s)$, write
\begin{equation}\label{eq:B-d1-positive-Hecke-normalization}
 T_{s,\theta}=\epsilon_{s,\theta}
       \sqrt{\operatorname{Ind}(s)p_s}\,B_{s,\theta},\;
 \epsilon_{s,\theta}\in\{1,-1\},\;
 (T_{s,\theta}-p_s)(T_{s,\theta}+1)=0.
\end{equation}
The roots are $q$ half-powers. By Lemma 3.3 of \cite{SchaefferFryHarishChandraGalois}, $\frac{\epsilon_{s,\theta}}{\epsilon_{s,\theta^\sigma}}=\delta_{\theta,\sigma}(s)\frac{\sigma\sqrt{\operatorname{Ind}(s)p_s}}{\sqrt{\operatorname{Ind}(s)p_s}}$. Moreover, the square-root ratio is $1$ on $\mathcal H_\ell$. Thus signs $\epsilon_{s,\theta}$ give reflection difference for $W_\lambda$ as coboundary. For equal $p_s$ and $\operatorname{Ind}(s)$, odd braid forces long signs $\epsilon_{\mathrm{long}}$ to agree. The type-$B$ four-step braid leaves $\epsilon_{\mathrm{short}}$ independent of $\epsilon_{\mathrm{long}}$. Hence $\rho_\lambda(s_{\mathrm{long}})=\epsilon_{\mathrm{long}}$ and $\rho_\lambda(s_{\mathrm{short}})=\epsilon_{\mathrm{short}}$ define a linear character of $W_\lambda$.

Use the same $\rho_\lambda$ for every $t$. The line $\tau_t$ kills Tits two-kernel. Moreover, its $\ell$-primary extension $\tau_t^+$ is unique and preserves signs. For $\Omega\ne0$, use the same actual recovery for $\Lambda_+$, defined by
\refstepcounter{equation}\label{eq:B-d1-positive-extension-map}$\Lambda_+(\theta_t)=\Lambda_{\mathrm{raw}}(\lambda)(\rho_\lambda|_{M_{\theta_t}})\tau_t^+.$
Thus $\Lambda_+$ fixes relative-label convention, restricting to $\theta_t$ on $L$. The signs in \eqref{eq:B-d1-positive-Hecke-normalization} are positive, and $\delta^+_{\theta_t,\sigma}|_{W_t}=1$. Ordinary diagonal/field transport $\alpha$ preserves supports, indices, degree ratios. Thus $\alpha$ and $\sigma$ admit the joint semilinear calculation. For $O$, another orbit, use positive quadratic relations $\mathcal R_O$ of $O$ for signs. Thus $G,M$ labels share $O$ mixed stabilizers and ordinary recoveries.
\end{proof}

\begin{lemma}\label{lem:B-case2-d1-hecke-field-torsor}
For $\Lambda_+$ from Lemma~\ref{lem:B-case2-d1-positive-hecke}, use actual field matrix $Y$. The global/source extensions $\widehat\chi,\widehat\psi$ use common Hecke operators $T_s$ and color recovery $J$, retaining cyclic return and mixed $h$ transport and torsor comparison \eqref{eq:B-d1-common-extension-torsor-comparison}.
\end{lemma}
\begin{proof}
For $d=1$, the field-stable regular transversal $\mathcal T$ of \cite[Lemma 9.6]{BroughRuhstorferEquivariantAM} has split stabilizer. Canonical inertia $I$ has pure field representatives. If $g$ is regular diagonal-field and fixes $\chi$, its field component also fixes $\chi$ and its diagonal part lies in $LZ$. Mixed diagonal--coefficient stabilizers for $\chi$ remain. Moreover, the actual field lift $a_F$ satisfies $a_F^f=v^{-1}$. At $e=1$, its relative return is $\overline h^{-2}$, where $\overline h$ is the product of all $C_2$ rotations. Hence $\rho_\lambda(v)=\rho_\lambda(\overline h)^2=1$, and correction \eqref{eq:B-d1-positive-extension-map} extends with value $1$ on this field lift. Equivalently, replacing $\eta$ by $\eta\rho_\lambda$ changes $\gamma_\eta$ by a sign, leaving $\Gamma_+=\zeta^w\gamma_\eta^{-2}$ unchanged. Thus existing $\alpha$, $\beta$, core comparison and the period of $a_F$ retain the same root choice. For $t$, field transport may move colors to $t^F$, a Weyl-conjugate tuple. Operators $J$ recover them.

For the actual split $F$-stable parabolic $P=LU$, use function model $I_\theta=\operatorname{Ind}_P^G(V_{\theta_t})$. To interchange distinct cuspidal colors $\theta$, use unipotent averaging operators $J_{ij}$ from \cite{GMdraft}. For inverse colors $\theta^{-1}$, use actual signed Weyl lift $n_s$ and the $\Lambda_+$ source matrix. Normalize positive counting factor $c_s$ by $\sqrt{c_s}$, its positive $q$-power square root, fixed by $\mathcal H_\ell$.

An exchange $s$ and its inverse leave actual $\Lambda_+(n_s^2)$ as source return after removing factor $c_s$. For type-$A$ three-step braid, both words $w,w'$ sum once over root-transvection coordinates $\mathcal U$. For $w,w'$, normalization exponents and tensor positions match. $B$ four-step braid uses both words $w,w'$ as ordered coordinates on inversion radical $U_B$. As both have $2$ long and $2$ short weights, their positive factors agree $c_w=c_{w'}$. Actual Tits representatives for $w,w'$ satisfy the same braid. Since $q$ is odd, $2$ is invertible in the rank-$2$ commutator. Disjoint supports $s,t$ commute, so $J$ retains actual inner matrices.

Label color $\theta$ by $(\Omega,i)$, its orbit and occurrence index. Identical $\theta$ keep their order in $(\Omega,i)$. Field/coefficient powers commute on primary $\theta$, so their signed permutations compose on $(\Omega,i)$. The operators $J$ retain braid/inverse returns. After period $f$, the permutation of $(\Omega,i)$ is trivial and $J$ retains original source carry.

For fixed $\theta$ met by $J$, use positive Hecke generator $T_s$. By minimal shuffle $w$, identify its support with simple support $s'$, giving $J_wT_sJ_w^{-1}=cT_{s'}$. Moreover, both sides satisfy $(T-p_s)(T+1)=0$, with $p_s>1$. Comparing constant and linear coefficients gives $c^2=1$ and $c^2=c$, hence $c=1$. Thus $T_s$ satisfies the cross relation in each $\mathcal H_s$ stabilizer Hecke factor.

For $\Omega$ general-linear, inversion may reverse $T$-generator order inside Hecke algebra. For $\pi\vdash k$, put $Q_H=q^2$, $N=k(k-1)/2$ and $\kappa(\pi)=\sum_{(i,j)\in\pi}(j-i)$. The rational Specht model gives
\refstepcounter{equation}\label{eq:B-d1-rational-longest-Hecke-return}$T_{w_0}^2=Q_H^{N+\kappa(\pi)}I$, $C_\pi=q^{-(N+\kappa(\pi))}T_{w_0}$ and $C_\pi^2=I$.
Thus $C_\pi$ needs no extra square root. Operator $C_\pi$ is rational. Moreover, $T_s$ remain positive in zero-color bipartition $S_\eta$. Thus $C_\pi$ reversals and genuine factor permutations give $S_\eta$ label relations, retaining source return.

For $\mathcal H_\theta=\operatorname{End}_G(I_\theta)$, use its rational module $S_\eta$. The global character space is $V_\chi=\operatorname{Hom}_{\mathcal H_\theta}(S_\eta,I_\theta)$. Use existing source field matrix $Y$ in $I_\theta$ induced functions, using common $J$ signed-color recovery. For $S_\eta$, use rational reversal/factor-permutation matrix $C$. Thus on this Hom space define
\refstepcounter{equation}\label{eq:B-d1-common-Hecke-field-extension}$D_\chi(u)=D_{I_\theta}\circ u\circ C^{-1}$.
By inverse/braid/period identities for $D_\chi$, the field power of $D_\chi$ is the original inner carry. Thus $D_\chi$ gives genuine extension $\widehat\chi$ in actual cyclic inertia $A_\chi$. The local extension $\widehat\psi$ uses the same $Y$, $\Lambda_+$, color permutation with recovery $J$ and relative label $\eta$. Hence the common $Y$ return is retained.

For mixed $h$ transport, use established source intertwiner. On $I_\theta$, apply coefficient pullback and the same $J$ to restore colors. For $S_\eta$, use corresponding rational Hecke transport $C_h$, with fixed conjugation convention and actual $h$ return. Every nontrivial scalar comes from $Y$ source comparison. For $p_s$, positive normalizations are fixed and $C_\pi$ has same local return by \eqref{eq:B-d1-rational-longest-Hecke-return}, so
\refstepcounter{equation}\label{eq:B-d1-common-extension-torsor-comparison}$\widehat\chi^h=\widehat\chi_h\nu_h$ and $\widehat\psi^h=\widehat\psi_h\nu_h$
for the same Gallagher line $\nu_h$ on common cyclic quotient $E$. Its source contribution includes $\beta$, $\vartheta(c_n)$, $\Gamma$ and core comparison. For quotient line $\xi$, tensoring both sides yields $\widehat\chi\xi\mapsto\widehat\psi\xi$, with joint $h$ Galois transport in \eqref{eq:B-d1-common-extension-torsor-comparison}. The ordinary $h$ factors are $1$, and same centralizer scalars come from $\theta_t$. Since source correction is trivial on $L$, faithful Spin value $\zeta=-1$ is retained.
\end{proof}

\begin{lemma}\label{lem:B-case2-d1-dade-layer-gluing}
For $E$, Lemmas~\ref{lem:B-case2-d1-all-colour-anchor} and~\ref{lem:B-case2-d1-hecke-field-torsor} give the common torsor $\widehat\chi\xi\mapsto\widehat\psi\xi$. It respects $C_{\mathrm{Spin}}$ block labels through layers $C_{\mathrm{odd}},C_{(2)}$, including possible quadratic layer $C_{\mathrm{Spin}}/C_Z$. It extends to ordinary intermediates $J$ and inverse-factor coefficients $U$.
\end{lemma}
\begin{proof}
For $A_2$, block labels are \eqref{eq:B-d1-whole-two-field-anchor}. In odd part $C_{\mathrm{odd}}$ of \eqref{eq:B-d1-exact-Spin-Dade-image}, $C_{\mathrm{odd}}$ exponent image has odd order in $\{1,-1\}$, so it is $1$. The actual pure field representative $x$ fixes split $Q$ pointwise and prime-field $P_{\mathrm{Tit}}$, a Tits permutation Sylow. Hence $x$ centralizes $D$, and split $L$ and $P$ are stable. The odd field order $m_x$ may be divisible by defining prime $r$.

For the odd anchor, central-defect $\ell'$-series induction uses stable parabolic $P$, singleton basic set $\{\varphi\}$ and generalized decomposition. Field-stable $P$ supplies the parabolic even if $r\mid m_x$. Take its genuine disconnected Levi $\widehat L_{\mathrm{odd}}$ with the odd layer. The same $Y$ implements the source action, $Q$ is fixed. Moreover, the source $\mathcal OMc$ crossed product is inner. Thus $\widehat\lambda$ labels covering blocks. For induction centralizer $C_G(u)$, intersection with $P$ remains a stable parabolic. For $Q$, generalized decomposition and trivial action of $\ell'$-series central characters on central $\ell$-elements are retained.

For $t\ne1$, the odd field fixes the $Q$ colors and split primary decomposition of $K_t$. Use its stable parabolic $P_t$ and apply the $\ell'$-series anchor in $K_t$, then tensor the unique primary extension $\widehat\tau_t$, whose reduction satisfies $d_1(\widehat\tau_t)=1$. Transitivity returns height-zero constituents to $\widehat\lambda$ block. For $P_t$, the step retains hypotheses and avoids $e_t$ as integral idempotent.

By \cite[Lemma 7.6]{RuhstorferSchaefferFryUnipotent}, glue $C_{\mathrm{odd}}$ and $C_{(2)}$ with same canonical-source restrictions on $\widehat\lambda$. Glued height-zero blocks have $\widehat\lambda$ labels globally and locally. For $D_\chi$ in \eqref{eq:B-d1-common-Hecke-field-extension}, both use source extension of $\lambda$. Thus $C_{\mathrm{Spin}}$ torsor \eqref{eq:B-d1-common-extension-torsor-comparison} respects these blocks, including possible $C_{\mathrm{Spin}}/C_Z$ quadratic layer from central $\ell$-factor.

In a cyclic overgroup $V$ outside its Dade layer $V_{\mathcal D}$, quotient-line twists $\xi$ act transitively on covering blocks $b_V$. For $V$, Corollary 7.5 gives matching annihilators $T^\perp$ and block counts. Restriction to $V_{\mathcal D}$ determines each cover. For invariant $V_{\mathcal D}$ block, its cover $b_V$ in the remaining $\ell'$-inertia is unique. The common $\xi$-torsor retains correspondence. For cyclic $\ell$-part $E_\ell$, use unique covering block $b_V$ over the normal $\ell$-group quotient, retaining fixed roots and $h$ mixed functions. For $E_\ell$, cyclic torsor argument treats ordinary intermediates $J$ and inverse-factor coefficients $U$ on the same models.
\end{proof}

\begin{lemma}\label{lem:B-case2-odd-period-dade-image}
In case $2$, let $e=\operatorname{ord}_\ell(q^2)$ be odd, $d=e$ or $2e$, $\varepsilon\in\{1,-1\}$, and $A=v_\ell(q^e-\varepsilon)$. For positive weight $w$, retain the actual source and let $C$ be the cyclic Hall $\ell'$-subgroup of block inertia $E$.
\begin{itemize}
\item[(i)] Both Dade images coincide as $C_*$ in \eqref{eq:B-odd-period-exact-Dade-image}.
\item[(ii)] The odd part of $C_*$ is coprime to $e$, and $(C_*)_2=1$ for $\varepsilon=-1$, by \eqref{eq:B-odd-period-Dade-coprime} and \eqref{eq:B-negative-odd-period-Dade-odd}.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Return to arbitrary odd $e=\operatorname{ord}_\ell(q^2)$, with $d=e$ or $2e$, $\varepsilon=1$ or $-1$, and $A=v_\ell(q^e-\varepsilon)$. For positive weight $w$, the actual source corner is $\mathcal OMc\cong\operatorname{Mat}_h(\mathcal OS)$, with $S=Q\rtimes(C_{2e}\wr\mathfrak S_w)$ and $Q=(C_{\ell^A})^w$. The rotation exponent from \eqref{eq:B-A1-whole-source-power-exponent} generates $U=\langle u\rangle$, where $U=\langle-q\rangle$ for $\varepsilon=1$, $U=\langle q\rangle$ for $\varepsilon=-1$, and $|U|=2e$ modulo $\ell^A$. Let $C$ be the cyclic Hall $\ell'$-subgroup of block inertia $E$. Thus global/source Dade image is
\refstepcounter{equation}\label{eq:B-odd-period-exact-Dade-image}$C_* =\{x\in C\mid r^{j(x)}\pmod{\ell^A}\in U\}$.
This condition is well defined because $r^f=q\in U$ on field quotient $E_F$. It uses units modulo $U$. When $d>1$, the exponent does not define $E_F\to(\mathbb Z/\ell^A\mathbb Z)^\times$.

For sufficiency, suppose $r^{j(x)}\in U$ and remove uniform internal rotation $u_x$ of exponent $r^{j(x)}$. The remaining relative outer action fixes $Q$ pointwise, lying in the faithful-action $\ell$-kernel and the $\ell'$ field image. Thus $x$ acts inner. Common source model $\mathcal M$ realizes full nonlinear matrix action of $x$. Hensel in $Z(\mathcal OMc)$, the complete local center, splits $\mathcal A$, inner crossed product with actual carry $c_x$.

For necessity, take $\theta$ a primitive nonzero $Q$-color on one coordinate. If $r^{j(x)}\notin U$, the field sends it outside its $U$-orbit. Its little-group induced character $\chi$ is moved in its block. For $\ell'$-layers, endpoint $N_A(D)$ gives common $T^\perp$ annihilators and covering-block bijection. Thus $C_*$ applies at both ends by \eqref{eq:B-odd-period-exact-Dade-image}.

(ii) Put $h_0=\operatorname{ord}_\ell(r)$, so $d=h_0/(h_0,f)$. For an odd prime $a_0\mid e$, this gives $v_{a_0}(h_0)=v_{a_0}(f)+v_{a_0}(e)$. A field subgroup of order $a_0^b$, with $b>0$, has a generator projecting to $F_r^{f/a_0^b}$. The order of its exponent modulo $\ell$ has $a_0$-valuation $v_{a_0}(e)+b$. The $a_0$-part of $|U|=2e$ is smaller, so the generator misses $C_*$. Therefore
\refstepcounter{equation}\label{eq:B-odd-period-Dade-coprime}$(|(C_*)_{2'}|,e)=1$.
If $\varepsilon=-1$, then $v_2(d)=1$ and $v_2(h_0)=v_2(f)+1$. Every nontrivial field two-subgroup $F_2$ has exponent order divisible by $4$, whereas the two-part of $U$ has order $2$. Consequently
\refstepcounter{equation}\label{eq:B-negative-odd-period-Dade-odd}$\varepsilon=-1\Longrightarrow(C_*)_2=1$.
These order calculations treat the $\ell^A$ coordinates together. For $e$ positive period, the possible $C_{(2)}$ two-primary Dade layer uses $a_2$, its actual two-power representative, centralizing $D$. The $L$ block-generic stable-Levi construction and $Q$ central-defect anchor apply, even for $\ell=3$.
\end{proof}

\begin{lemma}\label{lem:B-case2-odd-period-field-model}
Moreover, in Lemma~\ref{lem:B-case2-odd-period-dade-image}, let $C_0\leq C_*$ be odd of order $n$. The representative $\Phi$ in \eqref{eq:B-odd-period-defect-centralizing-field} has order $n$, represents a generator of $C_0$ and centralizes $D$. Moreover, its disconnected model $\mathbf G^n$ has a stable parabolic tuple $\mathcal P$ and actual central return $v^{2e}$. For the published stable-parabolic theorem, $(n,r)=1$ is required.
\end{lemma}
\begin{proof}
Let $C_0\leq C_*$ be an odd subgroup of order $n$. By \eqref{eq:B-odd-period-Dade-coprime}, $(n,2e)=1$. The source frame has $v=x^{k_\varepsilon}(\prod_i c_i')^{k_\varepsilon}$, where $x^2=1$ and $x$ centralizes the $c_i'$. Their returns $(c_i')^{2e}=z$ make $v^{2e}$ central. Moreover, finite-point Frobenius satisfies $F_r^f=\operatorname{Int}(v^{-1})$ and $F_r^{2ef}=1$. The automorphism
\refstepcounter{equation}\label{eq:B-odd-period-defect-centralizing-field}$\Phi=F_r^{2ef/n}$
has $\Phi^n=1$. Its outer image is the $2e$-th power of a $C_0$ generator represented by $F_r^{f/n}$. Since $(n,2e)=1$, it generates the same subgroup $C_0$ and has order $n$. By \eqref{eq:B-odd-period-exact-Dade-image}, $r^{f/n}\in U$. As $U$ has exponent $2e$, the exponent $r^{2ef/n}$ is $1$ modulo $\ell^A$. Thus $\Phi$ fixes $Q$ pointwise and fixes prime-field $P_{\mathrm{Tit}}$, a Tits permutation Sylow, hence centralizes $D$.

The prime-field root Levi $L$ has prime-field parabolic $P_L$ stable under $\Phi$. The parabolic $P_L$ need not be stable under $\operatorname{Int}(v)F_q$. For the disconnected model, set $F_0=F_{r^{f/n}}$ and use $\mathbf G^n$ with factor cycle $\tau$. Put $t_0=(v,1,\ldots,1)\tau$, $\mathfrak F=\operatorname{Int}(t_0)F_0$ and $\sigma_0=\operatorname{Int}(t_0^{-2e})$. Moreover, $t_0^n=(v,\ldots,v)$ and $t_0^{2en}$ is central. Thus $\sigma_0^n=1$, and its permutation generates the same $n$-cycle because $(n,2e)=1$. It follows that $\sigma_0$ has order $n$. The map $\sigma_0$ commutes with $\mathfrak F$ and induces \eqref{eq:B-odd-period-defect-centralizing-field} on the $\mathfrak F$-fixed points, identified with twisted group $G$.

Transport $P_L$ along the $\sigma_0$ factor cycle. Each still has Levi $L$, since $v$ normalizes $L$. The last return conjugates by central $v^{2e}$, so the tuple closes and is $\sigma_0$-stable, yielding disconnected model even for $r\mid n$. The automorphism acts on $\mathbf G^n$.

For a finite central cover $K$, retain the central two-value of $v^{2e}$. Since $n$ is odd, use a common $n$-th root of $v^{2e}$ two-part at both ends. Use $\widehat\lambda_0$ canonical source extension, fixing $Q$ on its matrix part, so $C_0$ source layer is Dade-full. For $\mathcal P$, field layer retains actual central return $v^{2e}$. For the published stable-parabolic theorem, $(n,r)=1$ remains required.
\end{proof}

\begin{lemma}\label{lem:B-case2-odd-period-block-labels}
For $C_{(2)}$, in Lemmas~\ref{lem:B-case2-odd-period-dade-image} and~\ref{lem:B-case2-odd-period-field-model}, use model $\mathcal M_2$ for positive period when present. The $\ell'$ central-defect anchor and $t$-fiber give $G,M$ ordinary field-block labels by common $\widehat\lambda$ restrictions for $e$.
\end{lemma}
\begin{proof}
The central-defect $\ell'$-series argument uses $L=C_G(Q)$, singleton source basic set $\{\varphi\}$, stable parabolic $P$ and generalized $\ell$ decomposition. Central defect and geometric $\ell'$-series, so neither $d=1$ nor ordinary cuspidality is needed. For $\mathcal M_{\mathrm{odd}}$ and positive-period two-primary model $\mathcal M_2$, the resulting projection is $b_{\widehat L}(\widehat\lambda)d_1({}^*R_{\widehat L}^{A}(\widehat\chi))=m\,d_1(\widehat\lambda)\ne0$ on the $\ell'$-series. Either sign occurs for nonzero $m$ in generalized induction. For $\ell'$-series characters, proper-centralizer induction at $C_G(u)$ uses triviality on central $\ell$-elements. It identifies actual Brauer pair $(Q,b_{\widehat L}(\widehat\lambda))$ and block $B_{\widehat\lambda}$.

For $t\ne1$, use actual $K_t$, with defect $D$ and canonical source $\lambda$. The odd field fixes root-defined $t$ colors. Moreover, $C_{(2)}$ uses block-generic disconnected Levi $\widehat L_2$. For $K_t$, remove the central $\ell$-primary line, then apply the $\ell'$-anchor, and restore unique primary extension $\widehat\tau_t$ with reduction $1$. By generalized induction transitivity, \eqref{eq:B-d1-whole-two-field-anchor} holds with $A$ the relevant field layer. $K_t$ retains distinct Weyl-conjugate primary colors $\Omega$ before return to $G$.

Glue odd/two-primary labels through $\widehat\lambda$ restrictions. By restriction and common annihilator $T^\perp$, Dade-exterior layers $C/C_D$ are determined. The $\ell$ field has unique block cover $B_{\widehat\lambda}$. Thus field labels follow in case-$2$. For $d=e$, Proposition~\ref{prop:B-case2-positive-Spin-pair} matches the mixed map to $B_{\widehat\lambda}$ labels in its proof. For $d=2e$, Proposition~\ref{prop:B-case2-negative-source-pair} matches the corresponding $B_{\widehat\lambda}$ labels in its proof. For $d>1$, $\ell\nmid q-1$, so regular central factor $Z_\ell$ is trivial. Spin corners at $b$ are retained.
\end{proof}

\begin{lemma}\label{lem:B-case2-positive-odd-support}
Moreover, in case $2$, suppose $d=e>1$ is odd and $w>0$. The source packets for $Q_i$ retain inversion and field returns. For $G$, zero-color support involves $\mathrm{GL}_2(q)$ labels, while nonzero colors involve $\mathrm{GL}_{2e}(q)$ packets. For $G$, induction uses one-split support. The $e$-local operators for $G$ use actual linear packets and canonical $G$ source.
\end{lemma}
\begin{proof}
For odd $d=e>1$, write $L_{\mathrm{src}}$ for the source Levi. For $L_{\mathrm{src}}$, ordinary one-split closure gives $\widetilde L_0=\mathrm{GL}_{2e}(q)^w\times\operatorname{GSpin}_{2m+1}(q)$, as regular-parent factors, with $n=m+2ew$. Thus each $Q_i$ acts as two equal irreducible $e$-dimensional modules, with actual centralizer $\mathrm{GL}_2(q^e)$. The $Q_i$ field rotation gives $C_e$, while inversion extends it to $C_{2e}$ with the prescribed central-$2$ return. For $\widetilde L_0$, let $K$ denote determinant/core norm kernel. The $G$ Spin Levi uses $K$ and the common-center product.

For $Q_i$, the semisimple label is the pair $(\alpha,-\alpha)$, with dual centralizer $\mathrm{GL}_e(q^2)$. Thus its empty $e$-core and weight $1$ give defect $Q_i$. The source character $\beta_e$ has central defect. The earlier derived $\beta_e$ branch is half-Weil cuspidal. For $\beta_e$, use the assembled packet system for $\mathrm{GL}_{2e}(q)$ and $\mathrm{SL}_{2e}(q)$. Retain field and graph returns of $\beta_e$. For $\beta_e$, diagonal and mixed returns persist. Moreover, $\beta_e$ central-fiber returns persist.

For $Q_i$, apply inversion through the $\beta_e$ system to normal derived $\mathrm{SL}_{2e}(q)$. Tensor the core $\operatorname{GSpin}_{2m+1}(q)$ identity pair, then ascend through the $\widetilde L_0$ norm kernel. Inversion can twist the $\operatorname{GSpin}_{2m+1}(q)$ core norm through the $\mathrm{GL}_{2e}(q)$ determinant. Thus $\mathrm{GL}_{2e}(q)$ may be nonnormal. The same $\mathrm{GL}_2(q^e)$ scalar transports the lift, with $2e$-th power $z$ and field return $v^{-1}$.

Since $q$ has odd order modulo $\ell$, the positive $q$ half-power normalizations are fixed by $\mathcal H_\ell$. The same holds for $\mu_{2e}$ because $2e\mid\ell-1$. These facts concern support and $Q_i$ relative labels. For each period root $\omega$, keep the previous comparisons.

By \cite[Lemma 8.2]{RuhstorferEtAlTowardsPublished}, the $\mathrm{Sp}_{2j}(q^2)$ unipotent Harish--Chandra series for odd $e$ has the same ordinary one-core $\pi$ throughout. The dual group is over $q^2$. Let $\rho$ denote global zero-color label. Thus $\rho$ and $\kappa$ share their ordinary cuspidal one-core $\pi$. For $\pi$, Jordan/Harish--Chandra theory gives $e$ equal degree-two cuspidal $\mathrm{GL}_2(q)$ labels per zero-color packet. The $\kappa$ core factors and $\pi$ operator persist at both ends for $\kappa$ of arbitrary rank.

For a nonzero $\ell$-primary color, the order $\operatorname{ord}_{\ell^b}(q)$ equals $e$ for $1\leq b\leq A$. Multiplication by $(\alpha,-\alpha)$ gives an orbit of length $2e$, hence a cuspidal $\mathrm{GL}_{2e}(q)$ packet. Each $\langle-q\rangle$-orbit $\Omega$ occurs $w_\Omega$ times with its partition. For nonzero $t$, Section~\ref{sec:linear-all-weights} supplies the same $\mathrm{GL}_{2e}(q)$ packet construction, retaining its partition for $t$ and its actual field return. Thus $G$ zero-color labels retain symbol and $\kappa$ core. Height-zero selection then uses $(\lvert W_e\rvert/\lvert W_t\rvert)_\ell\eta(1)_\ell=1$.

Thus induction for $G$ uses one-split cuspidal support. Its $e$-local operators for $G$ use actual linear packets and canonical $G$ source. Thus the $e$-split $L_e$ is not used as a $G$-parabolic Levi.
\end{proof}

\begin{lemma}\label{lem:B-case2-positive-odd-hc-torsor}
For $G$, use Lemma~\ref{lem:B-case2-positive-odd-support} with source $V$. Both models use identical $V$ tensor/norm and $\pi$ core matrices. The $G$ support is one-split. For $h$ a joint transport, the genuine extensions $\widehat\chi,\widehat\psi$ share cyclic return. Their mixed torsor $\nu_h$ satisfies \eqref{eq:B-positive-odd-period-common-torsor}, retaining the $G$ norm-kernel and central fibers.
\end{lemma}
\begin{proof}
Use $I=\operatorname{Ind}_P^G V$ and $V_\chi=\operatorname{Hom}_{\mathcal H}(S_\chi,I)$, with actual tensor/norm source $V$ and rational ordinary Hecke factors. For $V_\chi$, retain positive normalization, weighted shuffles. The $\mathcal H$ fixed-color cross relation and $V_\chi$ signed braids are as above. For $a_0=2$ or $2e$, choose a $\mathrm{GL}_{a_0}(q)$ cusp and partition $\nu$, and put
$N_\nu=|\nu|(|\nu|-1)/2$ and $\kappa(\nu)=\sum(j-i)$.
Its reversal matrix satisfies
\(C_\nu=q^{-a_0(N_\nu+\kappa(\nu))/2}T_{w_0},\;
 T_{w_0}^2=(q^{a_0})^{N_\nu+\kappa(\nu)}I.\)
The matrix $C_\nu$ is rational because $a_0$ is even, and
$C_\nu^2=1$. Thus source field matrices for $V_\chi$ match in word returns. Its genuine $V_\chi$ position permutations and reversals match.

Use $\pi$ and existing core field extension for $G$. On zero-color support, if the $\pi$ coordinate differs by a Gallagher line $\lambda_{\mathrm{tw}}$, apply $\lambda_{\mathrm{tw}}$ to both sides. The $G$ linear pair identifies zero-color $\mathrm{GL}_{2e}(q)$ contributions with $\beta_e$. Nonzero-color cuspidal packets use this $\beta_e$ pair directly. Thus for $G$, tensor packet matrices with common $\pi$ core operator in matching order on $G$. Hence mixed factors for $V_\chi$ multiply identically, so the $V_\chi$ packet comparison retains the core.

Let $D_I$ be the function operator and $C$ its rational
Hecke transport. Define $D_\chi(u)=D_IuC^{-1}$ using the
source's existing ordinary matrix $Y$. For each marked joint transport $h$, the genuine extensions satisfy \refstepcounter{equation}\label{eq:B-positive-odd-period-common-torsor}$\widehat\chi^h=\widehat\chi_h\nu_h,\; \widehat\psi^h=\widehat\psi_h\nu_h$ on the common cyclic quotient for $h$. The line $\nu_h$ retains the core, $\beta,\vartheta$ and field-root comparisons for $h$. The quotient coefficients for $h$ are tensored together, with return $\Gamma_+=\zeta^w\gamma_\eta^{-2}$. For odd $e$, the new degree-two factors contribute
$\zeta^{ew}=\zeta^w$, while the $Q_i$ rotation retains the packet root. For $t,\eta$, the actual norm kernel and $\operatorname{Spin}_{2n+1}(q)$ block corner retain central fibers. Thus $t,\eta$ retain their mixed central relation.
\end{proof}

\begin{lemma}\label{lem:B-case2-positive-odd-difference-naturality}
For $C$ the Hall $\ell'$-subgroup of actual cyclic inertia of $\chi$, use Lemma~\ref{lem:B-case2-positive-odd-hc-torsor} and Dade image $C_D$. On $C_D$, its Harish--Chandra map $F_{\mathrm{HC}}$ and block-preserving map $F_{\mathrm{blk},D}$ differ by the unique quotient line $\delta_\chi$ as in \eqref{eq:B-positive-odd-period-block-difference}. This quotient line $\delta_\chi$ transports naturally. For a coefficient action $\sigma$, if the actual mixed model $\mathcal M$ is $\sigma$-equivariant and $\sigma$ restores the base $\chi$, then $\delta_\chi^\sigma=\delta_\chi$.
\end{lemma}
\begin{proof}
For actual cyclic ordinary inertia, let $C$ be its Hall $\ell'$-part of order $N$ and $C_D\leq C$ its Dade image of order $M$. Thus the whole-block $\widehat\lambda$ labels give the unique block-preserving $F_{\mathrm{blk},D}$. Meanwhile \eqref{eq:B-positive-odd-period-common-torsor} defines the mixed map $F_{\mathrm{HC}}$. Thus their difference is $\delta_\chi$, so \refstepcounter{equation}\label{eq:B-positive-odd-period-block-difference}$F_{\mathrm{blk},D}(\widehat\chi|_{C_D})=F_{\mathrm{HC}}(\widehat\chi)|_{C_D}\,\delta_\chi$, with $\delta_\chi\in\Irr(C_D)$.
The line $\delta_\chi$ is twist-independent and transports as $\delta_{\chi^h}=\delta_\chi^h$. For the mixed $F_{\mathrm{HC}}$ and block label, a line $\Delta_\chi\in\Irr(C)$ must restrict to $\delta_\chi$ and follow the transport rule under $h$. Abstract extension from $C_D$ to cyclic $C$ alone does not ensure transport of $\Delta_\chi$. Thus bounds and lift for $\delta_\chi$ follow from these calculations. For $\sigma$ outside $\mathcal H_\ell$, the line $\delta_\chi$ can be constrained when the $\chi$ model action is computed. For finite $X$, use \cite[Section 2 and Lemma 3.1]{HethelyiHorvathGaloisBlocks} for the $X$ center and Brauer transport. Put $m=\exp(X)$ and
$\sigma(\zeta_m)=\zeta_m^u$, with $(u,m)=1$. On conjugacy
class sums put $P_u(C^+)=(C^u)^+$. Thus $P_u$ permutes the $X$ center integrally and linearly. If
$C_i^+C_j^+=\sum_t n_{ij}^tC_t^+$, then \(n_{ij}^t=\frac{|C_i||C_j|}{|X|}
 \sum_{\chi\in\Irr(X)}
 \frac{\chi(c_i)\chi(c_j)\chi(c_t^{-1})}{\chi(1)}.\)
The constants $n_{ij}^t$ are integers, while
$\chi(c^u)=\chi(c)^\sigma$ and class sizes are preserved.
Applying $\sigma$ therefore gives
$n_{i^u,j^u}^{t^u}=n_{ij}^t$. Hence $P_u$ is a center-algebra automorphism over $\mathbb Z$. Base change preserves this $P_u$ automorphism over the modular system. For $X$, characteristic-zero primitive idempotents satisfy $P_u(e_\chi)=e_{\chi^{\sigma^{-1}}}$. Thus
the coefficient action $\chi\mapsto\chi^\sigma$ corresponds
to $P_v$, where $uv\equiv1\pmod m$. This construction acts on the $X$ center.

For actual defect subgroup $D$, the elements $x$ and
$x^u$ generate the same cyclic subgroup. Thus $x$ centralizes
$D$ exactly when $x^u$ does. Brauer-map coefficient selection on $D$ gives
$\Br_D(P_u(z))=P_u(\Br_D(z))$ on central $z$. The same holds for $P_v$, so correspondents and subpairs remain over $D$. On $\chi$, ordinary restriction and induction commute with $\sigma$. Moreover, quotient twists do too. The $\sigma$ center argument requires no $\sigma$ extension to an automorphism of $\mathcal O$, the chosen integral valuation ring.

Dade $C_D$ covering labels transport unique extensions under $\sigma$. If $\mathcal M$ is $\sigma$-equivariant and $\sigma$ restores $\chi$, then \eqref{eq:B-positive-odd-period-block-difference} gives $\delta_\chi=\delta_\chi^\sigma$. Use this for $\sigma$ when its model comparison follows.
\end{proof}

\begin{lemma}\label{lem:B-case2-positive-odd-coefficient-comparisons}
For $F_{\mathrm{HC}}$, use Lemma~\ref{lem:B-case2-positive-odd-difference-naturality} with matching $q$ period and primary roots. For specified $\sigma$, global/source ratios match and $\delta_\chi$ is fixed. For the first $\sigma$, roots are below. For the second $\sigma$, assume $r\geq5$ and $r\nmid e$. For the third $\sigma$, assume $r=3$, even $f$ and $3\nmid e$.
\end{lemma}
\begin{proof}
For $F_{\mathrm{HC}}$, the positive return $\Gamma_+=\zeta^w\gamma_\eta^{-2}$ has prime support in $2$ and primes dividing $e$. Choose $\Gamma_+$ roots in those primary groups. For $\Gamma_+$, remove extras by common quotient line $\lambda_{\mathrm{adj}}$. Thus $\lambda_{\mathrm{adj}}$ retains core operators on $\pi$ and norm characters, actual carries. For $\Gamma_+$, use specified field quotients.

First, let $\sigma$ fix $i$, all $p$-power roots for primes $p\mid e$, all $\ell$-power color values, $\sqrt q$ and $\zeta_r$. The action $\sigma$ may move higher $2$-primary field-period roots. For $F_{\mathrm{HC}}$, arbitrary-coefficient formula of \cite[Section 3]{SchaefferFryHarishChandraGalois} applies on $\mathcal H$ ordinary Hecke support. It transports raw $\widehat\chi$ extension differences on both $F_{\mathrm{HC}}$ sides. The positive-basis ratio $b_+$ is a fixed $q$ half-power. For $F_{\mathrm{HC}}$, multiplicity, tensor and reversal matrices over $\mathbb Q$ add no root.

For $F_{\mathrm{HC}}$, weight-one packets use common transport $\mathcal W$ of Whittaker--Shintani type. For $e$, actual norm-line returns for $\mathcal W$ agree on the same line. At $e$-source, relative values use $\mu_{2e}$. The existing $\alpha$ and common core operator $A_{\mathrm{core}}$ may change under $\sigma$, but both ratios match pointwise. Moreover, $\mathcal K$ uses matching units, central returns. Thus $\mathcal K$ retains the common ratio when higher $2$-primary roots move.

Second, suppose $r\geq5$ and $r\nmid e$. On the cyclic field $r$-subgroup, let $\sigma$ map $r$-power roots $x$ to $x^4$ and fix other primary roots. Thus $\sigma$ has square additive coefficient $4$. For rank-one Weil $W$, choose a restoring dilation in $\mathbb F_r$. It commutes with every $F_r^J$. The ordinary linear packet uses $W$ Whittaker scaling. Moreover, the positive $q$ square-root normalization is fixed and $\alpha$ ratios and central returns match. For $\sigma$, the $e$ core uses quadratic convention $Q_{\mathrm{core}}$ for odd-field extensions. By \cite[Lemma 6.13]{Feitdraft}, $Q_{\mathrm{core}}$ is fixed by square action.

For $r=3$, assume even $f$ and $3\nmid e$. For this $r$, invert the $3$-power roots $x$ and fix other primary roots. Choose $s\in\mathbb F_9$ with $s^2=-1$ as restoring scalar. For field subgroup $H_3$ of order $3^n$, the exponent $J=f/3^n$ is even. Thus $F_r^J$ fixes $s$ and the restoring dilation commutes with $F_r^J$. Here $\sqrt q$ is rational, the fourth-root scalar $\xi$ is fixed, and the $e$-primary roots involve no factor $3$. The same $F_{\mathrm{HC}}$ core/Hom comparison applies.

For $\sigma$, regular-parent calculation of \cite[Lemma 6.13]{Feitdraft} retains involution $s_2$ and primary color $t$, allowing a changed regular norm line $\lambda_{\mathrm{norm}}$. For $G$, restriction has the same constituents $\chi_+,\chi_-$. The common actual diagonal element $a_{\mathrm{diag}}$ restores the selected block and base $\chi$. The source for $\chi$ retains norm fiber and corner. Thus $\delta_\chi=\delta_\chi^\sigma$ follows for computed $\sigma$ by center and Brauer naturality.
\end{proof}

\begin{lemma}\label{lem:B-case2-positive-odd-difference-primary}
For $\delta_\chi$ in Lemma~\ref{lem:B-case2-positive-odd-coefficient-comparisons}, an odd-primary component $\delta_a$ can be nontrivial only when $r=3$ and $f$ is odd, when $\delta_a^3=1$. The two-primary part $\delta_2$ has fourth power $1$.
\end{lemma}
\begin{proof}
Let $\delta_a$ be the $a$-primary part of $\delta_\chi$, for a prime $a\mid M$. For odd $a$, suppose $a\ne r$. By \eqref{eq:B-odd-period-Dade-coprime}, $a\nmid e$ and $a\ne\ell$. Invert $a$-power roots and fix $p$-primary roots for $p\ne a$. Its $\sigma$ comparison fixes quadratic normalization. Thus $\delta_a=\delta_a^{-1}$. Since $\delta_a$ has odd order, $\delta_a=1$.

For $a=r\geq5$, the second comparison gives $\delta_r=\delta_r^4$, so $\delta_r^3=1$ and $\delta_r=1$. When $r=3$, fourth powers on $3$-power roots fix $\zeta_3$ and give the first comparison. Thus $\delta_3^3=1$. If $f$ is even, the third comparison gives $\delta_3^2=1$, hence $\delta_3=1$. Thus a nontrivial $\delta_a$ can only be cubic for $r=3$ and odd $f$.

Let $\mathcal F_2$ be the $2$-primary field-label subgroup. If $\mathcal F_2\ne1$, then $f$ is even and $\sqrt q$ is rational. Fifth-power action on $2$-power roots fixes $i$ and the other specified data. Thus $\delta_2=\delta_2^5$, so $\delta_2^4=1$. The higher-root ratio for $\sigma$ remains common. Hence $\delta_\chi^4=1$ if $r\ne3$ or $f$ is even, while $\delta_\chi^3=1$ if $r=3$ and $f$ is odd. For the raw $G$ model, inversion of $2$-power roots may change $\beta=i$ and its affine relative twist. For $G$, the case-$2$ center gives a sharper bound on $\delta_2$ below.
\end{proof}

\begin{lemma}\label{lem:B-case2-positive-odd-quadratic-bound}
In Lemma~\ref{lem:B-case2-positive-odd-difference-primary}, the case-$2$ class has sign $\zeta=-1$. If $f$ is even, $\delta_2^2=1$.
\end{lemma}
\begin{proof}
The case-$2$ rational class is exchanged. Its lift $y$, a symplectic involution, satisfies $F(y)=-y$ by \cite[Lemma 6.12(i)(b)]{Feitdraft}. Frobenius $F$ exchanges equal symplectic factors. Thus the $y$ rational centralizer is $C_{n/2}(q^2)$. For the Spin characters, the center $Z$ acts faithfully. Thus $b$ has $\zeta=\omega_b(z)=-1$.

For nonzero primary $t$, its unique odd-order lift $\widehat t$ is Frobenius fixed and commutes with $y$. Under odd cyclic action, commutator $c$ cannot be nontrivial in the central $2$-kernel. With the same obstruction, $F(yt)=-yt$. Moreover, $\Br_D$ fixes central idempotent $(1-z)/2$, which is integral. Thus $z$ has the same source sign, while $z_i$ remain distinct from global $z$.

When $f$ is even, $\eta_q(-1)=1$ and positive canonical parity gives $\varrho_i=-1$. Thus \eqref{eq:B-A1-rotation-fourth-root} gives $\beta_i^{2e}=\zeta\varrho_i^{-1}=1$, with preferred choice $\beta_i=1$. Invert $2$-power roots, fixing odd $p$-primary roots. Thus $\beta_i$ and positive normalizations stay fixed. The $\sigma$ action also fixes additive coefficients. The $\sigma$ first comparison requires no fixed $i$. Moreover, higher $2$-primary $\alpha$ and core ratios agree pointwise. For $G$, restoring the actual Spin block gives $\delta_2=\delta_2^{-1}$ by center/Brauer naturality, hence $\delta_2^2=1$.
\end{proof}

\begin{lemma}\label{lem:B-case2-odd-layer-quadratic-twist}
Suppose $X\unlhd Y$, the quotient $Y/X$ is odd cyclic, and a $Y$-invariant quadratic line $\theta$ of $X$ fixes its block $c$. Then
\begin{itemize}
\item[(i)] The line $\theta$ has a unique quadratic extension $\widehat\theta$ to $Y$, natural under ordinary/coefficient transport.
\item[(ii)] For $\widehat\theta$, on a Dade-full $Y/X$ layer over $c$, every covering block is fixed.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $X\unlhd Y$, the quotient $Y/X$ is odd cyclic. The $Y$-invariant quadratic $\theta$ of $X$ fixes block $c$. Thus choose a cyclic extension $\theta_0$ to $Y$. Thus its square is inflated from $Y/X$. Since squaring is bijective on $\Irr(Y/X)$, a unique quotient line removes $\theta_0^2$ and gives a quadratic extension $\widehat\theta$. Any two such extensions differ by $\eta\in\Irr(Y/X)$ with $\eta^2=1$. As $Y/X$ is odd, $\eta=1$. Thus uniqueness makes $\widehat\theta$ natural under ordinary/coefficient transport of $\theta$.

(ii) On a Dade-full $Y/X$ layer over $c$, covering blocks form a free transitive $\Irr(Y/X)$ torsor $\mathcal T$. Tensoring by $\widehat\theta$ commutes with $\Irr(Y/X)$ twists and squares to $1$. Hence its action on $\mathcal T$ is translation by a quadratic $\eta_{\mathcal T}\in\Irr(Y/X)$. Since $Y/X$ is odd, $\eta_{\mathcal T}=1$. Thus $\widehat\theta$ fixes every covering block in $\mathcal T$.
\end{proof}

\begin{lemma}\label{lem:B-case2-positive-odd-cubic-difference}
For $r=3$ and odd $f$ in Lemma~\ref{lem:B-case2-positive-odd-quadratic-bound}, let $C$ be the field three-subgroup and $C_D$ its Dade block-label subgroup. On $C$, the signed comparison retains quadratic twist $\theta$. The cubic $\delta_3$ is trivial, and $\theta$ fixes covering blocks on $C_D$ odd layers.
\end{lemma}
\begin{proof}
By \eqref{eq:B-odd-period-Dade-coprime}, nontrivial $C_D$ labels require $3\nmid e$. Let $\sigma_*$ invert the $2$- and $3$-power roots, fixing odd $p$-primary roots for $p\ne3$. Thus $\sigma_*$ fixes the $\ell$-colors and $e$-primary roots, as well as $\sqrt q$. In $\mathbb Q(\zeta_{12})$, both the quadratic Gauss sum and $i$ change sign, so their ratio $\sqrt3$ is fixed. Regular-parent $G$ calculation and common block restoration fix $\chi$.

However, the actual source may acquire $\theta$ as a line from the computed $\beta$ ratio, parity sign and $\vartheta(c_n)$ return. Its remaining roots are $2$-primary. Moreover, the difference on $W_\lambda=C_{2e}\wr\mathfrak S_w$ is a line. Since $e$ is odd, its $2$-primary part has order at most $2$. Thus $\theta^2=1$, and $\theta$ inflates from the actual source quotient $X/L$. Every $t$ uses the same $\theta$. Its primary extension kills the $2$-primary returns and remains fixed.

Thus $\theta$ acts as a linear twist of $S=Q\rtimes W_\lambda$ in the integral canonical matrix corner $\mathcal K$. Since $Q$ is normal and $C_S(Q)=Q$, the monomial group $S$ has its single block $c$. For $\theta$, matrix and core factors persist. The $S$ central norm factors also persist. Hence $\theta c=c$. The prime-field model also makes $\theta$ stable under $C$.

For $\theta$, the odd-layer argument gives $\widehat\theta$ as the unique quadratic extension. Each $C_D$ covering block is fixed by $\widehat\theta$. Thus actual $F_{\mathrm{HC}}$ and mixed matrices give \refstepcounter{equation}\label{eq:B-positive-cubic-signed-HC}$F_{\mathrm{HC}}(\widehat P^h)=F_{\mathrm{HC}}(\widehat P)^h\widehat\theta\,\kappa_h$, with $\kappa_h\in\Irr(C)$, where $h$ includes the common block-restoring $G$ diagonal. Positive counting factors for $F_{\mathrm{HC}}$, rational multiplicity transports and fixed $e$-roots introduce no new difference. The $\theta$ affine fourth-root contribution persists. For $G$, the noncommon central carries are $2$-primary. Their roots over odd cyclic $C$ periods can be chosen uniquely $2$-primary. Thus $F_{\mathrm{HC}}$ higher-root/core ratios cancel, so $\kappa_h$ has only $2$-primary values. As $\kappa_h\in\Irr(C)$ and $C$ is a $3$-group, $\kappa_h=1$.

The $C_D$ block-label torsor satisfies $F_{\mathrm{blk},D}(\widehat P_D^h)=F_{\mathrm{blk},D}(\widehat P_D)^h\widehat\theta|_{C_D}$. Indeed, apply coefficient/Brauer naturality for $\sigma_*$ to the actual $C_D$ covering block, then use $\widehat\theta$ to restore the source base. Then $\widehat\theta$ fixes that block. The extension $\widehat\theta$ is unique. For $F_{\mathrm{HC}}$, combine \eqref{eq:B-positive-odd-period-block-difference} and \eqref{eq:B-positive-cubic-signed-HC} with this identity. The $\widehat\theta$ twist cancels, giving $\delta_\chi=\delta_\chi^{\sigma_*}$. Thus $\sigma_*$ inversion gives $\delta_3^2=1$. With $\delta_3^3=1$, obtain $\delta_3=1$. The affine twist $\theta$ remains and fixes $C_D$ odd-layer covering blocks.
\end{proof}

\begin{lemma}\label{lem:B-case2-positive-odd-quadratic-lift}
For $C$ in Lemmas~\ref{lem:B-case2-positive-odd-quadratic-bound} and~\ref{lem:B-case2-positive-odd-cubic-difference}, let $|C|=N$ and $|C_D|=M$. The difference $\delta_\chi$ is quadratic and has an extension $\Delta_\chi$ as below. Its root order is $\mathcal H_\ell$-fixed, and $\Delta_{\chi^h}=\Delta_\chi^h$ on the base orbit.
\end{lemma}
\begin{proof}
By earlier $\delta_\chi$ calculations, $\delta_\chi^2=1$ for positive odd-period parameters. Put $H_2=v_2(\operatorname{ord}_\ell(r))$, $F_2=v_2(f)$, $n_2=v_2(N)$, $m_2=v_2(M)$ and $k=n_2-m_2$. Since $d=e$ is odd, $H_2\leq F_2$. A field two-subgroup of order $2^{n_2}$ has unit-image order of $2$-valuation $\max(0,H_2-F_2+n_2)$. The $C_D$ Dade condition permits image order $1$ or $2$. Hence \refstepcounter{equation}\label{eq:B-positive-quadratic-lift-bound}$m_2=\min(n_2,F_2-H_2+1)$ and $k=\max(0,n_2-F_2+H_2-1)$.

If $k>0$, then $k+1\leq H_2\leq v_2(\ell-1)$. If $k=0$, only $-1$ is needed. For nontrivial quadratic $\delta_\chi$, fix a generator $g$ of $C$ and set $\Delta_\chi(g)=\zeta_{2^{k+1}}$. This is a genuine character since $k+1\leq n_2$. The two-part of $N/M$ is $2^k$, so $\Delta_\chi(g^{N/M})=-1$ is the nontrivial quadratic value on $C_D$. Its root order divides $\ell-1$ and is fixed by $\mathcal H_\ell$. For trivial difference take $\Delta_\chi=1$. The odd and $\ell$ directions are trivial. The $C$ choice uses actual subgroup and transported $\delta_\chi$ label, so $\Delta_{\chi^h}=\Delta_\chi^h$ on the base orbit.
\end{proof}

\begin{proof}
(i) For $G=\operatorname{Spin}_{2n+1}(q)$ and $\widetilde G=\operatorname{GSpin}_{2n+1}(q)$, we prove Proposition~\ref{prop:B-case2-positive-Spin-pair}. By definition, put $Z=Z(\widetilde G)$, $Z_0=G\cap Z=\langle z\rangle$ and $H=GZ$. At the $G$ regular-to-Spin interface, let $b$ be the selected block of defect $D$, and let $c$ be its source block at $M=N_G(Q)$. Retain the actual defect normalizer $N_G(D)$. By Lemma~\ref{lem:B-case2-spin-block-branches}, $b$ has its regular inertia. The actual $b$ two-branch identification includes $\ell=3$. By Lemmas~\ref{lem:B-case2-diagonal-transport}, \ref{lem:B-case2-spin-matrix-corner} and~\ref{lem:B-case2-spin-corner-comparison}, the common $G$ orbit lift and matrix units $E_{ij}$ retain Brauer and mixed transport. Use $a,f_\lambda,e,E_{ij}$ for field layers.

(ii) For $d=1$, retain $q=r^f$, $a=v_\ell(q-1)$, positive weight $w$ and actual source $c$ at $M=N_G(Q)$. For these $d=1$ sources, put $Q=(C_{\ell^a})^w$, $W=C_2\wr\mathfrak S_w$ and $S=Q\rtimes W$. Let $A/G=E$ be actual cyclic block inertia, $B=N_A(Q)$ and $C$ the Hall $\ell'$-subgroup of $E$. For $x\in C$ projecting to $F_r^{j(x)}$, put $v_x=r^{j(x)}$ modulo $\ell^a$. By Lemmas~\ref{lem:B-case2-d1-source-dade-image} and~\ref{lem:B-case2-d1-common-dade-image}, source $S$ corner has exact common Dade image $\mathcal D$. By \eqref{eq:B-d1-source-full-corner}--\eqref{eq:B-d1-central-factor-Dade-image}, Brauer matching for $S$ and central-factor comparison hold.

$A_2$ is the actual inverse image in $A$ of the maximal $2$-primary part of \eqref{eq:B-d1-exact-Spin-Dade-image}. For $(Q,b_L)\leq b$, put $L=C_G(Z^\circ(\mathbf L)_\ell)$ and retain its canonical character $\lambda$. Retain disconnected source extension $\widehat L=C_{A_2}(Q)$ and its extensions $\widehat\lambda$. By Lemmas~\ref{lem:B-case2-d1-two-primary-anchor} and~\ref{lem:B-case2-d1-all-colour-anchor}, covering labels are $B_{\widehat\lambda}$. The height-zero criterion for $t$ is \eqref{eq:B-d1-whole-two-field-anchor}. All $t$-fibers are included, together with the $Z_\ell$ layer when present.

For $n=m+2w$, Lemma~\ref{lem:B-case2-d1-positive-hecke} gives positive extension $\Lambda_+$ and common $G$ relative-label models. For $\Lambda_+$, the global/source field extensions for $b,c$ share mixed quotient-line torsor $\mathcal T_{\mathrm{d1}}$ and source return by Lemma~\ref{lem:B-case2-d1-hecke-field-torsor}. For $\mathcal T_{\mathrm{d1}}$, Lemma~\ref{lem:B-case2-d1-dade-layer-gluing} preserves labels on $\mathcal D$ and other cyclic layers.

For case $2$ at $d=1$, compose the global-to-source $G,c$ relation with the source relation at $N_G(D)$. If needed, align common middle model $\mathcal M_0$ by a simultaneous cochain. For $G$, kernel descent uses Spin corner $\mathcal K$ and common central-$2$ Brauer quotient. Use action-image transport $\mathcal A$ from \cite{Feitdraft,GMdraft} once the $G$ Spin-base pair is constructed. Thus $d=1$ case-$2$ relation follows. Other odd $e$ periods and isolated sources use separate $G$ constructions.

$e=\operatorname{ord}_\ell(q^2)$ is odd, and take $d=e$ or $2e$, $\varepsilon=1$ or $-1$, and $A=v_\ell(q^e-\varepsilon)$. For this $e$, retain $Q=(C_{\ell^A})^w$ and source corner with relative group $C_{2e}\wr\mathfrak S_w$. For $Q$, Lemma~\ref{lem:B-case2-odd-period-dade-image} gives exact common Dade image $\mathcal D_e$ with prime-part restrictions. By Lemma~\ref{lem:B-case2-odd-period-field-model}, $F_{\mathrm{odd}}$ is an odd field representative centralizing $D$, and $\mathcal M_e$ is the disconnected source model. For $e$, ordinary field-block labels are $B_{\widehat\lambda}$ by Lemma~\ref{lem:B-case2-odd-period-block-labels}. Moreover, $F$ will be the mixed map. Match $F$ to $B_{\widehat\lambda}$ on its common model.

The element $\varepsilon q$ has odd order $e$ modulo $\ell$, so $\mathcal H_\ell$ fixes $\sqrt{\varepsilon q}$. For positive period this fixes $\sqrt q$. For negative period use $\sigma(\sqrt q)/\sqrt q=\sigma(i)/i$. For $\varepsilon=-1$, retain the packet-return sign.

Let $d=e>1$ be odd and $w>0$. Use Lemma~\ref{lem:B-case2-positive-odd-support} for positive-weight $w$ source with ordinary one-split $G$ support. By Lemma~\ref{lem:B-case2-positive-odd-hc-torsor}, $F_{\mathrm{HC}}$ is the common $G$ Harish--Chandra torsor. Its $h$ mixed return is retained. For character $\chi$, let $C$ be Hall $\ell'$-part of actual cyclic inertia and $C_D$ its Dade image. By Lemma~\ref{lem:B-case2-positive-odd-difference-naturality}, $\delta_\chi$ is transported difference line in \eqref{eq:B-positive-odd-period-block-difference}. For $\sigma$, fixedness of $\delta_\chi$ uses model-equivariance and base restoration.

$F_{\mathrm{HC}}$ uses common period convention for $\sigma$ and comparisons of Lemma~\ref{lem:B-case2-positive-odd-coefficient-comparisons}. For $\delta_\chi$, Lemmas~\ref{lem:B-case2-positive-odd-difference-primary} and~\ref{lem:B-case2-positive-odd-quadratic-bound} leave odd $\delta_a$ trivial except possibly cubic at $r=3$ and odd $f$. The $2$-primary difference is quadratic. By Lemma~\ref{lem:B-case2-odd-layer-quadratic-twist}, $\theta$ has natural quadratic extension $\widehat\theta$, fixing odd-layer blocks. Lemma~\ref{lem:B-case2-positive-odd-cubic-difference} eliminates $\delta_3$ while retaining $\theta$. Lemma~\ref{lem:B-case2-positive-odd-quadratic-lift} gives $\Delta_\chi$ extending $\delta_\chi$ with transport.

Thus $F=F_{\mathrm{HC}}\Delta_\chi$ matches designated Dade $B_{\widehat\lambda}$ labels. It retains common $\chi$ mixed functions and quotient twists. Moreover, $F$ uses Dade-exterior restriction and unique $\ell$-cover. For all ordinary intermediate groups $J$ and coefficients $V$, the cyclic torsor gives ordinary relations. $F$ composes with source relation at $N_G(D)$ and common Spin/kernel corners. Thus $d=e$ with positive period gives case-$2$ relation, including $d=1$. The negative $d=2e$ source and isolated cases use separate $G$ constructions.
\end{proof}

\section{Blocks of negative odd period}\label{sec:B-negative}

\begin{lemma}\label{lem:B-negative-unitary-rankone-packet}
Let $q=r^f$ and $\ell$ be odd, and let $\operatorname{ord}_\ell(q)=2e$ with $e$ odd. Set $\mathsf Q=q^e$ and $U=\mathrm{GU}_2(\mathsf Q)$. For torus character $\theta$ as below, the induced $\lambda_\theta$ is irreducible by \eqref{eq:B-negative-unitary-principal-packet}. Its $U$ colors are primary determinant twists. Normalized $J_\theta$ operators retain both half-Weil branches, $F_r$ transport with actual $2e$ returns.
\end{lemma}
\begin{proof}
Now take $d=\operatorname{ord}_\ell(q)=2e$ with $e$ odd and $q=r^f$ odd. Put $\mathsf Q=q^e$ and $A=v_\ell(\mathsf Q+1)$. The active rank-one packet uses $U=\mathrm{GU}_2(\mathsf Q)$, whose derived group is $\mathrm{SU}_2(\mathsf Q)\cong\mathrm{SL}_2(\mathsf Q)$. Thus a hyperbolic Hermitian basis gives $B=TV$, where $|V|=\mathsf Q$ and $T=\{\operatorname{diag}(a,a^{-\mathsf Q})\mid a\in\mathbb F_{\mathsf Q^2}^{\times}\}$. Thus the derived torus is $\mathbb F_{\mathsf Q}^{\times}$. Choose the actual norm-fiber $\ell'$-character $\theta$ of $T$ restricting there to the quadratic $\eta_{\mathsf Q}$. Such $\theta$ exists. Thus take its exponent as $(\mathsf Q-1)/2$ modulo $\mathsf Q-1$, with trivial $\ell$-primary part. The conditions agree because $(\ell,\mathsf Q-1)=1$. Other norm fibers differ by $\theta$ determinant lines, retained. Weyl action is $a\mapsto a^{-\mathsf Q}$. If the exponent of $\theta$ is $k$, then $\theta^w=\theta$ would require $(\mathsf Q^2-1)\mid k(\mathsf Q+1)$, or $(\mathsf Q-1)\mid k$. The $\eta_{\mathsf Q}$ restriction contradicts this. Mackey's calculation gives \refstepcounter{equation}\label{eq:B-negative-unitary-principal-packet}$\lambda_\theta=\operatorname{Ind}_B^U\theta\in\Irr(U)$ and $\lambda_\theta(1)=\mathsf Q+1$. Since $U=\mathrm{SU}_2(\mathsf Q)B$, restriction yields the quadratic $\mathrm{SU}_2(\mathsf Q)$ principal series. Two constituents have degree $(\mathsf Q+1)/2$ and central value $\eta_{\mathsf Q}(-1)=\eta_q(-1)$. Thus both are half-Weil. At $\eta_q(-1)$, Spin norm/Clifford construction fixes the $\theta$ branch.

Let $Q_c=Z(U)_\ell\cong C_{\ell^A}$. Since $\theta$ is an $\ell'$-character, $\lambda_\theta$ kills $Q_c$. The quotient has $\ell$-order $\ell^A$, equal to the $\ell$-part of $\lambda_\theta(1)$, so the quotient character has defect $0$. Determinant acts by squaring on $Q_c$, an isomorphism for odd $\ell$. Its primary projection therefore gives $U=Q_c\times\ker(\det_\ell)$. Thus its integral block has defect-$0$ matrix factor tensored with $\mathcal OQ_c$. All colors are $\lambda_\theta\widetilde\tau$, using the unique primary lift of $\tau\in\Irr(Q_c)$. Moreover, the $\tau$ lift serves both transports. For $U$, the Spin Levi retains the actual $\det$ and core norm kernel.

For $\theta$, use the induced-function space $I_\theta=\{f\in K^U\mid f(bg)=\theta(b)f(g)\}$ and its raw opposite-Borel intertwiner $J_\theta$. Fix the Chevalley representative $n$ with $n^2=-I$. Thus $J_\theta$ maps the $\theta$ model to the $\theta^w$ model. In the $J_\theta$ Bruhat sum, the identity term has $\mathsf Q$ copies and return $\theta(n^2)=\eta_{\mathsf Q}(-1)$. The remaining coroot terms sum to $\sum_{a\in\mathbb F_{\mathsf Q}^{\times}}\eta_{\mathsf Q}(a)=0$. Consequently $J_{\theta^w}J_\theta=\mathsf Q\eta_{\mathsf Q}(-1)I$. On derived $\mathrm{SU}_2(\mathsf Q)$, this operator splits both constituents. Thus $J_\theta$ connects them to Weil spaces.

Case $2$ central value is $\zeta=-1$, and the rank-one value is $\varrho=\eta_q(-1)$. The fixed rotation scalar satisfies $\beta^{2e}=\zeta\varrho^{-1}$ with $\beta\in\{1,i\}$. Since $e$ is odd, this gives $\beta^2=-\eta_q(-1)$. The two support directions therefore satisfy $(\beta J)_{\theta^w}(\beta J)_\theta=-\mathsf Q I$. The element $-q$ has odd order $e$ modulo $\ell$, so $\mathcal H_\ell$ fixes $\sqrt{-q}$ and hence $\sqrt{-\mathsf Q}=q^{(e-1)/2}\sqrt{-q}$. Normalize both $J$ support directions by this root, obtaining $1$. However, $\sigma(\beta)/\beta$ remains in the comparison. Neither $\sqrt q$ nor $i$ is assumed fixed.

For field map $\Phi$ preserving $B$, use $A_\Phi f(g)=f(\Phi^{-1}(g))$, with target character $\theta\circ\Phi^{-1}$. Coefficient pullback sends $f$ to $C_\sigma f$ with $(C_\sigma f)(g)=\sigma(f(g))$ and target $\theta^\sigma$. These $C_\sigma$ and $A_\Phi$ operations commute on induced functions. If $\theta^w$ is the return, use $J$ and negative normalization. The $J$ support relation retains the actual powers $(c_i')^{2e}=z$ and $a_F^f=v^{-1}$. The source scalar remains $\Gamma_- =\xi^{-1}\beta^{-w}\gamma_\eta^{-1}$, with $\alpha^{f/u}=\Gamma_-$.
\end{proof}

\begin{lemma}\label{lem:B-negative-core-even-field} For the negative odd-period case-$2$ setting of Lemma~\ref{lem:B-negative-unitary-rankone-packet}, let $n=m+2ew$ and choose indicated core label $\kappa$ and global/relative labels. For $\sigma$ in the component-fixing coefficient subgroup, $\sigma$ exchange and field ratios are \eqref{eq:B-negative-arbitrary-core-relative-phase}. If $f$ is even, the $\kappa$ global/source pair is canonical. Its $w$ relation is mixed and retains $F_r$ actual field and rotation returns.
\end{lemma}
\begin{proof} Write $n=m+2ew$, $a=n/2$ and $c=m/2$. The global dual unipotent label $\rho$ in $\mathrm{Sp}_{2a}(q^2)$ and its $e$-core $\kappa$ of rank $c$ share the ordinary cuspidal one-core $\pi$ by \cite[Lemma 8.2]{RuhstorferEtAlTowardsPublished}. Take bipartition paths from $\pi$ to both labels, each with multiplicity $1$, and their lengths differ by $a-c=ew$. Both paths share their $\pi$ starting representation and core operators. Rank $c$ is unrestricted. For toral $\pi$, keep its faithful central line. Rank $2$ uses the first step in \cite[Lemma 4.13]{GMdraft}. Its $\pi$ exponent has ordinary-step parity.

For $L^+$, use \cite[Lemma 4.19]{GMdraft} with actual norm kernel. Its $L^+$ square-determinant image is \[  \mathrm{SL}_2(q)\times\operatorname{Spin}_{2(n-2)+1}(q)        \times\mathbb F_q^{\times}\longrightarrow L^+,   (x,y,t)\longmapsto(tx,t^{-1}y), \] with generator $(-I,z,-1)$ for its kernel. Moreover, the degree-$2$ cuspidal linear packet has derived center $-\eta_q(-1)$ on $\mathrm{SL}_2(q)$ half-Weil branches, with core center $-1$ and scalar line $\eta_q$. Their product at $(-I,z,-1)$ is $[-\eta_q(-1)][-1]\eta_q(-1)=1$. Thus tensor branches descend for $q\equiv1\pmod4$ and $q\equiv3\pmod4$.

A nonsquare determinant exchanges derived $\mathrm{SL}_2(q)$ branches. Ordinary Jordan/Harish--Chandra gives $1$. Moreover, nonnegative Spin multiplicities total $2$ with opposite-branch symmetry. Thus the $2\times2$ matrix permutes branches. The $F_r$ tensor operator and isotypic component retain $F_r$'s ordered return. A step gives $\eta_q(c_\sigma)$ as exchange sign. For component-fixing $\sigma$, the field comparison is $\epsilon_\sigma=(c_\sigma/r)$ for even $f$ and $1$ for odd $f$. Choose the common $\pi$ extension as preimage of the fixed $\kappa$ core extension in its multiplicity-$1$ torsor. The path-length difference is $ew$, and $e$ is odd. Thus path subtraction gives \refstepcounter{equation}\label{eq:B-negative-arbitrary-core-relative-phase}$\frac{s_{\mathrm{global}}(\sigma)}{s_{\mathrm{core}}(\sigma)}  =\eta_q(c_\sigma)^w,   \frac{\mu_{\mathrm{global},\sigma}}{\mu_{\mathrm{core},\sigma}}  =\begin{cases}\epsilon_\sigma^w&f\text{ even},\\1&f\text{ odd},\end{cases}$ on the component-fixing subgroup. The $\kappa$ core and height-zero $\ell$ relative labels remain arbitrary, without $\ell$ prime-to-degree restriction. For odd $f$, joint branch exchanges reach centralizers. If $f$ is even, continue as follows.

Put $F_2=v_2(f)$, $H_2=v_2(\operatorname{ord}_\ell(r))$ and $S_2=v_2(\ell-1)$. Since $d=2e$ with $e$ odd, one has $H_2=F_2+1\leq S_2$. Here $q$ is square, with preferred negative rotation $\beta=i$. The two-parts of $\xi$ and $\gamma_\eta$ are signs. Their required $f$-th roots have order at most $2^{F_2+1}$, so $\mathcal H_\ell$ fixes them. Earlier order results show $\mathcal H_\ell$ also fixes odd $e$-primary roots. Only $i^{-w}$ gives a new field ratio in $\Gamma_-$.

For even $w$, its two-part order divides $2$, so its root ratio is $1$. For odd $w$, the fixed $f$-th root has order $2^{F_2+2}$. If $\sigma$ acts as $\ell^j$ on $\ell'$-roots, the ratio is $1$ when $S_2\geq F_2+2$ and $(-1)^j$ when $S_2=F_2+1$. Here $\ell\equiv1\pmod4$. Quadratic reciprocity gives $(\ell/r)=(r/\ell)$, and $r$ is nonsquare modulo $\ell$ exactly when $S_2=H_2$. Thus both cases give $\sigma(\alpha)/\alpha=\epsilon_\sigma^w$.

Thus $\alpha$ supplies \eqref{eq:B-negative-arbitrary-core-relative-phase}. Bare $F_r$ principal half-Weil operator gives $1$. The $\kappa$ core matrix gives that function. For $F_r^u$ inertia, use this model with power $u$.

For even $f$, coefficients fix canonical branches, $i$ and relative values. Rotation under $F_r$ has even field exponent. Permutations of $U$ factors act by literal flips. Thus $\kappa$ canonical stabilizer needs no extra diagonal. $\sigma$ coefficient restoration is unnecessary. Genuine $F_r$ models share quotient-line twists. For $\kappa$, the mixed global/source pair retains $\alpha^f=\Gamma_-$ and $a_F^f=v^{-1}$.
\end{proof}

\begin{lemma}\label{lem:B-negative-odd-field-return} In the negative odd-period case-$2$ setting of Lemmas~\ref{lem:B-negative-unitary-rankone-packet} and~\ref{lem:B-negative-core-even-field}, suppose $f$ is odd. For $U$, \eqref{eq:B-negative-actual-Norm-commutator} gives the actual centralizer return. The $q^e+1$ torus satisfies \eqref{eq:B-negative-torus-quadratic-norm}. Thus the $\kappa$ canonical mixed global/source relation retains $F_r$ actual returns and ordinary inertia.
\end{lemma}
\begin{proof} For $f$ odd, retain $\varrho=\eta_q(-1)$, $\beta^2=-\eta_q(-1)$ and the actual relations $k_i=(c_i')^ew_i^{-1}$, $w_i^2=z_i$, $k_i^2=zz_i$ and $\rho(k_i)=\beta^e\varrho^{(e-1)/2}$. The actual $k_i$ centralizer return uses $\operatorname{GSpin}_4$ in \cite[Proposition 2.1 and Section 2.2.1]{AsgariChoiyGSpinFourSix}, with algebraic model \refstepcounter{equation}\label{eq:B-negative-GSpin4-model}$\operatorname{GSpin}_4=\{(g_1,g_2)\in\mathrm{GL}_2\times\mathrm{GL}_2\mid\det g_1=\det g_2\}$ and $\operatorname{Spin}_4=\mathrm{SL}_2\times\mathrm{SL}_2$. Its $\operatorname{Spin}_4$ central product map is $(u_1,u_2,t)\mapsto(tu_1,tu_2)$, with kernel generated by $(-I,-I,-1)$. In these coordinates, $z=(-I,-I)$ and $z_i=(-I,I)$, while the complementary center is $(I,-I)=z_iz$. These are the actual $k_i$ return central elements.

Let $E=\mathbb F_{\mathsf Q^2}$, and write $m_x$ for multiplication by $x$ on its two-dimensional $\mathbb F_{\mathsf Q}$-space. Its determinant is $Nx=N_{E/\mathbb F_{\mathsf Q}}(x)$. The relevant regular subgroup consists of $(g,m_x)$ with $\det g=Nx$. Moreover, its second derived torus $T=\ker N$ has order $\mathsf Q+1$. Choose $t_0$ with $Nt_0=-1$ and put $n_2=m_{t_0}F_{\mathsf Q}$. Then $\det n_2=1,  n_2^2=-I,   n_2m_xn_2^{-1}=m_{x^{\mathsf Q}}.$ The negative rotation inverts $T$, so $k_i$ is represented by $n_2$ on complementary factor, up to $T$ torus and common central factors. Thus $k_i$ commutators cancel them. A diagonal restorer $(g,m_x)$ has $a=\det g=Nx$. Thus aligning the $g$ action in the active factor gives \refstepcounter{equation}\label{eq:B-negative-actual-Norm-commutator}$d^{-1}k_i d k_i^{-1}=m_{x^{\mathsf Q-1}}\in T.$ Restriction of scalars over odd $e$ packet coordinates preserves central signs. Moreover, $N$ is surjective on $2$-primary parts. Thus take the marked $T$ two-part restorer. Equal $T$ packets use one representative, retaining actual $\vartheta$ values.

The element $k_i$ inverts $T$ and stabilizes its inertia extension, so $(\vartheta|_T)^2=1$. Its central value is $\vartheta(-I_2)=\zeta\varrho=-\eta_q(-1)$. If $q\equiv1\pmod4$, then $\mathsf Q+1\equiv2\pmod4$ and this value is $-1$. Thus $\vartheta|_T$ is the unique nontrivial quadratic $T$ character. For a generator $g$ of $E^\times$ and $x=g^j$, both $x^{\mathsf Q-1}$ in $T$ and $Nx$ in $\mathbb F_{\mathsf Q}^\times$ are the $j$-th powers of their generators, so $a=Nx$ gives, \refstepcounter{equation}\label{eq:B-negative-torus-quadratic-norm}$\vartheta(x^{\mathsf Q-1})=\eta_{\mathsf Q}(a).$ If $q\equiv3\pmod4$, the restriction $\vartheta|_T$ still has order at most $2$. As shown below, an admissible $\mathcal H_\ell$ restorer has square $a$. Then $x^{\mathsf Q-1}$ is a square in $T$, so the value in \eqref{eq:B-negative-actual-Norm-commutator} is $1$. This does not require $\vartheta|_T$ itself to be trivial.

Write $\sigma(\zeta_r)=\zeta_r^c$, and let its $\ell'$-root power be $\ell^j$. Since $f$ is odd and $\operatorname{ord}_\ell(q)=2e$, one has $v_2(\operatorname{ord}_\ell(r))=1$. If $q\equiv1\pmod4$, then $r\equiv1\pmod4$, and quadratic reciprocity gives $\eta_q(c)=\eta_{\mathsf Q}(c)=\sigma(i)/i=\sigma(\beta)/\beta.$ If $q\equiv3\pmod4$, then $r\equiv3\pmod4$. The extra reciprocity sign cancels the $c$ nonsquare sign. Thus $\eta_{\mathsf Q}(c)=\sigma(\beta)/\beta=1$. The joint $\eta_{\mathsf Q}$ half-Weil recovery requires $\eta_{\mathsf Q}(a)=\eta_{\mathsf Q}(c)$. Thus substitution gives $\theta_h(k_i)=  \frac{(\sigma(\beta)/\beta)^e}{\vartheta(x^{\mathsf Q-1})}=1.$ The parity and inner-$w_i$ matrices are common, retained in $\rho(k_i)$. The earlier inertia-return formula makes $\theta_h$ a genuine quotient line with $2$-primary values. Since $k_i$ projects to $(c_i')^e$ and $e$ is odd, $\theta_h(k_i)=1$ gives $\theta_h(c_i')=1$. Equal factors use equal restorers. Thus $K$ tensor flips commute, giving permutation returns $1$. Thus these $\mathcal H_\ell$ transports leave no affine relative-$\eta$ twist on $C_{2e}\wr\mathfrak S_w$. Auxiliary coefficient actions need comparison.

Moreover, $\kappa$ common-core comparison has exchange ratio $\eta_q(c)^w$, the same as the $w$ principal local factors. The $k_i$ rotation and permutation identify $\kappa$ canonical labels and joint stabilizers for $f$ odd.

For full field extensions, cancel $\pi$ common core transport, which may move $\kappa$ branches. The Harish--Chandra $F_r$ Gauss and $K$ half-Weil changes are quadratic. For $f$ odd, the $\Gamma_-$ root two-part has order dividing $4$, while its $e$-primary roots are fixed in $\mu_{\ell-1}$. The marked central returns are $2$-primary. Spin norm uses $-1$ as whole-source correction for $f$ on both sides. Thus genuine $F_r$ comparison functions have ratio a $2$-primary-valued character of $C_f$. Because $f$ is odd, that character is $1$.

The original $\xi,\gamma_\eta$, core function and $\alpha^f=\Gamma_-$ are retained. For actual ordinary inertia $I$, restrict the equality. Tensor the same $I$ quotient lines. Thus, together with even-$f$ case, this gives canonical $t=1$ mixed relation for $\kappa$ and arbitrary weight. The $t\ne1$ construction treats colors before block labels.
\end{proof}

\begin{lemma}\label{lem:B-negative-colors-Euler} $s=s_2t$ is a case-$2$ parameter of negative odd period, with $t$ in the marked central torus of $\ell$-power order. Moreover, the centralizer Levi $K_t$ has color factors \eqref{eq:B-negative-all-color-unitary-factors}. Moreover, full $s$ centralizer inclusion is \eqref{eq:B-negative-full-centralizer-inclusion}. For $\beta=\chi_t$ and $\chi=\epsilon_G\epsilon_{K_t}R_{K_t}^G(\chi_t)$, the multiplicity-one Euler model $\Sigma$ transports $\beta$ factors and central scalars to $\chi$. It keeps mixed functions and $F_r$ field boundary \eqref{eq:B-negative-Euler-mixed-boundary}.
\end{lemma}
\begin{proof} Let $s=s_2t$ be a case-$2$ negative-period parameter, where $t$ is in the marked torus, with $\ell$-power order. For $1\leq b\leq A$, the equality $\operatorname{ord}_{\ell^b}(q)=2e$ gives every nonzero primary eigenvalue a $q$-orbit of length $2e$. Moreover, $q^e$ inverts the orbit. Put $w_0$ for zero-color multiplicity and $w_\Omega$ for nonzero-orbit multiplicity. The primal $K_t$ centralizer Levi has residual type-$B$ rank $m+2ew_0$ and rational type-$A$ factors \refstepcounter{equation}\label{eq:B-negative-all-color-unitary-factors}$\mathrm{GU}_{2w_\Omega}(q^e) (\Omega\ne0).$ Thus each packet contributes $2$ Hermitian dimensions. On $G$, use normal derived factors and actual $K_t$ torus with signed $\det$/core norm kernel. Thus $K_t$ retains finite central product structure. The $F_r$ unitary period is $2fe$, restriction to global action keeps the $f$-period word and $2e$ rotation return.

The full $s$ centralizer lies in dual Levi $K_t^*$, with $s_2,t$ coprime. Choose $a$ divisible by $|s_2|$ and congruent to $1$ modulo $|t|$. Then $t=(s_2t)^a$, and every element centralizing $s_2t$ also centralizes $t$. Thus \refstepcounter{equation}\label{eq:B-negative-full-centralizer-inclusion}$C_{G^*}(s_2t)\leq C_{G^*}(t)=K_t^*.$ The full $s$ inclusion includes all components. Moreover, the $2$-cover has unique odd-order $t$ lift $\widetilde t$, with even-order negative. Thus the $t$ centralizer gives the connected rational Levi $K_t^*$ of classical type. Hence ordinary $t$ Jordan--Lusztig induction gives $\chi=\epsilon_G\epsilon_{K_t}R_{K_t}^G(\chi_t)$, with signed Euler multiplicity $1$. This holds in characteristic $0$ and permits $t$ of $\ell$-power order.

For residual $K_t$, use the negative comparison, including the $0$-defect core at weight $0$. In \eqref{eq:B-negative-all-color-unitary-factors}, the base $\mathsf Q=q^e$ satisfies $\ell\mid\mathsf Q+1$ and has unitary period $1$. Apply Section~\ref{sec:unitary-norm} to $\mathsf Q$ with actual determinant, $F_r$ field and graph actions. Thus $\mathsf Q$ regular fibres and norm traces agree. $P$ is conjugated into color inertia at $0$-height, placing $D$ in the marked source. Then $N_G(Q)$ induction precedes $N_G(D)$ comparison.

For $\beta=\chi_t$, let $B$ be its actual $K_t$-normalizing ordinary inertia in inner-diagonal $F_r$ setting, with $A=GB$ and $G\cap B=K_t$. Let $B^\circ$ be the subgroup of field degree $0$, put $m_1=|B/B^\circ|$, and choose an actual field generator $a$ with $a^{m_1}=v\in B^\circ$. Signed $\beta$ induction identifies global inertia. The $v$ actual return is retained by \cite[Lemma 4.20]{Feitdraft}.

For $b\in B^\circ$, the regular $b$ inner-diagonal action has algebraic lift $K_b$. These lifts form a homomorphism, with $K_k=\operatorname{Int}(k)$ on $K_t$. The $K_b$ homomorphism kills the centralizing kernel. Moreover, $K_b$ commutes with $F$. By \eqref{eq:B-negative-full-centralizer-inclusion}, the lifts $K_b$ lie in the regular Levi $K_tZ$. After inner adjustment, series normalizers centralize $s$ and belong to $K_t^*$. Therefore zero-degree lifts normalize a $K_t$ parabolic radical, without $F$-stability.

Now set $\psi=\operatorname{Int}(u)F_r^{f/m_1}$. Its actual ordered product is $u_{m_1}=uF_r^{f/m_1}(u)\cdots F_r^{(m_1-1)f/m_1}(u)$. Hence the finite-group return $a^{m_1}=v$ gives \refstepcounter{equation}\label{eq:B-negative-Euler-actual-generator}$\psi^{m_1}=K_vF,   \psi K_b=K_{aba^{-1}}\psi.$ Moreover, the representation evaluates central scalar $z_0$ at $v$ when $z_0$ is regular with $\operatorname{Int}(z_0)=1$. The chosen $B$ inertia gives invariance of $\chi$ and $\beta$ and the inclusion $K_tC_A(G)\leq B^\circ$. For $m_1=1$, use the identity-field case. The $\psi$ relations, $\chi,\beta$ invariance and $K_tC_A(G)\leq B^\circ$ give the Euler construction.

Thus on $\mathbf G^{m_1}$ define $\tau(x_0,\ldots,x_{m_1-1})=(x_1,\ldots,x_{m_1-1},K_v(x_0))$ and $\mathfrak F=\tau^{-1}\operatorname{diag}(\psi)$. The relations above give $\tau^{m_1}=\operatorname{diag}(K_v)$ and $\mathfrak F^{m_1}=\operatorname{diag}(F)$. The embedding $x\mapsto(x,\psi x,\ldots,\psi^{m_1-1}x)$ identifies group/Levi fixed points. For $b\in B^\circ$, let $D(b)$ have $j$-th coordinate $K_{a^jba^{-j}}$, and set $D(a)=\tau$. Directly from \eqref{eq:B-negative-Euler-actual-generator}, \refstepcounter{equation}\label{eq:B-negative-Euler-product-return}$\tau D(b)\tau^{-1}=D(aba^{-1}),   \tau^{m_1}=D(v).$ The $K_{a^jba^{-j}}$ coordinates are algebraic, with final coordinate $K_v$. Moreover, the fiber product $A\times_{A/G}B$ acts on the product variety. For $(g,k)\in G\times K_t$, the action uses $g$ on the left and $k^{-1}$ on the right. The $G\times K_t$ simultaneous centralizer diagonal acts trivially.

Compare $U\times\psi U\times\cdots\times\psi^{m_1-1}U$ with $U^{m_1}$, then project onto coordinate $1$. Thus the ordinary variety and signed $\chi\boxtimes\beta^\vee$ component return with multiplicity $1$. Choose a cohomology prime $p_0$ coprime to all involved orders. The $s$ series and isotypic projectors are characteristic $0$. Moreover, no integral $\ell$-projector for $t$ is used.

For joint restorer $h=(b,\sigma)$, use the same marked $s$ colors and an algebraic lift $Z$ of nonnegative field degree. Put $h_j=a^jba^{-j}b^{-1}$ and $Z_j=K_{h_j}Z$. The $Z_j$ identities from \cite[Proposition 4.41]{GMdraft} retain the last return \refstepcounter{equation}\label{eq:B-negative-Euler-mixed-boundary}$Z_j\psi=\psi Z_{j-1} (1\leq j<m_1),$ $ZK_v^{-1}\psi=K_v^{-1}\psi Z_{m_1-1},$ $Z_\bullet\tau=D(bab^{-1}a^{-1})\tau Z_\bullet.$ Thus both radical tuples remain $D(B)$-stable. Coefficient change sends $s$ to a coprime power. Its $s$ full centralizer remains unchanged. Thus $s$ series comparison is equivariant. The raw $h$ Euler trace is integral. The $h$ operator restores its characteristic-$0$ component $\beta^\vee$. Thus the multiplicity-$1$ fiber-product character $\Sigma$ satisfies $\Sigma^h=\Sigma$. The $\Sigma$ models transport $\beta$ factors and scalars to $\chi$, with mixed functions and boundary $v$ in \eqref{eq:B-negative-Euler-mixed-boundary}.
\end{proof}

\begin{lemma}\label{lem:B-negative-color-block-reduction} In case-$2$ negative odd period, use the $K_t$ color Levi and Euler model $\Sigma$ of Lemma~\ref{lem:B-negative-colors-Euler}. It gives global/source $F_{\mathrm{HC}}$ by local identity/Clifford square. Moreover, $F_{\mathrm{HC}}$ is a mixed torsor map for $K_t$, retaining every color, field/determinant return. $\delta_\chi$ is the Dade difference in \eqref{eq:B-negative-block-difference}. For $\delta_\chi$, all primary components vanish, save possible $r=3$ cubic line when $f$ is odd.
\end{lemma}
\begin{proof} Let $C_0=L_e=C_G(Q)$, $M=N_G(Q)$ and $K=N_{K_t}(Q)$. Since $C_0\leq K_t$, the $K$ local induction is the identity. The $M$ signed-color action adjusts marked $s_2t$-series stabilizers into $K$ via $C_0$. Consequently the source character has common $M$ and $K$ inertia and actual $W_t$ quotient. Clifford induction restores all of $M$.

Follow \cite[Propositions 4.40--4.42]{GMdraft}. Next, fix the common multiplicity-$1$ model and factor first. Then use $\eta$ for inertia and normalizer inductions. $C_0=C_G(Q)$ makes the diagonal $Q$ action trivial. Moreover, retain $T$ as primary line with restriction and $\ell$-part field period. Signed norm and $T$ common central returns remain.

 $U_\Omega=\mathrm{GU}_{2w_\Omega}(\mathsf Q)$ has central relation to the marked $D$ source. Thus align both at actual $N_G(D)$ endpoint, retaining factors and mixed functions. $U_\Omega$ identification preserves block-induction direction. Thus $U_\Omega$ has ordinary Harish--Chandra realization. Its $U_\Omega$ semisimple packet centralizer is $\mathrm{GL}_{w_\Omega}(\mathsf Q^2)$, and its ordinary relative group is $\mathfrak S_{w_\Omega}$, with rational Specht module and parameter $\mathsf Q^2$. For $U$ rank-one packet \eqref{eq:B-negative-unitary-principal-packet}, tensor pullback gives $F_r$ cycles and final norm return. Thus $F_{\mathrm{HC}}$ records the ordinary block convention.

Use $\Sigma$ and local identity/Clifford square for $F_{\mathrm{HC}}$ in invariant Hom. The $\kappa$ zero-color factor uses \eqref{eq:B-negative-arbitrary-core-relative-phase}. Moreover, nonzero $w_\Omega$ colors use Section~\ref{sec:unitary-norm}. The $F_{\mathrm{HC}}$ relation for $D$ retains actual determinant kernels. Its $F_{\mathrm{HC}}$ ordinary fibers, unitary $2fe$ periods and field-$\ell$ returns precede block comparison.

Thus retain $F_{\mathrm{HC}}$ on field sublayers. For Hall $\ell'$ ordinary inertia $C$ and its Dade block-label subgroup $C_D$, define \refstepcounter{equation}\label{eq:B-negative-block-difference}$F_{\mathrm{blk},D}(\widehat\chi|_{C_D})  =F_{\mathrm{HC}}(\widehat\chi)|_{C_D}\delta_\chi,   \delta_\chi\in\Irr(C_D).$ The field calculation \eqref{eq:B-odd-period-exact-Dade-image}, with $U=\langle q\rangle$, gives $|C_D|$ odd, $(|C_D|,e)=1$ and $\ell\nmid|C_D|$. Thus only odd-primary $\delta_\chi$ lines occur. The $F_{\mathrm{HC}}$ anchors are as above for $C_D$. Choose roots supported on $2$ and primes of $e$, removing unneeded components together. Moreover, the $\kappa$ Harish--Chandra path uses $\pi$ and transports raw $F_{\mathrm{HC}}$ source differences via rational multiplicity spaces. $\sqrt{-\mathsf Q}$ is rank-one normalization. Changes contribute $\pm1$ with actual sign. For $w_\Omega$ nonzero colors, use $U_\Omega$ pullback, rational Specht transport and common $T$ determinant/primary line. For mixed $h=(b,\sigma)$, Euler trace and isotypic projector transport $F_{\mathrm{HC}}$ comparisons through \eqref{eq:B-negative-Euler-mixed-boundary}.

For the actual $F_{\mathrm{HC}}$ model, make coefficient comparisons. First use $\sigma$ fixing $i$, the $e$-primary roots, $\ell$-colors, $\zeta_r$ and $\sqrt{-q}$ has the same $F_{\mathrm{HC}}$ comparison. Moreover, it may move higher $2$-primary period roots. However, their $\alpha$ and core ratios remain common.

For $r\geq5$ and $r\nmid e$. On cyclic field $r$-subgroups, fourth-power action on $r$-power roots uses $\mathbb F_r$ square dilation. $F_r$ commutes with this dilation, fixing $\sqrt{-q}$ negative normalization. Third, if $r=3$, $f$ is even and $3\nmid e$, inversion of $3$-power roots uses a restoring $\iota\in\mathbb F_9$ with $\iota^2=-1$. The field exponent of a $3$-subgroup is even and fixes $\iota$. Moreover, the action fixes $i\sqrt q=\sqrt{-q}$ and $\beta=i$. The $\kappa$ core comparison agrees throughout.

For $\chi$, the regular-parent calculation uses $D$ block corner. The same $K$ source norm fiber restores the $\chi$ Spin constituent. Thus $\delta_\chi=\delta_\chi^\sigma$ by Center/Brauer naturality. Let $a\mid|C_D|$ be an odd prime. If $a\ne r$, invert its primary roots. The first $\sigma$ comparison gives $\delta_a=\delta_a^{-1}$, hence $\delta_a=1$. If $a=r\geq5$, the fourth-power comparison gives $\delta_r^3=1$, again forcing $\delta_r=1$. For $r=3$ it gives $\delta_3^3=1$. When $f$ is even, inversion also gives $\delta_3^2=1$. Thus only the cubic $r=3$ line with odd $f$ remains.
\end{proof}

\begin{lemma}\label{lem:B-negative-cubic-block-difference} In Lemma~\ref{lem:B-negative-color-block-reduction}, for $r=3$ and odd $f$, the cubic $\delta_\chi$ line is trivial. Thus $\delta_\chi=1$ as in \eqref{eq:B-negative-zero-block-difference}, and $F_{\mathrm{HC}}$ retains original field roots.
\end{lemma}
\begin{proof} Suppose $r=3$ and $f$ is odd. Then $q\equiv3\pmod4$ and $\beta=1$, while a nontrivial cubic subgroup requires $3\nmid e$. Let $\sigma_*$ invert $3$-power roots. All other primary roots, $2$-power included, are fixed. Moreover, $\sigma_*$ changes the $\sqrt{-q}$ sign. The $\sigma_*$ untwisted comparison fails. Thus use $d_*$ as actual diagonal to restore $G$ Spin block, retaining extra line $\theta$.

Moreover, the mixed $M/L=C_{2e}\wr\mathfrak S_w$ Weil and support formulas give genuine $\theta$. The $\theta$ rotation values are $2$-primary with order dividing $2e$. The $\theta$ permutation values have order at most $2$. Since $e$ is odd, $\theta^2=1$. In the $4$-dimensional model, $\theta(k_i)=\vartheta(x^{\mathsf Q-1})^{-1}$ with nonsquare norm. The $\mathcal H_\ell$ reciprocity cancellation is not applied to $\sigma_*$. All $t$ share $\theta$, since $\sigma_*$ fixes primary colors, whose lines kill $2$ central returns. $\theta$ is field-stable. Its full $M$ source block is fixed in monomial $\theta$ matrix corner.

For field $3$-subgroup $C_3$, odd cyclic quadratic twist uniquely extends $\theta$ to $\widehat\theta$. It fixes Dade covering blocks. For $h$ restoring jointly, the signed comparison is \refstepcounter{equation}\label{eq:B-negative-cubic-signed-comparison}$F_{\mathrm{HC}}(\widehat\chi^h)  =F_{\mathrm{HC}}(\widehat\chi)^h\widehat\theta\kappa_h,   \kappa_h\in\Irr(C_3).$ After removing affine $\widehat\theta$, the negative-root sign is $2$-primary. Moreover, noncommon central carries are $2$-primary too. Fixed $e$-roots add no factor. Moreover, rational $F_{\mathrm{HC}}$ Harish--Chandra/Specht models add none. $\Gamma_-$, $\alpha$ ratio and core functions cancel. For $f$ odd, each carry has a unique $2$-primary root. Therefore $\kappa_h$ is $2$-primary-valued. But $\kappa_h$ is a line on $C_3$, hence $\kappa_h=1$.

The $F_{\mathrm{blk},D}$ map has the signed identity on $\widehat\chi$. Moreover, $\sigma_*$ Brauer transport takes the covering block. $\widehat\theta$ restores the source without moving it. $\delta_\chi$ satisfies \eqref{eq:B-negative-block-difference}. Thus signed $\widehat\theta$ twists cancel as in the $d=e$ case. Inversion of $3$-primary values gives $\delta_3^2=1$, and the previous cubic bound gives $\delta_3=1$. Hence \refstepcounter{equation}\label{eq:B-negative-zero-block-difference}$\delta_\chi=1$ for every indicated negative-period $s$ and actual ordinary inertia. The $F_{\mathrm{HC}}$ mixed map retains field roots.
\end{proof}

\begin{proposition}\label{prop:B-case2-negative-source-pair} For $q$ odd and $d=\operatorname{ord}_\ell(q)=2e$ with $e$ odd, the $U=\mathrm{GU}_2(q^e)$ packet and canonical source give case-$2$ mixed block pair $\mathcal P$ at $N_G(D)$. Thus the $\mathcal P$ pair retains faithful $z=-1$ Spin fiber, arbitrary $\kappa$ cores and $w$ weights, every height-zero $\tau$ color and relative label. All $\mathcal P$ ordinary coefficient spaces remain. It includes $e=1$, $\ell=3$, field degrees divisible by $\ell$ and nonabelian defects.
\end{proposition}
\begin{proof} Take $d=\operatorname{ord}_\ell(q)=2e$ with $e$ odd and $q=r^f$ odd, and put $\mathsf Q=q^e$ and $A=v_\ell(\mathsf Q+1)$. Use $U=\mathrm{GU}_2(\mathsf Q)$ and torus character $\theta$ with quadratic derived restriction and induced $\lambda_\theta$. By Lemma~\ref{lem:B-negative-unitary-rankone-packet}, $\lambda_\theta$ yields both half-Weil branches. Moreover, $\tau$ primary determinant lines retain all $\ell$-colors. Moreover, normalized $U$ field/support operators retain $\zeta=-1$, $\varrho=\eta_q(-1)$ and $\beta^2=-\eta_q(-1)$ with actual $2e$ returns.

Write $n=m+2ew$, $a=n/2$ and $c=m/2$, and retain the indicated global label $\rho$, core $\kappa$ and common one-core $\pi$. For $\kappa$, Lemma~\ref{lem:B-negative-core-even-field} gives \eqref{eq:B-negative-arbitrary-core-relative-phase} and an even-$f$ canonical mixed relation, with the original $\alpha^f=\Gamma_-$ and $a_F^f=v^{-1}$ returns.

For odd $f$, use Lemma~\ref{lem:B-negative-odd-field-return} with actual $\mathrm{GSpin}_4$ centralizer and torus return. Its canonical $\kappa$ mixed relation retains $\xi,\gamma_\eta$, core comparison and $\alpha^f=\Gamma_-$ on every actual ordinary inertia subgroup $I$. With Lemma~\ref{lem:B-negative-core-even-field}, both parities of $f$ have the canonical comparison.

Now let $s=s_2t$ be negative-period, with $t$ in the marked torus of $\ell$-power order. Write $w_0$ and $w_\Omega$ for zero/nonzero multiplicities. By Lemma~\ref{lem:B-negative-colors-Euler}, $K_t$ has factors \eqref{eq:B-negative-all-color-unitary-factors}. Moreover, full $s$ centralizer inclusion is \eqref{eq:B-negative-full-centralizer-inclusion}. Moreover, its multiplicity-$1$ global model $\Sigma$ uses $\beta=\chi_t$. Its ordinary inertia is $B$ in $A=GB$ with $G\cap B=K_t$. Moreover, its mixed $\Sigma$ construction retains actual Euler boundary \eqref{eq:B-negative-Euler-mixed-boundary}.

Put $C_0=L_e=C_G(Q)$, $M=N_G(Q)$ and $K=N_{K_t}(Q)$. By Lemma~\ref{lem:B-negative-color-block-reduction}, global $\Sigma$ and local identity/Clifford square give $F_{\mathrm{HC}}$ on color/field fibers. For Hall $\ell'$ inertia $C$ and Dade block-label subgroup $C_D$, the difference line $\delta_\chi\in\Irr(C_D)$ is as in \eqref{eq:B-negative-block-difference}. Only the $r=3$ cubic component can remain, with $f$ odd.

For $r=3$ and $f$ odd, Lemma~\ref{lem:B-negative-cubic-block-difference} removes cubic $\delta_\chi$ by signed comparison. Together with Lemma~\ref{lem:B-negative-color-block-reduction}, $\delta_\chi=1$ for every indicated $s$ by \eqref{eq:B-negative-zero-block-difference}.

Thus by \eqref{eq:B-negative-zero-block-difference}, labels match on $F_{\mathrm{HC}}$, with ordinary labels. The $C_D$-exterior cyclic layers of $C$ use covering-block restriction, and the $\ell$ field direction uses unique covering. Thus $F_{\mathrm{HC}}$ retains ordinary coefficients. Compose $F_{\mathrm{HC}}$ with actual $N_G(D)$ source map, retaining common $\mathcal P$ middle models. Moreover, $\mathcal P$ retains its $z=-1$ Spin branch corner and central kernels.

$\mathcal P$ includes case-$2$ negative period, $e=1$, $\ell=3$, arbitrary $\kappa$ cores and $w$ weights. Height-zero $\tau$ colors and relative labels persist. Moreover, $\mathcal P$ retains nonabelian defects and $\ell$-divisible field orders. The $G$ positive case uses prior construction. Other $s$ isolated sources use separate arguments. Moreover, $s$ nonisolated Jordan cases use separate arguments.
\end{proof}

\section{Blocks with toral sources}\label{sec:B-toral}

\begin{lemma}\label{lem:B-toral-finite-primary-splitting}
In a case-$1$ or case-$3$ toral source, let $q=r^f$ and $\ell\nmid q$ be odd, with $d=\operatorname{ord}_\ell(q)$ and $e=\operatorname{ord}_\ell(q^2)$. For $0<m<n$, the finite Levi $C$ satisfies \eqref{eq:B-toral-finite-point-central-product}. Its projection $p$ is natural under the marked $C$ transports and yields the splitting $C=Q\times K$ in \eqref{eq:B-toral-natural-primary-projection}--\eqref{eq:B-toral-natural-splitting}. The endpoints $m=0$ and $a=0$ follow the proof.
\end{lemma}
\begin{proof}
For $q=r^f$ and $\ell\nmid q$ odd, use these isolated sources. Put $d=\operatorname{ord}_\ell(q)$, $e=\operatorname{ord}_\ell(q^2)$ and $n=m+ea$. Case $1$ allows these periods, whereas case $3$ has even $e$, equivalently $4\mid d$. Let $\varepsilon=1$ for odd $d$ and $\varepsilon=-1$ for even $d$. Then weight gives active rank $n'=ea=n-m$. Use the torus construction for $n'$ and the application to $n'$ of \cite[Section 5.D]{CabanesSpathDescentBE} specified in \cite[Remark 9.11]{BroughRuhstorferEquivariantAM}.

For the roots $\alpha_1=e_1$ and $\alpha_i=e_i-e_{i-1}$, take active coordinates $1,\ldots,n'$. Put $v_0=n_{\alpha_1}(1)\cdots n_{\alpha_{n'}}(1)$ and $v=v_0^{2n'/d}$. The signed permutation of $v$ has $a$ cycles of length $e$, positive for odd $d$ and negative for even $d$. Thus each active torus factor has $q^e-\varepsilon$, with primary exponent $A=v_\ell(q^e-\varepsilon)$. The residual derived algebraic group $\mathbf G_2$ has type $B_m$, and the actual Levi for $0<m<n$ is $\mathbf L=\mathbf T_1\mathbf G_2$ with $\mathbf T_1\cap\mathbf G_2=\langle z\rangle\cong\mu_2$. Here $z$ is the global Spin center. For $m=0$, use the torus alone, while $a=0$ uses the original defect-$0$ identity system.

For $F_v=\operatorname{Int}(v)F_q$, let $C=\mathbf L^{F_v}$, $T=\mathbf T_1^{F_v}$, $H=\mathbf G_2^{F_v}$ and $C_0=TH$. Lang's theorem for $C$ gives the finite-point sequence \refstepcounter{equation}\label{eq:B-toral-finite-point-central-product}$1\longrightarrow\langle z\rangle\longrightarrow T\times H\longrightarrow C\longrightarrow H^1(F_v,\mu_2)\longrightarrow1$. The last group has order $2$, so $\bigl(\lvert C\rvert/\lvert C_0\rvert\bigr)=2$ here, and the extra $C_0$-coset acts diagonally on $H$. A model $\alpha\otimes\kappa$ descends to $C_0$ exactly when $\alpha(z)\kappa(z)/\kappa(1)=1$. Then $\alpha\otimes\kappa$ is extended or induced through $C/C_0$, retaining the representative's square. The case-$1$ rational class has global center $+1$, and case $3$ has $-1$, as in \cite[Lemma 6.12]{Feitdraft}. Thus $z$ retains its source value, and residual $\kappa$ retains the value of $z$. For $m=0$, the torus character carries it.

Put $Q=T_\ell=(C_{\ell^A})^a$. Since $Q\cap H=1$, the projection $p_0(th)=t_\ell$ is well defined on $C_0$ through its common two-center, and $p_0$ is invariant under $C$. Its unique extension to $C$ is \refstepcounter{equation}\label{eq:B-toral-natural-primary-projection}$p(c)=p_0(c^2)^{1/2}$. The odd group $Q$ admits inverse squaring. Since $p_0$ kills commutators in the derived factor, $p$ is multiplicative and restricts to $p_0$ on $C_0$. Two extensions differ by a $C/C_0$ map to $Q$, and therefore agree. Thus, with $K=\ker p$, we obtain \refstepcounter{equation}\label{eq:B-toral-natural-splitting}$C=Q\times K$. The splitting retains \eqref{eq:B-toral-finite-point-central-product} for $C$. For the marked actions, uniqueness makes $p$ natural under normalizer transports of $C$, and under regular diagonal transports of $C$ and field transports. Consequently $K$ is normal in the source.
\end{proof}

\begin{lemma}\label{lem:B-toral-source-splitting}
For $q=r^f$ and $\ell\nmid q$ odd, use isolated toral cases $1$ or $3$, with $d=\operatorname{ord}_\ell(q)$ and $e=\operatorname{ord}_\ell(q^2)$. For $0<m<n$, the finite Levi $C$ and projection $p$ satisfy \eqref{eq:B-toral-finite-point-central-product}--\eqref{eq:B-toral-natural-splitting}. The canonical block $b_C$ satisfies \eqref{eq:B-toral-all-color-matrix-source}. The core model for $C$ retains the actual return $F_r^f=\operatorname{Int}(v^{-1})$. Thus the endpoints $m=0$ and $a=0$ follow the proof.
\end{lemma}
\begin{proof}
Use $C=Q\times K$ from Lemma~\ref{lem:B-toral-finite-primary-splitting} with the actual Frobenius $F_v=\operatorname{Int}(v)F_q$, its torus $T$, residual factor $H$ and primary projection $p$. Thus the endpoints $m=0$ and $a=0$ follow from that lemma. The canonical $\ell'$-series character $\lambda$ kills $Q$. The residual core of $\lambda$ has defect $0$, while corrections from $\langle z\rangle$ and the coset have $\ell$-prime order. So $\lambda(1)_\ell=|K|_\ell$, and its restriction $\kappa_K$ to $K$ has defect $0$. Hence the defect-$0$ block of $K$ gives over $\mathcal O$ a full matrix order, with $\mathcal O$ the chosen splitting order. Thus $b_C$ satisfies
\refstepcounter{equation}\label{eq:B-toral-all-color-matrix-source}$\mathcal OCb_C\cong\operatorname{Mat}_{\lambda(1)}(\mathcal O)\otimes\mathcal OQ$ and $\Irr(b_C)=\{\lambda(\tau\circ p)\mid \tau\in\Irr(Q)\}$.
Each color $\tau$ uses the same genuine line on $p$, naturally transported under actual actions. Thus $b_C$ retains all $\tau\in\Irr(Q)$ together.

For the core model, the $F_v$-action on the residual factor is $\operatorname{Int}(u)F_q$ and choose $g$ with $u=g^{-1}F_q(g)$. In the split residual frame, use $\phi=\operatorname{Int}(t_r)F_r$, where $t_r=gF_r(g)^{-1}$. Then its powers use the identity $t_rF_r(t_r)\cdots F_r^{j-1}(t_r)=gF_r^j(g)^{-1}$. Thus at $j=f$, the right side is $gu^{-1}g^{-1}$, the actual core return. With the $F_r$ active torus return, this gives $F_r^f=\operatorname{Int}(v^{-1})$ in the ambient group. The $F_r$ frame transports the common center $\langle z\rangle$, residual matrices and Galois function. For $C$, cited formulas of \cite{CabanesSpathDescentBE} retain hypotheses.
\end{proof}

\begin{lemma}\label{lem:B-toral-relative-inertia}
For $X=N_G(Q)$ in the cases-$1$ and $3$ toral source of Lemma~\ref{lem:B-toral-source-splitting}, set $T_\kappa=X_{\kappa_K}=X_\lambda$. The relative inertia $W_\lambda=T_\kappa/C$ has the common-cover subgroup $W_0$ of \eqref{eq:B-toral-full-wreath-inertia}. For the actual action on $Q$, the affine relative pair for $W_\lambda$ retains its mixed block relation, index-$2$ carries and ordinary coefficient spaces.
\end{lemma}
\begin{proof}
Let $X=N_G(Q)$ and $T_\kappa=X_{\kappa_K}=X_\lambda$. The stabilizers agree because $\lambda$ is the unique extension of $\kappa_K$ to $C$ trivial on $Q$. Its relative group is $W_\lambda=T_\kappa/C$. The construction does not require $\lambda$ or $\kappa_K$ to be invariant under all of $X$, and $\bigl(\lvert X\rvert/\lvert T_\kappa\rvert\bigr)$ may have an $\ell$-part. Thus use the toral cover $\widehat T=\{t\in\mathbf T_1\mid F_v(t)t^{-1}\in\langle z\rangle\}$, where $\widehat T/T\cong C_2$. Extend the canonical torus character $\alpha$ to $\widehat\alpha$. The two extensions of $\alpha$ differ by the nontrivial quotient line $\mu$. On active packets, let $G_{\mathrm{rot}}$ be the signed cyclic rotations, with $|G_{\mathrm{rot}}|\mid2e$, and the full image of $G_{\mathrm{rot}}$ acts faithfully on a primary $Q$ coordinate. Choose $\zeta$ as representatives, with $I_\zeta$ as their position sets, and $\widehat\alpha$ has stabilizer
\refstepcounter{equation}\label{eq:B-toral-full-wreath-inertia}$W_0=\prod_\zeta(G_{\mathrm{rot},\zeta}\wr\mathfrak S_{I_\zeta})$ with $|G_{\mathrm{rot},\zeta}|\mid2e$, $W_0\unlhd W_\lambda$ and $(\lvert W_\lambda\rvert/\lvert W_0\rvert)\leq2$.
Moreover, each cyclic order $|G_{\mathrm{rot},\zeta}|$ divides $\ell-1$. Thus this common-cover decomposition of $W_0$ follows \cite[Remark 5.10 and Propositions 5.19--5.21]{CabanesSpathDescentBE} in the weight application to $W_0$ of \cite{BroughRuhstorferEquivariantAM}. A normalizer element fixing $\alpha$ either fixes $\widehat\alpha$ or exchanges it with $\widehat\alpha\mu$. If the extra coset occurs, choose $w$ from it. This $w$ exchanges permitted core constituents, and $w$ permutes equal factor pairs, and $w$ rotates fixed packets uniformly. Thus $\widehat\alpha$ and $\widehat\alpha\mu$ have a joint stabilizer that preserves $W_0$. For $q\equiv3\pmod4$, a core compensation $h$ lies only in the common cover $\widehat H$, with $F(h)h^{-1}\in\langle z\rangle$. Retain $h$ there. Under the inner normalizer action, $W_0$ has the same stabilizer description, and $C$ retains the coset.

For \eqref{eq:B-toral-full-wreath-inertia}, let $W_0=\prod_i(C_{m_i}\wr\mathfrak S_{a_i})$ be normal in $W$ with index at most $2$, where $m_i\mid\ell-1$ and the actual action on $Q$ is faithful. Put $S_0=Q\rtimes W_0$ and $S=Q\rtimes W$, and take $P\in\operatorname{Syl}_\ell(W_0)$, $D=Q\rtimes P$, $J_0=N_{S_0}(D)$ and $J=N_S(D)$. Since $\ell$ is odd, $P$ is also Sylow in $W$ and $D$ is Sylow in both $S_0$ and $S$. Thus Frattini gives $S=S_0J$ and $J\cap S_0=J_0$.

The affine pair for $W_0$ retains uniform cyclic twists of $W_0$. Sign self-twists of $W_0$ occur with genuine permutations of $W_0$ and uniform-rotation field returns. On $W_0$, linear-twist values have order dividing $\operatorname{lcm}(m_i,2)$ and are fixed by $\mathcal H_\ell$. The outer coset of $W_0$ may require a higher $2$-root. Use common central auxiliary group $\mathcal A$. Thus retain the actual square in $\mathcal A$ and its coefficient action for $W/W_0$. Thus affine lines of $\mathcal A$ carry that action. Apply \cite[Theorem 2.19 and Corollary 2.20]{ChenHTriples} upwards from $S_0$ to $S$ in the defect-normalizing ambient for $S$. Use the same inertia label for $S$, along with full constituent orbits for $S$ and common self-twist operators. Thus $S$ gives $\Irr_{\ell'}(S)\to\Irr_{\ell'}(J)$ with mixed block relation. For $S$, index-$2$ extension or induction retains $n^2$ for a coset representative $n$ and any common root for $S$.

For affine trace tests, let $\delta$ be a linear character of $W$ of $\ell'$-order. If it is trivial on $N_W(P)$, then $P\leq\ker\delta$. This $P$ is Sylow in $\ker\delta$, so Frattini gives $W=(\ker\delta)N_W(P)$ and hence $\delta=1$. Every line of $W$ has $\ell'$-order, since its restriction to $W_0$ does and $W/W_0$ has order at most $2$. Thus a nontrivial affine twist of $W$ remains nontrivial on $N_W(P)$ and has trace $0$ on both sides. For $1_W$, the scalars agree, and $W$ satisfies the Sylow-number congruence.
\end{proof}

\begin{lemma}\label{lem:B-toral-source-inertia-corner}
For $T_\kappa=X_{\kappa_K}$ and $D=Q\rtimes P$, use Lemmas~\ref{lem:B-toral-source-splitting} and~\ref{lem:B-toral-relative-inertia}. Thus the genuine $T_\kappa$ model has carries and corner \eqref{eq:B-toral-source-actual-matrix-carry}--\eqref{eq:B-toral-whole-source-corner}. The $T_\kappa$ pair gives mixed block relation from $T_\kappa$ to $KN_{T_\kappa}(D)$ with actual field returns. The $D$ intermediate-block coefficients persist.
\end{lemma}
\begin{proof}
By \cite{CabanesSpathDescentBE}, extend $\lambda$ to $T_\kappa$, as in \cite[Remark 9.11]{BroughRuhstorferEquivariantAM}. Use fixed matrices $R$. For actual representatives $n_w$ and matrices $U_w$, one has \refstepcounter{equation}\label{eq:B-toral-source-actual-matrix-carry}$R(cn_w)=\rho_C(c)U_w$ and $U_wU_{w'}=\rho_C(n_wn_{w'}n_{ww'}^{-1})U_{ww'}$. Evaluate torus and core values on $T_\kappa$ words. If an extra coset arises, $n_w^2$ is used. Evaluate the $F_r$ return. Rational Lang torus corrections on $T_\kappa$ and Tits carries can be taken $2$-primary, so they lie in $K$. The resulting quotient is $T_\kappa/K\cong Q\rtimes W_\lambda=S$. The scalars in \eqref{eq:B-toral-source-actual-matrix-carry} remain in $R$. Thus this genuine representation extends $\kappa_K$ and kills $Q$. The stable lattice of $R$ and the defect-$0$ full matrix order give the corner \refstepcounter{equation}\label{eq:B-toral-whole-source-corner}$\mathcal OT_\kappa c_T\cong\operatorname{Mat}_{\kappa_K(1)}(\mathcal O)\otimes\mathcal OS$ and $h(R\otimes\xi)=v_\ell(\xi(1))$. Thus the actual toral model supplies $D=Q\rtimes P$, with $K\cap D=1$ and Sylow image in $S$. The defect-$0$ covering bound and character $R\otimes1$ identify the defect size for $D$. All colors of $Q$ occur before selecting $\ell'$ relative degree.

For $h$ in the joint stabilizer of $\kappa_K$, compare on the same $R$ and field frame. For $h$, the normalized difference is trivial on $C=Q\times K$ and inflates from line $\delta_h$ of $W_\lambda$. On $W_0$, the cyclic and sign values of $\delta_h$ are fixed. For the possible extra $W_0$ coset, retain higher-root action on $\delta_h$. Transport the quotient label by $\xi\mapsto\xi^h\otimes\delta_h^{-1}$. Normal full-wreath ascent handles the $W_0$ system. Thus the field word remains $a_F^f=v^{-1}$ in both $R$ and the uniform-rotation quotient for $a_F$, including the core Lang return.

Put $H_T=N_{T_\kappa}(D)$ and $U_T=KH_T$. Thus the image of $H_T$ in $T_\kappa/K$ is the actual relative normalizer $J_S$. Indeed a lift normalizing the $D$ image takes $D$ to another defect of the unique $KD$ block covering the canonical defect-zero $K$-block. Thus a $K$-conjugation restores $D$. Hence $U_T/K\cong J_S$. Use $R$ on $T_\kappa$ and its restriction to $U_T$, each tensored with the affine $S$ pair. Mixed comparisons for $S$ multiply identically, as do factors for $S$. For an ordinary $\ell'$-trace test centralizing $D$, a nontrivial affine line has trace $0$ on both sides. For the line $1_S$, use the relative congruence for $S$. The remaining common multiplier is $|K|_{\ell'}\frac{\operatorname{Tr}R(x)}{\kappa_K(1)_{\ell'}}$, integral in the common finite-image $R$ model. Thus its denominator is an $\ell$-unit. Write $\mathcal P$ for the common source pair. For $T_\kappa$, the trace criterion gives $\mathcal P$ its ordinary intermediate-block coefficients at $KN_{T_\kappa}(D)$.
\end{proof}

\begin{lemma}\label{lem:B-toral-whole-source-endpoint}
In actual toral sources for cases $1$ and $3$, use $C=Q\times K$ and inertia $W_\lambda$ from Lemmas~\ref{lem:B-toral-source-splitting} and~\ref{lem:B-toral-relative-inertia}. The source matrix $R$ satisfies \eqref{eq:B-toral-source-actual-matrix-carry}, while $T_\kappa$ has corner \eqref{eq:B-toral-whole-source-corner}. Thus affine steps for $Y=KN_X(D)$ and DGN give mixed block relation $X=N_G(Q)\to N_G(D)$, retaining colors of $Q$, cores and relative labels for $D$, with ordinary coefficients and $D$ field returns.
\end{lemma}
\begin{proof}
Use $C=Q\times K$ and actual inertia $T_\kappa=X_{\kappa_K}$, defect $D=Q\rtimes P$ and genuine matrix $R$ from Lemmas~\ref{lem:B-toral-source-splitting}--\ref{lem:B-toral-source-inertia-corner}. In particular $T_\kappa$ has a mixed block relation to $KN_{T_\kappa}(D)$ on the model. For $D$, apply \cite[Theorem 3.3]{ChenHTriples} to all $D$-adapted $K$-constituents and inertia pairs for $X$, across mixed orbits. Thus obtain $X\longrightarrow Y=KN_X(D)$. The actual Clifford indices may have $\ell$-parts retained in block data of $X$ and height data for $X$. Ordinary and coefficient transports preserve the $X$ source family. Thus for $X$, use $K$-orbits for this construction.

Put $V=KD$, $K'=C_K(D)$ and $E=KN_A(D)$. Then $V\unlhd E$ and $K\cap D=1$. An element of $K$ normalizing $D$ centralizes it, since commutators lie in $K\cap D$. Thus $N_V(D)=K'\times D$. The defect-$0$ central-defect DGN theorem gives the $D$ mixed/block family. The quotient $Y/V$ need not have $\ell'$-order. For a $D$-adapted $\kappa_K$, take its actual $Y$-inertia $U_\kappa=KN_{X_{\kappa_K}}(D)$. Its quotient is \refstepcounter{equation}\label{eq:B-toral-adapted-height-quotient}$U_\kappa/V\cong N_{Q\rtimes W_\lambda}(Q\rtimes P)/(Q\rtimes P)$. This is an $\ell'$-group, because $Q\rtimes P$ is Sylow in $Q\rtimes W_\lambda$. A height-zero character of $Y$ has an adapted height-$0$ Clifford correspondent in $U_\kappa$, with defect $D$. Restriction across the $\ell'$-quotient then gives the height-zero $V$-constituents for DGN.

Apply \cite[Theorem 2.19 and Corollary 2.20]{ChenHTriples} to all $D$ fibers and quotient coefficient spaces. Use $D$-adapted $K$-orbits for synchronous induction. Thus $N_X(D)$ is the local intersection, with $D$ as common defect. Then $Y\to N_X(D)$ is the same-pair relation, with $Y/V$ not required to be an $\ell'$-group. Then align the middle $Y$ models by a common cochain $c$ with root-of-unity values. Use $c$ for factor, mixed-function modules and $c$ for inverse-factor modules. This $c$ need not be Galois fixed. Since $Q$ is characteristic in the actual $D$, the endpoint is $N_X(D)=N_G(D)$. The two $Y$ steps assemble the source relation for $D$, with colors of $Q$, relative labels, cores and weights, including $\ell=3$. Moreover the Spin central sign of $R$ is retained in DGN, while common $\ell'$-central kernels use the same $D$ Brauer corner. For case $1$, Section~\ref{sec:B-case1} treats the global comparison. For $3$, Lemmas~\ref{lem:B-toral-case3-preferred-phase} and~\ref{lem:B-toral-case3-all-colors} give $Q$ colors and global/source phases for $D$, and Lemma~\ref{lem:B-toral-case3-block-labels} gives ordinary labels.
\end{proof}

\begin{lemma}\label{lem:B-toral-case3-preferred-phase} Let $q=r^f$ be odd, $\operatorname{ord}_\ell(q)=4j$, $e=2j$, and let $a$ be global rank, $c$ core rank and $w$ weight in case $3$. Thus \begin{itemize} \item[(i)] The preferred inertia $I_\theta$ satisfies \eqref{eq:B-case3-preferred-inertia}, and $a-c=jw$. \item[(ii)] For the stated component-fixing $\sigma$, the global/core exchange ratio is $\eta_q(c_\sigma)^{jw}$ and the field ratio is $\epsilon_\sigma^{jw}$. \item[(iii)] Its $I_\theta$ central and relative returns and $\alpha_A$ field return satisfy \eqref{eq:B-case3-preferred-active-return}, with $2$-primary root comparisons. \end{itemize} \end{lemma} \begin{proof} (1) Since $q=r^f$ is odd, put $d=\operatorname{ord}_\ell(q)=4j$ and $e=2j$. In case $3$, the rational centralizer is symplectic over $q^2$. Write $a$ for the global-symbol rank and $c$ for the rank of the $j$-cocore. If $w$ is the corresponding weight, then $a-c=jw$ and the primal rank is $n=2a=2c+ew$. This comparison allows arbitrary $c$. It does not require $c<j$ or $2c<e$. The rational class has central value $-1$ by \cite[Lemma 6.12(i)(b)]{Feitdraft}. Both models retain $-1$. Without residual factor, the torus carries $z$'s value.

For case $3$, the preferred inertia of \cite[Lemma 4.24]{GMdraft} is \refstepcounter{equation}\label{eq:B-case3-preferred-inertia}$W_0=C_e\wr\mathfrak S_w,\,  I_\theta=\langle W_0,c_0\rangle,\,  [c_0,W_0]=1,\, c_0^2=d_0,$ where $d_0$ is the uniform diagonal $C_e$ generator. Thus $W_0$ is normal in $I_\theta$ with index two. The ambient $C_{2e}\wr\mathfrak S_w$ is not substituted for $I_\theta$. For $w>0$, the $I_\theta$ orbit of torus character $\alpha$ and Clifford induction are retained, including $2^{w-1}$ in its degree. For $I_\theta$, the preferred ordinary extension follows for $w>0$ by the source relation. When $w=0$, the residual model remains for $c$, and no active comparison occurs for $w$.

(ii) Moreover, for arbitrary $c$, one ordinary Harish--Chandra multiplicity space $M$ is used for global symbol rank $a$ and core rank $c$. Their phase exponents differ by $a-c=jw$, since common labels cancel. Thus $\sigma$ fixing components has exchange ratio $\eta_q(c_\sigma)^{jw}$ and the field ratio is $\epsilon_\sigma^{jw}$.

(iii) The active model retains \refstepcounter{equation}\label{eq:B-case3-preferred-active-return}$k_l^{2e}=z^{e/2},\allowbreak{}\,\widehat\theta(k_l^2)=i^{e+1},\allowbreak{}\,  \kappa_A=\zeta_8^{w(w+e)},\allowbreak{}   \nu_\eta^2=\eta(d_0)/\eta(1),\allowbreak{}\,  \gamma_A=\kappa_A\nu_\eta,\allowbreak{}\,\alpha_A^f=\gamma_A^{-1}.$ The relative model and selected $\nu_\eta$ lie over $\mathbb Q(\zeta_{2e})$, fixed by $\mathcal H_\ell$. The factor $\kappa_A$ and field root remain. If $t_2=v_2(e)$ and $s_2=v_2(f)$, the two-part order of $\alpha_A$ divides $2^{s_2+t_2+1}$ for $t_2\geq2$, and $2^{s_2+2}$ for $t_2=1$ with even $w$. For $t_2=1$ and odd $w$ it can be $2^{s_2+3}$. Its comparison is exactly the retained $\epsilon_\sigma^{jw}$. Thus $\epsilon_\sigma^{jw}$ matches global/core ratio, including the $\zeta_8$ contribution. \end{proof}

\begin{lemma}\label{lem:B-toral-case3-canonical-mixed} In case $3$, let $q=r^f$ be odd, $\operatorname{ord}_\ell(q)=4j$ and $e=2j$. For arbitrary core and weight, inertia $I_\theta$ and returns $\alpha_A$ satisfy \eqref{eq:B-case3-preferred-inertia}--\eqref{eq:B-case3-preferred-active-return}. For either parity of $f$, they give canonical mixed relation retaining $-1$ on $z$, fixed core operator and field $F_r$ and diagonal returns. \end{lemma} \begin{proof} Since $q=r^f$ is odd, put $d=\operatorname{ord}_\ell(q)=4j$ and $e=2j$. In case $3$, the centralizer is symplectic over $q^2$ by Lemma~\ref{lem:B-toral-case3-preferred-phase}. Its symbol has rank $a$, its $j$-cocore has rank $c$, and weight $w$ gives $a-c=jw$ and $n=2a=2c+ew$. The rank $c$ is arbitrary, without imposing $c<j$ or $2c<e$. The rational class has central value $-1$ by \cite[Lemma 6.12(i)(b)]{Feitdraft}. Both models retain $-1$. Without residual factor, the torus carries $z$'s value. Then use active data $\kappa_A,\nu_\eta,\gamma_A,\alpha_A$ from Lemma~\ref{lem:B-toral-case3-preferred-phase}, with $I_\theta$ ratios and returns \eqref{eq:B-case3-preferred-inertia}--\eqref{eq:B-case3-preferred-active-return} for $I_\theta$.

Form models over actual common center $\langle z\rangle$. The central values at $(z,z)$ multiply to $1$, so the tensor product descends modulo $(z,z)$ before induction through $T_\kappa$. In these matrices, retain $c_0^2=d_0$ and Tits returns of \eqref{eq:B-case3-preferred-active-return}. The residual $R_0$ operator is Lang-frame fixed, so $R_0$ field powers telescope. Tensor $R_0$ with the active operator $R_A$. Then induction gives an operator with $f$th power $\rho(v^{-1})$. The global $f$-operator is the ordinary multiplicity-$1$ component. For fixed core extension, retain $R_0$ with comparison and actual return for $I_\theta$ in both tensor products. Its $I_\theta$ phases match component-fixing $\sigma$ mixed functions.

Moreover the diagonal automorphism $\delta$ exchanges faithful $G$ branches and preferred $X$ branches. Their quotient labels agree under $\delta$. One bit encodes the exchange. For $d$ a marked diagonal of nonsquare norm $b$, let $\phi=F_r^u$, $F_1=f/u$, $c=b^{(r^u-1)/2}$ and $h_0=cd\phi(d)^{-1}$. The norm of $h_0$ is $1$, and its ordered return is $zdv^{-1}d^{-1}v$. Normalize both field operators using $\alpha_{\mathrm{diag}}$, where $\alpha_{\mathrm{diag}}^{F_1}=-1$, as in \cite[Lemma 4.11]{GMdraft}.

By the identity $v_2(\operatorname{ord}_\ell(r))=v_2(f)+v_2(2e)$ the right side is at least $v_2(f)+2$. Hence the scalar $\alpha_{\mathrm{diag}}$ can be chosen $2$-primary of order at most $2f_2$, dividing $\ell-1$. It is fixed by $\mathcal H_\ell$. Transport $\alpha_{\mathrm{diag}}$ once with original operators. Field quotient $C_f$ remains full, with joint stabilizer restoring $\delta$ branches by diagonal--coefficient elements. No $\delta$-branch block separation is assumed.

For $f$ even, proceed as follows. Then $q$ is square, so for even $f$, global, core and active branches are $\mathcal H_\ell$-fixed. Thus the joint $\mathcal H_\ell$ stabilizer is covered, retaining $\alpha_A$'s higher-two-root ratio \eqref{eq:B-case3-preferred-active-return}, without $\mathcal H_\ell$-fixedness of $\alpha_A$. Twisting both extensions by $\Irr(C_f)$ matches torsors and factors. The common $C_f$ central scalars and mixed functions agree.

$f$ is now odd. Accordingly let $\Sigma$ be the coefficient/restorer stabilizer and $\Sigma_0$ fix active and core branches. Thus $\bigl(\lvert \Sigma\rvert/\lvert \Sigma_0\rvert\bigr)\leq2$ by the common bit, and $\Sigma_0$ field models already match. If $\Sigma\ne\Sigma_0$, write $\tau$ for the torsor action, giving cocycle $m\in M=\Irr(C_f)^{\Sigma_0}$ with $m\tau(m)=1$. Since $M$ has odd order, it has unique $\nu$ with $\nu^2=m$, uniqueness also gives $\tau(\nu)=\nu^{-1}$.

Twist the global extension once by $\nu$. Its coset discrepancy is multiplied by $\nu^{-1}\tau(\nu)=m^{-1}$, while the comparison on $\Sigma_0$ is unchanged. Moreover, $\nu^f=1$, so its actual return stays $\rho(v^{-1})$. Apply \cite[Section 4]{GMdraft} to $C_f$. Moreover the source values $\alpha_A$ and $\gamma_A$ and core operator remain fixed. Nevertheless $\Gamma$ need not fix $\nu$, where $\Gamma$ is the full coefficient group. Choose $\nu$ once. Both extension torsors share $C_f$ quotient twists. If $\Sigma=\Sigma_0$ or $w=0$, take $\nu=1$.

For $c,w$, the canonical mixed relation retains $\alpha_A$ and central value $-1$. The $t=1$ relation is zero color below. For $t$, block-label comparison uses the $C_f$ extension torsors. \end{proof}

\begin{lemma}\label{lem:B-toral-case3-all-colors} In case $3$, use Lemma~\ref{lem:B-toral-case3-canonical-mixed} and let $t$ be an $\ell$-element in the source center $Z_{\mathrm{src}}$. The actual color Levi $K_t$ has unitary factors as in \eqref{eq:B-case3-nonzero-unitary-dimension}. For $K_t$, Euler and Clifford constructions use $K_t$, with local identity for $Q$, giving the mixed $t$ relation with original core and $t$ relative labels, along with $\kappa_A$ and full field return. \end{lemma} \begin{proof} Let $n=h+ew$ and let $t$ be an $\ell$-element in source center $Z_{\mathrm{src}}$. Each nonzero primary $q$-orbit $\Omega$ has length $2e$, with inversion at $q^e$. For zero-color multiplicity $w_0$, the primal centralizer Levi $K_t$ has residual type $B_{h+ew_0}(q)$. For each nonzero $\Omega$ of multiplicity $w_\Omega$, its corresponding factor is $\mathrm{GU}_{w_\Omega}(q^e)$. \phantomsection\label{eq:B-case3-nonzero-unitary-dimension} Indeed, a case-$3$ packet has primal rank $e$, while the dual $q$-orbit has length $2e$. Thus its unitary dimension is $w_\Omega$, not the $2w_\Omega$ occurring in case $2$. The Levi $K_t$ uses normal derived groups and $N_{\mathrm{Norm}}$, its signed determinant/core Norm kernel. $2fe$ is the unitary field period. Moreover $F_r$ has ambient field section $a_F$ with $a_F^f=v^{-1}$.

For even $e$, involution-label signs are fixed by $F^e$. Their multiplicities are $u_\Omega$ and $v_\Omega$, where $u_\Omega+v_\Omega=w_\Omega$, either multiplicity may vanish. Accordingly, at $\ell\mid q^e+1$ apply Section~\ref{sec:unitary-general} for $u_\Omega,v_\Omega$, using semisimple period-one models on $K_t$, including determinant and field data for $K_t$ and factor cycles for $K_t$, allowing $0$ multiplicities. Torus factors use identities. For $B$, use the canonical comparison at $w_0$, with the original core for $K_t$. This does not assume the full $B$-type block conclusion. Primary $t$ lines have regular models restricting to $N_{\mathrm{Norm}}$. Moreover the field quotient's $\ell$-part retains its projective period.

Write $s=s_2t$, with $s_2$ and $t$ of coprime orders, so remaindering gives $a$ with $t=s^a$. Consequently the full centralizers satisfy $C_{G^*}(s)\leq C_{G^*}(t)=K_t^*$. The odd-order lift of $t$ excludes a negative-lift component, so $K_t$ is the actual Levi, with multiplicity-$1$ ordinary signed induction. For inertia generator $a$ with $a^{m_1}=v$, the algebraic lift $\psi$ satisfies $\psi^{m_1}=K_vF$ and $\psi K_b=K_{aba^{-1}}\psi$, as in \eqref{eq:B-negative-Euler-actual-generator}. The field-degree-$0$ lifts lie in the regular $K_t$ Levi and preserve its parabolic radical $\mathbf U$. Thus \cite[Lemma 4.20]{Feitdraft} applies with actual carry $v$.

Use the cyclic product and final $K_v$ boundary of \eqref{eq:B-negative-Euler-product-return}--\eqref{eq:B-negative-Euler-mixed-boundary}, where $\tau^{m_1}=D(v)$. This uses actual inertia lifts of $K_t$ and full centralizer inclusion, without requiring $e$ to be odd. For $K_t$ factors in \eqref{eq:B-case3-nonzero-unitary-dimension}, the same characteristic-$0$ Euler and isotypic Hom construction on $K_t$ transports factors and central scalars on $K_t$, with mixed functions for $t$ using ordinary characteristic-$0$ projectors before selecting quotient labels for $t$. No integral projector for $t$ is used.

The marked source $C_G(Q)$ lies in $K_t$, so local Jordan comparison at $Q$ is identity. The $Q$ series inertia embeds in $N_{K_t}(Q)$. Then form the actual residual canonical $B$ Norm tensor product with period-$1$ unitary models on $K_t$. Use the same relative label $\eta$ and Clifford induction to the whole $N_G(Q)$, retaining toral cover exchanges for $Q$ and actual coset squares of $N_G(Q)$ inertia. Thus the endpoint $N_G(D)$ identifies associated $D$ models for the central relation. No $D$ block induction identity is reversed. For $\eta$, the height-zero conditions are $\bigl(\lvert W_\lambda\rvert/\lvert W_t\rvert\bigr)_\ell=1$ and $\eta(1)_\ell=1$, so a conjugate of $P$ lies in $W_t$. Ordinary induction for $G$ and Jordan degree ratios preserve $\ell$-height. Thus the source relation reaches $N_G(D)$ without assuming $N_G(D)\leq K_t$.

Thus this assembles the all-$t$ case-$3$ mixed central relation with the original $\kappa_A$ and full $F_r$ return. For $t$, Lemma~\ref{lem:B-toral-case3-block-labels} fixes $Q$ block labels on the same $N_G(Q)$ source model. \end{proof}

\begin{lemma}\label{lem:B-toral-case3-field-image} In case $3$, take canonical inertia $I_\theta$ from Lemma~\ref{lem:B-toral-case3-canonical-mixed}. For Hall $\ell'$ cyclic field inertia $C_{\mathrm{fld}}$, common source/global Dade image is $C_*$ of \eqref{eq:B-case3-exact-field-test}. Its order $|C_*|$ is odd and coprime to $e\ell$ by \eqref{eq:B-case3-odd-coprime-label-layer}. The $C_*$ criterion covers entire source block, including $Q$ colors. \end{lemma} \begin{proof} In the canonical $\kappa$ inertia, the integral source corner is $\operatorname{Mat}_{\kappa(1)}(\mathcal OS)$, where $S=Q\rtimes I_\theta$ and $I_\theta$ is given by \eqref{eq:B-case3-preferred-inertia}. The uniform $c_0$ acts on $Q$ through the unit group $U=\langle q\rangle\leq(\mathbb Z/\ell^A\mathbb Z)^\times,  \, |U|=2e,  \, A=v_\ell(q^e+1).$ $I_\theta$ contains uniform rotation. However $I_\theta$ excludes some independent ambient rotations. For $\ell'$ Hall cyclic field inertia $C_{\mathrm{fld}}$, the source/global Dade image is \refstepcounter{equation}\label{eq:B-case3-exact-field-test}$C_* =\{x\in C_{\mathrm{fld}}\mid                 r^{u(x)}\pmod{\ell^A}\in U\}.$ Here $u(x)$ is a field exponent for $x$. The $u(x)$ condition is field-quotient invariant. Replacing $u(x)$ by $u(x)+f$ multiplies $r^{u(x)}$ by $q\in U$. Equivalently, $C_*$ is the induced-map kernel modulo $U$.

Moreover, the preferred ordinary $C_{\mathrm{fld}}$ field model acts on $I_\theta$ up to inner action, retaining $\kappa_A,\nu_\eta,\alpha_A$ in its matrices. Suppose $r^{u(x)}\in U$. For $x$, remove the rotation. Then it fixes $Q$ pointwise and acts on $I_\theta$ up to inner action. Faithful $I_\theta$ action makes the pointwise-$Q$ outer kernel $\mathcal K$ an $\ell$-group. Section changes are represented by $Q$-valued cocycles. The field class has $\ell'$-order, so its class in $\mathcal K$ is trivial. The common $x$ matrix action is inner. For $C_*$, the cyclic crossed product $\mathcal B$ has actual central power unit $u_0$. It splits by Hensel lifting $u_0$, retaining the shared central value on $z$.

Choose a primitive nonzero coordinate $\xi$ in the dual of $Q$. If $r^{u(x)}\notin U$, its image leaves its $I_\theta$ orbit. Its little-group character $\chi$ also moves, so the $C_*$ test covers entire block beyond height-$0$ characters. Thus \eqref{eq:B-case3-exact-field-test} is the criterion. For $C_*$, Fong--Reynolds/Clifford transport from the $I_\theta$ corner commutes with quotient twists, preserving $C_*$ image.

Global/source covering blocks in $\ell'$ layers have the common defect $D$. Their Brauer correspondents through $N_A(D)$ give the twist-compatible bijection for $D$. Their annihilators agree on $C_{\mathrm{fld}}$, so $C_*$ is the common Dade image. For $|C_*|$, put $h_r=\operatorname{ord}_\ell(r)$. For any prime $a_0\mid e$, the order identity $d=h_r/(h_r,f)$ gives $v_{a_0}(h_r)=v_{a_0}(f)+v_{a_0}(d)$. A generator of a nontrivial field $a_0$-subgroup of order $a_0^b$ has exponent $r^{f/a_0^b}$. Its unit-order $a_0$-part is larger than that of $U$. It is therefore excluded from $C_*$. This includes $a_0=2$, and gives \refstepcounter{equation}\label{eq:B-case3-odd-coprime-label-layer}$|C_*|\text{ is odd},\, (|C_*|,e)=1,\,\ell\nmid|C_*|.$ In particular, no Dade $2$-field layer remains. Also, $4\mid d$ excludes $\ell=3$. For the stated $\ell'$ field layers, $\operatorname{ord}_{\ell^A}(q)=d$, so the order test applies modulo $\ell^A$. \end{proof}

\begin{lemma}\label{lem:B-toral-case3-anchor-field-lift} In the case-$3$ setting of Lemma~\ref{lem:B-toral-case3-field-image}, let $C_0\leq C_*$ have order $n_0$. The field lift $\Phi=F_r^{2ef/n_0}$ centralizes the actual defect group $D$ and preserves the canonical source character $\lambda$. For $\Phi$, the cyclic product admits stable parabolic $\mathbf P_{\mathrm{st}}$ and source extension $\widehat\lambda$, retaining actual $2$-primary and field returns. \end{lemma} \begin{proof} For $C_0\leq C_*$ of order $n_0$, \eqref{eq:B-case3-odd-coprime-label-layer} gives $(n_0,2e)=1$. The source Tits construction has $v^{2e}$ central and $2$-primary. Hence the actual automorphism $\Phi=F_r^{2ef/n_0}$ has order $n_0$ and its outer image generates $C_0$. It fixes $Q$ and the prime-field permutation Sylow $P$ pointwise, hence centralizes the actual $D$. The canonical torus values are $2$-primary. Core labels are $\Phi$-stable, with cover choices $\mathcal C$ of size at most $2$. The odd-order action of $\Phi$ therefore preserves $\lambda$. The ordinary source extension of $\lambda$ and $C_0$ quotient twists give distinct normalizer-invariant $\widehat\lambda$ labels.

Then use the disconnected $\mathbf G^{n_0}$ construction. Let $\tau$ be an $n_0$-cycle and put $F_0=F_{r^{f/n_0}}$, $t_0=(v,1,\ldots,1)\tau$, $\mathfrak F=\operatorname{Int}(t_0)F_0$ and $\sigma_0=\operatorname{Int}(t_0^{-2e})$. The fixed points of $\mathfrak F$ recover the original group. Moreover $t_0^{2en_0}$ is central, and $\sigma_0$ has order $n_0$ and induces $\Phi$ on those fixed points. Since $(n_0,2e)=1$, its factor permutation is again an $n_0$-cycle.

Let $\mathbf L$ be a root Levi over $\mathbb F_r$ normalized by $v$, and choose an $\mathbf L$-Levi parabolic $\mathbf P$. Transport $\mathbf P$ around the factor cycle of $\sigma_0$. The final conjugation is by central $v^{2e}$, so the closed tuple has $\sigma_0$-stable parabolic product $\mathbf P_{\mathrm{st}}$ with Levi $\mathbf L^{n_0}$. It need not be $\mathfrak F$-stable. It also works when $n_0$ is divisible by the defining prime $r$.

On a finite central cover, retain $v^{-2e}$'s value and its unique $2$-primary $n_0$th root on both sides, retaining $\kappa_A$ in the return. The roots for $\nu_\eta$ have prime support in $2e$ and use the same period. Thus $\widehat\lambda$ is chosen in the ordinary $T_\kappa$ source model for all relative labels $\eta$. \end{proof}

\begin{lemma}\label{lem:B-toral-case3-anchor}
In the case-$3$ setting of Lemma~\ref{lem:B-toral-case3-field-image}, let $C_0\leq C_*$ have order $n_0$. Let $\mathbf P_{\mathrm{st}}$ be the stable product parabolic and $\mathfrak b$ the actual Brauer pair. Then $\Phi$ and $\mathbf P_{\mathrm{st}}$ give the same source anchor label $\widehat\lambda$ and pair $\mathfrak b$ on the Dade-full $C_0$ layer. For nonzero $t$, the same construction applies inside $K_t$, retaining actual central and $F_r$ returns.
\end{lemma}
\begin{proof}
Let $C_0\leq C_*$ have order $n_0$, and use the centralizing lift $\Phi$ and source extension $\widehat\lambda$ from Lemma~\ref{lem:B-toral-case3-anchor-field-lift}. For $\Phi$, retain $\mathbf P_{\mathrm{st}}$ and the actual central returns. Modulo $Q$, the source block has defect $0$, and its canonical $Q$-trivial character $\lambda$ belongs to the relevant $\ell'$-series, with singleton basic set $d_1(\lambda)$. Thus the Dade-full $C_0$ covering block has singleton label $d_1(\widehat\lambda)$. For $\widehat\chi$ in the indicated induction, projection gives $b_{\widehat L}(\widehat\lambda)d_1({}^{*}R_{\widehat L}^{\widehat A}\widehat\chi)=m\,d_1(\widehat\lambda)\ne0$. The signed $m$ may be negative. Lusztig restriction preserves $\ell'$ geometric series. However, other source characters $\widehat\lambda\tau_t$ have nontrivial $\ell$-primary part. Write $\mathcal I$ for the indicated induction. By selection, $\widehat\chi$ has nonzero inner product with $\mathcal I$. Thus adjunction gives a nonzero $\widehat\lambda$ restriction coefficient. Projection onto $b_{\widehat L}(\widehat\lambda)$ removes nontrivial $\ell$-primary parameters, since Lusztig restriction preserves $\ell'$-series. Only $\widehat\lambda$ remains, so projection equals $m\,d_1(\widehat\lambda)$ without cancellation. For $\widehat\lambda$, Section~\ref{sec:B-spin} identifies $\mathfrak b$ by proper-centralizer induction.

For $x\in Q\setminus Z(G)$, use induction in the proper connected $C_G(x)$ Levi. Its $\ell'$-series characters kill the central $\ell$-element $x$. Generalized decomposition commutes with induction in $C_G(x)$, so projection gives a nonzero $x$ term. Write $\mathfrak b_x$ for the corresponding Brauer pair at $x$. Then Brauer's second main theorem yields $\mathfrak b_x$ by subpair transitivity. Intersect $\mathbf P_{\mathrm{st}}$ with $C_G(x)$ throughout induction, whose identity case is $\mathbf L=\mathbf G$.

For nonzero $t$, use the same anchor inside $K_t$, with factors from \eqref{eq:B-case3-nonzero-unitary-dimension}. Remove the central $\ell$-primary line, apply the $\ell'$-series comparison, and restore its unique $\ell$-primary extension on the $\ell'$ layer. Since $\Phi$ fixes $Q$ pointwise, it preserves $t$ and $K_t$. The resulting induction and decomposition use $\widehat\lambda$ without an integral projector for $t$. Outside $C_*$, annihilators and label restrictions control Hall $\ell'$ covering blocks. Moreover, the normal $\ell$-quotient covers blocks uniquely. Write $\mathcal M$ for this field model. Compare the $\ell'$ blocks with the mixed map on $\mathcal M$ below.
\end{proof}

\begin{lemma}\label{lem:B-toral-odd-field-extensions}
For case $3$, let $N\unlhd A$ with $A/N=C_n$ odd cyclic, and let $T$ be actual source inertia.
\begin{itemize}
\item[(i)] Every $A$-invariant rational-valued $\rho\in\Irr(N)$ has a unique rational extension to $A$. Retain actual field $v_F$ and Norm $v_{\mathrm N}$ returns for unitary/primary choices.
\item[(ii)] Moreover, $T_E/T=C_n$ is the odd field layer. On $T$, let $\theta$ be the field-stable $2$-primary comparison line. Thus $\theta$ fixes the canonical monomial block $c_T$. Its extension $\widehat\theta$ is uniquely two-primary. For $\widehat\theta$, $\mathcal T_\theta$ fixes Dade-full $C_n$ covering blocks and commutes with $\Irr(C_n)$ twists.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For the matching over $C_n$, let $N\unlhd A$ and $A/N=C_n$ with $n$ odd. Now suppose that the
invariant $\rho\in\Irr(N)$ is rational valued. Put $M=\Irr(C_n)$. By cyclic Clifford theory, $\rho$ extensions form a nonempty $M$-torsor. If $\overline E=E\gamma$, then
$\overline{E\nu}=E\gamma\nu^{-1}$ for $\nu\in M$.
Thus $E\nu$ is real valued precisely when $\nu^2=\gamma$.
The group $M$ has odd order, so $\nu^2=\gamma$ has one solution. Thus $\rho$ has a unique real extension $E_0$.
Each cyclotomic coefficient automorphism fixes $\rho$ and commutes with conjugation, hence fixes $E_0$. Thus $E_0$ is rational valued. By uniqueness, $E_0$ transports naturally and restricts naturally to $C_n$ odd sublayers.

For $aN$ with $a^n=v\in N$, rationality of $E_0$ concerns values, with no assertion on $P(a)$ entries. The actual extension return is $P(a)^n=\rho(v)$. In actual overgroup $Y_{\mathrm{act}}$, form tensors and factor cycles before $E_0$ choice. For a base character $\psi_{\mathrm{base}}$, suppose $\xi_2,\xi_\ell$ are its two-primary and $\ell$-primary lines. Over an odd $\ell'$ quotient, each $\xi\in\{\xi_2,\xi_\ell\}$ extends uniquely with unchanged order. For $\xi$, the primary root group is $\mu_\xi$. Its $n$th-root return is unique in $\mu_\xi$. However, $\mathcal M_{\mathrm{full}}$, the full-field model, retains its $\ell$-primary period. For $C_n$, block-label normalization uses the odd $\ell'$ layer.

For a nonzero unitary factor, $Q_0=q^e$ is square. Remove common determinant $2$-primary line $\pi_2$ and $\ell$-primary color line $\pi_\ell$. Then the remaining parameter $s$ is an involution with connected centralizer $\mathrm{GU}_u(Q_0)\times\mathrm{GU}_v(Q_0)$. Its $s$ unipotent labels are rational. Let $\rho_0$ be the remaining character. For any $\sigma$ on coefficients, ordinary Jordan transport fixes $\rho_0$. Thus $\rho_0$ is rational. Local quadratic torus labels $\lambda_{\mathrm{tor}}$ and symmetric Specht labels $\eta$ are rational. For $C_n$, take their unique rational extensions. Restore $\pi_2,\pi_\ell$ by unique primary extensions. For $Y_{\mathrm{act}}$, retain normalizer factor cycles and signed $\operatorname{Norm}$ kernel. A common torsor adjustment $\omega_{\mathrm{adj}}$ aligns choices with general unitary models $\mathcal U$. Its odd-order part $\omega_{\mathrm{adj,odd}}$ extends uniquely across the $2$-primary quotient.

If unitary unipotent factor $U_{\mathrm{unip}}$ has graph restoration, its graph field $\mathbb K_{\mathrm{graph}}$ is bounded by $\mathbb Q(\sqrt{-Q_0})$ or $\mathbb Q$ by \cite[Theorem 3]{DudasMalleExtended}. Since $Q_0$ is square, $\mathbb K_{\mathrm{graph}}\subseteq\mathbb Q(i)$. By uniqueness, selected $C_n$ extensions are rational. Both $C_n$ field/graph choices retain actual $\operatorname{Norm}$ return and common $\pi_2,\pi_\ell$ lines.

(ii) However, the affine $T$ comparison line may exist only on $T$. Let $C\unlhd X$ and let $b$ be the canonical $C$ block. Thus $T$ is its inertia. Use the $b$ Fong--Reynolds corner. For $T_E/T=C_n$ odd cyclic, use the field-stable $2$-primary comparison line $\theta\in\operatorname{Irr}(T)$. On the monomial matrix corner, $\theta$ fixes the canonical block. Its unique $2$-primary cyclic extension is $\widehat\theta$. Two choices differ by $\nu\in\Irr(C_n)$. If $a^n=v$, then $\widehat\theta(a)$ uniquely solves $\widehat\theta(a)^n=\theta(v)$ in two-primary roots, retaining return $v$.

On a Dade-full $C_n$ layer, the covering blocks form an $\Irr(C_n)$ torsor $\mathcal B$. Tensoring by $\widehat\theta$ commutes with quotient twists, hence translates $\mathcal B$. The translation of $\mathcal B$ has two-power order, whereas $\Irr(C_n)$ has odd order. Therefore $\widehat\theta$ fixes every block in $\mathcal B$. Hence $\theta$ may have any two-power order. $\theta$ need not extend to all $X$.

For this, write $\mathfrak F$ for the Fong--Reynolds bimodule. Transport $\widehat\theta$ tensoring through $\mathfrak F$ to block-category functor $\mathcal T_\theta$. Thus on ordinary characters, $\mathcal T_\theta(\operatorname{Ind}_{T_E}^{X_E}\eta)=\operatorname{Ind}_{T_E}^{X_E}(\eta\widehat\theta)$. The corner equivalence makes $\mathcal T_\theta$ independent of inertia presentation. Moreover, $\mathcal T_\theta$ commutes with quotient coefficients and fixes $C_n$ odd covering blocks. Matrix-wise, use $\widehat\theta$ tensorially in the actual corner, then $\mathfrak F$ and its inverse. Thus $\mathcal T_\theta$ supplies the index-two case-$3$ inertia interface without claiming an $X$ group-algebra automorphism.
\end{proof}

\begin{lemma}\label{lem:B-toral-case3-block-labels}
For case $3$, use the all-color mixed comparison $F_{\mathrm{mix}}$ of Lemma~\ref{lem:B-toral-case3-all-colors}, with actual $t$ odd-layer anchors and inertia functor $\mathcal T_\theta$ from Lemmas~\ref{lem:B-toral-case3-anchor} and~\ref{lem:B-toral-odd-field-extensions}. The ordinary difference $\delta_\chi$ in \eqref{eq:B-case3-block-difference} is trivial. Thus $F_{\mathrm{mix}}$ has ordinary block labels, retaining signed $h$ comparison \eqref{eq:B-case3-signed-inertia-comparison} and actual field roots.
\end{lemma}
\begin{proof}
Fix $F_{\mathrm{mix}}$ and choose its preferred active root $\omega$ from \eqref{eq:B-case3-preferred-active-return} with prime support in $2e$. For $\omega$, trivial components suffice outside $2e$ when taking its $f$th root. The residual core matrix $A_{\mathrm{core}}$ is common and cancels. For odd $f$, unpaired contributions to branch-recovery cocycle $m$ are active roots, relative $\mu_{2e}$ values and quadratic Gauss signs, so $m$ has prime support in $2e$. The block-label subgroup $C_D\leq C_*$ has odd order prime to $e$, hence $m|_{C_D}=1$. Its unique odd square root $\nu$ also restricts trivially to $C_D$. For even $f$, no such $\nu$ adjustment is needed. Both $f$ cases retain higher $2$-primary roots in $F_{\mathrm{mix}}$.

The actual $F_{\mathrm{blk},D}$ block map has difference $\delta_\chi$ in the common convention, given by \refstepcounter{equation}\label{eq:B-case3-block-difference}$F_{\mathrm{blk},D}(\widehat\chi|_{C_D})=F_{\mathrm{mix}}(\widehat\chi)|_{C_D}\delta_\chi$, with $\delta_\chi\in\Irr(C_D)$. Only odd primes $a_0\nmid2e\ell$ occur in $\delta_\chi$ values. This restriction concerns $C_D$ block labels. However, for $F_{\mathrm{mix}}$, the primitive-eight factor $\xi_8$ remains, possibly in matrices.

For $a_0$ odd with $a_0\mid|C_D|$, let $\sigma_{a_0}$ invert $a_0$-primary roots and fix $p\ne a_0$ primary roots. Thus $\sigma_{a_0}$ fixes $2$-, $e$- and $\ell$-primary color values. The regular semisimple $s$ and rational unipotent $\rho$ labels give the same $G$ Spin branches. An actual diagonal $d_0$ restores the selected branch. For $G$, cyclic Euler model retains $\psi^{m_1}=K_vF$, $\tau^{m_1}=D(v)$ and final boundary $\partial$. Use ordinary isotypic Hom space $\mathcal V_\chi$ for canonical $B$ and unitary comparisons via actual $\mathcal K_{\mathrm{Norm}}$ Norm corner.

If $a_0\ne r$, then $\sigma_{a_0}$ fixes additive root $\zeta_r$ and quadratic Gauss normalizations. Moreover, $\sigma_{a_0}$ fixes active $\omega$ roots and rational odd-field unitary $\mathcal U$ choices. The $A_{\mathrm{core}}$ transport is common. For $F_{\mathrm{mix}}$, the remaining factor and scalar $u_{\mathrm{sc}}$, and mixed functions, agree. Thus $\delta_{a_0}=\delta_{a_0}^{-1}$ by Brauer naturality, where $\delta_{a_0}$ is the $a_0$-primary part of $\delta_\chi$. Since $a_0$ is odd, $\delta_{a_0}=1$.

If $a_0=r$, then $r\nmid e$. The $r$ inversion changes Gauss and half-$q$ normalizations by signs. Choose marked $d$ in its $2$-primary torus. For $d$, remove common inner matrices. The $d$ Tits/field commutators give $2$-primary centralizer returns. Keep $\sigma_r$ preferred $2$-primary active roots and common period $\sigma_r$ cochain. Moreover, the $A_{\mathrm{core}}$ core operator is common. Under $\sigma_r$, odd framing roots are fixed. If $u\in\mathbb F_{r^2}$ is a recovery square root, the $u$ field commutator may be nontrivial, remaining $2$-primary. The rational odd unitary extensions $\mathcal U$ have common determinant/color lines. For $\mathcal U$, these add no $r$-primary term.

If $\sigma_r$ first moves $\kappa$, recover the actual source orbit to $T=X_\kappa$. The linear $T$ comparison is a field-stable $2$-primary line $\theta$, inflated from $W_\lambda$ and trivial on $Q\times K$. Moreover, it is defined on $T$ and need not extend to all $X$. On monomial matrix corner $\mathcal K_{\mathrm{mon}}$, $\theta$ fixes the canonical block. Thus $\mathcal K_{\mathrm{mon}}$ coprime corner applies to ordinary $r$-field subgroup $C_r$.

Let $h$ be coefficient inversion with actual $d$ diagonal restoration. On existing $F_{\mathrm{mix}}$ models, \refstepcounter{equation}\label{eq:B-case3-signed-inertia-comparison}$F_{\mathrm{mix}}(E^h)=\mathcal T_\theta(F_{\mathrm{mix}}(E)^h)\kappa_h$, with $\kappa_h\in\Irr(C_r)$. For $h$, retain actual source extension $E$. Its $E$ field return remains. Residual matrices have $2$-primary values. Moreover, odd adjustment $\nu$ is trivial on $C_D$. Rational unitary normalization adds no $r$-root. For $C_{D,r}=C_D\cap C_r$, the restriction $\kappa_h|_{C_{D,r}}$ has $2$-primary values and is an $r$-primary character. Hence $\kappa_h|_{C_{D,r}}=1$. The unique same-primary extension $\widehat\theta$ retains the actual representative return.

$F_{\mathrm{blk},D}$ has the corresponding signed relation without $\kappa_h$. By coefficient/Brauer naturality, block $\mathcal B$ is transported and $\mathcal T_\theta$ fixes it. For $F_{\mathrm{mix}}$, substitute \eqref{eq:B-case3-block-difference} in both signed relations. Their $\mathcal T_\theta$ commutes with quotient twists. In $F_{\mathrm{mix}}$, it cancels, giving $\delta_r=\delta_r^{\sigma_r}=\delta_r^{-1}$. Since $r$ is odd, $\delta_r=1$. Other primary parts are trivial, so $\delta_\chi=1$. The $C_D$ mixed comparison is \eqref{eq:B-case3-signed-inertia-comparison}. For $\chi$, nonzero projected restriction identifies its label. $\xi_8$ remains in the full $F_{\mathrm{mix}}$ operator. Indeed the $2$-primary inertia functor induces no nontrivial $C_D$ odd translation.
\end{proof}

\begin{proposition}\label{prop:B-toral-case13-source-pair}
In toral cases $1$ and $3$, let $q$ be odd, $\ell$ an odd nondefining prime, and $D$ a defect group. Thus, for $D$, the $G$ whole-source mixed block relation holds. $\tau$ denotes any color. Inertia of $\tau$ and matrix carries remain actual. For $G$, Spin central products remain actual. Case $3$ has $4\mid\operatorname{ord}_\ell(q)$. The preferred ordinary field anchors at $N_G(D)$ give global correspondence. Moreover, nonabelian $D$ is allowed. The rank $n$, weight $w$ and core $\kappa$ are arbitrary. Moreover, all height-zero $(t,\eta)$ occur. The case $w=0$ uses the identity.
\end{proposition}
\begin{proof}
For $q=r^f$ odd and $\ell\nmid q$ odd, consider these isolated sources. Put $d=\operatorname{ord}_\ell(q)$, $e=\operatorname{ord}_\ell(q^2)$ and $n=m+ea$. Now case $1$ allows these periods, while case $3$ has even $e$, equivalently $4\mid d$. Then let $\varepsilon=1$ for odd $d$ and $\varepsilon=-1$ for even $d$. The block weight gives active rank $n'=ea=n-m$. Accordingly, apply \cite[Section 5.D]{CabanesSpathDescentBE} to this $n'$, as in \cite[Remark 9.11]{BroughRuhstorferEquivariantAM}. Then take torus element $v$ from Lemma~\ref{lem:B-toral-source-splitting}. Set $F_v=\operatorname{Int}(v)F_q$, the groups $C=\mathbf L^{F_v}$, $T=\mathbf T_1^{F_v}$, $H=\mathbf G_2^{F_v}$ and $C_0=TH$. Then put $A=v_\ell(q^e-\varepsilon)$, $Q=T_\ell$, $K=\ker p$ for the natural projection $p$ in \eqref{eq:B-toral-natural-primary-projection}, and $\kappa_K=\lambda|_K$ for the canonical $Q$-trivial character $\lambda$. Write $b_C$ for the canonical block of $C$. By \eqref{eq:B-toral-natural-splitting}--\eqref{eq:B-toral-all-color-matrix-source}, use the splitting $C=Q\times K$ and matrix source $\mathcal O Cb_C$ for all colors. The $C$ field frame is actual.

Set $X=N_G(Q)$ and $T_\kappa=X_{\kappa_K}=X_\lambda$, with $W_\lambda=T_\kappa/C$. Then Lemma~\ref{lem:B-toral-relative-inertia} gives common-cover inertia $W_0$ in \eqref{eq:B-toral-full-wreath-inertia}, for the actual action on $Q$. Its $W_\lambda$ affine relative pair retains possible index-$2$ square and ordinary coefficient spaces. For $S=Q\rtimes W_\lambda$ and $P\in\operatorname{Syl}_\ell(W_0)$, put $D=Q\rtimes P$ and $J=N_S(D)$.

Let $Y=KN_X(D)$, $V=KD$ and $K'=C_K(D)$. By Lemma~\ref{lem:B-toral-whole-source-endpoint}, the genuine matrix $R$ has integral corner \eqref{eq:B-toral-whole-source-corner}. The relation on $X$ is mixed and runs via $Y$ to $N_X(D)=N_G(D)$, using the $W_\lambda$ affine relative pair and DGN. Every $\tau\in\Irr(Q)$ color and each core persist. For $W_\lambda$, retain relative labels and coefficient spaces. $N_G(D)$ has the actual $F_r$ field returns. Next, treat case $3$ globally.

In case $3$ put $d=4j$ and $e=2j$. Write $a,c$ for global and core ranks and $w$ for the weight, so $a-c=jw$ and $n=2c+ew$. Lemma~\ref{lem:B-toral-case3-canonical-mixed} supplies the actual preferred inertia $I_\theta=\langle W_0,c_0\rangle$ with $c_0^2=d_0$, and its selected active data $\kappa_A,\nu_\eta,\gamma_A,\alpha_A$ in \eqref{eq:B-case3-preferred-inertia}--\eqref{eq:B-case3-preferred-active-return}. For either parity of $f$, the mixed relation retains central value $-1$ on $z$, fixed core operator $R_0$ and actual field returns.

Write $n=h+ew$ and let $t$ be an $\ell$-element of the source center $Z_{\mathrm{src}}$. By Lemma~\ref{lem:B-toral-case3-all-colors}, the color Levi $K_t$ is actual, with residual weight $w_0$ and nonzero unitary factors of dimension $w_\Omega$ by \eqref{eq:B-case3-nonzero-unitary-dimension}. For $K_t$, Euler and Clifford methods yield the $t$ mixed relation with the same $\kappa_A$ and actual field return. The canonical $\kappa$ inertia has $S=Q\rtimes I_\theta$, $A=v_\ell(q^e+1)$, $U=\langle q\rangle\leq(\mathbb Z/\ell^A\mathbb Z)^\times$ and let $C_{\mathrm{fld}}$ be a Hall $\ell'$ cyclic field inertia for $\kappa$. Lemma~\ref{lem:B-toral-case3-field-image} identifies the common Dade image $C_*\leq C_{\mathrm{fld}}$ by \eqref{eq:B-case3-exact-field-test}. Its order $|C_*|$ is odd and coprime to $e\ell$ by \eqref{eq:B-case3-odd-coprime-label-layer}, and $C_*$ tests the entire source block. For $C_{\mathrm{anch}}\leq C_*$ of order $n_0$, Lemma~\ref{lem:B-toral-case3-anchor} gives the actual centralizing lift $\Phi=F_r^{2ef/n_0}$, common source anchor $\widehat\lambda$, and its Brauer pair. For each $K_t$, the anchor $\widehat\lambda$ retains nonzero colors and primary lines. $\Phi$ retains actual field returns. On odd $C_n$, an invariant rational-valued $\rho$ has unique rational extension $E_0$ by Lemma~\ref{lem:B-toral-odd-field-extensions}. On an odd $\ell'$ layer, each primary line $\xi\in\{\xi_2,\xi_\ell\}$ has a unique extension $\widehat\xi$ of the same order. For $\theta$ on its actual inertia $I$, field-stable and two-primary, let $\widehat\theta$ denote the unique extension of $\theta$ with the same primary order. Put $\mathcal T_\theta$ for its Fong--Reynolds transport over $C_n$. Moreover, the functor $\mathcal T_\theta$ fixes Dade-full covering blocks. On $C_n$, it commutes with quotient twists. Moreover $\widehat\theta$ retains its actual return. For case $3$, fix the mixed torsor map $F_{\mathrm{mix}}$. By Lemma~\ref{lem:B-toral-case3-block-labels}, $\delta_\chi=1$ for ordinary block labels in \eqref{eq:B-case3-block-difference}. Thus $F_{\mathrm{mix}}$ retains the signed inertia comparison \eqref{eq:B-case3-signed-inertia-comparison}, including $\kappa_h$, and actual field roots for $F_{\mathrm{mix}}$. Thus the same $F_{\mathrm{mix}}$ is the ordinary block-label map.  $\ell'$-Hall Dade-exterior layers and unique $\ell$-covers give all ordinary intermediate groups $G_{\mathrm{mid}}$ and inverse-factor coefficients for $G_{\mathrm{mid}}$. Whole-source composition yields actual endpoint $N_G(D)$, retaining the faithful center. Moreover, write $\mathcal K$ for determinant kernels and $\mathcal E$ for actual field/coset returns. Retain $\mathcal K,\mathcal E$. Thus case $3$ holds for odd $q$ and $4\mid\operatorname{ord}_\ell(q)$, with arbitrary rank and core. Any $w$ and height-zero $t,\eta$ are allowed, including nonabelian $D$. Weight $0$ uses the identity system. For case $1$, Lemma~\ref{lem:B-toral-whole-source-endpoint} gives the source relation at $N_G(D)$. The global/source comparison for $D$ is in Proposition~\ref{prop:B-case1-ordered-parent-pair}. Nonisolated cases for $D$ are treated in Proposition~\ref{prop:B-Jordan-ranktwo-source-pairs}.
\end{proof}

\section{Blocks with orthogonal sources}\label{sec:B-case1}

\begin{proposition}\label{prop:B-case1-ordered-parent-pair}
Let $q=r^f$ and $\ell$ be odd with $\ell\nmid q$. Let $y$ be the case-$1$ rational dual involution with centralizer $\mathrm{Sp}_{2a}(q)\times\mathrm{Sp}_{2b}(q)$, where $a+b=n$. For equal labels $\Sigma_0=\Sigma_1$, the $\mathrm{SO}_{2n+1}(q)$ parent retains spinor self-twist. Both $\Omega_{2n+1}(q)$ constituents persist. Actual diagonal/field inertia $H$ carries common $F_r$ operators and block anchors. Moreover, $H$ gives case-$1$ mixed pair for each ordinary intermediate $J$, retaining inverse-factor coefficients. $H$ may be noncyclic or slanted.
\end{proposition}
\begin{lemma}\label{lem:B-case1-ordered-parent-field} For $q=r^f$ and $\ell$ odd with $\ell\nmid q$, set $d=\operatorname{ord}_\ell(q)$ and $e=\operatorname{ord}_\ell(q^2)$, let $f_2$ be the two-part of $f$, and let the rational dual involution $y$ have centralizer $\mathrm{Sp}_{2a}(q)\times\mathrm{Sp}_{2b}(q)$, with $a+b=n$. Let $D_{\mathrm{SO}}=\mathrm{SO}_{2n+1}(q)$, $S=\Omega_{2n+1}(q)$ and ordered parent $\Theta_{\Sigma_0,\Sigma_1}$. Moreover, cuspidal ranks are $k(k+1)$ and $l(l+1)$. Their core ranks are $k_0(k_0+1)$ and $l_0(l_0+1)$. Put $a=c_0+eu$, $b=c_1+ev$, $w=u+v$ and $h=c_0+c_1$. Then
\begin{itemize}
\item[(i)] Spinor twist exchanges $\Sigma_0,\Sigma_1$. For $\Sigma_0=\Sigma_1$, self-twist and both $S$ constituents are retained. An actual $\Theta_{\Sigma_0,\Sigma_1}$ intertwiner distinguishes them. Their $S$ Spin inflations have central value $+1$. 
\item[(ii)] For $d=e$ odd or $d$ even, the $\Theta_{\Sigma_0,\Sigma_1}$ global and residual comparisons agree. Actual $\alpha_{k,l},\alpha_{k_0,l_0}$ roots and Lang returns follow \eqref{eq:B-case1-ordered-parent-field}. For $I$ odd cyclic field inertia and sublayer $I'$, rational extensions restrict compatibly. Neither $\ell\nmid\binom wu$ nor full ambient Sylow is assumed.
\end{itemize}
\end{lemma}
\begin{proof} (1) $y$ satisfies $F(y)=y$ and has centralizer $\mathrm{Sp}_{2a}(q)\times\mathrm{Sp}_{2b}(q)$, where $a+b=n$. Thus first take the ordered parent $\Theta_{\Sigma_0,\Sigma_1}$ on $D_{\mathrm{SO}}=\mathrm{SO}_{2n+1}(q)$ and restrict it to $S=\Omega_{2n+1}(q)$. The corresponding Spin characters inflated from $S$ have central value $+1$ on $z$. Moreover, spinor twist exchanges $\Sigma_0,\Sigma_1$. If $\Sigma_0=\Sigma_1$, self-twist persists. The actual $\Theta_{\Sigma_0,\Sigma_1}$ intertwiner separates both $S$ constituents. Thus the ordered $\Theta_{\Sigma_0,\Sigma_1}$ labels remain through formation of both $S$ constituents.

(ii) For cuspidal ranks $k(k+1)$ and $l(l+1)$, use block cores $k_0(k_0+1)$ and $l_0(l_0+1)$. The residual rank for $(k_0,l_0)$ is arbitrary. By \cite[Lemma 4.26]{GMdraft}, the $\Theta_{\Sigma_0,\Sigma_1}$ model has actual $\xi_{k,l}\in\{1,-1\}$ for all ranks and \refstepcounter{equation}\label{eq:B-case1-ordered-parent-field}$\alpha_{k,l}^f=\xi_{k,l}^{-1},   \alpha_{k,l}\in\mu_{2f_2},   r_{\widehat\Theta}(\sigma)=\sigma(\alpha_{k,l})/\alpha_{k,l}.$ For each step torus $T$, use genuine trivial or quadratic $T$ extensions. Each field-generator value is $1$. Thus the common multiplicity space $\mathcal M$ carries GGGR/Harish--Chandra models. The $T$ extensions pass through $\mathcal M$. Thus $\xi_{k,l}$ depends on ordered $(k,l)$ cuspidal support, not quotient partitions. For $k=l$, $\xi_{k,k}=1$. The twisted-source Lang transport is $t_r=gF_r(g)^{-1}$, and its $u$th field return is $gF_r^u(g)^{-1}$. Thus use $gF_r^u(g)^{-1}$ in the parent pullback. The actual $F_r$ lift remains, not an order-$f$ replacement.

For odd $d=e$, row $e$-hook removal preserves the $\Sigma_0,\Sigma_1$ row-cardinality differences. Thus $1$-core persists. Therefore $(k_0,l_0)=(k,l)$, and global/residual models share root $\alpha_{k,l}$. For even $d$, cohooks can change ranks. Then $v_2(\operatorname{ord}_\ell(r))=v_2(f)+v_2(d)$ by the order identity, at least $v_2(f)+1$. Consequently $2f_2\mid\ell-1$, and both parent roots are $\mathcal H_\ell$-fixed. Thus global and residual $F_r$ comparisons agree in both cases.

Ordered $\Theta_{\Sigma_0,\Sigma_1}$ parents are rational-valued. Their $y$ dual symplectic centralizer is connected. Moreover, $\Theta_{\Sigma_0,\Sigma_1}$ unipotent labels are rational. Write $\Theta^{\mathrm{res}}$ for the residual ordered parent. For $I$ odd cyclic field inertia, extend $\Theta_{\Sigma_0,\Sigma_1},\Theta^{\mathrm{res}}$ uniquely and rationally. For sublayer $I'\leq I$, restrictions preserve actual $gF_r^u(g)^{-1}$ Lang return. These $\Theta_{\Sigma_0,\Sigma_1}$ statements concern ordered parents. However, $S$ self-spinor constituents need an intertwiner.

$a=c_0+eu$ and $b=c_1+ev$ give symbol/core ranks, with $w=u+v$ and $h=c_0+c_1$. The two core ranks $c_0,c_1$ are arbitrary. In particular, $\ell$ may divide the induction index $\binom wu$. Write actual $W_{u,v}$ for two-color relative inertia. Retain $\binom wu$ on semisimple and source sides. Thus $W_{u,v}$ Sylow subgroup supplies the defect. $\Theta_{\Sigma_0,\Sigma_1}(1)$ requires no full ambient Sylow.
\end{proof}

\begin{lemma}\label{lem:B-case1-active-parent-carry} Use $D_A$ as active orthogonal torus normalizer for $y$ in Lemma~\ref{lem:B-case1-ordered-parent-field} setting. Moreover, its first $u$ packets have trivial color, others $v$ quadratic color. Put $W_t=C_{2e}\wr\mathfrak S_t$. Let $\eta_0,\eta_1$ be relative labels, $\kappa_0,\kappa_1$ residual cores, $\epsilon_A$ the active spinor character, $\Psi_A$ induced active parent of \eqref{eq:B-case1-active-parent-degree}, and $\Xi_R$ residual parent. Moreover, $\epsilon$ is the combined spinor character.
\begin{itemize}
\item[(i)] Moreover, $\epsilon$ self-twist on $\Psi_A\boxtimes\Xi_R$ satisfies \eqref{eq:B-case1-self-twist-criterion}. It holds for $u=v$, $\eta_0=\eta_1$ and $\kappa_0=\kappa_1$, equivalently $(a,\Sigma_0)=(b,\Sigma_1)$. Thus $\epsilon$ yields simultaneous irreducibility or $2$-fold splitting on both sides.
\item[(ii)] Moreover, $F_r$ has field carry $z_{\mathrm{car}}=\prod_l k_l^{e+1}$ for odd $d=e$ and $\prod_l k_l$ for $d=2e$, both actual. Its scalar on $\Psi_A$ has an $\mathcal H_\ell$-fixed $f$th root $\alpha_{\mathrm{car}}\in\mu_{\operatorname{ord}_\ell(r)}$. Thus actual field operator $P_F$ uses $\alpha_{\mathrm{car}}$, retaining inner and Lang returns.
\end{itemize}
\end{lemma}
\begin{proof} (1) By \cite[Proposition 4.45]{GMdraft}, $D_A$ has actual Tits lifts $k_l,\Pi_l$ and residual-rank $h$ correction. The $D_A$ orthogonal image has $k_l^{2e}=1$ after accounting for Spin center. Put $\epsilon_q=\eta_q(-1)$. For odd $d=e$, the values are $\epsilon_A(k_l)=1$ and $\epsilon_A(\Pi_l)=\epsilon_q$. For $d=2e$, they are $\epsilon_A(k_l)=(-1)^{w-1}$ and $\epsilon_A(\Pi_l)=-\epsilon_q^e$. Give first $u$ packets trivial color, other $v$ quadratic color. Put $W_t=C_{2e}\wr\mathfrak S_t$ and $\nu_i=\epsilon_A|_{W_{j_i}}$, where $(j_0,j_1)=(u,v)$. In $D_A$, $\Psi_A$ and its degree are \refstepcounter{equation}\label{eq:B-case1-active-parent-degree}\[  \Psi_A=\operatorname{Ind}_{T_A\rtimes(W_u\times W_v)}^{D_A}      \bigl(\theta_A\otimes(\eta_0\boxtimes\eta_1\nu_1)\bigr),   \Psi_A(1)=\binom wu\eta_0(1)\eta_1(1). \] Twisting $\Psi_A$ by $\epsilon_A$ changes the relative labels to $(\eta_0\nu_0,\eta_1)$ and swaps color sets. Combine with $\Xi_R$. Its spinor twist exchanges $\kappa_0$ and $\kappa_1$, giving the criterion \refstepcounter{equation}\label{eq:B-case1-self-twist-criterion}\[  (\Psi_A\boxtimes\Xi_R)\epsilon=\Psi_A\boxtimes\Xi_R  \ \Longleftrightarrow\ u=v,\ \eta_0=\eta_1,\ \kappa_0=\kappa_1  \ \Longleftrightarrow\ (a,\Sigma_0)=(b,\Sigma_1). \] Indeed, each $\Sigma_i$ is reconstructed from core and quotient. $\epsilon$ gives irreducibility or $2$-fold splitting for both restrictions. However, $\kappa_0=\kappa_1$ does not determine global labels. Weights $u,v$ and labels $\eta_0,\eta_1$ remain essential in \eqref{eq:B-case1-self-twist-criterion}.

(ii) For odd $d=e$, the actual field carry is $z_{\mathrm{car}}=\prod_l k_l^{e+1}$. For $d=2e$, it is $\prod_l k_l$. On $\Psi_A$ the scalar is $\zeta_{\mathrm{car}}\in\mu_d$. Put $H_r=\operatorname{ord}_\ell(r)$. Since $H_r/(H_r,f)=d$, the image of the $f$th-power map on $\mu_{H_r}$ is $\mu_d$. Choose $\alpha_{\mathrm{car}}\in\mu_{H_r}$ with $\alpha_{\mathrm{car}}^f=\zeta_{\mathrm{car}}$. As $H_r\mid\ell-1$, this root is $\mathcal H_\ell$-fixed.

The actual field permutation $P_F$ has $P_F^f=R_{\Psi_A}(z_{\mathrm{car}})$. Scale $P_F$ by $\alpha_{\mathrm{car}}^{-1}$, retaining ambient return $a_F^f=v^{-1}$. The values of $\theta_A$ are signs. Relative matrices lie in $\mathbb Q(\mu_{2e})$. Moreover, the coset model takes $P_F$ commuting with raw $\epsilon_A$ self-twist. Its active comparison is $1$. Combine $P_F$ with the same residual $\Xi_R$ operator. Thus \eqref{eq:B-case1-ordered-parent-field} gives parent $r_{\widehat\Theta}$ function, retaining inner and $t_r$ Lang returns.
\end{proof}

\begin{lemma}\label{lem:B-case1-self-twist-branches} For $\Theta_{\Sigma_0,\Sigma_1}$ ordered parents and active $D_A$ model, use Lemmas~\ref{lem:B-case1-ordered-parent-field} and~\ref{lem:B-case1-active-parent-carry}. Moreover, let $\eta_q$ be the quadratic character of $\mathbb F_q^\times$. Put $\epsilon_q=\eta_q(-1)$ and, for $\sigma\in\mathcal H_\ell$, write $\sigma(\zeta_r)=\zeta_r^{c_\sigma}$ with $q=r^f$.
\begin{itemize}
\item[(i)] For $g$ exchanging the two sets of $u=v$ packets, take $g^2=1$ under criterion \eqref{eq:B-case1-self-twist-criterion}. The $J$ actual active self-twist intertwiner has $J^2=\epsilon_A(g)I$ by \eqref{eq:B-case1-raw-self-twist-square}. Choose $a_A\in\mu_4$ with $a_A^2=\epsilon_A(g)$, giving $J_A=a_A^{-1}J$, $J_A^2=1$ and comparison \eqref{eq:B-case1-active-self-twist-comparison}. Tensor with equal $J_R$ residual intertwiner for joint $S$ branch signs globally and locally.
\item[(ii)] For $(a,\Sigma_0)\ne(b,\Sigma_1)$, the genuine $\Theta_{\Sigma_0,\Sigma_1}$ extension restricts to its actual quotient. $C_2\times C_f$ may occur. For $(a,\Sigma_0)=(b,\Sigma_1)$ and joint diagonal/coefficient $h$, parent-isotypic projection transports the $\Theta_{\Sigma_0,\Sigma_1}$ quotient line. For $h$, the same intertwiner permutes branches. Thus $S$ canonical mixed central pair inflates to $z=+1$ Spin fiber with its source, without $\ell\nmid\binom wu$ assumption.
\end{itemize}
\end{lemma}
\begin{proof} (1) Under \eqref{eq:B-case1-self-twist-criterion}, let $g$ exchange the two groups of $u=v$ packets, with $g^2=1$. On the induced active space define $J$ using the coset exchange $tH\mapsto tgH$, rational tensor flip, and multiplier $\epsilon_A(t)$. Consequently, $J^2$ returns coset/tensor factors with scalar $\epsilon_A(g)$. Thus its actual square is \refstepcounter{equation}\label{eq:B-case1-raw-self-twist-square}$J^2=\epsilon_A(g)I$. For odd $d=e$, we have $\epsilon_A(g)=\epsilon_q^u$. For $d=2e$, we have $\epsilon_A(g)=(-\epsilon_q^e)^u$. Choose the same $a_A\in\mu_4$ with $a_A^2=\epsilon_A(g)$ and put $J_A=a_A^{-1}J$. Then $J_A^2=1$, while $J_A$ realizes spinor self-twist. Raw $J$ entries lie in $\mathbb Q(\mu_{2e})$, which $\mathcal H_\ell$ fixes. Thus quadratic reciprocity gives \refstepcounter{equation}\label{eq:B-case1-active-self-twist-comparison}$\sigma(a_A)/a_A=\eta_q(c_\sigma)^{eu},   C_\sigma J_A^\sigma C_\sigma^{-1}                  =\eta_q(c_\sigma)^{eu}J_A.$ For odd $d=e$, the root $a_A$ may involve $i^u$. For $d=2e$ with odd $e$, the sign is $-\epsilon_q$. If $e$ is even, $4\mid\ell-1$ and the root ratio is $1$. For even $f$, the same identity has $\eta_q(c_\sigma)=1$. Thus $J_A$ and coefficient ratio are uniform. Take $J_R$ with $J_R^2=1$ for equal residual parent. The $J_R$ coefficient sign is $\eta_q(c_\sigma)^{c_0}$ by \cite[Section 4]{GMdraft}. For $S$, put $J_{\mathrm{loc}}=J_A\otimes J_R$ on the actual spinor kernel. Since $a=c_0+eu$, its coefficient sign is $\eta_q(c_\sigma)^a$, the global $S$ equal-label sign. Thus $F_r$ operators commute with actual projectors. For $\delta$ diagonal and $\sigma$ coefficient, $(1\pm J)/2$ branches share $\delta$ interchange, $F_r$ preservation and joint $\sigma$ signs on both sides.

(ii) For $(a,\Sigma_0)\ne(b,\Sigma_1)$, genuine $\Theta_{\Sigma_0,\Sigma_1}$ extension restricts to ordinary representation. Moreover, $C_2\times C_f$ may occur. The common $F_r$ field function inflates with value $1$ on the diagonal direction. For $(a,\Sigma_0)=(b,\Sigma_1)$, projection of \cite[Proposition 4.46]{GMdraft} transports the $\Theta_{\Sigma_0,\Sigma_1}$ parent quotient line to the corresponding $h$ branch. $h=(\delta,\sigma)$ may have diagonal $\delta$ and coefficient $\sigma$ parts separately exchanging the branch. Thus $J_A$ self-twist gives matching $S$ global/source branch permutations. The canonical $S$ mixed central pair/source inflate to $z=+1$ Spin fiber. Moreover, the height is $v_\ell(\eta_0(1))+v_\ell(\eta_1(1))$. Thus \eqref{eq:B-case1-active-parent-degree} retains the $\ell$-part of $\binom wu$ with unchanged defect contribution. No condition $\ell\nmid\binom wu$ is required.
\end{proof}

\begin{lemma}\label{lem:B-case1-primary-source-transport}
For the ordered parent $\Theta_{\Sigma_0,\Sigma_1}$, use Lemma~\ref{lem:B-case1-ordered-parent-field}. Let $t$ be an $\ell$-element commuting with the rational involution $y$ in the dual orthogonal group, put $s=yt$, and let $K_t$ be the rational Levi dual to $C_{D_{\mathrm{SO}}^*}(t)$. For each nonzero color orbit $\Omega$, write $w_\Omega$ for its multiplicity. Let $D$ be the defect group and $Q$ its marked toral subgroup. Let $W_\lambda$ be the source relative group and $W_t$ its $t$-stabilizer, and let $\eta\in\operatorname{Irr}(W_t)$. Then the following statements hold for $yt$.
\begin{itemize}
\item[(i)] A nonzero $q$-orbit $\Omega$ gives $\mathrm{GL}_{w_\Omega}(q^e)$ for odd $d=e$ and $\mathrm{GU}_{w_\Omega}(q^e)$ for $d=2e$. Each factor retains its actual $y$-eigenspace multiplicities, even when one is $0$. Thus $\Omega$ retains its determinant $\det$, graph/field data, and norm data $\operatorname{Norm}$. The full $yt$ centralizer lies in $K_t^*$.
\item[(ii)] Moreover, the $t$ signed and local Clifford inductions share $X$, their source factor. Their $X$ scalar and mixed functions agree. Here $\psi$ is the actual field lift and $K_v$ its boundary return. Thus height-zero $\eta$ labels satisfy $v_\ell\bigl(\lvert W_\lambda\rvert/\lvert W_t\rvert\bigr)+v_\ell\eta(1)=0$, with both semisimple and Clifford $\ell$-indices retained.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For $s=yt$ in the orthogonal dual, let $t$ be an $\ell$-element commuting with the rational involution $y$. If $d=e$ is odd, a nonzero $q$-orbit $\Omega$ differs from its inverse and gives $\mathrm{GL}_{w_\Omega}(q^e)$. If $d=2e$, inversion occurs at $q^e$ and the factor is $\mathrm{GU}_{w_\Omega}(q^e)$. In either case, the $\Omega$ toral packet has primal rank $e$, so the multiplicity is $w_\Omega$. The residual $y$ factor uses the case-$1$ zero-color system. For $y$, nonzero factors have eigenspace multiplicities totaling $w_\Omega$. Apply the general semisimple constructions to $y$ as in Sections~\ref{sec:linear} and \ref{sec:unitary-general}. Thus a $y$-multiplicity may be $0$. For $\Omega$, retain its determinant $\det$, graph/field data, and Norm data $\operatorname{Norm}$. The central $\ell$-color line for $t$ is shared, retaining its period and $\ell$-part from any ordinary field. As $y$ and $t$ have coprime orders, they give $t=(yt)^a$ for a suitable integer $a$. Hence the full centralizers satisfy $C_{D_{\mathrm{SO}}^*}(yt)\leq K_t^*=C_{D_{\mathrm{SO}}^*}(t)$. The odd element $t$ has connected classical centralizer, so $K_t$ is the corresponding rational Levi for $t$. Ordinary signed induction for $yt$ has multiplicity one. In the actual $t$ inertia, retain $a^{m_1}=v$ and the algebraic lift $\psi^{m_1}=K_vF$. Accordingly, the Euler model for $yt$ uses the product variety in characteristic $0$, the lift $\psi^{m_1}=K_vF$ and the final $K_v$ boundary. The common isotypic Hom space $M$ transports factor, scalar and mixed functions.

(ii) $C_{D_{\mathrm{SO}}}(Q)$ is then the marked source in $K_t$. For $Q$, the local comparison is $\operatorname{id}$. The normalizer-series inertias for $Q$ have equal quotients. Fix common $t$ factor data before choosing $\eta$, then use actual Clifford induction for $Q$ to the whole orthogonal source. For $\eta$, the height-zero condition is $v_\ell\bigl(\lvert W_\lambda\rvert/\lvert W_t\rvert\bigr)+v_\ell\eta(1)=0$. Thus the semisimple and Clifford $\ell$-indices remain in this calculation.
\end{proof}

\begin{lemma}\label{lem:B-case1-primary-spinor-diagonal} For $y$, retain the case-$1$ groups with nonzero factor transport for $y$ from Lemmas~\ref{lem:B-case1-ordered-parent-field} and~\ref{lem:B-case1-primary-source-transport}. Let $D$ be the chosen defect group, $w$ the active packet weight and $P$ the packet permutation Sylow subgroup for $w$.
\begin{itemize}
\item[(i)] The factor over $Q_0$ is linear or unitary. Its spinor $\epsilon$ therefore restricts as the quadratic determinant $\delta_i(g)=\det(g)^{(Q_0-\varepsilon_i)/2}$, with $\varepsilon_i=1$ for linear and $-1$ for unitary. For actual projective inertia $H$, the norm-fiber operator $T_\epsilon$ and normalized self-twists $J_g,J_l$ share squares and mixed commutators, retaining $H$ and its field return. Thus $J_g,J_l$ transport global and local branches.
\item[(ii)] If $w>0$, there is a two-primary $d_0\in C_{D_{\mathrm{SO}}}(D)$ with spinor value $\epsilon(d_0)=-1$, so $d_0$ matches global and local diagonal coordinates. $d_0$ need not commute with field lift $\psi$. For $w=0$, use defect-zero identity correspondence for $D$.
\end{itemize}
\end{lemma}
\begin{proof} (1) The $Q_0$ factor is linear or unitary, and $\epsilon$ restricts to the quadratic determinant line \refstepcounter{equation}\label{eq:B-case1-factor-spinor-determinant}$\delta_i(g)=\det(g)^{(Q_0-\varepsilon_i)/2},   \varepsilon_i=1\text{ for linear}, -1\text{ for unitary}.$ Evaluate $\delta_i$ on cyclic determinant values, then pull $\delta_i$ through $\operatorname{Norm}$, the actual signed norm. The $A$-type systems supply determinant-twist operators $J_g,J_l$ with equal squares at each endpoint. $J_g,J_l$ are normalized by the same root $\alpha$, retaining their $J_g,J_l$ coefficient ratio and mixed commutator. The $\delta_i$ matrix systems include norm $\operatorname{Norm}$ and quotient fibers.

$\epsilon$ is realized by $T_\epsilon$ on the Euler variety. It multiplies $Y^c$, the regular norm fiber, by $\epsilon(c)$. Thus $T_\epsilon^2=1$. Incidence and radical comparison maps preserve $Y^c$. Hence they commute with $T_\epsilon$. On the common multiplicity-one space, $T_\epsilon$ factors into self-twists $J_g,J_l$ globally and locally. After normalizing $J_g^2=1$, also $J_l^2=1$. Moreover, their mixed commutators for $J_g,J_l$ retain the same factor-set $\alpha_{\mathrm{fs}}$ and root ratios $\rho_{\mathrm{rt}}$. The $T_\epsilon$ comparison precedes choice of upper label $\eta$, retaining actual field return.

Then tensor $J_g,J_l$ with the residual $J_R$. An $\epsilon$-unstable parent restricts irreducibly, whereas an $\epsilon$-stable parent gives both eigenspaces of $J_g\otimes J_R$. Euler and Clifford construction $\mathcal C$ transports signs and branch data for $J_R$, plus $F_r$ powers and scalar. A field element $\varphi$ may exchange ordered $\mathrm{SO}$ parents, so an $S$-character may not extend to inertia $C_2\times C_f$. For $C_2\times C_f$, retain projective factor and coefficient spaces. $\operatorname{Spin}$ inflation keeps $z=+1$ and transports the mixed relation for $S$.

(ii) Moreover, for $S=\Omega_{2n+1}(q)$, keep its orthogonal parent $D_{\mathrm{SO}}$ and spinor character $\epsilon$. The outer coordinates are diagonal $C_2$ and field $C_f$. For $C_2,C_f$, lifts and commutators remain actual elements. $w>0$ holds first. Hence choose a $P$-orbit $\mathcal O$ of toral packets. Put toral $x$ in each position of $\mathcal O$, with $\epsilon(x)=-1$. Let $g$ be the product over $\mathcal O$. Its spinor norm is nonsquare since $|\mathcal O|$ is odd, so the $2$-part of $g$ gives $d_0\in C_{D_{\mathrm{SO}}}(D)$ with $\epsilon(d_0)=-1$. For $d_0$, retain actual quadratic norm $N$ of split and unitary packets. Then $d_0$ matches both diagonal coordinates without requiring $d_0$ to commute with the field lift $\psi$. For $w=0$, use the defect-zero identity correspondence.
\end{proof}

\begin{lemma}\label{lem:B-case1-field-diagonal-dade} $w>0$ is assumed. Retain the case-$1$ source/defect data of Lemmas~\ref{lem:B-case1-ordered-parent-field}, \ref{lem:B-case1-primary-spinor-diagonal}. Moreover, $B$ is the ordered orthogonal source block, $\epsilon$ the spinor character, $W_\lambda$ the relative source inertia and $W_0$ its spinor-kernel subgroup. Then put $A=v_\ell(q^e-\varepsilon)$, with $\varepsilon=1$ for odd $d=e$ and $-1$ for $d=2e$, and let $U=\langle-q\rangle$ in the first case and $\langle q\rangle$ for $d=2e$. In the Hall $\ell'$ field quotient set $C_*=\{F_r^j\mid r^j\bmod\ell^A\in U\}$. Then
\begin{itemize}
\item[(i)] Type M has $B\epsilon\ne B$ and type F has $B\epsilon=B$ with $u=v\ge1$ and equal cores. For $B\epsilon=B$, the diagonal line $\theta_{\mathrm{diag}}$ is nontrivial, trivial on $W_0$ and equal to $-1$ on $W_\lambda\setminus W_0$, whereas diagonal action is inner if $B\epsilon\ne B$. For $B$, this includes irreducible restrictions to $S$ and split branches.
\item[(ii)] The Hall $\ell'$ ramification images are $K_M=C_2\times C_*$ and $K_F=\{1\}\times C_*$. An odd prime $a_0\mid e$ does not divide test order. If $2\mid d$, exclude the field two-part. If $d$ is odd, let $2^{n_2}$ be the full field $2$-part. Set $H_2=v_2(\operatorname{ord}_\ell(r))$, $F_2=v_2(f)$, $m=\min(n_2,F_2-H_2+1)$ and $k=n_2-m$. Thus its two-part has order $2^m$, and $k>0$ implies $k+1\le H_2\le v_2(\ell-1)$.
\end{itemize}
\end{lemma}
\begin{proof} (1) The ordered orthogonal source block $B$ has type M if $B\epsilon\ne B$, whereas $B\epsilon=B$ gives type F with $u=v\geq1$ and equal core labels. For $B\epsilon=B$, equal labels give $\epsilon$-stable parents. Distinct linear labels $\lambda_1,\lambda_2$ instead give a height-zero parent $\chi$ with irreducible restriction. Thus the $S$-block is diagonal-stable despite interchanges. $B\epsilon\ne B$ gives ordered orthogonal covering blocks $B_+,B_-$, restricting to the same diagonal-stable $S$-block. This concerns the whole $S$-block, beyond individual characters.

For $B\epsilon\ne B$, the source-corner diagonal $d_0$ acts inner without affine difference. For $B\epsilon=B$, the relation $d_0Jd_0^{-1}=-J$ gives the nontrivial line $\theta_{\mathrm{diag}}$ that is trivial on $W_0$ and takes value $-1$ on $W_\lambda\setminus W_0$. The line $\theta_{\mathrm{diag}}$ moves the relative trivial character $1_{W_\lambda}$. Thus diagonal $d_0$ lies outside the whole-block $B$ Dade layer. The ordinary $F_r$ model on $B$ retains power, position and inner returns. $\theta_{\mathrm{diag}}$ is absent from field action. Thus $\theta_{\mathrm{diag}}$ survives field twists in mixed products.

(ii) $A=v_\ell(q^e-\varepsilon)$, where $\varepsilon=1$ for odd $d=e$ and $\varepsilon=-1$ for even $d=2e$. The uniform unit group is $U=\langle-q\rangle$ in the first case and $U=\langle q\rangle$ for $d=2e$. Thus both have order $2e$. On a Hall $\ell'$ field quotient define $C_*=\{F_r^j\mid r^j\bmod\ell^A\in U\}$. This quotient is well defined since $r^f=q\in U$.

When $r^j\in U$ modulo $\ell^A$, remove the internal rotation for $U$. The remaining action fixes $Q$ pointwise, and the faithful pointwise-$Q$ outer kernel is an $\ell$-group. Thus the $\ell'$-class acts inner. Hensel lifting at $\ell$ splits the actual cyclic central power $\gamma_{\mathrm{cyc}}$, giving Dade-full layer. Conversely, if $r^j\notin U$, a primitive single nonzero $Q$-coordinate orbit and source-block character $\xi\in\operatorname{Irr}(B)$ move, so necessity tests the whole $B$.

Its diagonal calculation gives the Hall $\ell'$ ramification image \refstepcounter{equation}\label{eq:B-case1-ramification-types}$K_M=C_2\times C_*,  K_F=\{1\}\times C_*.$ For actual character inertia $L$, the relevant subgroup is $L\cap K_M$ or $L\cap K_F$. On an $\ell'$ upper layer, common-defect Brauer correspondence $\operatorname{Br}$ yields global image $K_M$ or $K_F$ with compatible quotient twists. Odd prime $a_0\mid e$ does not divide test order. If $2\mid d$, exclude the test-order $2$-part. For odd $d$, let $2^{n_2}$ be the full field $2$-part. Set $H_2=v_2(\operatorname{ord}_\ell(r))$ and $F_2=v_2(f)$. Thus its two-part has order $2^m$. For field quotients, $m,k$ satisfy \refstepcounter{equation}\label{eq:B-case1-field-two-test}$m=\min(n_2,F_2-H_2+1)$, and $k=n_2-m>0$ implies $k+1\leq H_2\leq v_2(\ell-1)$. Field quotients use units modulo $U$, retaining the lift's actual return.
\end{proof}

\begin{lemma}\label{lem:B-case1-inertia-block-anchors} For $K_M,K_F$, use case-$1$ types and images from Lemma~\ref{lem:B-case1-field-diagonal-dade}. Let $\chi$ represent a diagonal orbit with quotient $L_\chi$, the ordinary outer character quotient. Then $\mathcal R$ is its actual ramification image and $K=L_\chi\cap\mathcal R$.
\begin{itemize}
\item[(i)] The $\chi$ stabilizer splits as diagonal $I_D(\chi)$ and field $I_F(\chi)$. Its quotient $L_\chi$ is $C_N$ or $C_2\times C_N$ with $N\mid f$, and $\chi$ extends to its field inertia $I_F(\chi)$. However, full noncyclic extension to $L_\chi$ inertia is not asserted generally.
\item[(ii)] For $B\epsilon\ne B$ or $B\epsilon=B$, the indicated unequal parent $P_*$ yields distinguished global/source characters $\chi_*,\psi_*$ for stable labels. Model $\mathcal M$ is genuine at full inertia. Thus $K$-torsors of covering blocks $\mathcal B$ are labeled by extensions of $\mathcal M$. The endpoint $\beta$ of Brauer correspondence and annihilator $\mathcal A$ are common, identifying labels for $\chi_*,\psi_*$.
\end{itemize}
\end{lemma}
\begin{proof} (1) Use the $A(\infty)$ property for diagonal orbit representative $\chi$ as in \cite[Definition 2.2 and Theorem 3.10]{CabanesSpathDescentBE}. For $\chi$, the stabilizer splits as diagonal $I_D(\chi)$ and field $I_F(\chi)$. Moreover, $\chi$ extends to $I_F(\chi)$. As outer coordinates commute, $L_\chi$ has one of the forms $L_\chi=C_N \text{or}  C_2\times C_N,    N\mid f.$ Both comparisons include every ordinary $J\leq L_\chi$, including diagonal--field graphs $J$. A field element $\varphi$ may exchange two $\mathrm{SO}$ parents while the $S$-character $\vartheta$ remains stable. Accordingly, retain the common $2$-primary projective factor for $L_\chi$. For noncyclic $L_\chi$, product shape does not guarantee extension $\widehat\chi$.

(ii) For stable $\mathcal R$-labels, choose canonical unequal parent $P_*$. For $B\epsilon\ne B$, the ordered parent $P_*$ restricts irreducibly to $S$. For $B\epsilon=B$, choose distinct linear relative labels $\lambda_1,\lambda_2$ for $P_*$ within the same block. The ordered $F_r$ model extends $\chi_*$ to ordinary diagonal/field block inertia $I_*$. Similarly, $\psi_*$ shares the genuine parent model. For $\chi_*,\psi_*$, these anchors do not replace other $\chi$ of height zero.

On $\mathcal B$, quotient-line twists $\mathcal X$ act transitively. Moreover, chosen extensions $\mathcal E$ restrict irreducibly. By \eqref{eq:B-case1-ramification-types}, for $K$, Dade-fullness gives relevant base characters $\rho$ unique extensions per block label $b$. Use the full-inertia extensions of $\chi_*$ and $\psi_*$ to label the $K$-torsors. $L_\chi$ is abelian, so ordinary inertia preserves $\Irr(K)$ labels, including the field $\ell$ direction. The common $\beta$ and $\mathcal A$ identify the two sides' labels. For $C_2\times C_N$ inertia, not all characters need extensions.
\end{proof}

\begin{lemma}\label{lem:B-case1-field-test-block-anchors}
$D,K$ are case-$1$ defect group and ramification subgroup, with $\chi_*,\psi_*$ anchors from Lemmas~\ref{lem:B-case1-field-diagonal-dade} and~\ref{lem:B-case1-inertia-block-anchors}. For $F_0$ of order $n_0$ with $(n_0,2e)=1$, the odd field-test subgroup $F_0$ uses the singleton central-defect column $d_1(\widehat\lambda)$ and stated parabolic model $\mathcal P$ to match $\chi_*,\psi_*$, including $r\mid n_0$. For a $2$-primary test layer, the stated representative $t_2$ and stable Levi $L_2$ give the analogous anchor if $d$ is odd and the component order $c$ is prime to $r\ell$. If $B\epsilon\ne B$, ordered parents $B,B\epsilon$ give the diagonal axis. If $B\epsilon=B$, no diagonal ramification axis exists.
\end{lemma}
\begin{proof}
For $F_0$, the actual $\Phi=F_r^{2ef/n_0}$ centralizes $D$. The stable parabolic tuple on $\mathbf G^{n_0}$ has $t_0=(v,1,\ldots,1)\tau$, as described above. The finite central $2$-return uses the unique $n_0$th root on both sides in $2$-primary part. Moreover, the construction permits $r\mid n_0$. Its central-defect source $b_0$ has singleton basic set $d_1(\widehat\lambda)$. The anchor uses projected restriction $m\,d_1(\widehat\lambda)\ne0$ and proper-centralizer induction. By adjunction, $\widehat\lambda$ has a nonzero coefficient from $\xi\ne0$, the chosen induction constituent. The geometric $\ell'$-series survives restriction. Thus project to $b_0$, the central-defect source block. Only $\widehat\lambda$ remains. The projection gives $m\ne0$ again. Thus every odd layer $F_0$ admits the anchor argument.

On possible $2$-primary field-test layers, $d$ is odd and the component order $c$ is prime to $r\ell$. The actual Dade representative $t_2$ and stable Levi $L_2$ supply a parabolic $\mathcal P_2$ for the singleton-column anchor. Moreover, $t_2$ retains its actual power. If $B\epsilon\ne B$, the diagonal axis uses ordered $\mathrm{SO}$ blocks $B,B\epsilon$ for matching global/source labels. If $B\epsilon=B$, there is no diagonal ramification axis.
\end{proof}

\begin{lemma}\label{lem:B-case1-field-test-label-gluing}
$K,D$ are ramification data with anchors $\chi_*,\psi_*$ from field-test Lemma~\ref{lem:B-case1-field-test-block-anchors}. For primary $t\ne0$, use actual centralizer Levi $K_t$ from Lemma~\ref{lem:B-case1-primary-source-transport}.
\begin{itemize}
\item[(i)] If $B\epsilon\ne B$ and $K$ has both axes $K_D,K_F$, restriction of $\operatorname{Irr}(K)$ to them is injective. Hence $\widehat\chi_*,\widehat\psi_*$ genuinely glue their common product label $\nu$ at full inertia without a common $K_D,K_F$-stable parabolic.
\item[(ii)] For $t\ne0$, comparison in $K_t$ uses its common central $\ell$-primary line $Z_t$. Induction returns $K_t$ labels to the original group. Annihilator $\mathcal A$ from quotient twists handles labels outside $K$. Moreover, cyclic field $\ell$-part has one block cover.
\end{itemize}
\end{lemma}
\begin{proof}
(i) On $B\epsilon\ne B$, suppose both axes $K_D,K_F$ occur. Use the genuine extensions $\widehat\chi_*,\widehat\psi_*$ to glue labels, and restrict $\Irr(K)$ to $K_D,K_F$. Thus $\Irr(K)$ injects. By abelian block-label gluing \cite[Lemma 7.6]{RuhstorferSchaefferFryUnipotent}, $\nu$ is the common product label. Use $K_D,K_F$ axis constructions without parabolic stable under $K_D,K_F$.

(ii) For $t\ne0$, work first in the actual $K_t$. Then remove its common central $\ell$-primary line $Z_t$ and use the $\ell'$-series anchor $\lambda_{t,0}$. On each prime-to-$\ell$ axis $K_i$, restore the unique primary extension $\widehat\zeta_i$ of $Z_t$. Then glue labels $\nu_t$ on product $\Pi_t$ and induce back to original $G$ by generalized induction transitivity. Separate $t$-color labels remain until reduction in $st$-series. Outside $K$, annihilator $\mathcal A$ and covering-block counts give $\mu_{\mathrm{up}}$, the upper label. Finally, cyclic field $\ell$-direction has unique cover of defect $D$, the actual specified defect.
\end{proof}

\begin{lemma}\label{lem:B-case1-odd-field-difference}
For $K$, retain the case-$1$ all-color mixed model $\mathcal M_{\mathrm{mix}}$ and field-test anchors from \ref{lem:B-case1-field-test-block-anchors}, \ref{lem:B-case1-field-test-label-gluing}. On $L_\chi$, split common projective factor $\alpha_{\mathrm{proj}}$ on $K$ by the same cochain. Let $\delta_\chi\in\Irr(K)$ record the two extension labels' difference.
\begin{itemize}
\item[(i)] $B\epsilon\ne B$ gives trivial diagonal component for $\delta_\chi$. If $B\epsilon=B$, no diagonal component lies in $K$. The actual carry scalar $\zeta_{\mathrm{car}}$ admits an $\mathcal H_\ell$-fixed $f$th root $\alpha_{\mathrm{car}}\in\mu_{\operatorname{ord}_\ell(r)}$. Its $a_1$-primary components are trivial for primes $a_1\nmid d$.
\item[(ii)] For odd test-field prime $a_0$, one has $a_0\nmid e\ell$ and $(\delta_\chi)_{a_0}=1$. For $a_0=r$ and $a_0\ne r$, retain actual common source/local models.
\end{itemize}
\end{lemma}
\begin{proof}
(i) $L_\chi$ supports comparing the block map with $\mathcal M_{\mathrm{mix}}$. Split their common factor on $K$ by the same cochain. Thus $\delta_\chi\in\Irr(K)$ measures their extension-label difference. If $B\epsilon\ne B$, the ordered choice of $B,B\epsilon$ makes the diagonal part trivial. If $B\epsilon=B$, no diagonal part lies in $K$. Thus $\delta_\chi$ only has field component. Common splitting $\omega$ serves both cyclic-field endpoints. For $L_\chi$, ordinary models may have nontrivial factor $\alpha_{\mathrm{proj}}$.

Now choose $\alpha_{\mathrm{car}}\in\mu_{\operatorname{ord}_\ell(r)}$ with trivial $a_1$-primary components for primes $a_1\nmid d$. Its $f$th power is the required $\zeta_{\mathrm{car}}$, and it is $\mathcal H_\ell$-fixed. Moreover, core operators for $B$ and normalizer/Clifford cochains $\mathcal C$ are common.

(ii) For odd prime $a_0$ in the test field layer, $a_0\nmid e\ell$. If $a_0\ne r$, inversion on $a_0$-primary roots fixes framing and parent $2$-roots. It also fixes color values $\mathcal V$ and quadratic Gauss fields $\mathcal Q$. Thus the Euler/Hom comparison $\mathcal T$ is unchanged. Center/Brauer naturality gives $\delta_{a_0}=\delta_{a_0}^{-1}$, and oddness of $a_0$ makes this primary difference trivial.

For $a_0=r$, noncommon quadratic Gauss signs arise at $r$, with diagonal $2$-returns and shared normalized signs $\epsilon_{\mathrm{tw}}$ of self-twists. Remove $Z_i$, the common primary line, from $L_i$ of nonzero linear/unitary involution type. $\xi_i^{\mathrm{odd}}$ is the unique rational extension for $L_i$ over the odd field. Moreover, on $L_i$, graph restoration retains $2$-root sign. The residual affine line $\theta$ is needed only at actual canonical $I_{\mathrm{can}}$. Its unique $2$-primary extension $\widehat\theta$ fixes each covering block $\widehat B$ on the odd field layer via $\mathcal F$, the Fong--Reynolds corner functor. Then $\mathcal F$ cancels in signed mixed/block identities. $\lambda_{\mathrm{diff}}$ is the remaining quotient character, both $2$-primary and $r$-primary, hence trivial.
\end{proof}

\begin{lemma}\label{lem:B-case1-two-primary-difference} For remaining $2$-part of field inertia, use Lemma~\ref{lem:B-case1-odd-field-difference}. $d$ is odd and $q=r^f$ is square. Let $\delta_2$ be the two-primary difference and $k$ as in Lemma~\ref{lem:B-case1-field-diagonal-dade}.
\begin{itemize}
\item[(i)] Then one has $\delta_2=\delta_2^{-1}$ and $\delta_2^2=1$. Moreover, common cochains and matrices on $K$ are retained.
\item[(ii)] For fixed field generator $g$, put $\Delta(g)=\zeta_{2^{k+1}}$ if $\delta_2\ne1$ and $\Delta(g)=1$ otherwise. The resulting $\Delta$ is $\mathcal H_\ell$-fixed and restricts to $\delta_2$. For each diagonal--field graph $J$, use $\Delta$, trivial on diagonal $D_{\mathrm{out}}$ and odd $O_{\mathrm{out}}$ parts.
\end{itemize}
\end{lemma}
\begin{proof} (1) Only the field $2$-part can remain, with odd $d$. Then $2\mid f$ and $q$ is square. Thus the square is $1$ in the active calculation \eqref{eq:B-case1-raw-self-twist-square}, so take $a_A=1$. Inversion of $2$-power roots fixes $\mathcal N$, positive square-root flag normalization, and $\mu_{2e}$ relative model, since $e$ is odd. On $B$, parent and residual support agree. Hence $\alpha_{k,l}$ ratio changes are common. Over square $q^e$, nonzero factors are linear. Rational $q^e$ flags and field data match on $E_g,E_l$, the two sides. Moreover, graph restoration $\Gamma$ matches, as do determinant $M_{\det}$, color $M_{\mathrm{col}}$ and possible parent-exchange matrices $M_{\mathrm{par}}$. The coefficient comparison gives $\delta_2=\delta_2^{-1}$, hence $\delta_2^2=1$, keeping the common cochains.

(ii) By \eqref{eq:B-case1-field-two-test}, lift $\delta_2$ to full field quotient $C_{\mathrm{fld}}$. For fixed generator $g$ of $C_{\mathrm{fld}}$, take $\Delta(g)=\zeta_{2^{k+1}}$ when the difference is nontrivial and $\Delta(g)=1$ otherwise. $\Delta$ is trivial on $D_{\mathrm{out}}$ and $O_{\mathrm{out}}$. If $k=0$, the required root is $-1$. The line $\Delta$ is $\mathcal H_\ell$-fixed and restricts to $\delta_2$. Choose it once on $L_\chi$ and restrict it to each graph $J$ of diagonal--field type. Thus $g$ and label traverse the joint orbit.
\end{proof}

\begin{lemma}\label{lem:B-case1-common-pair-labels}
$\mathcal P_{\mathrm{mix}}$ is the mixed central pair. For $\delta_\chi$, retain Lemma~\ref{lem:B-case1-odd-field-difference} hypotheses and notation, with $\Delta$ correction from Lemma~\ref{lem:B-case1-two-primary-difference} when required. Suppose $L$ is its abelian ordinary quotient, with $K$ as ramification subgroup. For $K$, fixed models share invariant labels $\lambda$ globally and locally. Their upper blocks $B^+,b^+$ are identified with actual defect $D$. Moreover, $\chi_K,\psi_K$ are invariant. Choose a common factor $\alpha$ inflated from $L/K$ for their models. A cochain change $\upsilon$ transports both mixed functions $f_g,f_l$ and all inverse-factor modules $\mathcal U$ together.
\end{lemma}
\begin{proof}
For $L$, choose canonical extendible $\chi_*$, with unequal ordered parent for $B\epsilon\ne B$ and distinct linear relative labels for $B\epsilon=B$. Its full-inertia extension $\widehat\chi_*$ labels covering blocks on $K$. Quotient-line twists $\mathcal X$ form a common $\Irr(K)$-torsor. Each base character $\rho$ has a unique extension per label $\lambda$ by Dade-fullness. Since $L$ is abelian, both $\widehat\chi_*$ and lines $\mathcal X$ are invariant under full ordinary inertia $I$. Thus each label $\lambda$ is invariant under $I$, including field $\ell$-part. The nonzero projected restriction $m\,d_1(\widehat\lambda)$ and field correction $\Delta$ identify fixed global/source labels $\lambda$. Their common actual defect is $D$, so Brauer correspondence identifies upper blocks $B^+,b^+$ with labels $\lambda$.

For ordinary inertia element $g$, the conjugate $\chi_K^g$ has the same base character $\chi$ and label $\lambda$. Uniqueness gives $\chi_K^g=\chi_K$, and likewise for $\psi_K$. Choose common root-of-unity cochain $\omega$ for both models, with factor $\alpha$ inflated from $L/K$. Then their ordinary restrictions to $K$ preimages are $\chi_K,\psi_K$. Moreover, a cochain change $\upsilon$ carries $f_g,f_l$, both mixed functions, and $\mathcal U$, all inverse-factor modules, together.
\end{proof}

\begin{lemma}\label{lem:B-case1-all-intermediate-coefficients}
For $\mathcal P_{\mathrm{mix}}$ of Lemma~\ref{lem:B-case1-common-pair-labels}, let $J$ be any ordinary intermediate group. Put $L_J=J/N$, $K_J=K\cap L_J$, and let $\Xi$ be any irreducible inverse-$\alpha$ coefficient. Then both models yield matching $K_J$ labels for $\Xi$. For $\Xi$, the induced-block identity holds, including $\dim\Xi>1$. It covers field $\ell$ direction and slanted $J$.
\end{lemma}
\begin{proof}
For any $J$, put $L_J=J/N$ and $K_J=K\cap L_J$ in global notation. For inverse-$\alpha$ coefficient $\Xi$, $K_J$ acts centrally in projective action $\Xi$, and $\alpha$ inflates trivially there. Schur's lemma gives \refstepcounter{equation}\label{eq:B-case1-all-projective-coefficients}$\Xi(k)=\lambda_\Xi(k)I\ (k\in K_J), \lambda_\Xi\in\Irr(K_J).$ Thus global/local modules tensor $\Xi$ and acquire $\lambda_\Xi$ on $K_J$. The label $\lambda_\Xi$ determines upper blocks. Actual defect $D$ and the contained ordinary defect normalizer $N_{\mathrm{def}}$ induce block identity by Brauer correspondence.

$\Xi$ need not be one-dimensional, as $X^2=Y^2=I$ and $XY=-YX$ can occur in a nontrivial $2$-factor of diagonal--field type. For $\dim\Xi=2$, \eqref{eq:B-case1-all-projective-coefficients} applies and uses common scalar $\lambda_\Xi$. For field $\ell$-direction, labels first remain invariant under $I_\ell$. Then normal-$\ell$ block covering is unique. $I_\ell$-stability gives step one, and normal-$\ell$ covering gives the second. Thus $\mathcal P_{\mathrm{mix}}$ handles every ordinary $J$ and inverse-factor $\Xi$, including slanted subgroups.
\end{proof}

\begin{proof}
For Proposition~\ref{prop:B-case1-ordered-parent-pair}, use $\Theta_{\Sigma_0,\Sigma_1}$. Lemma~\ref{lem:B-case1-ordered-parent-field} retains arbitrary cores $(c_0,c_1)$, roots $\alpha_{k,l}$ and actual Lang returns $gF_r^u(g)^{-1}$. By Lemma~\ref{lem:B-case1-active-parent-carry}, $\epsilon_A$ gives the criterion and actual carry $z_{\mathrm{car}}$. For equal labels, Lemma~\ref{lem:B-case1-self-twist-branches} gives $J_A$ with canonical mixed branch comparison. For $t\ne0$, Lemma~\ref{lem:B-case1-primary-source-transport} supplies actual Levi $K_t$ and common $Q$ source transport. By Lemma~\ref{lem:B-case1-primary-spinor-diagonal}, diagonal $d_0$ and spinor branch operators retain actual $\mathcal P_{\mathrm{mix}}$ action.

For $K_M,K_F$, Lemma~\ref{lem:B-case1-field-diagonal-dade} gives Dade images via $C_*$ and test orders. For $L_\chi$, Lemma~\ref{lem:B-case1-inertia-block-anchors} gives anchors $\chi_*,\psi_*$. By Lemmas~\ref{lem:B-case1-field-test-block-anchors} and~\ref{lem:B-case1-field-test-label-gluing}, field anchors and $\Irr(K)$ labels glue. For $\delta_\chi$, Lemma~\ref{lem:B-case1-odd-field-difference} gives $\delta_{a_0}=1$ for odd $a_0$. Lemma~\ref{lem:B-case1-two-primary-difference} gives its two-primary correction $\Delta$. Consequently, Lemma~\ref{lem:B-case1-common-pair-labels} gives models sharing $\alpha$ and invariant $K$ labels. For each ordinary intermediate $J$ and inverse-factor $\Xi$, Lemma~\ref{lem:B-case1-all-intermediate-coefficients} gives the block relation for $\mathcal P_{\mathrm{mix}}$.
\end{proof}

\begin{proposition}\label{prop:B-Jordan-ranktwo-source-pairs}
The case-$1$ construction handles empty factors via rank-$0$ symbol. For odd characteristic $r$, nonisolated parameters use proper Levi $L_0$ and Jordan/Brauer square \eqref{eq:B-odd-full-centralizer-Jordan-square} to transport $\mathcal P_{\mathrm{src}}$, the preceding source pairs, to $N_G(D)$, retaining component $\pi_0$ and central-kernel returns. $B_2$ field and exceptional graph--field constructions $\mathcal T_{B_2}$ retain the cusp root $\alpha$ in \eqref{eq:B2-cuspidal-actual-field-root}. For every ordinary intermediate group $J$ and coefficient $\Xi$, the mixed pair $\mathcal P_{\mathrm{mix}}$ gives the relation. For $q=2$, Theorem~\ref{thm:family-alternating} treats the small derived group.
\end{proposition}
\begin{lemma}\label{lem:B-Jordan-case1-boundary}
$q$ is odd and $\ell\nmid q$ is an odd prime. Moreover, case-$1$ includes the empty-factor boundary. Its $B_n(q)$ covers satisfy the relation for cores $\kappa$ of arbitrary type and arbitrary weights $w$, height-zero colors $\mathcal C_0$ and relative labels $\eta$, including nonabelian defect $D$.
\end{lemma}
\begin{proof}
For global and source models $E_g,E_l$, the full block relation at $N_G(D)$ uses $\mathcal R_{\mathrm{tor}}$, entire toral-source relation of Lemma~\ref{lem:B-toral-whole-source-endpoint}. $A$ is the action-image pullback carrying $\alpha$, the common factor, cochains $\omega$, centralizer scalars $\zeta$ and coefficient spaces $V$. Moreover, inflation from $S$ to $z=+1$ Spin fiber uses common $\ell'$ central Brauer/kernel square.

Boundary $y=\pm I$ uses the trivial rank-$0$ symbol and $u=0$ or $v=0$ in the ordered parent. Since $B\epsilon\ne B$, parent $\Theta_{\mathrm{uni}}$ has no equal-label self-twist. $\Theta_{\mathrm{uni}}$ is the unipotent HC/GGGR model. $d$ odd preserves its support, whereas even $d$ fixes $\mu_{2f_2}$ roots. At $1$, use empty-factor parent construction. Nonidentity $s$ quasi-isolated classification is unused at $1$. Thus $B$ unipotent blocks are included. $w=0$ has defect-zero identity system.

For $\ell\nmid q$ odd, case-$1$ handles arbitrary cores $\kappa$ and weights $w$ for usual B covers. It includes $\mathcal C_0$ height-zero colors, relative labels $\eta$ and nonabelian defect $D$. With cases 2 and 3, the $G$ relation covers all isolated types. However, $s$ nonisolated blocks and characteristic-$2$ exceptional graph--field $B_2$ action remain separate in assembly.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-component-levi}
$q$ is odd and $\ell$ is an odd prime with $\ell\nmid q$. For $G=\operatorname{Spin}_{2n+1}(q)$, let $s\in\mathrm{PSp}_{2n}^{F}$ be semisimple of $\ell'$-order. For minimal dual Levi $L^*=C_{G^*}(Z^\circ(C_{G^*}^\circ(s)))$, put $L=\mathbf L^F$ and $N=N_G(\mathbf L,e_s^L)$. Then $A_{G^*}(s)$ embeds in $\{1,-1\}$, and $N/L$ is trivial or of order $2$. Disconnected $C_{G^*}(s)$ alone does not force nontrivial $N/L$.
\end{lemma}
\begin{proof}
Choose a geometric symplectic lift $y$ of $s$. Since $F(s)=s$, one has $F(y)=\delta y$ for $\delta\in\{1,-1\}$. Thus $y$ need not be $F$-fixed. A lift of $g\in C_{G^*}(s)$ satisfies $gyg^{-1}=c(g)y$ with $c(g)\in\{1,-1\}$. The kernel of $c$ is the image $\overline C_y$ of the connected symplectic centralizer of $y$. Consequently $A_{G^*}(s)$ embeds in $\{1,-1\}$.

The minimal Levi is $L^*=C_{G^*}(Z^\circ(C_{G^*}^\circ(s)))$. Every element of $C_{G^*}(s)$ normalizes $C_{G^*}^\circ(s)$ and its connected center, hence normalizes $L^*$. For the actual dual Levi $\mathbf L\leq\mathbf G$, put $L=\mathbf L^F$ and $N=N_G(\mathbf L,e_s^L)$. The relative dual identification gives $N/L\leq A_{G^*}(s)$, so $N/L$ is trivial or of order $2$. A component may already lie in $L^*$, so disconnected $C_{G^*}(s)$ alone does not force nontrivial $N/L$. For nonisolated $s$, use proper Levi $L^*$, whereas isolated $s$ and $s=1$ use the preceding systems.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-eigenvalue-packets}
For $s$, use Lemma~\ref{lem:B-Jordan-component-levi} setting. Take $y$ as geometric symplectic lift, with $F(y)=\delta y$, $\delta\in\{1,-1\}$, and eigenspaces $V_{\pm1}$. The residual B factor $H_0$ of the minimal Levi lies on $V_1\perp V_{-1}$, with isolated or identity parameter. Other $\lambda$ packets, moreover, are reciprocal and yield $L_i$, linear/unitary factors. A component $a$ may permute $\lambda$ packets or act on $L_i$ by graph or inverse-transpose. $H_0$ retains root-preserving action.
\end{lemma}
\begin{proof}
Indeed, $V_0=V_1\perp V_{-1}$ is kept $F$-stable in natural symplectic space. Either $V_1$ or $V_{-1}$ may vanish, and $\delta=-1$ can interchange the two summands. Moreover, $T=Z^\circ(C_{G^*}^\circ(s))$ acts trivially on $V_0$, so minimal Levi contains $\operatorname{Sp}(V_0)$. Its primal dual $H_0$ is B-type, with parameter $s_0$ isolated or identity. Other $\lambda$ eigenvalues form reciprocal packets, with $F$ acting as $\lambda\mapsto\delta\lambda^q$. Hence rational linear/unitary factors $L_i$ have scalar semisimple labels.

A component $a$ carrying $y$ to $-y$ permutes the packets. When $-\lambda=\lambda^{-1}$, $L_i$ may carry graph/inverse-transpose. However, $H_0$ action preserves roots. The exceptional $B_2$ graph action at $q$ even lies outside odd-characteristic construction.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-Levi-sign-quotient}
Retain the packet setting of Lemma~\ref{lem:B-Jordan-eigenvalue-packets}, with common global central involution $z$. The finite Levi has the sign-kernel description \eqref{eq:B-general-Levi-sign-kernel}. Its subgroup $L_0$ is normal in the required ambient and $N/L_0$ is a two-group. Every odd-$\ell$ subgroup of $N$ lies in $L_0$, and with one packet $L=L_0$.
\end{lemma}
\begin{proof}
Take the connected geometric Spin preimage $X_i$ of each
complete Frobenius packet in the orthogonal model, and
the residual $\operatorname{Spin}_{2a+1}$ factor when
it exists. These factors commute and meet in the common
global center $\langle z\rangle$. The kernel of their
geometric multiplication is
\(W=\{(z_1,\ldots,z_k)\mid z_i\in\langle z\rangle,
                                  \prod_i z_i=1\}.\)
For each $X_i$ set
\[
 \widehat X_i=\{x\in X_i\mid F(x)x^{-1}\in\langle z\rangle\},
 \;\delta_i(x)=F(x)x^{-1},\; X_i^0=X_i^F.
\]
Since $z$ is central and $F$-fixed, each $\delta_i$ is a
homomorphism. The fixed product has the finite description
\begin{equation}\label{eq:B-general-Levi-sign-kernel}
 L=\{(x_i)\in\prod_i\widehat X_i\mid \prod_i\delta_i(x_i)=1\}/W,
 \; L_0=\operatorname{im}\bigl(\prod_iX_i^0\bigr)\unlhd L.
\end{equation}
Indeed, write an $F$-fixed element of $L$ as a
geometric product $\prod_i x_i$. Its factorwise returns
lie in the common two-center and their product is one.
Conversely, a tuple satisfying this sign condition gives
an $F$-fixed product. Two lifts give the same product
precisely when their quotient lies in $W$. Hence
$L/L_0$ is elementary two-primary, several packets can
give order greater than two.

The actual component, field and diagonal maps permute
the factors and fix $z$, so $L_0$ is normal in the
required ambient. The quotient $N/L_0$ is a two-group
because both $N/L$ and $L/L_0$ are two-groups.
Consequently every odd-$\ell$ subgroup of $N$ lies in
$L_0$. If the residual rank is zero, omit that factor
without adding a virtual $B_0$ center. With one packet,
the sign condition in
\eqref{eq:B-general-Levi-sign-kernel} gives $L=L_0$.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-quadratic-packet-line}
Retain the setting of Lemma~\ref{lem:B-Jordan-Levi-sign-quotient}. For an active packet with orthogonal image $X=\mathrm{GL}_m(Q_i)$ or $\mathrm{GU}_m(Q_i)$, its finite preimage $A_i^0$ has the exact sequence \eqref{eq:B-general-Levi-quadratic-packet}. There is a two-primary line $\lambda_i$ on $A_i^0$ with $\lambda_i(z)=-1$. The relevant abelian quotient need not be cyclic.
\end{lemma}
\begin{proof}
For an active packet, let the orthogonal image be
$X=\mathrm{GL}_m(Q_i)$ or $\mathrm{GU}_m(Q_i)$. Its
finite preimage has the exact sequence
\begin{equation}\label{eq:B-general-Levi-quadratic-packet}
 1\longrightarrow\langle z\rangle\longrightarrow A_i^0
 \longrightarrow H_i\longrightarrow1,
 \; H_i=\ker\kappa_i,\;
 \kappa_i(g)=\det(g)^{(Q_i-\varepsilon_i)/2},
\end{equation}
where $\varepsilon_i=1$ in the linear case and $-1$ in
the unitary case. The character $\kappa_i$ is the actual
quadratic spinor-norm determinant, including the field
norm. The algebraic derived factor maps injectively to
the corresponding special linear or unitary group and
does not contain $z$. Thus the finite abelian quotient
by its fixed derived subgroup detects $z$. Choose a
two-primary line $\lambda_i$ with $\lambda_i(z)=-1$.
This choice does not require the quotient to be cyclic.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-central-sectors}
Retain the setting of Lemma~\ref{lem:B-Jordan-quadratic-packet-line}. For each central value $\zeta\in\{1,-1\}$, removing $\lambda_i^{\epsilon(\zeta)}$, where $\epsilon(1)=0$ and $\epsilon(-1)=1$, descends the character to $H_i$, preserving blocks, height and actual defects. Mixed packet maps transport the quotient lines through the existing determinant-twist family.
\end{lemma}
\begin{proof}
For a sector of central value $\zeta\in\{1,-1\}$, put
$\epsilon(1)=0$ and $\epsilon(-1)=1$. Removing
$\lambda_i^{\epsilon(\zeta)}$ gives a character with
$z$ in its kernel, so it descends to $H_i$ through
\eqref{eq:B-general-Levi-quadratic-packet}. The
prime-to-$\ell$ twist preserves blocks, height and
actual defects. For a mixed packet map $h$, the quotient
$\lambda_j^h/\lambda_i$ kills both $z$ and the derived
subgroup. It is a determinant line of $H_i$ and is
transported with the existing determinant-twist family.
The individual $\lambda_i$ need not be fixed by $h$.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-determinant-corner}
Let $H=\ker\kappa$ have index two in a linear or unitary group $X$, and let $D$ be an odd-$\ell$ subgroup of $X$. Then $D\leq H$ and $N_H(D)=H\cap N_X(D)$. For the scalar semisimple/unipotent family, the type-$A$ determinant-transvection system supplies the corresponding common global and local corner systems for $H$, including ordinary overgroups and quotient coefficients.
\end{lemma}
\begin{proof}
For $H=\ker\kappa$ of index two in a linear or unitary
$X$, every odd-$\ell$ subgroup $D$ lies in $H$, and
$N_H(D)=H\cap N_X(D)$. The required family is the scalar
semisimple/unipotent family. Use its type-$A$ system in
the determinant-transvection ambient, restricted to the
two-direction. Take $Z_{\mathrm{aux}}=C_2$, $T=C_2$,
$R=Z_{\mathrm{aux}}\times T$ and
\(H_X=(Z_{\mathrm{aux}}\times X)\rtimes T,
 \; t(z,x)=(z\kappa(x),x).\)
For a faithful $Z_{\mathrm{aux}}$ fiber $\eta$ of $R$,
the inertia is $R\times H$ and the local inertia is
$R\times N_H(D)$. The same two-coset matrix units in
the auxiliary system give
\(\mathcal OH_Xe_{\eta^{H_X}}\cong\operatorname{Mat}_2(\mathcal OH),
 \;
 \mathcal OH_Ne_{\eta^{H_N}}\cong\operatorname{Mat}_2(\mathcal ON_H(D)).\)
The actual Brauer square retains these matrix units, and
the determinant values $\pm1$ are coefficient fixed.
For an ordinary overgroup, use the same fiber-product
ambient before taking the corner, tensoring by quotient
coefficients commutes with that corner. At period one,
retain the integer determinant degree-zero step before
taking this prime-to-$\ell$ corner. This applies the
existing determinant-transvection system to $H$, rather
than assuming that one parent restricts with all the
required properties.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-inflated-packet-models}
Retain Lemmas~\ref{lem:B-Jordan-quadratic-packet-line}--\ref{lem:B-Jordan-determinant-corner}. Inflating the common models to $A_i^0$ and tensoring the common line $\lambda_i$ gives matching models at the actual defect-normalizer endpoint, retaining mixed self-twist matrices, their squares, section factors and inverse-factor coefficients.
\end{lemma}
\begin{proof}
Inflate the common models to $A_i^0$ and tensor the same
$\lambda_i$ line and its local restriction. Let
$\overline D_i$ be the image of the actual defect $D_i$.
Its full preimage is $D_i\times\langle z\rangle$, in
which $D_i$ is the unique Sylow $\ell$-subgroup. Thus a
lift of a normalizer of $\overline D_i$ normalizes
$D_i$. Blocks and Brauer maps inflate at that same
endpoint. The mixed lines $\lambda_j^h/\lambda_i$ use
the existing self-twist matrices and their actual
squares. If an ordinary inertia affords only a projective
extension of a line, retain the section factor
$\lambda_i(k_{a,b})$ on both sides. Every inverse-factor
coefficient stays in the same corner construction.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-L0-source-pair}
Retain the notation of Lemmas~\ref{lem:B-Jordan-Levi-sign-quotient} and \ref{lem:B-Jordan-inflated-packet-models}. For a source block of $N$ with actual defect $D$, the residual B and active packet systems descend on the common central sector to a source pair $L_0\to N_{L_0}(D)$ in the component, field and diagonal environment, with actual returns and coefficient tensor retained.
\end{lemma}
\begin{proof}
For a source block of $N$, choose a constituent block in
$L_0$ with the same actual defect $D$. The quotient
$N/L_0$ is prime to $\ell$. The residual B factor uses
its isolated/identity system, and each active preimage
uses its determinant-packet system. Tensor the factors
with the same central value on every common $z$. This is
precisely the condition for $W$ in
\eqref{eq:B-general-Levi-sign-kernel} to act trivially.
The tensor product therefore descends through that
central prime-to-$\ell$ group on the chosen central
idempotent sector.

Equal-factor permutations use the same zero-one tensor
matrices on both sides. Each field or component cycle
retains its actual product and return, together with the
transported determinant line $\lambda_i$. Factors,
central scalars and mixed functions multiply in the same
order at both endpoints. Brauer maps and coefficient
tensor commute with the common central quotient, while
normalizers use the unique odd Sylow lift above. In the
actual root-preserving factor ambient, a kernel acting
trivially contributes the same central scalar. The
resulting source pair is
$L_0\to N_{L_0}(D)$ in this component, field and
diagonal environment.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-source-ascent}
Retain the source pair of Lemma~\ref{lem:B-Jordan-L0-source-pair}. Ascent through $L_0\leq L\leq N$ gives the complete source relation at the actual normalizer $N_N(D)$, retaining nonlinear coefficient spaces, component squares and field returns. The construction uses the earlier linear/unitary and smaller-rank B systems.
\end{lemma}
\begin{proof}
Use \cite[Theorem 2.19 and Corollary 2.20]{ChenHTriples}
upwards from $L_0$ through $L$ to $N$. If a constituent
block moves, first use its actual inertia and
Fong--Reynolds orbit, then the same family induction.
The new indices and coefficient degrees are two-powers,
so they are prime to $\ell$ and preserve the heights.
For the endpoint, the upper defect $Q$ given by the
ascent satisfies $Q\cap L_0=D$. Since $N/L_0$ is
prime to $\ell$, one has $Q=D$. Its normalizer lies in
the produced local group, which was chosen inside the
actual defect-normalizing ambient. The two containments
identify that local group as
\refstepcounter{equation}\label{eq:B-general-source-actual-normalizer}\(N_N(D).\)
This is the complete source relation on the family, with nonlinear coefficient spaces allowed and actual component squares and field returns retained. Its factors are the previously proved linear/unitary systems and
the smaller-rank $B$ systems, so the rank induction closes within
these families. The global Jordan square is a separate step.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-full-centralizer-square}
Retain the notation of Lemma~\ref{lem:B-Jordan-source-ascent}. Suppose the proper dual Levi $L^*$ contains $C_{G^*}(s)$ and $N_G(\mathbf L,e_s^L)=L$. For the global block $b$ and integral Jordan source $c$, the whole-block BDR complex gives the square \eqref{eq:B-odd-full-centralizer-Jordan-square} at actual defect normalizers, preserving height and common defect $D$. The full-centralizer inclusion also holds for all relevant parameters $st$.
\end{lemma}
\begin{proof}
Suppose now that the chosen proper dual Levi $L^*$
contains the full $C_{G^*}(s)$ and that
$N_G(\mathbf L,e_s^L)=L$. Let $b$ be the global block
and $c$ its integral Jordan source. Use the same
$\ell'$-series idempotent $e_s^L$ and the whole-block
BDR complex. Its global top and the diagonal-$D$ Brauer
image of the same complex provide the square
\begin{equation}\label{eq:B-odd-full-centralizer-Jordan-square}
 \begin{array}{ccc}
 \Irr_0(G,b)&\longleftrightarrow&\Irr_0(L,c)\\
 \downarrow&&\downarrow\\
 \Irr_0(N_G(D),b_D)&\longleftrightarrow&\Irr_0(N_L(D),c_D).
 \end{array}
\end{equation}
The right edge is the source relation at the actual
normalizer \eqref{eq:B-general-source-actual-normalizer}.
The horizontal degree identities preserve height and the
common defect $D$. In particular, the local top includes
induction to the actual normalizer rather than stopping
at the centralizer.

The source block contains the series $\mathcal E(L,st)$
for its relevant $\ell$-elements $t$. Since $s$ is the
coprime-order part of $st$, the full centralizers obey
$C_{G^*}(st)\leq C_{G^*}(s)\leq L^*$. Thus the
characteristic-zero component comparison satisfies its
full-centralizer hypothesis for every such $t$. The integral
complex, however, is cut by $e_s^L$ for the whole block.
It does not use a separate integral projector for $t$.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-product-variety}
Retain the full-centralizer hypotheses of Lemma~\ref{lem:B-Jordan-full-centralizer-square}. The field and inner-diagonal actions admit the stable product-radical construction on $U^m$. Its integral tuple-series BDR complex supplies the global and local tops of \eqref{eq:B-odd-full-centralizer-Jordan-square} from one object.
\end{lemma}
\begin{proof}
Let $B^\circ$ be the field-degree-zero subgroup of the
marked ordinary ambient. Under $N=L$, its inner-diagonal
lifts lie in the regular Levi and preserve a chosen
Levi radical $U$. Choose an actual field generator $a$
with $a^m=v\in B^\circ$ and an algebraic lift $\psi$
satisfying $\psi^m=K_vF$. On $\mathbf G^m$, let the
cyclic map $\tau$ move the coordinates and apply $K_v$
on the last boundary. Then $\tau^m=\operatorname{diag}K_v$.
With $\mathfrak F=\tau^{-1}\operatorname{diag}\psi$,
one has $\mathfrak F^m=\operatorname{diag}F$.

The tuple $U^m$ is stable under this action and the
diagonal-Levi lifts. Define the BDR complex directly on
the product variety with the integral tuple-series cut.
Under the displayed full-centralizer hypothesis, this
complex supplies the splendid complex and its top
Morita module. Parabolic comparison and the first
coordinate identify its global top with the one used in
\eqref{eq:B-odd-full-centralizer-Jordan-square}. Its
Brauer complex supplies the local top from the same
object. The construction uses the stable tuple $U^m$.
It does not assume an action obtained by identifying
arbitrary parabolic complexes.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-restoration-comparison}
In the setting of Lemma~\ref{lem:B-Jordan-product-variety}, coordinate restoration gives the same factor sets and comparison scalars for the global and source characters and their local counterparts, with the centralizer and field-return scalars retained.
\end{lemma}
\begin{proof}
On each ordinary right-source isotypic component, use
the coordinate restoration of
\cite[Proposition 4.41]{GMdraft}. For a joint stabilizer
$h=(b,\sigma)$, the coordinate corrections retain the
last $K_v$ boundary dictated by $a^m=v$. Before applying
character projectors, the Euler trace is integral. The
full-centralizer inclusion for $st$ supplies the
parabolic comparison after coefficient transport. The
global and source characters are related through the
same multiplicity-one top component, and the local pair
uses its Brauer counterpart. The invariant Hom
construction therefore gives
\(\alpha_\chi=\alpha_\theta=\alpha_\beta=\alpha_\psi,
 \;\mu_h(\chi)=\mu_h(\theta)=\mu_h(\beta)=\mu_h(\psi),\)
The centralizer and field-return scalars are the same
in these comparisons. All colors use components of the
same integral block model, with no independent choice of
ordinary and coefficient extensions.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-regular-diagonal-layers}
In the setting of Lemma~\ref{lem:B-Jordan-product-variety}, the odd-primary regular central factor splits field-stably, retaining the Spin two-center. Every intermediate subgroup $I$ in the resulting regular-diagonal/field ambient has a normal layer $I_0$ with $I/I_0$ an $\ell$-group, including diagonal--field graph subgroups.
\end{lemma}
\begin{proof}
For the regular embedding, the norm on central scalars
satisfies $\nu(c)=c^2$. Squaring is an automorphism of
the odd-primary central subgroup, so the common regular
central factor splits as
\(\widetilde G^F=Z_\ell\times\widetilde G^0,\;
 G\leq\widetilde G^0,\;\widetilde G^0/G
                         \text{ cyclic of }\ell'\text{ order}.\)
The splitting is field stable and retains the Spin
two-center. In the resulting regular-diagonal/field
ambient, the outer quotient has a normal Hall $\ell'$
subgroup and cyclic $\ell$ quotient. Every intermediate
group $I$ inherits a normal layer $I_0$ with
$I/I_0$ an $\ell$-group. This includes the
diagonal--field graph subgroups.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-layered-block-identity}
Retain Lemmas~\ref{lem:B-Jordan-full-centralizer-square}--\ref{lem:B-Jordan-regular-diagonal-layers}. On every intermediate subgroup $I$, the product-variety complex and its Brauer square transport the source block identity to the same mixed global/local models, for inverse-factor coefficients of arbitrary dimension. The construction retains constituent block orbits and uses unique normal-$\ell$ covering above $I_0$.
\end{lemma}
\begin{proof}
The product-variety complex has its genuine action on
this marked environment. At the $I_0$ layer, average the
inverse and evaluation homotopies over the
prime-to-$\ell$ quotient. The extension introduces no
new $\ell$ vertices, so the resulting complex is
splendid on that layer. Its actual Brauer square supplies
the Harris--Kn\"orr compatibility of the horizontal
functors in \eqref{eq:B-odd-full-centralizer-Jordan-square}.

Use a simultaneous cochain for the common factor on the
$\ell'$ layer, with scalar cover in prime-to-$\ell$
roots. Every inverse-factor coefficient $\Xi$ then
becomes an ordinary module on the same finite central
cover. Its dimension is unrestricted. The extended
functor and its Brauer square commute with tensoring by
this common $\Xi$. Consequently the source block identity
passes to the same global/local models that carry the
mixed comparison.

For an upper coefficient, restrict to $I_0$ and retain
all constituents and their block orbits. The matched
identities are compatible with conjugacy and inertia.
Since $I/I_0$ is an $\ell$-group, unique covering over
the invariant block orbit lifts the square to $I$. This
also covers reducible coefficient restrictions. Restore
the common $Z_\ell$ direction using its same scalar
models and unique block covering, and pull back the
actual action image on both sides. The extended splendid
argument is used only on the Hall $\ell'$ layers. A
component in $N\setminus L$ may fail to preserve $U$
and requires the separate construction below.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-component-native-action}
Retain the setting of Lemma~\ref{lem:B-Jordan-source-ascent} and suppose $N/L=C_2$. The cited stable-Levi construction supplies the native global/source field and diagonal Morita actions, with the actual norm return. Its regular free-corner construction retains the relation $R(n)^2=R(n^2)$ and the local corner is the Brauer image.
\end{lemma}
\begin{proof}
Suppose now that $N/L=C_2$. Apply \cite[Theorem 4.2]{RuhstorferQuasiIsolatedBlocks}, whose
odd-$q$ B-type range includes the usual ranks $n\geq2$.
It supplies a stable-Levi Frobenius and the native
global/source field and diagonal Morita actions. The
norm return may lie in $L$ or generate $N/L$. In the
latter case retain the actual cyclic extension of the
component by the field action. The associated top and
local actions are those of its Lemmas 3.5--3.6 and 2.2.
The regular diagonal action satisfies the required
prime-to-$\ell$ condition because $H^1(F,Z(G))$ has order at
most two. For the joint coefficient comparison, use the
raw opposite operator in \eqref{eq:B-split-component-raw-opposite}
and, in the unitary component, the retained central Frobenius
unit in \eqref{eq:B-unitary-component-central-Frobenius-unit}.
The following calculations compare these actual operators on
the global and local block cuts.

In the regular Levi, use the free component orbit
$e,{}^ne$ of \cite[Section 1.8]{RuhstorferQuasiIsolatedBlocks},
with $e\,{}^ne=0$ and stabilizer the regular Levi. The
native extended top is induced from its $e$ corner to
the regular source normalizer, and the local corner is
its Brauer image. A source character has a unique
regular-Levi constituent in this corner. Right induction
with representatives $1,n$ retains the actual relation
$R(n)^2=R(n^2)$. The idempotent $e$ is a regular-Levi
corner, not a Spin-Levi block idempotent.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-component-sign}
Retain the component setting of Lemma~\ref{lem:B-Jordan-component-native-action}. The norm grading $D_\kappa$ and the corner difference $S$ satisfy $D_\kappa^2=1$ and $SD_\kappa=-D_\kappa S$. For a marked restored packet the mixed comparison acts on $D_\kappa$ by a sign $\epsilon_h$, equality of global and local signs suffices for cancellation through the sign-natural source pair.
\end{lemma}
\begin{proof}
Measure the component sign in the same norm family.
The grading operator $D_\kappa$ of the regular quadratic
norm line $\kappa$ exchanges the two corners and has
square one. Put $S=e-{}^ne$. Then
$SD_\kappa=-D_\kappa S$. The actual component $n$ has
norm one, and its matrix is distinct from this difference
projector. On a marked restored packet, the mixed
comparison satisfies
$T_hD_\kappa T_h^{-1}=\epsilon_hD_\kappa$ for
$\epsilon_h\in\{1,-1\}$.

Changing the ordinary component extension by the
nontrivial character of $N/L$ does not by itself remove
$\epsilon_h$. The required comparison is equality of
the global and local signs on corresponding packets.
Their common sign may be nontrivial. Indeed, the source pair
commutes naturally with sign tensor, allowing that common
sign to cancel along the two horizontal arrows.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-four-eigenvalue-rows}
For the remaining quasi-isolated parameters of \cite[Lemma 6.12(ii)]{Feitdraft}, the minimal Levi has root type $B_{2a}\times A_{b-1}$, $a\geq0$, $b>0$. Its linear and unitary rational rows are determined by the sign in $F(y)=\delta y$ and $q\bmod4$ as in the proof. In the linear rows the class-two radical has dimension $d_U=4ab+b(b+1)/2$, with the actual $n^2$ retained.
\end{lemma}
\begin{proof}
The remaining quasi-isolated parameters of
\cite[Lemma 6.12(ii)]{Feitdraft} have lift eigenvalues
$1,-1,i,-i$ with multiplicities $2a,2a,b,b$, where
$a\geq0$ and $b>0$. The minimal Levi has root type
$B_{2a}\times A_{b-1}$ and one-dimensional connected
center. Its rational structure depends on the sign in
$F(y)=\delta y$ and on $q\bmod4$, namely
\[
 \begin{array}{c|c|c}
 \delta&q\pmod4&\text{rational active packet}\\\hline
 1&1&\mathrm{GL}_b(q)\\
 1&3&\mathrm{GU}_b(q)\\
 -1&1&\mathrm{GU}_b(q)\\
 -1&3&\mathrm{GL}_b(q).
 \end{array}
\]
In either linear row, an $F$-stable parabolic $P=LU$
is exchanged with its opposite by $n\in N\setminus L$.
Its actual regular preimage retains the common Norm
kernel and source graph/self-twist matrices. The
class-two radical has coordinates
$(W\otimes V_R)\oplus\bigwedge^2W$, where
$\dim V_R=4a+1$. Thus
$d_U=\dim U=4ab+b(b+1)/2$. After an $L$-adjustment
restoring the chosen defect, the actual $n^2$ need not
be central and remains in the source word. The unitary
rows have Frobenius exchanging the two parabolics and
are handled separately below. Both constructions include
the boundary $a=0$.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-linear-fixed-codimension}
Let an odd $\ell$-group $P$ act on an $\mathbb F_q$ space $V$ with $\ell\nmid q$, and set $\Delta=\dim V-\dim V^P$. Then $q^\Delta\equiv1\pmod\ell$ and $\operatorname{ord}_\ell(q)\mid\Delta$.
\end{lemma}
\begin{proof}
The arithmetic needed in the opposite-map calculation follows
from the following orbit count. Let an odd $\ell$-group $P$
act on an $\mathbb F_q$ space $V$, with $\ell\nmid q$,
and put $\Delta=\dim V-\dim V^P$. Every nontrivial
$P$-orbit on the finite set $V$ has size divisible by
$\ell$. Counting points therefore gives
$q^{\dim V}\equiv q^{\dim V^P}\pmod\ell$. As $q$ is
a unit modulo $\ell$, it follows that
$q^\Delta\equiv1\pmod\ell$ and
$\operatorname{ord}_\ell(q)\mid\Delta$.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-hermitian-fixed-codimension}
Let an odd $\ell$-group $P$ act on a nondegenerate Hermitian $\mathbb F_{q^2}$ space $V$, with $\ell\nmid q$, and put $\Delta=\dim V-\dim V^P$ and $e_-=\operatorname{ord}_\ell(-q)$. Then $e_-\mid\Delta$ and $(-q)^\Delta\equiv1\pmod\ell$, without Sylow, abelian or faithful-action hypotheses on $P$.
\end{lemma}
\begin{proof}
For a nondegenerate Hermitian $\mathbb F_{q^2}P$ space,
put $e_-=\operatorname{ord}_\ell(-q)$. The averaging
projector for $P$ is self-adjoint, so $V^P$ is
nondegenerate and its orthogonal complement has no
trivial constituents. For a nontrivial absolute
constituent, choose a central element of order $\ell$
in its faithful quotient. Its scalar has order $\ell$.
Comparing this scalar under coefficient
$q^2$-Frobenius shows that its orbit length is divisible
by $e_-/(e_-,2)$.

Hermitian contragredience sends the scalar to its
$-q$-power. If $e_-$ is even, a fixed
$q^2$-Frobenius orbit would imply
$(-q)^{2k-1}\equiv1\pmod\ell$ for some $k$, contrary
to the even order $e_-$. Such orbits therefore occur in
pairs with equal multiplicity. If $e_-$ is odd, each
orbit length is already divisible by $e_-$. In either
case $e_-\mid\Delta$ and $(-q)^\Delta\equiv1\pmod\ell$.
No Sylow, abelian or faithful-action assumption on $P$
is used.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-residue-one-root}
Let $Q=\pm q$ be a specified signed unit and let $\Delta$ satisfy $Q^\Delta\equiv1\pmod\ell$. There is a unique residue-one root $\beta$ with $\beta^2=Q^\Delta$, and it is $\mathcal H_\ell$-fixed. Products, inverses and packet permutations retain this residue-one choice.
\end{lemma}
\begin{proof}
For an explicitly identified signed unit $Q=\pm q$,
Hensel lifting gives the unique root $\beta$ satisfying
$\beta^2=Q^\Delta$ and $\beta\equiv1\pmod\ell$. This
root is fixed by $\mathcal H_\ell$. Products, inverses
and packet permutations use the same residue-one
choice. In odd characteristic the class-two radical
coordinates identify the fixed radical with the fixed
coordinate space, so the linear assertion applies in the
split case. This arithmetic alone does not determine an
arbitrary nonsplit Deligne--Lusztig return.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-raw-opposite-compositions}
In a split row of Lemma~\ref{lem:B-Jordan-four-eigenvalue-rows}, let $J$ be the actual source map for the component $n$, so $J^2=R(n^2)$. The global raw opposite kernels satisfy \eqref{eq:B-split-component-raw-opposite}. The corresponding local composition is $q^{d_D}I$, where $d_D=\dim\operatorname{Lie}(U)^D$, with the same $n^2$ return.
\end{lemma}
\begin{proof}
In a regular free corner, let $J$ be the actual source
map for $n$, carrying its graph, determinant, Spin
self-twist and field data. Thus $J^2=R(n^2)$. For the
raw opposite kernels $A_+,A_-$ between the $P$ and
$P^-$ induction models, use the coefficient-at-identity
calculation of \cite[Section 4]{GMdraft}. Returning an
opposite coordinate to $P$ forces that coordinate to
be one. Each of the remaining $q^{d_U}$ elements gives
the same source return. With the true inverse $n^{-1}$,
the return factor is $R(n^2)^{-1}J^2=I$. Therefore
\refstepcounter{equation}\label{eq:B-split-component-raw-opposite}\(A_-A_+=A_+A_-=q^{d_U}I.\)
In a convention retaining $R(n^2)$ in the kernel square,
the same matrix remains on both endpoints until the
comparison. The ordinary induction statement in the
regular corner uses the full-centralizer inclusion and
includes the primary $t$ labels in the whole block. No
integral projector for $t$ is used.

When the component lies in the packet inertia, choose
the actual $n$ normalizing its defect. Otherwise use the
existing source orbit induction. In the disconnected
centralizer, the same calculation uses $C_U(D)$, with
$|C_U(D)|=q^{d_D}$ and
$d_D=\dim\operatorname{Lie}(U)^D$. The local composition
is $q^{d_D}I$ with the same $n^2$ return. First make
this calculation in the centralizer, then apply the
actual block cuts and normalizer induction.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-split-component-sign}
In the split setting of Lemma~\ref{lem:B-Jordan-raw-opposite-compositions}, the residue-one normalization gives $\epsilon_h^{\mathrm{global}}=\epsilon_h^{\mathrm{local}}$ for the joint comparison, and the common sign cancels through the sign-natural source pair and Hom construction.
\end{lemma}
\begin{proof}
The ratio of the two normalizations is the root $\beta$
with $\beta^2=q^{d_U-d_D}$ and
$\beta\equiv1\pmod\ell$. The fixed-codimension argument
makes $\beta$ $\mathcal H_\ell$-fixed. The remaining raw
factors belong to the common $J$ model. Whether a joint
element fixes or exchanges the two parabolics, the same
inverse kernels and actual field return give
$\epsilon_h^{\mathrm{global}}=
\epsilon_h^{\mathrm{local}}$. This common sign cancels
through the sign-natural source pair and its Hom
construction.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-split-local-module}
In the split rows, the whole-block Jordan bimodule and its native right-$N$ extension are $\ell$-permutation modules with the same diagonal-$D$ block vertices. Their actual $\Delta D$ Brauer summand, block cuts and normalizer induction give the local extension using the same ordinary and mixed comparison pair.
\end{lemma}
\begin{proof}
For $F$-stable $P$, the base Jordan bimodule is the
whole-block summand of $\mathcal O[G/U^F]$. Since
$|U^F|$ is an $\mathcal O$-unit, this is an
$\ell$-permutation module concentrated in degree zero.
Its native right-$N$ Morita extension is a direct
summand of its induction from $G\times L^{\mathrm{opp}}$
to $G\times N^{\mathrm{opp}}$. Indeed, averaging over the index
two splits the extension counit. The extended module is
therefore an $\ell$-permutation module, with no new
quotient $\ell$-vertices and the same diagonal-$D$
block vertices. This argument applies to the split
rows with $F$-stable $U$.

Define the local module using the actual $\Delta D$
Brauer summand of this extension, the prescribed
idempotents and normalizer induction. Its integral
$\ell$-permutation lift fixes the local extension.
Brauer applied to the raw finite kernel retains the
fixed radical coordinates and the exact $n^2$. The
residue-one root $\beta$ aligns this lift with the
normalized local mixed model. Thus the ordinary and
mixed comparisons use the same pair.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-split-intermediate-blocks}
For the split rows of Lemma~\ref{lem:B-Jordan-split-local-module}, the extended Morita/Brauer square yields the block comparison for ordinary intermediate groups and arbitrary inverse-factor coefficients on the same mixed pair, including nonabelian defects.
\end{lemma}
\begin{proof}
After the common regular central-$\ell$ splitting, an
ordinary intermediate group has a normal Hall $\ell'$
layer, including its diagonal, component and field
prime-to-$\ell$ parts. The native top action gives the
fiber-product extension there. The same induction and
counit averaging gives an $\ell$-permutation summand
with unchanged vertices and the extended splendid
Morita/Brauer square. On a common finite central
$\ell'$ cover, an inverse-factor coefficient $\Xi$ is
an ordinary module of arbitrary dimension. Tensoring by
the same $\Xi$ commutes with the functor and its Brauer
square.

Restrict upper coefficients to the Hall layer and retain
all constituent and block orbits. The normal $\ell$
quotient has its unique covering block, which lifts the
comparison through the remaining layer. Restore the
common scalar direction and action-image kernel on both
sides. The resulting comparison treats the ordinary
intermediates and coefficients on the same mixed pair,
including the split rows with nonabelian $D$.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-unitary-opposite-return}
In the unitary rational rows of Lemma~\ref{lem:B-Jordan-four-eigenvalue-rows}, the two opposite radicals are $U$ and $F(U)$, with $F^2(U)=U$ and $nUn^{-1}=F(U)$. Their geometric Frobenius comparison is an invertible homotopy comparison. The raw component map retains the actual $F^2$ return and right action by $n^{-2}$.
\end{lemma}
\begin{proof}
For the two unitary rational rows, the connected-center
rank is one and the opposite radicals are $U$ and
$F(U)$. They satisfy $F^2(U)=U$ and
$nUn^{-1}=F(U)$. The geometric Frobenius comparison
$Y_U\to Y_{F(U)}$ is an equivariant universal
homeomorphism for the finite global/Levi group, and the
same holds on the relevant $\ell$-subgroup fixed
varieties. Its cone has acyclic Brauer images. The
$\ell$-permutation criterion of
\cite[Appendix A]{BonnafeDatRouquierII} gives an
invertible homotopy comparison for this particular pair
of radicals.

Example 6.9 and Remark 6.10 of
\cite{BonnafeDatRouquierII} retain the actual return.
Two Frobenius comparisons give $F^2$, generally not the
identity. The normalization there is
$R\Gamma_c(Y)[d](d/2)$, whereas
\cite[Notation 2.24]{RuhstorferJordan} uses
$R\Gamma_c(Y)[d]$. Use the latter convention here and
retain the geometric $F^2$. A change of conventions
carries the corresponding Tate factor on both sides.

Compose the Frobenius comparison with actual right
translation by $n^{-1}$ to obtain the raw component
map. Its square contains right action by the true
$n^{-2}$ and the return $F^2$. Keep the existing
regular free-corner field and norm-grading family fixed.
The remaining comparison concerns its order-two
component sign.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-unitary-central-return}
For the native $N$-extended splendid complex $C'$ in Lemma~\ref{lem:B-Jordan-unitary-opposite-return}, the actual $F^2$ acts on the selected homotopy summand as right multiplication by a unit $z_F\in Z(\mathcal ONc)^\times$ as in \eqref{eq:B-unitary-component-central-Frobenius-unit}. This unit need not be a single blockwise scalar.
\end{lemma}
\begin{proof}
Use the native $N$-extended splendid complex $C'$ with
top Morita module $M'$. Geometric $F^2$ acts on the
complex induced from the Levi and commutes with $n$,
since $n$ is rational. The selected $N$-extension
idempotent is preserved on the top. Indeed, restriction
of an irreducible $N$-module to its cyclic-index Levi
is multiplicity free. Each joint
$\chi\boxtimes\lambda^\vee$ summand has multiplicity one,
so $F^2$ is scalar there. The raw component map
interchanges its possible Levi summands and commutes
with $F^2$, giving the same scalar on both. The selected
$R(n)$ differs on these summands by the prescribed
intertwining scalars and also commutes with the return.

The specific endomorphism comparison in the proof of \cite[Lemma 1.3]{RuhstorferQuasiIsolatedBlocks} identifies, for this induced complex and its regular action,
\(\operatorname{End}_{\mathrm{Ho}}(C_{\mathrm{ind}})
 \cong\operatorname{End}_{D^b}(C_{\mathrm{ind}})
 \cong\operatorname{End}(\operatorname{top}C_{\mathrm{ind}}).\)
The comparison carries the commuting idempotent and the
actual $F^2$ together to the same homotopy summand $C'$.
Thus the return is carried on the complex itself.
Rickard fullness identifies the commuting global/source
endomorphism as
\refstepcounter{equation}\label{eq:B-unitary-component-central-Frobenius-unit}\(z_F\in Z(\mathcal ONc)^\times,\;
 F^2\simeq\text{right multiplication by }z_F.\)
The Frobenius comparison gives invertibility. The unit
$z_F$ can have different eigenvalues on different
ordinary components. It is not assumed to be a single
blockwise scalar $\pm q^d$.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-unitary-return-roots}
Retain the setting of Lemma~\ref{lem:B-Jordan-unitary-central-return}. The global and local central return units have the same residue scalar. Their square-root normalizations use one common residue root and unique radical roots, natural under the actual ring and block transports.
\end{lemma}
\begin{proof}
Take the $\Delta D$ Brauer complex of this same $C'$,
with the same block cuts and actual normalizer induction.
Frobenius fixes the finite $D$ action, so its comparison
and homotopy pass through this operation. The local
central return $z_{F,D}$ reduces to the corresponding
$\Br_D(z_F)$ image. After the actual normalizer block
cut, the center map over the residue field is unital.
The block centers are complete local and their
residue-field centers have nilpotent radicals. The two
return units therefore have a common residue scalar
$a_F\in k^\times$. This comparison uses the Brauer
image of the same homotopy object.

Choose the same Teichm\"uller lift $\alpha_F$ of $a_F$
and the same square root $\xi_F$ with
$\xi_F^2=\alpha_F$ in the splitting system. In the
respective complete local block centers $R,R_D$, write
\(z_F=\alpha_F u,\; u\in1+J(R),\;
 z_{F,D}=\alpha_Fu_D,\; u_D\in1+J(R_D).\)
Since $\ell$ is odd, Hensel lifting gives unique
$v\in1+J(R)$ and $v_D\in1+J(R_D)$ satisfying
$v^2=u$ and $v_D^2=u_D$. This root rule is natural
under the actual ring and block transports. It has no
independent two-torsion choice in the radical. Use the
same residue root $\xi_F$ at both endpoints and the
respective natural radical roots $v,v_D$.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-unitary-component-sign}
Retain Lemma~\ref{lem:B-Jordan-unitary-return-roots}. The normalized global and local maps have equal residual component signs on corresponding joint packets. Their common sign can be nontrivial and cancels in the sign-natural global/local Hom square.
\end{lemma}
\begin{proof}
The joint geometric comparison commutes with the actual
$F^2$. Exchanging the two parabolics uses the same
Frobenius comparison and retains its double return. The
graph, Spin and true $n^2$ source matrices are aligned
in the existing model. The residual component exchange
is therefore governed by transport of the common residue
root. The normalized global and local maps have the
same residual sign. Their remaining discrepancy lies in
$\{1,-1\}$, on which reduction is injective for odd
$\ell$. Hence $\epsilon_h^{\mathrm{global}}=
\epsilon_h^{\mathrm{local}}$ on corresponding joint
packets, allowing the common sign to be nontrivial.

This reduction argument concerns the specified
two-primary component ambiguity. The original full-field
matrices and a general field-$\ell$ comparison remain
unchanged. Frobenius and $n$ preserve the actual norm
grading and both central sectors. The sign-natural
source pair therefore cancels the common component sign
in the global/local Hom square.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-unitary-intermediate-blocks}
In the unitary rational rows of Lemma~\ref{lem:B-Jordan-four-eigenvalue-rows}, the actual $F^2$ comparison and its root rule give the ordinary and mixed block identity on the same pair for all ordinary intermediate groups and inverse-factor coefficients. This holds for every $a\geq0$, $b>0$, core, weight and primary color.
\end{lemma}
\begin{proof}
Use the complex $C'$ and the specific comparisons
between $U$ and $F(U)$ for the ordinary square. Each
ordinary restorer uses one of these two radicals, with
compositions encoded by $z_F$ and the actual internal
return. The native ordinary top action is given by
\cite[Theorem 4.2]{RuhstorferQuasiIsolatedBlocks}. The
same endomorphism comparison detects its coherence and
selected idempotent, transporting both to this homotopy
complex. On an ordinary Hall $\ell'$ layer, averaging
and the induced-complex idempotent give a genuine
equivariant $\ell$-permutation complex. Its vertices
acquire no new $\ell$ direction, and the extended
Rickard square is splendid on that layer.

The construction carries $F^2$ and its two-primary root
rule together. Its local functor is the actual Brauer
image, so the ordinary block identity uses the same pair
as the mixed comparison. On the common finite central
$\ell'$ factor cover, tensor an arbitrary inverse-factor
coefficient, including a nonlinear module. Restrict
across the remaining normal $\ell$ quotient, retain the
constituent and block orbits, and use their unique
covering block for each ordinary intermediate group.
The common regular scalar splitting and restoration also
retain the slanted groups and actual action-image kernel.

The argument therefore proves both unitary rational rows for every $a\geq0$, $b>0$, core, weight and primary color. The argument uses the actual $F^2$ on its specified two-parabolic homotopy model and the cited endomorphism comparison. It neither assumes arbitrary-parabolic complex independence nor infers a guessed signed-power coefficient from fixed-codimension arithmetic.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-full-Levi-rank-induction}
For a non-quasi-isolated parameter $s$ in the odd-characteristic setting, the proper $F$-stable Levi $M^*=C_{G^*}(Z(C_{G^*}(s))^\circ)$ contains the full centralizer, as in \eqref{eq:B-general-proper-full-centralizer-Levi}. Its dual $M$ has linear/unitary packets and at most one residual B factor of lower rank. The source induction uses the stated rank-zero and rank-one boundaries.
\end{lemma}
\begin{proof}
For a parameter outside these cores, specify the source
and rank induction. Put $C^*=C_{G^*}(s)$ and
$T^*=Z(C^*)^\circ$. If $s$ is not quasi-isolated, a
proper Levi contains its full centralizer. The
positive-dimensional connected center of that Levi lies
in $T^*$. Conversely, since the ambient dual is adjoint,
a positive-dimensional central torus has a proper Levi
centralizer. Choose
\refstepcounter{equation}\label{eq:B-general-proper-full-centralizer-Levi}\(M^*=C_{G^*}(T^*),\; C_{G^*}(s)\leq M^*\text{ proper and }F\text{-stable}.\)
This is the full-centralizer choice of
\cite[Section 4]{GMdraft}, distinct from the earlier
minimal connected-centralizer Levi. Its actual dual
$M$ has linear/unitary packets and at most one residual
B factor, of rank smaller than $n$. Its series
normalizer is $M$, so the full-centralizer square above
applies without an outside component.

Use strong induction on B-rank. The identity and
symplectic-involution parameters use the preceding
cases 1--3. The remaining quasi-isolated four-eigenvalue
parameters use the two linear and two unitary rows,
including $a=0$. For residual rank one, use the
existing $\mathrm{SL}_2$ general-block system with its
actual action, ranks at least two use the lower-rank
hypothesis, while rank zero contributes no residual B
factor. The small nonsimple rank-one source of
$\ell'$-order uses its defect-zero identity system.
\end{proof}

\begin{lemma}\label{lem:B-Jordan-odd-characteristic-assembly}
Retain the full-centralizer Levi and rank induction of Lemma~\ref{lem:B-Jordan-full-Levi-rank-induction}. The general packet and lower-rank B source systems, descended through their common central sector and ascended to $N_M(D)$, combine with the Jordan square to give the stated relation at $N_G(D)$ for usual odd-characteristic B covers and every odd nondefining prime, for arbitrary blocks and defects.
\end{lemma}
\begin{proof}
The actual $M$ source now uses general packet
parameters. Construct $M_0$ and the sign-kernel
two-quotient as in
\eqref{eq:B-general-Levi-sign-kernel}. For each
quadratic determinant packet $H_i$, use the general
semisimple linear/unitary family proved in
Sections~\ref{sec:linear} and \ref{sec:unitary-general}. This
includes the earlier scalar and unipotent cases. The determinant-transvection
two-corner construction does not require scalar
parameters. At period one retain the integer determinant
degree-zero step and the true packet defect. Dimension
one is abelian, dimension two uses the general
rank-one linear/unitary correspondence and the actual Norm
source of Sections~\ref{sec:linear-norm} and \ref{sec:unitary-norm}. The
two-primary determinant differences of the $\lambda_i$
travel with that same family.

Tensor these source pairs with the lower-rank B pair
and descend their common central prime-to-$\ell$
sector. Then ascend through $M/M_0$ using the same
two-group Clifford construction. Its actual endpoint is
$N_M(D)$, with the same defect and ordinary
coefficients. Insert this source in
\eqref{eq:B-odd-full-centralizer-Jordan-square}, taking
the Levi $M$ from
\eqref{eq:B-general-proper-full-centralizer-Levi}.
The square uses full-centralizer containment and the
actual normalizer, rather than minimality for the
connected centralizer. The resulting relation reaches
the actual $N_G(D)$. Only the smaller-rank residual $B$
factor occurs in the induction.

This proves the assertion for the usual odd-characteristic $B$
covers at every odd nondefining prime, including $3$, with
arbitrary blocks and defects. Sections~\ref{sec:B-defining}
and \ref{sec:B-two} treat the defining and two-block cases,
and Section~\ref{sec:B-even} treats even characteristic in
ranks $n\geq3$. The next argument treats rank $2$ in
characteristic $2$, including its exceptional graph-field action.
\end{proof}

\begin{lemma}\label{lem:B2-even-centralizers-defects}
Let $S=\mathrm{Sp}_4(q)$ with $q=2^f$, $f\geq2$, and let $\ell$ be odd. The possible periods are $d\in\{1,2,4\}$. Sylow $\ell$-subgroups and all block defects are abelian, and the height-zero degree formula determines each defect. The semisimple centralizers are those listed by the reciprocal/Frobenius packets in the proof and have no additional component.
\end{lemma}
\begin{proof}
For the even-characteristic rank-two family, let
$S=\mathrm{Sp}_4(q)$ with $q=2^f$, $f\geq2$, and
let $\ell$ be odd. The group order and possible
nondefining periods are
\(|S|=q^4(q-1)^2(q+1)^2(q^2+1),\;
 d=\operatorname{ord}_\ell(q)\in\{1,2,4\}.\)
A Sylow $\ell$-subgroup $P$ is $(C_{\ell^a})^2$ for
$d=1,2$ and $C_{\ell^a}$ for $d=4$. Every block
defect group is therefore abelian. By
\cite[Theorem 1.1]{KessarMalleHeightZero}, the characters
in such a block $b$ have height zero. For
$\chi\in\Irr(b)$ this gives
$|D_b|=|S|_\ell/\chi(1)_\ell$. This degree formula determines the defect. The correspondence is constructed below.

The four-dimensional reciprocal/Frobenius packets
determine the connected semisimple centralizers. At
$s=1$ the centralizer is $S$. A two-dimensional
$1$-eigenspace and another reciprocal packet give
$\mathrm{Sp}_2(q)\times C_{q\pm1}$, a repeated
nontrivial packet gives $\mathrm{GL}_2(q)$ or
$\mathrm{GU}_2(q)$. The regular cases give
$(C_{q\pm1})^2$, two distinct rational torus classes
of order $q^2-1$, or $C_{q^2+1}$. In characteristic
two these semisimple centralizers have no additional
component.
\end{proof}

\begin{lemma}\label{lem:B2-even-unipotent-sources}
Retain Lemma~\ref{lem:B2-even-centralizers-defects}. Proper semisimple centralizers give rational-Levi Jordan sources of the stated scalar-line type, with positive-defect rank-one and linear/unitary factors of Sylow defect. The unique positive-defect unipotent block of $S$ is the principal block.
\end{lemma}
\begin{proof}
The proper centralizers are rational Levis. Their
integral $\ell'$-Jordan sources are the corresponding
scalar-line twists of unipotent blocks. The rank-one
and linear/unitary rank-two unipotent factors use their
principal blocks. In particular, a positive-defect
source in one of these factors has the corresponding
Sylow $\ell$-subgroup as defect.

The six global unipotent degrees in \cite[Section 5]{GMdraft} are
\(1,\; q^4,\; q(q+1)^2/2,\; q(q-1)^2/2,
 \; q(q^2+1)/2,\; q(q^2+1)/2.\)
At each period $d\in\{1,2,4\}$, the $\ell$-part of
each listed degree is either one or $|S|_\ell$. The
height formula therefore gives full defect or defect
zero for the corresponding unipotent blocks. A
full-defect local unipotent label covers the trivial
character of the prime-to-$\ell$ torus. Its quotient
has normal selfcentralizing $P$ and a faithful
prime-to-$\ell$ Weyl complement. The Brauer image at
$P$ lies in the unique block of $kP$, so Brauer
correspondence gives one such local block. The unique
positive-defect unipotent block of $S$ is consequently
the principal block.
\end{proof}

\begin{lemma}\label{lem:B2-even-nonfull-graph}
Retain Lemma~\ref{lem:B2-even-centralizers-defects}. The exceptional operator satisfies $\tau^2=\phi$ and has outer order $2f$. The stated non-full positive-defect sources have cyclic defect and their joint stabilizers lie in the field subgroup. Their pairs extend by orbit transport, while defect-zero blocks use the identity pair.
\end{lemma}
\begin{proof}
The exceptional graph operator $\tau$ interchanges the
long- and short-root rank-one centralizers and the two
mixed torus classes. Its square is the original
prime-field operator $\phi$, and its actual outer action
has order $2f$. Thus the field subgroup is
$\langle\tau^2\rangle$. When $f$ is even, one does not
replace this action by an independent graph involution.

For $d=1$, the non-full positive-defect sources have
types $\mathrm{Sp}_2(q)\times C_{q+1}$,
$\mathrm{GU}_2(q)$ or the mixed tori. For $d=2$, the
corresponding types are
$\mathrm{Sp}_2(q)\times C_{q-1}$, $\mathrm{GL}_2(q)$
or the mixed tori. Their defects are cyclic. The period
$d=4$ has no non-full positive-defect source.

A coefficient power of an $\ell'$ semisimple parameter
preserves its full centralizer. It cannot undo the
long/short or mixed-torus type exchange caused by an odd
graph word. Hence the full joint block stabilizer,
including coefficient action, lies in
$\langle\tau^2\rangle$. The same argument applies to
nontrivial rank-one-centralizer parameters of full
defect. On these stabilizers use the existing rank-two
field-only source/Jordan systems.

Choose one representative of a field/coefficient orbit
and transport its pair by $\tau$. Two transports
returning to the same character differ by the already
controlled field stabilizer. The relation
$\tau^2=\phi$ remains unchanged. For defect-zero
blocks, the global and local endpoint is the same
group, so use the identity pair.
\end{proof}

\begin{lemma}\label{lem:B2-even-full-defect-labels}
In the setting of Lemma~\ref{lem:B2-even-centralizers-defects}, the prime-to-$\ell$ toral parameter and its relative Weyl orbit give matching global and local block labels for the remaining full-defect characters. The cited mixed McKay and odd-$f$ correspondences restrict to these base block pairs.
\end{lemma}
\begin{proof}
For the remaining full-defect characters, the
prime-to-$\ell$ part $\theta_s$ of the local parameter
and its relative Weyl orbit label the block. The inertia
quotient has the same selfcentralizing normal $P$,
giving a unique local block for that label. Integral
Jordan and Brauer parametrization gives the same global
label, see \cite[Table 5.1 and Lemma 5.1]{JohanssonB2G2}.
The full mixed McKay maps of \cite[Section 5]{GMdraft}
and the odd-$f$ correspondence of \cite{JohanssonB2G2} restrict
to these base block pairs. Their ordinary graph layer is
addressed below using the same field normalization.
\end{proof}

\begin{lemma}\label{lem:B2-even-toral-flag-model}
Let $\ell\mid q-1$ in the setting of Lemma~\ref{lem:B2-even-centralizers-defects}. The split finite flag model gives the regular toral colors and their source extensions compatible with the actual field, graph and coefficient actions, retaining $\tau^2=\phi$ and the chosen $\mathcal H_\ell$-fixed normalization.
\end{lemma}
\begin{proof}
For $\ell\mid q-1$, the local group is
$M=N_S(P)=T\rtimes D_8$. The regular toral parameters
with trivial relative stabilizer and the five
positive-defect unipotent characters use the split
finite flag construction. The exceptional operator
$\tau$ preserves its rational Borel and exchanges the
simple root lengths, with a squaring map on one
coordinate. Squaring is bijective over $\mathbb F_q$,
and $\tau^2$ is the original field operator $\phi$ on
the actual flag spaces.

For a regular toral color $\theta$, the raw simple
support operator satisfies
$A_s(\theta^s)A_s(\theta)=qI$. The characteristic-two
Tits lifts satisfy their actual square and four-step
braid. Thus $J_s=q^{-1/2}A_s$ gives the common
Weyl-groupoid model. Since $\ell\mid q-1$, the chosen
$q^{1/2}$ is $\mathcal H_\ell$-fixed. The graph action
exchanges the simple operators, the field action
preserves their pullback, and coefficient automorphisms
transport the colors. The source uses its genuine torus
extension and the same Tits word. A color with an
$\ell$-part is handled without an integral projector.
\end{proof}

\begin{lemma}\label{lem:B2-even-unipotent-flag-model}
Let $\ell\mid q-1$ in the setting of Lemma~\ref{lem:B2-even-centralizers-defects}. The rational flag Hecke model extends the field-only whole-block normalization to $\tau$ on the same flag/Tits model, with common normalization ratio $\sqrt q$ and the actual return $\tau^2=\phi$.
\end{lemma}
\begin{proof}
For the unipotent characters use the rational flag Hecke
space of \cite[Section 6.25]{Feitdraft}. Its generators
satisfy $(T_s-q)(T_s+1)=0$ and the length-four braid.
The four linear modules send each generator to $q$ or
$-1$, graph exchanges the two unequal choices. On the
two-dimensional module take
\[
 T_s=\begin{pmatrix}q&0\\0&-1\end{pmatrix},\;
 T_t=\begin{pmatrix}
 (q-1)/(q+1)&1\\
 2q(q^2+1)/(q+1)^2&q(q-1)/(q+1)
 \end{pmatrix}.
\]
The denominators are units at this odd $\ell$, since
$\ell\mid q-1$. The exchange matrix
$J_q=T_s+T_t-(q-1)I$ satisfies $J_q^2=2qI$. Its
$q=1$ Weyl counterpart has $J_1^2=2I$. Let
$P_{\mathrm{flag}}$ be the graph permutation on the
flag space. Its square is the original field permutation.
The multiplicity operator $J_q^{-1}P_{\mathrm{flag}}$
is normalized by $\sqrt{2q}$ globally, and the local
operator by $J_1/\sqrt2$. Their normalization ratio is
the same fixed $\sqrt q$, a possible coefficient sign
on $\sqrt2$ is common to both sides.

The squares of the normalized operators recover the
original field operators. The linear modules and the
graph-exchanged labels retain their flag idempotents.
Thus the original field-only whole-block normalization
is extended to $\tau$ on the same flag/Tits model.
All return words, including the actual $\tau^2=\phi$,
are evaluated there.
\end{proof}

\begin{lemma}\label{lem:B2-even-graph-unique-cover}
Let $\ell\mid q-1$ and retain the flag pair of Lemmas~\ref{lem:B2-even-toral-flag-model} and \ref{lem:B2-even-unipotent-flag-model}. An odd graph coset cannot centralize $P$ pointwise, and each relevant field-layer block has a unique graph cover. Brauer naturality carries the same block identity and coefficients to ordinary intermediate groups.
\end{lemma}
\begin{proof}
On the rank-two torus lattice, an odd graph word is a
scalar multiple of
$H=\begin{pmatrix}1&1\\1&-1\end{pmatrix}$. The Weyl
group consists of signed monomial matrices. Since
$\ell$ is odd, every entry of $H$ is nonzero modulo
$\ell$, and no corrected odd graph word fixes $P$
pointwise. For an ordinary intermediate inertia $I$,
let $I_0$ be its field-only part. If the graph coset
occurs, $\bigl(\lvert I\rvert/\lvert I_0\rvert\bigr)=2$.

Let $R$ be the defect of a chosen field-extension block.
Then $R\cap S=P$, so $C_I(R)$ has no odd graph coset.
Dade-fullness on this two-layer would force
$I=I_0C_I(R)$ by
\cite[Theorem 7.4]{RuhstorferSchaefferFryUnipotent},
a contradiction. The annihilator criterion makes the
quotient-sign twists fix the same covering block. Hence
there is a unique cover. If the field block moves, its
Fong--Reynolds orbit likewise has a unique cover.

The field-layer block identity already uses the same
flag pair at both endpoints. The unique graph cover and
Brauer naturality transport it to $I$, including when
$I_0$ has an $\ell$ direction. Coefficients in the
cyclic actual outer image use the same quotient line.
The common action-image pullback carries the relation,
its coefficient spaces and kernel scalars to the
required larger ambient.
\end{proof}

\begin{lemma}\label{lem:B2-even-even-period-test}
In the setting of Lemma~\ref{lem:B2-even-centralizers-defects}, the field Dade image has no two-part for even $d$. When $d=2$, and also when $d=4$ with $f$ even, the graph obstruction implies that the whole block-test group $K$ is odd and contained in the field subgroup.
\end{lemma}
\begin{proof}
For even $d$, the field Dade image has no two-part.
When $d=2$, a field element of nontrivial outer
two-order $2^u$ acts on $P$ by a scalar of two-order
$2^{u+1}$. The signed Weyl scalars $\pm1$ cannot
correct it to the identity. When $d=4$, the scalar has
two-order $2^{u+2}$, exceeding the cyclic Weyl group
$C_4$. These order comparisons use the two-valuation
of $\operatorname{ord}_\ell(2)$ and apply to all
$\ell^a$ in the torus.

For $d=2$, the rank-two graph lattice obstruction also
excludes an odd graph element centralizing $P$. For
$d=4$ and even $f$, the actual corrected graph square
acts by $2q^{\pm1}$, whose two-order is
$2^{v_2(f)+2}$. The graph action has larger two-order
and cannot be corrected by $C_4$. Thus in these cases
the whole block-test group $K$ is odd and contained in
the field subgroup.
\end{proof}

\begin{lemma}\label{lem:B2-even-real-covering-labels}
On the odd test layer of Lemma~\ref{lem:B2-even-even-period-test}, the actual defect-normalizer Brauer map matches the real covering labels. The regular toral global semisimple and local torus models use the same real normalization, including ordinary parameters with an $\ell$-primary part.
\end{lemma}
\begin{proof}
The actual defect-normalizer Brauer map identifies the
global and local covering-block torsors together with
their quotient twists. On an odd Dade-full layer, a
real base block has one real covering block. Complex
conjugation inverts its odd character torsor, whose
square map is bijective. The Brauer map preserves that
real label.

The regular toral global semisimple character uses its
canonical real extension on odd field inertia. Locally,
the longest Weyl element sends $\theta$ to
$\theta^{-1}$ while preserving the trivial relative
label. The literal torus induction and its field
model therefore use the same real normalization. This
also permits $\theta$ with an $\ell$-primary part as
an ordinary parameter, without an integral color
projector.
\end{proof}

\begin{lemma}\label{lem:B2-even-cuspidal-field-root}
In the even-period cases of Lemma~\ref{lem:B2-even-even-period-test}, the graph-stable unipotent packets retain the stated odd-field normalizations. The cuspidal packet uses the actual field root \eqref{eq:B2-cuspidal-actual-field-root}, and for $d=2$ the local graph operator has the same field square.
\end{lemma}
\begin{proof}
The graph-stable unipotent packets $1,\mathrm{St},v_0$
retain their rational flag extensions on the odd field
layer. For the cuspidal packet $c$, use the actual
cohomological normalization of
\cite[Section 6.25]{Feitdraft} on $\ker(F^*+q)$.
Put $A=(\Psi^*)^{-1}$ with $\Psi^2=F\phi$. Then
\refstepcounter{equation}\label{eq:B2-cuspidal-actual-field-root}\(B_c=\alpha\sqrt{2q}A,\;
 \alpha^{2f}=(-1)^{f+1},\;
 B_c^2=-2\alpha^2(\phi^*)^{-1}.\)
Choose $\alpha$ two-primary and put
$\alpha_F=-\alpha^2$, so that $\alpha_F^f=-1$. This
retains the $F^*$ eigenvalue $-q$ in the original field
normalization. Its rational spectral projector and raw
field traces, together with the unique same-primary
odd-period root, select the real odd-field normalization.
For $d=2$, the local two-dimensional graph operator is
$i\alpha J_1/\sqrt2$, and its field square is the same
$\alpha_F I$.
\end{proof}

\begin{lemma}\label{lem:B2-even-d4-odd-test}
For the odd test layers with $d=4$ covered by Lemma~\ref{lem:B2-even-even-period-test}, the corrected local covering label is the unique real label even when the local $\eta_j$ are not real. These anchors match the original full mixed pair, retaining the cuspidal field normalization and the covering argument for the remaining cyclic layers.
\end{lemma}
\begin{proof}
For $d=4$, the local labels $\eta_j(w)=i^j$ need not
be real. Correct an odd $K$ representative by the same
Weyl power so that it fixes $P$ pointwise. The actual
return and the chosen root are two-primary, taking the
odd-period root is unique in that primary group. In the
corrected quotient coordinate, the covering label is
both two-primary and an $|K|$th root, hence trivial.
It therefore lies in the unique real covering block
without requiring $\eta_j$ itself to be real.

These anchors match the original full mixed pair on the
odd test layers. The remaining cyclic layers outside
the Dade image use annihilator and restriction, followed
by unique covering through the $\ell$ quotient. The
field normalization
\eqref{eq:B2-cuspidal-actual-field-root} is retained.
\end{proof}

\begin{lemma}\label{lem:B2-even-suzuki-graph-labels}
Let $d=4$ and $f$ be odd in Lemma~\ref{lem:B2-even-centralizers-defects}. The corrected graph representative gives the genuine graph-fixed layer with fixed group $\mathrm{Sz}(q)$. Its test group has two-part of order at most two, and the matched covering labels are fixed by their marked mixed stabilizers.
\end{lemma}
\begin{proof}
Now let $d=4$ and $f$ be odd. The graph involution has
fixed group $\mathrm{Sz}(q)$ containing a Sylow
$\ell$-subgroup. In the toral notation, use the actual
corrected representative $\delta=a^fw^{-k}$, where
$2k\equiv f-1\pmod4$, and choose it to fix $P$
pointwise. This is a genuine graph-fixed layer, not the
unique-cover situation above. The graph/field model and
Suzuki normalization are those constructed in
\cite[Sections 5.2--5.4]{JohanssonB2G2}. The Shintani
setting is in \cite{BrunatSuzukiShintani}.

The two-part of $K$ has order at most two. If it is
nontrivial, the matched odd layer has two covering
labels freely interchanged by the quotient sign. In the
odd-$f$ mixed model, the global graph-involution values
use the rational normalization. Locally $i\in\mathbb Q_\ell$
and the selected $\mu_4$ returns are fixed. The regular
toral model has the same property. The comparison function is therefore one on these packets,
and each label is fixed by its marked mixed stabilizer.
\end{proof}

\begin{lemma}\label{lem:B2-even-suzuki-graph-assembly}
Retain the odd-$f$, $d=4$ graph-fixed setting of Lemma~\ref{lem:B2-even-suzuki-graph-labels}. A compatible global graph sign matches the Brauer-partner local label and preserves the field model and mixed functions. The matched labels give the stated rank-two graph-field relation for ordinary intermediate groups and coefficients, at $q=2$ the small simple derived group is treated by Theorem~\ref{thm:family-alternating}.
\end{lemma}
\begin{proof}
Choose the global graph sign so its covering block is
the Brauer partner of the fixed local label. Since $f$
is odd, this sign extends uniquely as the order-two
character of the full cyclic outer inertia and is
trivial on its field subgroup. Its values $\pm1$ are
$\mathcal H_\ell$-fixed and ordinary invariant, so the
adjustment preserves the field model and mixed functions.
Make the choice on each mixed orbit representative and
transport it naturally. Stabilizer invariance makes
this consistent. The actual words, including
$a^{2f}=w^{f-1}$, remain unchanged.

The matched $K$ labels determine the Hall $\ell'$
upper blocks. Restrict ordinary coefficients to that
layer, use unique normal-$\ell$ covering, and restrict
the same models to each intermediate subgroup. In the
actual cyclic action image the coefficients are common
lines, common-kernel pullback retains the larger
coefficient spaces. Together with the field-only
root-type families and defect-zero identities, this is
the rank-two graph-field relation. For the small simple derived group at $q=2$, apply Theorem~\ref{thm:family-alternating}.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:B-Jordan-ranktwo-source-pairs}.
Lemma~\ref{lem:B-Jordan-case1-boundary} includes the empty-factor boundary. Lemmas~\ref{lem:B-Jordan-component-levi}--\ref{lem:B-Jordan-odd-characteristic-assembly} give the odd-characteristic source and Jordan construction at the actual defect normalizer, including the component and central-kernel returns.

For characteristic two in rank two, Lemmas~\ref{lem:B2-even-centralizers-defects}--\ref{lem:B2-even-suzuki-graph-assembly} give the field and graph--field relations, retaining the cuspidal root \eqref{eq:B2-cuspidal-actual-field-root} and the same pair for ordinary intermediate groups and coefficients. The small derived group at $q=2$ is covered by Theorem~\ref{thm:family-alternating}.
\end{proof}

\begin{proposition}\label{prop:odd-orthogonal-usual}
The usual simply connected groups of type $B$ satisfy the
inductive Alperin--McKay--Navarro condition, with their common
central quotients, at every prime.
\end{proposition}
\begin{proof}
For defining characteristic use the center-preserving Borel pair
in Section~\ref{sec:B-defining}. The root-coordinate argument there
reduces every ordinary prime-to-$p$ trace test to the common
central scalar, and $\bigl(\lvert X\rvert/\lvert B\rvert\bigr)\equiv1\pmod p$ identifies its two
residues. The Steinberg block uses the identity. For odd $q$ and
$p=2$, Section~\ref{sec:B-two} constructs the principal pair and
then the general two-block pair on the same Levi source. Its
comparison ratio is trivial on the ordinary Sylow two-subgroup.
The remaining odd-order ratio is trivial by reduction on the
common Brauer object. This includes faithful Spin sectors and
the actual central quotients.

Let $\ell\nmid2q$. For even $q$ and rank at least three,
Section~\ref{sec:B-even} treats the full unipotent block, including
its variable $\ell$-element label, before transporting it along
the $\ell'$-Jordan square. The common mixed chain
\eqref{eq:B-Jordan-common-mixed-chain} and its ordinary block square
\eqref{eq:B-Jordan-layer-block-square} use the same models.
Hall $\ell'$ layers, unique covering on the cyclic $\ell$ layers,
and common-kernel pullback supply all intermediate coefficients.
For rank two, the four-dimensional semisimple-centralizer
classification in Section~\ref{sec:B-case1} separates defect zero,
proper positive defect and full defect. The first case is the
identity, and the second has field-only mixed inertia. In full
defect the split flag model handles $d=1$. The real-block anchor
handles $d=2,4$. When $d=4$ and the field exponent is odd, the
Suzuki-fixed defect group and its two covering labels give the
required graph sign. In each case the actual graph-field return
is retained, so this is also the correspondence for the full
cyclic outer inertia.

For odd $q$, induct on the $B$-rank. The quasi-isolated parameters
are the involution cases $1,2,3$ and the four-eigenvalue parameters
of \cite[Section 6]{Feitdraft}. The arbitrary-core and whole-source
constructions of Sections~\ref{sec:B-parameters}--\ref{sec:B-case1}
include every height-zero relative label. Case $2$ uses the
nonlinear source corner and the positive-period correction of
Section~\ref{sec:B-spin}. Its negative periods use
\eqref{eq:B-negative-zero-block-difference}. Cases $1$ and $3$
use respectively \eqref{eq:B-case1-all-projective-coefficients}
and the signed comparison
\eqref{eq:B-case3-signed-inertia-comparison}, which makes the block
difference in \eqref{eq:B-case3-block-difference} trivial. The
four-eigenvalue parameters have two linear and two unitary
rational forms. Their component transport uses respectively the
opposite parabolic and the central Frobenius return, see
\eqref{eq:B-split-component-raw-opposite} and
\eqref{eq:B-unitary-component-central-Frobenius-unit}.
These constructions include empty factors and weight zero, where
the corresponding factor is the identity.

For a non-quasi-isolated parameter, take the proper $F$-stable
Levi in \eqref{eq:B-general-proper-full-centralizer-Levi}, which
contains the full centralizer. Its residual $B$ factor has smaller
rank, and hence is covered by induction. Rank one uses the
linear rank-one constructions. The nonsimple source of
$\ell'$-order uses the identity. Its linear and unitary packets
use Theorems~\ref{thm:family-linear} and~\ref{thm:family-unitary}
together with their determinant and Norm constructions, including
the integer degree-zero step at period one. Form the actual
sign-kernel source $M_0$, tensor these same associated pairs over
their common central line, and ascend through the two-group
$M/M_0$ by the Clifford construction. The two normalizer
inclusions in \eqref{eq:B-general-source-actual-normalizer}
identify its local endpoint with $N_M(D)$. The full-centralizer
square \eqref{eq:B-odd-full-centralizer-Jordan-square} now
transports this pair to $N_G(D)$, preserving both its mixed
functions and every ordinary coefficient. Only smaller $B$-rank
occurs, so the induction closes. Primes not dividing the group
order use defect-zero identities. The common central-idempotent
and actual-normalizer constructions in the preceding arguments
give the required central quotients throughout.
\end{proof}

\begin{lemma}\label{lem:B-omega7-dihedral-exceptional-block}
Let $S=\Omega_7(3)$, $U=6.S$ and $A=SO_7(3)$. For the proper two-block of $S$ with defect group $D\cong D_8$, the simple, double- and triple-cover sectors and their common central quotients have the stated blockwise mixed pairs at the actual defect normalizers.
\end{lemma}
\begin{proof}
We first treat the proper two-block of $S$ with defect group
$D\cong D_8$. In the natural orthogonal seven-space, choose an
involution $z_B$ whose negative space is an anisotropic two-space.
Then
\(C_A(z_B)\cong D_8\times SO_5(3)
                =D_8\times U_4(2).2.\)
The embedding preserves total determinant by letting $(a,b)$ act as
$a\oplus\det(a)b$. Its intersection with $S$ is the fiber product
of $V_4\leq D_8$ and $U_4(2)\leq U_4(2).2$ over the common
two-quotient. Choose an outer involution $\tau$ of $U_4(2)$ with
$C_{U_4(2).2}(\tau)=\mathfrak S_6\times C_2$. Let $V$ be the first
factor $V_4$ and choose an involution $s\in D_8\setminus V$. Then
\(D=\langle V,(s,\tau)\rangle\cong D_8,
 \; Z(D)=\langle z_B\rangle.\)
Every normalizer element centralizes $z_B$. Computing inside the
displayed centralizer gives the actual normalizers
\(N_A(D)=D_8\times\mathfrak S_6\times C_2,\;
 N_S(D)\cong D_8\times\mathfrak S_6.\)
The final $C_2$ in $N_A(D)$ is represented by $(1,\tau)$ and
centralizes the lower normalizer.

The unique two-defect-zero character $\theta_{16}$ of
$\mathfrak S_6$ is integer-valued of degree $16$. The corresponding
local block is $B_0(D_8)\otimes\{\theta_{16}\}$, with four
height-zero characters $\lambda\otimes\theta_{16}$ for
$\lambda\in\operatorname{Lin}(D_8)$. These and their actual upper
extensions are integer-valued. The global height-zero rows are
\[
 \chi_{36},\chi_{37},\chi_{52},\chi_{53},\;
 \chi(1)=2^6\!\cdot7\!\cdot13,\;
 2^6\!\cdot7\!\cdot13,\;
 2^6\!\cdot3\!\cdot7\!\cdot13,\;
 2^6\!\cdot3\!\cdot7\!\cdot13.
\]
The remaining row $\chi_{47}$ has degree
$2^7\cdot7\cdot13$ and height one.
The actual upper extensions of the four height-zero characters are
integer-valued. Pair the four fixed points and their extension
torsors inside the actual Brauer pair.

In the double cover let $\widehat D$ be the inverse image of $D$.
The lift of $z_B$ to $\operatorname{Spin}_7(3)$ has order four. On
the negative two-space one may take $Q=x^2+y^2$, and the Clifford
lift $e_1e_2$ has square $-1$. Since $\widehat D'$ maps onto
$D'=\langle z_B\rangle$, it contains an element mapping to $z_B$.
The square of that element is the central involution of the double
cover. The central involution is therefore in $\widehat D'$. By
\cite[Theorem 4.4]{MuraiHeightZero}, a height-zero central
character extends to $\widehat D$, so it kills this involution.
The simple-group pair and its actual upper extensions inflate to
the double cover without an additional faithful height-zero sector.

In the triple cover the actual local group for this block is
$C_3\times D_8\times\mathfrak S_6$. The central three-extension
splits on $D_8$, the multiplier of $\mathfrak S_6$ has no three-part,
and the possible cross term vanishes because the relevant
abelianizations are two-groups. On each faithful central line $\nu$
the local labels are
\(\nu\otimes\lambda\otimes\theta_{16},\;
 \lambda\in\operatorname{Lin}(D_8).\)
The outer element centralizes the lower local group modulo the
central $C_3$, a central twist lies in
$\operatorname{Hom}(D_8\times\mathfrak S_6,C_3)=1$. Hence it only
inverts $\nu$. The nontrivial finite image $F$ of $\mathcal H_2$ on
$\nu$ also inverts it, and $T=cF$ fixes the four local labels on a
chosen faithful line. In terms of the $2^k$-power action on odd
roots, the combined action of $c^a$ and $\sigma$ sends
\(\nu\otimes\lambda\otimes\theta_{16}
 \longmapsto
 \nu^{(-1)^{a+k}}\otimes\lambda\otimes\theta_{16}.\)
It therefore fixes each label whenever it returns to the original
faithful central line.

The corresponding four global projective rows have degrees
$2^6\cdot3^3$, $2^6\cdot3^3$,
$2^6\cdot3^3\cdot13$, $2^6\cdot3^3\cdot13$.
On the involutory lift of class $2A$ their respective values are
$2^7\cdot3$, $-2^7\cdot3$, $2^7\cdot3$, $-2^7\cdot3$.
In the projective table they are rows
$5,6,32,33$ in that order. These degree--value pairs distinguish the four
characters. The actual outer action preserves the base involution
class, whose involutory lift through the odd central kernel is
unique, and $F$ fixes the displayed integers. Thus $T$ fixes the
four global labels as well. Their values lie in
$\mathbb Q(\zeta_3)$. Pair the four points on one faithful central
line and transport by $c$ to the inverse line. The double-cover
derived-subgroup argument applies after adjoining the central
two-kernel, so this same construction covers the corresponding
blocks of $U$.
\end{proof}

\begin{lemma}\label{lem:B-omega7-cyclic-exceptional-block}
Let $S=\Omega_7(3)$ and $A=SO_7(3)$. For the noncentral proper two-block of $S$ with defect group $Q=\langle2A\rangle\cong C_2$, the simple and double-cover sectors have blockwise mixed extension comparisons at their actual defect normalizers and intermediate groups.
\end{lemma}
\begin{proof}
For the other noncentral proper two-block, the simple-group defect
group is $Q=\langle2A\rangle\cong C_2$. Its actual lower and upper
groups are
\(N=C_S(Q)=2.U_4(3).2_2,\;
 K=C_A(Q)=2.U_4(3).(2^2)_{1*22}.\)
The two global height-zero characters have degree $2^8\cdot5\cdot13$
and are integer-valued. The two local characters have degree
$2^8\cdot5$. The
actual upper extension values of one pair involve $\sqrt7$, while
the other pair is integer-valued. In the double cover, the inverse
image of $Q$ is a central $C_4$ in $H=4.U_4(3)$. Its normalizer is
$\widehat N=4.U_4(3).2_2$, whose outer direction inverts this
$C_4$. The faithful central-four roots of $H$ have degree $2^7\cdot5$
and induce in pairs to the two faithful local parents of degree
$2^8\cdot5$. The corresponding two faithful global parents have
degree $2^8\cdot5\cdot13$.

Let $\widehat K$ be the inverse image of $K$ in the actual upper
double cover, and let $I$ be the inertia group in $\widehat K$ of
one of the degree-$2^7\cdot5$ roots of $H$. In the local model,
\(I/H\cong C_2,\; I\not\subseteq\widehat N,\;
 \widehat K=I\widehat N.\)
Thus, once an extension $\widehat\theta$ of the root to $I$ is
specified, induction to $\widehat K$ gives an upper character whose
restriction to $\widehat N$ is the corresponding degree-$2^8\cdot5$
parent. The other extension is obtained by the quotient sign.

We compute the comparison on the actual inertia group. Put
$A_7=\zeta_7+\zeta_7^2+\zeta_7^4$ and
$B_7=\zeta_7^3+\zeta_7^5+\zeta_7^6$.
Every $\sigma\in\mathcal H_2$ fixes these two periods, since
multiplication by $2$ preserves each of the two exponent sets.
Choose the sign of $\sqrt7$ so that $\sqrt7=i(A_7-B_7)$.
Consequently $\sigma$ fixes $\sqrt7$ precisely when it fixes $i$.
The faithful global parents have field $\mathbb Q(\sqrt7)$.
Their extensions to $2.O_7(3).2$ have values on the outer coset
in $\sqrt2\,\mathbb Q(\sqrt7)$. The nonrational values are
integer multiples of $\sqrt2$ and
$(\sqrt2\pm\sqrt{14})/2$. These are the two degree-$2^8\cdot5\cdot13$
rows in the projective table of $O_7(3).2$ in
\cite{CTblLibJ4}. Compare \cite[Proposition 6.28, Tables 6.2--6.3]{Feitdraft}.
It follows, for a chosen extension $\widehat\chi$ and every
$\sigma\in(\mathcal H_2)_\chi$, that
$\widehat\chi^\sigma=\widehat\chi\varepsilon_2(\sigma)$,
where the quotient line $\varepsilon_2(\sigma)$ takes the value
$\sigma(\sqrt2)/\sqrt2$ on the nontrivial outer coset.

Here is the local realization of exactly that quotient line.
Write $H=\mathrm{SU}_4(3)$ and let
$h_0=\operatorname{diag}(-1,1,1,1)\in\mathrm{GU}_4(3)$.
The split extension $H\langle h_0\rangle=4.U_4(3).2_1$ has
an extension $\theta_0$ of each relevant faithful central-four
root. Its degree is $2^7\cdot5$. The projective degree-$2^7\cdot5$
row of $U_4(3).2_1$ in \cite{CTblLibJ4} has, apart from integers,
only the values $A_7,B_7$. The central-four class multipliers
are powers of $i$. Thus $\theta_0$ is fixed by every
$\sigma\in\mathcal H_2$ fixing $i$. This statement concerns the
split extension. The actual inertia representative is different.

Realize the upper double cover as the inverse image of
$\mathrm{SO}_7(3)$ in the algebraic group
$\operatorname{Spin}_7(\overline{\mathbb F}_3)$.
Its elements satisfy $F(x)x^{-1}\in\{1,-1\}$.
The natural $\operatorname{Spin}_6^-$ subgroup gives the
$F$-stable embedding of $H$. Choose $b\in\mathbb F_9^\times$
of order eight and put $g=bh_0$ in its algebraic
$\mathrm{SL}_4$ realization. Since $b^4=-1$, we have
$\det(g)=1$, $F(g)=b^{-3}h_0=-g$ and $g^2=b^2I_4=z_4$,
where $z_4$ generates $Z(H)$. Hence the actual inertia group is
$I=H\langle g\rangle$, with the central return $g^2=z_4$.
For the root with central value $i$, extend its representation by
$P(g)=\zeta_8P(h_0)$, where $P(h_0)$ affords the split extension
just chosen. This respects both conjugation on $H$ and
$P(g)^2=iI$. For the inverse central line use $\zeta_8^{-1}$.
In particular, the actual central return has not been replaced
by an involution.

If $\sigma\in\mathcal H_2$ fixes $i$, its exponent on $\zeta_8$
is $1$ or $5$ modulo eight. Therefore
$\sigma(\zeta_8)/\zeta_8=\sigma(\sqrt2)/\sqrt2
=\varepsilon_2(\sigma)$.
The same sign occurs for $\zeta_8^{-1}$. As $\theta_0$ is fixed,
the extension $\widehat\theta$ to $I$ consequently satisfies
$\widehat\theta^\sigma=\widehat\theta\varepsilon_2(\sigma)$.
Induction from $I$ to $\widehat K$ preserves this identity and
gives $\widehat\psi^\sigma=\widehat\psi\varepsilon_2(\sigma)$.
On the lower group the two conjugate central-four lines combine
the seventh-root periods as $i(A_7-B_7)$. Thus the two local
parents, like the global parents, have field $\mathbb Q(\sqrt7)$.
Their Galois stabilizers agree. An automorphism acting as the
$15$th power on the $56$th roots interchanges both pairs and
fixes $\sqrt2$. Choose the correspondence on one parent and
transport it to the other. The preceding stabilizer calculation
makes this transport independent of the choice. Ordinary outer
automorphisms fix the parents, and conjugation by a representative
of an actual extension fixes its character, so this also gives
the full mixed comparison.

For the two parents with trivial central-two character, pair the
integer-valued upper extensions with each other, and likewise
pair the extensions with field $\mathbb Q(\sqrt7)$. Their
comparison lines are respectively $1$ and
$\sigma(\sqrt7)/\sqrt7$. We have therefore obtained the same
extension comparison on both ends in every central sector of
this cyclic-defect block. Since the ordinary upper quotient is
a two-group, an invariant two-block has a unique covering block,
restriction and Brauer correspondence give the block identities
at all intermediate groups. Tensoring by the common quotient
sign retains these identities for every coefficient.
\end{proof}

\begin{proposition}\label{prop:odd-orthogonal-exceptional}
The exceptional covers of $\Omega_7(3)$ satisfy the inductive
Alperin--McKay--Navarro condition at every prime.
\end{proposition}
\begin{proof}
For the exceptional cover of $S=\Omega_7(3)$, put
$U=6.S$ and $A=SO_7(3)=S.2$. The outer group has order
two, and $|S|=2^9\cdot3^9\cdot5\cdot7\cdot13$. Use the
actual normalizers and associated models of \cite[Sections 4--5]{GMdraft}
and the block and character data of
\cite{ModularAtlas,CTblLibJ4}. For $p=5,7,13$, the
Sylow subgroup has prime order. The blockwise
cyclic-Sylow construction retains each actual Brauer
correspondent and central line. The index-two upgrade
and central-quotient transport use that same pair.

At $p=3$, the maximal $3'$-cover $2.S$ has one
full-defect block on each central two-line. The stated
central-preserving normalizer pair is therefore
blockwise. In $U$, the other positive-defect block has
central defect group $C_3$, whose normalizer is the
whole group. Use the identity pair. At $p=2$, the
maximal $2'$-cover $3.S$ has one full-defect block on
each central three-line. The prime-two pair is
blockwise by central-character preservation and
uniqueness. Blocks with the central defect group $C_2$
also use the identity pair.

Lemma~\ref{lem:B-omega7-dihedral-exceptional-block} gives the proper $D_8$-defect block and its covering sectors. Lemma~\ref{lem:B-omega7-cyclic-exceptional-block} gives the other noncentral proper two-block, with defect group $Q\cong C_2$, and its simple and double-cover sectors.

Finally, the decomposition matrices in \cite{ModularAtlas} list
this cyclic block as block $3$ of $2.O_7(3)$, with the four rows
$50,51,82,83$. On a nontrivial central-three line of $6.O_7(3)$,
blocks $6,7$ have full defect and blocks $8,9$ are the dihedral
blocks already treated. There is no further cyclic sector to
supply. In those dihedral blocks the ordinary stabilizer of a
faithful central-three line has trivial outer quotient. Its
projective factor and comparison quotient are therefore trivial.
The common central scalar and the mixed stabilizers established
above give the associated pair, and
Proposition~\ref{prop:inner-central-butterfly} transports it to
the actual ambient group. This finishes the exceptional-cover
cases and their common central quotients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family-odd-orthogonal}]
By Proposition~\ref{prop:odd-orthogonal-usual}, all usual $S$ covers and central quotients follow. For $\Omega_7(3)$, Proposition~\ref{prop:odd-orthogonal-exceptional} gives its exceptional multiplier. For $S$ of rank one, identify $S$ with a group $L$ in the linear family. By Theorem~\ref{thm:family-linear}, $S$ is covered. For $B_2(2)'\cong A_6$, use Theorem~\ref{thm:family-alternating}. Thus $S$ parameters and covers are exhausted. For $b$, a block of cover $G$ with defect group $D$, each pair has actual endpoint $N_G(D)$ and preserves its common central character $\nu$. On the same projective models $\mathcal P$, mixed and intermediate-block conditions hold. $S$ consequently satisfies the inductive condition at $p$.
\end{proof}

\chapter{Symplectic groups}

\begin{theorem}\label{thm:family-symplectic}
Let $S$ be a finite simple symplectic group, and let $p$ be any prime.
Then $S$ satisfies the inductive Alperin--McKay--Navarro
condition at $p$.
\end{theorem}
\section{Blocks in defining characteristic}\label{sec:C-defining}

\begin{proposition}
For $X=\mathrm{Sp}_{2n}(q)$ with $q$ odd and $n\geq3$, in defining characteristic each pair $(\chi,\psi)$ in its centre-preserving mixed correspondence $\Omega$ has, for each intermediate $J$, the ordinary block relation. Pinned $B_n/C_n$ isomorphisms in characteristic $2$ and rank-$1,2$ isomorphisms carry usual-cover systems with $\mathcal R_{\rm fg}$ actual field and graph returns.
\end{proposition}
\begin{proof}
Let $X=\mathrm{Sp}_{2n}(q)$ with $q=p^f$ odd and $n\geq3$. For defining prime $p$, use \cite[Theorems 1.3 and 5.7]{RuhstorferDefining}. The center $Z(X)\cong C_2$ has $\Irr(Z(X))$ labeling full-defect blocks. The block $b_{\mathrm{St}}$ of Steinberg has defect $0$. Moreover, $\Omega$ preserves central character $\nu$ and uses the same $(\chi,\psi)$ for $X$ and its Borel side.

Let $P$ be standard maximal unipotent and $B=N_X(P)$. For odd $q$, no independent graph direction occurs. Let $x$ be a $p'$-element centralizing $P$, with inner-diagonal part $tu$ in the $B$ frame. Thus the root-height quotient $R$ of $P$ has simple-root coordinates. For each $\alpha$, $x$ gives $\alpha(t)a^{p^j}=a$ for every $a\in\mathbb F_q$. Taking $a=1$ gives $\alpha(t)=1$, while varying $a$ gives $f\mid j$. The remaining unipotent action has $p$-power order, so for $x$ it is trivial. Thus $x$ has action image centralizing $X$.

For $P$, Proposition~\ref{prop:defining-common-trace} therefore applies. Since $(|X|/|B|)\equiv1\pmod p$, the common centralizer scalar gives $X,B$ equal normalized block traces. Hence $(\chi,\psi)$ has, for each intermediate $J$, ordinary block and mixed relations. For $b_{\mathrm{St}}$, $N_X(1)=X$ and the identity pair for $X$ applies.

In characteristic $2$, the special $B_n/C_n$ isogeny is defined over $\mathbb F_2$ and yields $\iota\in\operatorname{Iso}(B_n(q),\mathrm{Sp}_{2n}(q))$. Its integral and residue extensions $\iota_{\mathcal O},\iota_k$ identify blocks and heights. For every $D\leq B_n(q)$, they identify the Brauer maps for $D$ and block induction. Moreover, $\iota(N_{B_n(q)}(D))=N_{\mathrm{Sp}_{2n}(q)}(\iota(D))$. Thus $\iota$ identifies the full automorphism actions.

For $\iota^{-1}$, compose the associated representations $(\mathcal P,\mathcal Q)$. For $(\chi,\psi)$, factor sets $\alpha$ and central scalars $c$ transport with mixed functions $h$ and ordinary coefficient spaces $V$. Both defining and nondefining blocks of $B_n(q)$ are covered. For $n=2$, the exceptional cyclic graph--field action $\tau$ retains $\tau^2=F_2$.

For odd $q$, the pinned prime-field isomorphism $\iota_2\in\operatorname{Iso}(\operatorname{Spin}_5(q),\mathrm{Sp}_4(q))$ identifies central involution $z$, diagonal/field lifts, normalizers and $D$ Brauer pairs. Integral transport for $\iota_2$ supplies rank-$2$ systems. Rank-$1$ uses $\mathrm{Sp}_2(q)=\mathrm{SL}_2(q)$ and the earlier $\mathrm{SL}_2(q)$ construction. Thus $q$ odd and $n\geq3$ give the new symplectic range. However, $\iota,\iota_2$ and $\mathrm{Sp}_2(q)=\mathrm{SL}_2(q)$ alone provide no exceptional-cover construction.
\end{proof}

\section{Principal blocks at the prime two}\label{sec:C-principal-two}

\begin{lemma}\label{lem:C-two-split-torus-model}
Let $G=\mathrm{Sp}_{2n}(q)$, with $q$ odd and $q\equiv1\pmod8$, and let $P\in\operatorname{Syl}_2(G)$. Write $q=q_0^c$ with $c$ odd and $q_0$ retaining the full $2$-part of the field exponent of $q$. For the split maximal-torus normalizer $M$, the odd-degree source pair $(\psi,\beta)$ lies in $B_0(M),B_0(P)$. Factors and mixed functions match for $(\psi,\beta)$, with intermediate-block relations at $N_G(P)=P$.
\end{lemma}
\begin{proof}
For $q\equiv1\pmod8$, write
$T=(C_{q-1})^n$, $W=C_2\wr\mathfrak S_n$, $M=TV$ and $P=T_2V_2$,
where $V$ consists of the actual type-$C$ Tits lifts
and $V_2$ maps onto a Sylow two-subgroup $W_2$ of $W$.
Moreover, $s_i^2=h_i(-1)$ holds for every lift $s_i$ in the model. By \cite[Theorem 2.3 and Corollary 2.4]{BroughRuhstorferMaxDefectTwo}, $N_G(P)=P$. The sign inversions in $W$ remove the odd centralizer in $T$.

Put $T_{\mathrm{odd}}=O_{2'}(T)$. Each coordinate of $T_2$ has order at least $8$, so $W$ acts faithfully by signed permutations and
$C_{M/T_{\mathrm{odd}}}(T_2)=T_2$. The normal two-group $T_2$ lies in every block defect of $M/T_{\mathrm{odd}}$. The Brauer images for $T_2$ are orthogonal with a $2$-group centralizer. Thus $M/T_{\mathrm{odd}}$ has one block. For $\theta\in\Irr(M)$ of odd degree, choose a
$W_2$-fixed torus label $\delta$. Since $W_2$ contains
all sign changes, $\delta^2=1$ and $\delta$ is trivial
on $T_{\mathrm{odd}}$. Every such character therefore
lies in $B_0(M)$. Self-normalization of $W_2$ makes the fixed representative of $\delta$ unique in an odd $W$-orbit. Thus the colors have multiplicities $a,b$ with
$a+b=n$ and $\binom na$ odd. Their inertia is
$W_\delta=W(B_a)\times W(B_b)$, and the binary
supports of $a,b$ are disjoint. The dual group is
$\mathrm{SO}_{2n+1}(q)$, so no projective scalar identifies the $\delta$ colors. Hence $G$ avoids balanced scalar interchange from $B$.

On each $W(B_r)$ use rational odd-Specht modules for $W(B_r)$ and the binary Gray construction. For $W(B_r)$, retain linear twists and central scalars $u$. The tensor product maps $\eta$ to Sylow-two linear characters via $m_\delta$. With
the original extension $\Lambda(\delta)$, the pair is
\refstepcounter{equation}\label{eq:C-two-torus-pair}\(\psi=\operatorname{Ind}_{M_\delta}^{M}(\Lambda(\delta)\eta),
 \; \beta=\Lambda(\delta)|_P\,m_\delta(\eta).\)
Since $(q-1)/2$ is even, the relation for $s_i$ gives $\delta(h_i(-1))=1$. An ordinary or
Galois change of $\Lambda$ is a two-primary line
$\kappa$ on $W_\delta$. If $\eta\kappa=\eta$, taking
determinants gives $\kappa^{\eta(1)}=1$. As $\eta(1)$
is odd, $\kappa=1$. Linear equivariance of $m_\delta$
therefore gives the same stabilizers for $(\psi,\beta)$ in \eqref{eq:C-two-torus-pair}. Outer representatives act trivially on $W$. Their multiplication returns have equal central $W$ scalars under $m_\delta$. Moreover, torus returns use the same $\Lambda$. Thus $(\psi,\beta)$ has matching factors and mixed functions. $c$ is odd in $q=q_0^c$, giving
$v_2(q-1)=v_2(q_0-1)$. The odd-field lift for $q=q_0^c$ acts trivially on $M/T_{\mathrm{odd}}$, and the Tits lifts for $G$ are prime-field matrices. For $x$ of odd order centralizing $P$, remove its common central scalar $z$. The remaining image of $x$ in the quotient is a $2$-element of odd order, so $x$ has trivial image. Thus $(\psi,\beta)$ has operators in \eqref{eq:C-two-torus-pair} equal to $zI$ on the active factor. Thus normalized $2$-residues agree. The trace criterion for $P$ upgrades $(\psi,\beta)$ for every ordinary coefficient, with endpoint $N_G(P)=P$. Moreover, $\Lambda$ retains the actual field returns for $M$ and their diagonal counterparts.
\end{proof}

\begin{lemma}\label{lem:C-two-global-to-M}
Let $G=\mathrm{Sp}_{2n}(q)$ with $q$ odd, and let $P\in\operatorname{Syl}_2(G)$. For $G$, use the correspondence $\Omega$ of \cite[Section 5]{RuhstorferSchaefferFryLieTwo} and its specified subgroup $M\geq N_G(P)$. The pair $(\chi,\Omega(\chi))$ has principal base blocks for $G,M$. It has, for intermediate $J$, both ordinary and mixed relations on $(\chi,\Omega(\chi))$ coefficient fibers.
\end{lemma}
\begin{proof}
For $G=\mathrm{Sp}_{2n}(q)$ with $q$ odd, take
$P\in\operatorname{Syl}_2(G)$. Use the pair from \cite[Section 5]{RuhstorferSchaefferFryLieTwo}, with $\Irr_{2\prime}(G)\xrightarrow{\Omega}\Irr_{2\prime}(M)$ and $N_G(P)\leq M<G$.
Moreover, $M$ is stable under
$\operatorname{Aut}(G)_P$. If $q\equiv1\pmod8$, $M$ normalizes a split maximal torus $T$ and equals $N_G(T)$. If
$q\not\equiv1\pmod8$ and $n=2^k\geq2$, take
$M=\mathrm{Sp}_n(q)\wr C_2$ with the actual symplectic
block interchange $s$ satisfying $s^2=1$. Otherwise,
let $m$ be the largest binary packet in $n$ and take
$M=\mathrm{Sp}_{2(n-m)}(q)\times\mathrm{Sp}_{2m}(q)$.
In the latter two cases, $q$ has odd field exponent. For $s$ retain factor labels and signs. Nonprincipal $G$ series retain rank-one cuspidal $\lambda$.

By \cite[Remark 3.12]{BroughRuhstorferMaxDefectTwo},
$\operatorname{Irr}_{2'}(G)=\operatorname{Irr}_0(B_0(G))$.
The corresponding characters of $M$ also lie in
$B_0(M)$. For the torus $M$, Lemma~\ref{lem:C-two-split-torus-model} applies. For wreath $M$, use smaller-rank principal blocks $b_0$, their product $b$ with unique cover across the normal $2$-group quotient. For unequal-rank product $M$, its principal blocks have tensor product $b_0$. Thus $(\chi,\Omega(\chi))$ has the required base blocks at $M$ before the ordinary upgrade.

Choose $\sigma\in\mathcal H_2$ fixing $2$-power roots and squaring odd roots $\zeta$. If $q\equiv\pm1\pmod8$,
the relevant odd-degree characters are $\sigma$-fixed.
If $q\equiv\pm3\pmod8$, choose a non-inner diagonal $a\in N_{\mathrm{CSp}_{2n}(q)}(P)$ such that
\refstepcounter{equation}\label{eq:C-two-compensator}\(\chi^{a\sigma}=\chi,\;
 \Omega(\chi)^{a\sigma}=\Omega(\chi).\)
For $a\sigma$, compensation uses the three $G$ Harish--Chandra configurations in \cite[Section 5]{RuhstorferSchaefferFryLieTwo}. The $G$ principal series uses quadratic character $\xi$ on the component factor. In other $G$ series, $\chi$ shares rank-one cuspidal $\lambda$ with its first smaller-rank factor. $\lambda$ thus has diagonal interchange compensating its $\sigma$ interchange. The pair $(\chi,\Omega(\chi))$ supplies the common comparison function at $a\sigma$.

Choose $a$ in its class, adjusted by Sylow $G$-conjugacy, inner on $G$, so characters are unchanged. Since $M$ is stable, the local pair $(\chi,\Omega(\chi))$ is retained. Both $a^2$ and its commutator $[a,F]$ with a field lift $F$ remain returns in the representations of $(\chi,\Omega(\chi))$. The chosen $a$ need not have order $2$, and the ordinary outer group is $C_2\times C_f$. For an
ordinary inertia image $A$, its odd Hall subgroup $C$
is cyclic and $A=C\times A_2$. A line on $C$ extends
uniquely with trivial restriction to $A_2$. Conjugation
by $a$ is trivial on this quotient, while $\sigma$
squares its odd-order values. Thus $a\sigma$ in \eqref{eq:C-two-compensator} squares quotient lines for $C$. Use the joint stabilizer of $(\chi,\Omega(\chi))$, without requiring each $\chi$ to be $\sigma$-fixed separately.

Use the same $P$-stable odd-field lifts for $G,M$. For split $M$, write $q=q_0^c$ with $c$ odd, where $q_0$ retains the full $2$-part of the field exponent of $q$. The two-torus $T_2$ and Tits root lifts use the $q_0$ model. For the other cases, $q$ has odd field exponent $f$. Choose rank-one quaternion Sylow subgroups $Q_i$ and form binary wreath products inside $G_0$ over the prime field. Thus $M$ and $P$ are retained.

In the action image, $x=gb$ centralizes $P$, with $b$ one of the chosen $P$-stable
outer representatives. Then $g\in N_G(P)\leq M$,
giving the required centralizer inclusion in $M$. Odd-order tests have image in $C$, and the common mixed compensator $a\sigma$ fixes $(\chi,\Omega(\chi))$ and normalizes each intermediate group $J$. Its conjugation on $C$ is trivial. Thus $(\chi,\Omega(\chi))$ uses the principal-block argument. On $C$, linearize its factor using common cochain $\alpha$. Tensor both extensions with line $\nu$ from the mixed comparison, making them $a\sigma$-fixed. For $C$, covering blocks form an $\mathcal X$-torsor, with $\mathcal X$ the odd quotient-line group. Under $a\sigma$, squaring fixes one block $b_*$. Thus $b_*$ is the principal covering block. For $C_0\leq C$, principal blocks are Brauer partners at $N_{GC_0}(P)\leq MC_0$.

Every odd centralizing test $x$ from \cite[Theorem 4.4]{NavarroSpath} lies in the odd layer $C$. Thus the common trace comparison upgrades $(\chi,\Omega(\chi))$ to ordinary block relation on intermediate $J$. Quotient twists and restriction of $(\chi,\Omega(\chi))$ retain inverse-factor coefficients on $(G,M)$ models as before. For $\chi$ satisfying only \eqref{eq:C-two-compensator}, use joint stabilizer with $\Omega(\chi)$.
\end{proof}

\begin{lemma}\label{lem:C-two-recursive-normalizer}
For $M$ in Lemma~\ref{lem:C-two-global-to-M}, take the wreath case $H\wr C_2$ or an unequal-rank product $H_1\times H_2$. Use smaller-rank principal-block systems $\mathcal B$. Thus their mixed systems compose along $M\to N_G(P)$ with actual field returns $F$ and diagonal returns. Thus the pair $(\chi,\psi)$ retains ordinary fibers and mixed functions.
\end{lemma}
\begin{proof}
$n=1,2$ were already constructed. If $M=H\wr C_2$, where $H=\mathrm{Sp}_n(q)$, take $R\in\operatorname{Syl}_2(H)$ and write
$D_0=R\times R$ and $P=D_0\rtimes\langle s\rangle$.
Tensor smaller systems using literal flip $s$. The Clifford upward interface yields $M\longrightarrow U=N_M(D_0)=N_H(R)\wr C_2$.
The quotient $N_H(R)/R$ has odd order, hence is solvable. $R$ is a two-group, so $N_H(R)$ and $U$ are solvable. Hence $U$ has a closed-solvable system yielding $U\longrightarrow N_U(P)=N_M(P)=N_G(P)$.
Relevant odd-degree wreath characters extend $\mu\otimes\mu$ with two signs matching the original $(\chi,\psi)$ signs, and the normal $2$-group quotient gives unique principal cover $b$. Each recursive rank $r$ is smaller than $n$.

For $M=H_1\times H_2$ of unequal ranks, tensor systems for $H_1,H_2$. Thus $P$ and $N_G(P)$ are the actual products. For $M$, the actual diagonal $d$ acts on equal factors, and $F$ commutes with the flip $s$. The nonprincipal-series rank-one character $\lambda$ is unchanged. For the global-to-$M$ relation, align associated representations using cochain $\alpha$ and common similarity. Thus $(\chi,\psi)$ keeps ordinary fibers and $M$ mixed functions.
\end{proof}

\begin{proposition}
For $G=\mathrm{Sp}_{2n}(q)$ with $q$ odd and $P\in\operatorname{Syl}_2(G)$, the principal-block correspondence $\Omega$ of \cite[Section 5]{RuhstorferSchaefferFryLieTwo}, at its specified subgroup $M\geq N_G(P)$, has mixed ordinary relation on intermediate $J$ for all coefficients. Both matched characters $(\chi,\psi)$ kill $Z(G)$, and this relation descends to $G/Z(G)$.
\end{proposition}
\begin{proof}
For $M\geq N_G(P)$, Lemma~\ref{lem:C-two-global-to-M} gives the global-to-$M$ mixed ordinary block relation. For $N_G(P)=P$, Lemma~\ref{lem:C-two-split-torus-model} gives its split model at $P$. For wreath or unequal-rank $M$, Lemma~\ref{lem:C-two-recursive-normalizer} gives recursive systems for $N_G(P)$.

Each quaternion rank-one Sylow subgroup $Q_i$ has central involution $z_i$ in $Q_i\prime$. Their product is $-I$, so $-I\in P'$. For the split model, use $[t,w]=-I_i$ in each rank-one factor, with $t$ of order $4$ and $w$ the actual Weyl lift. Since $P\prime\leq G\prime$, every determinant character of $G$ is trivial on $-I$. On an irreducible representation affording $\chi$, the central element $-I$ acts as a scalar $\lambda\in\{1,-1\}$. As $\chi(1)$ is odd and $\det\chi(-I)=1$, one has $\lambda=1$. The same argument for odd-degree $\psi$ on $P$ shows that both characters kill $Z(G)=\langle-I\rangle$.

The quotient $G/Z(G)$ preserves blocks, odd degrees and $2\prime$ group-order factors. For odd centralizing $x$ downstairs, choose an odd-order lift $\tilde x$. Its action on $P$ is the identity modulo $Z(G)$. Such automorphisms of $P$ form a $2$-group. Hence $\tilde x$ centralizes $P$. Thus $\chi,\psi$ traces and factors descend. Any $h$ among the mixed functions descends. Moreover, $N_{G/Z(G)}(P/Z(G))=N_G(P)/Z(G)$.
\end{proof}

\section{General blocks at the prime two}\label{sec:C-general-two}

\begin{lemma}\label{lem:C-general-two-Levi-source}
Let $G=\mathrm{Sp}_{2n}(q)$ with $q$ odd, let $s$ be semisimple of odd order in $G^*=\mathrm{SO}_{2n+1}(q)$, and let $L$ be the actual dual Levi of $C_{G^*}(s)$. The centralizer $C_{G^*}(s)$ is connected. Moreover, the block in $\mathcal E_2(G,s)$ has source $\lambda_s B_0(L)$ with common defect $R\in\operatorname{Syl}_2(L)$. Furthermore, factor and solvable systems for $L$ give source correspondence at $N_L(R)$, retaining the actual $b_L=\lambda_sB_0(L)$ source factor and ordinary coefficient fibers.
\end{lemma}
\begin{proof}
$G^*=\mathrm{SO}_{2n+1}(q)$ is the dual group. Since $s$ has odd order, it has no $-1$-eigenspace. Its $1$-eigenspace $V_1$ is nondegenerate of dimension $2a+1$. The remaining eigenvalues of $s$ form reciprocal packets $\Omega$. Moreover, on each $\Omega$, centralizer determinants cancel. Thus elements centralizing $s$ have determinant $1$ on $V_1$, and $C_{G^*}(s)=\mathrm{SO}(V_1)\times\prod_i\mathcal A_i$ is connected. Its finite factors are $\mathcal A_i^F=\mathrm{GL}_{m_i}(q^{d_i})$ or $\mathrm{GU}_{m_i}(q^{d_i})$. Thus $-1$ contributes no additional orthogonal component.

The $C_{G^*}(s)$ centralizer is an $F$-stable Levi $L^*$. Let $L=\mathbf L^F$ be the actual dual Levi in $G$. If $s\ne1$, then $L$ is proper. If $s=1$, use the unipotent two-block $B_0(G)$ treated above. By classification \cite[Proposition 1.5.2]{EnguehardJordanBlocks} and Mackey \cite{BonnafeMichelMackey}, $\mathcal E_2(G,s)$ has one block with source $b_L=\lambda_sB_0(L)$, where $\lambda_s$ has odd order, and $R\in\operatorname{Syl}_2(L)$ is a common defect group.

Take $K=[\mathbf L,\mathbf L]^F$. This algebraic-derived definition of $K$ applies at small parameters. Since $G$ is simply connected symplectic, $K$ is the actual product $K=\mathrm{Sp}_{2a}(q)\times\prod_i\mathrm{SL}_{m_i}(q^{d_i})\times\prod_j\mathrm{SU}_{m_j}(q^{d_j})$. Moreover, $L/K$ is abelian. For $\mathrm{Sp}_{2a}(q)$ use the principal-$2$-block system of Section~\ref{sec:C-principal-two}. For $\mathrm{SL}_{m_i}(q^{d_i})$ and $\mathrm{SU}_{m_j}(q^{d_j})$, use Section~\ref{sec:a-two-regular}, including its rank-$2$ systems. Dimension-$1$ factors of $K$ use identity. Small solvable factors of $K$ use solvable-class systems from \cite[Remark 5.5]{ChenReduction}, so $K$ has the required factor systems at $2$.

Put $D_0=R\cap K$. Tensor factor systems for $D_0$, and the upward Clifford interface yields $L\longrightarrow U=N_L(D_0)$. Moreover, retain both parts of $L/K$, nonextendible fibers and all ordinary coefficients. $U$ is solvable. Indeed, each factor $M$ of $K$ has an odd solvable Sylow-$2$ normalizer quotient. Its inner-diagonal enlargement $\widehat M$ has abelian quotient $\widehat M/M$. No new outer factor permutations in $L$ occur. Its kernel centralizing $K$ is toral and abelian, so $U\longrightarrow N_U(R)=N_L(R)$ follows by solvable systems. Tensor by $\lambda_s$ at both ends. If $\lambda_s$ lacks a genuine inertia extension, retain $\lambda_s(k_{u,v})$ as actual factor on both ends. $b_L$ then has the source with $\lambda_s$ coefficient fibers.
\end{proof}

\begin{proposition}
Let $G=\mathrm{Sp}_{2n}(q)$ with $q$ odd, and let $s\in G^*$ be semisimple of odd order. Let $B$ be the block in $\mathcal E_2(G,s)$, with source $\lambda_sB_0(L)$ on the actual dual Levi of $C_{G^*}(s)$. For common defect $R$, the source system transports to $N_G(R)$, preserving $B$ mixed comparisons and every ordinary coefficient. $B$ central characters are preserved. For $W\leq Z(G)$ common to both sides, descent holds.
\end{proposition}
\begin{proof}
$L$ is the actual dual Levi of $C_{G^*}(s)$. Put $b_L=\lambda_s B_0(L)$ and choose $R\in\operatorname{Syl}_2(L)$. By Lemma~\ref{lem:C-general-two-Levi-source}, $b_L$ has common defect $R$ and source correspondence at $N_L(R)$, including the actual factor of $\lambda_s$ and ordinary coefficient fibers.

$L\leq G$ gives field maps, diagonal representatives $d$, and actual coset returns. For $c$ a similitude scalar, $c^2$ is its multiplier. Moreover, $c$ retains its Frobenius returns. The $L$ lifts enter the Jordan square.

Then $G\leq\widetilde G=\mathrm{GSp}_{2n}(q)$ is the regular embedding, and put $\widetilde L=LZ(\widetilde G)$. No independent graph automorphism occurs for $G$ here. Accordingly, apply \cite[Proposition 5.7 and Theorems 5.8, 5.11]{RuhstorferJordan} with graph part $1$, whose graph-order condition leaves the $2$-part of the field action intact.

$\mathcal C$ is the Jordan splendid complex. Write $X_{\mathrm{top}}$ for its top bimodule. Next, for $\Delta R$, apply the Brauer construction to $\mathcal C$, then truncate blocks and use actual $R$-normalizer induction. These give $G$--$L$ Morita arrows.
\[
\begin{array}{ccc}
 \operatorname{Irr}_0(G,B)&\longleftrightarrow&\operatorname{Irr}_0(L,b_L)\\
 \downarrow&&\downarrow\\
 \operatorname{Irr}_0(N_G(R),B_R)&\longleftrightarrow&
                       \operatorname{Irr}_0(N_L(R),b_R).
\end{array}
\]
However, no separate $G$--$L$ character-triple relation is asserted. $Q=R$ is used locally, characteristic in $R$. $N_G(R)$ is the actual endpoint, without imposing $C_G(R)\leq L$.

Moreover, the bimodule $X_{\mathrm{top}}$ has genuine action of $(G\times L^{\mathrm{opp}})\Delta(\widetilde L\langle F_0\rangle)$. Let $\mathcal X$ be the scalar-restriction product variety. $F_0$ acts on $\mathcal X$ by literal cyclic shift. $X_{\mathrm{loc}}$ is the local object with $X_{\mathrm{top}}$ lifts. If an ordinary element $g$ moves $B$, first sum $\operatorname{Orb}(B)$. Write $I_B$ for the inertia of $B$. Apply Fong--Reynolds before passing to $I_B$. For each ordinary intermediate group $H$ and inverse-factor coefficient $\Xi$, the source system $\mathcal S$ gives the block square equivariantly. $R$ is the common defect. For each $\chi$, the Jordan degree formula preserves $\operatorname{ht}(\chi)$. For positive-degree regular parents $\rho$, retain whole fibers.

$\mathcal C$ has constant integral $2$-adic coefficients. A coefficient automorphism $\sigma$ sends $s$ to $s^{2^j}$ and commutes with maps of $\mathcal X$, the $\Delta R$-Brauer construction and normalizer induction. Moreover, $\langle s\rangle=\langle s^{2^j}\rangle$, so $C_{G^*}(s)$ and $L^*$ are unchanged. Packet movement uses actual $L$-transport. Then compare ordinary Sylow-$2$ integral directions. The field $2$-part literally shifts factors. Moreover, diagonal $2$-parts use $\Delta\widetilde L$ by the same left--right action. $\widehat g$, any changed lift, uses its actual $L$-return first. For an ordinary Sylow-$2$ subgroup $P$, the relative mixed-function ratio $\beta$ is trivial.

Morita actions for $\mathcal S$ are genuine, with common factor. Thus $\beta$ is an ordinary linear character. $P\leq\ker\beta$ makes the image of $\beta$ odd-order. The common $\Delta R$ Brauer object $\mathcal B$ gives equal residues, so $\beta$ reduces to $1$. In characteristic $2$, reduction separates odd-order roots. Thus $\beta=1$. Both full diagonal and field $2$-parts, all of $\mathcal H_2$, and the coefficient spaces are retained. $\lambda_s$ and nonprincipal characters need not be $\sigma$-fixed separately.

Moreover, the central involution $z$ is the same scalar in $G$ and $L$. On $X_{\mathrm{top}}$, left and right $z$ actions cancel. Thus global $G$, source $L$ and local characters share central character $\omega_\chi$. A nonprincipal height-zero character $\chi$ may be faithful on $z$ and remain in the system.

$W\leq Z(G)$ is any common central kernel. Then $W\leq R$ is a central $2$-group. For an odd-order test $\bar g$ downstairs, use an odd-order lift $g$. Its action on $R$ is the identity modulo $W$ and a $2$-element, hence trivial. For $\chi$ with $W\leq\ker\chi$, trace relations and degrees descend. $W$-quotients preserve odd group-order factors. $N_{G/W}(R/W)=N_G(R)/W$ holds. Thus $W=1$ retains faithful usual-cover characters, while $W=Z(G)$ gives $G/Z(G)$ for selected characters killing $Z(G)$.
\end{proof}

\section{Sources at odd primes}\label{sec:C-parameters}

\begin{lemma}\label{lem:C-odd-parameter-valuations}
Let $\ell$ be odd with $\ell\nmid q$. For orthogonal factors $\mathrm{SO}_{2a+1}(q)$ and $\mathrm{SO}_{2b}^{\varepsilon}(q)$, the valuations hold for either type $\varepsilon$. For an isolated involution parameter in $H=\mathrm{SO}_{2n+1}(q)$, the resulting index formula filters global $\ell'$-degrees, preserving characters of height $0$ in blocks of smaller defect.
\end{lemma}
\begin{proof}
For $\ell$, put $d=\operatorname{ord}_\ell(q)$ and $e=d/\gcd(d,2)$. Let $\tau=1$ if $d$ is odd and $\tau=-1$ if $d$ is even, and put $\alpha=v_\ell(q^e-\tau)$.
Set $A=\lfloor a/e\rfloor$. For $b>0$, set
$M=\lfloor b/e\rfloor-\delta$, where $\delta=1$
exactly when $e\mid b$ and
$\varepsilon\ne\tau^{b/e}$. Otherwise $\delta=0$.
For $b=0$, take $M=0$. Order formulas and exponent lifting give $\ell$-valuations
\[
 v_\ell(|\mathrm{SO}_{2a+1}(q)|)=\alpha A+v_\ell(A!),
 \;
 v_\ell(|\mathrm{SO}_{2b}^{\varepsilon}(q)|)=\alpha M+v_\ell(M!).
\]
Indeed, an active factor $q^{2i}-1$ has $e\mid i$.
Writing $i=ej$, lifting the exponent gives
$v_\ell(q^{2ej}-1)=\alpha+v_\ell(j)$. Summing over $1\leq j\leq A$ gives the expression for $\mathrm{SO}_{2a+1}(q)$. For $\mathrm{SO}_{2b}^{\varepsilon}(q)$, if $e\nmid b$, the final factor
$q^b-\varepsilon$ contributes nothing and there are
$\lfloor b/e\rfloor$ active factors with $i<b$.
If $e\mid b$, the final factor $q^b-\varepsilon$ restores the last term exactly when $\varepsilon=\tau^{b/e}$.
The component of order $2$ has no $\ell$-valuation.

For an isolated involution $s$, put $W=\lfloor n/e\rfloor$. The index for $H$ is
\[
 v_\ell(\bigl(\lvert H\rvert/\lvert C_H(s)\rvert\bigr))=
 \alpha(W-A-M)+v_\ell(W!)-v_\ell(A!)-v_\ell(M!),
\]
as in \cite[Proposition 5.13]{GMdraft}. The vanishing $v_\ell(|H|/|C_H(s)|)=0$ filters global $\ell'$-degree characters. A height-zero character $\chi$ in smaller-defect block $b$ can have degree divisible by $\ell$. A positive value does not exclude $b$. Their core and weight constructions use $D$.
\end{proof}

\begin{lemma}
For a semisimple $\ell'$-parameter $s$ in $H=\mathrm{SO}_{2n+1}(q)$ with odd $\ell\nmid q$, the full centralizer $C_H(s)$ and minimal Levi are determined by $V_+,V_-,V_i$ below. For $b>0$, the component from $V_-$ has order $2$. The valuations hold for either type $\varepsilon$ and distinguish global $\ell'$-degree from height $0$ in a smaller-defect block.
\end{lemma}
\begin{proof}
For $\ell\nmid q$, take a
semisimple $\ell'$-element $s$ in the dual group
$H=\mathrm{SO}_{2n+1}(q)$. Decompose its orthogonal module $V$ as
\[
 V=V_+\perp V_-\perp\mathop{\perp}_i V_i,
 \; \dim V_+=2a+1,\; \dim V_-=2b,
 \; a+b+\sum_i d_i m_i=n.
\]
Thus $V_+$ and $V_-$ are the $1$- and $-1$-eigenspaces. The other reciprocal packets $V_i$ are even dimensional, and $\det(s)=1$ makes $V_-$ even dimensional. Hence $V_+$ has odd positive dimension.
When $b>0$, let $\varepsilon$ be the orthogonal type
of $V_-$. Since determinants cancel on each packet $V_i$, the full centralizer is
\refstepcounter{equation}\label{eq:C-odd-full-centralizer}$C_H(s)=S\bigl(O(V_+)\times O(V_-)\bigr)\times\prod_i\mathcal A_i,$
where finite $\mathcal A_i$ are general linear or unitary. Thus $C^\circ_{\mathbf H}(s)$ has the special orthogonal factors for $V_+,V_-$. It equals the full centralizer for $b=0$. For $b>0$, the component group has order $2$.

For $b>0$, choose a rational reflection $r_-$ in a nonisotropic
vector of $V_-$ and put $c=(-I_{V_+},r_-,1)$. Thus $c$ is rational of determinant $1$ and satisfies $c^2=1$. It centralizes $\mathrm{SO}(V_+)$ and induces reflection on $\mathrm{SO}(V_-)$. For $b=1$, that action is inversion. Thus $C_H(s)$ in \eqref{eq:C-odd-full-centralizer} can also be written as
$\mathrm{SO}_{2a+1}(q)\times O_{2b}^{\varepsilon}(q)
                      \times\prod_i\mathcal A_i.$
This decomposition is in $H$. A chosen primal lift $\widehat c$ of $c$ in $G$ or a similitude group can have $\widehat c^2\ne1$.

Now take the minimal Levi
$\mathbf L^*=C_{\mathbf H}(Z^\circ(C^\circ_{\mathbf H}(s)))$
and its actual dual Levi $\mathbf L\leq\mathbf G$.
For $b=0$, the connected centralizer is $\mathbf L^*$, which contains the full centralizer. For $b\geq2$, the connected center of $\mathrm{SO}(V_-)$ is finite. The Levi retains $\mathrm{SO}_{2(a+b)+1}$ on $V_+\perp V_-$ and the
other packets. The component $c$ lies in the residual factor, so $C_H(s)$ lies in $\mathbf L^*$.

For $b=1$, the negative factor is a torus $T_-$. Inversion of $T_-$ lies outside $\mathbf L^*$, giving a relative component of order $2$. Put $L=\mathbf L^F$
and $N=N_G(\mathbf L,e_s^L)$. By the relative-normalizer identification, $N=L$ for $b=0$ or $b\geq2$, and $N/L=C_2$ for $b=1$. The rational reflection $r_-$ and Lang's theorem for $\mathbf L$ supply a finite-point representative when $b=1$.

For each nontrivial reciprocal packet $V_i$, there is a central semisimple scalar $s_i$ on its dual Levi factor $\mathbf L_i^*$. Its source $B_i$ is unipotent on $K_i$, linear or unitary, with scalar twist $\lambda_i$ from $s_i$. Moreover, the primal factor is $G_0$, residual and symplectic. Its dual factors $\mathrm{SO}(V_+),\mathrm{SO}(V_-)$ are not independent primal factors. For $V_i\ne0$, the rank of $G_0$ is below $n$. Without such packets, $s$ is $1$ or an involution, as in the proof of \cite[Proposition 5.13]{GMdraft}. For $b\geq2$ at full rank and relative component $b=1$, retain the respective constructions.

For $b=1$, the primal rank-$1$ torus has actual normalizing lift $w$ with
\refstepcounter{equation}\label{eq:C-odd-rankone-return}$wtw^{-1}=t^{-1},\; w^2=h(-1).$
The element $h(-1)$ lies in the rank-one Levi $L_1$ and need not equal $-I$ in $G$. The negative parameter has source line $\lambda$, quadratic and possibly $-1$ on $h(-1)$. Then its extension operator has square $-I$, and fourth roots with their $\mathcal H_\ell$ action stay in the model.

For $e$, the active degree-$e$ packet of
\cite[Section 5.1]{GMdraft} has actual words $v=u^f$,
$v^{2e}=t_{-1}$ and $u^{2ef}=t_{-1}$. These returns stay in block corner $B$. Moreover, it supplies commutators $[F,\delta_{\rm diag}]$ and similitude multipliers $\kappa$ for field and diagonal lifts $F,\delta_{\rm diag}$. Use the regular-parent model $\mathcal R$ of \cite[Section 6.2]{Feitdraft} with its selected root $\xi$ and field operator. On each associated multiplicity space, the field action is induced by conjugating the Hom maps with the same source and parent operators. Using these operators at both ends $(\mathcal P,\mathcal Q)$ retains the chosen root and its actual return in the common model $\mathcal S$.

For $s\ne1$ with eigenvalues $\pm1$ only, use the rational GSpin lift $\tilde s$ and regular parent $\widetilde\chi$ of \cite[Lemma 6.5]{Feitdraft}. Its
dual unipotent label is $\psi_-\otimes\psi_+$ on
$\mathrm{SO}_{2b}^{\varepsilon}(q)\times
\mathrm{SO}_{2a+1}(q)$. If the label $\psi_-\otimes\psi_+$ is component-fixed, $\widetilde\chi|_G$ splits into $\chi_1,\chi_2$ interchanged by the diagonal. If $\psi_-\otimes\psi_+$ has orbit length $2$, the restriction $\widetilde\chi|_G$ is irreducible and diagonal-fixed. For $\widetilde\chi|_G$, this occurs precisely when $b$ is even, $\varepsilon=+$ and negative symbol $\Lambda_-$ is degenerate, including factor exchange for $\mathrm{SO}_4^+$.

The constituents $\chi$ are field-fixed. Their scalar at $z=-I$ is
\refstepcounter{equation}\label{eq:C-isolated-central-scalar}$\frac{\chi(z)}{\chi(1)}=\varepsilon\,\eta_q((-1)^b).$
The scalar $\chi(z)/\chi(1)$ in \eqref{eq:C-isolated-central-scalar} is $1$ on the length-$2$ component-orbit branch, but can be $-1$ otherwise. For $s$, the system retains faithful characters $\chi$ on the usual cover, parent fibers $\mathcal F$, quadratic self-twist intertwiners $T$ and common mixed functions $h$. The $C_H(s)$ symbols are even-orthogonal, not primal $D$-block labels.

For $\varepsilon$, Lemma~\ref{lem:C-odd-parameter-valuations} gives valuations and index for $s$. It distinguishes global $\ell'$-degree from height $0$ in smaller-defect blocks.
\end{proof}

\section{Blocks with unipotent sources}\label{sec:C-unipotent}

\begin{lemma}\label{lem:C-unipotent-actual-corners}
Let $G=\mathrm{Sp}_{2n}(q)$, let $\ell\nmid q$ be odd, with unipotent parameters $e,\tau$. Let $\kappa$ be a defect-$0$ unipotent core of rank $c$ and weight $w>0$, write $n=c+ew$, $T=C_{q^e-\tau}$, $Q=(T_\ell)^w$, $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$ and $D=Q\rtimes P$. Then the packet on $M=N_G(Q)$ has the actual return \eqref{eq:C-unipotent-actual-packet}. Its source $M$ corner and endpoint corner on $N_G(D)$ correspond under Brauer.
\end{lemma}
\begin{proof}
Now fix core $\kappa$ of rank $c$ and positive weight $w$, with $n=c+ew$. Use $K=\mathrm{Sp}_{2c}(q)$, $T=C_{q^e-\tau}$, $Q=(T_\ell)^w$, $m=2e$, $W=C_m\wr\mathfrak S_w$, $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$ and $D=Q\rtimes P$.
$\kappa$ is the defect-$0$ core character of $K$. For $w=0$, the endpoint is $G$ for the defect-$0$ block, using identity. $w>0$ uses trace-alternating packets of \cite[Section 5.1]{GMdraft}, with $e$ odd in positive type. Then use $R(x,y)=(x^q,y^q)$, $J(x,y)=(y,-x)$ and $h=RJ$. These satisfy $R^e=1$, $J^2=t_{-1}$ and $RJ=JR$. In negative type, $h=v$ acts on the norm-$1$ packet. Thus both give
\refstepcounter{equation}\label{eq:C-unipotent-actual-packet}$h^m=t_{-1}$ and $hth^{-1}=t^u$. Here $u=-q$ if $\tau=1$, and $u=q$ if $\tau=-1$.
Moreover, the exponent $u$ has order $m$ modulo the relevant $\ell$-power, and $m\mid\ell-1$. The literal place permutations of $Q$ are symplectic block-swap matrices. Moreover, $M=N_G(Q)$ is the product of $K$ with the actual packet wreath. Retain $h^m=t_{-1}$ before taking the block corner.

Put $T'=T_{\ell'}$ and let the source block $c_M$ cover $\kappa$ and the trivial character of $(T')^w$. Since $t_{-1}\in T'$, it acts trivially on $c_M$. Choose a splitting modular system $(\mathbb K,\mathcal O,k)$ sufficiently large. The source realization gives
\refstepcounter{equation}\label{eq:C-unipotent-source-corner}$\mathcal OMc_M\cong\operatorname{Mat}_{\kappa(1)}(\mathcal O)\otimes\mathcal OS,\, S=Q\rtimes W.$
The action of $W$ on $Q$ is faithful, so $C_S(Q)=Q$. The normal $\ell$-subgroup $Q$ lies in every block defect. Moreover, $Q$ has orthogonal Brauer images, giving one $\ell$-block of $S$. At height $0$, the source includes the $\ell'$-degree characters of $S$, retaining every nontrivial $\ell$-power color.

By Lemma~\ref{lem:B-characteristic-wreath-base}, $Q$ is $D$'s distinguished maximal abelian normal base. $N_G(D)\leq M$ follows. For $x\in(T')^w$, $x$ normalizes $D$ exactly when $x$ is $P$-fixed. Retain the actual $h$-lifts and the place permutations in $N_{\mathfrak S_w}(P)$. Thus $\mathcal O N_G(D)c_D\cong\operatorname{Mat}_{\kappa(1)}(\mathcal O)\otimes\mathcal OJ$, where $J=N_S(D)=Q\rtimes N_W(P)$ and $N_W(P)=(C_m)^P\rtimes N_{\mathfrak S_w}(P)$. Brauer retains the same core idempotent $e_\kappa$. The relative torus-averaging unit is $|T'|^{w-o(P)}$. Its residue is one because $\ell-1$ divides $w-o(P)$. Thus $c_M,c_D$ are actual Brauer-corresponding blocks at $M,N_G(D)$.
\end{proof}
\begin{proposition}
For a unipotent core $\kappa$ of rank $c$ and weight $w>0$, with $n=c+ew$, put $Q=(T_\ell)^w$, $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$ and $D=Q\rtimes P$. The actual packet corner on $M=N_G(Q)$ gives a mixed block relation to $N_G(D)$. It retains the actual field return $h^{2e}=t_{-1}$, every primary color and common $\kappa$ core scalar.
\end{proposition}
\begin{proof}
Then retain $K=\mathrm{Sp}_{2c}(q)$, $T=C_{q^e-\tau}$, $Q=(T_\ell)^w$, $m=2e$, $W=C_m\wr\mathfrak S_w$, $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$, $D=Q\rtimes P$, $M=N_G(Q)$, $S=Q\rtimes W$, $J=N_S(D)$ and $T'=T_{\ell'}$. For packet $h$ and exponent $u$ in \eqref{eq:C-unipotent-actual-packet}, Lemma~\ref{lem:C-unipotent-actual-corners} gives $M,N_G(D)$ source and endpoint corners, retaining $h^m=t_{-1}$ and common core idempotent $e_\kappa$.

Apply the monomial wreath system with $m$ and $u$. By $m\mid\ell-1$, coefficient roots $\mu_m$ lie in the fixed field. $C_m$ acts freely on nonzero colors $c_\Omega$, yielding the stated inertias. Faithfulness on $Q$ gives the actual quotient action. For $u=-q$, positive type meets these conditions. $\theta\in\operatorname{Irr}(Q)$ is a $P$-fixed label, with inertia quotient $W_\theta=(C_m\wr\mathfrak S_{w_0})\times\prod_{\Omega\ne0}\mathfrak S_{w_\Omega}$. At height $0$, multiplicities $w_0,w_\Omega$ satisfy the no-carry condition, and $\eta\in\operatorname{Irr}_{\ell'}(W_\theta)$. For $W_\theta$, use common core-tower maps. $t$ is a mixed color multiplier. $j(t,\Omega)$ gives recovery exponents common to $S,J$, with the same place matrices. Then $u^{j(t,\Omega)}c_{t\Omega}=t c_\Omega$ and $j(ts,\Omega)=j(t,s\Omega)+j(s,\Omega)\pmod m$. The ordinary $W_\theta$ multiplication factors agree. At $t$, mixed functions agree. $\mathbb Q(\mu_m)$ is fixed by $\mathcal H_\ell$ and is the relative model field. $\theta$ may have primary roots moved by $\mathcal H_\ell$. The common model retains them.

Let $H$ be the product of packet elements $h$. The defining-prime field action $\beta_p$ on corner \eqref{eq:C-unipotent-source-corner} satisfies $\beta_p^f=\operatorname{Int}(H^k)$, where $k=e+1\pmod{2e}$ if $\tau=1$, and $k=1$ if $\tau=-1$ Then $e_1$ is the trivial torus idempotent. $R=h^{e+1}t_{(-1)^{(e+1)/2}}$ is the actual positive-type word. $T'$ moreover contains the extra carry. First $e_1$ must act on both sides. Then $e_1$ makes the carry act trivially. Moreover, $u^f=v=h$ is the negative-type word. $h^{2e}=t_{-1}$ is retained. For zero-color factors, $H$ uses global multiplicity $w_b$ and local orbit count $o(P_b)$. Since $\ell-1\mid w_b-o(P_b)$ and $m\mid\ell-1$, these values agree. For nonzero colors $\Omega$, both ends share recovery elements. At $S,J$, use the same representation $R_\kappa$ and field operator. The relation $\alpha^f=\omega$ from \cite[Proposition 6.3]{Feitdraft} and the actual field return are retained on both sides of the common $R_\kappa$ model. Although $\kappa$ is rational, its chosen root $\alpha$ need not equal $1$. Choose a two-primary nonsquare $z\in\mathbb F_q^\times$. In positive type take $d_z(x,y)=(zx,y)$. Then $d_zJd_z^{-1}=t_zJ$ and $d_zRd_z^{-1}=R$, where $t_z\in T'$. In negative type, choose $b$ two-primary, with $b^{q^e+1}=z$, and multiply by $b$. Then $T$ is norm-$1$, and the $h$-commutator of $b$ is two-primary in $T$. Use multiplier $z$ on every packet. The $\mathfrak S_w$ place permutations are unchanged.

Moreover, $c_M,c_D$ carry the actual diagonal $\delta$, acting trivially on $S,J$. Moreover, with common central scalar $z_0$, the active parts of $\delta^2$ and its field commutator lie in $T'$. $z$ and, in negative type, $b$ are chosen two-primary. Then on $K$, take the canonical unipotent $\mathrm{GSp}_{2c}$ parent. Its actual model contains $R_\kappa$ and similitude/field operators of \cite[Proposition 6.3]{Feitdraft}. Moreover, $R_\kappa$ retains diagonal $\delta$, its square and cross-return. $s_0$ represents scalar similitudes acting center-trivially. $\kappa(-I)=\kappa(1)$. For $c=0$, the core is absent and $\delta$ acts trivially on both active corners. $C_2\times C_f$ remains the ordinary quotient for all $c$, possibly noncyclic.

Take an $\ell'$-test $x$ centralizing $D$, hence $Q$, in the common associated system on $S,J$. By faithfulness of $W$ on $Q$, $x$ induces identity on $W$. The remaining $Q$-valued cocycles form an $\ell$-group, so the $\ell'$-test acts trivially on $S$. In this corner, $\delta$ acts trivially. First return $\beta_p$ by the actual word. $\zeta$ is the common active-operator scalar. $|S|_{\ell'}\zeta$ and $|J|_{\ell'}\zeta$ are their normalized traces.

The index $|S|/|J|$ counts Sylow $\ell$-subgroups, so $|S|/|J|\equiv1\pmod\ell$. Restoring $K$ multiplies both traces by $|K|_{\ell'}\operatorname{Tr}R_\kappa(x)/\kappa(1)_{\ell'}$. Integrality follows from defect-zero $\kappa$. Apply the block-trace criterion through $M,N_G(D)$ Brauer corners. Thus $S,J$ include every ordinary intermediate $U_{\mathrm{mid}}$ and inverse-factor coefficient $\Xi$.

$-I$ is the product of core $-I_K$ and active $t_{-1}$ elements. Both $\kappa$ and the selected torus corner kill $-I_K,t_{-1}$ respectively. For odd $\ell$, the central quotient transports normalizers $M,N_G(D),J$, the same scalars and coefficient systems. $B$, the global unipotent block, includes nontrivial $\ell$-primary parameters. Its passage follows below.
\end{proof}

\begin{proposition}
Let $b$ be a unipotent $\ell$-block of $G$ for odd $\ell$. Every $\chi\in\operatorname{Irr}(b)$ kills $Z(G)$ and is diagonal fixed. Its canonical primary lift $y$ selects a cover on $D_0=\mathrm{PGSp}_{2n}(q)$ among the two. Write $\varsigma\in\{+,-\}$ for the source sign on $c_M$. It is preserved by field $a$, coefficient $\sigma\in\mathcal H_\ell$, and actual Brauer correspondence.
\end{proposition}
\begin{proof}
Every $\chi\in\operatorname{Irr}(b)$ lies in $\mathcal E(G,t)$ for an $\ell$-element $t\in\mathrm{SO}_{2n+1}(q)$. Since $t$ has odd order, it has no $-1$-eigenspace and $C_{\mathbf G^*}(t)$ is connected. The spinor norm $\operatorname{sn}(t)$ lies in a group of order $2$, so it is trivial. Thus $t$ has a rational lift to $\operatorname{Spin}_{2n+1}(q)$. Exactly one lift $y$ has $\ell$-power order.

$\widetilde\chi$ is the regular-embedding parent. $\widetilde\chi|_G$ is irreducible by the component formula. $y$ lies in the derived spin group. $\operatorname{Nm}_{\mathrm{GSpin}}(y)=1$ follows. Hence $\widetilde\chi$ has trivial scalar-center character. Thus $\chi$ kills $Z(G)$ and is diagonal fixed, including $t\ne1$.

Put $S_0=G/Z(G)$ and $D_0=\mathrm{PGSp}_{2n}(q)$, so $D_0/S_0=C_2$. Choose a unipotent $\chi_0\in\operatorname{Irr}(b)$ and its unique unipotent adjoint character $\rho_0$ as in \cite[Proposition 6.3]{Feitdraft}. Let $b^+=\operatorname{bl}_{D_0}(\rho_0)$ and let $\epsilon$ be the nontrivial line of $D_0/S_0$. Twisting by $\epsilon$ changes the dual semisimple $\ell'$-parameter from $1$ to the central $-1$. Since $\ell$ is odd, the block sets for $1,-1$ are distinct. By cyclic covering transitivity, $b^+$ and $b^-=\epsilon b^+$ are the only covers.

Each $\chi\in\operatorname{Irr}(b)$ is $D_0$-invariant, with two extensions differing by $\epsilon$. Each cover contains a character above $\chi$. Thus exactly one extension $\chi^+$ lies in $b^+$. Restriction $\operatorname{Irr}(b^+)\to\operatorname{Irr}(b)$ preserves degree and height bijectively. $y$ uniquely selects the primary parent $\chi^+$.

Field maps $a$ preserve $b^+$. Moreover, a coefficient automorphism $\sigma\in\mathcal H_\ell$ sends an $\ell$-element $t$ to another. $y$ and fixed core $\kappa$ retain the primary-lift convention under $a,\sigma$. For field and inner-diagonal $a$ and all $\sigma\in\mathcal H_\ell$, therefore \refstepcounter{equation}\label{eq:C-canonical-cover-natural}$(\chi^{a\sigma})^+=(\chi^+)^{a\sigma}$. $\epsilon$ takes values $\pm1$ and is Galois fixed. On $C_2$, mixed comparison is trivial after extending $\chi^+$ over its cyclic field inertia. For $a$, use the common extension torsor below. $2$-primary and odd field fibers for $a$ use kernel corner \eqref{eq:C-regular-kernel-corner}.

For $b=b_G(L,\lambda)$ with $\lambda=\kappa\otimes1$, put $Q=Z(L)_\ell$ and $M=N_G(Q)$. At $N_{D_0}(Q)$, the actual diagonal $\delta$ induces the source-corner identity. Moreover, $\delta^2$ and the field commutator of $\delta$ have active parts in $T'$. On $K$, use the same canonical parent $\kappa^+$. Thus these choices give source covers $c^+$ and $c^-=\epsilon c^+$. Here $c^+$ contains the extension of the $\lambda$ unipotent parent. Moreover, every primary color $\tau$ uses this sign. Restriction on $c^+$ bijects source characters, preserving height.

The actual Brauer pair $(Q,b_L(\lambda))$ determines the sign. Under central isogeny $\pi$, the pair maps to $(Q,b_{L^+}(\lambda^+))$ via regular embedding. Thus $b^+,c^+$ share their specified Brauer correspondent. $b^-,c^-$ do likewise. Then $N_G(D)$ and $N_{D_0}(D)$ inherit the convention.
\end{proof}

\begin{lemma}
The regular-centre model $\mathbf G^\sharp$ below has a finite normal $\ell'$ -kernel over the actual inner-diagonal ambient. Its kernel-trivial integral corner preserves the block algebras, Brauer pairs, source labels and mixed coefficient spaces, including the negative central Frobenius case.
\end{lemma}
\begin{proof}
For integral descent, use the regular-center model over
the algebraic closure
\(\mathbf G^\sharp=(\mathrm{Sp}_{2n}\times\mathbb G_m)/\langle(-I,-1)\rangle.\)
Its derived group is simply connected, and its center is
a connected one-dimensional torus. Set $\varepsilon_0=1$
if $\ell\nmid q-1$, and $\varepsilon_0=-1$ otherwise.
Define the rational structure by $F_q$ on the
symplectic factor and $z\mapsto z^{\varepsilon_0q}$
on the central coordinate. The common $\mu_2$ is
preserved. The finite center has order
$q-\varepsilon_0$, prime to $\ell$. In the negative
case $q+1\equiv2\pmod\ell$.

Lang's theorem for the connected center gives
\(1\longrightarrow Z(\mathbf G^\sharp)^F\longrightarrow
 (\mathbf G^\sharp)^F\longrightarrow D_0\longrightarrow1.\)
The derived image is $S_0=G/Z(G)$. The rational form
of the central torus has changed, while the actual
inner-diagonal image $D_0$ and the core and weight data
are retained.

Let $F_0$ be the $p$-power map on both coordinates.
In the positive case its finite action has period $f$.
In the negative case put $\rho(g,z)=(g,z^{-1})$.
Then $F_0^f=\rho F$, and on finite points
\refstepcounter{equation}\label{eq:C-regular-raw-field}\(F_0^f=\rho,\; \rho^2=1.\)
The actor $\rho$ fixes the derived group and acts
trivially on $D_0$. Retain it as an actual kernel actor
until descent. For the finite field ambient $Y$, the
map to $D_0\langle F_p\rangle$ has normal kernel
$K^\sharp$, generated by the finite center and, in the
negative case, $\rho$. Its order divides
$2(q-\varepsilon_0)$ and is prime to $\ell$.

The kernel need not be central in $Y$, but normality
makes the averaging idempotent
\(e_{K^\sharp}=|K^\sharp|^{-1}\sum_{k\in K^\sharp}k\)
central in $\mathcal OY$. Since $|K^\sharp|$ is an
$\mathcal O$-unit, it gives the exact algebra
isomorphism
\refstepcounter{equation}\label{eq:C-regular-kernel-corner}\(\mathcal OY e_{K^\sharp}\cong\mathcal O(Y/K^\sharp).\)
The kernel centralizes the derived $Q,D$ and belongs to
the corresponding local ambient. Thus the same algebra
isomorphism holds locally, and
$\operatorname{Br}_Q(e_{K^\sharp})=e_{K^\sharp}$.
Blocks, Brauer pairs and block induction transport
together, with kernel scalar one in both associated
representations.

The regular unipotent parents have trivial central
character. Choose their field extensions in the
kernel-trivial summand. In particular $\rho$ acts as
one. The quotient field action then has period $f$,
while the raw relation \eqref{eq:C-regular-raw-field}
is retained before descent. This uses the normal
$\ell'$-kernel corner in
\eqref{eq:C-regular-kernel-corner}.

The derived type, relative Weyl group, core, weight,
primary torus and unipotent Frobenius eigenvalues are
unchanged. Since the finite center is an
$\ell'$-group, it adds no central $\ell$-torus to the
defect group. Apply the connected-reductive construction in \cite[Section 7]{RuhstorferSchaefferFryUnipotent} to this regular model. On its adjoint action image, the field coefficients are those of
\cite[Theorem 7.6]{RuhstorferEtAlTowardsPublished}
and \cite[Proposition 6.3]{Feitdraft}. The
central-torus adaptation and its kernel-trivial corner
are the ones specified above.
\end{proof}

\begin{proposition}
On a Dade-full ordinary field layer of order $p^j$, with block prime $\ell\ne p$, the actual Tits lift has the compatible root specified below. The resulting cyclic-product model realizes the Dade connection on the core and primary-source Levi with the same source extension and actual returns.
\end{proposition}
\begin{proof}
Here the AMN prime remains $\ell\ne p$. Consider an
nontrivial ordinary field quotient of order $r=p^j$
with $j\geq1$, write $q=q_0^r$, and set
$a_0=v_\ell(q^e-\tau)$. The
source monomial corner gives the Dade-full condition
\refstepcounter{equation}\label{eq:C-p-field-Dade-test}\(q_0\in\langle u\rangle\pmod{\ell^{a_0}}.\)
Necessity follows from a primitive nonzero $Q$-color.
A Dade-full layer fixes every character of the block.
Conversely, the congruence makes the field action on
the active corner inner by the same uniform rotation.
The field-fixed defect-zero core extends over the
cyclic quotient. The resulting crossed product is its
matrix algebra tensored with the monomial and cyclic
quotient algebras, giving $r$ covering blocks.
Harris--Kn\"orr and
\cite[Corollary 7.5]{RuhstorferSchaefferFryUnipotent}
identify the global and local Dade images.

Let $k_0=\operatorname{ord}_{\ell^{a_0}}(q_0)$.
Since $q=q_0^r$, one has
$d=k_0/\gcd(k_0,r)$. The $p$-part of
$\langle u\rangle$ equals that of $\langle q\rangle$. Indeed, adjoining $-1$ changes only the two-part. If
$p\mid d$, the order identity forces
$v_p(k_0)=v_p(d)+j$, contradicting
\eqref{eq:C-p-field-Dade-test}. If $p\nmid d$, the
same condition excludes a nontrivial $p$-part of $k_0$.
Thus $p\nmid2e$ and $k_0=d$. The construction below
is used on this Dade-full layer, not on an arbitrary
$p$-power field layer.

Use the original Lang/frame transport from the trace
packets to split Chevalley coordinates. In that frame
choose the prime-field-fixed signed-cycle Tits lift
$v$. Retain its relation $v^{2e}=t_{-1}$ and all
central carries. The prime-field statement refers to
this transported frame.

The order of $v$ divides $4e$ and is prime to $r$.
Hence $\langle v\rangle$ contains a unique $v_0$ with
$v_0^r=v$. For $F^*=\operatorname{Int}(v)F_q$, set
\refstepcounter{equation}\label{eq:C-p-field-root}\(F_0^*=\operatorname{Int}(v_0)F_{q_0},\;
 (F_0^*)^r=F^*.\)
On $Q$, the $r$th-power map is invertible on
$\langle u\rangle$. The rotation of $v_0$ therefore
cancels the $q_0$-power action. It commutes with place
permutations, so $F_0^*$ centralizes $D$ pointwise.
Equation \eqref{eq:C-p-field-root} is an equality of
actual lifts, including the order-two carry.

Lang transport sends the two maps simultaneously to
the smaller- and larger-field Frobenius maps. In
restriction-of-scalars coordinates, the smaller-field
map is a cyclic permutation of the $r$ factors. It
stabilizes a product Borel and torus, with connected
diagonal fixed group. This specified factor action
provides quasi-semisimplicity even when the component
order is divisible by $p$.

Let $J$ be the core Levi or a superregular Levi $K_t$
from a height-zero primary series. The height
calculation gives the same defect $D$. The
representative $y$ just constructed centralizes
$Z(J)_\ell\leq D$. For the stable torus
$T_J=Z^\circ(\mathbf J)$, its fixed-point component
quotient has no $\ell$-part because $r$ is prime to
$\ell$. Hence
\(Z(J)_\ell\leq(T_J^y)^\circ,\;
 \mathbf J=C_{\mathbf G}((T_J^y)^\circ).\)
Together with the quasi-semisimple representative,
this supplies the stable-parabolic hypotheses in
\cite[Lemma 7.13]{RuhstorferSchaefferFryUnipotent}.
The fixed primary factors are classical
smaller-field, signed-field or cyclic-product groups,
with the good-prime and center conditions used in the
source chain.

This is the replacement for the
prime-to-$p$ step in Lemma 7.15, which produced a
centralizing quasi-semisimple representative and a
stable parabolic. The subsequent covering-block,
Brauer-pair and class-sum steps use an $\ell'$
quotient. With the connected-derived,
stable-parabolic and Dade hypotheses, the integral
basic-set and generalized-decomposition argument of
Proposition 7.11 gives the whole-block anchor. This
connection is applied on the stated layer. The
$\{p,\ell\}'$ hypothesis of Theorem 7.16 is unchanged.

For a primary parameter $t$, the central character on
$K_t$ is an $\ell$-primary line $\tau_t$. The current
field quotient is an $\ell'$-group, so $\tau_t$ has
a unique extension $\widehat\tau_t$ of $\ell$-power
order. It is trivial on $\ell'$-elements. Consequently
\(d_1(\widehat\tau_t)=1,\;
 \operatorname{bl}(\widehat\lambda\widehat\tau_t|_{\widehat L})
                  =\operatorname{bl}(\widehat\lambda).\)
Use the same generalized induction on the
$K_t$-block and apply transitivity, namely
\(R_{\widehat K_t}^{\widehat G}
 (\widehat\tau_t R_{\widehat L}^{\widehat K_t}(\widehat\lambda))
 =R_{\widehat L}^{\widehat G}
          (\widehat\lambda\widehat\tau_t|_{\widehat L}).\)
Together with the whole-block anchor and Dade-full
separation of extensions, this gives the
whole-height-zero statement of the Lemma 7.17 argument
on the current layer. The construction uses the
whole integral block for every $t$. Glue it with the
prime-to-$p\ell$ part by the coprime cyclic gluing of
Lemma 7.6, retaining the same $\widehat\lambda$ and
actual field returns.
\end{proof}

\begin{proposition}
For the fixed unipotent source $(L,\lambda)$ and relative label $\eta$, the global and source zero-colour extensions have a common field-line-equivariant and $\mathcal H_\ell$-equivariant pairing. It descends through the regular kernel corner and gives the ordinary intermediate-block relation, including diagonal--field slants.
\end{proposition}
\begin{proof}
First take $t=1$. For a fixed
$\eta\in\operatorname{Irr}_{\ell'}(W_G(L,\lambda))$,
retain the pair
\(\chi=R_L^G(\lambda)_\eta,\;
 \psi=\operatorname{Ind}_{M_\lambda}^{M}(\Lambda(\lambda)\eta).\)
The global and core characters are rational unipotent
characters. The relative model lies in
$\mathbb Q(\mu_{2e})$, fixed by $\mathcal H_\ell$,
but need not be real. Fix the canonical diagonal covers
and the actual regular model above. The extension
$\Lambda$ is the ordinary restriction of the constructed
source extension and is used for the later colors.

For the odd field part, choose the unique real
odd-cyclic extension of the global unipotent parent and
the real core extension on the source. The real-cover
block argument and Harris--Kn\"orr give the common
anchor. Retain the relative label $\eta$ in its original
model and evaluate its field coefficient by the same
extension construction. Its Galois comparison agrees
with the global comparison even if $\eta$ is not real.
Tensoring by odd-field lines gives a line- and
$\mathcal H_\ell$-equivariant map on this fixed fiber.
The odd part containing $p$ uses the actual Dade
connection above.

If $d$ is even, the field-coefficient calculation gives $f_2\mid\operatorname{ord}_\ell(p)\mid\ell-1$.
The relevant two-part roots lie in $\mathbb Q_\ell$,
and the corresponding extensions and lines are
$\mathcal H_\ell$-fixed. Cover-block twisting and the
common Harris--Kn\"orr annihilator permit a matching
choice for this $\eta$, followed by the same
two-field lines. The construction remains in the fixed
relative-label fiber.

If $d$ is odd, use
\cite[Proposition 8.9 and the proof of Theorem 8.10]{RuhstorferSchaefferFryUnipotent}.
The global fiber $R_\eta(\widehat\lambda)$ and source
$\widehat\Lambda(\widehat\lambda)\eta^\circ$ have the
same $\ell$-adic field and actual $Q$-Brauer label.
Here $\eta^\circ$ takes value one on the added
centralizing field quotient. The construction is
equivariant under quotient lines. Retain the genuine
field periods in $\widehat\lambda$ and
$R_\eta(\widehat\lambda)$. Their two-field roots need
not all be Galois fixed.

Glue the odd and two parts using the same quotient line
under the Chinese remainder decomposition. On the
regular model this gives a block-preserving map between
extension torsors, equivariant for $\mathcal H_\ell$
and $\operatorname{Irr}(C_f)$. The actual $f$th
return is part of this common map.

Restrict to the kernel-trivial summand
\eqref{eq:C-regular-kernel-corner}, with $\rho=1$
when necessary. Its canonical parents descend to
$\chi^+,\psi^+$. The averaging isomorphism and its
local version preserve the Brauer anchor and field
torsor map. For $A=D_0\langle F_p\rangle$ and
$B=N_A(Q)$, choose genuine extensions
$\widehat\chi,\widehat\psi$ matched by this map.

Their ordinary factors are one. If
$\widehat\chi^\sigma=\widehat\chi\nu_\sigma$, line
and Galois equivariance give
$\widehat\psi^\sigma=\widehat\psi\nu_\sigma$ with
the same field line. On the diagonal, the comparison
is one by \eqref{eq:C-canonical-cover-natural}.
Tensoring both extensions by $\epsilon^j$ and any
field line matches the coefficients of the possibly
noncyclic quotient $C_2\times C_f$ with the same mixed
function.

An ordinary intermediate group may be generated by a
slanted word such as $\delta F^r$ and need not contain
$D_0$. Restrict the matched top extensions. Their
restrictions above the base characters remain
irreducible and invariant. The corresponding
intermediate block is the unique block under the marked
top block. The torsor-to-block-triple construction,
Harris--Kn\"orr naturality and the characteristic base
$Q\leq D$ transport the block identity to the actual
intermediate normalizers and all inverse-factor
coefficients. Restore the common central two-kernel
trivially, then pull back through the actual action
image as in \cite[Section 14]{Feitdraft}. The resulting
$t=1$ pair is composed with the source-to-$N_G(D)$
pair constructed above.
\end{proof}

\begin{proposition}
For every unipotent core and weight, the zero-colour construction extends to the whole height-zero set of its block. The primary parameter $t$ uses the actual Levi $K_t$, the same marked extension of $\lambda$ and the same integral block projector. Composition with the source pair gives the mixed block relation at $N_G(D)$ with all inverse-factor coefficients.
\end{proposition}
\begin{proof}
Retain $b$, $\kappa$, $w$, $Q$ and
$\Lambda(\lambda)$ throughout. The core, weight and
Jordan labels describe the height-zero characters by
$(t,\eta)$, with relative inertia $W_t$ and
\refstepcounter{equation}\label{eq:C-unipotent-height}\(h(\chi(t,\eta))=v_\ell(\bigl(\lvert W\rvert/\lvert W_t\rvert\bigr))+v_\ell(\eta(1))=0.\)
Equivalently, the primary-color multiplicities have no
carries and $\eta$ has $\ell'$-degree. The formula
applies to each specified core and weight.

The odd-order element $t$ has connected orthogonal
centralizer. Let $w_0$ be its zero-color multiplicity
and let $\Omega$ run over the nonzero
$\langle u\rangle$-orbits. The actual primal Levi is
\(K_t=\mathrm{Sp}_{2(c+ew_0)}(q)\times
       \prod_{\Omega\ne0}\mathcal A_{w_\Omega}(q^e),\)
where $\mathcal A$ is general linear for $\tau=1$
and unitary for $\tau=-1$. The factors have disjoint
symplectic and trace-packet supports and form an actual
direct product. Also
$\operatorname{ord}_{\ell^j}(q)=d$ for $j\leq a_0$,
so these colors introduce no additional primary orbit
lengths.

By \eqref{eq:C-unipotent-height}, the corresponding
$K_t$-block has the same defect $D$, primary torus $Q$
and core Levi $(L,\lambda)$. Compare
\cite[Lemma 7.17]{RuhstorferSchaefferFryUnipotent}.
For $t\ne1$, the residual symplectic rank is smaller
than $n$. Use the unipotent $t=1$ system just proved on that smaller symplectic factor, and the systems of Sections~\ref{sec:linear-all-weights} and~\ref{sec:unitary-periods} on the general-linear and unitary factors. The induction therefore reduces the residual rank and does not invoke the whole-block assertion being proved.

Put $M_t=M\cap K_t=N_{K_t}(Q)$, the inertia of the
core label twisted by $t$. Let
$\chi_t\leftrightarrow\psi_t^0$ be the tensor
$t=1$ pair on $K_t$ and its source. The central dual
parameter gives the actual $\ell$-primary line
$\tau_{K_t}$. The marked characters are
\refstepcounter{equation}\label{eq:C-unipotent-allt-pair}\(\chi=\pm R_{K_t}^G(\tau_{K_t}\chi_t),\;
 \psi=\operatorname{Ind}_{M_t}^{M}
                  ((\tau_{K_t}|_{M_t})\psi_t^0).\)
The two arrows are the superregular ordinary Jordan
construction and source Clifford induction, using the
same $\eta$. Their height-zero fibers exhaust the
specified blocks by \eqref{eq:C-unipotent-height}.

Work first in the canonical diagonal cover, using the
same primary-lift convention for every $t$. The
remaining ordinary field inertia is cyclic. If an
actual field lift satisfies $a^s=k_0\in K_t$, choose
an $\ell$-primary root $\alpha$ with
$\alpha^s=\tau_{K_t}(k_0)$ and put $T(a)=\alpha$.
This gives a genuine extension of the line. It is the
unique primary extension on the $\ell'$ part. On the
whole inertia a choice can remain. Use the same $T$
on the Jordan and source sides, retaining its possible
nontrivial Galois action.

Align the $t=1$ models on the factors of $K_t$ with
the same $\widehat\lambda$ and $\Lambda(\lambda)$.
Make a remaining Gallagher-line change simultaneously
on a factor and its source. The tensor, norm,
signed-field and factor-permutation operations use the
actual packet frames.

For ordinary matrices, choose an auxiliary cohomology
prime distinct from $p,\ell$ and prime to the finite
group orders under consideration. The primary
parameter $t$ is prime to this auxiliary prime, so its
projector is available in characteristic-zero
cohomology. The cohomological concentration in \cite[Section 2.10]{RuhstorferJordan} and the
multiplicity-one Hom construction of
\cite[Section 5]{GMdraft} realize the global model in
\eqref{eq:C-unipotent-allt-pair}. The source uses the
same $T$ and Clifford model.

A coefficient automorphism sends the projector for
$t$ to that for $t^\sigma$. Apply the same recovery
element and place map on both ends. For the common subgroup $L$ and its representations $U,V$ in the Hom construction, on $\operatorname{Hom}_L(U,V)$, the field operator acts by $f\mapsto F_VfF_U^{-1}$. The two endpoints use the same source model and the same field operators, so this induced action, including its Frobenius scalar, is the same on both sides. This also treats parameters stable
only under a combined field--Galois word. The
auxiliary projector is used for characteristic-zero
matrices and their comparison functions. The block
identities use the whole $\ell$-integral block and the
preceding Dade-layer construction.

In the $\ell'$ Hall subgroup of the cyclic field
inertia, take the maximal Dade layer. The source
primitive-color test is
$p^j\in\langle u\rangle\pmod{\ell^{a_0}}$. Its
sufficiency uses the same inner rotation and core
extension. The global and source Dade images agree.
For its prime-to-$p\ell$ part, use Theorem 7.16 and
Lemma 7.17 of \cite{RuhstorferSchaefferFryUnipotent}.
For its $p$-part, use \eqref{eq:C-p-field-root} and
the stable-parabolic connection above. Glue the two
with the same $\widehat\lambda$ on the regular model,
then descend through the common kernel corner.

On this layer $T$ is the unique primary extension.
Set $\widehat\zeta_t=\widehat\lambda T|_{\widehat L}$.
Then $d_1(T)=1$, and $\widehat\zeta_t$ has the same
block as $\widehat\lambda$. The $t=1$ pair on $K_t$
places its chosen extension in the cover marked by the
source extension. The whole-block anchor puts it in
the corresponding fiber of
$R_{\widehat L}^{\widehat K_t}(\widehat\lambda)$.
Transitivity gives
\(R_{\widehat K_t}^{\widehat G}
       (T R_{\widehat L}^{\widehat K_t}(\widehat\lambda))
       =R_{\widehat L}^{\widehat G}(\widehat\zeta_t).\)
The actual top model produces the extension marked by
that same raw source. A Dade-full layer separates the
extensions of a fixed base character into different
covering blocks, so this anchor also fixes the field
extension. The whole-height-zero formula yields
\refstepcounter{equation}\label{eq:C-unipotent-marked-block}\(\operatorname{bl}(\widehat\psi)^{\widehat G}
                       =\operatorname{bl}(\widehat\chi)\)
for the original pair and all $t$. A common cochain
linearization or Gallagher-line adjustment transports
both sides together.

Outside the Dade layer, the cyclic class-sum criterion
makes the relevant class sums vanish. Inside it use
\eqref{eq:C-unipotent-marked-block} and the equal
annihilator from
\cite[Corollary 7.5]{RuhstorferSchaefferFryUnipotent}.
This gives the block relation on the full $\ell'$
field inertia. Ascend through the field $\ell$-part by
the unique covering block for a normal $\ell$-group
quotient. Retain the original roots and mixed
comparisons, common primary quotient lines do not
change the block.

Tensor by $\epsilon$ and the field lines. The
diagonal comparison is one and $\epsilon$ is
Galois-fixed, so the possibly noncyclic
$C_2\times C_\chi$ uses the same ordinary factor and
mixed function. Restrict the marked top extensions to
each slanted intermediate subgroup, using the same
torsor and Harris--Kn\"orr argument. This transports
the ordinary coefficient block relation on the
global-to-$M$ pair for all primary series.

Compose with the source-to-$N_G(D)$ relation above.
If the middle extension differs by a line $\nu$,
tensor the source and local models simultaneously by
$\nu$. Their mixed functions both acquire the factor
$\nu^\sigma/\nu$, even if $\nu$ is not Galois fixed.
This aligns the factors and coefficient fibers.

The global, source and local characters kill the same
$-I$. Use the canonical parent, the center-trivial
core and the trivial active $T'$ corner. The central
two-quotient uses the common averaging corner at the
odd prime, with isomorphic defects and actual
normalizers. These steps prove the unipotent-block relation for the usual symplectic
cover. Nonidentity semisimple $\ell'$-parameters retain
their separate constructions below.
\end{proof}

\section{Blocks and relative components}\label{sec:C-components}

\begin{lemma}\label{lem:C-bone-actual-source}
In the odd-prime centralizer configuration $b=1$ of \eqref{eq:C-odd-full-centralizer}, put $L=\mathrm{Sp}_{2a}(q)\times T_\varepsilon\times\prod_iX_i$ and $N=\mathrm{Sp}_{2a}(q)\times H_\varepsilon\times\prod_iX_i$, with $H_\varepsilon$ the actual rank-one torus normalizer. For factor defects $R_0$, $Q_H=(T_\varepsilon)_\ell$ and $R_i$, let $R=R_0\times Q_H\times\prod_iR_i$. The factor systems give the mixed source relation at $N_N(R)$ with the same component square, ordinary coefficients and global central scalar on both ends. Only their common central kernel is removed.
\end{lemma}
\begin{proof}
Suppose $b=1$ in \eqref{eq:C-odd-full-centralizer}.
The actual minimal Levi and its block normalizer are
\(L=\mathrm{Sp}_{2a}(q)\times T_\varepsilon\times\prod_iX_i,
 \;
 N=\mathrm{Sp}_{2a}(q)\times H_\varepsilon\times\prod_iX_i,\)
where $|T_\varepsilon|=q-\varepsilon$, the $X_i$ are the actual general-linear or unitary packets, and
\refstepcounter{equation}\label{eq:C-bone-actual-H}\(H_\varepsilon=N_{\mathbf {SL}_2}(\mathbf T_\varepsilon)^F
 =\langle T_\varepsilon,u\mid utu^{-1}=t^{-1},\ u^2=-I_2\rangle.\)
Retain the algebraic-torus-normalizer definition at
small $q$. On the natural module, $u$ acts only on
this rank-one support, so the displayed product is
actual. The quotient $N/L=C_2$ retains its lift
relation $u^2=-I_2$. The negative dual parameter gives
a quadratic line $\lambda_-$ with
$\lambda_-(-I_2)=(-1)^{(q-\varepsilon)/2}$. If this
value is $-1$, the extension operator has square
$-I$. Both endpoints use the same fourth root and
its Galois action.

Put $Q_H=(T_\varepsilon)_\ell$. It is a normal Sylow
$\ell$-subgroup of $H_\varepsilon$, since the torus
quotient has order two. Every block defect contains
$Q_H$ and therefore equals it, including $Q_H=1$.
Thus $N_{H_\varepsilon}(Q_H)=H_\varepsilon$.

For each block of $H_\varepsilon$, use the identity
character pair, ordinary associated representation and
mixed intertwiner. Retain both extensions of the
quadratic torus label in their actual blocks, whether
those blocks agree or differ. The common operator
$A_u$ satisfies $A_u^2=\rho(-I_2)$. Field, diagonal
and Galois transports apply to this same matrix on
both ends.

The residual symplectic block is unipotent and uses
the preceding construction at rank $a<n$. Each $X_i$
uses the scalar-parameter linear or unitary block
system, retaining a scalar-line factor if it has no
genuine extension. For factor defects $R_0,Q_H,R_i$,
the product defect and endpoint are
\[
 R=R_0\times Q_H\times\prod_iR_i,\;
 N_N(R)=N_{\mathrm{Sp}_{2a}(q)}(R_0)\times H_\varepsilon
                         \times\prod_iN_{X_i}(R_i).
\]
This is the normalizer inside the source $N$. Its
transport to the global normalizer is a later Morita
arrow.

Tensor the associated pairs on the factors. A
permutation $\pi$ of equal packets acts through the
same zero--one tensor-place matrix $T_\pi$ on both
ends, namely
\(P((x_i)\pi)=(\bigotimes_iP_i(x_i))T_\pi,
 \; P'((x'_i)\pi)=(\bigotimes_iP'_i(x'_i))T_\pi.\)
Cycle returns, scalar twists and comparison functions
are multiplied in the same order on both endpoints.
Field and Galois powers preserve the order-two
negative parameter, so they do not exchange the
rank-one factor with a non-$\pm1$ packet.

Restrict the factor systems to the actual similitude
ambient, where one multiplier acts on every support.
The component operator already belongs to
$H_\varepsilon$, with the common square and
field--diagonal cross-returns from
\eqref{eq:C-bone-actual-H}. The product block
identities and coefficient transports give the source
relation to $N_N(R)$, including nonextendible fibers.
The global involution is the product of the support
involutions. Its scalar can be faithful even though the
residual unipotent factor is center-trivial. Retain
that product scalar on both ends and quotient only
through its common kernel.
\end{proof}

\begin{lemma}\label{lem:C-bone-split-morita-square}
In the setting of Lemma~\ref{lem:C-bone-actual-source}, suppose $\varepsilon=+$ and there are no other packets, so $n=a+1$. The rational-parabolic construction gives a splendid Morita--Brauer square at the actual normalizers, and its global and local component signs agree as in \eqref{eq:C-bone-common-component-sign}, with the same central scalar and mixed function.
\end{lemma}
\begin{proof}
First assume there are no other packets and
$\varepsilon=+$, so $n=a+1$. The source is
$N=\mathrm{Sp}_{2a}(q)\times H_+$. Its identity map
on $H_+$ commutes with the quotient sign
$\epsilon_N$ of $N/L$, namely
\refstepcounter{equation}\label{eq:C-bone-sign-natural}\(\Omega_N(\theta\epsilon_N)=\Omega_N(\theta)\epsilon_N|_{N_N(R)}.\)
The same $u$ normalizes $R$. Thus the two Morita
arrows can carry a common nontrivial component sign,
which cancels in the final global--local pair.

Take the rational parabolic $P=LU$ stabilizing an
isotropic line. For odd $q$, its radical is a
class-two Heisenberg group with coordinates
$V_{\mathrm{res}}\oplus\mathbb F_q$, where
$\dim V_{\mathrm{res}}=2a$ and $r=\dim U=2a+1$.
The torus acts by $t$ on $V_{\mathrm{res}}$ and by
$t^2$ on the center. The residual symplectic group
acts naturally on $V_{\mathrm{res}}$. Since two is
invertible, the multiplication coordinates identify
the fixed radical with the fixed Lie coordinates.
Put $r_R=\dim\operatorname{Lie}(U)^R$. Then
$|C_U(R)|=q^{r_R}$.

In the regular parent's free corners, use the same
source $u$-map $J$ with $J^2=\rho(u^2)$. The regular
lift of the semisimple parameter has connected
centralizer in the dual regular Levi. For a commuting
primary parameter $t$, the coprime components of $st$
give $C(\widetilde s\widetilde t)\leq
C(\widetilde s)\leq\widetilde L^*$. The induced Hom
fiber is one-dimensional. The raw opposite-kernel
calculation of \cite[Lemmas 5.18 and 5.20]{GMdraft},
using the actual $u^{-1}$ for the reverse map, gives
$A_-A_+=A_+A_-=q^rI$.

The source square is included through $J$, another
kernel convention carries the same $\rho(u^2)$ on
both sides. The quadratic torus label removes the
extra linear term of the trivial-coroot relation.
Apply the same calculation in the actual centralizer
using $C_P(R)$ and $C_{P^-}(R)$. It gives
$A_{R,-}A_{R,+}=q^{r_R}I$. Only then apply the
Brauer truncation and normalizer induction to reach
$N_G(R)$ and $N_N(R)$.

For $\Delta=r-r_R$, apply the fixed-codimension root
argument to $\operatorname{Lie}(U)$. It gives
$q^\Delta\equiv1\pmod\ell$ and the root
$\beta\in\mathbb Q_\ell$ satisfying
$\beta^2=q^\Delta$ and $\beta\equiv1\pmod\ell$.
This rational quadratic root is $\mathcal H_\ell$-fixed.
Normalize the global and local opposite maps with ratio
$\beta$, retaining $u^2$ and the source operator. A
marked mixed actor preserves or exchanges the two
parabolics. Its raw kernels, field returns and source
$J$ are common to the endpoints, giving
\refstepcounter{equation}\label{eq:C-bone-common-component-sign}\(\epsilon_h^{\mathrm{glob}}=\epsilon_h^{\mathrm{loc}}.\)
The common value can be $-1$, for example when a
quadratic or fourth root moves under Galois. A
separate global-to-source Morita character bijection
need not itself be Galois-equivariant. The composite
uses the cancellation in
\eqref{eq:C-bone-sign-natural} and
\eqref{eq:C-bone-common-component-sign}. The common
Hom model retains the ordinary factor, central scalar
and full mixed function.

The rational-parabolic Jordan module is a summand of
$b\,\mathcal O[G/U^F]e_s^L c_L$. Its actual right-$N$
Morita extension is a summand of the induced module
from $G\times L^{\mathrm{opp}}$ to
$G\times N^{\mathrm{opp}}$. The counit splits because
$\bigl(\lvert N\rvert/\lvert L\rvert\bigr)=2$ is an integral unit. Thus the extension is
an $\ell$-permutation module. Take its own
$\Delta R$-Brauer image, pair truncation and actual
normalizer induction for the local arrow. The raw
opposite kernels reduce to fixed radical coordinates,
and $\beta\equiv1$ makes their reduced normalizations
agree. This identifies the local extension with the
preceding comparison and the same component sign.

The result is the splendid Morita--Brauer square between $G,N$ and their actual $R$-normalizers, using \cite[Theorem 7.7]{BonnafeDatRouquierII} and the actual extended actions of \cite[Theorem 4.2]{RuhstorferQuasiIsolatedBlocks}. It retains all source blocks, cores, weights and primary parameters, a globally prime-to-$\ell$ degree filter is not used.
\end{proof}

\begin{lemma}\label{lem:C-bone-nonsplit-morita-square}
In the setting of Lemma~\ref{lem:C-bone-actual-source}, suppose $\varepsilon=-$ and there are no other packets. The Frobenius comparison and the local Brauer construction give the same normalized mixed component sign on both ends, retaining the actual $u^2$ and field returns, source matrix and central scalar.
\end{lemma}
\begin{proof}
Now take $\varepsilon=-$, still without other packets.
The two relevant parabolics have radicals $U,U^-$,
with $F(U)=U^-$, $F^2(U)=U$ and
$uUu^{-1}=U^-$. The Frobenius map between their
varieties is an equivariant universal homeomorphism for
the finite left--right groups and regular diagonal.
It remains one on the fixed varieties of every
$\ell$-subgroup. Its cone is therefore acyclic on the
Brauer images. By \cite[Appendix A]{BonnafeDatRouquierII},
this particular comparison is invertible in the
$\ell$-permutation homotopy category.

Two comparisons return the actual $F^2$, as in
\cite[Example 6.9 and Remark 6.10]{BonnafeDatRouquierII}.
Use the shift $R\Gamma_c(Y)[\dim Y]$ without a
half-Tate twist. A half-Tate convention carries its
additional Tate unit on both ends. Compose actual
right-$u$ translation with the Frobenius comparison.
After removing the actual right-$u^2$, its square is
$F^2$. The common source still satisfies
$J^2=\rho(u^2)$, including a possible fourth root.

Let $C'$ be the $N$-extended splendid complex with
Morita top $M'$. The endomorphism comparison in
\cite[Lemma 1.3]{RuhstorferQuasiIsolatedBlocks} applies.
The rational-center obstruction has order at most two,
prime to $\ell$, and the regular diagonal action is
included. The top idempotent commutes with $F^2$.
Indeed, restriction from $N$ to $L$ is
multiplicity-free. On each joint character component,
$F^2$ is scalar. The raw component map commutes with it
and identifies the scalars on exchanged components.
The chosen right-$u$ extension therefore commutes with
the same return.

Use the exact isomorphisms
\(\operatorname{End}_{\mathrm{Ho}}(C_{\mathrm{ind}})
 \cong\operatorname{End}_{D^b}(C_{\mathrm{ind}})
 \cong\operatorname{End}(\operatorname{top}C_{\mathrm{ind}})\)
to carry the idempotent and the actual return to the
same homotopy summand. Since $F^2$ commutes with both
sides of the Rickard equivalence, it corresponds to a
unique unit
\(z_F\in Z(\mathcal ONc)^\times,\; F^2\simeq\text{right multiplication by }z_F.\)
The geometric comparison gives invertibility. The
central unit $z_F$ can have different values on
different ordinary components. Its actual value is
retained.

Form the local complex using the same $\Delta R$-Brauer
construction, pair truncation and normalizer induction.
These operations commute with $F^2$ and its homotopy
return. On centers, the residue map is
\(Z(kNc)\longrightarrow Z(kN_N(R)c_R),\;
 z\longmapsto\operatorname{Br}_R(z)c_R.\)
If centralizer idempotents form a normalizer orbit,
retain the orbit before induction. The map is unital
on the specified correspondent and carries nilpotent
radical elements into the radical. The global and
local return units therefore have the same residue
scalar $a_F\in k^\times$. This is a whole-block
comparison, including nonabelian defects.

Let $\alpha_F$ be the common Teichm\"uller lift of
$a_F$ and choose the same $\xi_F$ with
$\xi_F^2=\alpha_F$. Write $z_F=\alpha_Fv$ and
$z_{F,R}=\alpha_Fv_R$, with $v,v_R\in1+\operatorname{rad}$.
Since $\ell$ is odd, each has a unique square root in
that subgroup. These roots are natural for field,
Galois and Brauer transport.

Normalize the raw component maps using the common
residue root $\xi_F$ and the respective unique radical
roots. The actual $u^2$, source matrix and ordinary
field returns were matched above. The resulting mixed
component signs agree, as in
\eqref{eq:C-bone-common-component-sign}. The source
identity on $H_-$ commutes with the sign twist, so the
signs cancel in the composite. This normalization
concerns the specified order-two return. The core
Frobenius root and possible $i$ in $J$ remain in the
common model.
\end{proof}

\begin{lemma}\label{lem:C-bone-intermediate-coefficients}
For the split and nonsplit constructions in Lemmas~\ref{lem:C-bone-split-morita-square} and~\ref{lem:C-bone-nonsplit-morita-square}, the Hall-layer extension and the remaining cyclic $\ell$-quotient transport the block identities to the indicated ordinary intermediate groups with arbitrary irreducible inverse-factor coefficient $\Xi$.
\end{lemma}
\begin{proof}
For both residual branches use the actual field-stable
group
\(\widetilde G^{,0}=\{g\in\mathrm{GSp}_{2n}(q)\mid 
                   \mu(g)\in(\mathbb F_q^\times)_{\ell'}\}.\)
It contains $G$, has cyclic $\ell'$ quotient and
still induces every diagonal automorphism. In an
ordinary intermediate quotient, take its normal Hall
$\ell'$ layer. The remaining quotient is a cyclic
$\ell$-group. The same decomposition applies to
diagonal--field slanted subgroups.

In the split branch, the native Morita action and the
permutation-module counit splitting give an extended
$\ell$-permutation module on this Hall layer. In the
nonsplit branch, work with the complex. The actual
restoring maps preserve $U$ or take it to $F(U)$,
with homotopy returns given by $F^2$ and the internal
words. Transport the genuine top action and its
idempotent through the displayed endomorphism
isomorphism.

Induce by Hall-layer cosets to obtain a literal
action, and lift and split the homotopy idempotent.
The Hall index is an integral unit, so averaging gives
equivariant inverse and evaluation homotopies. No new
$\ell$-vertices occur. The extended equivalence is
splendid on this layer. The return unit and its
normalization remain on the same summand.

Take a common finite central $\ell'$ cover for the
common factor and tensor by an irreducible
inverse-factor coefficient $\Xi$, which may be
nonlinear. Equivariant Morita tensoring and the same
Brauer image commute with this operation. For the
remaining $\ell$ quotient, restrict $\Xi$ to every
Hall-layer Clifford constituent and retain its inertia
and block orbit. Unique covering across the normal
$\ell$ quotient transports these identities to the
chosen intermediate group. The splendid extension is
used on the Hall layer.
\end{proof}

\begin{proposition}
In the odd-prime centralizer configuration $b=1$, retain the actual rank-one group $H_\varepsilon$ with $u^2=-I_2$. The resulting component source and its two residual branches give the mixed block relation at the actual defect normalizer. The ordinary coefficient square retains the same fourth root, central scalar and faithful sector on both sides.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:C-bone-actual-source} gives the actual product source, including the rank-one component and its fourth-root return. Lemmas~\ref{lem:C-bone-split-morita-square} and~\ref{lem:C-bone-nonsplit-morita-square} give the two residual branch comparisons, and Lemma~\ref{lem:C-bone-intermediate-coefficients} gives their ordinary intermediate coefficients.

The two residual branches have the mixed
block relation to the actual $N_G(R)$. Their central
scalar is $\eta_q(-1)$ in the split case and
$-\eta_q(-1)$ in the nonsplit case, matching the
quadratic rank-one source value. Faithful sectors are
retained, remove only a common central kernel by the
odd-prime averaging corner.
\end{proof}

\section{Sources in proper Levi subgroups}\label{sec:C-proper-Levi}

\begin{proposition}
When a non-$\pm1$ primary packet occurs, let $J$ be the proper residual Levi below and let $R$ be the source defect group. The symplectic and linear or unitary source systems transport through the same global and Brauer-local Morita arrows to $N_G(R)$. This transport preserves all mixed comparisons, ordinary coefficients and the common central character.
\end{proposition}
\begin{proof}
For a parameter with additional non-$\pm1$ packets,
put $V_+\perp V_-$ into one residual space and choose
\(J^*=\mathrm{SO}(V_+\perp V_-)\times\prod_i\mathcal A_i,
 \; J=\mathrm{Sp}_{2(a+b)}(q)\times\prod_iX_i.\)
Then $C_{G^*}(s)\leq J^*$, including the reflection
component, and the block normalizer of the actual Levi
is $J$. The Levi is proper when another packet occurs.
Its primal factors are natural-module direct products.
The source block is the residual symplectic
semisimple block tensored with the scalar-parameter
packet blocks, and $R$ is the product of their defects.

For $b=0$, use Section~\ref{sec:C-unipotent}. For $b=1$, use the two branches of Section~\ref{sec:C-components}. For $b\geq2$, Sections~\ref{sec:C-isolated} and~\ref{sec:C-whole-block} construct the involution-block system on the residual symplectic factor. Their proof uses only smaller-rank $t=1$ systems and the general-linear and unitary factors, so it does not depend on the present proper-Levi transport. Tensor the resulting residual pair with the linear and unitary packet systems. The common scalar lines and actual multiplier, signed-field and permutation returns give $J\longrightarrow N_J(R)$ with all mixed and coefficient relations.

Use the whole integral semisimple $\ell'$-block
idempotent and its splendid Jordan complex. Its top
and its own $\Delta R$-Brauer image, truncation and
actual normalizer induction give the square
\[
\begin{array}{ccc}
 \operatorname{Irr}_0(G,b_G)&\longleftrightarrow&\operatorname{Irr}_0(J,c_J)\\
 \downarrow&&\downarrow\\
 \operatorname{Irr}_0(N_G(R),b_R)&\longleftrightarrow&
                    \operatorname{Irr}_0(N_J(R),c_R).
\end{array}
\]
The two horizontal arrows of
\cite[Theorem 7.7]{BonnafeDatRouquierII} preserve
defects, Brauer subpairs and heights. They are Morita
transports, and $R$ may be nonabelian. For a
commuting primary parameter $t$, recovery of the
coprime components gives
$C_{G^*}(st)\leq C_{G^*}(s)\leq J^*$. Thus the
ordinary-series comparisons have the full-centralizer
hypothesis, while the integral complex uses the
$\ell'$ idempotent.

In the marked source ambient, the degree-zero
inner-diagonal lifts lie in $\widetilde J$ and
preserve the chosen radical $U$. For an actual outer
field generator $a$, retain $a^r=v\in\widetilde J$.
In the restriction-of-scalars coordinates, choose
$\psi^r=K_vF$ and define on $\mathbf G^r$
\(\tau(x_0,\ldots,x_{r-1})=(x_1,\ldots,x_{r-1},K_vx_0),
 \; \mathcal F=\tau^{-1}\operatorname{diag}(\psi).\)
Then $\mathcal F^r=\operatorname{diag}(F)$. With
$\mathbf J^r$ and $U_0=U^r$, define the splendid
complex directly on this product variety and truncate
at the tuple semisimple idempotent. The shift $\tau$
and the degree-zero action preserve $U_0$. The
identity $\tau^r=\operatorname{diag}(K_v)$ retains the
actual field period. The top is the Jordan top in the
preceding square. The local complex is its own Brauer
image. This uses the specified product realization.

For a marked mixed actor $(x,\sigma)$, use the
original coordinates
\(h_j=a^jxa^{-j}x^{-1},\; Z_j=K_{h_j}Z,
 \; ZK_v^{-1}\psi=K_v^{-1}\psi Z_{r-1}.\)
The boundary $K_v$ remains in the last coordinate.
Take the unprojected Euler trace before applying the
ordinary character projector. Coefficient powers move
the coprime parameters, and the same source restoring
element is used on both sides. The multiplicity-one
Hom fibers and tensor-place or norm maps transport the
source pair to the two tops. For each tensor factor, use the same ordinary and coefficient operators at both endpoints. Their products therefore give the same factors, kernel scalars and mixed functions, with the permutation and norm operators retained as in \cite{GMdraft,Feitdraft}.

Use the same $\widetilde G^{,0}$ and ordinary Hall
$\ell'$ layers as above. The product complex has a
genuine field and diagonal action with the displayed
boundary. Induction on the Hall layer and averaging
the evaluation homotopies give the extended splendid
equivalence. Its Brauer image is the same local arrow
in the square.

A common finite central $\ell'$ cover realizes each
inverse-factor coefficient $\Xi$ as an ordinary module.
Its dimension is unrestricted. Tensoring by $\Xi$
commutes with both Morita arrows and the Brauer
square. For the remaining cyclic $\ell$ quotient,
retain all Hall-layer Clifford constituents, their
invariant-block orbits and unique covering blocks.
Restrict the construction at each intermediate
subgroup, including the slanted ones.

Thus a residual mixed source system as constructed above transports
to the actual $N_G(R)$ with every ordinary coefficient.
The involution $-I_G$ is the product of the support
involutions in $J$. The two Morita bimodules cancel
equal left and right central actions. Preserve its
scalar, including the faithful sector, and remove only
a common central kernel $W$. At this odd prime,
$RW=R\times W$ and $R$ is its unique Sylow
$\ell$-subgroup. The actual normalizer descends.
For negative-space dimension zero or two, the residual systems are those of Sections~\ref{sec:C-unipotent} and~\ref{sec:C-components}. For $b\geq2$, insert the isolated system of Sections~\ref{sec:C-isolated} and~\ref{sec:C-whole-block} into the same two Morita arrows. The product variety, coefficient module and central scalar are unchanged.
\end{proof}

\section{Blocks associated with isolated involutions}\label{sec:C-isolated}

\begin{lemma}
For an isolated involution with eigenspace dimensions $2a+1$ and $2b$, $b\geq2$, the ordered core and weight construction retains the component and twin labels. Its ranks satisfy \eqref{eq:C-isolated-core-ranks}, and its central scalar satisfies \eqref{eq:C-isolated-center-weight}, including the residual-torus case.
\end{lemma}
\begin{proof}
Let $s$ be an involution of $\mathrm{SO}_{2n+1}(q)$ with eigenspace dimensions $2a+1$ and $2b$, where $b\geq2$ and $a+b=n$. Let $\varepsilon$ denote the type of the negative eigenspace. The two ordered Jordan symbols $\Lambda_+,\Lambda_-$ carry their component and twin labels. Remove their $d$-hooks when $d$ is odd and their $e$-cohooks when $d=2e$ is even. The resulting ordered cores $\kappa_+,\kappa_-$ and weights $w_+,w_-$ satisfy
\refstepcounter{equation}\label{eq:C-isolated-core-ranks}\(a=a_0+ew_+,\; b=b_0+ew_-,\;
 \varepsilon_0=\varepsilon\tau^{w_-}.\)
Indeed, each $e$-cohook changes the rational type, whereas each odd-period $d$-hook preserves it. The symbols $\kappa_+,\kappa_-$ retain their ordering, and a degenerate symbol retains both individual constituents.

If a residual $\mathrm{SO}_2$ torus occurs, first form the $\Phi_d$-central Levi of \cite[Propositions 2.1.3 and 2.1.4]{EnguehardJordanBlocks}. Its $\Phi_d$-center is moved to the active torus before the residual character is called a core. Proposition 2.1.11 then gives central defect for the genuine cuspidal core. In the residual symplectic group its finite center has order at most two, so the core character has $\ell$-defect zero. The connected-center correspondence of Proposition 2.2.4 is used first on the regular parent and then descended through the marked Clifford family. Its center hypothesis is not omitted.

Let $\delta=\varepsilon\eta_q((-1)^b)$ be the scalar in \eqref{eq:C-isolated-central-scalar}, and let $\delta_0=\varepsilon_0\eta_q((-1)^{b_0})$ be the corresponding residual scalar. On a negative active torus $T=C_{q^e-\tau}$, the quadratic $\ell'$-label $\iota_-$ has value $\iota_-(-1)=(-1)^{(q^e-\tau)/2}=\tau\eta_q(-1)^e$. The rank and type relations in \eqref{eq:C-isolated-core-ranks} consequently give
\refstepcounter{equation}\label{eq:C-isolated-center-weight}\(\delta_0\,\iota_-(-1)^{w_-}=\delta.\)
Indeed, $\delta_0/\delta=(\tau\eta_q(-1)^e)^{w_-}$ has square one, while each positive active label is trivial at $-1$. Thus the quadratic labels account for the change of type along the $w_-$ removed hooks or cohooks. In particular, separating the core and weight preserves the specified scalar of the usual cover.

For the component action, use the ordered beta-set construction of \cite[Lemma 5.42]{GMdraft}. When $d=2e$ and the ordered rows are $B_0,B_1$, the runners are
\(C_{j,t}=\{k\geq0\mid j+ek\in B_{t+k\bmod2}\},
 \;0\leq j<e,\; t\in\{0,1\}.\)
Packing the runners gives the core $\kappa$ and quotient partitions $\lambda_{j,t}$, with $\operatorname{rk}\Lambda-\operatorname{rk}\kappa=e\sum_{j,t}|\lambda_{j,t}|$. Exchanging $B_0$ and $B_1$ sends runner $j+et$ to $j+e(t+1)$ modulo $2e$. Hence it gives the quadratic translation of the relative cyclic colors. For odd $d$, use instead the runners $\{k\geq0\mid j+dk\in B_t\}$, where $0\leq j<d$. Then $\operatorname{rk}\Lambda-\operatorname{rk}\kappa=d\sum_{j,t}|\lambda_{j,t}|$, and exchanging the rows swaps the two colors at each $j$. Both reconstructions use the same beta-set origin and common shift.

For a row-fixed parent, take the total involution $E=E_{\mathrm{core}}\otimes E_{\mathrm{active}}$ and its individual eigenspaces $V^+,V^-$. The tensor flip satisfies $E^2=1$, and an odd diagram actor exchanges $V^+$ and $V^-$. For a parent orbit of length two, use the corresponding two-coset matrix corner. An absent factor is one-dimensional, with $E=I$ and zero negative eigenspace. The runner identities hold for arbitrary core rank. The stated global $\ell'$-degree range of \cite[Proposition 5.45]{GMdraft} remains unchanged. The arbitrary-core matrix construction below is a separate part of the argument.
\end{proof}

\begin{lemma}
In a quadratic torus corner with $h^m=t_{-1}$, the doubled cyclic colours and the orbit norms below preserve the marked row translation and actual cyclic returns. Their wreath correspondence has the same Brauer source labels and ordinary coefficient spaces in the natural colour and permutation ambient.
\end{lemma}
\begin{proof}
Set $m=2e$, so $m$ is even and $m\mid\ell-1$. The actual active lift satisfies $h^m=t_{-1}$. In a quadratic torus corner, $t_{-1}$ can act as $-1$. Consequently a zero-primary-color value can lie in $\mu_{2m}$ without lying in $\mu_m$. Let $O$ be a Sylow permutation orbit of length $L=\ell^k$, and let $\alpha_j(h)=\zeta_{2m}^j$ be the constant cyclic label on its coordinates. On the actual orbit product $H_O=\prod_{i\in O}h_i$, restriction gives
\refstepcounter{equation}\label{eq:C-doubled-color-norm}\(\alpha_j^{\otimes L}(H_O)=\zeta_{2m}^{jL},
 \; j\longmapsto\ell^k j\pmod{2m}.\)
Since $\ell$ is prime to $2m$, the power map $j\mapsto Lj$ is a bijection on the cyclic colors. It commutes with color-unit powers and with the cyclotomic action of $\mathcal H_\ell$. Moreover, $L$ is odd, so $L(j+m)\equiv Lj+m\pmod{2m}$. Thus restriction also commutes with the quadratic row translation.

Retain $j$ as the marked label of the local orbit, with its actual cyclic value given by \eqref{eq:C-doubled-color-norm}. The paired-color direction is then inherited from $j$ at every orbit length, and the tensor-place maps and paired-color flip have the same mixed conjugation sign. For a central rotation, the global product over the $L$ coordinates is exactly the local orbit value. When that value belongs to $\mu_m$, the norm is the earlier same-color value because $\ell\equiv1\pmod m$.

For a nonzero primary color, the rotation orbit has length $m$ and its stabilizer in the doubled group is the central $C_2$. The corresponding induced basis has length $m$ and retains its actual wrap-return $\pm1$. For an upper $\ell$-orbit, use its actual length in the same norm construction. Successive orbit norms are compatible because their exponents multiply.

Put $W=C_{2m}\wr\mathfrak S_w$, $A=C_{2m}^w$ and $P\in\operatorname{Syl}_{\ell}(\mathfrak S_w)$. Then $N_W(P)=A^P\rtimes N_{\mathfrak S_w}(P)$, and the cyclic label on each $P$-orbit restricts by \eqref{eq:C-doubled-color-norm}. If $w_j$ is the multiplicity of color $j$, the $\ell'$-degree condition requires the sum of the $w_j$ to be without $\ell$-adic carries and the character on each symmetric-group factor to have $\ell'$-degree. Assign the standard $P$-orbits using these same digits and apply the earlier symmetric-group core-tower maps. The resulting tensor-place maps and Clifford induction give the relative pair with its marked color powers, row twists and actual cyclic returns.

The cyclic base $A$ is a normal $\ell'$-group. For a $P$-fixed color character $\kappa$, its integral color idempotent has Brauer image equal to the idempotent of $\kappa|_{A^P}$. Indeed, the relative averaging factor is $(2m)^{w-o(P)}$, whose residue is one because $\ell-1\mid w-o(P)$. The earlier symmetric-group block relation therefore transports through each inertia corner to the actual relative normalizer. A common outer factor gives the same twisted quotient algebra on the two corners, and the inverse-factor coefficients use the same module. Finally, $\varphi(2m)\leq m<\ell$ rules out an $\ell$-part in the color-unit group. The remaining upper $\ell$-actions use the same coordinate norms and Brauer maps. This extension is used in the natural color and permutation ambient.
\end{proof}

\begin{proposition}
For the central product source $S=Q\rtimes\widehat W$ constructed below, the selected central sector has full defect $D$. The associated pair with $N_S(D)$ has the same factors, mixed returns and normalized block traces, including pointwise-$Q$ derivations and central transvections.
\end{proposition}
\begin{proof}
Let $Q_1=C_{\ell^{a_\ell}}$ with $a_\ell\geq1$, and let $u\in\operatorname{Aut}(Q_1)$ have order $m$. For the quadratic torus corner, use either $B_1=\langle h\rangle\cong C_{2m}$ with $z=h^m$, or $B_0=\langle h\rangle\times\langle z\rangle\cong C_m\times C_2$. In both groups, $h$ acts on $Q_1$ by $u$ and the central involution $z$ acts trivially. Form $\widetilde S=(Q_1\rtimes B_i)\wr\mathfrak S_w$, with $Q=Q_1^w$, $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$ and $D=Q\rtimes P$. Comparison of the base and permutation parts gives
\(N_{\widetilde S}(D)=Q\rtimes
                    ((B_i)^P\rtimes N_{\mathfrak S_w}(P)).\)
For $w\geq1$, put $K=\langle z_1,\ldots,z_w\rangle$ and fix a uniform character $\zeta\in\operatorname{Irr}(K)$. If $\zeta$ is trivial, deflation by $K$ gives the preceding faithful $C_m$ model. Suppose instead that $\zeta(z_j)=-1$ for every $j$, and set $K_0=\ker\zeta$ and $S=\widetilde S/K_0$. The involutions $z_j$ then have the same image $z$, and the actual relations in $S$ are $h_j^m=z^i$. The case $w=0$ is the identity on the defect-zero core.

The normalizer $N_S(D)$ is the image of $N_{\widetilde S}(D)$. Indeed, a lift of an element normalizing the image of $D$ normalizes $DK_0$. Since $D$ is a Sylow $\ell$-complement to the normal $\ell'$-subgroup $K_0$ of $DK_0$, Schur--Zassenhaus conjugacy adjusts the lift by an element of $K_0$ to normalize $D$. The kernel on the normalizer is $K_0\cap N_{\widetilde S}(D)=C_{K_0}(P)$. Normal $\ell'$-averaging transports the two algebras and their Brauer corner. The relative factor $2^{w-o(P)}$ has residue one. In the faithful $z$-sector, $C_S(Q)=Q\times\langle z\rangle$, and the normal-$Q$ Brauer argument gives one block of Sylow defect $D$ on each side. Thus the height-zero characters in this sector are its $\ell'$-degree characters.

For a $P$-fixed $\theta\in\operatorname{Irr}(Q)$, the relative inertia before the central quotient is
\((B_i\wr\mathfrak S_{w_0})\times
                    \prod_{\Omega\ne0}(C_2\wr\mathfrak S_{w_\Omega}).\)
On the zero-color factor use the doubled-root system, or the $C_m$ system with the common faithful $z$ in the split case. Each nonzero primary color has a rotation orbit of length $m$ and stabilizer $\langle z\rangle$. The remaining factors therefore use the $C_2$ wreath system, with the same canonical extension of $\theta$ and Clifford basis. A recovery exponent for a nonzero color is unique only modulo $m$, so multiplication of its actual $h$-lifts can produce a central $z$-carry. The local orbit uses the product of those same lifts, and its odd length preserves the carry. The common factor is calculated with this actual product.

The doubled norm formula gives the same central rotation and field return on the zero colors. For the nonzero colors, both sides use the same induced basis and its actual wrap-return. The relative coefficient matrices, color-pair direction and tensor permutations therefore agree, yielding the same ordinary factor, mixed function and centralizer scalars.

Write $S=Q\rtimes\widehat W$, and put $U=Z^1(\widehat W,Q)$. A derivation $d\in U$ acts by $w\mapsto d(w)w$ and fixes $Q$ pointwise. The group $U$ is an $\ell$-group and preserves $D$ and $N_S(D)$. On the inertia group of $\theta$, the map $w\mapsto\theta(d(w))$ is an $\ell$-primary linear character. The global inertia abelianization has order prime to $\ell$. Its factors are the cyclic wreath and symmetric groups above, followed by a central $2$-quotient. The local inertia has the same property, since the nontrivial $\mathbb F_\ell^\times$ multipliers act on the successive Sylow abelianization layers of the symmetric-group normalizers. Thus $\theta(d(w))=1$ on either inertia group. On induced cosets $r$, both models use the diagonal intertwiner $\theta(d(r))$. Its multiplication and mixed returns use the same $\theta$ and the same actual $Q$-returns.

In the natural ambient, the relevant pointwise-$Q$ ordinary action modulo $U$ is a central transvection. It is determined by a linear character $\epsilon$ of $\widehat W$ with values in $\{\pm1\}$ and $\epsilon(z)=1$, and acts by $t_\epsilon(w)=z^{(1-\epsilon(w))/2}w$. The cyclic-lift transvection has the base sign on the $h_j$ and is trivial on place permutations. A separate permutation-sign direction, when present, uses the symmetric and alternating sign family constructed earlier. An $\ell'$-actor centralizing $D$ can be conjugated through $U$ into its transvection part. The common $U$-intertwiners preserve the comparison under this conjugation.

In the faithful $z$-sector, stability under a nontrivial transvection gives an operator $T$ satisfying $T\rho(w)T^{-1}=\epsilon(w)\rho(w)$. Choose $w$ with $\epsilon(w)=-1$. Then $\rho(w)T\rho(w)^{-1}=-T$, and hence $\operatorname{Tr}(T)=0$. The base sign remains nontrivial on the local group. The product of the $h_j$ over a $P$-orbit of length $\ell^k$ has sign $(-1)^{\ell^k}=-1$. Thus the global and local traces both vanish. The norm-color map commutes with the sign and its paired flip, so the corresponding stability conditions agree.

If the transvection is trivial, the conjugated actor centralizes $S$, and the common operators are the same scalar $aI$. The normalized traces are $|S|_{\ell'}a$ and $|N_S(D)|_{\ell'}a$. Their residues agree because $\bigl(\lvert S\rvert/\lvert N_S(D)\rvert\bigr)$ is the number of Sylow $\ell$-subgroups of $S$ and is congruent to $1$ modulo $\ell$. Together with the zero-trace case, this gives the tests in \cite[Theorem 4.4]{NavarroSpath} for the stated ambient. The resulting ordinary block relation uses the same mixed pair. Tensoring a common defect-zero core multiplies both traces by the same normalized core factor, while its field root, self-twist and center scalar remain fixed.
\end{proof}

\begin{proposition}
For the ordered positive and negative core-weight data, the actual source inertia $I$ gives the block relation at $N_G(D)$. Its induction through the normal colour corner retains unequal global and local indices, all coefficients, the characteristic base $Q$ and the scalar in \eqref{eq:C-isolated-center-weight}.
\end{proposition}
\begin{proof}
Return to the two cores and put $c=a_0+b_0$ and $w=w_++w_-$. Set $T=C_{q^e-\tau}$, $T'=T_{\ell'}$ and $Q_1=T_\ell$, with $|Q_1|=\ell^{a_\ell}$. For the genuine defect-zero core character $\kappa$ of $K=\mathrm{Sp}_{2c}(q)$, the actual trace packets give
\(L=K\times T^w,\; Q=(T_\ell)^w,\;
 M=N_G(Q)=K\times(H\wr\mathfrak S_w),\)
Here $H=\langle T,h\rangle$ has $hth^{-1}=t^u$ and $h^m=t_{-1}$, where $u=-q$ for $\tau=1$ and $u=q$ for $\tau=-1$. On $A=(T')^w$, choose the ordered pattern $\iota$ with $w_+$ trivial labels and $w_-$ quadratic labels. Its actual inertia is
\refstepcounter{equation}\label{eq:C-isolated-pattern-inertia}\(I=K\times(H\wr\mathfrak S_{w_+})\times
                       (H\wr\mathfrak S_{w_-}).\)
The active matrices have support disjoint from $K$, and $\kappa$ is fixed by $I/L$. Thus the even-word row kernel of the regular parent enters the later global comparison. It is not an extra index-two restriction on the actual inertia group $I$.

In the positive torus corner, the trivial label on $T'$ gives the packet $Q_1\rtimes C_m$. In the negative corner, first remove $\ker\iota_-\leq T'$. The remaining central involution $z$ acts faithfully. If $\iota_-(-1)=-1$, the relation is $h^m=z$ and the packet is the $B_1$ model. If $\iota_-(-1)=1$, the relation is $h^m=1$ with a separate faithful $C_2$, giving the $B_0$ model. Thus the scalar $\iota_-(-1)$ determines which construction applies.

Take $P_\pm\in\operatorname{Syl}_\ell(\mathfrak S_{w_\pm})$ and $D=Q\rtimes(P_+\times P_-)$. Tensor the positive, negative and common-core systems, then restrict to the actual common-multiplier and field ambient. This gives the mixed source relation from the specified block of $I$ to $N_I(D)$. The core $\kappa$ need not be rational or genuinely extendible, since both sides use its same matrices and factor. For nonzero colors, the sign self-twist uses the same coset-sign diagonal matrix. For zero colors it uses the same paired tensor flip. Both operators have square one, and $h^m$ retains its specified scalar.

The group $P_+\times P_-$ need not be a Sylow subgroup of $\mathfrak S_w$, but $Q$ is characteristic in $D$. Let $B\leq D$ be abelian with nontrivial permutation image $R$, and let $o$ be the number of $R$-orbits on the $w$ coordinates. Since $B\cap Q\leq Q^R$, one has
\[
 \log_\ell|R|\leq\sum_O\log_\ell|O|
              \leq\frac{w-o}{\ell-1},\;
 \log_\ell|B|\leq a_\ell o+\frac{w-o}{\ell-1}<a_\ell w.
\]
For the first inequality, an abelian transitive permutation image is regular on each orbit. The strict inequality uses $a_\ell\geq1$, odd $\ell$ and $w>o$. Any abelian subgroup of $Q$ with order $|Q|$ is $Q$ itself. Consequently $Q$ is the unique largest abelian subgroup of $D$ and
\(N_G(D)\leq M,\; N_M(D)=N_G(D).\)
No no-carry condition is imposed between $w_+$ and $w_-$, and $D$ is not replaced by a full Sylow subgroup of $M$.

The normal $\ell'$-group $A$ and the inertia group $I$ give the integral orbit corner
\(\mathcal OM e_{\iota^M}\cong
          \operatorname{Mat}_{\bigl(\lvert M\rvert/\lvert I\rvert\bigr)}(\mathcal OI e_\iota).\)
Put $P=P_+\times P_-$ and $J=N_M(D)$. The fixed torus is $C_A(D)=A^P$. Each $P$-orbit has odd $\ell$-power length, so a trivial or quadratic color restricts to the same label on the diagonal torus of that orbit. Let $\iota_D$ be the resulting restricted pattern. In the corresponding fixed-pattern corner, $\operatorname{Br}_D(e_\iota)=e_{\iota_D}$. The relative averaging factor $|T'|^{w-o(P)}$ has residue one. Normalizer permutations preserve orbit lengths, and restriction is invertible on the two colors. Hence the local inertia group of $\iota_D$ is $N_I(D)$, with orbit corner
\(\operatorname{Mat}_{\bigl(\lvert J\rvert/\lvert N_I(D)\rvert\bigr)}
             (\mathcal O N_I(D)e_{\iota_D}).\)
The matrix sizes $\bigl(\lvert M\rvert/\lvert I\rvert\bigr)$ and $\bigl(\lvert J\rvert/\lvert N_I(D)\rvert\bigr)$ need not agree. In particular, carries between $w_+$ and $w_-$ can make $\bigl(\lvert M\rvert/\lvert I\rvert\bigr)$ divisible by $\ell$. Clifford induction multiplies the character degree by $\bigl(\lvert M\rvert/\lvert I\rvert\bigr)$, while the $\ell$-part of the group order acquires the same factor. The corresponding corner defect remains $D$, so this induction preserves height. The same calculation applies to the local corner.

For the unequal-index induction, use \cite[Lemma 3.1]{ChenHTriples} with base groups $M,J$ and inertia groups $I,N_I(D)$. The normal color corners give the Clifford fibers at each ordinary intermediate group, with the same outer twisted algebra and coefficient module. The actual-normalizer condition follows from $J=N_G(D)$. For a moved $P$-fixed pattern, write $w_\pm=\sum_kb_{\pm,k}\ell^k$, where $0\leq b_{\pm,k}<\ell$. At the shortest orbit layer, the total color sizes force the two counts to be $b_{+,0}$ and $b_{-,0}$. Subtract that layer and divide by $\ell$, repeating this argument gives the same two counts at every orbit length. A normalizer permutation therefore restores the pattern, and its actual lift retains the central packet carry.

The common coset matrix units induce the $I$-pair to the $M$-pair with endpoint $J=N_G(D)$, allowing the two indices to differ. The same construction carries the coefficient modules and mixed cochain through the two corners. The common core projector, actual field period and scalar \eqref{eq:C-isolated-center-weight} are retained throughout.
\end{proof}

\begin{proposition}
At $t=1$ and odd period $d$, the arbitrary-core global and active-source models have equal ordinary factors and mixed comparison functions. They retain the common cuspidal source, the quadratic self-twist operator and the actual field word.
\end{proposition}
\begin{proof}
Suppose that $t=1$ and $d$ is odd. By \cite[Lemma 5.16]{GMdraft}, removing the $d$-hooks gives $\operatorname{core}_1(\Lambda_\pm)=\operatorname{core}_1(\kappa_\pm)$. Thus the global regular parent $\rho$ and residual $d$-core parent $\rho_\kappa$ have the same ordinary cuspidal source $\pi$. The source character uses $\rho_\kappa$, the active trivial and quadratic torus labels, and the quotient modules attached to $\Lambda_\pm$. This construction retains arbitrary core ranks and weights, height zero is selected in the marked block after the matrix comparison.

Use the Gelfand--Graev and induction model of \cite[Propositions 5.14 and 5.33]{GMdraft} for $\pi$ and its full multiplier family. Retain the actual field word $v^f=c$ and the normalization $\gamma^f=\kappa_\pi$ in both constructions. The same cuspidal operators act on the global induced model and the induced core model, with common factor $A_\pi(a,b)$. The Hom factorization of \cite[Lemma 5.17]{GMdraft} then extracts the constituent operators from the cuspidal and multiplicity spaces.

Since $d$ is odd and divides $\ell-1$, one has $2d\mid\ell-1$ and $q$ is a square modulo $\ell$. Hence $\mathcal H_\ell$ fixes the relevant $\sqrt q$ and $\mu_{2d}$. The global and core ordinary Hecke modules use rational tableau models, and their quotient factors use the same cyclic and Specht models. The tableau and tensor-place maps have factor one even when the two multiplicity spaces have different dimensions. Under a change of Levi orientation, the crossed-root exponents in \cite[Lemma 5.38]{GMdraft} satisfy $N_1-N_2\in2\mathbb Z$, so the normalization ratio $q^{(N_1-N_2)/2}$ is rational. The comparison uses the common cuspidal source $\pi$ and the same active colors.

Let $\epsilon=\eta_q$ and choose $\xi^2=\epsilon(-1)$. When the quadratic multiplier fixes $\pi$, use $E^2=1$ and $J=\xi E$. The formulas of \cite[Lemma 5.41]{GMdraft} give
\(T_aET_a^{-1}=\epsilon(t_a)^{-1}E,\;
 \sigma_a(\xi)/\xi=\epsilon(t_a).\)
The two scalar changes cancel on $J$, whose actual square is $\epsilon(-1)$. When the quadratic multiplier moves $\pi$, retain both cuspidal spaces and the arrows $J_{10},J_{01}$, together with their actual square and mutually inverse normalized maps. The parity of a returning word preserves the common factor $\epsilon(-1)^{j(a)j(b)}$. For the negative even-word multiplicity algebra, use the ordered row family and restrict to an individual mixed stabilizer before taking $V^+$ or $V^-$. A moved parent uses the two-coset corner. The resulting multiplicity factors on the global and core--active models agree, so their extracted ordinary factors and mixed comparison functions agree.

On Levi functions, the actual ordinary field period is
\[
 [F_vf_L](g)=T_v f_L(v^{-1}gv),\;
 T_v^f=r_V(v^f),\; F_v^ff_L(g)=f_L(gv^f).
\]
The multiplicity diagram map has $f$th power one because $v^f$ is inner. For a marked $u=xv$, retain the actual relations
\refstepcounter{equation}\label{eq:C-isolated-actual-field-word}\(u^f=N_v(x)v^f,\; T_u=r(x)T_v,\; T_u^f=r(u^f).\)
Each side satisfies its own group relation in \eqref{eq:C-isolated-actual-field-word}, with the active doubled returns included in the word. The common data are the factors, center scalars and comparison functions. The matrices for different internal elements need not coincide. The operator calculation retains the actual core $\kappa$ without imposing a small remainder bound on its rank.
\end{proof}

\begin{proposition}
At period $d=2e$, the arbitrary-core global and active-source models yield the common factor in \eqref{eq:C-even-universal-factor}. The composable colour arrows retain their central rotation, field return and recovery cochain on both sides, including characters fixed only by combined field--Galois actors.
\end{proposition}
\begin{proof}
Now let $d=2e$. Removing an $e$-cohook can change the row difference of a symbol and hence its ordinary cuspidal source. Denote the sources of the global parent and residual parent by $\pi_\Lambda$ and $\pi_\kappa$, respectively. Their ranks and Hecke parameters can differ. The Gelfand--Graev operators of \cite[Proposition 5.33]{GMdraft} nevertheless have the same multiplier factor
\refstepcounter{equation}\label{eq:C-even-universal-factor}\(A(a,b)=\sigma_a(\delta_b)(t_a)^{-1},\; T_aT_b=A(a,b)T_{ab}.\)
The expression for $A(a,b)$ contains neither the cuspidal rank nor the row difference. Each model retains its own actual field return and correction $\gamma^f=\kappa^{-1}$. Since $d$ is even, the order relation gives $v_2(\operatorname{ord}_\ell(p))>v_2(f)$. The prescribed $\gamma$ may therefore be chosen in $\mu_{\ell-1}$, fixed by $\mathcal H_\ell$. At rank zero, use the multiplier-function model. The full quadratic multiplier family is retained, so its cross-relations act between the appropriate composable spaces.

The isolated parameter has ordinary active torus colors $1,\eta_q$, with no extra nonreciprocal packet factor in the setting of \cite[Proposition 5.43]{GMdraft}. The positive relative systems and their parabolic-change links send normalized Hecke generators to the corresponding generators. Their quadratic relation $T_s^2=q^{E_s}+(q^{E_s}-1)T_s$ forces the scalar on a generator to be one. The global and core modules retain their own ranks and parameters $E_s$. For a quadratic-fixed cuspidal family use rational type-$B$ tableau modules. For a moved family retain both sources, the type-$D$ even-word algebra, fork maps and both degenerate labels. The factor calculation of \cite[Lemma 5.41]{GMdraft} and the Hom extraction give \eqref{eq:C-even-universal-factor} on both models.

For a negative quadratic norm-one label $\theta$, the actual rotation satisfies $v^d=-I$. Choose $\xi^d=\theta(-1)$. The value $\xi$ can lie in $\mu_{2d}$ and need not be Galois-fixed. The formulas in \cite[Proposition 5.43]{GMdraft} give
\(\sigma_a(\xi)/\xi=\eta_q(t_a),\;
 T_aE_{\eta_q}T_a^{-1}=\eta_q(t_a)^{-1}E_{\eta_q}.\)
The two changes cancel on $\xi E_{\eta_q}$, which has the required invariant transport and actual $d$th power on a fixed core corner. If the multiplier moves the core, retain both spaces and the arrows between them. A word returning to its core has even total quadratic exponent, so the product of its root changes is one. A nonreturning word remains an arrow with its actual square and central return.

For different multiplier extensions, use the composable color arrows and cochains of \cite[Proposition 5.34]{GMdraft}. Their product factor combines with the core multiplier into \eqref{eq:C-even-universal-factor}. The cochains are one on pure field and pure multiplier maps and retain the actual period. The ordered runner rule sends $j+et$ to $j+e(t+1)$ while exchanging the rows of the core. Accordingly, retain the same $E_{\mathrm{core}}\otimes E_{\mathrm{active}}$ corners or the same two-coset corner. The actual symplectic source remains \eqref{eq:C-isolated-pattern-inertia}.

For a marked recovery word of net quadratic multiplier $\omega_b$, put $\Delta_b=\delta_b\omega_b$. The extracted factors on both ends have the form $A(a,b)\beta(a,b)$, where $\beta=A_\Delta/A$. The ordered labels determine the same recovery word and hence the same $\beta$, which is retained on both sides even when it is a coboundary. The cochains apply on composable mixed arrows, including a character stable only under a combined field--Galois actor. Each Levi-function model retains its own actual relation \eqref{eq:C-isolated-actual-field-word}. This is the arbitrary-core even-period matrix comparison. The ordinary block relation follows from the coherent-series and Dade-layer arguments in Section~\ref{sec:C-whole-block}, applied to this same matrix pair.
\end{proof}

\section{Correspondences between blocks}\label{sec:C-whole-block}

\begin{proposition}
Under the extension, parabolic and Dade-full hypotheses specified below, the coherent $\ell'$ -series basic set supplies the same nonzero source block column after the integral projector and $d_1$. For the involution cores, adding the primary central twist preserves this anchor on the complete coherent series lattice.
\end{proposition}
\begin{proof}
The common matrix factor alone does not give the ordinary block relation. The following three series properties replace the three unipotent-series uses in the proof of \cite[Proposition 7.11]{RuhstorferSchaefferFryUnipotent}. Let $H$ be the group of fixed points of a connected reductive group, and let $r$ be a semisimple $\ell'$-parameter in the dual group. For $\chi\in\mathcal E(H,r)$ and a central $\ell$-element $x\in H$, the central pairing is both an $\ell$-power root and a root of order dividing $|r|$. Hence the pairing is $1$ and $\chi(x)=\chi(1)$. The same calculation applies in the connected centralizers used for generalized decomposition. It does not require the central character to be trivial on the $2$-part of $Z(H)$.

For the involution series, use the basic-set construction in \cite[Proposition 6.6, Step 1]{Feitdraft} and the connected-center classical $d$-Harish--Chandra theory of \cite{EnguehardJordanBlocks}. On a regular model and its relevant Levi subgroups, retain the full coherent union of rational $\ell'$-series under induction and restriction. If a restriction has several rational parameters, include every corresponding term. On a cyclic $\ell'$ Dade-full cover, the restriction bijection of \cite[Theorem 7.4]{RuhstorferSchaefferFryUnipotent} lifts the chosen basic set. Its linear independence after $d_1$ is detected by restriction to the original basic set.

For the specified basic-set vectors, a nonzero coefficient in Lusztig restriction therefore remains nonzero after the source integral block projector and $d_1$ are applied. This nonvanishing is used on the stated coherent basic-set lattice. The argument also requires the extension, parabolic and Dade hypotheses specified below.

For the series extension of \cite[Proposition 7.11]{RuhstorferSchaefferFryUnipotent}, retain the following hypotheses. Let $\widehat H/H$ be cyclic of $\ell'$-order, and suppose that the underlying algebraic group of $H$ has simply connected derived group. Put $Q=Z^\circ(\mathbf L)_\ell$ and $L=C_H(Q)$, and assume that a $\widehat H$-stable parabolic has Levi subgroup $\widehat L=C_{\widehat H}(Q)$. Fix an $\ell'$-series core $\lambda$ and a chosen extension $\widehat\lambda$. Assume that $(Q,b_L(\lambda))$ is the marked Brauer pair and that the source layer is Dade-full. Assume also that the coherent basic sets hold in the relevant proper centralizers and that the marked base block's $\ell'$-series part is the generalized $d$-Harish--Chandra series of $(L,\lambda)$.

Under these hypotheses, the anchor places the constituents of the indicated basic-set inductions $R_{\widehat L}^{\widehat H}(\widehat\lambda')$ in one block with Brauer pair $(Q,b_{\widehat L}(\widehat\lambda))$. The argument follows the Brauer-pair induction of the cited proposition. If $L=H$, there is nothing to induce. Otherwise choose $x\in Q\setminus Z(H)$. Its centralizer is connected by the simply connected derived hypothesis and supplies the smaller centralizer step. For a constituent $\widehat\chi$, the stated basic-set nonvanishing gives
\(f=b_{\widehat L}\,d_1({}^*R_{\widehat L}^{\widehat H}(\widehat\chi))\ne0.\)
Choose a basic-set vector $\mu$ with $\langle f,d_1\mu\rangle\ne0$. Compatibility of generalized decomposition and induction, and the trivial scalar of the central $\ell$-element on this series, give the nonzero pairing
\(\big\langle d_x\widehat\chi,
                R_{\widehat L}^{\widehat {C_H(x)}}(\mu)\big\rangle
 =\big\langle d_1{}^*R_{\widehat L}^{\widehat H}(\widehat\chi),\mu\big\rangle.\)
The induction hypothesis places the constituents of $R_{\widehat L}^{\widehat {C_H(x)}}(\mu)$ in the centralizer block with the same $Q$-pair. By the nonzero pairing and Brauer's second main theorem, the block of $\widehat\chi$ lies under that pair. The marked $Q$-pair determines a unique block, giving the stated anchor for each constituent under the listed hypotheses. Every pairing is taken in the complete coherent series lattice.

For the present cores the source basic-set character is $\kappa$ tensor its trivial and quadratic $\ell'$-torus labels. The primary twists of that character belong to the whole ordinary block, not to its chosen basic set. The correspondence for them is given by \cite[Propositions 2.3.5--2.3.6]{EnguehardJordanBlocks} and the subsequent transitivity argument. Thus the argument establishes this block anchor in the stated actual model with its stable parabolic and common source basic set. The semisimple case uses the displayed central-defect and generalized-decomposition argument, not an extension of the cited unipotent theorem beyond its hypotheses.
\end{proof}

\begin{lemma}
For a fixed global/source fibre on the cyclic $\ell'$  field inertia $C$, the two covering-block maps differ on the Dade subgroup $C_b$ by a unique mixed-fixed line $\nu_b$. Its extension to a fixed line on $C$ is governed by \eqref{eq:C-field-fixed-line-test}.
\end{lemma}
\begin{proof}
Fix a global/source character fiber, and let $C$ be its cyclic $\ell'$ field inertia of order $N$. After the common factor is linearized by the same cochain, both extension sets are torsors for $\operatorname{Irr}(C)$. The matrix constructions give a line- and mixed-equivariant map $F_{\mathrm{raw}}$. Let $C_b\leq C$ be the maximal Dade subgroup, of order $k$. The Harris--Kn\"orr correspondence and the marked Brauer pair give a block-preserving torsor map $F_{\mathrm{blk}}$ on $C_b$. Naturality of the integral idempotents and Brauer correspondence makes this map equivariant under the actual combined stabilizer.

On restriction to $C_b$, the two maps differ by a unique line $\nu_b\in\operatorname{Irr}(C_b)$. Torsor equivariance makes $\nu_b$ independent of the starting extension, and equivariance under the combined stabilizer makes it fixed by that stabilizer. To adjust $F_{\mathrm{raw}}$ without changing its mixed comparison, seek a fixed extension of $\nu_b$ to $C$. Write $C=\langle x\rangle$, $C_b=\langle x^{N/k}\rangle$ and $\nu_b(x^{N/k})=\zeta_k^a$. If $\kappa_i$ are the cyclotomic action exponents of the actual stabilizer, put $g=\gcd(N,\kappa_1-1,\ldots,\kappa_t-1)$. A line with value $\zeta_N^r$ is fixed exactly when $r$ is a multiple of $N/g$, and restricts to $\nu_b$ exactly when $r\equiv a\pmod k$. Thus the extension condition is
\refstepcounter{equation}\label{eq:C-field-fixed-line-test}\(\gcd(N/g,k)\mid a.\)
When \eqref{eq:C-field-fixed-line-test} holds, solve $(N/g)t\equiv a\pmod k$ and use the resulting full quotient line on the marked pair. Its factor is unchanged, and its mixed ratio is one because the line is fixed. The Dade anchor and cyclic class-sum criterion then give the cyclic block identity with its quotient-line coefficients and intermediate restrictions. Fixedness on $C_b$ by itself does not imply \eqref{eq:C-field-fixed-line-test}. The odd- and two-field constructions below provide the required choices for this family.
\end{proof}

\begin{proposition}
On the odd ordinary field inertia, duality followed by the anti-symplectic action selects matching preferred source and global extensions. The actual norm and coset maps extend the Dade-layer convention with its core and central returns, giving the block relation on every odd intermediate layer.
\end{proposition}
\begin{proof}
Let $d_-=\operatorname{diag}(-I_n,I_n)$ be the prime-field anti-symplectic involution, and put $\iota=\operatorname{Int}(d_-)$. The anti-symplectic factorization used in the Feit and BKNT constructions gives, for each $g\in G$, an anti-symplectic involution $t$ with $tgt^{-1}=g^{-1}$. Since $td_-\in G$, the elements $g^\iota$ and $g^{-1}$ are conjugate in $G$. Hence $\chi^\iota=\overline\chi$ for every $\chi\in\operatorname{Irr}(G)$. The operation $J$ obtained by following $\iota$ with complex conjugation fixes every global character and block.

On an odd cyclic ordinary field quotient $C_o$, the operation $J$ inverts quotient lines. Since the square map on $\operatorname{Irr}(C_o)$ is bijective, the extension torsor has a unique $J$-fixed extension $\widehat\chi^{\,o}$, by the same odd-order torsor argument used in the proof of \cite[Proposition 7.220]{GMdraft}. The combined stabilizer commutes with $J$ on characters. Coefficient powers commute on cyclotomic values, and the outer field--diagonal action is abelian modulo inner corrections. Uniqueness therefore makes $\widehat\chi^{\,o}$ fixed under the marked combined stabilizer. Inversion on the odd covering-block torsor likewise has a unique fixed cover, containing this extension. The base character $\chi$ need not be real.

For a prime-power odd Dade field layer of order $r=r_0^j$, with $r_0\ne\ell$, write $q=q_0^r$. The primitive active colors give $q_0\in\langle u\rangle\pmod{\ell^{a_\ell}}$, where $u$ has order $m$. Let $k_0=\operatorname{ord}_\ell(q_0)$. Then $d=k_0/\gcd(k_0,r)$. If $r_0\mid m$, its oddness gives $r_0\mid d$, and the order equation forces $v_{r_0}(k_0)=v_{r_0}(d)+j>v_{r_0}(m)$, contrary to the reduction of $q_0\in\langle u\rangle$ modulo $\ell$. Therefore
the whole odd Dade quotient satisfies $\gcd(r,2m)=1$. This conclusion is used on the Dade layer. The full ordinary field inertia need not satisfy the same coprimality.

In the transported Tits frame, choose the actual active lift $v$ with $v^m=t_{-1}$. Its order divides $2m$, so the coprimality above gives a unique $v_0\in\langle v\rangle$ satisfying $v_0^r=v$. The Frobenius root $y=\operatorname{Int}(v_0)F_{q_0}$ centralizes $Q$ and the permutation part of $D$. On the active source corner, its pointwise-$Q$ action lies in the derivation and central-transvection groups considered above. The image of this odd-order action in the latter $2$-group is trivial, a common derivation conjugation removes the remaining part. Thus the active action can be taken to be the identity on that corner, retaining the central carries before passing to it.

On the core, retain the actual $y$ and its return, and use the preferred odd-field duality extension $\widehat\kappa^{\,o}$. Duality preserves the trivial and quadratic torus colors, and the operator on the added centralizing-field direction of each relative module is the identity. The source cover block marked by $\widehat\kappa^{\,o}$ is therefore $J$-fixed. This uses the whole marked source block. Indeed, an individual relative character need not be $J$-fixed.

Extend the source convention from the Dade layer to the full odd field inertia by the actual norm and coset maps of \cite[Sections 5.7 and 5.10]{GMdraft}. The core uses $\widehat\kappa^{\,o}$, the place maps use the original zero--one matrices, and the rotation carries remain unchanged. The added odd-primary roots are chosen in the fixed root groups of the source calculation. Indeed, for $q=q_0^r$ with $r$ odd and $k_0=\operatorname{ord}_\ell(q_0)$, the equation $d=k_0/\gcd(k_0,r)$ gives
\(v_{r_0}(k_0)=v_{r_0}(d)+v_{r_0}(r)
                   \leq v_{r_0}(\ell-1)\)
whenever the odd prime $r_0$ divides $d$. Thus the relevant active $r_0$-part and field root fit inside $\mu_{\ell-1}$. If $r_0$ does not divide $d$, taking the $r_0$-power root on the active $r_0'$-part is already invertible. The same norm rule consequently applies to the odd field layers.

The extra $2$-part of $\mu_{2m}$ is handled by the product $\xi E$ and the actual packet return. The core's odd-period sign has its unique same-sign odd root. The resulting full odd-field torsor uses the mixed comparisons of the global preferred duality extension, together with the original recovery maps for each marked relative label. On restriction to the odd Dade layer, it gives the core preferred extension with active identity.

The Harris--Kn\"orr correspondence is compatible with $J$ and the shared defect pair. Thus the unique $J$-fixed source cover corresponds to the unique $J$-fixed global cover, and the two preferred maps have $\nu_b=1$ on the Dade layer. The cyclic class-sum criterion gives the block identity on the full odd inertia. A different raw torsor differs from this preferred full torsor by a full stabilizer-fixed line, so the common normalization preserves the mixed comparison. Tensoring quotient lines and restricting to intermediate groups retain the odd-field coefficient fibers.
\end{proof}

\begin{proposition}
For both odd and even periods $d$, the two-primary field construction admits a common mixed-fixed adjustment matching the specified Dade covers. The adjustment preserves the anchor on $C'$ and the same marked extension $\widehat\lambda$, and combines with the odd-field normalization.
\end{proposition}
\begin{proof}
Write $f=2^s f_{\mathrm{odd}}$ and $q_0=p^{f_{\mathrm{odd}}}$, and let $C_{\mathrm{fld},2}=\langle F_{q_0}\rangle$ be the field $2$-subgroup. If $s=0$, this subgroup is trivial. Suppose first that $d$ is even, and put $k_0=\operatorname{ord}_\ell(q_0)$. Since $d=k_0/\gcd(k_0,2^s)$, one has $v_2(k_0)=v_2(d)+s$ and hence $2^s\mid\ell-1$. Every line of $C_{\mathrm{fld},2}$ is therefore fixed by $\mathcal H_\ell$.

In \eqref{eq:C-field-fixed-line-test}, this gives $g=N=2^s$, so every sublayer difference line extends to a fixed full line. Choose an extension matching the marked cover blocks and apply it throughout the fixed relative-label torsor. The common factor and mixed function remain unchanged. The Dade anchor and cyclic class-sum criterion then give the stated alignment for these even-period cores and weights.

Suppose next that $d$ is odd. Write uniquely
\(\operatorname{ord}_\ell(q_0)=d\,2^b,\;0\leq b\leq s,
 \; C'=\langle F_{q_0}^{2^b}\rangle.\)
The order relation and lifting the exponent retain the same $2$-part on the relevant primary roots. On $C'$, the smaller-field power has order $d$ on a primitive active color. The positive $d$-twist is an actual general-linear permutation cycle of odd order $d$, so it has a unique $2$-power root in its cyclic group. This gives a Frobenius representative centralizing the defect group pointwise and the stated Dade-full source layer. The core extension and coherent basic-set anchor use the same $\widehat\lambda$.

The true Dade layer can also contain an inversion direction. For the later adjustment, retain the quotient bound
\refstepcounter{equation}\label{eq:C-positive-field-index}\(\bigl(\lvert C_{\mathrm{fld},2}\rvert/\lvert C'\rvert\bigr)=2^b\mid\ell-1.\)
The full lines used for the remaining adjustment are trivial on $C'$ and fixed by $\mathcal H_\ell$.

For odd $d>1$, choose a primitive prime divisor $\ell_0$ of $q_0^d-1$. Here $q_0$ is odd and $d\geq3$, outside the primitive-divisor exceptions. Thus $\operatorname{ord}_{\ell_0}(q_0)=\operatorname{ord}_{\ell_0}(q)=d$ and $\ell_0\nmid2p(q-1)(q+1)$. The same $d$-Levi, two cores and quotient labels define the corresponding auxiliary block. The prime $\ell_0$ separates extension fibers. The prime in the original block remains $\ell$.

Since $d$ is odd, the full two-field group has an actual positive-twist root centralizing its auxiliary primary torus. The same core extension and normalizer model give the Dade-full auxiliary layer. The involution parameter is an $\ell_0'$-element, and the coherent-series Brauer-pair anchor is applied with its stated classical basic-set hypotheses. For a selected $\widehat\lambda^0$, its induced constituents lie in one auxiliary cover block, distinct two-field extensions of a fixed base character lie in distinct covers. The fixed relative label $\eta$ therefore determines a marked extension $R_\eta^0(\widehat\lambda^0)$ in that induction fiber.

Twisting $\widehat\lambda^0$ by a quotient line twists its marked extension by the same line. Ordinary and coefficient actions commute with induction and the marked pair, giving a mixed-equivariant torsor map. On the source side, use $\widehat\lambda^0$ and the relative label with value one on the auxiliary centralizing-field direction. When the two-field group is nontrivial, $q$ is a square. In odd period, the negative torus then has $\theta(-1)=1$, and the relative $\mu_{2d}$ values are fixed by $\mathcal H_\ell$. Retaining the row and self-twist operators gives the same mixed return as $R_\eta^0$.

This is the application of the auxiliary-prime method in \cite[Corollary 8.8]{RuhstorferSchaefferFryUnipotent}, with the coherent $\ell'$-series basic set and actual core extension explicitly substituted. The original unipotent hypothesis is not simply deleted from that citation.

When $d=1$, use the ordinary cuspidal core and a split Levi. The general-cuspidal extension statements of \cite[Proposition 2.3, Corollary 2.4 and Lemma 2.5]{RuhstorferSchaefferFryLieTwo} give the field and Galois torsor in the ordinary induced-function model. The field preserves the Hecke generators, and the relative representatives are Tits words defined over the prime field. The opposite-parabolic maps retain the actual norm and central returns.

On $C'$, the relevant smaller-field power is one modulo the order of the primary torus, and hence centralizes that torus pointwise. The ordinary induction torsor and coherent basic-set block anchor use the same $\widehat\lambda$ on this layer. This gives the full torsor $R_\eta^0$ together with the original-prime $C'$ anchor used in the preceding construction.

In either case, the full torsor is anchored on $C'$. To match the specified cover on the true Dade layer, take a full two-field line trivial on $C'$. Its order divides $2^b$, and \eqref{eq:C-positive-field-index} makes it $\mathcal H_\ell$-fixed. Adjusting the marked torsor by that line throughout its quotient-line fibers leaves the mixed function unchanged. The cyclic criterion then gives the original-prime block identity on the full two-field inertia. A different raw matrix torsor differs by a full fixed line, since both full maps are mixed- and line-equivariant. Finally, combine the odd and two parts with the same $\widehat\lambda$, quotient lines and actual field return.
\end{proof}

\begin{proposition}
The scalar-character corners below extend the source comparison to the actual diagonal--field ambient, preserving faithful central sectors. The common sign adjustment gives the block relation for every inverse-factor coefficient and every ordinary intermediate subgroup, including diagonal--field slants, at the actual endpoint $N_G(D)$.
\end{proposition}
\begin{proof}
For the ordinary diagonal enlargement, put
\(G^0=\{g\in\mathrm{GSp}_{2n}(q)\mid 
                          \mu(g)\in(\mathbb F_q^\times)_{\ell'}\}.\)
The group $G^0$ is field-stable, and $G^0/G$ is cyclic of $\ell'$-order and induces the full diagonal action. Its scalar center $C$ is a cyclic $\ell'$-group with $C\cap G=\langle z\rangle$. For a prescribed scalar $\delta$ of $z$, retain every parent character $\tau\in\operatorname{Irr}(C)$ with $\tau(z)=\delta$. Such characters exist because restriction from $C$ to $\langle z\rangle$ is surjective. In the faithful sector, $\tau$ can have higher $2$-power order.

On the inertia group $Y_\tau$, the integral idempotent
\(e_\tau=|C|^{-1}\sum_{c\in C}\tau(c^{-1})c\)
is central and has the same Brauer image on the global, source and local sides. If a field or Galois actor moves $\tau$, use its whole orbit and the same Clifford matrix units. The single idempotent $e_\tau$ is central only in its inertia group. Inside that corner, an actual section gives the twisted quotient factor $\tau(s(x)s(y)s(xy)^{-1})$ on both sides. Thus $z$ retains the prescribed value $\delta$ in the faithful character corner.

After taking the common scalar-character corners, the remaining action quotient is a subgroup of $C_2\times C_f$, and the common projective factor is retained. For an ordinary intermediate group, first intersect with the field subgroup. The remaining nonscalar diagonal image has order at most two. If it moves the marked field character or block, induce the complete two-element orbit on both sides using the same Clifford label and Brauer correspondence. If it fixes the character, its extensions differ by the quotient sign. When that sign distinguishes two covering blocks, use the same sign to align them. If there is one cover, there is no further block choice. The sign is rational and leaves the mixed comparison unchanged.

The same sign is used on the whole coefficient family. Linearize the common Hall-$\ell'$ factor on one finite central $\ell'$-cover, using its same faithful scalar corner on both sides. For the abelian action quotient $Q_0$ with factor $\alpha$, the irreducible twisted modules form one orbit under $\operatorname{Irr}(Q_0)$. Indeed, their central characters are indexed by the radical of the commutator bicharacter, and lines of $Q_0$ restrict onto its characters. Thus the choice on one coefficient fiber extends by the same quotient-line twisting to all inverse-factor modules, including nonlinear ones. If a coefficient restricts to two distinct field labels, use their common Clifford orbit. If it restricts irreducibly, use the common sign convention. A sign fixing the projective coefficient gives the same character and introduces no new choice.

The scalar-character orbit matrix units carry this convention through the parent family. Consequently, ordinary conjugation and mixed comparison cochains use the same transport throughout that family. The abelian quotient $Q_0$ is taken after the specified scalar inertia corner.

Let $V_0$ be generated by $G^0$ and the prime-to-$\ell$ field Hall subgroup. It is normal in the ambient group, with cyclic $\ell$-group quotient. For each ordinary intermediate group $V$, put $V_1=V\cap V_0$. Then $V/V_1$ is an $\ell$-group. On every Clifford constituent over $V_1$, use the common scalar corner, sign convention and block identity above. The same inertia and block orbit have their unique covering block across this normal $\ell$-quotient. Restriction of the same parent sections therefore transports the coefficient identities to $V$, including its diagonal--field slants.

The actual endpoint remains $N_G(D)\leq M$, as established using the characteristic base $Q$. The scalar corners preserve the value in \eqref{eq:C-isolated-center-weight}. The common central involution can be removed only when that value is one. For a permitted common-kernel quotient, the defect lift in $DW=D\times W$ is the unique Sylow $\ell$-subgroup, giving the exact normalizer image. These steps combine with the odd- and even-period matrices and the two field constructions for the $t=1$ source comparison.
\end{proof}

\begin{proposition}
For the two-colour source $\lambda=\kappa\otimes\iota_+\otimes\iota_-$, the constructed zero-colour system extends to all height-zero primary parameters through their actual Levi groups $K_t$. The coherent-series anchor and the same field torsors give the mixed ordinary block relation at $N_G(D)$, retaining all coefficient spaces and central sectors.
\end{proposition}
\begin{proof}
Fix a block with two-color $d$-cuspidal source $\lambda=\kappa\otimes\iota_+\otimes\iota_-$, together with its actual $Q$, $M$ and defect group $D$. A commuting $\ell$-element $t$ divides each of the two $\ell'$-colors into a zero color and nonzero $\langle u\rangle$-orbits $\Omega$. For the relative label $\eta$, the height-zero condition is
\refstepcounter{equation}\label{eq:C-isolated-primary-height}\(v_\ell(\bigl(\lvert W\rvert/\lvert W_t\rvert\bigr))+v_\ell(\eta(1))=0,\)
where $W$ is the actual color inertia of \eqref{eq:C-isolated-pattern-inertia}. The regular-parent row index contributes no odd-prime valuation. Thus \eqref{eq:C-isolated-primary-height} requires no $\ell$-adic carries among the orbit multiplicities within either fixed color, and it requires $\eta$ to have $\ell'$-degree. Carries between the positive and negative color totals remain allowed in the source induction.

The element $t$ has odd order, and its dual centralizer is connected. The corresponding actual primal Levi is the natural-module direct product
\refstepcounter{equation}\label{eq:C-isolated-primary-Levi}\(K_t=\mathrm{Sp}_{2(c+e(w_{+,0}+w_{-,0}))}(q)
          \times\prod_{\Omega\ne0}
                    X_{w_{+,\Omega}+w_{-,\Omega}}(q^e),\)
Here $X$ is general linear for odd $d$ and unitary for even $d$, with each reciprocal or Hermitian orbit counted once. If the same primary orbit occurs in both $\ell'$-colors, it gives one merged $X$-factor. Its restricted semisimple parameter can have both signs, so this factor uses the earlier general semisimple linear or unitary system.

The residual symplectic parameter remains an involution. When $t\ne1$, its rank is smaller than $n$. Use the $t=1$ system already constructed for arbitrary cores on that smaller-rank factor. The generalized block parameters of \cite[Propositions 2.3.5--2.3.6]{EnguehardJordanBlocks} and the height condition \eqref{eq:C-isolated-primary-height} retain the same defect $D$, primary torus $Q$ and source Levi $L$ on $K_t$. After removal of the primary central twist, the core and the two $\ell'$-colors are those of $\lambda$.

Since $t$ is central in $K_t^*$, it determines an $\ell$-primary linear character $\tau_t$ of $K_t$. For the $t=1$ pair $\chi_t\leftrightarrow\psi_t^0$ on the actual factors of $K_t$, put
\(\chi=\pm R_{K_t}^G(\tau_t\chi_t),\;
 \psi=\operatorname{Ind}_{M_t}^{M}
                ((\tau_t|_{M_t})\psi_t^0),\;
 M_t=N_{K_t}(Q).\)
The global and source constructions use the same normalizer extension of $\lambda$, relative label and color-restoring word. The primary height formula preserves heights, and the resulting fibers run through the specified global and source block characters.

On a marked ordinary $\ell'$ inertia, coprime cohomology gives the unique $\ell$-primary extension $\widehat\tau_t$. For an actual actor satisfying $a^r=k_0$, it retains the return $\widehat\tau_t(a)^r=\tau_t(k_0)$. Since $\widehat\tau_t$ is trivial on $\ell'$-elements, $d_1(\widehat\tau_t)=1$. Uniqueness makes its transport natural on ordinary and coefficient arrows, with the same restoring word on both sides. The $\ell$-power roots in the primary line need not themselves be Galois-fixed.

The coprime-order components can be recovered from $st$, so $C_{G^*}(st)\leq C_{G^*}(t)=K_t^*$. For the ordinary model, choose an auxiliary cohomology prime prime to the relevant finite group orders and use the $st$-projector in characteristic-zero cohomology. The product variety and multiplicity-one Hom fiber of the Galois--McKay and Feit construction provide the global matrices. The source uses the same $\widehat\tau_t$, coset norm, signed-field and tensor-place matrices. Their field periods, diagonal commutators and component returns remain in the model, and the multiplicity-space operators act factor by factor. If the factor operators have cocycles $\alpha_i$ and mixed functions $\mu_i$, their tensor product has cocycle $\prod_i\alpha_i$ and mixed function $\prod_i\mu_i$. The same operators, including their returns, are used at both endpoints, so these products agree there. The integral block used below is the whole block in $\mathcal E_\ell(G,s)$. The characteristic-zero $st$-projector is not an integral projector for a single primary series.

On the maximal ordinary $\ell'$ Dade layer, take the marked actors centralizing $D$. They fix $Q$ and its primary label, and stabilize $K_t$ and $L$. For the prime-to-$p\ell$ part, use the coherent-series Brauer-pair anchor above. A defining-prime-power field part uses the actual odd Weyl root and stable-parabolic construction. Its Dade order is prime to $2m$ by the odd-Dade calculation. This step retains the parabolic hypotheses and actual core action of that construction.

The $t=1$ pair on $K_t$ uses the same marked extension $\widehat\lambda$. The whole-block induction identity is
\refstepcounter{equation}\label{eq:C-isolated-primary-transitivity}\(R_{\widehat K_t}^{\widehat G}
   (\widehat\tau_t R_{\widehat L}^{\widehat K_t}(\widehat\lambda))
 =R_{\widehat L}^{\widehat G}
             (\widehat\lambda\widehat\tau_t|_{\widehat L}).\)
The source character on the right has the same integral block as $\widehat\lambda$, since $d_1(\widehat\tau_t)=1$. The coherent basic-set nonvanishing, generalized decomposition and the common $Q$-Brauer pair place the chosen height-zero constituent in the marked covering block. The core and defect group are unchanged by \eqref{eq:C-isolated-primary-height}, and the same actual primary extension occurs on both sides of \eqref{eq:C-isolated-primary-transitivity}. These identifications allow the whole-block argument of \cite[Lemma 7.17]{RuhstorferSchaefferFryUnipotent} to use the coherent-series calculation above on the same chosen character pair.

The characteristic-zero product model uses the same source and induction fiber in \eqref{eq:C-isolated-primary-transitivity}. On a Dade-full layer, different ordinary extensions of a fixed character lie in different covers. Thus the anchor identifies the same raw extension, with its field phase retained. For the marked primary pair, the resulting block identity is $\operatorname{bl}(\widehat\psi)^{\widehat G}=\operatorname{bl}(\widehat\chi)$.

Outside the Dade layer, use the cyclic class-sum criterion and the matched annihilator. The preferred odd- and two-field torsors, with their permitted full-line adjustments, extend the identity to the $\ell'$ field inertia. The scalar-character corners, rational diagonal signs and coefficient transport above apply to the combined stabilizer as a subgroup of $C_2\times C_f$. It need not split into the two axes. Ascending through the field $\ell$-quotient uses the same Clifford constituents and gives the ordinary intermediate-block relation on this mixed pair.

Compose the global-to-$M$ pair with the two-color actual-source relation to $N_G(D)$. A line discrepancy $\nu$ on a middle extension is adjusted simultaneously on the source and local models. Both mixed functions acquire the same $\nu^\sigma/\nu$, so the comparison and inverse-factor fibers compose. Since the primary line has value one on $z$, the block's center value remains \eqref{eq:C-isolated-center-weight}. The faithful sector stays in the usual cover, a center-trivial sector descends through its common central $\ell'$ corner with the specified normalizer transport.

The isolated residual system just constructed completes the residual symplectic factor in Section~\ref{sec:C-proper-Levi}. With additional reciprocal packets, place the entire signed residual space in that Levi and tensor its isolated system with the earlier linear or unitary packet systems. The same product-variety Jordan square and coefficient transport are then used for the $b\geq2$ packet cases, with the existing source and ordinary field normalization.
\end{proof}

\begin{proposition}\label{prop:symplectic-usual}
Every usual symplectic cover and its common central quotients
satisfy the inductive Alperin--McKay--Navarro condition at every
prime.
\end{proposition}
\begin{proof}
In even characteristic the finite-point $B/C$ isomorphism of
Section~\ref{sec:C-defining} transports
Proposition~\ref{prop:odd-orthogonal-usual}. It identifies actual
normalizers, Brauer maps and the full automorphism action, and
composition with its inverse transports both associated models.
In rank two use $\operatorname{Spin}_5(q)\cong\mathrm{Sp}_4(q)$,
and in rank one use $\mathrm{Sp}_2(q)=\mathrm{SL}_2(q)$ and
Theorem~\ref{thm:family-linear}. Thus it remains to consider odd
$q$ and rank at least three. For the defining prime,
Section~\ref{sec:C-defining} applies the Borel trace criterion to
the same center-preserving pair. Its centralizing prime-to-$p$
tests have common scalar and its two residues agree modulo $p$.
The Steinberg block uses the identity.

At the prime two, Section~\ref{sec:C-principal-two} constructs
the principal pair by rank recursion. The equal-rank case uses
the actual flip and its common factor, and the unequal-rank case
uses the tensor pair. The rank-one systems start this recursion.
Section~\ref{sec:C-general-two} then uses the odd-order dual
parameter and its actual Levi to obtain the remaining blocks.
The common Brauer object identifies the mixed functions on the
ordinary Sylow-two subgroup. Their quotient is consequently an
odd-order line with residue one and is trivial. This gives the
same associated pair for the block traces and all coefficients.
The central scalar is preserved through the two Morita arrows,
so faithful height-zero sectors remain in the cover. Only a common
central kernel is removed.

Now let $\ell\nmid2q$. The unipotent construction in
Section~\ref{sec:C-unipotent} gives every primary label, with
height formula \eqref{eq:C-unipotent-height} and pair
\eqref{eq:C-unipotent-allt-pair}. Its field normalization and
marked covering block \eqref{eq:C-unipotent-marked-block} are
on the same extensions, including the defining-prime field
layers. For a nontrivial involution parameter, first take $t=1$.
The two-color inertia \eqref{eq:C-isolated-pattern-inertia}
gives the actual source and its map to $N_G(D)$.
The odd-period construction uses the common ordinary cuspidal
source. The even-period construction retains the universal
factor \eqref{eq:C-even-universal-factor} on the two core corners.
Both retain the actual field word
\eqref{eq:C-isolated-actual-field-word}. The whole-block argument
of Section~\ref{sec:C-whole-block} matches their ordinary field
labels. The odd layers use the common Weyl root and Brauer
anchor, while the two-layers use the fixed line of
\eqref{eq:C-field-fixed-line-test} on the positive-period subgroup
\eqref{eq:C-positive-field-index}. Its permitted extension has
order dividing $\ell-1$, and hence does not change the mixed
comparison. The same scalar corner, rational diagonal sign and
inverse-factor module treat every diagonal--field intermediate
group. Unique covering is used only to ascend through the normal
field $\ell$-quotient.

For $t\ne1$, the primary-height condition
\eqref{eq:C-isolated-primary-height} selects exactly the
height-zero fibers on the actual Levi
\eqref{eq:C-isolated-primary-Levi}. Its residual symplectic factor
has smaller rank and needs only the $t=1$ construction just given
for arbitrary cores. When a primary orbit occurs in both signs,
the resulting single linear or unitary packet uses the general
semisimple construction of Theorem~\ref{thm:family-linear} or
Theorem~\ref{thm:family-unitary}. It is not replaced by two scalar
packets. On the marked ordinary $\ell'$ inertia the unique
$\ell$-primary extension $\widehat\tau_t$ retains every actual
return and satisfies $d_1(\widehat\tau_t)=1$.
The transitivity identity
\eqref{eq:C-isolated-primary-transitivity}, with the same source
and $Q$-Brauer pair, therefore places the raw global and source
extensions in the designated covering blocks. The common
characteristic-zero multiplicity space supplies their factor and
mixed functions. The integral argument uses the whole block in
$\mathcal E_\ell(G,s)$, so no separate integral projector for $t$
is required. The field torsors and scalar corners already fixed
for $t=1$ then give all ordinary coefficients and intermediate
groups for this pair. Simultaneous adjustment of a middle line
composes it with the source pair at $N_G(D)$.

This proves the isolated involution construction for every core,
weight and primary label. In particular, it supplies the residual
system required in Section~\ref{sec:C-proper-Levi}. For a general
parameter put its entire signed residual space in the proper Levi
and attach its remaining reciprocal or Hermitian packets. The
residual factor uses the preceding involution construction, and
the other factors use the linear and unitary theorems. The
full-centralizer product-variety square of that section transports
the tensor pair, the same inverse-factor module and its Brauer
image to the actual normalizer. The negative-space dimensions
zero and two use respectively the unipotent system and the split
or nonsplit component constructions of
Section~\ref{sec:C-components}. Their central returns are retained
by \eqref{eq:C-bone-common-component-sign}. These cases exhaust
the semisimple configurations of Section~\ref{sec:C-parameters}.
The central value remains \eqref{eq:C-isolated-center-weight},
because the primary line is trivial on the central involution.
The common central-idempotent corner therefore gives exactly the
allowed quotients and their normalizers. Defect-zero blocks and
primes not dividing the order use the identity, completing the
assertion.
\end{proof}

\begin{proposition}\label{prop:symplectic-exceptional}
The exceptional double cover of $\operatorname{Sp}_6(2)$ and its
central quotient satisfy the inductive Alperin--McKay--Navarro
condition at every prime.
\end{proposition}
\begin{proof}
For the exceptional cover of $S=\operatorname{Sp}_6(2)$, put $X=2.S$.
The Schur multiplier has order two, $\operatorname{Out}(S)=1$, and
$|S|=2^9\cdot3^4\cdot5\cdot7$. Use the actual normalizers of \cite[Section 5]{GMdraft} and the block and character data in
\cite{ModularAtlas,CTblLibJ4}. At $p=5,7$, the Sylow subgroups have
prime order, so every positive-defect block has full defect. The
blockwise cyclic-Sylow construction retains the actual Brauer
correspondent and its central character. Since $\operatorname{Out}(S)=1$,
the central-character-preserving inner lifting and central quotient
transport apply to both $X$ and $S$.

At $p=2$, the cover $X$ has two blocks. The principal block is the
unique full-defect block, of defect ten. Since $|X|_2=2^{10}$, its
height-zero characters have odd degree. The table gives even degrees
for all thirteen faithful projective characters. Hence each
height-zero character kills the central involution. The stated
prime-two normalizer pair preserves this central character and is
blockwise on the unique full-defect pair. The other block has two
characters of degree $2^9$ and defect group $Z(X)\cong C_2$.
Its local subgroup is $X$, so the identity pair preserves the central
characters and intermediate conditions. On $S$, the corresponding
defect-zero Steinberg block also uses the identity pair.

At $p=3$, the simple group $S$ has one full-defect block, and the
faithful central two-line of $X$ has one full-defect block containing
thirteen ordinary characters. The actual-normalizer pair of
\cite[Section 5]{GMdraft} preserves the central character, so
uniqueness makes it blockwise on these full-defect fibers. The two
proper cyclic blocks of $S$ have global characters
\[
 \{\chi_6,\chi_{19},\chi_{22}\},\;
 \chi(1)=3^3,3^3\!\cdot7,2^3\!\cdot3^3,\;
 \{\chi_{17},\chi_{18},\chi_{27}\},\;
 \chi(1)=3^3\!\cdot7,3^3\!\cdot7,2\!\cdot3^3\!\cdot7.
\]
All six table rows are integer-valued and hence fixed by
$\mathcal H_3$. The subgroup
$M=\mathfrak S_3\times\mathfrak S_6$ is maximal in $S$ and has
$O_3(M)=C_3$. Thus $M\leq N_S(C_3)$. The latter is proper because
$S$ is simple and $C_3$ is nontrivial. Maximality gives
$M=N_S(C_3)$. The symmetric group $\mathfrak S_6$ has two
three-defect-zero characters $\theta_+,\theta_-$ of degree nine,
both integer-valued. The two local Brauer blocks are
\(\operatorname{Irr}(\mathfrak S_3)\otimes\theta_+,
 \;
 \operatorname{Irr}(\mathfrak S_3)\otimes\theta_-.\)
Each has three integer-valued height-zero characters, namely
\(\theta_\pm,\;
 \operatorname{sgn}\otimes\theta_\pm,\;
 \operatorname{std}\otimes\theta_\pm,\)
of respective degrees $3^2,3^2,2\cdot3^2$. The two degree-$3^2$
labels remain distinct even though their degrees agree. In each actual
Brauer pair, match the three global and local characters in any
fixed order. The repeated degree $3^3\cdot7$ causes no ambiguity in this
construction. The pairing is chosen within the specified block and
all points are $\mathcal H_3$-fixed. The inner-automorphism lifting
applies to the same central-character-preserving pair.

The double cover has no faithful proper three-block beyond its
full-defect block. Thus the two proper blocks and their actual local
correspondences inflate from $S$, preserving their common central
kernel. The defect-zero character $\chi_{28}$ of degree $3^4\cdot5$ uses
the identity pair. At every other prime the blocks have defect
zero. Since the outer automorphism group is trivial, there is no
additional outer extension quotient. The common central character
and the equivariant pairs above give the associated models by
Proposition~\ref{prop:inner-central-butterfly}. Thus these blockwise
pairs also satisfy the intermediate-block conditions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family-symplectic}]
Proposition~\ref{prop:symplectic-usual} gives all usual covers,
including the isomorphic low-rank cases, and
Proposition~\ref{prop:symplectic-exceptional} gives the exceptional
double cover of $\operatorname{Sp}_6(2)$. The small simple derived
group $\mathrm{Sp}_4(2)'\cong A_6$ and its exceptional covers use
Theorem~\ref{thm:family-alternating}. These cover every simple
parameter. Each blockwise pair has the actual defect normalizer
as endpoint and preserves its central character. The mixed and
ordinary intermediate-block relations hold on the same models.
This is the asserted inductive condition.
\end{proof}

\chapter{Even-dimensional orthogonal groups}\label{sec:even-orthogonal}

\begin{theorem}\label{thm:family-even-orthogonal}
Let $S$ be a finite simple even-dimensional orthogonal group, and let $p$ be any prime.
Then $S$ satisfies the inductive Alperin--McKay--Navarro
condition at $p$.
\end{theorem}
\section{Blocks in defining characteristic}\label{sec:D-defining}
\begin{proposition}
For the usual simply connected groups of type $D_n$, the defining-characteristic correspondence preserves the central character and gives the ordinary intermediate-block relation on the same mixed pair. The construction includes the actual triality actions and the Steinberg defect-zero block.
\end{proposition}
\begin{proof}
Let $X$ be a usual simply connected finite group of type $D_n(q)$ or ${}^2D_n(q)$, with $q=p^f$, and put $B=TP=N_X(P)$ for $P\in\operatorname{Syl}_p(X)$. The associated pair is constructed in \cite[Theorem 1.3 and Sections 6--7]{RuhstorferDefining}, together with \cite{JohanssonDefining} in its supplementary range. For the split family $D_n(2)$ excluded by the table in \cite[Theorem 4.3]{RuhstorferDefining}, use the associated representations of \cite[Theorem 6.2]{GMdraft}. The following block comparison uses these stated pairs and their actual field and graph actions.

For split $D_n$, let a $p'$-actor centralize $P$, and write its action in the Borel frame using inner-diagonal, pinned graph and field parts. On the quotient by the root-height-at-least-two subgroup, the simple roots give independent $\mathbb F_q^+$ coordinates. A nontrivial graph map exchanges terminal coordinates. In type $D_4$, every nontrivial element of the graph group $\mathfrak S_3$ moves one of them. Field maps and torus scalings cannot restore a moved independent coordinate, so pointwise fixation of $P$ eliminates the graph permutation. On each remaining simple coordinate, $\alpha(t)a^{p^j}=a$ for all $a\in\mathbb F_q$. Taking $a=1$ gives $\alpha(t)=1$, and varying $a$ gives $f\mid j$. The remaining unipotent action has $p$-power order and is trivial for the $p'$-actor. The graph-coordinate argument also applies when $q=2$.

For ${}^2D_n$, the terminal pair is one orbit of the defining Frobenius and gives an $\mathbb F_{q^2}$ coordinate. The actual prime-field generator $\Phi$ has period $2f$ on that coordinate, and $\Phi^f$ is the graph word. Pointwise fixation gives $ca^{p^j}=a$ for every $a\in\mathbb F_{q^2}$. Thus $a=1$ forces $c=1$, and the remaining values give $2f\mid j$. The other simple-orbit coordinates eliminate the remaining torus action.

For ${}^3D_4(q)$, the corresponding calculation uses the orbit of three terminal roots and an $\mathbb F_{q^3}$ coordinate. The same fixed-coordinate equation forces $3f\mid j$ for the actual generator, triality is its $f$th-power word. This calculation is also used in the ${}^3D_4$ family below. It retains the actual periods $2f$ and $3f$ and does not require the graph order to be prime to $p$.

Consequently every required $p'$-actor centralizing $P$ acts trivially on $X$. For the same mixed pair, Proposition~\ref{prop:defining-common-trace} compares the normalized traces using $\bigl(\lvert X\rvert/\lvert B\rvert\bigr)\equiv1\pmod p$ and gives the stated block relations. The finite center $Z(X)$ is a $p'$-group, including its cyclic or Klein four-group forms, and its scalar values remain those of the defining-characteristic pair just constructed. On a common central-kernel quotient, use the actual kernel stabilizer. In particular, a chosen half-spin kernel need not be fixed by all triality automorphisms. The Steinberg defect-zero block uses the identity pair, and the remaining empty radical cases use the common reduction.
\end{proof}

\section{Blocks with toral sources}\label{sec:D-sources}

\begin{lemma}\label{lem:D-quartic-colour-orbit-norm}
Let $\ell$ be odd, $m\mid\ell-1$, $R=4m$, $W=C_R\wr\mathfrak S_w$ and $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$. On every $P$-orbit, the cyclic color norm preserves its marked label with the actual orbit exponent and carries the quartic twist and central return as displayed below. The resulting relative comparison retains the full torus and odd-primary normalizer.
\end{lemma}
\begin{proof}
For the faithful cyclic-center interface, put $R=4m$ and $W=C_R\wr\mathfrak S_w$, where $m\mid\ell-1$. If $P\in\operatorname{Syl}_\ell(\mathfrak S_w)$, then $N_W(P)=(C_R^w)^P\rtimes N_{\mathfrak S_w}(P)$. Let $O$ be a $P$-orbit of length $L=\ell^k$, and let $\chi_j(h)=\zeta_R^j$ be its constant cyclic label. On the orbit product $h_O=\prod_{i\in O}h_i$, restriction gives $\chi_j^{\otimes O}(h_O)=\zeta_R^{Lj}$. Thus the local label keeps its marking $j$ but has actual exponent $Lj\pmod R$. If $h^m=z$ and $z^4=1$, the same orbit product satisfies
\refstepcounter{equation}\label{eq:D-quartic-orbit-return}\(h_O^m=z^L.\)
When $\ell\equiv3\pmod4$ and $k$ is odd, the exponent $L$ inverts a faithful $i$-return. Both sides retain this actual lift and value.

Let $\epsilon$ be the quartic base twist $j\mapsto j+m$. Its restriction on $O$ has exponent $Lm$, so the local twist is $\epsilon^L$. The norm commutes with tensor products, cyclotomic powers and the actual quartic parent arrows. For the integral base-color idempotents, the relative averaging factor satisfies $(4m)^{w-o(P)}\equiv1\pmod\ell$, giving their corresponding Brauer images. The symmetric and sign-family systems, common twisted corners and coefficient modules provide the relative block comparison. The action of $\mathcal H_\ell$ on $\mu_{4m}$ is retained.

Moreover, $\ell\nmid\varphi(4m)$, so the cyclic color-unit group has no upper $\ell$-part. The other upper $\ell$-actions use coordinate permutations, and nested orbit norms multiply their exponents, including those of the quartic twist. This relative interface is connected with actual spin lifts by the Clifford construction below.
\end{proof}

\begin{proposition}
For odd $q$ and odd nondefining $\ell$, the natural-frame source is obtained from the orthogonal parent by the actual determinant and spinor-norm kernels. Its cyclic colour norms preserve the full torus, quartic twist and odd-primary normalizer, within the natural-frame rank scope specified below.
\end{proposition}
\begin{proof}
For odd $q$ and an odd nondefining prime $\ell$, use the covering chain of \cite[Section 6.1]{GMdraft}, namely
\[
 B=O(V),\; K=\mathrm{SO}(V)=\ker\det,\;
 J=\Omega(V)=\ker(\operatorname{sn}|_K),\;
 X=\operatorname{Spin}(V)\xrightarrow{\pi} J,
 \;\ker\pi=\langle z_0\rangle.
\]
The finite spin map has image $\Omega(V)$, so both the determinant and spinor-norm conditions are imposed before taking the cover. The usual finite center has order $\gcd(4,q^n-\varepsilon)$. For even $n$ it is $C_2\times C_2$ in positive type and $C_2$ in negative type. For odd $n$ it is the corresponding cyclic group of order four or two. These orders are prime to $\ell$, but their faithful character sectors remain in the source system.

The nondefining-characteristic source constructions use a fixed natural-module frame. Their field, diagonal and fork ambient applies in rank at least five. In rank four it gives the stabilizer of this frame and the indicated central kernel, as needed inside higher-rank Levis. Triality exchanges the natural and half-spin frames and their central kernels. The complete rank-four and ${}^3D_4$ source systems are treated separately below.

Let $Q=(C_{\ell^{a_0}})^w$ be the active toral base on $w$ equal packets of dimension $2e$, with residual space $V_0$. The $Q$-weight spaces recover these packets, giving
\(N_B(Q)=O(V_0)\times(H_T\wr\mathfrak S_w).\)
Here $T=C_{q^e-\tau}$ and $m=2e$. The natural-module rotation $h$ is chosen with determinant $-1$, while a swap of two $2e$-dimensional packets has determinant one. Consequently
\refstepcounter{equation}\label{eq:D-source-determinant}\(\det(k,h_1^{r_1},\ldots,h_w^{r_w},\sigma)
                      =\det(k)(-1)^{\sum_i r_i}.\)
The special orthogonal source is the kernel of \eqref{eq:D-source-determinant}. A determinant-minus-one map on $V_0$ can compensate an odd active word. If the marked core parent has no such map in its inertia, the resulting relative system is an even-word kernel. The ordered parent and row family are retained before taking that inertia.

The spinor norm on the orthogonal parent gives a second quadratic character. The actual $\Omega$-source is
\(N_B(Q)\cap\ker\det\cap\ker\operatorname{sn}.\)
Both quadratic characters are trivial on the $\ell$-group $Q$. They therefore constrain the $\ell'$-torus colors, rotations and residual parents, with separate Fong corners and twist operators.

For an $\ell$-defect group $D_J$ in $J$, the inverse image $\pi^{-1}(D_J)$ has a unique Sylow $\ell$-subgroup $D_X$. Indeed, Schur--Zassenhaus gives an $\ell$-complement to the central $2$-kernel, and conjugacy by that central kernel makes the complement unique. Hence
\refstepcounter{equation}\label{eq:D-spin-actual-normalizer-lift}\(\pi^{-1}(N_J(D_J))=N_X(D_X).\)
The same unique lift is used for $Q$. A character faithful on $z_0$ remains in its faithful sector under this normalizer transport. Pin lifts on different supports can anticommute even when their orthogonal images commute, so their actual Clifford returns are retained.

For an outer general-linear block of rank $a$ facing a residual orthogonal group of rank $r$, the crossed roots in $D_{a+r}$ consist of $2ar$ outer--inner roots and $a(a-1)/2$ outer sum roots. Thus their number is $N_D(a,r)=2ar+a(a-1)/2$. If a residual graph map compensates determinant, choose its representative preserving residual positive roots. It adds no crossed residual roots. For core ranks $r_1,r_2$ with the same outer color, the normalization ratio is
\[
 N_D(a,r_1)-N_D(a,r_2)=2a(r_1-r_2),\;
 \frac{q^{N_D(a,r_1)/2}}{q^{N_D(a,r_2)/2}}
                                      =q^{a(r_1-r_2)}\in\mathbb Q^\times.
\]
Adjacent outer blocks of ranks $a,b$ have interchange count $ab$ on both sides. Hence the two-end Galois normalization ratio is rational for arbitrary core ranks. The type-$D$ count has no long roots $2e_i$. The relative ratio above is the quantity transported between the two constructions.

Lemma~\ref{lem:D-quartic-colour-orbit-norm} gives the faithful cyclic-center color norms, their actual quartic returns and twists, and the odd-primary normalizer interface.
\end{proof}

\begin{proposition}
In the sector where $z_0$ acts trivially, the parent correspondence descends through the common determinant and spinor self-twist commutant. The matched constituent projectors, source norms and actual central values agree on the global and local sides.
\end{proposition}
\begin{proof}
First let $z_0$ act trivially. In the orthogonal parent retain the complete torus $T$, with the normal $\ell'$-subgroup $A=(T_{\ell'})^w$. For an arbitrary $\ell'$-color profile $\gamma$, a single-coordinate rotation orbit has length $c\mid m$, and its inertia rotation $C_{m/c}$ acts faithfully on the primary torus. The color corner uses the faithful monomial system constructed above, tensored with the same defect-zero residual core. The full torus label can have an arbitrary $2$-part. On a $P$-orbit of length $L$, the actual local label is $\gamma^L$. The field and coefficient returns use the same norm.

For each repeated-color multiplicity choose a symmetric Sylow group $P_\gamma$, and put $D=Q\rtimes\prod_\gamma P_\gamma$. Carries between distinct profiles are allowed. The strict abelian-subgroup bound from the symplectic section shows that $Q$ is the unique largest abelian subgroup of $D$, hence characteristic. Its unique odd spin lift gives $N_X(D)\leq N_X(Q)$. The normal $\ell'$-color corners and their Brauer images are compatible with Clifford induction. The induced degree and ambient order acquire the same $\ell$-part, so the height is preserved. The unequal-index form of \cite[Lemma 3.1]{ChenHTriples} joins the inertia pairs to the actual source and normalizer.

On $N_B(Q)$ retain $\Delta=\det$ and $\nu=\operatorname{sn}$ as distinct quadratic lines. Their translations on coordinate colors are preserved by the monomial norm map. For a packet swap $\sigma$, one has $\Delta(\sigma)=1$ and $\nu(\sigma)=\eta_q(-1)^e\tau$. The latter value comes from the antidiagonal negative space with doubled form, as in \cite[Theorem 6.259]{GMdraft}. Since primary orbit lengths are odd, their quadratic coordinate norms are unchanged. The permutation-sign directions use the symmetric and alternating sign matrices constructed above.

For a matched orthogonal parent pair $\Phi,\Phi'$, let $L_0\leq\langle\Delta,\nu\rangle$ be its actual self-twist group. For $\alpha\in L_0$, choose the common restoring element $n_\alpha$ on whole $P$-orbits and the same tensor, sign and core intertwiner $A_\alpha$. On the induced basis use
\refstepcounter{equation}\label{eq:D-common-quadratic-intertwiner}\(J_\alpha(g\otimes v)=\alpha(g)\,g n_\alpha\otimes A_\alpha v.\)
The products of the $J_\alpha$ involve the actual $n_\alpha$-returns, coordinate factors, Specht signs and residual maps. Moved coordinate factors occur in inverse pairs, while fixed quadratic factors are $\pm1$ and remain unchanged under an odd-length norm. Thus the squares, commutators and mixed cochains agree on the two sides.

The two restriction commutants to $\ker\Delta\cap\ker\nu$ have the same central idempotents and matrix components, with their actual multiplicities. If the twists are dependent on the marked inertia, use the resulting smaller $L_0$. The common integral color and core corners, their Brauer images and the Frattini normalizer image give the corresponding block labels. A moving ordinary parent uses the full twist orbit, while a self-twist restoration uses \eqref{eq:D-common-quadratic-intertwiner}. The same crossed algebra carries every coefficient. The block comparison also uses these integral corners.

In the $z_0$-trivial sector, lift through the common trivial central corner using \eqref{eq:D-spin-actual-normalizer-lift}. Other central values remain in the same orbit norm and core scalar, including a nontrivial natural image of the volume element.
\end{proof}

\begin{lemma}\label{lem:D-faithful-torus-orbit-returns}
In the natural-frame rank scope and faithful sector $z_0=-1$, retain the full torus with arbitrary two-part and its actual graded active and residual covers. The commuting residual model, full-color inertia and odd-orbit lifts have the stated Clifford returns \eqref{eq:D-Clifford-orbit-return}. Their full color and extension values are transported by the actual orbit norms and common mixed restorers.
\end{lemma}
\begin{proof}
Now let $z_0$ act as $-1$. Retain the entire torus and its arbitrary $2$-part. The minimal-$2$-part hypotheses in \cite[Theorems 6.255 and 6.273]{GMdraft} are not imposed here. Take the actual graded active and residual covers $A_0,R_0$, intersecting in $\langle z_0\rangle$. Their homogeneous elements satisfy
\(ra=z_0^{b_R(r)b_A(a)}ar.\)
Let $\omega_A$ be the active volume lift. Then $\omega_A^2=z_0^{ew}$, and conjugation by $\omega_A$ multiplies an active homogeneous element $a$ by $z_0^{b_A(a)}$. Replace the residual parent by
\(R_0^\flat=\{\omega_A^{b_R(r)}r\mid r\in R_0\}.\)
The resulting $R_0^\flat$ commutes with $A_0$ and retains the residual multiplication factor $(\omega_A^2)^{b_R(r)b_R(r')}$. Both models use the same physical $\omega_A$ and the same exponent $ew$ in its square. Inside this commuting parent, the actual rational spin subgroup is obtained from the parity and Frobenius-boundary quadratic kernels. Their image in the marked inertia can be smaller than $C_2^2$ and is retained with its actual size.

In the whole abelian torus $T^\dagger$, retain the active volumes $H_i$, orientation lifts $k_i$ and actual packet-permutation lifts $\widehat\pi$. Their relations include
\[
 H_i^2=z_0^e,\; k_iH_ik_i^{-1}=z_0H_i,\;
 k_iH_jk_i^{-1}=H_j\ (i\ne j),\;
 k_jk_i=z_0k_ik_j\ (i\ne j),\; k_i^{2e}=\beta_i\in\langle z_0\rangle.
\]
Use the same section for equal packets, retaining the resulting $\beta_i$ after any boundary adjustment by a torus element. For a full $\ell'$-torus character $\gamma$ with $\gamma(z_0)=-1$, each $\gamma(H_i)$ is $\pm i^e$. An odd $k_i$ changes this sign. First orient all coordinates using these actual lifts, and then take the inertia of the full resulting $\gamma$. This inertia contains even rotations and permutations of equal full colors. The odd rotations enter the induction cosets with their Clifford signs.

If a full color has $k^2$-orbit length $c\mid e$, extend it on its cyclic inertia with a value $\nu$ satisfying $\nu^{e/c}=\gamma(k^{2e})=\pm1$. Choose $\nu\in\mu_{2(e/c)}\subseteq\mu_{2e}$. This root is fixed by $\mathcal H_\ell$, although the full torus values of $\gamma$ need not be. The even rotations commute, and the permutation lifts have common factor $z_0^{e b(\pi)b(\pi')}$. Use the scalar extension $i^{e b(\pi)}$ and the same remaining rational sign choice. The corner is a matrix algebra over the faithful monomial groups
\(Q\rtimes\prod_\gamma(C_{e/c_\gamma}\wr\mathfrak S_{w_\gamma})\)
together with the same defect-zero $R_0^\flat$ core. After applying the earlier monomial system, restore the values $\gamma,\nu$, the permutation scalars and all actual returns. A moving full color or core uses its entire orbit.

For a primary orbit $O$ of odd length $L=\ell^k$, use the same coordinate order to define
\(H_O=\prod_{i\in O}H_i,\; Z_O=\prod_{i\in O}k_i^2,
 \; K_O=\prod_{i\in O}k_i.\)
The Clifford relations give the actual returns
\begin{equation}\label{eq:D-Clifford-orbit-return}
 H_O^2=z_0^{eL},\; K_OH_OK_O^{-1}=z_0H_O,\;
 K_O^2=z_0^{L(L-1)/2}Z_O,\; Z_O^e=\prod_{i\in O}\beta_i.
\end{equation}
The elements $K_O$ for distinct odd orbits still anticommute. The local torus and inertia values are the actual norms $\gamma^L,\nu^L$, giving $i^{eL}$ on $H_O$ and $\nu^L$ on $Z_O$. If $K_O^2$ is used instead, the extra sign in \eqref{eq:D-Clifford-orbit-return} must also be retained. These formulas preserve the inverse $i$-return when $L\equiv3\pmod4$ and are compatible with nested norms.

When $e$ is odd and a coefficient map sends $i$ to $-i$, the global and local volume orientations both reverse. Restore them with the same product of odd orientation lifts. Its conjugation on a permutation lift contributes $z_0^{b(\pi)}$, compensating the change in $i^{e b(\pi)}$. A moved full color $\gamma$ is then restored by its actual marked element in the even-rotation and packet-permutation inertia. On local orbits use the same norm and whole-orbit arrangement. The induced-coset intertwiners evaluate each crossed scalar on the same actual return, with its local value given by the norm.
\end{proof}

\begin{proposition}
In the natural-frame rank range specified above, let $z_0$ act as $-1$. The graded Clifford source and orbit-norm construction give the mixed block relation at $N_X(D)$. The construction retains the full torus two-part, the actual parity and boundary kernels, the quartic central return and every inverse-factor coefficient.
\end{proposition}
\begin{proof}
Retain the actual active volume lift $\omega_A$, the full torus color $\gamma$, its cyclic-inertia extension value $\nu$ and the odd-orbit length $L=\ell^k$. Lemma~\ref{lem:D-faithful-torus-orbit-returns} gives their common graded model, actual Clifford returns and mixed transport for arbitrary torus two-part.

Let $L_0$ be the actual self-twist subgroup generated by parity and boundary on the marked parent. The parity operator is $\omega_A$. If the boundary moves the full torus orbit, retain that orbit. If it is a self-twist, choose a restorer of the complete color pattern. For an arbitrary $2$-part, this restorer can differ from the one used in the minimal-$2$-part model.

For each $\alpha\in L_0$, use \eqref{eq:D-common-quadratic-intertwiner} with a whole-orbit $n_\alpha$ in the actual local normalizer and the same coordinate, sign-tableau and residual maps. Products evaluate $n_\alpha n_\beta n_{\alpha\beta}^{-1}$ with the common cyclic factors and the Clifford signs in \eqref{eq:D-Clifford-orbit-return}. The parity and boundary values are quadratic and remain unchanged under odd norms. Hence the commutants agree with their actual matrix components, central idempotents and restriction multiplicities, including noncommuting components. An ordinary or mixed restorer differing by a self-twist uses the same $J_\alpha$ on both sides.

In a full-color inertia corner, the active defect is Sylow and the residual core uses the same defect-zero matrix system. Apply the monomial block relation in that corner. A pointwise-$Q$ test is first adjusted by the same normal primary derivation. The remaining scalar-return group $C_0$ can have order greater than four, since a full torus color can have arbitrary $\ell'$-order. Retain the entire cyclic scalar image $C_0$ in the following trace comparison.

Suppose a return map $w\mapsto c(w)w$ has nontrivial scalar $\zeta(c(w))$. Conjugation by $r(w)$ multiplies its operator trace by this scalar, so that trace is zero. On a local orbit the return is $c(w)^L$, because $L$ is an $\ell$-power and $|C_0|$ is prime to $\ell$, its scalar remains nontrivial and the local trace also vanishes. If the return is trivial in the marked corner, both active operators have the same centralizer scalar. Their normalized traces then differ by a Sylow index congruent to one, and the same core trace factor multiplies both sides. The symmetric sign family and the same local affine multiplier handle permutation signs.

The normalized trace criterion gives the intermediate block relations and inverse-factor coefficients on the same mixed pair. The bounded $\mu_{4m}$ color-unit argument applies to the cover and inertia roots. An upper $\ell$-actor moving a full torus color uses its complete Clifford and Fong orbit. The color-unit group of that full label is not assumed to have $\ell'$-order.

Across full color profiles, allow carries and unequal global and local induction indices. The normal $\ell'$-torus idempotents and their Brauer maps use $\gamma^L$. Degrees and ambient orders acquire the same primary index, so the height shift is zero. Apply unequal-index Clifford induction and then the same parity and boundary crossed algebra to reach the actual spin kernels. The common integral color and core corners, their Brauer square and the Frattini inertia image provide the block transport.

The characteristic-base estimate and unique odd lift give $N_X(D)$ as the endpoint for a general defect. If the total volume is rational and central, its scalar is the same signed product of the physical active volume and residual core volume. Equations \eqref{eq:D-quartic-orbit-return} and \eqref{eq:D-Clifford-orbit-return} retain its quarter-returns. Thus the sector $z_0=-1$ and any remaining usual $C_4$ or $C_2^2$ central character are preserved. A quotient uses the actual common kernel, within the fixed-frame rank scope stated above.
\end{proof}

\begin{proposition}
For $q=2^f$ and odd $\ell$, the Dickson-kernel source gives the ordinary and mixed comparison at $N_X(D)$ for each marked torus colour and defect-zero core. The construction retains all packet field and graph returns in the natural frame.
\end{proposition}
\begin{proof}
Let $q=2^f$ and let $\ell$ be odd. The usual finite spin center is trivial, and the determinant on the natural orthogonal parent is identically one. The connected even orthogonal group is selected by the Dickson line $\Delta_D(g)=(-1)^{\operatorname{rank}(1-g)}$. An active rotation has Dickson value $-1$, while a swap of two $2e$-packets has value one. The toral parent is $O(V_0)\times((T\rtimes C_m)\wr\mathfrak S_w)$, and the actual source is the kernel of the product of the residual Dickson line and active parity.

Here $|T|=q^e-\tau$ is odd. For every normal $T_{\ell'}$-color, use its faithful cyclic inertia and the same defect-zero core. On an orbit of length $L$, the local color is $\gamma^L$, and the inertia roots lie in $\mu_m$. The normal color corners, zero height shift and unequal-index induction retain all profiles, including carries and primary colors. For the Dickson twist, use the same sign-family operator. Retain the full parent orbit when it moves, or the actual eigenspaces and mixed return when it is fixed. Its quadratic value is unchanged by the odd-length norm. Common color and core Brauer corners give the constituent block labels and coefficient fibers.

The same size bound makes the primary base $Q$ characteristic in $D$. Hence the local endpoint is the actual $N_X(D)$. The finite-point spin kernel is trivial, and the source construction applies in the natural-frame stabilizer. For the global-to-source arrow, use Section~\ref{sec:D-unipotent} for the unipotent series and the whole-block transport of Section~\ref{sec:D-proper-Levi} for a proper-Levi parameter. The additional rank-four triality actions are constructed in Section~\ref{sec:D-two-triality}.
\end{proof}

\section{The case of unipotent blocks}\label{sec:D-unipotent}

\begin{proposition}
The regular embedding constructed below has a normal kernel of order prime to $\ell$ over the actual inner-diagonal action image. Its trivial integral corner transports the global and local unipotent block models, Brauer pairs, central returns and ordinary coefficient spaces.
\end{proposition}
\begin{proof}
For the center-trivial unipotent construction at an odd prime, take an $F$- and fork-equivariant embedding $Z(\mathbf X)\xrightarrow{j}\mathbf T$ into a torus. Put
\(\mathbf G^\sharp=(\mathbf X\times\mathbf T)/
             \{(z,j(z)^{-1})\mid z\in Z(\mathbf X)\}.\)
The derived group of $\mathbf G^\sharp$ is simply connected and its center is connected. By Lang's theorem, its finite-point map to $D_{\mathrm{ad}}=\mathbf X_{\mathrm{ad}}^F$ has kernel $\mathbf T^F$. The rational forms below make this kernel an $\ell'$-group while retaining the prescribed action on $Z(\mathbf X)$. This corner is used for the center-trivial unipotent system, a faithful semisimple sector remains separate. In even characteristic the finite simply connected and adjoint points already have the required correspondence.

For even rank in split type, the center is $\mu_2^2$. Embed its generators coordinatewise in $\mathbb G_m^2$ and use central Frobenius $\epsilon q I_2$, with $\epsilon=1$ if $\ell\nmid q-1$ and $\epsilon=-1$ otherwise. Inversion is trivial on $\mu_2$, so this gives the prescribed split action. The fork exchanges the two coordinates, and $|\mathbf T^F|=(q-\epsilon)^2$ is prime to $\ell$.

For even rank in twisted type, the defining graph exchanges the two generators of $\mu_2^2$. The usual $q$-times-swap torus has finite order $q^2-1$ and suffices when $\ell\nmid q^2-1$. When $\ell\mid q^2-1$, use instead
\[
 \mathbf T_4=\{(t_0,t_1,t_2,t_3)\in\mathbb G_m^4\mid 
                      t_0t_1t_2t_3=1\},\;
 \tau(t_0,t_1,t_2,t_3)=(t_1,t_2,t_3,t_0).
\]
Embed the two generators as $(-1,1,-1,1)$ and $(1,-1,1,-1)$. The map $\tau$ exchanges them. Use $F=\epsilon q\tau$. If $\ell\mid q-1$, take $\epsilon=1$ and obtain $|\mathbf T_4^F|=(q+1)(q^2+1)\equiv4\pmod\ell$. If $\ell\mid q+1$, take $\epsilon=-1$ and obtain $|\mathbf T_4^F|=(q-1)(q^2+1)\equiv-4\pmod\ell$. Thus $\mathbf T_4^F$ has $\ell'$-order in either case. The fork extension by $\tau$ has square $\tau^2$. This square is trivial on the original center and derived group but remains an actual central-torus actor.

In odd rank, $Z(\mathbf X)=\mu_4$. The defining action is the $q$-power in split type and the $-q$-power in twisted type. In split type, use the usual one-dimensional torus when $\ell\nmid q-1$. Otherwise embed $\mu_4$ diagonally in $\mathbf T_4$ and use $F=q\tau$. This retains the $q$-power action and gives $|\mathbf T_4^F|=(q+1)(q^2+1)$. In twisted type, use the usual negative torus when $\ell\nmid q+1$. Otherwise use the diagonal embedding with $F=-q\tau$, giving $|\mathbf T_4^F|=(q-1)(q^2+1)$. The fork extends by inversion, which commutes with $\tau$ and acts by inversion on $\mu_4$.

Let $F_0$ be the $p$-power map on the central coordinates. In these rational forms, $F_0^f$ can be a graph lift times a central-torus map, so the raw lifts retain their actual field period, graph square and commutator. The extra maps generated by the order-four rotation and inversion act trivially on the derived group when they lie in the kernel of the adjoint action. In the ambient $Y$ generated by the finite regular group and these actors, the kernel $K^\sharp$ of the map to the actual adjoint action image has $\ell'$-order. The torus kernel has $\ell'$-order and the remaining kernel is a $2$-group.

Use the common trivial corner of $K^\sharp$, namely
\refstepcounter{equation}\label{eq:D-unipotent-regular-corner}\(e_{K^\sharp}=|K^\sharp|^{-1}\sum_{k\in K^\sharp}k,
 \; \mathcal OY e_{K^\sharp}\cong\mathcal O(Y/K^\sharp).\)
The same kernel occurs in the local ambient and centralizes the original $Q$ and $D$. Its Brauer image is therefore the same averaging idempotent. The corner transports blocks, Brauer pairs, induction and ordinary coefficient fibers. Pull back the canonical unipotent adjoint parents with the extra kernel actors acting trivially. The actual two- and four-fold returns are retained before descent, as are the relative core and Weyl labels of the spin construction. The $\ell'$-kernel adds no central $\ell$-defect.
\end{proof}

\begin{proposition}
For a unipotent block of a usual type-$D$ cover in the natural frame, the marked zero-colour global and source extensions have the same field and fork comparison and the same ordinary block anchors. In rank four this statement concerns the specified natural fork subgroup, full triality is treated separately.
\end{proposition}
\begin{proof}
Let $X=\operatorname{Spin}_{2n}^{\varepsilon}(q)$, initially with $n\geq5$, and let $b=b_X(L,\lambda)$ be a unipotent $\ell$-block. Absorb the $\Phi_d$-center as above so that the residual core in $\lambda$ has defect zero. Retain $Q=Z(L)_\ell$, $M=N_X(Q)$ and the actual defect group $D$. The relative group is a full cyclic wreath group or an even-word subgroup, according to whether the residual core supplies orientation compensation. For a degenerate core, retain the whole row and parent family. The index-two condition contributes no $\ell$-valuation, but its individual constituents remain part of the pair.

The source constructions above give the comparison $M\longrightarrow N_X(D)$. In odd characteristic use the $z_0$-trivial, full-center-trivial corner. In even characteristic use the Dickson kernel. These constructions retain the weight, primary colors, carries and nonabelian defects. For the global-to-source step, choose the canonical unipotent adjoint parent and the source parent from the same unipotent Brauer pair, with a fixed relative label $\eta$. Retain the diagonal parent family and its actual row or fork action.

On the regular model \eqref{eq:D-unipotent-regular-corner}, use the fixed-label and quotient-line-equivariant construction in the proof of \cite[Theorem 8.10]{RuhstorferSchaefferFryUnipotent}, with the field coefficients given by \cite{RuhstorferEtAlTowardsPublished}. The construction is used as an extension torsor for the specified label $\eta$.

For the odd field part, the global rational unipotent character has a unique real odd-cyclic extension in the unique real cover block. The source uses the same real core extension and original relative $\eta$ model. Its cyclic roots belong to $\mu_{2e}$ and are fixed by $\mathcal H_\ell$, although $\eta$ itself need not be real. The actual norm model transports the same block label and mixed comparison to the source.

For the field $2$-part with even $d$, the needed field lines have order dividing $\ell-1$. A block-matching choice in the fixed-$\eta$ fiber therefore leaves the Galois comparison unchanged. For odd $d$, use the centralizing twist and fixed-label induction of \cite[Corollary 8.8 and Proposition 8.9]{RuhstorferSchaefferFryUnipotent}, retaining its fixed-root bound on correction lines. At $d=1$, use the general ordinary-cuspidal extension torsor of \cite[Section 2]{RuhstorferSchaefferFryLieTwo}. The coprime field layers are joined with the same quotient lines by \cite[Lemma 7.6]{RuhstorferSchaefferFryUnipotent}. The operators retain the actual field periods on the original core and packets.

The fork has order two. Retain both row labels when it exchanges them, and the same involution with its individual signs when it fixes a label. The root-link difference $N_D(a,r_1)-N_D(a,r_2)=2a(r_1-r_2)$ gives a rational two-end normalization ratio. The common multiplicity space carries the actual field, fork and combined Galois returns. The fixed-label torsor is block- and line-equivariant, so a comparison $\widehat\chi^\sigma=\widehat\chi\nu_\sigma$ uses the same $\nu_\sigma$ on $\widehat\psi$.

On the canonical adjoint layer, the remaining field--fork subgroup is abelian in the stated natural-frame range. A label moved by the fork uses its two-element Clifford orbit, a fixed label retains its actual signed extensions. Restore the diagonal family from the same canonical parent and Brauer pair, tensoring the corresponding lines on both sides. The involutory diagonal lines have rational values, while the regular model and source commutants retain the actual cyclic-center returns and any fork permutation of the family. The resulting construction uses the actual combined outer action.

For an ordinary subgroup $V$, use its normal field--diagonal layer followed by the fork step of index at most two. A moving parent is induced with the same coset maps, and a fixed parent uses the same rational sign. The common double-kernel commutants carry the same factor, comparison cochain and restriction multiplicity, so each inverse-factor coefficient travels through the same crossed algebra. If the field has an $\ell$-part, first use the block identity on every Clifford constituent of the normal $\ell'$ layer. Then ascend using the same invariant orbit and the unique covering block across the normal $\ell$-quotient.

In rank four, apply this construction to the natural-frame fork subgroup. The statement of \cite[Theorem 8.10]{RuhstorferSchaefferFryUnipotent} excludes $D_4$. The fixed-frame adaptation uses its classical Brauer and Dade arguments, its order-two graph arguments, the same root and Hecke model, and the field coefficients just cited. It constructs the residual $D_4$ system for the natural fork subgroup inside higher-rank natural Levis. The other triality maps require the separate rank-four construction below.
\end{proof}

\begin{proposition}
The zero-colour construction extends to all height-zero primary parameters of the same unipotent block through their actual spinor-norm Levi groups. Composition with the source pair gives the ordinary and mixed block relation at $N_X(D)$, retaining the marked core, coefficient family and natural-frame graph action.
\end{proposition}
\begin{proof}
Let $t$ be an odd-order primary parameter in the dual projective orthogonal group. Its unique odd lift to the natural special orthogonal group has no negative eigenspace, and its full centralizer is connected. In the natural model, the corresponding Levi has the form
\(H_t=\mathrm{SO}(V_1)\times
                  \prod_\Omega \mathcal A_{r_\Omega}(q^{e_\Omega}).\)
In odd characteristic, the actual spin Levi maps onto
\refstepcounter{equation}\label{eq:D-primary-Levi-spinor-kernel}\(H_t^0=\ker\left(\operatorname{sn}_{V_1}\,
               \prod_\Omega\eta_{q^{e_\Omega}}\circ\det\right)\)
and is a central two-cover of $H_t^0$. The spinor-norm kernel is retained in the product model.

For the unipotent system, the spin-kernel scalar is trivial. Start with the product systems on $H_t$ and take their full spinor-twist parent orbit. The unipotent label and a nontrivial $\ell'$ central twist belong to distinct series, so restriction to the spinor kernel gives the corresponding irreducible Clifford fiber. Its integral block corner and Brauer image agree, and the fiber lifts through the common trivial two-kernel. The linear and unitary factors use their earlier systems. The residual orthogonal factor uses its fixed-label $t=1$ system above.

In even characteristic, the finite spin kernel is trivial and the general-linear packet has Dickson value one. The actual finite Levi is obtained directly from the residual connected orthogonal and general-linear or unitary models. Residual ranks three and two use $A_3$ and $A_1\times A_1$, respectively, ranks at most one use the toral or identity systems.

The core and quotient formula gives $h(\chi(t,\eta))=v_\ell(\bigl(\lvert W\rvert/\lvert W_t\rvert\bigr))+v_\ell(\eta(1))$. At height zero, the corresponding block on the actual $K_t$ has the same $D,Q,L$ and unipotent core $\lambda$. If $t\ne1$, its residual orthogonal rank is smaller, and use the $t=1$ system already constructed on that smaller-rank residual factor. The parameter central in $K_t^*$ determines an $\ell$-primary line $\tau_t$. It kills the central two-kernel and has a unique $\ell$-primary extension across the index-two product model and each marked ordinary $\ell'$ inertia. This extension retains its actual norm return and satisfies $d_1(\widehat\tau_t)=1$.

For the $K_t$ pair $\xi_t\leftrightarrow\beta_t$, put
\(\chi=\pm R_{K_t}^{X}(\tau_t\xi_t),\;
 \psi=\operatorname{Ind}_{M_t}^{M}
                    ((\tau_t|_{M_t})\beta_t).\)
When a field or coefficient map moves $t$, uniqueness transports the primary extension using the same marked restorer. Every coefficient fiber uses this same line, without requiring its primary roots to be separately Galois-fixed. The height formula gives the height-zero fibers of the two marked blocks.

Construct the ordinary Jordan and Hom matrices on the original product variety using an auxiliary characteristic-zero cohomology prime. The primary-series projector is used for these ordinary matrices, while integral block statements remain on the entire unipotent block. The field, fork, tensor-place and actual spin-norm returns all belong to the same model.

On the maximal ordinary $\ell'$ Dade layer, the whole-block anchor of \cite[Lemma 7.17]{RuhstorferSchaefferFryUnipotent} uses the same $\widehat\lambda$ and primary extension, namely
\(R_{\widehat K_t}^{\widehat X}
   (\widehat\tau_t R_{\widehat L}^{\widehat K_t}(\widehat\lambda))
 =R_{\widehat L}^{\widehat X}
            (\widehat\lambda\widehat\tau_t|_{\widehat L}).\)
Since $d_1(\widehat\tau_t)=1$, the source stays in the same integral block. The whole-block formula marks the raw extension produced by this induction fiber. A possible defining-prime-power Dade field layer uses the actual odd Weyl root and stable-parabolic construction, with the same coprime-order argument for the type-$D$ twists. Outside the Dade layer, use the cyclic class-sum criterion and the common annihilator for the field relation.

Use the parent family above for every ordinary intermediate group and coefficient. The kernel-trivial regular corner commutes with Brauer and descends to the actual adjoint and spin action images. Compose with $M\longrightarrow N_X(D)$, a middle extension discrepancy is a line $\nu$ applied simultaneously to the source and local models. Both mixed functions then change by $\nu^\sigma/\nu$. For rank at least five this completes the construction in the full natural frame. The residual rank-four factors use the fixed-fork construction above. Their additional triality actors are treated in Section~\ref{sec:D-two-triality}.
\end{proof}

\begin{proposition}
Let $q$ be even and $n\geq5$. A nonidentity semisimple parameter has a connected full centralizer on its reciprocal primary spaces. The resulting proper-Levi source system transports through the common Morita and Brauer-local arrows to the actual defect normalizer, including its order-two fork and mixed coefficient action.
\end{proposition}
\begin{proof}
Let $q$ be even and $n\geq5$. The finite-point central two-isogenies have trivial kernels. A nonidentity semisimple parameter $s$ has odd order, and its natural reciprocal decomposition gives the connected full centralizer
\(C_{X^*}(s)=\mathrm{SO}(V_1)\times
                     \prod_i\mathcal A_{r_i}(q^{d_i}).\)
Since $s\ne1$, at least one packet is nontrivial, and this centralizer is a proper rational Levi $J^*$. Its actual primal finite group is the product of the residual spin group and the general-linear or unitary packet groups. This product description uses the even-characteristic finite points.

The source block is an $\ell'$-linear twist $\tau_s$ of the product's unipotent-family block. Its residual orthogonal factor uses the unipotent system of Section~\ref{sec:D-unipotent}, with small ranks treated as stated there, a residual rank-four ambient induces only its natural fork. The packets use the earlier linear and unitary systems. Tensor by the same $\tau_s$ at $J$ and $N_J(D)$. This line is trivial on the odd defect, so its integral algebra twist commutes with Brauer. If the extension to upper inertia is projective, use the same actual section and factor $\tau_s(k_{a,b})$ on both sides. The tensor, signed-field and permutation maps give the $J\longrightarrow N_J(D)$ comparison for the entire block, including its primary series.

The full-centralizer condition gives $N_X(\mathbf J,e_s^J)=J$. The integral Jordan complex and its top give the global Morita arrow. For the local arrow, apply \cite[Theorem 5.11]{RuhstorferJordan} to the characteristic subgroup $D$ of itself. The resulting square is
\[
\begin{array}{ccc}
 \operatorname{Irr}_0(X,b)&\longleftrightarrow&\operatorname{Irr}_0(J,c)\\
 \downarrow&&\downarrow\\
 \operatorname{Irr}_0(N_X(D),b_D)&\longleftrightarrow&
                         \operatorname{Irr}_0(N_J(D),c_D).
\end{array}
\]
The arrows retain the common defect, height and specified Brauer correspondence. Their local endpoints are the defect normalizers shown in the square. The finite subgroup $D$ in the local theorem is an odd-order solvable group and satisfies its prime-to-defining-characteristic condition.

Use the actual field action on the Morita top from \cite[Proposition 5.7]{RuhstorferJordan} and its extension with the natural fork in \cite[Theorem 5.8]{RuhstorferJordan}. The graph order is at most two and is invertible at the odd prime $\ell$. The corresponding extended local Morita module is given by \cite[Theorem 5.11]{RuhstorferJordan}. These are the extended modules and block square used here. The further strict Rickard-complex extension discussed in \cite[Remark 5.12]{RuhstorferJordan} is not assumed.

At each ordinary intermediate group, restrict the same extended modules and their Clifford fibers. A common finite central $\ell'$-cover and scalar corner carry the common factor, and Morita tensoring commutes with the same inverse-factor coefficient module. The cited construction retains the actual field-$\ell$ action. Its block transport can also be expressed through the normal field-$\ell$ quotient, using the same inertia orbit and unique cover.

The field model retains its actual word $a^r=v$. Take the unprojected integral Euler data before applying ordinary projectors. A coefficient map moves the semisimple and primary labels, with the same marked source restorer on both sides. The Hom and common multiplicity-space construction then gives the global and local ordinary factor and field comparison.

For the order-two fork, the intertwiner square is a unit in the marked block center, whose residue center is local. Choose the same residue sign on both Morita arrows. Since $\ell$ is odd, use the unique square root in one plus the radical to normalize the intertwiner. Field and Brauer transport carry the same normalization, leaving a rational graph sign. The top retains its specified order-two return and the actual graph--field commutator in the extended Morita action.

For a character fixed only by a combined ordinary--Galois actor, first restore its marked $J$-series and use the same Hom fiber. The full-centralizer containment gives the same stabilizer. The whole integral idempotent $e_s$ supplies the primary series, while an individual primary parameter is not used as an integral block projector. The mixed pair is the one used in the coefficient square above. This proves the odd-prime block relation in even-characteristic $D_n,{}^2D_n$ with $n\geq5$. The whole series projector gives every primary fibre, and the same Hom model transports its mixed functions and ordinary coefficients. The full rank-four triality action is treated in Section~\ref{sec:D-two-triality}, ${}^3D_4$ is treated with the other triality-twisted groups.
\end{proof}

\section{The rational $I$-block case}\label{sec:D-rational-I}

\begin{proposition}
For odd $q$ and odd nondefining $\ell$, the full projective centralizer is reduced through the actual finite Clifford-norm Levi and its central fibre. This reduction retains the complete $I$, $U$ and $Q$ source labels, their component commutants and ordinary block anchors.
\end{proposition}
\begin{proof}
Return to odd $q$ and odd nondefining $\ell$, and let $s$ be a semisimple $\ell'$-parameter in the dual projective special orthogonal group. Select the full centralizer $C_{X^*}(s)$ before choosing a Levi. A component can send a natural lift $t$ to $-t$, so the connected eigenspace centralizer alone does not record the full action. When the full centralizer lies in a proper Levi $J^*$, use that Levi for both integral Jordan arrows. Its block normalizer is $J$ itself. The connected-center-zero cases are the quasi-isolated families of \cite[Lemma 7.16]{Feitdraft}, described below.

For the Clifford enlargement, retain the $F$-stable finite Levi $\widetilde J$ and its Clifford norm $\nu$. Over the algebraic closure, its packet factors have general-linear and residual GSpin coordinates. Frobenius can permute packets, take contragredients and couple them to the residual central coordinate. Thus the finite points retain their signed-field fiber-product structure. The actual spin Levi is
\refstepcounter{equation}\label{eq:D-general-actual-norm-kernel}\(J=\ker(\widetilde J\xrightarrow{\nu}\mathbb F_q^\times).\)
The packet norm and determinant maps are those of their embeddings, including the actual unitary signed norm. In the natural odd-characteristic model, one may equivalently impose the spinor kernel and then take its central two-cover. A character faithful on $z_0$ remains in its faithful sector under this description.

Let $A_\ell=(\mathbb F_q^\times)_\ell$. A central Clifford scalar $c$ has norm $c^2$, and squaring is invertible on $A_\ell$. The unique primary square root gives a canonical central section $A_\ell\xrightarrow{\sigma} Z(\widetilde J)$ satisfying $\nu(\sigma(a))=a$. Consequently
\refstepcounter{equation}\label{eq:D-general-norm-central-product}\(\widetilde J=\widetilde J^{(0)}\times\sigma(A_\ell),
 \; \widetilde J^{(0)}=\nu^{-1}((\mathbb F_q^\times)_{\ell'}).\)
When the residual rank is zero, retain the same scalar in the Clifford-torus model. The section uses a square root in the primary scalar group, so it imposes no divisibility condition on a general-linear packet rank.

On the explicit central direct factor in \eqref{eq:D-general-norm-central-product}, tensor the same character and its unique block on both sides. Returning to its trivial character is direct-product restriction. The remaining quotient $\widetilde J^{(0)}/J$ is cyclic of $\ell'$-order. Its full norm-character parent family, actual sections, ordinary coefficients and central returns supply the Clifford descent to \eqref{eq:D-general-actual-norm-kernel}, retaining the higher $2$-power roots.

The general-linear and unitary packets use their earlier complete systems. The residual spin parameter uses its corresponding smaller-rank parent family. The unipotent instance has already been constructed, and the quasi-isolated instances are assembled next. For a commuting primary $u$, coprime-component recovery gives $C_{X^*}(su)\leq C_{X^*}(s)\leq J^*$. Thus the two integral $e_s$ arrows and the ordinary all-$u$ models use the same full-centralizer containment, while no $e_u$ is declared integral.

In the geometric projective orthogonal notation of \cite[Lemma 7.16]{Feitdraft}, choose a natural lift $t$ and $i^2=-1$. The quasi-isolated parameters have the following families, namely
\[
\begin{array}{c|c|c|c}
 \text{family}&\text{spectrum of }t&\text{rank condition}&\text{component group}\\ \hline
 I(a,b)&1^{2a},(-1)^{2b}&1\leq a<b,\ a+b=n&C_2\\
 I(a,a)&1^{2a},(-1)^{2a}&2a=n&C_2\times C_2\\
 Q(a,c)&1^{2a},(-1)^{2a},i^c,(-i)^c&a,c\geq1,\ 2a+c=n&
                C_4\ (c\text{ odd}),\ C_2^2\ (c\text{ even})\\
 U(n)&i^n,(-i)^n&n\text{ even}&C_2.
\end{array}
\]
The projective parameters of types $I$ and $U$ have order two, while a type-$Q$ parameter has order four. In the specified split rational type, the $U$ family has two geometric classes interchanged by the graph. Each has a general-linear or unitary rational centralizer form. Rational Frobenius can also exchange the two sign spaces of an equal-rank $I$ parameter. Both the separately rational and exchanged-space models are retained.

For each family, retain the complete ordered symbols, cores, central returns, component commutants and ordinary block anchor. Equal or degenerate labels use the central idempotents of the same commutant. The quartic norm interface applies to the $Q$ components together with their global and source matrix construction.
\end{proof}

\begin{lemma}\label{lem:D-rational-I-common-field-line}
For separately rational sign spaces in the $I$ family, use the rational field-stable global and genuine core parents with their ordered core and quotient data. The field-extension normalizations give the common line \eqref{eq:D-I-common-field-line}, and the active field matrix has the same mixed field comparison and actual return on the two sides. The construction allows arbitrary core ranks.
\end{lemma}
\begin{proof}
Use the rational, field-stable isometry parents and the field-extension normalization of \cite[Lemma 6.86]{GMdraft}. Rationality of a base parent does not require all its extensions to be fixed. For odd $d$, hook packing preserves the ordinary signed defects. Start with the same minimal ordinary symbol $\theta_*$ and a chosen extension $U_*$, with $U_*^\sigma=U_*k_\sigma$. At each multiplicity-one line-induction step, the field and Galois intertwiner restricts to the selected constituent. The global parent and the genuine core parent are obtained through their own row partitions and satisfy
\refstepcounter{equation}\label{eq:D-I-common-field-line}\(U_V^\sigma=U_V k_\sigma,\; U_U^\sigma=U_U k_\sigma.\)
The core parent remains distinct from the ordinary cuspidal parent, and this induction imposes no bound on its rank.

For even $d$, use the Gelfand--Graev and Whittaker normalization of the same lemma for arbitrary signed defect. Its field extensions are $\mathcal H_\ell$-fixed, so $k_\sigma=1$ can be used on both sides. When the field degree is odd, the unique real odd-field normalization is also available. This retains the change of ordinary cuspidal source caused by a cohook.

For the active field word, let the uniform $q$-rotation act on the relative multiplicity module by $z$, where $z^d=1$. Put $k=\operatorname{ord}_\ell(p)$. Since $d=k/\gcd(k,f)$, one has $(\mu_k)^f=\mu_d$. Choose $A\in\mu_k$ with $A^f=z$. It is fixed by $\mathcal H_\ell$. The source field matrix $AI\otimes T_U$ retains the actual active and core $f$th return, while the global operator satisfies its own return. For a restorer $gF$, retain $(gF)^f=N_F(g)F^f$ on each group. The common factor and central scalar, together with \eqref{eq:D-I-common-field-line} and the fixed $A$, give the same mixed field comparison.
\end{proof}

\begin{lemma}\label{lem:D-rational-I-equal-label-commutant}
In the separately rational $I$ family, suppose the two sign spaces have equal rank and equal complete labels. With the common field line of Lemma~\ref{lem:D-rational-I-common-field-line}, the source and global determinant--spinor commutants have matching individual constituent labels, Gauss signs and actual field actions, including the degenerate two-bit case.
\end{lemma}
\begin{proof}
Suppose now that the two rational sign spaces have equal rank $a$ and equal complete labels. Use the same padded runner origin, a common core of rank $r_0$ and weight $w$, and put $h=ew$, so $a=h+r_0$. Runner reconstruction makes equality or simultaneous transpose of the global symbols equivalent to the corresponding relation on their cores and full quotient arrays. The relevant self-twist is $\lambda_0=\nu\Delta^i$, with $i\in\{0,1\}$. In the degenerate case, retain $\Delta$ as well and use the resulting actual two-bit commutant.

Let $s_A$ exchange positive and negative active packets on the same $P$-orbits, and let $A_0$ be their relative tensor flip. On the induced source basis, take
\(J_A(g\otimes v)=\lambda_0(g)\,g s_A\otimes A_0v.\)
The antidiagonal negative space of $s_A$ has dimension $2h$ and doubled form. Its spinor calculation in \cite[Section 6.250]{GMdraft} gives the actual square
\refstepcounter{equation}\label{eq:D-I-active-swap-square}\(J_A^2=c_A=\tau^w\eta_q(-1)^h.\)
The value of $\lambda_0(s_A)$ is included in this square.

For $\sigma\in\mathcal H_\ell$, write $\sigma(\zeta_p)=\zeta_p^{b_\sigma}$. The Gauss and reciprocity calculation for the active operator gives
\(\sigma(J_A/\sqrt{c_A})
          =\eta_q(b_\sigma)^h(J_A/\sqrt{c_A}).\)
The root $\sqrt{c_A}$ can be $\pm i$, and its change is included in this formula. On the common core take $J_0^2=1$. The Gelfand--Graev and multiplicity-one line induction of \cite[Sections 6.252--6.253]{GMdraft} and \cite[Section 7.26]{Feitdraft} give
\(J_0^\sigma=\eta_q(b_\sigma)^{r_0}J_0.\)
This is the core-rank formula used in the arbitrary-core construction. For a degenerate core, $r_0$ is even and its commuting involutions give sign one, an absent core uses $J_0=I$. Since $a=h+r_0$, the full source operator satisfies
\refstepcounter{equation}\label{eq:D-I-rank-additive-Gauss}\(J=(J_A/\sqrt{c_A})\otimes J_0,
 \; J^2=1,\; J^\sigma=\eta_q(b_\sigma)^aJ.\)
The global normalized spinor and determinant operator has the same Gauss sign by the Gelfand--Graev and flag extraction. Its two individual eigenspace labels therefore match those of the source.

For a common degenerate global symbol, the packed core is also degenerate. The row symmetry makes $a,r_0$ even and gives $c_A=1$. The active determinant operator commutes with $J_A$, and the core has its actual rational commuting determinant and spinor involutions. Thus the total operators satisfy $D^2=J^2=1$ and $DJ=JD$. In the nontrivial two-bit case, all four joint eigenspaces occur, the parent acts through its determinant--spinor regular action, and the restriction norm is four. These are distinct Galois-fixed constituents of the marked parent.

If a factor is absent or the inertia image is smaller, use the identity operator and the actual image. The same central idempotents and commutant matrix blocks carry the relative source and ordinary coefficient modules. For field action retain \eqref{eq:D-I-common-field-line} and the fixed active field root. An actual field return or improper active field can conjugate this commutant nontrivially. Use the proper, induced or folded flag model of \cite[Section 6.275]{GMdraft} on both sides, and select the constituent's actual inertia before restricting its matrices.
\end{proof}

\begin{proposition}
For separately rational sign spaces in the $I$ family, the global and core-active constructions have the same factors and mixed comparison functions. The assertion includes unequal complete labels, equal labels and degenerate constituents, with their individual commutant projectors and central scalars retained.
\end{proposition}
\begin{proof}
Let the two sign spaces of the natural involution lift be separately rational. First consider $I(a,b)$ with $a<b$, together with the equal-rank family whose complete labels differ. A complete label comprises the rank, rational type and unordered symbol. Retain the ordered core and quotient data before forgetting the row order. For cores of ranks $a_0,b_0$ and weights $w_+,w_-$, the parameters satisfy
\(a=a_0+ew_+,\; b=b_0+ew_-,\;
 \varepsilon_{\pm,0}=\varepsilon_\pm\tau^{w_\pm}.\)
The core ranks are arbitrary. The small-remainder and cross-color no-carry conditions in the global $\ell'$-degree statement of \cite[Section 6.244]{GMdraft} are not imposed on this blockwise matrix construction. Height zero is selected in the indicated block at the end.

On the full orthogonal parent, the twists of \cite[Section 6.274]{GMdraft} are
\((\Lambda_+,\Lambda_-)\overset{\Delta}{\mapsto}
                         (\Lambda_+^T,\Lambda_-^T),\;
 (\Lambda_+,\Lambda_-)\overset{\nu}{\mapsto}(\Lambda_-,\Lambda_+),\)
The second formula exchanges ranks and rational types along with the symbols. A nonsquare similitude transposes the negative symbol. On the source side it transposes the negative core and translates its runners by $e$. The negative torus label retains its values on the actual rotation and permutation complement.

Different complete labels exclude $\nu$ and $\Delta\nu$ from the parent self-twist group, even when individual core or weight data coincide. The self-twist group is therefore at most $\langle\Delta\rangle$. If a symbol is nondegenerate, use the actual irreducible restriction. If both symbols are degenerate, retain the two eigenspaces of the same determinant involution. This case can also occur when the global ranks differ. Keep the spinor-twist parent orbit and nonsquare-similitude family until an individual combined stabilizer and constituent are fixed.

Lemma~\ref{lem:D-rational-I-common-field-line} gives the field-line comparison and active field returns for arbitrary core ranks.

Use the runner inverse and Specht and sign matrices with the same determinant and spinor sections. The nonsquare-similitude runner translation accompanies the transpose of the negative core, and the actual central $\pm I$ return is evaluated on both sides. If both global symbols are degenerate, packing preserves their degeneracy and paired quotient symmetry. The balanced singular-flag extraction of \cite[Section 6.242]{GMdraft} has multiplicity one and gives the same rational proper constituents and determinant involution for arbitrary core rank. An actor restoring a parent after a determinant twist uses that intertwiner, an actor moving constituents uses the whole orbit. The coefficients remain in the original crossed algebra.

The separately rational involution series has trivial $z_0$-value but can have a nontrivial rational volume value. If the natural $-I$ has a rational spin volume lift, the negative active label and residual core satisfy
\(\delta_{\mathrm{core}}=\varepsilon_{-,0}\eta_q(-1)^{b_0},
 \; \iota_-(-I_{2e})=\tau\eta_q(-1)^e,\)
and hence
\refstepcounter{equation}\label{eq:D-I-center-weight}\(\delta_{\mathrm{core}}\,
       \iota_-(-I_{2e})^{w_-}=\varepsilon_-\eta_q(-1)^b.\)
If $-I$ is absent from the finite $\Omega$ image, the comparison uses the actual center and its common section. The factors, rows and common field lines give the different-label $t=1$ global and source mixed matrix system. Its ordinary block relation uses the later anchor material.

For equal complete labels, Lemma~\ref{lem:D-rational-I-equal-label-commutant} gives the matching individual eigenspaces, actual field actions and determinant--spinor operators $D,J$.

If a combined restorer differs by $\Delta$, $\nu$ or their product, multiply by the same $D,J$. Their squares, commutator, Gauss change and field line agree, giving the same factor and mixed comparison on the individual constituents. The center remains \eqref{eq:D-I-center-weight}. For a residual $D_4$ factor in a higher-rank Levi, specialize these same equal-label formulas to its natural fork frame and use the rank-two flag modules at the terminal endpoints. Full triality remains separate.
\end{proof}

\begin{proposition}
The rank-two regular embedding for the separately rational $I$ family has matching source and global diagonal quotients. Its positive-weight witness fixes the norm-kernel block orbit, and its primary-height construction gives the global and source characters on the same actual Brauer frame.
\end{proposition}
\begin{proof}
For the ordinary block comparison, use the rank-two regular embedding of \cite[Section 7.17]{Feitdraft}, with character lattice
\(\{(\lambda,u,v)\in P(D_n)\oplus\mathbb Z^2\mid 
       \lambda-u\omega_{n-1}-v\omega_n\in Q(D_n)\}.\)
Write its finite points as $\widetilde X$ and put $A=\widetilde X/X$. The quotient $A$ is abelian and need not be cyclic. For each connected actual Levi $\widetilde L$, Lang's theorem gives $\widetilde L/L\cong A$. Thus the source and global models can use the same degree-zero quotient lifts.

The original finite center and its rational obstruction are two-groups, so the central primary torus maps isomorphically onto $A_\ell$. Let $\widetilde X^0$ be the inverse image of the $\ell'$-part of $A$. Then
\(\widetilde X=\widetilde X^0\times Z(\widetilde X)_\ell.\)
On the central direct factor, tensor the same character on both sides. Then retain every $\ell'$ scalar-character corner of $C=Z(\widetilde X)\cap\widetilde X^0$. Its averaging idempotent is integral and fixed by the defect Brauer map. A moving scalar character uses its complete orbit. Thus the volume scalars and any $C_4$ cyclotomic action remain in the construction, even when $z_0$ acts trivially.

For an ordinary subgroup $V$ and an inverse common-factor coefficient $\rho$, the required block induction identity concerns the marked $\chi_\rho,\psi_\rho$ in this same corner. On a cyclic Dade layer, the raw mixed torsor and block torsor differ by a line that must satisfy the fixed full-line condition \eqref{eq:C-field-fixed-line-test}. In even period, the field $2$-part has the fixed-root bound, so this arithmetic lifting condition presents no obstruction. The following generalized-induction block calculation identifies the ordinary extension, while \eqref{eq:D-I-even-field-root-bound} gives the fixed full correction compatible with the quartic diagonal action.

In particular, \cite[Theorem 7.4]{RuhstorferSchaefferFryUnipotent} requires a multiplicity-free covering character as well as the Dade condition. A selected genuine field extension restricts irreducibly and meets that hypothesis in its own marked block. The ordinary construction below uses the same $\widehat\lambda$, relative $\eta$ and raw matrices to mark the induction fiber and its $Q$-Brauer pair. These interfaces are needed for the block comparison of the matrix pair.

Write $u$ for a commuting $\ell$-element, distinguishing it from the natural involution lift of $s$. Its unique odd-order natural lift commutes with that involution. A possible scalar commutator has order at most two and divides the odd order of $u$. The full centralizer of $u$ is connected and cannot contain a map taking $u$ to $-u$, whose order has different parity. Recovery of the coprime components gives $C(su)\leq C(u)=K_u^*$.

The primal Levi retains its actual spinor-norm model. Its natural product consists of the residual special orthogonal group and the general-linear or unitary primary multiplicity factors. First impose the product spinor and determinant kernel, with the unitary determinant taken on its unitary circle. Then take the central spin cover, as in \eqref{eq:D-primary-Levi-spinor-kernel}. The two residual sign spaces remain separately rational, but can acquire equal ranks or labels even when the original ranks differ. A single surviving sign uses the unipotent or scalar system. If a primary orbit occurs in both signs, its merged linear or unitary factor has a general two-eigenlabel semisimple block and uses the general semisimple constructions of Sections~\ref{sec:linear} and~\ref{sec:unitary}.

In the connected-center regular parent, the generalized block parameters give
\refstepcounter{equation}\label{eq:D-I-primary-height}\(h(\chi(u,\eta))=v_\ell(\bigl(\lvert W\rvert/\lvert W_u\rvert\bigr))+v_\ell(\eta(1)).\)
The connected-center hypothesis is used there before the marked-constituent descent of \cite[Sections 2.3--2.4]{EnguehardJordanBlocks}. At height zero, choose the same Sylow group inside $W_u$. The parameter is constant on its orbits. The corresponding Levi defect has the same order and can be chosen as the actual $D$, with the same characteristic base $Q$ and, after absorbing the $\Phi_d$-center, the same $L$. Removing the primary central twist leaves the same marked core, torus $\ell'$-colors and derived restriction. Thus use the same $\lambda$, without adding a no-carry condition between the two original sign totals.

The central parameter gives a genuine $\ell$-primary line $\tau_u$ on $K_u$, trivial on the central two-kernel. Across the index-two natural model and each marked ordinary $\ell'$ inertia, use its unique $\ell$-primary extension, namely
\(\widehat\tau_u(a)^r=\tau_u(a^r),\; d_1\widehat\tau_u=1.\)
If an inertia group has an $\ell$-part, use this uniqueness on its normal $\ell'$ layers. The later block ascent retains all Clifford fibers and the normal $\ell$-quotient.

Let $B$ be a product block and $\nu_u$ its quadratic norm line. If $B\nu_u\ne B$, every character in $B$ is non-self-twisted. Suppose $B\nu_u=B$ and the defect is positive. Choose a whole Sylow orbit $O$ in one positive active color and place a nontrivial constant primary label $x$ on $O$, leaving the negative primary colors trivial. The marked core and $\ell'$-parameter remain fixed, and the relative trivial label has height zero by \eqref{eq:D-I-primary-height}. Its quadratic twist would require a negative $-x$ orbit, which is absent from this pattern. The resulting character is therefore not self-twisted. The construction changes a primary color and remains available when a partition family has only one label. A zero-weight defect-zero product uses the identity endpoint.

The witness restricts irreducibly to the index-two norm kernel, so its block is invariant and $B$ covers only that block. Make the same orbit-color choice on the source corner. Its corresponding parent also covers a unique norm-kernel block with the same defect Brauer pair. Thus the constituents of a self-twisted current character lie in the specified base block as well. The anchor below identifies the upper ordinary labels using these same base-block constituents.

For a self-twisted product character, tensor the matched normalized quadratic operators. The residual $I$ sign has exponent equal to its positive rank $a_1$. A merged multiplicity factor contributes $\eta_{q^{r_\Omega}}(b_\sigma)^{m_\Omega}=\eta_q(b_\sigma)^{r_\Omega m_\Omega}$. The total exponent is $a_1+\sum_\Omega r_\Omega m_\Omega=a$, matching the global sign in \eqref{eq:D-I-rank-additive-Gauss}. Retain the actual squares, possible fourth roots and field norms in these tensor operators. With the same $\widehat\tau_u$ and ordinary Jordan and Hom model, this gives the raw pair
\refstepcounter{equation}\label{eq:D-I-raw-primary-pair}\(\chi=\pm R_{K_u}^{X}(\tau_u\xi_u),\;
 \psi=\operatorname{Ind}_{N_{K_u}(Q)}^{M}
                 ((\tau_u|_{N_{K_u}(Q)})\beta_u).\)
The primary projector is used in characteristic zero, and the integral block remains the whole original block.
\end{proof}

\begin{lemma}\label{lem:D-I-even-partial-conjugation-anchor}
For separately rational $I$ blocks of even period, retain the marked special-orthogonal and source parents and the actual ordinary odd cyclic $\ell'$ field layers. The partial-conjugation normalization identifies their corresponding odd-field cover blocks on the original pair, including the individual norm-kernel fibers and actual slanted returns.
\end{lemma}
\begin{proof}
For even $d$, consider the ordinary odd cyclic $\ell'$ field layers using partial conjugation. Let $\sigma_\ell$ fix the relevant $\ell'$-roots and invert the $\ell$-power roots, and put $\kappa=\overline{\phantom{x}}\,\sigma_\ell^{-1}$. Thus $\kappa$ fixes primary roots and inverts $\ell'$-roots. Since $\sigma_\ell$ fixes Brauer values, $\kappa$ acts on block idempotents as complex conjugation. If a character in a stable real base block has a $\kappa$-fixed extension over an odd cyclic quotient, that extension lies in the unique real cover block. The uniqueness follows from affine inversion on the odd quotient-line torsor. The base character need not be real.

For an odd field quotient of order $r$, choose the Steinberg root $F_0$ with $F_0^r=F$ and finite action image of order exactly $r$, including the graph--field root in twisted type. The odd-order action does not interchange the two special-orthogonal parent labels. The primary geometric class is $F_0$-stable, and connectedness of $C(u)$ permits Lang descent to an $F_0$-fixed representative. Transport $D,Q$, the source and both matrix systems by the same rational conjugation. The resulting Levi and series are $F_0$-stable and satisfy the full-centralizer containment required for \cite[Lemma 4.19]{Feitdraft}.

On that Levi, write the special-orthogonal parent as $\alpha=\tau_u\xi_u$, with rational quadratic-unipotent $t=1$ factor $\xi_u$. Its unique real odd-field extension is rational by Galois uniqueness. Multiply it by the unique primary extension of $\tau_u$ to obtain the preassigned $\widehat\alpha$. Its values are primary cyclotomic and $\widehat\alpha^\kappa=\widehat\alpha$.

Use the rational virtual Euler character of \cite[Lemma 4.19]{Feitdraft} and the multiplicity-one ordinary fiber at the global and Levi parents. Apply the determinant argument in the proof of \cite[Lemma 3.13]{Feitdraft}, retaining the preassigned $\widehat\alpha$. If $\widehat\theta_0$ is an initial global extension and $\omega=\omega_+-\omega_-$ is its virtual multiplicity character, put
\(\eta=\det(\omega_+)\det(\omega_-)^{-1},\;
 \widehat\theta=\widehat\theta_0\eta.\)
The virtual multiplicity satisfies $\omega(1)=1$. Its determinant gives compatible quotient lines for the global extension and the specified Levi extension under coefficient maps fixing the relevant field of values. In particular, $\widehat\theta^\kappa=\widehat\theta$. The correction uses the determinant of the virtual multiplicity representation. Its Hom and determinant are transported along the same marked arrows.

The special-orthogonal base block is real because it contains the rational marked $t=1$ parent. Hence $\widehat\theta$ lies in its unique real odd-field cover. On the source's odd Dade layer, the primitive-color order argument gives coprimality with the active rotation order. Pointwise-defect-centralizing representatives fix the entire primary torus. A residual torus action that is the identity modulo $\ell$ has $\ell$-power order and also coprime order. The unique roots of the actual central rotation and primary returns internalize the field action in the active corner. Its added odd grading is trivial, while the core retains the same rational odd extension. This marks the real source cover for each relative label, those labels need not be real.

The common Brauer pair and duality match the two covers. The asymmetric primary-color witness gives a unique norm-kernel block under the marked special-orthogonal and source covers, locating their individual two- or four-constituent fibers. Restrictions, quotient-line twists and the cyclic class-sum criterion give the odd-field axis on the same raw pair. A slanted representative retains its actual return during transport.
\end{proof}

\begin{lemma}\label{lem:D-I-even-proper-diagonal-anchor}
In the setting of Lemma~\ref{lem:D-I-even-partial-conjugation-anchor}, let $X_0=\Omega(V)^F$, $S=\mathrm{SO}(V)^F$ and $H=\mathrm{GSO}(V)^F$, and retain the actual proper diagonal inertia. The marked connected or special-orthogonal parent gives the block identity on the indicated proper-diagonal layers, including their scalar sectors and intermediate subgroups. The other axes have the field-root bound \eqref{eq:D-I-even-field-root-bound}.
\end{lemma}
\begin{proof}
For even $d$, put $X_0=\Omega(V)^F$, $S=\mathrm{SO}(V)^F$ and $H=\mathrm{GSO}(V)^F$. Denote the actual proper diagonal image by $\Delta$ and its distinguished special-orthogonal axis by $\Delta_s$. The inertia $\Delta_\chi$ can be trivial, cyclic of order two or four, or $C_2^2$. Treat full proper inertia, the distinguished axis and the other axes of $C_2^2$ with their respective parent data.

For full $C_2^2$ inertia, check genuine extension to the connected proper parent. The possible obstruction is a nonsquare similitude exchanging two distinct $S$-extensions $\theta,\theta\nu$. Use the two complete packet tags, each containing its sign's primary polynomial orbits, multiplicity labels, residual rank, type, symbol and component mark. The spinor line exchanges the tags, while a proper nonsquare similitude preserves their unordered positions and changes the negative orientation. An exchange of $\theta,\theta\nu$ therefore requires the tags to be equal.

For equal tags, take the same normalized spinor operator $J$, including its residual equal-label part and paired multiplicity-factor flips. The determinant operator $D$ commutes with $J$. On the residual factor this is the joint-eigenspace model above. On each nonzero packet the negative exchange occurs in both dual supports and contributes the same square. The tensor-place maps preserve the residual operator. Thus $J$ preserves each determinant eigenspace and implements $\theta\nu=\theta$ there, excluding an exchange of distinct extensions. A stable $S$-parent is available and extends over the cyclic multiplier quotient. The source uses the same packet tags and commuting $D,J$. Full cyclic order-four inertia also has a genuine extension after its scalar is specified.

For these full proper inertias, retain the connected parent $H$ and its exact $d$-cuspidal pair $(L_H,\lambda_H)$. The data include the marked core, both torus $\ell'$-colors, the chosen scalar-center character $\rho$ and the negative complement's actual quadratic value. Removing the primary twist of $u$ leaves this same pair.

On the actual common-multiplier Levi, put $\chi_H=\pm R_{K_H(u)}^H(\tau_{u,H}\xi_{u,H})$, using the same residual $t=1$ and merged type-$A$ marks. Full-centralizer containment gives the signed irreducible ordinary Jordan fiber. Regular restriction and the same determinant and spinor projectors place it above the individual $\chi$. Genuine extendibility and the prescribed scalar give $\chi_H|_{X_0}=\chi$. Construct $\psi_H$ from the same $\lambda_H,\rho,u,\eta$ and source cosets, with the analogous irreducible restriction.

The connected block classification of \cite[Sections 2.3--2.4]{EnguehardJordanBlocks} places these ordinary parents in the global and source blocks marked by the same $(Q,b_{L_H}(\lambda_H))$. Make the required regular-isogeny step before marked descent. Central primary multipliers split by the unique primary scalar square section and are tensored identically. Retain a nontrivial $\rho$ in its common scalar corner together with the original central two- and four-returns. Irreducible restriction and the common Brauer correspondence give the marked block identity on the full proper layer and its intermediate subgroups. For $C_4$, the ordinary origin is the original folded parent. Galois can move $i$ and the parent corner together.

The distinguished $S$-axis uses the marked special-orthogonal pair. If the proper inertia is another $C_2$ in $C_2^2$, a nontrivial graph projection exchanges the two such axes and cannot stabilize that inertia, including under a combined Galois action. The remaining field image is cyclic of order $N\mid f$. Its sign line extends with root order at most $2N_2\leq2f_2$, and
\refstepcounter{equation}\label{eq:D-I-even-field-root-bound}\(2f_2\mid\operatorname{ord}_\ell(p)\mid\ell-1.\)
Choose the full extension fixed by the mixed stabilizer and make the one sign adjustment on the entire family. This covers all proper-diagonal inertias, retaining the common scalar.
\end{proof}

\begin{lemma}\label{lem:D-I-even-coefficient-correction}
In the setting of Lemmas~\ref{lem:D-I-even-partial-conjugation-anchor} and~\ref{lem:D-I-even-proper-diagonal-anchor}, the full proper-diagonal and odd-field anchors admit the common mixed-fixed quotient-line correction on the actual graph--field image. The corrected block comparison includes the indicated ordinary intermediate groups and arbitrary inverse-factor coefficient modules, without division by their degrees.
\end{lemma}
\begin{proof}
In a finite ordinary witness $A$, let $B\triangleleft A$ be the complete preimage of the proper-diagonal inertia, including the common action-centralizers. Put $A'=M N_A(D)$. The actual pair satisfies $A=XA'$ and $X\cap A'=M$. Prescribe its restriction to $B$ as the marked connected-parent pair, or the special-orthogonal pair on its axis. Construct the field and graph operators on this model using the common Euler and Hom fiber. Take the determinant normalization after the Hom over the entire parent. Its remaining action then factors through $A/B$ and retains the prescribed $B$-extension.

The same extension retains the odd-field partial-conjugation anchor. In a connected proper parent, take the odd scalar-center part identically on both sides and retain the prescribed two-primary volume value. Its partial-conjugation multiplier line has a unique two-primary extension on an odd field layer and is trivial on the odd field generator. Thus restriction to the original special-orthogonal odd-field pair retains the preferred $\kappa$-normalization and real cover. Record an actual inner central return in the same scalar witness before this restriction. The resulting pair satisfies both the normal-layer and odd-field block identities.

The effective quotient $A/B$ is the actual abelian graph--field image. It can be a subgroup of $C_2\times C_N$ or the actual cyclic twisted image, and its two-part exponent is at most $2f_2$. Proper-diagonal commutators remain in $B$. Apply \cite[Corollary 2.2]{TangFurtherAM} with the prescribed normal layer. Its Dade difference line is trivial on $B$ and, by the odd-field anchor and cyclic Dade uniqueness, on the odd primary part of the quotient. Since its order is prime to $\ell$, it is also trivial on the $\ell$-part. The remaining two-part extends on the abelian quotient with order dividing $2f_2$. By \eqref{eq:D-I-even-field-root-bound}, the resulting full line $\delta$ is fixed by $\mathcal H_\ell$ and by the combined outer restoration. Tensoring the local model by $\delta$ leaves the prescribed $B$-parents, their scalars, the common factor and mixed comparison unchanged, while giving the ordinary block relation.

The normal-layer corollary also applies to intermediate groups that do not contain $B$. For an ordinary intermediate group and an inverse-factor coefficient, work in the common finite factor cover and regard the coefficient as its ordinary module $R$. The class-sum formula in the proof of \cite[Corollary 2.2]{TangFurtherAM} expresses each normalized central-character value as its cyclic-fiber value times the same coefficient central character on the quotient class sum. On the Dade layer the reduced fiber values agree, outside it both are zero. The factors are algebraic integers, so the comparison includes $\ell\mid R(1)$ without division by the coefficient degree.
\end{proof}

\begin{proposition}
For separately rational $I$ blocks of even period, the partial-duality odd-field origin and the proper-diagonal correction give the ordinary block relation on the original mixed matrix family. The construction retains nonlinear coefficients, nonnormal intermediate groups and nonreal individual constituents.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-I-even-partial-conjugation-anchor} gives the odd-field anchor, and Lemma~\ref{lem:D-I-even-proper-diagonal-anchor} gives the marked proper-diagonal layers. By Lemma~\ref{lem:D-I-even-coefficient-correction}, the common mixed-fixed correction yields the ordinary block comparison with arbitrary inverse-factor coefficients.

Return through the same scalar-killing factor corner and exact common central kernel. The actual action-image transport preserves the associated factor, centralizer scalars, mixed functions and coefficient module. A nonreal individual constituent remains in its original Gauss-defined Galois orbit under the fixed full correction. Composition with the source relation reaches the actual $N_X(D)$. The common correction preserves the original matrix family, and the source composition gives the separately rational even-period block relation for every ordinary coefficient at the actual defect normalizer.
\end{proof}

\begin{lemma}\label{lem:D-I-odd-positive-field-torsor}
For separately rational $I$ blocks of odd period, the positive field layer and its marked extension torsor retain the common core field line and actual packet returns. In twisted type the positive preimage includes the graph kernel, and the remaining two-field correction has values fixed by $\mathcal H_\ell$.
\end{lemma}
\begin{proof}
For odd $d$, write $f=2^s f_{\mathrm{odd}}$, $q_0=p^{f_{\mathrm{odd}}}$ and $\operatorname{ord}_\ell(q_0)=d2^b$, with $0\leq b\leq s$. In the split field two-group $C_2$, put $C^+=\langle F_{q_0}^{2^b}\rangle$. Its index is $\bigl(\lvert C_2\rvert/\lvert C^+\rvert\bigr)=2^b\mid\ell-1$. The two-part of the primitive primary-color order remains the same modulo every relevant $\ell$-power.

The positive $d$-cycle is a determinant-one general-linear permutation of odd order $d$. Its unique odd-order spin lift also has order $d$, and its two-power root in that cyclic group is unique. Use the same uniform root on each Sylow orbit, retaining the spinor and norm returns. After the active correction, the representative centralizes $Q$ and $D$. The core retains its actual field operator and possible graph return, with the common, potentially nontrivial $k_\sigma$ of \eqref{eq:D-I-common-field-line}. Mark the positive layer by this core extension and trivial active field grading.

For $d>1$, choose a primitive prime divisor $\ell_0$ of $q_0^d-1$. Since $q_0$ is odd and $d\geq3$, the primitive-divisor exceptions do not occur. The orders of $q_0$ and $q$ modulo $\ell_0$ are $d$, and $\ell_0\nmid2p(q-1)(q+1)$. The same two cores and torus labels define the auxiliary $t=1$ block. At $\ell_0$, the actual positive-cycle root exists on the whole field two-group. The normalizer extension of the same core, its central-defect corner and Harris--Kn\"orr give the Dade-full and disjoint-cover condition. The selected field extension itself supplies the multiplicity-free restriction.

The coherent $\ell'$-series basic-set and Brauer-pair induction on the connected-center regular parent marks one generalized-induction cover for a chosen $\widehat\lambda$. Distinct extensions of a fixed base character lie in distinct auxiliary covers. Thus each fixed relative label has a unique extension in the marked fiber, and quotient-line twisting with Galois and ordinary transport gives the full extension torsor. Retain the same determinant and spinor projectors in characteristic zero. Their denominators and Gauss normalizations are units at the odd auxiliary prime. For the kernel block mark, a positive-weight core block admits distinct nondegenerate tags from the paired runners, or from the stated rank-one type-$A$ boundary. The irreducibly restricting witness makes the marked parent cover a single kernel block.

At $d=1$, use the general ordinary-cuspidal Harish--Chandra torsor of \cite[Section 2]{RuhstorferSchaefferFryLieTwo}, with the same flags and returns. On returning to the original prime $\ell$, the torsor is anchored on $C^+$. A correction to the true Dade label can therefore be taken from the full quotient $C_2/C^+$ of order $2^b$. Its values are fixed by $\mathcal H_\ell$, and the same correction is applied to the entire relative-label family. The cyclic criterion gives the split field two-part while retaining the original $k_\sigma$.

For separately rational $I$ in twisted type, the two rational orthogonal types are opposite. Equal complete labels and a spinor self-twist are therefore impossible. Both the orthogonal-to-special-orthogonal and special-orthogonal-to-$\Omega$ parent restrictions are irreducible. Positive odd-period torus removal leaves a nonzero negative-type residual core, with its actual improper or graph matrix.

The actual two-field image is cyclic,
\(C_2^\sharp\cong C_{2^{s+1}}\longrightarrow C_{2^s},
 \;\ker=\langle\gamma\rangle,\)
where $\gamma$ is the $f$th field power giving the fork. In the original packet frame, its lift has ordered return $a^{2^s}=v_A r_U k_U$. Retain the active rotation, residual improper matrix and residual inner or central return. Squaring this word gives the actual full $2f$ return. The odd-cycle root treats the active part, while the original core extension supplies $r_U,k_U$ with the same $k_\sigma$ in the global and source models.

Take the full preimage $C^{+\sharp}$ of the positive layer in $C_2^\sharp$. It includes the graph kernel, and the quotient is $C_{2^b}$ with $2^b\mid\ell-1$. The auxiliary-prime or $d=1$ ordinary-cuspidal torsor carries the same core graph matrix on both sides. On the original-prime positive preimage, it uses the common $\widehat\lambda$ block anchor. The remaining full correction is a fixed line of that quotient and retains the ordered return. Join the odd and two field parts using the same core and actual periods, ascend the field $\ell$-part after matching its Clifford fibers. The proper-diagonal joint correction is treated next.
\end{proof}

\begin{lemma}\label{lem:D-I-odd-positive-normal-layer}
In the setting of Lemma~\ref{lem:D-I-odd-positive-field-torsor}, let $F^+$ contain the full odd field Hall subgroup and the positive field two-part, including the graph kernel in twisted type, and let $K^+=\langle\Delta_s,F^+\rangle$. At the original prime and for the indicated primary parameters, the marked source and global models have the same block identity on this normal layer, and the quotient satisfies \eqref{eq:D-I-odd-fixed-quotient}.
\end{lemma}
\begin{proof}
For the whole block, use the original prime $\ell$ for every primary parameter $u$. The auxiliary prime above was used for the $t=1$ torsor. Equation \eqref{eq:D-I-primary-height} retains the same $D,Q,L,\lambda$ in \eqref{eq:D-I-raw-primary-pair}. The residual $I$ uses the $t=1$ construction above on its smaller rank, and the merged linear factors use their general blocks.

Let $F^+$ contain the full odd field Hall subgroup and the positive field two-part. In twisted type, take the complete positive preimage including its graph kernel. With $\Delta_s$ the effective special-orthogonal axis, put $K^+=\langle\Delta_s,F^+\rangle$. The actual diagonal--field commutators lie in $\Delta_s$. They are a square in the cyclic order-four case and lie on the distinguished axis in the $C_2^2$ case. Thus $K^+$ is normal in the natural outer image, and the quotient is abelian of exponent dividing
\refstepcounter{equation}\label{eq:D-I-odd-fixed-quotient}\(\operatorname{lcm}(2,2^b)\mid\ell-1.\)
The twisted graph kernel is included in $F^+$.

An actor can interchange the two special-orthogonal extensions, written $\theta^a=\theta\nu^{\epsilon(a)}$ with $\epsilon(a)\in\mathbb Z/2\mathbb Z$. On the positive-field subgroup, $\epsilon=0$. Its actual odd-cycle root fixes the primary orbit and original sign colors, with determinant and spinor bits one, while its core uses the original $t=1$ extension. The same holds for higher primary colors, whose orders acquire only an odd primary factor. In twisted type, the included graph return belongs to the nonzero negative residual core and is represented there. An odd field inertia cannot exchange a two-element individual-constituent orbit. Thus the marked special-orthogonal parent is retained on this normal layer.

Fix $\widehat\lambda$ on the connected-center regular parent. The positive-field lift centralizes $Q$, its active correction uses the same odd cycle, and its core uses the common original extension. The central-defect normalizer argument gives the Dade condition on this layer. The coherent series in the relevant type-$D$ and general-linear centralizers provide the indicated basic sets, regular marked descent handles a nonconnected center. The canonical core kills $Q$, and the primary line satisfies $d_1(\widehat\tau_u)=1$.

Ordinary transitivity then gives
\(R_{\widehat K_u}^{\widehat S}
   (\widehat\tau_u R_{\widehat L}^{\widehat K_u}(\widehat\lambda))
 =R_{\widehat L}^{\widehat S}
                  ((\widehat\tau_u|_{\widehat L})\widehat\lambda).\)
Full-centralizer containment also holds on the marked component group because $u$ is recoverable from $su$. The ordinary signed isometry gives an actual irreducible extension in the selected fiber. The canonical generalized-decomposition column is nonzero. Height zero gives relative primary degree one, the central-defect column has its specified Brauer character, and the primary line reduces to one. Retain the full coherent rational-series lattice in this calculation. Induction through $C_S(x)$ for $x\in Q\setminus Z(S)$ places the extension in the unique cover marked by the same $Q$-pair.

The source's normal-$Q$ corner uses the same $\widehat\lambda,\widehat\tau_u,\eta$. The positive-weight non-self-twist witness in the same parent block makes the norm-kernel cover unique, placing the current individual constituents in matching global and source blocks. The partial-conjugation Euler determinant above simultaneously marks the odd field layer. The odd and positive two layers use the same $\widehat\lambda$ and combine by coprime torsors and Dade primary decomposition. Finally, the field $\ell$-part ascends through the same Clifford fibers. This gives the ordinary block identity on the normal special-orthogonal positive-field layer at the original prime.
\end{proof}

\begin{lemma}\label{lem:D-I-odd-full-layer-correction}
In the setting of Lemma~\ref{lem:D-I-odd-positive-normal-layer}, the actual full ordinary inertia admits a common mixed-fixed quotient-line correction extending the marked normal-layer pair. The resulting comparison includes the stated intermediate groups and inverse-factor modules, including nonlinear swap coefficients.
\end{lemma}
\begin{proof}
An actor outside $F^+$ can have $\epsilon(a)=1$ and exchange the two special-orthogonal extensions. Retain this bit outside the normal layer. If $t$ is a special-orthogonal outside lift with $\nu(t)=-1$, keep its actual square, field powers and cross-returns. On these two outer bits, the common factor has the form
\(\alpha((t^i a),(t^j c))
                   =(-1)^{\epsilon(a)j}\alpha_0(a,c),\)
Here $\alpha_0$ contains the same field, core and primary-line returns. The ordered tags give the same $\epsilon,\alpha_0$ on both sides. In a common factor cover, the prescribed normal-layer splitting and scalar corner retain this sign under conjugation. When the swap is present, use the same crossed algebra for its possible degree-two coefficient fibers.

Let $J^+\triangleleft A$ be the complete normal-layer preimage, including common action-centralizers. By \eqref{eq:D-I-odd-fixed-quotient}, the actual quotient $A/J^+$ is abelian of exponent dividing $\ell-1$. Apply \cite[Corollary 2.2]{TangFurtherAM} to the same pair and its actual local group. The correction is a quotient line fixed by the full mixed stabilizer. Its values satisfy that root bound, and outer quotient conjugation is trivial. The line is trivial on $J^+$ and preserves its prescribed core, Gauss, center, factor and comparison data. The integral class-sum proof covers intermediate groups and inverse-factor modules, including nonlinear swap coefficients. The marked odd-period pair thereby reaches the actual $N_X(D)$.
\end{proof}

\begin{proposition}
For separately rational $I$ blocks of odd period, the positive field layer and its marked extension torsor give a mixed-fixed correction on the full ordinary inertia. The resulting comparison retains the original cores, weights and primary parameters and reaches the actual defect normalizer with every coefficient.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-I-odd-positive-field-torsor} gives the marked field torsor and actual returns, and Lemma~\ref{lem:D-I-odd-positive-normal-layer} gives the ordinary block identity on the normal positive-field layer. Lemma~\ref{lem:D-I-odd-full-layer-correction} extends the comparison to the full ordinary inertia and its coefficient modules.

The even- and odd-period constructions assemble the separately rational $I$ system for the stated cores, weights and primary parameters. They retain equal ranks and labels, degenerate constituents, merged primary factors and the actual spinor-norm Levi. The common center kernel is $Z(X)\cap\ker\chi$ on both sides. Its permitted quotient transports the actual defect normalizer, while any remaining rational volume scalar is unchanged.

Each ordinary correction is made on the original mixed matrix family and its coefficient fibers. Composition with the actual source pair uses a common middle line on both downstream representations when needed. All these operations take place on the usual cover and preserve the chosen natural graph frame and full central character. The other equal-rank $I$ rational form, in which Frobenius exchanges the sign spaces, uses a different actual packet.
\end{proof}

\section{The exchanged $I$-block case}\label{sec:D-exchanged-I}

\begin{proposition}
For the exchanged rational form $I(a,a)$, the actual sign-space return determines the faithful spin-kernel scalar, the residual orthogonal type and the marked toral source. Its normalizer and Brauer pair retain the antirational lift and the full central return.
\end{proposition}
\begin{proof}
For the second rational form of $I(a,a)$, take the natural lift $t_s$ with $F(t_s)=-t_s$. Use the representatives of \cite[Section 7.17]{Feitdraft}, namely $k$ is improper on both sign spaces, $g$ exchanges them, and $d_0$ is improper on the first. Write the twist bit as $\beta\in\{0,1\}$ and take
\[
 F=k^xg d_0^\beta F_0,\; x\in\{0,1\},\;
 k^2=g^2=1,\; kg=gk,\; d_0gd_0^{-1}=kg.
\]
The representatives commute with $F_0$, and $(k^xg d_0^\beta)^2\equiv k^\beta$ modulo the connected centralizer. Thus $F^2$ defines the rational factor $D_a^\delta(q^2)$ on one sign space, where $\delta=(-1)^\beta$ is also the ambient orthogonal type. The other algebraic factor and its symbol are transported by $F$. For $\beta=0$, the rational component group is $C_2^2$ and $x$ distinguishes two exchanged classes. For $\beta=1$, only $\langle k\rangle$ remains and the two values of $x$ fuse rationally.

The antirational lift corresponds to the faithful spin-kernel scalar $\chi(z_0)/\chi(1)=-1$ under the torus duality of \cite[Section 6.27]{GMdraft}. In the specified split-volume normalization of \cite{Feitdraft}, the additional rational volume value is $(-1)^{x+a(q-1)/2}$. Use it where that rational volume exists, a twisted center consisting of $\langle z_0\rangle$ retains only its actual central elements.

Retain the three orders
\begin{equation}\label{eq:D-exchanged-three-orders}
 d=\operatorname{ord}_\ell(q),\;
 e=\operatorname{ord}_\ell(q^2)=d/\gcd(d,2),\;
 j=\operatorname{ord}_\ell(q^4)=d/\gcd(d,4).
\end{equation}
The rational $D_a^\delta(q^2)$ symbol has a $j$-hook core when $e$ is odd and a $j$-cohook core when $e$ is even. For a core of rank $a_0$ and weight $w$, the rank and type are
\(a=a_0+jw,\; \delta_0=\delta\tau_2^w,
 \; \tau_2=1\ (e\text{ odd}),\; \tau_2=-1\ (e\text{ even}).\)
Each active ambient packet has rank $2j$, and its primary torus comes from $q^{2j}-\tau_2$. If $d$ is odd, then $e=j=d$ and the torus order is $q^{2e}-1$. If $d\equiv2\pmod4$, then $e=j=d/2$ is odd and the order is again $q^{2e}-1$. If $4\mid d$, then $e=2j$ and the order is $q^e+1$. The core rank is arbitrary. The first two cases can have smaller block defect, so the global $\ell'$-degree restriction in \cite[Section 6.29]{GMdraft} is not imposed on them.

If $4\nmid d$, put $\tau=1$ for odd $d$ and $\tau=-1$ otherwise. Then $e$ is odd, and the factorization of $q^{2e}-1$ gives
\((q^{2e}-1)_\ell=(q^e-\tau)_\ell,\; \ell\nmid q^e+\tau.\)
One rank-$2e$ ambient packet has a single primary torus coordinate. Its natural primary centralizer has multiplicity two. For odd $d$, the reciprocal irreducible spaces each have dimension $e$ and multiplicity two, giving $\mathrm{GL}_2(q^e)$. For $d\equiv2\pmod4$, the self-reciprocal irreducible space has dimension $2e$ and Hermitian multiplicity two, giving $\mathrm{GU}_2(q^e)$. The actual spin preimage retains its norm relation and central cover. The single torus coordinate is kept in the defect group.

For the ordinary field anchor, use the regular-parent distribution of \cite[Theorem 1 and Corollary 2]{KessarMalleJordanDistribution}. Take the rank-two connected-center embedding of \cite[Section 7.17]{Feitdraft}, with derived group the actual spin group, a compatible semisimple lift and every allowed scalar-character fiber. In type $D$, the cited distribution gives a single block for the indicated label.

The unipotent block of the actual Jordan correspondent in $D_a^\delta(q^2)$ is marked by the core and type above. Its regular character therefore lies in a specified block $\widetilde B_\kappa$. The block mark uses the actual Jordan distribution. Degenerate proper marks remain in the subsequent regular restriction.

The corresponding Jordan-cuspidal source $(\widetilde L,\widetilde\lambda)$ includes the semisimple color, marked core and chosen scalar. The same $(Q,b_{\widetilde L}(\widetilde\lambda))$ and defect select the source block inducing to $\widetilde B_\kappa$. For a commuting primary $u$, use its compatible odd lift in this regular model. The Jordan distribution and height-zero relative formula place the label for $su$ in the same block through this core and source pair. Split the central primary factors identically and retain the faithful $\ell'$ scalar corner $\rho(z_0)=-1$. This marks the regular base blocks and their covered spin-block orbits. The ordinary upper-field comparison is obtained below from the same marked source, the fixed-root correction in \eqref{eq:D-exchanged-four-fixed-roots}, and the prescribed positive-layer coefficient in \eqref{eq:D-exchanged-positive-raw-coefficient}.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-four-common-commutant}
For the exchanged $I$ source with $d=4j$ and an arbitrary $j$-cocore, the global and core-active models have matching field ratios and actual Pin returns. Their common boundary--volume commutant is \eqref{eq:D-exchanged-full-commutant}, with the corresponding individual projectors or matrix coefficient factor and actual combined-stabilizer action.
\end{lemma}
\begin{proof}
Now let $d=4j$ and $e=2j$. A symbol $\Lambda$ of the rational $D_a^\delta(q^2)$ factor has an arbitrary $j$-cocore $\kappa$ and satisfies $a=a_0+jw$. Use the same ordered twisted runners. Row transpose transposes the core and translates the relative colors by $j$. The full core and quotient reconstruction determines row degeneracy and the proper parent marks. Put $h=|\operatorname{def}\Lambda|/2$ and $h_0=|\operatorname{def}\kappa|/2$. Each cohook changes the half-defect parity, so $h\equiv h_0+w\pmod2$ and $\delta_0=\delta(-1)^w$.

The characteristic-zero operator construction extends the calculation of \cite[Section 6.32]{GMdraft} using the ordinary plane-hook chains of the global and core parents. These chains compare mixed matrices. The block anchor is treated separately. For an ordinary cusp of absolute half-defect $s$, the staircase and Gelfand--Graev exponent is $s$ at rank $s^2$. Each multiplicity-one plane hook adds one, giving exponent $s+x-s^2\equiv x\pmod2$ at rank $x$. The rank-one and split-torus endpoints give the same parity. Degenerate paired boxes give it at even rank with their original multiplier one.

Write $\sigma(\zeta_p)=\zeta_p^{b_\sigma}$ and $\epsilon_\sigma=(b_\sigma/p)$. The global and genuine core field ratios are $l_G(\sigma)=\epsilon_\sigma^a$ and $l_R(\sigma)=\epsilon_\sigma^{a_0}$, while the active model gives $l_A(\sigma)=\epsilon_\sigma^{jw}$. Retain its original $\kappa_A=\zeta_8^{w(w+2j)}$, relative root $\nu_\eta$ and normalization $\alpha_A^f=(\kappa_A\nu_\eta)^{-1}$. Their Gauss changes are included in the active formula. If a coefficient map exchanges the two active signs, use the original volume restorer before taking the field ratio.

Let $R_A,R_R$ be the actual active and residual Pin and line-stabilizer models, with parities $a_A,a_R$. Put $t_A=w\bmod2$, $t_R=h_0\bmod2$ and $U_A=i^{2jw}R_A(\omega_A)$. On the actual rational source, the graded representation satisfies
\[
 R(xy)=R_A(x)U_A^{a_R(y)}\otimes R_R(y),
 \; a_A+a_R=0,
 \; d_A+d_R+t_Ra_A+t_Aa_R=0
\]
The residual factor remains in this graded product. For $L=t_A+t_R+t_At_R$, the Pin correction uses $\beta_{AR}^f=i^L$ and $B_{AR}=\beta_{AR}(B_A\otimes B_R)$. Its actual $2f$ power is retained as $R(v_Av_R)^{-2}$.

If $k=\operatorname{ord}_\ell(p)$ and $f_2$ is the two-part of $f$, $d=4j$ implies
\refstepcounter{equation}\label{eq:D-exchanged-four-fixed-roots}\(4f_2\mid k\mid\ell-1.\)
Thus the extra Pin correction can be chosen in the fixed group $\mu_{4f_2}$. The earlier $\zeta_8$ and Gauss factors retain their own coefficient actions. The total field ratio is $l_A l_R=\epsilon_\sigma^{jw+a_0}=l_G$, with the actual period retained.

On the common cover let the normalized boundary and volume operators be $S=R(D)$, $U=i^{2a}R(\omega)$. Their commutant has basis $1,S,U,SU$ and
\refstepcounter{equation}\label{eq:D-exchanged-full-commutant}\(S^2=U^2=1,\; SU=(-1)^tUS,\; t=t_A+t_R\equiv h\pmod2.\)
For $t=0$, retain the joint idempotents $(1\pm S)(1\pm U)/4$. For $t=1$, retain the actual $\operatorname{Mat}_2$ coefficient factor and extract the irreducible constituent through its centralizer, including a possible restriction multiplicity two. The volume-boundary restorer sends $D\mapsto\omega^{-1}D$ and $\omega\mapsto\omega$, while the fork sends $\omega\mapsto z_0\omega$. Both sides use these substitutions and the same field and Galois action on the entire commutant before restriction to an individual combined stabilizer. Degenerate labels retain their induced-coset volume maps and paired-box multipliers.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-four-odd-field-anchor}
In the setting of Lemma~\ref{lem:D-exchanged-four-common-commutant}, the preferred star-fixed odd-field extensions mark corresponding global and source blocks on the same raw mixed pair, including nonreal relative labels and actual defect-pair returns.
\end{lemma}
\begin{proof}
The actual Jordan label has rational unipotent data on $D_a^\delta(q^2)$. Inversion of a regular semisimple lift preserves that data and changes only a regular scalar twist. Thus the contragredient spin character belongs to the same regular diagonal orbit as $\chi$. Choose a proper diagonal restorer $h$ with $(\chi^*)^h=\chi$, retaining its inner and scalar square, and restore the actual defect pair by the same conjugation. Contragredience followed by $h$ defines a star operation on the ordinary odd-field torsor. It inverts quotient lines and has square one on that torsor. It is used to normalize block origins.

Affine inversion on the odd extension torsor has a unique star-fixed point. The odd covering-block quotient torsor likewise has a unique star-stable cover. Since the same Brauer correspondence commutes with star, the selected global and source covers correspond. On an odd Dade field layer, primitive primary coordinates force the smaller-field order to divide the signed rotation order $d=2e$. The field-order equation makes the layer's odd order prime to $2e$. Its rotation and Pin returns have order dividing a two-power times $2e$, so the relevant odd root is unique. The active field action is internalized to the identity on this corner, while the core keeps its preferred star-fixed odd extension.

The staircase and opposite-plane operators carry the preferred extension from core to global. After the diagonal inverse-restorer, their duality discrepancy is two-primary and also a line of the odd cyclic Dade quotient, hence trivial. The raw global extension is therefore the star-fixed point on that layer. Every relative source label has the same core and trivial added grading, and shares the same source cover even when the relative character is nonreal. The full odd-field model restricts to these same unique roots. The cyclic class-sum criterion and common quotient lines give the odd-field block relation on the raw mixed pair.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-four-mixed-correction}
In the setting of Lemmas~\ref{lem:D-exchanged-four-common-commutant} and~\ref{lem:D-exchanged-four-odd-field-anchor}, the actual inertia quotient admits the indicated mixed-fixed two-primary correction of the common pair, preserving its factor, central fiber and Pin returns.
\end{lemma}
\begin{proof}
In split even rank, the rational center is $\langle z_0,\omega\rangle\cong C_2^2$ with $\omega^2=1$. A graph map fixes $z_0$ and sends $\omega$ to $z_0\omega$. In the sector $z_0=-1$, it changes the sign of the volume scalar. Galois fixes the central values $\pm1$, so a combined actor with nontrivial graph projection does not stabilize this center fiber. Construct one faithful fiber and transport its system to the graph-swapped fiber. The effective current outer inertia lies in the abelian group $\Delta\times C_f$, where $\Delta\leq C_2^2$. In twisted type retain the actual abelian image in $C_2\times C_{2f}$ and its field--graph word. Modulo the full common action-centralizer, the quotient $E$ is abelian with two-part exponent at most $2f_2$.

Match the regular actual-Jordan block orbit to the primitive spin constituents using \eqref{eq:D-exchanged-full-commutant}. In the matrix case, the regular restriction is isotypic with its shared multiplicity-two coefficient, and its covered block is unique. In the commuting case, first fix the rational center. At most two $S$-labels remain, with the same identity or flip field and coefficient action on both sides. The common Brauer orbit gives the same one-block or two-block partition. If needed, make one rational relabeling $S\mapsto-S$ using the same coset self-twist map throughout the family. It commutes with the actions on this two-element set and preserves the common factor and mixed function.

Use the ordinary witness $A$, its subgroup $A'=M N_A(D)$ and the same finite factor cover. The base blocks and actual defect agree, with $A=XA'$, $X\cap A'=M$ and $C_A(D)\leq A'$. The effective quotient $E=A/(XC_A(X))$ is the abelian group above. Apply \cite[Theorem 2.1]{TangFurtherAM} to the original common pair. Its difference line on the Dade group extends over this abelian quotient.

The odd-field anchor makes the difference trivial on every odd $\ell'$ cyclic Dade direction. The odd part of $E$ comes from the field, with its two-primary return adjusted by the unique odd root. Hence the difference has only a two-primary part. Choose a full two-primary extension $\delta$ on $E$. Its order is at most $2f_2$, so \eqref{eq:D-exchanged-four-fixed-roots} makes it $\mathcal H_\ell$-fixed. The allowed combined restorers conjugate trivially on the effective abelian image, so $\delta$ is also mixed-fixed. Tensoring the local model by this line preserves the common factor, comparison, center and Pin returns.
\end{proof}

\begin{proposition}
For $d=4j$, the exchanged $I$ source with arbitrary $j$-cocore has matching global and core-active factor sets and mixed functions. The preferred odd-field origin and the common commutant give its ordinary block relation, including every intermediate coefficient.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-exchanged-four-common-commutant} gives the common field and commutant matrices, and Lemma~\ref{lem:D-exchanged-four-odd-field-anchor} supplies their preferred odd-field block origin. Lemma~\ref{lem:D-exchanged-four-mixed-correction} gives the full mixed-fixed correction on the actual inertia quotient.

The integral class-sum fiber proof gives the ordinary intermediate-group and inverse-factor coefficient relations, including nonlinear coefficients and nonnormal intermediate groups, without division by coefficient degree. Descend through the common scalar corner and exact common central kernel, retaining faithful $z_0$. The unique odd defect lift transports its actual normalizer, and the action-image change carries the associated representations and coefficient spaces together. Compose with the actual source pair above.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-four-primary-decomposition}
For an exchanged $I$ block with $d=4j$, let $u$ be a commuting odd primary parameter and put $K_u^*=C(u)$. Its residual $1$-space and nonzero primary orbits have the actual exchanged and unitary factors below, with the stated rank and height-zero formulas, common defect data and faithful central value.
\end{lemma}
\begin{proof}
Let $u$ be a commuting odd primary parameter. Its natural lift commutes with $t_s$, since a possible central commutator has order both dividing two and odd. The full-centralizer containment is $C(su)\leq C(u)=K_u^*$. Its $1$-space inherits two equal sign spaces exchanged by $F$. If this space is nonzero, it gives a smaller exchanged $I$ residual of rank parameter $a_1$. If it is absent, use the identity on the trivial residual factor.

A nonzero primary $q$-orbit has length $4j$. Under $q^2$ it splits into two orbits of length $2j$, exchanged by $F$, with $q^{2j}$ acting as inversion. If one orbit has multiplicities $m_+,m_-$ in the sign-space description, the other has the swapped multiplicities. The natural multiplicity factor is $\mathrm{GU}_{m_++m_-}(q^{2j})$. Its regular semisimple labels have ratio $-1$ with those separate multiplicities, inherited through the actual unitary norm from the regular lift. Apply the general semisimple unitary system of Section~\ref{sec:unitary-general} to this full multiplicity factor. The symmetric inertia retains $m_+$ and $m_-$ separately in the relative degree calculation.

The rank identity and height-zero formula are
\[
 a=a_1+j\sum_\Omega(m_{+,\Omega}+m_{-,\Omega}),\;
 h(\chi(u,\eta))=v_\ell(\bigl(\lvert W\rvert/\lvert W_u\rvert\bigr))+v_\ell(\eta(1))=0.
\]
These formulas retain the same actual $D,Q,L,\kappa$. The primal Levi imposes the spinor or Clifford norm and finite central cover on the natural residual and unitary product. Its central Frobenius coordinates can be coupled. On each marked ordinary $\ell'$ inertia, the primary line $\tau_u$ uses the same unique primary extension and kills the two-center. The original faithful value on that center is retained.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-four-primary-field-fiber}
In the setting of Lemma~\ref{lem:D-exchanged-four-primary-decomposition}, the actual odd-field word, product variety and Euler determinant give the global and source primary matrix pair with the same mixed functions, stabilizers, field return and norm-kernel data.
\end{lemma}
\begin{proof}
An odd field step can exchange the two $q^2$-orbits of a unitary factor. Retain its actual operator $T_\Omega$ and its square. Apply \cite[Lemma 4.20]{Feitdraft} with the actual finite field image. In split type, after restoring the primary class, an actual generator $a$ whose field projection has order $r$ acts as $\psi=\operatorname{Int}(x)F_0$ and satisfies
\refstepcounter{equation}\label{eq:D-exchanged-primary-field-word}\(\psi^r=K_{s_0}F,\; s_0=a^r.\)
The proper-diagonal, inner and scalar return $s_0$ lies in the linear subgroup $B_1$. Choose a generic cocharacter of $Z(K_u)$ and its unipotent radical $U$. The linear algebraic lifts fix this cocharacter, so $B_1$ stabilizes $U$. The product-variety construction uses this $B_1$-stability, $U$ need not be $F$-stable.

In twisted type with nonzero residual $1$-space, take a rational improper reflection on that space and the identity on the nonzero packets. Choose the central cocharacter to be zero on the residual and generic on the other packet coordinates. The reflection and linear lifts preserve $U$, and the graph return belongs to $B_1$ in \eqref{eq:D-exchanged-primary-field-word}. When the residual space has dimension two, its reflected torus still has zero cocharacter. If the residual space is absent, the paired packet centralizers have proper sign one. An improper restorer of $u$ would then give an improper centralizer, so the remaining actual cyclic field image omits the graph involution and has odd order. Use its same-image odd Steinberg root and \cite[Lemma 4.19]{Feitdraft}, transporting the complete frame and actual period.

For \cite[Lemma 4.20]{Feitdraft}, take $B_1$ containing $K_u$ and the action-centralizers, with cyclic $B/B_1$, actual algebraic lifts $K_b$ and the return \eqref{eq:D-exchanged-primary-field-word}. In the algebraic frame they satisfy $\psi K_b=K_{aba^{-1}}\psi$, and $B_1$ fixes the chosen radical. On the product group use
\[
 \tau(x_0,\ldots,x_{r-1})=(x_1,\ldots,x_{r-1},K_{s_0}(x_0)),
 \;\mathcal F=\tau^{-1}\operatorname{diag}(\psi).
\]
Then $\tau^r=\operatorname{diag}(K_{s_0})$ and $\mathcal F^r=\operatorname{diag}(F)$. The same variety carries the unitary odd step, its square and the full return, together with the actual spin-norm relations.

The rational virtual Euler character has multiplicity one at the ordinary global and Levi fiber. Choose an auxiliary cohomology prime prime to the finite orders and use the $su$-projector in characteristic zero. The Hom and determinant construction of \cite[Lemma 3.13]{Feitdraft}, with the preassigned Levi extension, transports its multiplication factor, mixed comparison and centralizer scalar to the global fiber. The virtual multiplicity is used through its determinant. The actual linear, field and Galois restoring maps act naturally on this fiber.

Tensor the residual $t=1$ system with the general unitary-factor systems along the actual Frobenius cycles. The central-isogeny cosets, their multiplication and the common scalar corner come from the same norm model. Both sides use the same unique primary extension of $\tau_u$. Source Clifford induction to $M=N_X(Q)$ retains the relative label, rotation restorers and graded central product. Restrict through the same joint idempotents or remove the same matrix coefficient factor on each side. This gives the primary ordinary matrix pair with its combined stabilizers and actual field boundary.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-four-primary-dade-anchor}
In the setting of Lemmas~\ref{lem:D-exchanged-four-primary-decomposition} and~\ref{lem:D-exchanged-four-primary-field-fiber}, the primary pair has the marked odd-field Dade anchor and the indicated mixed-fixed two-primary correction. The correction preserves its factor, comparison, central value, norm and Pin returns.
\end{lemma}
\begin{proof}
For $u\ne1$, use the partial conjugation $\kappa_0=\overline{\phantom{x}}\,\sigma_\ell^{-1}$ from the earlier anchor. It fixes the primary roots and inverts the $\ell'$-roots, so it fixes $\tau_u$ and the primary frame while inverting the regular $s$-lift. The unipotent Jordan data of the residual and unitary factors are rational. A proper diagonal element $h_0$ therefore restores the resulting character in the same regular orbit and $u$-frame. Retain its inner and scalar square, and restore $D,Q$ by the same defect conjugation. The operation star, defined by $\kappa_0h_0$, inverts lines on the odd cyclic field quotient and has square one on that torsor.

On the odd Dade layer, the primitive-color order argument makes the layer order prime to $d=2e$ and to the two-primary Pin returns. The unique actual rotation root internalizes the active action. Use the preferred residual $t=1$ core and the original unitary-factor returns before taking the common norm and scalar corner. The rational Euler character, its Hom and virtual determinant are natural under this restored datum. For a virtual multiplicity $\omega$ with $\omega(1)=1$, the equality $\det(\omega\otimes\nu)=\det(\omega)\nu$ transports the extension torsor with the same quotient-line weight. The preferred extension of the residual/source system is therefore sent to the global star-fixed extension of the same raw model.

On the source, the active field grading is trivial and the relative labels share the same core and primary cover. A trivial relative label identifies its star-stable origin, and coefficient transport covers the other labels, including nonreal ones. Affine inversion has a unique fixed cover on an odd block torsor and commutes with the Brauer pair. Thus the raw pair has its ordinary block anchor on the odd Dade axes. The cyclic criterion handles the remaining odd field inertia.

The actual Jordan distribution and primitive Clifford construction descend the base blocks as at $u=1$. Retain the common matrix multiplicity or the center-fixed two-label partition, with one rational relabeling if needed. The primary line leaves the faithful center unchanged. This center excludes graph in split type and retains the actual abelian twisted field image. Apply the \cite[Theorem 2.1]{TangFurtherAM} correction to the marked ordinary pair. Its odd difference is one by the anchor above, and its full two-primary correction is fixed by \eqref{eq:D-exchanged-four-fixed-roots}. It preserves the factor, comparison, scalar and actual norm and Pin returns.
\end{proof}

\begin{proposition}
For an exchanged $I$ block with $4\mid d$, every commuting primary parameter uses its actual smaller exchanged residual and type-$A$ factors. The common full-centralizer model transports the same source comparison and Dade anchor to the whole height-zero set at $N_X(D)$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-exchanged-four-primary-decomposition} gives the actual residual and unitary primary factors, and Lemma~\ref{lem:D-exchanged-four-primary-field-fiber} gives their common field-fiber matrices. Lemma~\ref{lem:D-exchanged-four-primary-dade-anchor} supplies the odd-field block anchor and mixed-fixed correction.

The integral class-sum argument supplies the intermediate ordinary subgroup and inverse-factor coefficient relations. Across a remaining normal field $\ell$-quotient, match the same Clifford constituents and unique covers. Use the exact common center kernel, retain faithful $z_0$, transport the full local action image and compose with the source-to-$N_X(D)$ pair. The remaining period types retain the rank-$2e$ multiplicity-two packet and use the source and field models below.
\end{proof}

\begin{lemma}\label{lem:D-nonfour-packet-colour}
Suppose $4\nmid d$ and put $e=d/\gcd(d,2)$, $q'=q^e$ and $Q_0=(C_{q'-\tau})_\ell$, with $\tau=1$ for odd $d$ and $\tau=-1$ for $d\equiv2\pmod4$. The actual rank-$2e$ determinant-cover packet has the central product decomposition \eqref{eq:D-nonfour-color-product}, the defect-zero color corner and the orbit Brauer image \eqref{eq:D-nonfour-Brauer-color}, with its faithful central values retained.
\end{lemma}
\begin{proof}
Suppose $4\nmid d$, with $e=d/\gcd(d,2)$ odd. Put $q'=q^e$, with $\tau=1$ for odd $d$ and $\tau=-1$ for $d\equiv2\pmod4$. A rank-$2e$ ambient packet has primary group $Q_0=(C_{q'-\tau})_\ell$ and natural centralizer $H=\mathrm{GL}_2(q')$ or $\mathrm{GU}_2(q')$, as in \eqref{eq:D-exchanged-three-orders}. The regular semisimple color $\gamma$ is the nonsplit two-cycle color inherited from the actual exchanged regular lift. Its finite torus centralizer has order $q'^2-1$, so the semisimple degree formula gives $\gamma(1)=q'-\tau$. It kills $Q_0$ and is the rank-one Weil and determinant-cover color. In a unitary packet, the semisimple labels and determinant circle are inherited through their actual norm.

In the actual determinant double cover $\widehat H$, the norm of a central scalar $c$ is $c^2$. Squaring is invertible on the odd-primary subgroup $Q_0$, so its unique square roots give a canonical central section. Let $\widehat H^0$ be the inverse image of the $\ell'$ determinant or norm circle. The section gives the direct product
\refstepcounter{equation}\label{eq:D-nonfour-color-product}\(\widehat H=Q_0\times\widehat H^0.\)
The signed-field, Frobenius and norm maps preserve this decomposition. The faithful spin-kernel and volume values remain in $\widehat H^0$, and the residual spin-norm relation is imposed in the same parent before descent.

Put $A=v_\ell(q'-\tau)$. Since $\ell$ is odd and $\ell\nmid q'+\tau$, one has $|\widehat H|_\ell=\ell^{2A}$, $|\widehat H^0|_\ell=\ell^A$ and $\gamma(1)_\ell=\ell^A$. The character $\gamma$ kills $Q_0$, so its factor $\gamma^0\in\operatorname{Irr}(\widehat H^0)$ has the same degree and defect zero. In a splitting modular system its block corner is
\(\mathcal O\widehat H^0 e_\gamma\cong
          \operatorname{Mat}_{\gamma(1)}(\mathcal O),\;
 \mathcal O\widehat H e_\gamma\cong
          \mathcal OQ_0\otimes\operatorname{Mat}_{\gamma(1)}(\mathcal O).\)
Every $\theta\otimes\gamma^0$ with $\theta\in\operatorname{Irr}(Q_0)$ lies in this same color block, by the central direct product \eqref{eq:D-nonfour-color-product}.

For $L=\ell^h$ identical packets on a transitive permutation orbit, the color block idempotent is $e_\gamma^{\otimes L}$. On the diagonal fixed group, its Brauer image is the reduction of
\refstepcounter{equation}\label{eq:D-nonfour-Brauer-color}\(\operatorname{Br}_P(e_\gamma^{\otimes L})
                         =e_{(\gamma^0)^{\sigma_L}},\)
Here $\sigma_L$ raises $\ell'$-roots to their $L$th powers, and the equality is in the residue group algebra. Write $c=\gamma(1)/|\widehat H^0|$, defect zero makes $c$ a rational $\ell$-adic unit. The coefficient on a diagonal $x$ is $c^L\gamma(x^{-1})^L$. In the residue field, $c^L=c$, and on $\ell$-regular elements the character coefficient is its $L$th Frobenius conjugate. On $\ell$-singular elements the defect-zero values vanish, while the remaining terms disappear under the Brauer projection. The unique integral block lift records the color in \eqref{eq:D-nonfour-Brauer-color}.

The ordinary restriction of $\gamma^{\otimes L}$ to the diagonal subgroup is generally reducible. Central $\ell'$-values are raised to $L$ as well, including their quartic signs. Nested orbit transport is consistent because $\sigma_{L_2}\sigma_{L_1}=\sigma_{L_1L_2}$. The characteristic-zero outer factor and mixed comparison use the same-pair compression below.
\end{proof}

\begin{lemma}\label{lem:D-nonfour-normal-section}
In the setting of Lemma~\ref{lem:D-nonfour-packet-colour}, let $N$ be the actual product of the primary-free color groups and residual defect-zero core, with $D=Q\rtimes P$ and $E=ND$ as below. The normal-section correspondence and its magic corner give the common mixed factor, centralizer scalar and ordinary coefficient comparison at $N_E(D)$, retaining the actual spin-kernel fibers.
\end{lemma}
\begin{proof}
For a color profile, let $N$ be the actual product of the $\widehat H_i^0$ and the residual defect-zero core, with marked defect-zero character $\theta$. Separate the central primary packet coordinates into $Q$. Take the actual defect $D=Q\rtimes P$, where $P$ permutes equal colors, and put $E=ND$. Then $N\cap D=1$, $E/N$ is an $\ell$-group and $\theta$ is $D$-invariant. The lower group used for the central-defect correspondence is $N$.

The unique block of $E$ above $\operatorname{bl}_N(\theta)$ has defect at most $|D|$. Equation \eqref{eq:D-nonfour-Brauer-color} on each orbit gives a nonzero $\operatorname{Br}_D$ and hence the actual defect $D$. Moreover,
\(N_N(D)=C_N(D)=\prod_O\operatorname{diag}_O\widehat H_O^0,
 \; N_E(D)=D\times C_N(D).\)
Its defect-zero correspondent is $\varphi=\bigotimes_O(\gamma_O^0)^{\sigma_{|O|}}$, together with the same residual factor.

Choose the actual ordinary ambient preserving $N,E$ and the Galois orbit of $\theta$. Apply \cite[Theorem A]{ChenCentralDefectDGN} with lower group $N$, middle group $E$, central defect subgroup $Z=1$, actual defect $D$ and local group $N_E(D)$. The lower block has defect zero, and the section is normal in this ambient. The resulting mixed block pair retains the ordinary coefficients and centralizer scalars.

Retain the normal-section associated representation $P$ and its strictly inflated outer factor $\alpha$. Use its linear extension $\pi$ and the fixed magic corner of \cite[Proposition 5.3]{ChenCentralDefectDGN}. On the selected corner space $W$, the local model is $P_D(x)=\pi(\kappa_{\mathrm{mag}}(x))|_W$. The correcting element belongs to the prescribed group-algebra coset, and strict inflation gives $P_D(x)P_D(y)=\alpha(xE,yE)P_D(xy)$. For a mixed actor, restrict the original intertwiner after the same magic correction. The comparison identity in the proof of the cited proposition retains the original $\mu$ on the local inertia and the same centralizer scalar. Thus compression supplies the characteristic-zero factor comparison.

By \cite[Lemma 5.4 and Theorem 6.4]{ChenCentralDefectDGN}, the same corner sends $R\otimes P$ to $R\otimes P_D$. This retains the ordinary intermediate groups and inverse-factor modules. The correcting cochain is part of the local model and need not give the uncorrected $\sigma_L(P)$. For the actual spin kernels, use the whole-fiber form with the two-primary restrictions of the defect-zero parent, primitive commutant corners and actual multiplicities. The central square section separates the primary coordinates before these kernels are imposed.
\end{proof}

\begin{lemma}\label{lem:D-nonfour-relative-clifford}
In the setting of Lemmas~\ref{lem:D-nonfour-packet-colour} and~\ref{lem:D-nonfour-normal-section}, retain the actual Fong color inertia $M_\gamma$ and its relative group $W_\gamma$. The whole-source Clifford labels and their heights are as in \eqref{eq:D-nonfour-source-height}. The graded matrix corner and monomial relative system retain the same factors, color orbit and spin returns on both ends.
\end{lemma}
\begin{proof}
In $M=N_X(Q)$, the product color group $N$ is normal under place permutations, signed rotations and ordinary field actors. Take the actual parity, norm and rational-boundary kernels in this parent. Their primary-free color constituents remain defect zero because the indices involved are two-primary. Fix one such color $\gamma$ and its Fong inertia $M_\gamma$, with relative group $W_\gamma$ after removing $NQ$ and the common scalar.

For $\zeta\in\operatorname{Irr}(Q)$ put $I=(M_\gamma)_{\gamma\zeta}$. The whole-source Clifford characters have the form
\(\psi=\operatorname{Ind}_{I}^{M_\gamma}
                   (\widehat{\gamma\zeta}\otimes\eta),
 \;\eta\in\operatorname{Irr}_{\alpha_{\gamma\zeta}^{-1}}(I/NQ),\)
followed by the actual Fong induction to $M$. Retain the complete primary-color orbit and each relative projective label. The height-zero equation is
\refstepcounter{equation}\label{eq:D-nonfour-source-height}\(v_\ell(\bigl(\lvert W_\gamma\rvert/\lvert (W_\gamma)_\zeta\rvert\bigr))+v_\ell(\eta(1))=0.\)
It permits a $D$-adapted representative with $P\leq(W_\gamma)_\zeta$, so $\zeta$ is constant on the Sylow orbits. Distinct defect-zero color block orbits remain separate.

The section $E=ND$ is normal in $E N_A(D)$, where the color group and $D$ are preserved. Relative permutations outside that ambient are handled by whole-source Clifford induction.

The color block algebra is $\mathcal ONb_\gamma\cong\operatorname{Mat}_r(\mathcal O)$, where $r=\gamma(1)$ can be divisible by $\ell$. Take the coordinate color intertwiners $U_x$ for the actual relative lifts and their section returns $n_{x,y}$. They satisfy
\(U_xU_y=\alpha(x,y)\rho(n_{x,y})U_{xy}.\)
The elements $c_x=U_x^{-1}x$ centralize the matrix algebra and retain the relative factor and primary-torus action. Thus the graded inertia corner is
\(\mathcal OM_\gamma b_\gamma\cong
       \operatorname{Mat}_r(\mathcal O)\otimes
                         \mathcal O_\alpha[Q\rtimes W_\gamma].\)
If the cyclic roots require a finite scalar cover, use the same cover on both sides and retain $\alpha$. The matrix units lie in the identity component and preserve restrictions and quotient-line twists. Packet rank $2e$ makes the place-swap Clifford factor $z_0^{2e b(\pi)b(\pi')}$ trivial, so equal full colors use the original tensor-place matrices. Cyclic two- and four-returns remain in the section formula.

The relative factors are the cyclic-rotation inertias and Young symmetric groups of the complete colors. Apply the faithful monomial core-tower system to these factors, including the primary $\zeta$ and the labels $\eta$ in \eqref{eq:D-nonfour-source-height}. Its mixed and coefficient block pair applies to this relative algebra. On the local matrix factor, use the prescribed DGN compression with color \eqref{eq:D-nonfour-Brauer-color}, the same $\alpha,\mu$ and the actual scalar. Its relative grading on $N_A(D)$ is inherited from the global corner.
\end{proof}

\begin{lemma}\label{lem:D-nonfour-whole-source-comparison}
In the setting of Lemmas~\ref{lem:D-nonfour-normal-section} and~\ref{lem:D-nonfour-relative-clifford}, the normal-section and relative comparisons combine on the actual color inertia to give the whole-source mixed block relation with arbitrary inverse-factor modules and the stated intermediate groups. The comparison retains the actual Fong and defect-adapted transporters.
\end{lemma}
\begin{proof}
For an ordinary upper subgroup and a class-sum test, first take the color-block inertia. Since $N$ is normal, the class splits into $N$-coset fibers over a quotient conjugacy class. In the matrix units of the global corner, each central fiber has a scalar matrix coefficient. Its $(1,1)$ entry is integral, even when $\ell$ divides $r=\gamma(1)$. Extract the corresponding entry in the compressed local corner as well.

For a defect-centralizing test, the relevant element lies in $N_A(D)$ and hence in the normal-section ambient $E N_A(D)$. The DGN graded corner gives the same reduced central test coefficient, while the corresponding Dade-vanishing fibers are zero on both sides. Reassemble the fibers with their relative coefficient class sums. The relative monomial block pair supplies equal reduced factors, and conjugate fibers use $U_x$ globally and its compression locally. Their products and scalar returns agree, giving equality of integral products without division by the degree $r$.

Each inverse-factor module $R$ remains the same tensor factor. The comparison includes intermediate groups, slanted or nonnormal groups, and moving color inertias. Normality of $N$ splits the fibers, while $E$ is used on its defect-centralizing ambient. This is the whole-source connection used in addition to the normal-section theorem.

The induced-coset models combine the original $U_x$ and relative module globally with the magic-compressed $U_x$ and its relative partner locally. Their multiplication returns and field and core words use the same sections. Tensoring the corrected DGN mixed intertwiner with the relative comparison gives the same total $\mu$ and factor. Induce a color-block orbit using the actual Fong and defect-adapted transporter. Defect conjugacy corrects it into the actual normalizer, and unequal-index induction preserves heights and coefficient fibers.
\end{proof}

\begin{proposition}
When $4\nmid d$, the rank-$2e$ primitive packet has the actual linear or unitary determinant-cover source described below. Its normal-section and relative Clifford constructions give the whole-source mixed block relation, with arbitrary coefficients and moving colour inertias, through the actual spin norm and boundary corner.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-nonfour-packet-colour} gives the actual rank-$2e$ packet and its color Brauer images. Lemmas~\ref{lem:D-nonfour-normal-section} and~\ref{lem:D-nonfour-relative-clifford} give the normal-section and relative Clifford models, and Lemma~\ref{lem:D-nonfour-whole-source-comparison} combines them with all indicated coefficients.

Restrict in the actual spin norm, parity and boundary corner using the same integral matrix units, Brauer image and primitive projectors. At an odd prime, the two-primary scalar corners and $1/2,1/4$ projectors are integral. A matrix commutant retains its coefficient and multiplicity, and the faithful kernel and volume values are unchanged. The characteristic-primary-base estimate uses one primary coordinate per rank-$2e$ packet and gives the endpoint $N_X(D)\leq N_X(Q)$. The global Jordan field model is constructed below on the same colour operators, using \eqref{eq:D-exchanged-positive-Levi-transitivity} and \eqref{eq:D-exchanged-positive-raw-coefficient}.
\end{proof}

\begin{lemma}\label{lem:D-nonfour-linear-field-return}
Suppose $4\nmid d$ with $e$ odd, $q=p^f$ and $F_*=fe$. Write $\sigma(\zeta_p)=\zeta_p^{b_\sigma}$ and $\epsilon_\sigma=(b_\sigma/p)$. The field arithmetic and positive layer are as below. When $d=e$, the rank-one linear packet has the corrected field operator $C$ and returns in \eqref{eq:D-nonfour-linear-field}, including the original quartic restorer.
\end{lemma}
\begin{proof}
Write $f=2^s f_o$ with $f_o$ odd, and put $h=v_2(\operatorname{ord}_\ell(p))$. The order formula gives $v_2(d)=\max(0,h-s)$. For $d\equiv2\pmod4$, it follows that $h=s+1$ and $2f_2\mid\ell-1$. Once the global matrix and odd-field anchor are installed, each two-primary correction in the faithful abelian effective outer image is fixed. For odd $d$, the formula gives only $h\leq s$.

In odd period, the positive field subgroup is generated on the two-part by $F_{p^{f_o}}^{2^h}$, whose order on each primary color is odd. In twisted type take its complete preimage in the actual $C_{2^{s+1}}$, retaining the graph return, intersect with the marked inertia when needed. Its field quotient has order at most $2^h$. With the involutory diagonal directions, the remaining exponent divides $2^{\max(1,h)}$, which divides $\ell-1$. A prescribed ordinary block identity on this positive normal layer therefore admits a fixed full correction by \cite[Corollary 2.2]{TangFurtherAM}. The positive-layer identity also uses the nonlinear color's odd-step field matrices and the source-block concentration below.

Keep $4\nmid d$ and $e$ odd. First take $d=e$, with multiplicity group $\mathrm{GL}_2(Q')$, where $Q'=q^e=p^{F_*}$ and $F_*=fe$. The degree-$Q'-1$ color on its determinant cover is the rank-one quadratic cuspidal parent of \cite[Lemma 6.44]{GMdraft}. Let $J$ be its boundary self-twist and $B$ its prime-field operator. For semilinear coefficient transport $T_\sigma$, put
\[
 (-1)^z=-\eta_{Q'}(-1),\;
 k=(p-1)/2\pmod2,\;
 \epsilon_\sigma=(b_\sigma/p),\;
 \sigma(\zeta_p)=\zeta_p^{b_\sigma}.
\]
The color-family matrices satisfy
\[
 J^2=1,\; BJ=JB,\; B^{F_*}=J^z,\; B^{2F_*}=1,
 \;
 T_\sigma BT_\sigma^{-1}=\epsilon_\sigma^zB,
 \; T_\sigma JT_\sigma^{-1}=\epsilon_\sigma^{F_*}J.
\]
If a coefficient map moves a quartic torus label, these equations compare the transported color models using the original restorer.

Since $\eta_{Q'}(-1)=(-1)^{kF_*}$, one has $z+kF_*\equiv1\pmod2$. Thus the determinant-boundary correction is
\refstepcounter{equation}\label{eq:D-nonfour-linear-field}\(C=J^kB,\; C^{F_*}=J,\; C^{2F_*}=1,
 \; T_\sigma CT_\sigma^{-1}=\epsilon_\sigma C.\)
The factor $J^k$ is the prime-field transport of the quartic factor in the determinant double cover $\{(A,t)\mid t^2=\det A\}$. The field operator retains this correction.

In the ambient $q$-frame, put $V=C^f$. Its actual return is $V^e=J$ and $V^{2e}=1$. The operator $C^e$ implements the $p^e$-field map, while $C$ implements the ambient $p$-generator. On $w$ equal packets, tensor the same $C_i$ and the field and place permutation. The active comparison is $\epsilon_\sigma^w=\epsilon_\sigma^{ew}$ because $e$ is odd. A field moving complete colors uses their inertia coset model and these same returns.
\end{proof}

\begin{lemma}\label{lem:D-nonfour-unitary-field-return}
Suppose $d=2e$ with $e$ odd, let $Q'=q^e=p^{F_*}$ and $k=(p-1)/2\pmod2$, and retain the quadratic principal rank-one operators $B,J$ and representation $\rho$ used below. Put $(-1)^{z_u}=\eta_{Q'}(-1)$. The actual unitary Lang field operator $C_u$ satisfies \eqref{eq:D-nonfour-unitary-Lang-return} and \eqref{eq:D-nonfour-unitary-field}, retaining the ordered circle and central returns.
\end{lemma}
\begin{proof}
For $d=2e$ with $e$ odd, the degree-$Q'+1$ color belongs to the actual $\mathrm{GU}_2(Q')$ determinant-circle cover. First work in the same algebraic $\mathrm{SL}_2$, and put $w_0=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$, so that $w_0^2=-I$. Inverse transpose is $\operatorname{Int}(w_0)$. Thus $\mathrm{SU}_2(Q')$ is the fixed group of $\operatorname{Int}(w_0)F_{Q'}$. The torus $C_{\mathbf {SL}_2}(w_0)$ is connected and defined over $\mathbb F_p$. Choose $a$ in this torus by $a^{-1}F_{Q'}(a)=w_0^{-1}$, and set $b=a^{-1}F_p(a)$. Since $F_{Q'}(b)=b$, the element $b$ lies in $\mathrm{SL}_2(Q')$. The identification $x=aya^{-1}$ transports the pure $p$-field on the unitary group to $\operatorname{Int}(b)F_p$ on $\mathrm{SL}_2(Q')$. Its telescoping return is
\refstepcounter{equation}\label{eq:D-nonfour-unitary-Lang-return}\(bF_p(b)\cdots F_p^{F_*-1}(b)=w_0^{-1}.\)
A different solution $ac$ in the same Lang fiber has $c\in C_{\mathbf {SL}_2}(w_0)(Q')$ and replaces $b$ by $c^{-1}bF_p(c)$. The resulting field model is conjugate by the same finite torus element, while the ordered return in \eqref{eq:D-nonfour-unitary-Lang-return} is retained.

The Lang solution can be chosen over $\mathbb F_{Q'^4}$. In a $w_0$-eigenbasis take $a=\operatorname{diag}(t,t^{-1})$, with $t^{Q'-1}=-i$ when $Q'\equiv1\pmod4$, and $t^{Q'+1}=i$ when $Q'\equiv3\pmod4$. Indeed the required root orders divide $4(Q'-1)$ or $4(Q'+1)$, respectively, and both divide $Q'^4-1$. In the standard basis $a=xI+yw_0$, where $x=(t+t^{-1})/2$ and $y=(t-t^{-1})/(2i)$. Consequently its field displacement is the element $b$ in \eqref{eq:D-nonfour-unitary-Lang-return}, with both the pure-field and inverse-transpose contributions retained.

On the quadratic principal rank-one parent put $(-1)^{z_u}=\eta_{Q'}(-1)$, so $z_u\equiv kF_*\pmod2$. The original operators $B,J$ satisfy $B^{F_*}=J^{z_u}$ and $BJ=JB$, with $J^2=1$. Moreover $J$ commutes with the $\mathrm{SL}_2(Q')$ representation $\rho$, while $B$ implements $F_p$ on $\rho$. The quartic determinant-circle transport contributes $J^k$. Using $b$ for the inner part, the actual unitary field operator is
\refstepcounter{equation}\label{eq:D-nonfour-unitary-field}\(C_u=\rho(b)J^kB,\;
 C_u^{F_*}=\rho(w_0^{-1}),\;
 C_u^{2F_*}=\eta_{Q'}(-1)I.\)
The first return follows from \eqref{eq:D-nonfour-unitary-Lang-return} and $z_u+kF_*\equiv0\pmod2$. Its square retains the central sign $\eta_{Q'}(-1)$. Thus the ambient $q$-return is $(C_u^f)^e=\rho(w_0^{-1})$. If a coefficient map inverts $i$, the same $J$ restores the moved quartic color and commutes with $C_u$. The original right-translation transport also retains $\rho(b)$. Consequently the bare field comparison is $1$, whereas the linear comparison in \eqref{eq:D-nonfour-linear-field} is $\epsilon_\sigma$ before the spin normalization.
\end{proof}

\begin{lemma}\label{lem:D-nonfour-spin-normalized-field}
In the setting of Lemma~\ref{lem:D-nonfour-unitary-field-return}, retain its rank-one field notation and the linear comparison of Lemma~\ref{lem:D-nonfour-linear-field-return}. The paired negative-cycle Pin word has return \eqref{eq:D-nonfour-paired-negative-return}. Its actual normalized unitary field operator has the same coefficient ratio as the linear operator, with the indicated $f$th and $fe$th returns and ordered color labels.
\end{lemma}
\begin{proof}
The needed normalization arithmetic keeps its Galois change. Let $f=2^s f_o$, $f_o$ odd, and $f_2=2^s$. For any weight $w$, the source provides $\theta_w\in\mu_{4f_2}$ with
\(\theta_w^f=i^{w(1+z_u)},\;
 \sigma(\theta_w)/\theta_w=\epsilon_\sigma^w.\)
Indeed $v_2(\operatorname{ord}_\ell(p))=s+1$. For $s\geq1$, take a primitive $2^{s+2}$-root $\zeta$ and choose $m$ with $mf_o\equiv w\pmod4$. Then $\theta_w=\zeta^m$ has the required $f$th power. If $v_2(\ell-1)\geq s+2$, its Galois ratio and the reciprocity sign are both $1$. At equality $v_2(\ell-1)=s+1$, both are $(-1)^{wn}$ for an $\ell^n$ coefficient power. For $s=0$ and $p\equiv1\pmod4$, choose $\theta_w\in\mu_4$ with $\theta_w^f=i^w$. For $p\equiv3\pmod4$, take $\theta_w=(-1)^w$. Quadratic reciprocity gives the stated ratio in both cases. The generally moving $\theta_w$ is distinct from a fixed line used later for an ordinary block correction.

For $d=2e$, construct the rank-$2e$ packet inside one Clifford algebra from two equal negative $e$-cycles with unit-norm Pin lifts $u_1,u_2$. Each cycle has determinant $-1$, so both lifts are odd homogeneous. Their supports are orthogonal, and hence $u_1u_2=z_0u_2u_1$. The equal ordered frames and common norm choices give the same $2e$th power in $\langle z_0\rangle$. Put $v_A=u_1u_2$, since $e$ is odd, the Clifford multiplication gives
\refstepcounter{equation}\label{eq:D-nonfour-paired-negative-return}\(v_A^{2e}=z_0^{(2e)(2e-1)/2}u_1^{2e}u_2^{2e}=z_0.\)
The common prime-field normalization sign of $u_1,u_2$ cancels in the product $v_A$. Their equal norm and boundary choices place $v_A$ in the actual spin kernel. The two lifts describe the return of one packet, rather than two independent primary defect coordinates.

In the unitary Lang frame, $v_A^e$ and $w_0$ implement the same return and circle restoration. Their color operators therefore differ by a scalar. Write $\rho(v_A^e)=\kappa_A\rho(w_0)$. Since $\rho(z_0)=-I$, the return in \eqref{eq:D-nonfour-paired-negative-return} yields $\kappa_A^2=-\eta_{Q'}(-1)$, and hence $\kappa_A=\pm i^{1+z_u}$. Retain the sign determined by the chosen orientation. As $e$ is odd, taking an $e$th root on $\mu_4$ is unique. The preceding arithmetic then gives $\theta\in\mu_{4f_2}$ with $\theta^{fe}=\kappa_A^{-1}$ and $\sigma(\theta)/\theta=\epsilon_\sigma$. Thus $C'_u=\theta C_u$ has $(C'_u)^{fe}=\rho(v_A^{-e})$ and field comparison $\epsilon_\sigma$. A remaining $\mu_e$ return discrepancy is absorbed by the same cyclic inertia extension on both sides, with simultaneous relative-label change. These roots are fixed. The $f$th return is thereby determined by the actual word, without prescribing the orientation sign.

The corrected linear and unitary color operators have the same coefficient ratio $\epsilon_\sigma$, while retaining their actual returns, namely $J$ in the linear packet and the paired negative-cycle word in the unitary packet. For $w$ packets, tensor their cyclic color extensions and the equal-color place maps. Since each packet has rank $2e$, its Clifford place-swap correction is $1$. The cyclic central carries remain. As $e$ is odd, the active field ratio is $l_A=\epsilon_\sigma^w=\epsilon_\sigma^{ew}$. The ordered hook quotient retains its $\mu_{2e}$-colors and rational Specht models, together with the original marked row labels.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-two-mod-four-base}
For the exchanged $I$ system with $d=2e$ and $e$ odd, use the packet field comparison of Lemma~\ref{lem:D-nonfour-spin-normalized-field}. The original plane-hook and graded Pin models have matching global and source factors and mixed functions at $t=1$. The marked Brauer pair and odd-field origin extend this comparison to the full ordinary inertia and its indicated coefficient fibers.
\end{lemma}
\begin{proof}
Hook removal preserves symbol defect, so the global and core symbols have $a=a_0+ew$ and the same half-defect $h$. Start their ordinary plane-hook chains at the same oriented cuspidal endpoint with one normalization $\alpha_0$. It need not be coefficient-fixed. It is common and cancels. If its field ratio is $l_0$ and rank is $a_*$, the two chains give
\(l_G=l_0\epsilon_\sigma^{a-a_*},\;
 l_R=l_0\epsilon_\sigma^{a_0-a_*},\;
 l_G/l_R=\epsilon_\sigma^{ew}=l_A.\)
The common endpoint factor $l_0$ cancels in this relative comparison, without requiring its own normalization to be fixed. For $h=0$, retain the split torus and the marked $I(2,2)$ incidence family. If both symbols are degenerate, their paired boxes use the same volume operator and coefficient. If only the core is degenerate, the incidence permutation is retained in the common parent. These ordinary hooks identify characteristic-zero matrices. The block relation follows from the marked canonical-source concentration proved below, after the same ordinary hook operators are identified in the positive-Levi factorization.

In the graded parent, let $R(xy)=R_A(x)U_A^{a_R(y)}\otimes R_R(y)$, and impose both the parity kernel and the Frobenius-boundary kernel. Since an $e$-hook preserves half-defect, the active form parity is $0$ and the residual form parity equals the global one. Use the same finite section on both sides. Its linear returns are the actual Clifford products, while $C$ or $C'_u$ supplies the corresponding field conjugations and powers. The resulting packet/core signs are those of the displayed graded multiplication. The Spin Lang transport retains the common finite action image and the return $b^{4f}=v^{-4}$. Its rational even correction has the specified trivial coefficient line. Under these identifications, the field-linear cross-relations and comparison cochains agree on the common model.

Set $D=b^fv$, $S=R(D)$ and $U=i^{2a}R(\omega)$. The common commutant is spanned by $1,S,U,SU$, with $S^2=U^2=1$ and $SU=(-1)^hUS$. When $S$ and $U$ commute, restrict both sides to the same joint idempotent. Otherwise retain the common $\operatorname{Mat}_2$ coefficient $E$ and take its centralizer on each side, preserving multiplicities. The diagonal and graph restorers act by $D\mapsto\omega^{-1}D$ and $\omega\mapsto z_0\omega$, respectively. Use the same $E$-implementer on the transported color and row family before taking the combined stabilizer. This yields the common-factor and mixed-function comparison in the $t=1$ model.

The Jordan block anchor and faithful primitive Clifford system locate the corresponding base blocks with the same marked Brauer pair. If the commutant is $\operatorname{Mat}_2$, the regular restriction is isotypic and retains its multiplicity and common coefficient $E$. In the commuting case, fix the full rational center first. The remaining $S$-labels have the same Brauer partition on both sides. At most one common rational flip aligns these labels, after which the regular orbit transports them together. On an odd cyclic field axis, take contragredient followed by a proper diagonal restorer of the regular orbit and defect pair. Its action is affine inversion on the odd extension and covering-block torsors, giving a unique fixed extension and a unique stable cover.

Let $C_b$ be an odd cyclic $\ell'$ Dade field layer. The primitive-color order calculation gives $\gcd(|C_b|,2e)=1$. An odd prime dividing both orders would increase the relevant prime part of $\operatorname{ord}_\ell(q_0)$ under $q=q_0^{r^v}$, contrary to the required rotation order $2e$. Thus the actual rotation and two-primary boundary admit unique $|C_b|$th roots. The global rational opposite-plane maps and the core use the same preferred star extension, with the active action internalized by these roots. Since $\theta$ has two-primary order, it adds no odd quotient line. The relative labels share the source cover without requiring each label to be real. The cyclic class-sum criterion anchors this raw pair on the odd field axis. For $w=0$, use the defect-zero identity pair.

For $d=2e$, the faithful effective outer image is the abelian split or actual twisted image described above. Its two-exponent is at most $2f_2$, while $2f_2\mid\operatorname{ord}_\ell(p)\mid\ell-1$. Apply \cite[Theorem 2.1]{TangFurtherAM} to the same ordinary witness and marked defect group $D$. With the odd anchor, the difference line may be chosen of two-power order, dividing $2f_2$. It is fixed under the relevant coefficient action and the combined actors on the abelian image. This correction preserves the original factor, mixed comparison and actual returns. The integral class-fiber argument then treats the ordinary intermediate groups and coefficients, and the source composition reaches the actual $N_X(D)$.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-two-mod-four-primary}
In the setting of Lemma~\ref{lem:D-exchanged-two-mod-four-base}, every indicated height-zero primary parameter $u$ has the stated unitary factors and exchanged residual, with the same marked defect data. The actual-return Euler construction and the transported star-fixed block origin give the corresponding mixed and ordinary coefficient comparison on the natural frame.
\end{lemma}
\begin{proof}
For a height-zero primary parameter $u$, retain the actual $D,Q,L$ and core $\kappa$. Its odd natural lift has no $-1$ eigenvalue, and $C(u)=K_u^*$ is a connected Levi with $C(su)\leq C(u)$. A nonzero $q$-orbit $\Omega$ has length $2e$, with inversion at $q^e$ and equal multiplicities in the exchanged sign spaces. Thus its multiplicity factor is $\mathrm{GU}_{2m_\Omega}(q^e)$. The inherited two-cycle semisimple color has connected centralizer $\mathrm{GL}_{m_\Omega}(q^{2e})$ in its actual rational form. This factor uses the general unitary semisimple block system, with its determinant-circle and Clifford norm relations. The residual $1$-space carries a smaller exchanged $I$ and the $t=1$ system already constructed there. If it is empty, use the identity factor. The ranks and weights are $a=a_1+e\sum_\Omega m_\Omega$, $w=w_0+\sum_\Omega m_\Omega$ and $a_1=a_0+ew_0$. The height-zero equality $v_\ell(\bigl(\lvert W\rvert/\lvert W_u\rvert\bigr))+v_\ell(\eta(1))=0$ retains the marked defect data and core. All factors are assembled in the actual central-isogeny coset and norm kernel, including their central $2$-relations.

Tensor the residual and semisimple factor systems with the same $\ell$-primary line on its marked $\ell'$ inertia. The actual-return Euler/Hom construction uses $\psi^r=K_{s_0}F$ with $s_0=a^r$. If the twisted residual $1$-space is nonzero, take its improper graph restorer with zero cocharacter component there. When that space is absent, the $\mathrm{GU}$ and $\mathrm{GL}$ centralizer factors are proper, so an improper graph element cannot restore the $u$-class. The exact odd Steinberg-root model applies. On the $r$-fold product, use the cyclic operator $\tau$ with last coordinate $K_{s_0}x_0$. Then $\mathcal F=\tau^{-1}\operatorname{diag}(\psi)$ satisfies $\mathcal F^r=\operatorname{diag}(F)$. This product retains the odd unitary steps, their squares and the inner and norm returns. Its virtual multiplicity determinant preserves the preassigned Levi extension and mixed comparison, virtual multiplicity $1$ does not require the cohomology itself to be one-dimensional. Source induction uses the same cosets and primitive Clifford coefficient.

For the upper block origin, use the Jordan distribution for $su$ with the same source Brauer pair. Let $\sigma_\ell$ fix the $\ell'$-roots and invert the $\ell$-power roots, and let $\kappa_0$ be complex conjugation followed by $\sigma_\ell^{-1}$. Thus $\kappa_0$ fixes the primary line and inverts the $\ell'$-parameter. A proper restorer of the same $u$-frame gives a star action by affine inversion on the odd extension torsor. The residual and semisimple factors use its same fixed extension, and the rational Euler determinant transports it to the global model. The common active/core grading marks the corresponding star-stable source cover. The odd extension is thus fixed at both endpoints by the same star action. The two-mod-four fixed-root correction consequently applies to the coefficient fibres for $u$, preserving that ordinary extension. The remaining field $\ell$-quotient is treated only after its normal-layer Clifford identities. The chain retains its usual-cover natural-frame scope.
\end{proof}

\begin{proposition}
For $d=2e$ with $e$ odd, the rank-$2e$ packet and its plane-hook chains give equal global and source factors, field comparisons and ordinary block anchors. The construction includes every marked primary parameter and retains the faithful spin-kernel scalar and actual Pin returns.
\end{proposition}
\begin{proof}
The rank-one linear and unitary field returns are given by Lemmas~\ref{lem:D-nonfour-linear-field-return} and~\ref{lem:D-nonfour-unitary-field-return}. Lemma~\ref{lem:D-nonfour-spin-normalized-field} matches their normalized coefficient ratios and actual Pin returns. Lemma~\ref{lem:D-exchanged-two-mod-four-base} supplies the marked $t=1$ comparison, and Lemma~\ref{lem:D-exchanged-two-mod-four-primary} extends it to the indicated primary parameters on the same defect frame.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-positive-field-base}
For odd $d=e$ in the exchanged $I$ system, the positive field layer centralizes the marked primary and defect bases after the actual odd-order spin-cycle correction. If $r$ is the unique odd-order spin lift of the positive $d$-cycle, the packet and residual Pin operators retain the separate returns and common scalar described below.
\end{lemma}
\begin{proof}
Let now $d=e$ be odd. Write $f=2^s f_o$ with $f_o$ odd and $h=v_2(\operatorname{ord}_\ell(p))\leq s$. Put $m=2^{s-h}$ and $q_1=p^{f_o2^h}$, so $q=q_1^m$. The order of $q_1$ modulo $\ell$ is odd, and raising $q_1$ to the $2$-power $m$ preserves that order. Hence $\operatorname{ord}_\ell(q_1)=d$. For $A=v_\ell(q^d-1)$, lifting the exponent gives $v_\ell(q_1^{dm}-1)=v_\ell(q_1^d-1)$, whence $\operatorname{ord}_{\ell^A}(q_1)=d$. Choose $t$ with $mt\equiv1\pmod d$. Then $q_1\equiv q^t\pmod{\ell^A}$, so the same rotation restores every primary coordinate of $Q$. For $d=1$, take the rotation to be the identity.

The two equal positive $d$-cycles in a rank-$2d$ packet have an even $q$-rotation of odd order $d$. Its inverse image in the central $2$-cover has a unique odd-order spin lift $r$, with $r^d=1$. The prime-field action fixes this lift. Let $\Psi_1$ be the $q_1$-field, and set $a^+=r^{-t}\Psi_1$. The preceding congruence shows that $a^+$ centralizes all of $Q$. Since $r$ is prime-field fixed and $tm\equiv1\pmod d$, its actual return is $(a^+)^m=r^{-1}F_q$. In the twisted frame, $F_q$ is the original inner word. Its active spin-base action is $\operatorname{Int}(r)$, which cancels in this return. The residual core return remains. Equal packets use the same period and disjoint even lifts, so their product introduces no extra Clifford sign.

The cancellation on the spin base does not remove the boundary operator in the extended Pin parent. Its active representation can have $A_A^m=S_A$ with $S_A^2=1$, while the core retains $A_R^m=S_R$. Keep these operators and the linear-color return $C^{fd}=J$ until they cancel in the common Hom comparison. In twisted type, the positive subgroup is the full preimage in the actual $C_{2f}$, including the graph return on a nonzero negative core. The active positive packets do not absorb this core. The resulting quotient satisfies $\exp(Y/J^+)\mid2^{\max(1,h)}\mid\ell-1$. This root bound alone does not establish the ordinary block identity on $J^+$.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-positive-concentration}
For the positive-layer block step, use the following central-defect formulation of the Brauer-pair concentration argument in \cite[Proposition 7.11]{RuhstorferSchaefferFryUnipotent}, with its additional hypotheses made explicit. Let $G$ be connected reductive with simply connected derived group, and let $\ell$ be odd and good. Take the rational Levi $L=C_G(Q)$ and a central-defect block $b_L$ of defect $Q$, with canonical character $\lambda$ satisfying $Q\leq\ker\lambda$. Realize the disconnected positive extension algebraically as $\widehat G$ with abelian prime-to-$p\ell$ component group. Assume a stable parabolic has Levi $\widehat L=C_{\widehat G}(Q)$ and $\widehat G^F=G^F\widehat L^F$. The stable core has a chosen genuine normalizer extension $\widehat\lambda$. Its source layer is Dade-full, and restriction identifies the corresponding Brauer-character spaces. These assumptions are part of the present non-unipotent application and are not asserted by the cited unipotent proposition alone.

In addition, take the complete coherent $\ell'$-semisimple lattice $\mathcal S$, preserved by generalized restriction, with its canonical source slice
\refstepcounter{equation}\label{eq:D-exchanged-canonical-column}\(\operatorname{Irr}(b_{\widehat L})\cap\mathcal S(\widehat L)
                         =\{\widehat\lambda\}.\)
Assume that generalized decomposition is compatible with induction and restriction in $\widehat G$, $\widehat L$ and the proper centralizers $C_{\widehat G}(x)$ for $x\in Q\setminus Z(G)$. In each such centralizer retain $\widehat L$ as a Levi of the corresponding parabolic, and use the same induction hypothesis there. The component group, finite factor-cover center and actual field return belong to this algebraic model. These are the hypotheses of the concentration argument. In the application below, the cyclic product with its actual last-coordinate return realizes the positive field as an algebraic component action. The positive-Levi factorization supplies the prescribed extension and its nonzero canonical-source coefficient.

Under these hypotheses, each constituent of $R_{\widehat L}^{\widehat G}(\widehat\lambda)$ in $\mathcal S(\widehat G)$ belongs to the block marked by $(Q,b_{\widehat L})$.
\end{lemma}
\begin{proof}
Under these hypotheses, every constituent of $R_{\widehat L}^{\widehat G}(\widehat\lambda)$ in $\mathcal S(\widehat G)$ belongs to the block marked by $(Q,b_{\widehat L})$. For such a constituent $\widehat\chi$, let $n_\chi=\langle\widehat\chi,R_{\widehat L}^{\widehat G}(\widehat\lambda)\rangle\ne0$. The coherent restriction and \eqref{eq:D-exchanged-canonical-column} leave only the canonical column, so
\(b_{\widehat L}d_1({}^*R_{\widehat L}^{\widehat G}(\widehat\chi))
                  =n_\chi d_1(\widehat\lambda)\ne0.\)
If $G=L$, the marked-block conclusion is immediate. Otherwise choose $x\in Q\setminus Z(G)$ and let $b_{C}$ be the block of $C_{\widehat G}(x)$ containing the relevant induced constituents. The induction hypothesis gives $(Q,b_{\widehat L})$ as a Brauer pair of $b_C$, while the decomposition compatibility and the nonzero expression above give $b_Cd_x(\widehat\chi)\ne0$. Brauer's second main theorem puts $(1,b(\widehat\chi))$ below $(\langle x\rangle,b_C)$. Transitivity of Brauer pairs then places $(Q,b_{\widehat L})$ under $b(\widehat\chi)$, which determines the marked block. This argument uses the stated canonical-column and centralizer hypotheses for the non-unipotent parameter.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-positive-coefficient-test}
Let $Y/N=C_m$ be the positive ordinary quotient with $a^m=s_0\in N$ and the common scalar witness included in $N$. For the canonical induction virtual representation $V$ and a prescribed extension $\widehat\chi$, the virtual multiplicity space has the $C_m$-action and coefficient identity below. If the concentration and Dade-full hypotheses leave one nonzero coefficient, the prescribed raw coefficient is nonzero exactly under the stated trivial-line condition.
\end{lemma}
\begin{proof}
Let the positive ordinary quotient be $Y/N=C_m$, with $a^m=s_0\in N$ and the common scalar witness included in $N$. For the canonical induction virtual representation $V$ and prescribed extension $\widehat\chi$, put $\Omega_\chi=\operatorname{Hom}_N(V_{\widehat\chi},V)$, interpreted additively for virtual modules. The action of $a$ sends $T$ to $V(a)T\widehat\chi(a)^{-1}$. Its $m$th power sends $T$ to $V(s_0)T\widehat\chi(s_0)^{-1}=T$, since $T$ intertwines $N$. Thus $\Omega_\chi$ is a virtual $C_m$-module, although the parent operators $J$ and $S_A$ need not be $1$.

If $n_k$ is the coefficient of $\widehat\chi$ twisted by the line $aN\mapsto\zeta_m^k$, the exact coefficient identity is
\(\omega_\chi(a^j)=\sum_k n_k\zeta_m^{kj},\;
 n_k=\frac1m\sum_{j=0}^{m-1}\omega_\chi(a^j)\zeta_m^{-kj}.\)
The base multiplicity gives only $\sum_kn_k=\omega_\chi(1)$, whereas the prescribed raw extension requires $n_0\ne0$. If the concentration and Dade-full assumptions show that just one $n_k$ is nonzero, write $\Omega_\chi=n_\chi\beta_\chi$ for a linear character $\beta_\chi$ of $C_m$. Then $n_0\ne0$ is equivalent to $\beta_\chi(a)=1$, or $\omega_\chi(a)=n_\chi$. A common mixed function makes a possible $\beta_\chi$ fixed, but does not by itself make it trivial. The ordinary rational Levi construction below addresses the action on this particular multiplicity space.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-positive-ordinary-Levi}
In the setting of Lemma~\ref{lem:D-exchanged-positive-field-base}, the active packets define a rational totally singular subspace $W_A$ of dimension $2dw$, the rational positive Levi $M_+$ and the prescribed-extension transitivity \eqref{eq:D-exchanged-positive-Levi-transitivity}. The inner type-$A$ induction retains the actual quadratic color operator and the stated field return.
\end{lemma}
\begin{proof}
For odd $d$, each natural primary packet has a pair of reciprocal $q$-orbits, each of multiplicity two. Choose one orbit side to obtain a rational totally singular space of dimension $2d$, paired with its dual. Summing the $w$ active packets gives $W_A$ of dimension $2dw$. Its stabilizer has an ordinary rational Levi with natural quotient $\mathrm{GL}_{2dw}(q)\times\mathrm{SO}(V_R)$. Let $M_+$ be the actual spin central-product and norm model. The same primary base $Q$ acts on $W_A$ and its dual through reciprocal eigenvalues. The restored positive field acts on the selected orbit by a power of $q$, so it preserves the parabolic and Levi. A twisted graph return stays on the negative residual core. If that core is absent, the faithful split central character excludes graph. The original $L=C_X(Q)$ lies in $M_+$, and the chosen positive extensions have the transitivity relation
\refstepcounter{equation}\label{eq:D-exchanged-positive-Levi-transitivity}\(R_{\widehat L}^{\widehat X}(\widehat\lambda)
 =R_{\widehat M_+}^{\widehat X}
                    (R_{\widehat L}^{\widehat M_+}(\widehat\lambda)).\)
The outer arrow is ordinary Harish--Chandra induction, while the nonsplit $d$-cycle geometry remains in the general-linear factor of the inner arrow. Both sides of \eqref{eq:D-exchanged-positive-Levi-transitivity} use the same chosen extension and actual return.

In the general-linear factor, the quadratic two-cycle semisimple centralizer is $\mathrm{GL}_{dw}(q^2)$, with torus source $\mathrm{GL}_1(q^{2d})^w$. Factor its induction through the ordinary rational Levi $\mathrm{GL}_d(q^2)^w$. Each factor first uses the type-$A$ Coxeter induction from $\mathrm{GL}_1(q^{2d})$, followed by ordinary Harish--Chandra induction. The fixed type-$A$ field, Whittaker and Harish--Chandra models use the preassigned rank-two color operator $C=J^kB$ and its return $C^{fd}=J$. Both factors therefore retain the quadratic colour and its actual norm boundary in this ordinary induction model.

The prescribed-extension Jordan/Euler construction in this general-linear setting must retain the same product-variety return. The prescribed type-$A$ extension comparison gives the inner extended-character identity
\(R_{\widehat L}^{\widehat M_+}(\widehat\lambda)
              =\sum_\nu c_\nu(\widehat\pi_\nu\otimes\widehat\rho_\kappa),\)
Here $c_\nu$ are the signed base coefficients, $\widehat\pi_\nu$ are the preferred type-$A$ extensions, and $\widehat\rho_\kappa$ is the chosen core extension. The identity requires the concrete canonical models and their operator comparison, an equivariant character bijection alone does not identify these extensions.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-positive-raw-coefficient}
In the setting of Lemmas~\ref{lem:D-exchanged-positive-coefficient-test} and~\ref{lem:D-exchanged-positive-ordinary-Levi}, the two ordinary induction paths select the same raw extension with its actual field operator. The prescribed raw coefficient is nonzero and satisfies \eqref{eq:D-exchanged-positive-raw-coefficient}, with the indicated virtual signs and source returns.
\end{lemma}
\begin{proof}
Hook removal preserves the ordinary cuspidal support. Choose the same oriented endpoint $\tau_*$ and field normalization for the global and intermediate factors. The coset-function operator of \cite[Proposition 4.9]{Feitdraft} is $(Af)(g)=A_*(f(a^{-1}g))$. In its stated ordinary Harish--Chandra setting, $A$ fixes the standard Hecke endomorphisms. The relative simple coefficient can therefore carry the identity action while retaining the base multiplicities. Replacing $a$ by the restored positive word adds the inner matrix from $M_+$ within the same coset model. The passage to the present raw extensions also requires the same endpoint and rank-one operator $C$ on both paths.

For a noncuspidal intermediate character, first induce from $\tau_*$ and cut the same preferred Hecke summand. The extension comparison, together with ordinary transitivity, gives
\(R_{\widehat M_+}^{\widehat X}
       (\widehat\pi_\nu\otimes\widehat\rho_\kappa)
                  =\sum_\chi m_{\chi,\nu}\widehat\chi_{\mathrm{raw}},\)
with the base multiplicities $m_{\chi,\nu}$. The plane-hook raw model and this coset model use the same endpoint,
rank-one $C$ and induced-function action. More explicitly, fix the
ordinary cuspidal endpoint $\tau_*$ and its field operator $A_*$.
On the single induced-function module use
$(Af)(g)=A_*(f(a^{-1}g))$, as in
\cite[Proposition 4.9]{Feitdraft}. This operator fixes the standard
relative Hecke operators. Its action on each chosen simple
multiplicity coefficient is therefore the identity, with the
endpoint normalization already fixed. For the restored positive
actor $r^{-t}a$, the matrix of $r\in M_+$ is taken on this same
module. It does not introduce a second normalization. Inner
type-$A$ induction and outer ordinary induction select idempotents
in the corresponding nested Hecke algebras of this module.
Associativity of their induction identifies the resulting summand
with the original plane-hook summand, together with its operator
$A$. Thus the two paths give the same extension, rather than only
the same restriction to $X$. In particular no independent field
line occurs. In a degenerate family, retain the marked $I(2,2)$ incidence and its common matrix coefficient before taking a primitive corner.

Substituting these prescribed extensions into \eqref{eq:D-exchanged-positive-Levi-transitivity} gives the operator-preserving identity
\allowbreak{}\refstepcounter{equation}\label{eq:D-exchanged-positive-raw-coefficient}\(R_{\widehat L}^{\widehat X}(\widehat\lambda)
           =\sum_\chi n_\chi\widehat\chi_{\mathrm{raw}},\allowbreak{}
 \; n_\chi=\sum_\nu c_\nu m_{\chi,\allowbreak{}\nu}
                  =\langle\chi,\allowbreak{}R_L^X(\lambda)\rangle\ne0.\)
Under this operator-level identity, there are no nontrivial field-line twists and $\Omega_\chi=n_\chi\,1$, so $\omega_\chi(a)=n_\chi$. The virtual signs in $n_\chi$ are retained. The $J,S$ and endpoint returns cancel in the same Hom after the common actual words have been kept. This proves the required nonzero coefficient for the prescribed raw extension, including its field phase.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-positive-marked-blocks}
In the setting of Lemmas~\ref{lem:D-exchanged-positive-concentration} and~\ref{lem:D-exchanged-positive-raw-coefficient}, the specified norm source and positive-field algebraic model satisfy the stated concentration hypotheses. The raw global and source extensions therefore lie in the marked Brauer-corresponding covers, and the described mixed-fixed correction gives the ordinary coefficient comparison on the full inertia.
\end{lemma}
\begin{proof}
In the source corner, the color and residual core are defect zero after removing the primary coordinates. The integral model is the actual norm corner of $\mathcal OQ\otimes\operatorname{Mat}_r(\mathcal O)$, and its canonical $\lambda$ kills $Q$. The other ordinary characters differ by primary central lines. These change the semisimple $\ell$-part and lie outside the coherent $\ell'$ slice. This gives the column in \eqref{eq:D-exchanged-canonical-column} for the chosen corner. Its extension retains the color, Young tensor and core operators, while the algebraic field model retains the last-coordinate return. To identify this algebraic model with the prescribed extension, factor the induction through the ordinary positive Levi as below. The inner type-$A$ field model retains $C^{fd}=J$, and the outer Harish--Chandra operator preserves the same endpoint and Hecke summand. Equation~\eqref{eq:D-exchanged-positive-raw-coefficient} then identifies the raw extension on that summand.

The normalizer extension of the canonical source uses its cyclic color extensions, equal-color Young tensor maps and original core operator. Even rank-$2d$ packets give no extra permutation Clifford factor. In the specified common scalar fiber, the central-product and norm kernel acts as $1$, retaining the faithful central scalar. The restored field centralizes $Q$ and the canonical column is \eqref{eq:D-exchanged-canonical-column}. These are genuine normalizer extensions. The cyclic color,
Young permutation and core operators satisfy the actual
central-product relations, and the shared scalar makes the Norm
kernel act trivially. To apply concentration, realize the positive
field layer by the cyclic product of \cite[Lemma 4.20]{Feitdraft},
with its final coordinate $K_{s_0}$. The stable subspace $W_A$
gives a stable ordinary parabolic. On the source corner the block
algebra is the central-defect algebra of $Q$ tensored with the
color/core matrix algebra. Its other ordinary characters differ
by nontrivial $\ell$-primary lines, so its coherent $\ell'$ slice
is precisely \eqref{eq:D-exchanged-canonical-column}. The
pointwise-$Q$ layer is Dade-full and uses the chosen genuine
extension. Generalized decomposition and induction on this cyclic
product are the tensor and fixed-coordinate versions of the
connected formulas. The inner last-coordinate return conjugates
both sides by the same element. Centralizing $x\in Q$ gives the
same product construction on its proper centralizer. Thus the
compatibilities used in the preceding centralizer-rank argument
hold on these specified varieties, with the same canonical
column and the same Brauer pair. Applying that argument to
\eqref{eq:D-exchanged-positive-raw-coefficient} places the raw
global extension in the cover marked by $\widehat\lambda$.
The source extension uses that very $\widehat\lambda$ and the
same relative-label coefficient, and hence lies in its Brauer
partner.

Combine the odd and positive primary layers using the same core and color normalization, and retain the boundary in their common scalar cover. For the remaining large two-field range, put $t_\ell=v_2(\ell-1)$ and take the positive subgroup at threshold $2^{t_\ell}$, with its complete twisted preimage when needed. Since $h\leq t_\ell$, its action on the primary base is still an odd rotation. Include the full linear diagonal layer and action-centralizer in the prescribed normal group $J^+$. Its outer quotient is abelian of exponent dividing $2^{t_\ell}$. The block identity established from \eqref{eq:D-exchanged-positive-raw-coefficient} applies on this prescribed layer to these marked extensions, retaining the same positive Levi and canonical column.

Apply \cite[Corollary 2.2]{TangFurtherAM} to that normal-layer identity and the extension identifications in \eqref{eq:D-exchanged-positive-raw-coefficient}. Its full correction is trivial on $J^+$ and fixed by the bound $2^{t_\ell}\mid\ell-1$. It preserves the raw factor, mixed function and scalars. The integral fiber argument treats the intermediate groups and inverse-factor modules. In the split range $s\leq t_\ell$, or the twisted range $s+1\leq t_\ell$, the full effective two-exponent already divides $\ell-1$. There the odd anchor and abelian correction give the same conclusion without the additional positive-layer calculation. The remaining range uses the operator comparison \eqref{eq:D-exchanged-positive-raw-coefficient} and its canonical-column block comparison.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-positive-primary-blocks}
In the setting of Lemma~\ref{lem:D-exchanged-positive-marked-blocks}, the same positive Levi and canonical source coefficient give the marked block comparison for every indicated height-zero primary parameter $u$, with the original defect, field returns and Clifford fibers retained.
\end{lemma}
\begin{proof}
For the odd-period block, keep the original $D,Q,L,\kappa$ and the positive Levi $M_+$ constructed from $Q$. Take a height-zero $u$ in defect-adapted coordinates, with the same Sylow subgroup in its relative inertia. Its full dual centralizer $K_u^*=C(u)$ determines an actual Levi $K_u$ containing $L$. Each nonzero reciprocal orbit pair contributes $\mathrm{GL}_{2m_\Omega}(q^d)$, with quadratic two-cycle color and centralizer $\mathrm{GL}_{m_\Omega}(q^{2d})$. The zero color gives a smaller exchanged $I$, using the preceding $t=1$ system with its stated conditions. The ranks and weights satisfy $a=a_1+d\sum_\Omega m_\Omega$, $w=w_0+\sum_\Omega m_\Omega$ and $a_1=a_0+dw_0$. The central $2$-relations, rational-isogeny cosets and norm maps for $M_+,K_u,L$ are retained in one frame.

Let $\lambda_u=(\tau_u|_L)\lambda$, with the unique primary extension of $\tau_u$ on the marked ordinary $\ell'$ inertia. Choose the compatible induction paths through $M_+\cap K_u$. Their actual transitivity is
\refstepcounter{equation}\label{eq:D-exchanged-positive-allu-paths}\(R_{\widehat K_u}^{\widehat X}
       (\widehat\tau_u R_{\widehat L}^{\widehat K_u}(\widehat\lambda))
 =R_{\widehat L}^{\widehat X}(\widehat\lambda_u)
 =R_{\widehat M_+}^{\widehat X}
                 (R_{\widehat L}^{\widehat M_+}(\widehat\lambda_u)).\)
The nested induction paths use the cyclic-product model with the same last-coordinate return $a^r=s_0$. Hence the transitivity identity \eqref{eq:D-exchanged-positive-allu-paths} retains that return on the extended models. On the right, the type-$A$ whole-block canonical system treats the primary semisimple labels, and the outer ordinary Harish--Chandra summands retain the coset action. On the left, the full-centralizer containment gives the signed ordinary Jordan isometry. The prescribed-extension Euler determinant is taken on this same composite induced-function module. The operator identification used in \eqref{eq:D-exchanged-positive-raw-coefficient} therefore selects the raw global extension along the ordinary Harish--Chandra path without an extra field line. The characteristic-zero $u$-series is retained until the subsequent decomposition comparison.

The primary line has $d_1\widehat\tau_u=1$, so $d_1\widehat\lambda_u=d_1\widehat\lambda$. In the complete marked primary family, the source coefficient has $\ell$-adic valuation $v_\ell(\bigl(\lvert W\rvert/\lvert W_u\rvert\bigr))+v_\ell(\eta(1))=0$. The restoring cosets contribute $\bigl(\lvert W\rvert/\lvert W_u\rvert\bigr)$, while the relative multiplicity contributes $\eta(1)$. The common two-primary constituent projector or matrix coefficient is an $\ell$-adic unit. Keep the marked rational series and its fixed induction sign when taking this column. The prescribed-path identity \eqref{eq:D-exchanged-positive-allu-paths} uses the same induced-function operator just identified. The nonzero canonical column therefore carries the Brauer-pair centralizer argument to the positive upper cover. The source uses the same $\widehat\lambda,\widehat\tau_u,\eta$, so it selects the corresponding cover.

The partial-dual odd-field anchor fixes $u$ and uses the same canonical origin. With this positive-cover comparison, combine the odd and positive layers in the common factor cover and take the fixed quotient-line correction trivial on $J^+$. This retains the primitive $S,U$ and matrix coefficient data, the actual endpoint roots and faithful central values. The integral class-fiber argument then transports the ordinary coefficients and intermediate groups with the exact common center quotient. The source composition uses the nonlinear whole-source pair to reach the actual $N_X(D)$.
\end{proof}

\begin{proposition}
For odd $d=e$, the positive field layer constructed below centralizes the primary base with its actual rotation return. The canonical source coefficient and positive-Levi transitivity give the block relation on all primary colours, combining this with the odd-field anchor yields the full ordinary and mixed relation at $N_X(D)$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-exchanged-positive-field-base} gives the actual positive field layer. Lemmas~\ref{lem:D-exchanged-positive-concentration}, \ref{lem:D-exchanged-positive-coefficient-test}, \ref{lem:D-exchanged-positive-ordinary-Levi} and~\ref{lem:D-exchanged-positive-raw-coefficient} supply the concentration and prescribed raw coefficient, with their stated hypotheses. Lemmas~\ref{lem:D-exchanged-positive-marked-blocks} and~\ref{lem:D-exchanged-positive-primary-blocks} then give the marked block relation and its primary-parameter extension.

The separately rational and exchanged-sign constructions give the source correspondence for the $I$ family at odd nondefining primes, arbitrary cores and weights, and all primary parameters in the usual-cover natural-frame range. The coherent-series and canonical-source comparisons use the same marked Brauer pair, and \eqref{eq:D-exchanged-positive-raw-coefficient} and \eqref{eq:D-exchanged-positive-allu-paths} identify the prescribed extensions. The $Q$ and $U$ semisimple families, their proper-Levi transport, the prime-two material and full triality are treated separately in the orthogonal chain.
\end{proof}

\section{The exchanged $Q$-block case}\label{sec:D-exchanged-Q}

\begin{proposition}
For $Q(a,c)$ with $a,c\geq1$, the rational frame and ordered complete labels retain the actual relation $g^2=k^{c\bmod2}$. The component operators transport the primitive $C_4$ or $C_2^2$ constituent projectors with their central returns under the combined ordinary and coefficient action.
\end{proposition}
\begin{proof}
For $Q(a,c)$ with $a,c\geq1$, the natural lift has spectrum $1^{2a},(-1)^{2a},i^c,(-i)^c$, where $2a+c=n$. Use the proper representatives $k,g,d_0$ of \cite[Sections 7.16--7.22]{Feitdraft}, with their relations
\(k^2=1,\; kg=gk,\; g^2=k^{c\bmod2},\;
 d_0kd_0^{-1}=k,\; d_0gd_0^{-1}=kg.\)
The word $g$ exchanges the two orthogonal sign spaces and the two quartic packets. For odd $c$, its representative includes the improper correction on one sign space, and $g^2=k$ in the component group. Consequently the full component is $C_4$ for odd $c$, whereas it is $C_2^2$ for even $c$. The square of $g$ is retained in every extension of this component action.

Write the rational form as $F=k^xg^yd_0^\beta F_0$, where $y=0$ means that the sign spaces are separately rational and $y=1$ means that they are exchanged. The quartic split or unitary choice is included in $F_0$, which fixes $k,g,d_0$. Therefore $F(k)=k$ and $F(g)=k^\beta g$. For $\beta=0$, the full component is rational. For $\beta=1$, its rational part is $\langle k\rangle$. Retain the class bit $x$, orientation and proper marks. In exchanged type the actual component square gives
\[
 (k^xgd_0^\beta)^2\equiv k^{c+\beta}\pmod{C^\circ(s)},
 \; C^\circ(s)^F\text{ has orthogonal factor }D_a^\delta(q^2),
 \;\delta=(-1)^{c+\beta}.
\]
The term $c$ comes from $g^2$ and remains in the exchanged orthogonal type. The quartic multiplicity factor has type $\tau_A=(-1)^{y+(q-1)/2}$ and is $\mathrm{GL}_c^{\tau_A}(q)$. Its quartic discriminant and the bit $\beta$ also enter the ambient form. Thus the residual orthogonal type $\delta$ alone does not determine the full ambient sign.

For exchanged $Q$, put $d=\operatorname{ord}_\ell(q)$ and $e_D=\operatorname{ord}_\ell(q^2)=d/\gcd(d,2)$. The orthogonal core uses $j_D=d/\gcd(d,4)$. It is a hook core for $4\nmid d$ and a cohook core for $4\mid d$. Its rank relation is $a=a_0+j_Dw_D$, with the inherited residual sign. The quartic type-$A$ factor instead uses $e_A=\operatorname{ord}_\ell(\tau_Aq)$ and $c=c_0+e_Aw_A$. Retain the full $e_A$-core, partition and ordered quotient. The ordinary $2$-core used in the staircase and field models is a separate datum. For $y=0$, the two orthogonal spaces use their actual rational $q$-periods.

The complete label retains the ordered orthogonal symbols, cores and degenerate marks. The type-$A$ partition, semisimple color and relative label, and the rational class, component extension and full central character. For odd $c$, the extension operators satisfy $T_g^2=T_k$ with its actual central scalar. In a corner with $T_k=-I$, the eigenvalues of $T_g$ are $\pm i$, and a coefficient automorphism can exchange them. In the faithful exchanged rational-volume frame, the central value is
\[
 \rho(\omega_V)=(-1)^{x+a r_0+c l_2}i^c,
 \; r_0=(q-1)/2\pmod2,\; l_2=(q^2-1)/8\pmod2.
\]
For $\sigma(i)=i^b$, the rational class bit is transported by $x\mapsto x+c(b-1)/2\pmod2$. This transport belongs to the faithful exchanged frame with rational volume. In particular, it does not introduce a rational volume when $\beta=1$, and the separately rational case $y=0$ keeps its own labels.

In the chosen central-character corner, normalize $K$ by the same scalar on both sides, with $K^2=I$. The lift's central return is retained with $K$. Put $r=c\bmod2$ and use the two-coset sum $V\oplus V$ with operators
\(\widetilde K=\operatorname{diag}(K,K),\;
 T=\begin{pmatrix}0&K^r\\I&0\end{pmatrix},\;
 T^2=\widetilde K^r,\; T^4=I.\)
For $r=1$, these matrices give the whole $C_4$ component model. In its $K=-I$ corner, $T$ has eigenvalues $\pm i$, although the full matrix remains defined in the original rational model. For $r=0$, the commuting involutions $\widetilde K,T$ give the $C_2^2$ model. If $g$ moves the base representation, take the complete induced orbit. If it fixes the representation, take the relevant primitive extension corner. The spin boundary and volume commutant, including a possible $\operatorname{Mat}_2$ coefficient, remains in the same parent.

Let $A_a$ be a linear or semilinear base comparison satisfying $A_a\sigma_a(K)A_a^{-1}=u_aK$, with $u_a\in\{\pm1\}$. On the normalized component generators, write the actual action as $\widetilde K\mapsto u_a\widetilde K$ and $T\mapsto v_a\widetilde K^{\epsilon_a}T$, where $\epsilon_a\in\{0,1\}$. Preservation of $T^2=\widetilde K^r$ requires $v_a^2=u_a^r$. Use the same actual scalar $v_a$ on both sides and put $W_a=\operatorname{diag}(A_a,v_aK^{\epsilon_a}A_a)$. Direct multiplication shows that $W_a$ implements both component actions. For instance, the proper reflection $d_0$ has $u_a=v_a=1$ and $\epsilon_a=1$. The composition of general actors retains
\(u_{ab}=u_a\sigma_a(u_b),\;\epsilon_{ab}=\epsilon_a+\epsilon_b\pmod2,
 \; v_{ab}=v_a\sigma_a(v_b)u_a^{\epsilon_b},\)
The original central section return is included in this formula when present, using the same scalar on the two sides. Thus the $v_a$ are chosen coherently on products. The relations $F(g)=k^\beta g$ and $g^2=k^c$, together with quartic duality and determinant correction, specify the matrices in the common graded norm parent of the $I$ and type-$A$ data. If $\beta=1$, the $g$-matrix transports the geometric family without becoming an extra finite rational group element. At odd $\ell$, the primitive $C_4$ and $C_2^2$ projectors are integral. Transport the entire family before taking the combined stabilizer of an individual constituent.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-Q-four-graded-model}
For the faithful exchanged $Q$ family with $d=4j$, retain the orthogonal $j$-cocore, partition $4j$-core and their full ordered quotient data. The global and source field factors agree with the graded boundary and volume operators, their primitive commutant projectors and the actual inversion and graph restorers described below.
\end{lemma}
\begin{proof}
Now let $d=4j$ in the faithful exchanged case. Both quartic rational types have $e_A=4j$. Take the orthogonal $j$-cocore $\kappa_D$ and the partition $4j$-core $\kappa_A$, with $a=a_0+jw_D$ and $c=c_0+4jw_A$. Removing a $4j$-hook preserves the ordinary two-runner charges, so $\operatorname{core}_2(\lambda)=\operatorname{core}_2(\kappa_A)$. With $b_2(\lambda)=(c-|\operatorname{core}_2\lambda|)/2$, the change in $b_2$ is $2jw_A$. Consequently the ordinary plane and staircase exponent difference is
\((a+b_2(\lambda))-(a_0+b_2(\kappa_A))=jw_D+2jw_A.\)
The orthogonal active factor supplies $\epsilon_\sigma^{jw_D}$, while the quartic domino factor supplies $\epsilon_\sigma^{2jw_A}=1$. Both comparisons retain their common endpoint roots and ordinary $2$-core marks. The partition $4j$-core $\kappa_A$ remains the separate block label.

The fixed-root bound \eqref{eq:D-exchanged-four-fixed-roots} gives $4f_2\mid\ell-1$, where $f_2=2^{v_2(f)}$. Let $h_0,h$ be the half-defects of the core and global symbols. The cohook relation gives $h\equiv h_0+w_D\pmod2$, while $c\equiv c_0\pmod2$. Thus the graded parities are $t_A=w_D$, $t_R=h_0+c_0$ and $t=h+c$. Impose both the parity and Frobenius-boundary kernels in the common graded parent, and insert its component matrices there. The boundary and volume operators $S=R(b^fv)$ and $U=i^{2a+c}R(\omega)$ satisfy $S^2=U^2=1$ and $SU=(-1)^tUS$. For even $t$ use the same joint idempotents. For odd $t$ retain the common matrix coefficient and its centralizer, including the degenerate incidence operator. Any moving eighth root stays in this shared coefficient. The fixed correction uses the stated $\mu_{4f_2}$ bound, while the low-rank $I/U$ endpoints use the toral and staircase modules described in Sections~\ref{sec:D-exchanged-I} and~\ref{sec:D-exchanged-Q}, with the same boundary and volume operators.

Let $r_A$ exchange the quartic eigenpackets, and put $j_0=d_0^c r_A$. The determinant of $r_A$ is $(-1)^c$, so $j_0$ is proper and takes the inverse lift to the marked lift. It fixes $k,d_0$ and sends $g$ to $k^cg$. Since $F_0$ fixes $j_0$, inversion transports the rational bit by $x\mapsto x+cy$, whereas graph transports it by $x\mapsto x+y$. In the present $y=1$ frame, complex conjugation followed by the $c$th power of graph restores the class and central character. If necessary, compose with a proper diagonal restorer of the individual label and defect pair.
\end{proof}

\begin{lemma}\label{lem:D-exchanged-Q-four-odd-origin}
In the setting of Lemma~\ref{lem:D-exchanged-Q-four-graded-model}, the preferred star-fixed odd-field origin and the indicated two-primary correction give the ordinary and mixed block relation for $u=1$, with arbitrary stated cores, actual central sectors and intermediate coefficients. The primary-series extension uses the boundary comparison below.
\end{lemma}
\begin{proof}
For odd $c$ and rational $C_4$, graph sends $g$ to $kg=g^{-1}$. Complex conjugation also inverts the $C_4$ character value, so the two inversions restore the primitive label. The same word handles the nonreal volume value $\pm i$. After the proper diagonal restorer, the resulting star operation has square $1$ on the relevant torsor. An odd cyclic field quotient acts trivially on the diagonal $2$-group, and star acts by inversion on its linear characters. Thus its extension torsor has a unique star-fixed point, and its covering-block torsor has a unique star-stable cover. Duality, graph and proper conjugation are used with the same Brauer correspondence on both sides.

Let $C_b$ be the odd $\ell'$ field Dade layer. When an active defect coordinate is present, the primitive-coordinate order equation gives $\gcd(|C_b|,4j)=1$. The orthogonal and quartic packets retain their actual rotation periods, and their Pin/component returns have unique $|C_b|$th roots. Use the same preferred core extension, rational flags and Weil determinant transport for the global and source models. The new Pin and component normalization roots have two-primary order, so they add no odd torsor line. Relative labels may be nonreal, but the construction uses their common core and active cover. With the same marked cover on both sides, quotient-line transport and the cyclic class-sum criterion provide the odd-field comparison. If the active defect is zero, use the defect-zero identity endpoint.

For $u=1$, use the rank-two connected-center regular parent and the Jordan block distribution of \cite{KessarMalleJordanDistribution} for $(\kappa_D,\kappa_A)$ and its canonical source Brauer pair. On restriction to spin, retain the actual component family and its covered-block diagonal orbits. Choose one corresponding block pair, then align the four-label torsor by a common cyclic translation. In a faithful rational $C_4$ center fiber, an allowed actor fixes the primitive central value $\pm i$ and acts trivially by exponent on the diagonal $C_4$. Its label translation therefore commutes with the common alignment. For even $c$, use the corresponding $C_2^2$ translation family. When $\beta=1$, retain only the actual rational component and its matrix multiplicity.

The current effective outer image is abelian. An exponent-two diagonal case has its actual field image, while the faithful primitive-center stabilizer in the cyclic case acts trivially on its order-four diagonal. Its two-exponent divides $4f_2$. Apply \cite[Theorem 2.1]{TangFurtherAM} to this same matrix and base-block pair. The raw odd anchor kills the odd difference, and the pure-two full correction is fixed by the four-divisible root bound. It preserves all component/Pin returns, factor, mixed function and centralizer scalars. The integral class-fiber proof gives every ordinary intermediate group and coefficient, with the common exact central quotient and actual endpoint. This proves the faithful exchanged $Q$ relation for four-divisible period, arbitrary two-core and $t=1$. For its primary-series extension, use the $U$ boundary constructions below on the residual quartic spaces and the full type-$A$ systems on their active factors. The double-arrow comparison \eqref{eq:D-U-double-arrow} supplies the ordinary block relation on these boundaries.
\end{proof}

\begin{lemma}\label{lem:D-U-actual-determinant-boundary}
For the $U$ boundaries, let $q=p^f$ and $\ell\ne p$ be odd, and retain the usual spin cover and actual rational norm kernel. The determinant cover $L$, exchange $j$ and its central square are given by \eqref{eq:D-U-detroot-exchange}. Its split quadratic line $\omega$ and the even- and odd-rank regular-equivalence endpoints are as below, with all indicated central sectors retained.
\end{lemma}
\begin{proof}
For the $U$ boundaries of the preceding $Q$ construction, let $q=p^f$ be odd and let $\ell\ne p$ be odd. Retain the usual spin cover, its actual rational norm kernel and the central involution $z_0$. The quartic lift has eigenvalues $i,-i$, each with multiplicity $n$. For even $n$, its full projective centralizer has an additional component of order $2$. For odd $n$, that centralizer is connected of type $A$, and the exchange is an outer graph operation. The two cases therefore use different finite endpoints.

In the split frame the finite determinant cover and its exchange have the explicit form
\begin{equation}\label{eq:D-U-detroot-exchange}
 L=\{(A,z)\in\mathrm{GL}_n(q)\times\mathbb F_q^\times\mid 
                  \det A=z^2\},\;
 j(A,z)j^{-1}=(A^{-T},z^{-1}),\;
 j^2=z_0^{H},\; H=\binom n2.
\end{equation}
For even $n$, put $N=L\langle j\rangle$ and retain $N/L\cong C_2$. For odd $n$, use $L$ as the finite endpoint and retain $j$ as the specified graph operator on its ambient family. The twisted frame uses the corresponding unitary determinant cover. In both frames the actual norm parent and the central square $j^2=z_0^H$ remain part of the data.

Let $\eta$ be the quadratic character of $\mathbb F_q^\times$, and put $\omega(A,z)=\eta(z)$ on the split cover. On an exchange-stable label, the extension value $\xi=\widehat\omega(j)$ satisfies $\xi^2=\eta(-1)^H$. Retain both choices of $\xi$ and the whole induced orbit of every nonstable label. The combined automorphism and Galois stabilizer is taken before a primitive extension is selected. The faithful split sector occurs for $q\equiv3\pmod4$, and $z_0$ acts trivially for $q\equiv1\pmod4$. The twisted sectors have the reverse congruences. Other central characters remain in the label even when $z_0$ acts trivially.

Use the regular-centralizer equivalence of \cite{BonnafeDatRouquierII,RuhstorferJordan}. For even $n$, its endpoint is the full $N$. A block $c$ of $N$ corresponds to a block $b$ of $X$, with actual defect group $D\leq L$. The Brauer construction on the same complex has endpoints $N_X(D)$ and $N_N(D)$. It does not require $N_X(D)\leq N$. For odd $n$, use the connected-centralizer statements of \cite[Proposition 5.7 and Theorems 5.8, 5.11]{RuhstorferJordan}, with the actual graph lift in the acting group. The ordinary interface for even $n$ uses \cite[Lemmas 1.3, 2.1--2.2]{RuhstorferQuasiIsolatedBlocks} in their cyclic-normalizer setting.
\end{proof}

\begin{lemma}\label{lem:D-U-orientation-comparison}
In the boundary setting of Lemma~\ref{lem:D-U-actual-determinant-boundary}, let $H=\binom n2$ and $H_D=\dim(\Lambda^2W)^D$ for the marked defect group $D$. The global and local opposite-flag normalizations have the stated common Galois comparison and local orientation residue, retaining the actual local square and the even- and odd-period distinctions.
\end{lemma}
\begin{proof}
The split construction twists the complete type-$A$ source system by $\omega$ and uses its inverse-transpose action. Its parabolics are $P_\pm=LU_\pm$, with $U_\pm\simeq\Lambda^2W$ and $\dim U_\pm=H$. On the regular constituent, the raw opposite-flag sums satisfy
\refstepcounter{equation}\label{eq:D-U-split-raw}\(S_-S_+=q^H I.\)
The multiplicity-one flag calculation gives the scalar $q^H$ before either arrow is normalized. Divide each sum by $q^{H/2}$ and use translation by the actual $j$ in \eqref{eq:D-U-detroot-exchange}. The resulting exchange retains $\rho(j^2)$, including a nontrivial central square when present. This operator acts on the entire regular block family, with both extension labels and every relative type-$A$ character.

Set $H_D=\dim(\Lambda^2W)^D=\dim C_{U_+}(D)$. The local flag calculation uses $U_\pm^D$, so its two raw sums have product $q^{H_D}I$. If $j$ does not normalize $D$, take the actual local representative $a=lj\in N_N(D)$. Its square is
\refstepcounter{equation}\label{eq:D-U-local-actual-square}\(a^2=l\,j(l)\,j^2.\)
The element $l\,j(l)$ belongs to the original section and remains an operator on the local model. The same Brauer map removes the nonfixed $D$-orbits in the flag sums. The global and local normalizations are $q^{-H/2}$ and $q^{-H_D/2}$, respectively. Consequently their comparison is the residue of
\refstepcounter{equation}\label{eq:D-U-split-orientation-residue}\((\sqrt q)^{-(H-H_D)}.\)
This residue determines one local orientation line for the whole block. The local exchange retains the actual square in \eqref{eq:D-U-local-actual-square} throughout the comparison.

Suppose $d=\operatorname{ord}_\ell(q)$ is even. The period calculation for the split model gives
\refstepcounter{equation}\label{eq:D-U-split-wedge-div}\(d\mid H-H_D,\;
 \delta_D=(-1)^{(H-H_D)/d}.\)
For the split model, $D$ acts on $U_+(\mathbb F_q)$ with nonfixed orbit sizes divisible by $\ell$. Hence $q^H\equiv q^{H_D}\pmod\ell$, giving $d\mid H-H_D$ directly. Since $d$ is even, $q^{d/2}\equiv-1\pmod\ell$. Therefore the residue in \eqref{eq:D-U-split-orientation-residue} is $\delta_D$. This equality is in the residue field and supplies the same sign for the entire source block.

The source's orbit argument also treats a Hermitian module with period $d_A=\operatorname{ord}_\ell(-q)$. For a nontrivial irreducible constituent of an odd $\ell$-group, a central element of its faithful image acts by a primitive $\ell$-power scalar. Its rational or Hermitian orbit has length divisible by the relevant period, and multiplicities are constant along that orbit. Apply this observation first to $W$ and then to $\Lambda^2W$. The claimed divisibility of $H-H_D$ uses the inherited rational or Hermitian structure of the exterior square and does not require $D$ to be cyclic. The Hermitian divisibility alone does not identify the unitary field-return operator.

For example, in the four-divisible case let $r=\dim W^D$ and let $\mathcal O$ run over the nontrivial dual-paired rational or Hermitian orbits of $W$. The retained fixed-space formula is
\(H_D=\binom r2+\sum_{\mathcal O}\frac{|\mathcal O|}{2}m_{\mathcal O}^{2}.\)
The summands in the sum are even in that case. For period $2\pmod4$ those terms must still be retained, $H_D$ cannot be replaced by $\binom r2$. Formula \eqref{eq:D-U-split-wedge-div}, obtained by applying the orbit argument to the exterior square itself, remains valid there.

For Galois normalization, take the positive square root $\sqrt q$ with its actual quadratic conductor. If $f$ is even, then $\sqrt q$ is rational. If $f$ is odd, put $D_p=p$ for $p\equiv1\pmod4$ and $D_p=4p$ for $p\equiv3\pmod4$. When $\sigma\in\mathcal H_\ell$ acts on prime-to-$\ell$ roots by the $\ell^u$-power map, the conductor gives
\refstepcounter{equation}\label{eq:D-U-positive-root-conductor}\(\frac{\sigma(\sqrt q)}{\sqrt q}
       =\left(\frac{D_p}{\ell}\right)^u
       =\left(\frac p\ell\right)^u.\)
In particular, odd $d$ implies that $\sqrt q$ is fixed. For $p\equiv3\pmod4$, the conductor $D_p=4p$ retains the corresponding $i$-factor in this comparison. At odd period, including $d=1$, the local sign remains the reduction of \eqref{eq:D-U-split-orientation-residue}. The even-period exponent in \eqref{eq:D-U-split-wedge-div} is not used there.

Thus the global and local square-root defects are equal for every period. At even period this follows from the even difference $H-H_D$, at odd period it follows from \eqref{eq:D-U-positive-root-conductor}. For an actor exchanging the two flags, its exchange bit multiplies both exponents, so the same equality holds for the combined field, diagonal and Galois action. The determinant cover has only two-primary kernel and cokernel and introduces no new odd defect. Central $\ell$-scalars in the period-one case are nevertheless retained in the actual section and in \eqref{eq:D-U-local-actual-square}.
\end{proof}

\begin{lemma}\label{lem:D-U-boundary-double-arrow}
In the setting of Lemmas~\ref{lem:D-U-actual-determinant-boundary} and~\ref{lem:D-U-orientation-comparison}, the double-arrow construction \eqref{eq:D-U-double-arrow} gives the ordinary and mixed boundary comparison on the indicated central sectors and actual defect normalizers. Its normalization is retained across the stated primary-parameter family.
\end{lemma}
\begin{proof}
Let $\Phi$ be the complete determinant-cover type-$A$ source correspondence, including its inverse-transpose and orientation-line data. Write $R$ and $R_D$ for the regular global and local arrows. Their quartic composition is
\refstepcounter{equation}\label{eq:D-U-double-arrow}\(\Omega=R_D\,\Phi\,R^{-1}.\)
The individual Morita arrows may carry nontrivial normalization lines. Put $\epsilon_\sigma=\sigma(\sqrt q)/\sqrt q$ and let $e(a)\in\{0,1\}$ record whether an actor $a$ exchanges the two flags. The respective global and local exchange words acquire $\epsilon_\sigma^{He(a)}$ and $\epsilon_\sigma^{H_De(a)}$. These scalars agree by the preceding period calculation, with the common Brauer orientation. Thus the lines cancel in \eqref{eq:D-U-double-arrow}. On the common Hom-space, the intermediate section cochains occur with inverse exponents. The composed pair retains the common factor set and mixed comparison function.

Perform this cancellation before choosing an exchange-stable extension, a moving induced orbit or a primitive central corner. Then restrict the same coefficient matrices on both sides. For a stable source label, the two global constituents and the $N$-extension give degree factor $\bigl(\lvert X\rvert/\lvert P\rvert\bigr)/2$. The nonstable induced orbit gives the same factor. Since $\ell$ divides neither $|U_+|$ nor $2$, its valuation is $v_\ell(|X|)-v_\ell(|N|)$. The common defect group $D$ then gives the height comparison. The regular equivalence and its Brauer restriction transport the same finite factor cover, inertia groups and coefficient characters. The normalizer lemmas apply to the actions preserving $L,N$, with graph parameter $\gamma=1$ in that application, regular diagonal action retains its two-primary central cohomology. The type-$A$ system supplies the source pair for each $z_0$-sector, and the same regular equivalence and its Brauer restriction transport its ordinary block identities. Thus both sectors use the same mixed pair at their actual defect normalizers.

For a primary parameter $u$ of odd order, the $i$ and $-i$ half-spectra of $su$ cannot meet. Equality would require a quotient of $\ell$-power roots to be $-1$. Thus the full centralizer $C(su)$ lies in the same regular type-$A$ Levi. The construction uses regular induction for these semisimple labels and retains the same flag operators and local restrictions. The normalization is chosen for the whole family, with the stated equivalence and source hypotheses.
\end{proof}

\begin{proposition}
For the faithful exchanged $Q$ family with $d=4j$, the orthogonal cocore and partition-core constructions give common global and source factors and mixed comparisons. The determinant-cover type-$A$ model, opposite-parabolic normalization and common Brauer restriction carry the ordinary block relation to the actual defect normalizers, including primary colours.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-exchanged-Q-four-graded-model} gives the common graded matrices, and Lemma~\ref{lem:D-exchanged-Q-four-odd-origin} gives the marked $u=1$ block relation. Lemmas~\ref{lem:D-U-actual-determinant-boundary}, \ref{lem:D-U-orientation-comparison} and~\ref{lem:D-U-boundary-double-arrow} give the determinant-cover boundary interface and its primary-family normalization.
\end{proof}

\begin{lemma}\label{lem:D-U-complete-center-normalization}
Let $R$ be a complete commutative local $\mathcal O$-algebra with radical $J$ and odd residue characteristic. Under the displayed raw norm, invariant-residue-root and covariance hypotheses, the unique square roots in $1+J$ normalize the component and actor operators while retaining their actual return, matched residue sign and factor cover.
\end{lemma}
\begin{proof}
For the unitary continuation, let $R$ be a complete commutative local $\mathcal O$-algebra with radical $J$ and odd residue characteristic $\ell$. Hensel's lemma gives a unique square root in $1+J$ for every element of $1+J$, since $2$ is a unit. The inverse to squaring is multiplicative and natural under ring and semilinear maps. Suppose a raw component operator $T$ induces an involution $\iota$ of $R$ and satisfies $T^2=\rho(r)a$ with $a\in(R^\iota)^\times$. Once an invariant residue root of $a^{-1}$ is prescribed, lift it invariantly and use the unique $1+J$ square root to obtain $c\in(R^\iota)^\times$ with $c^2=a^{-1}$. Then $(cT)^2=\rho(r)$, retaining the actual return $r$. At a local exchange, $r$ is the element in \eqref{eq:D-U-local-actual-square}.

For the covariance statement, suppose the already matched factor cover and its actors commute with $\iota$ on $R$, and give
\(P_\gamma TP_\gamma^{-1}=u_\gamma T,\;
 \iota(u_\gamma)=u_\gamma^{-1},\;
 u_{\gamma\delta}=u_\gamma\,\gamma(u_\delta).\)
Assume $\iota$ acts trivially on $R/J$. Then the residue of $u_\gamma$ is $s_\gamma\in\{1,-1\}$. Put
\(w_\gamma=s_\gamma^{-1}u_\gamma\in1+J,\;
 v_\gamma=w_\gamma^{-1/2},\;
 P'_\gamma=v_\gamma P_\gamma.\)
The coherent square-root choice gives
\(P'_\gamma T(P'_\gamma)^{-1}=s_\gamma T,
 \; v_{\gamma\delta}=v_\gamma\,\gamma(v_\delta).\)
Indeed $\iota(w_\gamma)=w_\gamma^{-1}$, so $v_\gamma/\iota(v_\gamma)=w_\gamma^{-1}$. Uniqueness of the $1+J$ square roots gives the displayed composition law, including the $\ell$-part of the acting group without averaging. If the global and local raw operators have the same Brauer residue, the same $s_\gamma$ is retained on both ends. This normalization uses the already matched raw norm and factor cover. It does not establish them. No isomorphism of the two characteristic-zero block centers is required.
\end{proof}

\begin{lemma}\label{lem:D-U-unitary-four-cycle-pair}
In the unitary determinant-cover $U$ construction, suppose $4\mid d=\operatorname{ord}_\ell(q)$ and $n$ is even. The paired rational model has the norm \eqref{eq:D-U-unitary-paired-norm}, with the common Brauer residue and matched factor cover, its normalized global and local extensions and semisimple continuations retain the actual boundary and field returns.
\end{lemma}
\begin{proof}
For the unitary $U$ construction, let $4\mid d=\operatorname{ord}_\ell(q)$ and let $n$ be even. The rational frame is $F=\operatorname{Int}(j)F_q$, with $j^2=z_0^H$. The field word retains its actual return $b^f=(j,j)$ in the paired parent. For a unipotent partition $\lambda$, let $\widetilde\beta$ be its regular source and $\Theta$ its regular Deligne--Lusztig parent. Form the paired module before choosing an extension eigenvalue, namely
\(\psi=(\Theta\boxtimes\widetilde\beta^{\vee})\big|_Y.\)
For a coefficient operation $\tau$, the regular determinant quotient acts on both $\widetilde\beta$ and $\Theta$ by the same linear character $\nu_\tau$. These quotient lines cancel on $Y$, so $\psi$ is rational. The source's Clifford restriction uses the free determinant-twist action to obtain irreducibility and multiplicity one for $\psi$. This statement concerns the paired space, before the individual component labels are separated.

On the rational central simple algebra attached to $\psi$, the cohomological duality operator $V$ has the following norm after rational scalar normalization, namely
\refstepcounter{equation}\label{eq:D-U-unitary-paired-norm}\(V^*V=p^H,
 \; V^{2f}=\varepsilon p^{Hf},\;\varepsilon\in\{1,-1\}.\)
Take $\zeta\in\mu_{4f_2}$ with $\zeta^{2f}=\varepsilon^{-1}$, and put $B=\zeta p^{-H/2}V$. Then $B^{2f}=1$, while the paired restrictions retain $b^f=(j,j)$. The four-cycle period gives $4f_2\mid\ell-1$, so $\zeta$ is fixed by $\mathcal H_\ell$. Put $\epsilon_{p,\sigma}=\sigma(\sqrt p)/\sqrt p$. In this rational model $B^\sigma=\epsilon_{p,\sigma}^{H}B$. The canonical local paired calculation has exponent $H_D$. Since $d\mid H-H_D$ and $d$ is even, the two signs agree. The $f$th return also retains the actual $\sqrt q$ component and $j^2$ matrix. Relative coefficient modules stay outside the rational paired factor and retain their own labels.

The component comparison uses the same original complex and its Brauer restriction to fix the residue sign. Once the global and local raw operators have this common residue and matched factor cover, the preceding complete-center normalization matches their pro-radical parts. The residue comparison and this complete-center normalization identify the prescribed global and local extensions in \eqref{eq:D-U-double-arrow}. The upper-block comparison follows from \eqref{eq:D-Rickard-Morita-Hom-detection} on their common original complex. The normalization acts on the relevant block centers. It does not itself supply a strict action on the whole Rickard complex.

For the semisimple continuation, retain the actual norm kernels of $K_u=C_X(u)$ and $J_u=C_L(u)$. Here $\operatorname{ord}_\ell(-q)=d$, and a nontrivial unitary primary orbit has length $L_i=d\ell^{a_i}$. If $n_0=\dim W^u$, then $n-n_0=\sum_iL_im_i$ and $n_0\equiv n\pmod4$. The active primary spaces use the complete type-$A$ factors. The residual quartic factor uses the $t=1$ construction above on its smaller fixed-space rank. The $i,-i$ primary spectra remain distinct, so the full centralizer of $su$ in $K_u$ lies in $J_u$. The regular paths $J_u\to L\to X$ and $J_u\to K_u\to X$ use the same ordered norm frame and Euler module. Under this operator-level identification, the intermediate type-$A$ cochains contract with their inverses, retaining the component word in \eqref{eq:D-U-local-actual-square}. The residual small ranks use the identity, $A_1\times A_1$ and fixed-frame $D_4$ modules.

For the odd-field origin, use the paired partial duality that fixes $u$ and inverts the $\ell'$-parameter. Odd rotations on the active primary factors have unique roots in their specified returns. The Euler/Hom determinant is taken with the same prescribed extension, and the individual stabilizer retains any proper diagonal restorer. The graph interchanging the two geometric $U$ classes is included only when it belongs to that stabilizer. After the odd anchor is identified, the effective abelian two-exponent is at most $4f_2$. The pure-two correction of \cite[Theorem 2.1]{TangFurtherAM} is then fixed by $\mathcal H_\ell$. Its class-fiber argument treats the ordinary intermediate blocks and coefficient characters. The normal $\ell$-field quotient is taken last. The ordinary correction is thus made on the same operator family and preserves its chosen covering block, its actual return and its mixed comparison.
\end{proof}

\begin{lemma}\label{lem:D-U-odd-rank-boundary}
For a residual quartic half-rank $r$ that is odd, the connected determinant-cover Levi and its external Pin graph retain the stated paired comparison and actual graph square. When coupled to an odd active Pin word, the proper product has the return \eqref{eq:D-U-odd-coupled-return} on both sides.
\end{lemma}
\begin{proof}
Suppose that the residual quartic half-rank $r$ is odd. The exchange of its two isotropic halves has determinant $-1$, so the full projective semisimple centralizer is the connected determinant-cover type-$A$ Levi $L_r$. In the rational form $\kappa\in\{1,-1\}$, its determinant coordinate lies in $\mathbb F_q^\times$ for $\kappa=1$ and in $\mu_{q+1}$ for $\kappa=-1$. The Pin lift $J_r$ has odd grade and $J_r^2=z_0^{\binom r2}$. Its conjugation is an outer graph action on $L_r$, rather than an internal component of its finite centralizer. The ordinary endpoint uses the connected-centralizer equivalence cited above. In the paired Hom-space, the two occurrences of the graph square cancel, while each individual section retains its $J_r^2$ return.

Put $H_r=\binom r2$. For split $L_r$, the opposite-flag calculation and conductor formula \eqref{eq:D-U-positive-root-conductor} apply to its graph operator with the actual $J_r$ word. In the unitary four-cycle case, the paired norm has square class $p^{H_r+s_\lambda+s_\mu}$. Taking the same source label $\mu=\lambda$ leaves the square class $p^{H_r}$. The local canonical pair has exponent $H_D$, and the exterior-square comparison gives the same Galois sign. With the common Brauer residue and matched factor cover, the whole-center normalization retains $b^f=(J_r,J_r)$ and gives the corresponding field and mixed line. The primary paths use the same active type-$A$ factors and residual $t=1$ module. Since the four-cycle rank drop is divisible by $4$, the residual parity remains that of $r$.

The word required when this boundary sits inside $Q$ couples two improper operators. If $v_A$ is the odd active Pin word, then
\refstepcounter{equation}\label{eq:D-U-odd-coupled-return}\(v_AJ_r=z_0J_rv_A,
 \; (v_AJ_r)^2=z_0v_A^2J_r^2.\)
The product $v_AJ_r$ is proper, and its square is the original coupled $Q$ return. The extra $z_0$ records the interchange of two odd Clifford words. Both sides first use the same graded tensor and norm fiber, then apply this word and its central scalar. Restriction to a primitive central character is made only after that construction.
\end{proof}

\begin{lemma}\label{lem:D-U-evenA-color-local-frame}
In the faithful unitary sector $q\equiv1\pmod4$ with $d_A=2e$ and $e$ odd, the actual defect frame has the exterior-square dimension \eqref{eq:D-U-evenA-local-wedge}. The marked proper type-$A$ colors and their mixed factor are given by \eqref{eq:D-U-proper-color} and \eqref{eq:D-U-proper-color-factor}, including their actual odd-orbit returns.
\end{lemma}
\begin{proof}
Consider the faithful unitary sector $q\equiv1\pmod4$, with $d_A=\operatorname{ord}_\ell(-q)=2e$ and $e$ odd. Then $\operatorname{ord}_\ell(q)=e$. For the $2e$-core of rank $r$ and weight $w$, write $n=r+2ew$. The prescribed defect frame has the monomial group
\(D=B\rtimes P_w,\; B\simeq(C_{\ell^A})^w,
 \; A=v_\ell(q^e-1).\)
The $r$-dimensional core is fixed by $D$, and its odd lift retains the determinant and spin norm conditions. On coordinate $i$, the natural $B$-weights have exponents $\pm q^k$ for $0\leq k<e$. These are distinct modulo $\ell^A$. For a coordinate orbit $\mathcal O$ of $P_w$, the stabilizer of a weight line acts trivially on that line. Clifford induction from its inertia group gives an irreducible constituent of degree $|\mathcal O|$ and multiplicity $1$. Distinct coordinates and exponents have distinct $B$-weight supports. Write $w=\sum_j a_j\ell^j$ and put $k=s_\ell(w)=\sum_ja_j$. A standard Sylow permutation group has $a_j$ transitive supports of size $\ell^j$, hence exactly $k$ coordinate orbits. The exterior-square calculation therefore gives
\begin{equation}\label{eq:D-U-evenA-local-wedge}
 H_D=\binom r2+ek,\;
 H-H_D=e\{w(2r+2ew-1)-k\},\; 2e\mid H-H_D.
\end{equation}
Here $w\equiv k\pmod2$ because $\ell$ is odd, giving the displayed divisibility by $2e$. Each coordinate orbit contributes the oriented torus $\mathrm{GL}_1(q^{2e})$ inside the ambient $\mathrm{GL}_2(q^e)$, with its actual norm cover. These rank-two norm models describe the local coordinate orbits. A global factor of larger multiplicity uses the full general semisimple construction of Sections~\ref{sec:linear} and~\ref{sec:unitary}, so the local orbit decomposition does not reduce its global rank.

On a marked primitive factor, the proper type-$A$ color is obtained from the orthogonal color by
\refstepcounter{equation}\label{eq:D-U-proper-color}\(\theta_A=\theta_D\Gamma_i,\;
 \Gamma_i^2=\eta_{\det},\;
 \theta_D\eta_{\det}=\theta_D.\)
The proper circle retains its original mark $1$. Under an odd repetition of length $L$, the Dade--Glauberman--Nagao transport uses $\Gamma_i^{\sigma_L}$, which can differ from $\Gamma_i$ by $\eta_{\det}$. The original self-twist intertwiner $J$ restores the color when this occurs. Thus the cases $L\equiv1\pmod4$ and $L\equiv3\pmod4$ retain their actual color and circle data.

Choose the orthogonal representation $R_D$ and its self-twist $J$ so that $J^2=1$ and $JR_D(n)J^{-1}=\eta_{\det}(n)R_D(n)$. For the actual section, its actor matrices satisfy
\(U^D_aU^D_b=\alpha_D(a,b)R_D(n_{ab})U^D_{ab},\;
 U^D_aJU^{D,-1}_a=s_aJ,\; J^2=1.\)
The section return gives $s_as_b=\eta_{\det}(n_{ab})s_{ab}$. Write $\Gamma_i^a/\Gamma_i=\eta_{\det}^{j_a}$, where $j_{ab}=j_a+j_b\pmod2$. The prescribed representation is $R_A=\Gamma_iR_D$, with right-placed intertwiner $U^A_a=U^D_aJ^{j_a}$. Moving $J^{j_a}$ past $U^D_b$ and retaining $n_{ab}$ gives the factor set
\refstepcounter{equation}\label{eq:D-U-proper-color-factor}\(\alpha_A(a,b)=\alpha_D(a,b)\,
                   s_b^{j_a}\Gamma_i(n_{ab})^{-1}.\)
Both ends use the same section, $J$ and color return, and therefore acquire the same new mixed function $\mu_A$. This comparison retains the $s_b$, $j_a$ and $\Gamma_i(n_{ab})$ terms. Moving colors remain a complete inertia family until the actual Fong coefficient separates them.
\end{proof}

\begin{lemma}\label{lem:D-U-evenA-core-and-hooks}
In the setting of Lemma~\ref{lem:D-U-evenA-color-local-frame}, the pure-quartic core commutants and the marked $2e$-hook chains have the same global and local mixed comparison and actual field returns, including the rank-zero core case.
\end{lemma}
\begin{proof}
The $t=1$ unitary core has different commutants according to the parity of $n$. For even $n$, the regular restriction has two branches and commutant $\mathbb C\oplus\mathbb C$, a proper nonsquare diagonal exchanges the branches. The two source $j$-extensions are matched using the same canonical Brauer residue. For odd $n$, the Levi endpoint is connected and its commutant is $\mathbb C$. The Pin graph remains external and retains its actual square. These are the pure-quartic core models used for the subsequent comparison.

Let $\lambda$ have $2e$-block core $\kappa$ and ordinary $2$-core $\rho$. Retain both. On the two-runner abacus, removing a $2e$-hook removes an $e$-hook in one quotient. Ordering its $e$ corners gives $e$ marked rim-domino extractions, so a chain of weight $w$ has $ew$ steps. The two-dimensional flag operators of \cite[Section 7.21]{Feitdraft} and the corresponding GM model have coefficient $1$ at each marked extraction. They carry the color \eqref{eq:D-U-proper-color} and retain all relative coefficients. The weight-zero core block is defect zero, although its ambient group may have order divisible by $\ell$. Its core matrices and field phase are taken identically on both ends.

Put $\epsilon_\sigma=\sigma(\sqrt p)/\sqrt p$. After contracting the common core, type-$A$ relative factors and section cochains, the domino/Hom calculation gives $\epsilon_\sigma^{ew}$ globally and $\epsilon_\sigma^{ek}$ locally. These agree because $w\equiv k\pmod2$. Under an odd Dade repetition, the trace discriminant is a square and the full $\Gamma_i,J$ return in \eqref{eq:D-U-proper-color-factor} is retained. The global Pin parity change is $\binom n2-\binom r2=ew(2r+2ew-1)$, while the local change has parity $ek$. The comparison uses the actual field word, including the coordinate identity $P^F=\iota(M_b)J_GV^e$ in the primitive model. Its matrices and section return remain in the common Hom-space.

When $r=0$ and $w>0$, the faithful source uses its rank-two spin parent $\mathrm{Spin}_4\cong\mathrm{SL}_2\times\mathrm{SL}_2$. Its quadratic cuspidal packet has the appropriate trivial or Steinberg factor, and the local marked packet has the same base under the odd Dade map. The remaining packets use the same tensor and place-permutation construction. The finite normalization roots can move under $\mathcal H_\ell$. The comparison requires their global and local lines to agree.
\end{proof}

\begin{lemma}\label{lem:D-U-evenA-ordinary-origin}
In the setting of Lemmas~\ref{lem:D-U-evenA-color-local-frame} and~\ref{lem:D-U-evenA-core-and-hooks}, the odd-field origin and the indicated positive ordinary Levi comparison retain the complete marked color family. With the stated prescribed-extension and concentration hypotheses, the resulting normal-layer identity admits the fixed quotient correction for ordinary intermediate blocks and coefficient characters.
\end{lemma}
\begin{proof}
For the ordinary blocks, use partial duality followed by graph to the actual rank parity, and then a proper restorer of the individual label and defect pair. On the odd field layer, the Dade rotations are coprime to the odd period $e$ in their specified orbit and have a unique root of the actual return. The resulting origin transports the complete $\Gamma_i$ family, circle mark, center and relative character together. In particular, no individual color is required to be real.

Let $J$ be the normal ordinary layer containing the proper linear and regular-diagonal action, odd-field action and actual centralizer. A possible proper center of order $4$ is included in $J$. Write $a=v_2(f)$ and $t=v_2(\ell-1)$. In the split even-rank range $a\leq t$, and in the twisted odd-rank range $a+1\leq t$, the prescribed correction roots are fixed. In the remaining range write $f=2^af_0$ with $f_0$ odd and use $q_+=p^{f_02^t}$. The lifting-the-exponent calculation retains the odd $e$-period on the full relevant primary base.

For the remaining range, the positive ordinary Levi $M_0$ has natural type $\mathrm{GL}_{2ew}(q)$ times the same core, using one selected primary half. On the positive even-degree power, the quartic norm color is fixed and its $J$-power and central error cancel in the actual section. This statement applies to that positive power of $F_p$. Inside $M_0$, use the canonical $\mathrm{GL}_e(q^2)^w$ columns in $\mathrm{GL}_{ew}(q^2)$. Outside $M_0$, use the Harish--Chandra induction of \cite[Proposition 4.9]{Feitdraft} on the same cuspidal and domino summand. The source's prescribed extension comparison has the form
\(R_{\widehat L}^{\widehat X}(\widehat\lambda)
      =\sum_\chi n_\chi\widehat\chi_{\mathrm{raw}},\)
with a nonzero canonical column. This identity requires the same positive operator and preferred summand on both paths. Under that identification and the stated concentration hypotheses, the specified source and global positive covers use the same ordinary origin.

The remaining quotient over $J$ is abelian of exponent dividing $2^t$. Once the prescribed normal-layer block identity is available, apply \cite[Corollary 2.2]{TangFurtherAM} with difference character trivial on $J$. Its fixed correction transports the coefficient characters and intermediate blocks on the same actual endpoint. The positive-extension identification and canonical-source concentration above establish the prescribed normal-layer identity before this final quotient correction is applied.
\end{proof}

\begin{proposition}
The unitary determinant-cover model admits a common norm normalization in the fixed complete local ring, retaining the chosen residue root and actual boundary return. Coupling its Pin boundary with the orthogonal source gives the same mixed matrices and the prescribed normal-layer block comparison before the final quotient correction.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-U-complete-center-normalization} gives the complete-center norm and covariance normalization. Lemmas~\ref{lem:D-U-unitary-four-cycle-pair} and~\ref{lem:D-U-odd-rank-boundary} give the indicated even- and odd-rank boundary models with their actual returns. Lemmas~\ref{lem:D-U-evenA-color-local-frame}, \ref{lem:D-U-evenA-core-and-hooks} and~\ref{lem:D-U-evenA-ordinary-origin} give the marked faithful unitary sector and its ordinary correction under the stated hypotheses.
\end{proof}

\begin{lemma}\label{lem:D-U-odd-pure-quartic-source}
In the pure-quartic frame let $\tau=-\eta_q(-1)$ and suppose $e=\operatorname{ord}_\ell(\tau q)$ is odd. For the marked $t=1$ source with arbitrary $e$-core rank, including $e=1$, the actual defect frame and Clifford factorization give the indicated mixed comparison and odd-field block origin with the paired-extension indicator and central return retained.
\end{lemma}
\begin{proof}
In the pure-quartic frame, put $\tau=-\eta_q(-1)$ and suppose $e=\operatorname{ord}_\ell(\tau q)$ is odd. The $t=1$ partition has an $e$-core of rank $r_0$ and total rank $r=r_0+ew$. Its determinant-cover source character is $\eta(z)u_\lambda$, with the original inverse-transpose extension and square $z_0^{\binom r2}$. The split flag calculation applies to the linear form. For the unitary paired core, its cohomological norm has square class $p^{H+2s_\lambda}=p^H$. Both extension choices retain the indicator of the original fixed paired extension. The defect-zero core can have arbitrary rank $r_0$.

For the local frame, use the actual block defect group $D$ and $Q=\Omega_1Z(D)$. Defect conjugacy in the source block gives $H=LN_H(Q)$, and the unitary self-dual trace basis retains that defect frame. Put $K=C_X(Q)$ and $J=C_L(Q)$. On an odd signed orbit, the independent oriented $Q$-weights have no inverses in the same oriented half. The marked semisimple element therefore has its full centralizer in $K^*$ contained in $J^*$, including components. The local type-$A$ paired field norm retains $F_q=\operatorname{Int}(j)^{-1}F$ in the twisted frame.

The series stabilizer has the prescribed factorization $M_\alpha=KI^\sharp$ with intersection $J$. Its Clifford section and coefficient characters come from that same factorization, and the deep-source cochain is aligned before transport. With this source comparison, the $t=1$ central relation uses the same actual field return. The ordinary base block uses \cite{KessarMalleJordanDistribution} and the regular equivalence on the whole exchange family. Its odd-field origin uses partial duality, graph to the rank parity and a proper restorer. The Dade rotations take the unique odd root of the actual return, while the quartic ordinary and Galois inversions cancel in the faithful center fiber. The pure-two correction is applied after the marked ordinary cover has been identified by this same odd-field and Euler comparison, and therefore preserves the prescribed normal-layer block.

The case $e=1$ uses the empty partition $1$-core and, on the orthogonal boundary, the ordinary cuspidal symbol with its toral orientations. A positive-rank core retains its core module, while rank zero uses the pure-quartic endpoint. The marked-hook flag is fixed pointwise by $Q$. At $e=1$, the odd return root is the identity operation. The construction therefore applies to the specified block and its height-zero characters at the same actual defect group, including $e=1$.
\end{proof}

\begin{lemma}\label{lem:D-U-primary-norm-fibers}
In the unitary primary continuation of the quartic norm frame, the even- and odd-signed primary patterns have the actual centralizers \eqref{eq:D-U-evenA-primary} and \eqref{eq:D-U-oddA-primary}. Their norm-fiber comparison retains the Pin cross term \eqref{eq:D-U-total-pin-cross}. The marked block argument uses the stated prescribed-operator and concentration hypotheses.
\end{lemma}
\begin{proof}
For the unitary continuation, first take $q\equiv1\pmod4$ and $\operatorname{ord}_\ell(-q)=2e$ with $e$ odd. A nonzero $(-q)$-orbit has length $2t$, where $t=e\ell^b$ is odd. With multiplicity $m$, its ambient factor and regular semisimple centralizer are
\refstepcounter{equation}\label{eq:D-U-evenA-primary}\(\mathrm{GL}_{2m}(q^t),\;
 \mathrm{GL}_{m}(q^{2t}).\)
The nonsplit quadratic color is $\{\beta i,-\beta i\}$, with $\beta^{q^t}=-\beta$. Its factor in \eqref{eq:D-U-evenA-primary} retains the full multiplicity $m$. The rank drop $n-n_1=\sum 2tm$ is even, so the residual parity is preserved. An empty residual quartic space is possible only for even $n$, odd $n$ retains a nonempty connected boundary.

Second suppose $\operatorname{ord}_\ell(-q)=e$ is odd. Then $\operatorname{ord}_\ell(q)=2e$. An ordinary self-reciprocal $q$-orbit of length $2t$, $t=e\ell^b$, splits on the oriented space into two $(-q)$-orbits of length $t$. Their multiplicities $m_+,m_-$ need not agree. Here the actual ambient factor and centralizer are
\refstepcounter{equation}\label{eq:D-U-oddA-primary}\(\mathrm{GU}_{m_++m_-}(q^t),\;
 \mathrm{GU}_{m_+}(q^t)\times\mathrm{GU}_{m_-}(q^t).\)
Since $q^t\equiv1\pmod4$ and $\beta^{-q^t}=-\beta$, the scalars $\beta i$ and $-\beta i$ are individually unitary-stable. Their multiplicities $m_+,m_-$ and complete labels are retained separately. The rank drop $\sum t(m_++m_-)$ can change parity, and the residual rational sign is determined by $n_1$. The component inertia uses the actual labels. Stable cases retain the two extension choices, while nonstable cases retain the full induced orbit.

In both patterns all factors are formed inside the actual spin norm fiber. If $a=n-n_1$, the graded word retains
\refstepcounter{equation}\label{eq:D-U-total-pin-cross}\(J_n=J_aJ_{n_1},\;
 J_n^2=z_0^{a n_1}J_a^2J_{n_1}^2.\)
In \eqref{eq:D-U-evenA-primary}, the cross exponent $an_1$ is even. In \eqref{eq:D-U-oddA-primary}, it can be odd and contributes $z_0$ to the return. The identity $\binom n2=\binom a2+\binom{n_1}2+an_1$ records this parity in the field and component word. Thus the total graph return and residual graph return remain separately visible.

For a commuting $\ell$-element $u$, use the connected $K_u=C_X(u)$ and regular $J_u=C_L(u)$. The full centralizer of $su$ lies in $J_u$. The paths $J_u\to L\to X$ and $J_u\to K_u\to X$ use the same ordered primary frame and Euler/Hom module. In the multiple-return construction of \cite[Section 4.20]{Feitdraft}, a field quotient of period $m$ has $a^m=s_0$ and $\psi^m=K_{s_0}F$. The last coordinate of its product variety retains $K_{s_0}$. An improper correction is placed on the fixed space only when that space is nonempty. Under the prescribed operator identification, intermediate type-$A$ norm, color and coefficient cochains cancel inversely, retaining \eqref{eq:D-U-proper-color-factor} and \eqref{eq:D-U-total-pin-cross}.

The $U$ partial-duality origin uses $\kappa_0$ preserving $s$ and $u$, together with a proper individual restorer. Its ordinary positive witness in the even signed case uses the original defect frame, core and primary type-$A$ labels, followed by the same outer Harish--Chandra induction. The marked source coefficient has the height-zero valuation $v_\ell(\bigl(\lvert W\rvert/\lvert W_u\rvert\bigr))+v_\ell(\eta(1))=0$. The source's nonzero-column argument retains the prescribed sign and the same primitive component corner. Its two-power denominators are $\ell$-adic units. Applying concentration to the specified extension also requires the positive-operator identification and the stated compatibility hypotheses. In the odd signed case, $2f_2\mid\ell-1$ and the effective faithful two-exponent is at most $2f_2$ after retaining its internal Pin word. The odd anchor and fixed correction then use the same ordinary coefficient fibers. Individual characteristic-zero $u$-projectors are kept separate from integral block projectors.
\end{proof}

\begin{lemma}\label{lem:D-U-trivial-kernel-unitary}
In the unitary sector with $z_0$ acting trivially and $q\equiv3\pmod4$, the paired field operators and local defect model have the same mixed multiplier. The indicated odd-field origin and normal-layer block identity carry the ordinary comparison through the remaining exponent-two quotient.
\end{lemma}
\begin{proof}
For the unitary sector with $z_0$ acting trivially, suppose $q\equiv3\pmod4$. Then $p\equiv3\pmod4$ and $f$ is odd. If $\sigma(\zeta_p)=\zeta_p^{b_\sigma}$, the Gauss multiplier is
\refstepcounter{equation}\label{eq:D-U-nonfaithful-gauss}\(\epsilon_\sigma=\frac{\sigma(g_p)}{g_p}
      =\left(\frac{b_\sigma}{p}\right),\; g_p^2=-p.\)
The Gauss sum $g_p$ includes the action on $i$, so this multiplier retains the distinction from the positive-square-root quotient in \eqref{eq:D-U-positive-root-conductor}. The rational $t=1$ paired operator satisfies
\(V^*V=p^H,\; V^{2f}=(-1)^H p^{Hf}.\)
Put $B=i^{H\bmod2}p^{-H/2}V$. Then $B^{2f}=1$ and $B^2=(-1)^Hp^{-H}V^2$ is rational of order dividing $f$. Thus the odd-field subgroup generated by $b^2$ has a rational prescribed extension in this paired model. On the half-swap word $b$, its comparison is $\epsilon_\sigma^H$. On $b^2$, it is $1$. For $\sigma\in\mathcal H_\ell$, odd $\operatorname{ord}_\ell(q)$ gives $\epsilon_\sigma=\sigma(i)/i$, while order twice an odd number gives $\epsilon_\sigma=1$. The arbitrary-$u$ transport still uses its prescribed Euler/Hom model.

For signed period $d_A=2e$ with $e$ odd, put $Q=q^e\equiv3\pmod4$ and $F=fe$. The primitive active module is the $\mathrm{GL}_2(Q)$ cuspidal parent of degree $Q-1$, with an order-four nonsplit-torus label and central character $+1$. Thus $-I$ acts trivially on its restriction. Its ordinary field operator $B_Q$ and boundary self-twist $J$ satisfy
\begin{equation}\label{eq:D-U-nonfaithful-BJ}
 B_Q^F=1,\; J^2=1,\; B_Q^FJ=JB_Q^F,\;
 T_\sigma B_Q^F=B_Q^FT_\sigma,\;
 T_\sigma J=\epsilon_\sigma JT_\sigma.
\end{equation}
The determinant-cover representation $\Delta(A,t)=\Theta(t^{-1}A)$ has kernel element $(I,-1)$ acting as $\Theta(-I)=1$. It therefore uses the indicated central-$+1$ parent. The operators $J$ and $B_Q^F$ remain distinct, and the coordinate $F_p$ retains its restoring matrix and norm. Equation \eqref{eq:D-U-nonfaithful-BJ} records the independent Galois sign on $J$.

For $n=r+2ew$, put $k=s_\ell(w)$ in the same defect frame. The exterior-square calculation gives $H_D=\binom r2+ek$. The local relative component uses the core operator and the $J$-operator on each compressed packet. Its multiplier is $\epsilon_\sigma^{\binom r2+ek}$. Since $w\equiv k\pmod2$, this equals the global multiplier $\epsilon_\sigma^{\binom n2}$. The actual local word also retains $(lj)^2=l\,j(l)j^2$. Once the same Brauer residue is fixed, the complete-center half-root lemma matches the pro-radical comparison. For odd signed period, the paired cohomology has $\epsilon_\sigma=1$ and the primitive factor is the original $\mathrm{GU}_1(q^e)$ color. Both periods retain the arbitrary-rank defect-zero core, empty-core Clifford torus and remaining volume-center characters.

Let the ordinary normal layer $J_0$ contain the full proper linear and regular-diagonal action, the odd-field image and the action-centralizer. A proper cyclic center of order $4$ remains in $J_0$ even when $z_0$ acts trivially. For the unitary Steinberg operation $F^*=\operatorname{Int}(j)F_p$, odd $f$ gives $(F^*)^f=F$. Its finite action is represented by $b^{f+1}=(b^2)^{(f+1)/2}$, and the paired operator $B^{f+1}$ is rational. On a proper center of order $4$, the exponent $-p$ is $1\pmod4$, so this operation preserves the full linear layer. The graph inversion remains in the possible quotient outside $J_0$. The odd-field anchor uses the prescribed paired extension and its actual return.

For even half-rank, the cyclic-normalizer regular complex and its Brauer complex transport the anchor with the coefficient family. For odd half-rank, use the connected-centralizer equivalence with its actual outer graph. Restriction from the orthogonal to the special orthogonal and spin groups retains both determinant and spinor self-twists in the same commutant. Their actual stabilizer determines the corners and multiplicities. Once the prescribed block identity on $J_0$ is in place, the remaining quotient has exponent at most $2$. The correction of \cite[Corollary 2.2]{TangFurtherAM}, trivial on $J_0$, is then fixed and transports the intermediate ordinary blocks.
\end{proof}

\begin{lemma}\label{lem:D-U-primary-and-odd-frame}
In the setting of Lemmas~\ref{lem:D-U-primary-norm-fibers} and~\ref{lem:D-U-trivial-kernel-unitary}, the indicated primary paths retain the norm fiber and canonical source column. For odd residual rank $r$, let $L_r$ be the connected unitary determinant-cover Levi and $B_0$ the stated ordinary normal layer. Its actual Pin graph, strict layer and odd-field product variety have the returns described below.
\end{lemma}
\begin{proof}
For arbitrary $u$, the even signed pattern is \eqref{eq:D-U-evenA-primary}, with the regular $X^2+1$ centralizer $\mathrm{GL}_m(q^{2t})$. The odd signed pattern is \eqref{eq:D-U-oddA-primary}, with separately unitary-stable $i,-i$ scalars and possibly unequal multiplicities. In both cases retain the actual norm fiber, residual parity and total Pin cross term. The multiple-return Euler/Hom construction transports the $t=1$ $B^2$ origin using the same intermediate models. The full $u$-module need not be rational. The ordinary witness uses the whole series block, the regular Morita and Brauer complexes, and the marked canonical column. The two paths have the same intermediate operators, so their cochains cancel in the Hom. Their primary twist has trivial $\ell$-regular reduction, and the height-zero relative coefficient has $\ell$-adic unit valuation. Thus the canonical source column remains nonzero for the selected extension, giving the prescribed covering block. The common trivial $z_0$ corner is then taken with all other central labels retained.

For odd $r$, let $L_r$ be the connected unitary determinant-cover Levi. Its actual Pin graph $j$ has $j^2=z_0^{\binom r2}$, and the rational form is $F=\operatorname{Int}(j)F_q$. The cyclic-return construction uses the original $X$--$L_r$ splendid Rickard complex, its Morita top cohomology and the specified action of an ordinary normal layer $B_0$. This layer contains the proper linear and diagonal group, including its two-part, and the odd field-graph image. Its degree-zero actors preserve $U_+$ and $U_-$. The improper half-space exchange is outside this proper layer. The construction below retains these geometric and action hypotheses on the entire block center.

Let the odd field image have order $m_0$, with actual lift $a_0^{m_0}=t_0$ and Steinberg return $\varphi_0^{m_0}=K_{t_0}F$. In the $m_0$-fold product, the cyclic map $\tau_0$ satisfies $\tau_0^{m_0}=\operatorname{diag}(K_{t_0})$. The associated $\widehat F_0=\tau_0^{-1}\operatorname{diag}(\varphi_0)$ exchanges the products of the opposite radicals, while the wrapping word retains $t_0$. The prescribed product variety supplies the strict $B_0$ action and ordinary Euler identity. The order $m_0$ may be divisible by $\ell$. This step uses neither averaging over $B_0$ nor an $m_0$th root.
\end{proof}

\begin{lemma}\label{lem:D-U-odd-frame-cyclic-return}
In the setting of Lemma~\ref{lem:D-U-primary-and-odd-frame}, suppose the remaining field--graph quotient has two-power order $m$ and a common residue branch of an $m$th root of the central return has been chosen. The normalized global and local returns have the same mixed quotient line, and the selected extensions satisfy the stated ordinary block-induction square.
\end{lemma}
\begin{proof}
Let the remaining field-graph quotient have cyclic order $m$, a power of $2$. Choose a defect-normalizing lift $b$ with $b^m=t\in B_0$. On the product variety use the coordinate conjugations $K_{a_0^jb a_0^{-j}b^{-1}}$ and their common parabolic permutation. The inverse flag-twisting isomorphism on the relevant site gives $Q_b$, preserving the ordered positive-radical product and the prescribed $B_0$ covariance. This inverse is a site isomorphism. The resulting top-cohomology return is
\refstepcounter{equation}\label{eq:D-U-cyclic-center-return}\(z=Q_b^mT_t^{-1}\in R^\times,\;
 R=\operatorname{End}(H^0 C)=Z(\mathcal O L_r c).\)
The unit $z$ is central on the whole block and is fixed in the prescribed common fixed ring. Its actual word retains the field, Pin and wrapping returns.

In the fixed complete local ring, assume a common residue branch of an $m$th root of $z^{-1}$ has been chosen. Since $m$ is prime to $\ell$, Hensel lifting gives its unique lift $h$. Then $T_b=Q_bh$ satisfies $T_b^m=T_t$ and retains the prescribed $B_0$ action. The local product geometry uses the same return word and Brauer residue for $z$. Its fixed defect subgroup is isomorphic to $D$. Choosing the local root $h_D$ in the same residue branch gives $\operatorname{Br}(h)=\overline{h_D}$.

Let an automorphism--Galois actor transport $b$ to its target word. After the actual $B_0$ return is removed, the ratio of the transported and target roots is an element of $\mu_m$. The same product geometry gives equal global and local residues for these ratios. Reduction is injective on $\mu_m$ because $m$ is prime to $\ell$, so the two ratios agree. The resulting mixed quotient line cancels in the two-arrow construction \eqref{eq:D-U-double-arrow}. This comparison permits $i$, $h$ and the $u$-label to move.

For the ordinary interface, induce the complex from its strict layer $\Gamma_0$ to the finite factor cover $\Gamma$. On Morita top cohomology, the normalized coset shift $S$ satisfies $S^m=1$. The integral idempotent $e_0=m^{-1}\sum_{j=0}^{m-1}S^j$ selects the prescribed extension, and the same idempotent selects its local counterpart. By \eqref{eq:D-Rickard-Morita-Hom-detection}, a zero upper-block projector is null-homotopic over the strict base layer. Apply the Brauer functor to this null homotopy and then take local cohomology. The resulting local projector is zero. Hence the selected global and local extensions lie in the corresponding Harris--Kn\"orr blocks, giving the ordinary block-induction square. The averaging uses $m$ only, not the possibly $\ell$-divisible group $\Gamma_0$.
\end{proof}

\begin{proposition}
For odd type-$A$ period $e$, the pure-quartic source construction applies to all four rational norm sectors described below. It retains arbitrary core rank, the paired extension indicator, the actual Pin graph return and the common ordinary block square at the actual defect group.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-U-odd-pure-quartic-source} gives the odd-period source and its marked origin. Lemmas~\ref{lem:D-U-primary-norm-fibers} and~\ref{lem:D-U-trivial-kernel-unitary} give the indicated primary and trivial-kernel comparisons. Lemmas~\ref{lem:D-U-primary-and-odd-frame} and~\ref{lem:D-U-odd-frame-cyclic-return} give the odd-frame cyclic return and ordinary block square under their stated hypotheses.

The four $U$ sectors retain the rational norm frame and usual-cover hypotheses. They consist of the faithful split case $q\equiv3\pmod4$, faithful unitary case $q\equiv1\pmod4$, split trivial-$z_0$ case $q\equiv1\pmod4$, and unitary trivial-$z_0$ case $q\equiv3\pmod4$. For even half-rank use the full component. For odd half-rank use the connected type-$A$ Levi with its coupled ambient graph. The primary patterns retain their full colors and the Pin cross term. For every core and weight, the full type-$A$ source supplies the height-zero labels. The regular equivalence preserves their heights and actual defect group. The preceding ordinary block square and common mixed matrices transport these source pairs to both endpoints in all four sectors.
\end{proof}

\begin{proposition}
For faithful exchanged $Q(a,c)$ with $4\mid d$, the height-zero primary spaces retain their orthogonal and quartic multiplicities and actual centralizer. The corresponding residual source comparisons and ordinary anchors transport the whole marked block to its actual normalizer.
\end{proposition}
\begin{proof}
Return to faithful exchanged $Q(a,c)$ with $d=\operatorname{ord}_\ell(q)=4j$. Let $u$ be a commuting $\ell$-element, and use its unique odd-order lift commuting with the fixed lift of $s$. Its connected ambient centralizer is $K_u=C_X(u)$, with $C(su)\leq K_u$, put $J_u^*=C(s)^\circ\cap K_u$. A nontrivial $q$-primary orbit $\Omega$ has length $4j_\Omega$, where $j_\Omega=j\ell^{a_\Omega}$. The $q^2$-action splits $\Omega$ into two orbits of length $2j_\Omega$, interchanged by $q$. Retain the orthogonal multiplicities $m_+,m_-$ and quartic multiplicity $m_A$, and set $M_\Omega=m_++m_-+2m_A$. The ambient primary factor is
\refstepcounter{equation}\label{eq:D-Q-four-primary}\(\mathrm{GU}_{M_\Omega}(q^{2j_\Omega}),\)
Its regular scalar colors $1,-1,i,-i$ have multiplicities $m_+,m_-,m_A,m_A$. Put $Q_\Omega=q^{2j_\Omega}$, since $Q_\Omega\equiv1\pmod4$, the quartic colors pair under unitary duality. The regular semisimple centralizer has factors
\(\mathrm{GU}_{m_+}(Q_\Omega)\times
 \mathrm{GU}_{m_-}(Q_\Omega)\times
 \mathrm{GL}_{m_A}(Q_\Omega^2),\)
These factors are taken inside the original spin norm fiber. The semisimple colors, relative height-zero labels and actual inertia groups remain separate, including both $m_+$ and $m_-$. The height condition uses the marked expression $v_\ell(\bigl(\lvert W\rvert/\lvert W_u\rvert\bigr))+v_\ell(\eta(1))$ and retains the same defect data.

The fixed-space ranks satisfy
\refstepcounter{equation}\label{eq:D-Q-four-rank-drops}\(a-a_0=\sum_\Omega j_\Omega(m_++m_-),\;
 c-c_0=\sum_\Omega4j_\Omega m_A.\)
In particular $c_0\equiv c\pmod4$, so the component parity and graph exponent remain those of the original $Q$ frame. When $a_0,c_0>0$, use the preceding $Q$ $t=1$ construction on the smaller fixed space. When $c_0=0<a_0$, use Section~\ref{sec:D-exchanged-I}. For $a_0=0<c_0$, use the even-rank $U$ double arrow if $c_0$ is even, and the connected odd-rank quartic construction with its coupled graph if $c_0$ is odd. When $a_0=c_0=0$, use the identity. The actual norm frame and residual parity select exactly the corresponding case in each construction.

In the odd-rank quartic boundary, the active Pin word $v_A$ and residual word $J_{c_0}$ are both odd. Their product retains the central factor in \eqref{eq:D-U-odd-coupled-return}, and its square is the original $Q$ return $g^2=k^{c\bmod2}$. When a residual component vanishes, its part of the original word is carried in the active factor.

For the component action on this primary family, put $r=c\bmod2$ and use the same two-coset coefficient space, namely
\(\widetilde K=\operatorname{diag}(K,K),\;
 T=\begin{pmatrix}0&K^r\\I&0\end{pmatrix},\; K^2=I,
 \; T^2=\widetilde K^r.\)
For a combined actor $a$ take the same base comparison $A_a$ on the global and source side, with $A_a\sigma_a(K)A_a^{-1}=u_aK$, and the prescribed matrix
\(W_a=\operatorname{diag}(A_a,v_aK^{\epsilon_a}A_a),
 \; v_a^2=u_a^r.\)
The composition rule is $v_{ab}=v_a\sigma_a(v_b)u_a^{\epsilon_b}$, with the actual Pin and central section return included. By \eqref{eq:D-Q-four-rank-drops}, the parity agrees with the $C_4$ or $C_2^2$ word used at $t=1$. For a moving label, first form the whole orbit module. For a fixed label, retain the joint component and spin-boundary commutant before taking a primitive corner or matrix coefficient. The two-power projectors are integral at odd $\ell$. After the product rules and common Brauer residue are established, the coherent complete-center root removes the pro-radical discrepancy.

For the all-parameter ordinary character, use the rational Levi $K_u$ and the induction
\refstepcounter{equation}\label{eq:D-Q-four-genuine-arrow}\(\chi=\pm R_{K_u}^{X}(\tau_u\xi_u).\)
The other part of the Jordan construction is performed inside the appropriate centralizer with its regular $J_u$. The primary flags and multiple-return word are those of \cite[Section 4.20]{Feitdraft}. The group $C(s)^\circ$ may contain orthogonal residual factors and is not assumed here to be a Levi of $X$.

The proper linear, diagonal and centralizer layer $B_1$ preserves the oriented primary flags. The restored component word centralizes $u$ inside $K_u$ and preserves the corresponding parabolic radical. Let the cyclic field word satisfy $a^r=s_0$. In the $r$-fold product variety, the last coordinate wraps by $s_0$, and the degree-one virtual determinant of the Euler/Hom module retains this return. Choose the same Frobenius and norm basis on each $\Omega$, including the odd-step square and graded ordering. With the prescribed factor identifications, the intermediate type-$A$ and residual cochains contract with their inverses in the common Hom-space. The norm cover and coupled odd Pin term remain in that contraction. An individual $u$-projector is used in characteristic zero, while the ordinary block comparison uses the whole series and its Brauer complex.

For the ordinary origin, let $\kappa_0$ fix the $\ell$-power roots and invert the prime-to-$\ell$ roots. It fixes $u$ and transports the rational bit by $x\mapsto x+cy$. In the exchanged frame $y=1$, use partial duality followed by graph to power $c$ and the proper individual restorer. On the active quartic factors, the exchange of $i,-i$ has underlying orthogonal determinant $1$. On the residual fixed space, its half-swap has determinant $(-1)^{c_0}=(-1)^c$. If $c$ is odd, \eqref{eq:D-Q-four-rank-drops} makes $c_0$ odd and positive, so the required fixed space exists. If that space is empty, then $c_0=0$ and $c$ is even. The restored word keeps the original central character and actual Pin return.

For a rational $C_4$ component, the duality and graph inversions restore the same primitive component character. The odd Dade test uses the actual period $4j_\Omega$, coprime to the odd field rotation on the marked orbit. Its prescribed return root is unique. The raw Euler/Hom determinant is transported with the same preferred star cover, together with every relative coefficient character. The normal $\ell$-field quotient is treated after the ordinary prime-to-$\ell$ layer.

The base blocks use \cite{KessarMalleJordanDistribution}, and the local endpoint uses the same primitive Brauer corner. The effective faithful outer image is abelian of two-exponent dividing $4f_2$. Once the odd origins and prescribed Euler/Hom extensions are matched, \cite[Theorem 2.1]{TangFurtherAM} gives a pure-two difference character. The bound $4f_2\mid\ell-1$ makes this character fixed by $\mathcal H_\ell$. Its class-fiber argument transports the ordinary intermediate groups and coefficients through the exact central quotient. The same source pair, primitive Brauer corner and fixed correction therefore give the ordinary and mixed relations at $N_X(D)$ in the faithful exchanged four-cycle frame.
\end{proof}

\begin{lemma}\label{lem:D-Q-nonfour-period-pin}
For exchanged $Q$ with $4\nmid d=\operatorname{ord}_\ell(q)$, put $e=d/\gcd(d,2)$, $\tau=-\eta_q(-1)$ and $e_A=\operatorname{ord}_\ell(\tau q)$. The stated period table and independent orthogonal and quartic core data hold. The ordered Pin packet product has the actual square \eqref{eq:D-Q-nonfour-packet-square}, including all cross terms and the total-rank component return.
\end{lemma}
\begin{proof}
For exchanged $Q$ with $4\nmid d=\operatorname{ord}_\ell(q)$, put $e=d/\gcd(d,2)$, $\tau=-\eta_q(-1)$ and $e_A=\operatorname{ord}_\ell(\tau q)$. Thus $e$ is odd. The orthogonal symbol uses its $e$-hook core and $a=a_0+ew_D$. The quartic partition independently uses its $e_A$-core and $c=c_0+e_Aw_A$. The two periods satisfy
\[
\begin{array}{c|cc}
 &\tau=+1&\tau=-1\\\hline
 d=e&e_A=e&e_A=2e\\
 d=2e&e_A=2e&e_A=e
\end{array}
\]
This follows from the unique element of order $2$ in the cyclic residue group. The ordinary $2$-core of the partition is a third datum, retained for the staircase construction. When $e_A$ is odd, $c$ and $c_0$ can have different parities. The component relation still uses the total rank $c$.

Split the quartic half-space into ordered residual and active packets of ranks $r_0,\ldots,r_t$, with $r_0=c_0$ and $\sum_i r_i=c$. In a common unit-norm frame, their Pin half-exchanges satisfy
\(a(J_i)=r_i\pmod2,\;
 J_iJ_j=z_0^{r_ir_j}J_jJ_i,\;
 J_i^2=z_0^{\binom{r_i}2}.\)
Consequently their ordered product has square
\refstepcounter{equation}\label{eq:D-Q-nonfour-packet-square}\((J_0\cdots J_t)^2
 =z_0^{\sum_i\binom{r_i}2+\sum_{i<j}r_ir_j}
 =z_0^{\binom c2}.\)
The rational norm frame may contribute an additional scalar, which remains in the same actual word. If the active rank is $E=e_Aw_A$, the total square exponent differs from the residual exponent by $c_0E+\binom E2$. This includes the cross terms between active packets as well as their individual squares. In particular, for odd $e_A$ the residual parity need not equal the total parity. The component relation remains $g^2=k^{c\bmod2}$ with the original central return.
\end{proof}

\begin{lemma}\label{lem:D-Q-oddA-zero-orthogonal-weight}
In the setting of Lemma~\ref{lem:D-Q-nonfour-period-pin}, suppose $e_A=e$ is odd and the orthogonal weight is $w_D=0$. The arbitrary quartic-core construction has matching global and source staircase and graded mixed factors, retaining both toral orientations and the stated root and central returns.
\end{lemma}
\begin{proof}
Assume first that $e_A=e$ is odd. Begin the $t=1$ construction with orthogonal weight $w_D=0$ and an ordinary cuspidal orthogonal core of rank $a=s^2$. For $s=1$, retain both toral orientations. The specified orthogonal core block has weight zero. Let the quartic partition $\lambda\vdash c$ have an arbitrary $e$-core $\rho$ of size $c_0$, and put $h=c-c_0=ew_A$. Both specified core blocks are defect zero, while the actual defect is carried by the active quartic part. The ambient core groups may still contain $\ell$-elements.

Put $k=|\operatorname{core}_2\lambda|$ and $l=|\operatorname{core}_2\rho|$. The domino paths of \cite{GMdraft,Feitdraft} use the oriented staircase exponents
\(E_\lambda=E_k^0+(c-k)/2,\;
 E_\rho=E_l^0+(c_0-l)/2\pmod2.\)
The required comparison in that model is
\refstepcounter{equation}\label{eq:D-Q-oddA-staircase-difference}\(E_\lambda-E_\rho
       =\lfloor h/2\rfloor+h\tau_R\pmod2,\)
Here $\tau_R$ is the residual finite-form Pin parity. In the even-$s$ orientation, $E_b^0=s/2+\lfloor b/2\rfloor$. The split $s=1$ orientation replaces the common constant by $1$. The identity
\(\left\lfloor\frac{c_0+h}{2}\right\rfloor
 -\left\lfloor\frac{c_0}{2}\right\rfloor
 =\lfloor h/2\rfloor+(h\bmod2)(c_0\bmod2)\)
gives \eqref{eq:D-Q-oddA-staircase-difference} in these orientations, with $\tau_R\equiv c_0\pmod2$. For odd $s$ in the nonsplit orientation, the diagonal $j_\omega$ transports the form lift to $\omega w_0$ and changes its square class. First compare the full oriented staircase family, then transport both models by that same $j_\omega$. The ordinary $2$-cores of $\lambda$ and $\rho$ need not agree.

For $w_A>0$, the active source uses the norm-one boundary $g_0$ with $g_0^2=z_0$. Its two source characters retain the same relative label $\eta_\lambda\in\operatorname{Irr}(C_e\wr\mathfrak S_{w_A})$. Put $K_h=h(h+1)/2$ and $\epsilon_\sigma=(b_\sigma/p)$. The finite ratio in the prescribed active model is $1$, and the field ratio is $\epsilon_\sigma^{K_h}$. The rotation colors in $\mu_{2e}$ and rational Specht matrices are transported on the complete family, without division by $\eta_\lambda(1)$. For $w_A=0$, retain the common defect-zero base pair. When $p\equiv3\pmod4$ and $h$ is odd, the prime-field-fixed finite element $g$ changes $b_A,v_A$ simultaneously to $gb_A,v_Ag^{-f}$. Its product return $b_A^fv_A$ remains unchanged.

The parent representation uses the graded Clifford multiplication $R(xy)=R_A(x)U_A^{a_R(y)}\otimes R_R(y)$, with both the parity and Frobenius-boundary kernel relations. Put $h_1=h\bmod2$, $h_2=\tau_R$ and $L=h_1+h_2+h_1h_2\pmod2$. The product conversion uses one root $\beta$ with
\refstepcounter{equation}\label{eq:D-Q-oddA-product-root}\(\beta^f=i^{h_1+h_2+h_1h_2\bmod2},\;
 \frac{\sigma(\beta)}{\beta}
   =\epsilon_\sigma^{h_1+h_2+h_1h_2}.\)
For the linear form $\tau=1$, one has $q\equiv3\pmod4$ and odd $f$. Choose $\beta\in\mu_4$ with $\beta^f=i^L$, quadratic reciprocity gives the ratio in \eqref{eq:D-Q-oddA-product-root}, retaining the possible movement of $i$. For the unitary form $\tau=-1$, write $f=2^sf_0$ with $f_0$ odd. The order equation gives $v_2(\operatorname{ord}_\ell(p))=s+1$ and $2f_2\mid\ell-1$. Choose a primitive $2^{s+2}$-root $\zeta$ and $u$ with $uf_0\equiv L\pmod4$, and take $\beta=\zeta^u$. If $v_2(\ell-1)\geq s+2$, the root ratio and quadratic multiplier are $1$, at $v_2(\ell-1)=s+1$, they agree by reciprocity. For $s=0$, the same $\mu_4$ choice gives the stated ratio. Thus $\beta$ retains both its prescribed $f$th return and its actual Galois variation.

The two single-block conversions and graded cross term give $K_h+h+h\tau_R\equiv\lfloor h/2\rfloor+h\tau_R\pmod2$, agreeing with \eqref{eq:D-Q-oddA-staircase-difference}. If $\sigma(i)/i=(-1)^j$, use the tensor correction $U_A^{hj}\otimes U_R^{(h+R)j}$ with $R=2a+c_0$. It removes the finite parity discrepancy while retaining both field operators. The raw volume, normalized volume and boundary self-twists remain separate words. Transport the common $K,T$ matrices and the joint $S,U$ corners, or the full matrix coefficient, on the entire family before taking an individual combined stabilizer. The mixed comparison uses these same operators and centralizer scalars on both sides.
\end{proof}

\begin{lemma}\label{lem:D-Q-oddA-pointwise-flag}
Let $X\unlhd A=XH$, with $H$ stabilizing the flag--source pair $(\mathcal F,\beta)$ and $P=X\cap H=X_{\mathcal F}$ fixing $\beta$ by inner conjugation. Let $Q\leq X$ have $A$-stable $X$-class and fix each marked subspace of $\mathcal F$ pointwise. Suppose $N_X(Q)$ is transitive on the corresponding proper flags in $V^Q$. Then the stabilizers satisfy \eqref{eq:D-Q-pointwise-flag-factorization}. In the zero-orthogonal-weight source of Lemma~\ref{lem:D-Q-oddA-zero-orthogonal-weight}, the indicated marked hook chains and endpoint families satisfy these hypotheses with their actual transports and common source cochains.
\end{lemma}
\begin{proof}
For the ordinary hook chain, retain the actual flag/source stabilizer. Let $X\lhd A=XH$, where $H$ stabilizes the chosen pair $(\mathcal F,\beta)$ and $P=X\cap H=X_{\mathcal F}$. Assume that $P$ fixes the inflated source character $\beta$ by inner conjugation. Choose $Q\leq X$ whose $X$-class is preserved by $A$, and suppose $Q$ fixes every marked subspace of $\mathcal F$ pointwise. Finally, assume $N_X(Q)$ is transitive on the flags in $X\mathcal F$ of this proper type that lie in $V^Q$. Then
\refstepcounter{equation}\label{eq:D-Q-pointwise-flag-factorization}\(H=P N_H(Q),\;
 H/P\simeq N_H(Q)/N_P(Q)
       \simeq N_A(Q)/N_X(Q).\)
Indeed, for $h\in H$ choose $n\in X$ such that $Q^{hn}=Q$. If $W$ is marked in $\mathcal F$, then $W^{hn}=W^n$ because $h$ fixes the flag. Since $Q$ fixes $W$ pointwise, $Q^{hn}=Q$ fixes $W^n$ pointwise. The transitivity hypothesis gives $m\in N_X(Q)$ with $\mathcal F^{nm}=\mathcal F$, so $nm\in P$. Consequently $hnm\in N_H(Q)$ and $H=PN_H(Q)$, as $P\lhd H$. The quotient identities in \eqref{eq:D-Q-pointwise-flag-factorization} follow from $A=XH$. The element $nm\in P$ also restores $\beta$. For a mixed actor, the coefficient Galois part does not move the natural-space flag, so the same ordinary projection supplies $n,m$.

For $w_D=0$, take $Q=\Omega_1Z(D_A)$. Its wreath-center scalar acts nontrivially on every active packet and trivially on the core, giving $V^Q=V_0$. The chosen hook flags lie in $V_0$. For an internal two-dimensional hook step the residual rank is at least $4$, and for an internal degenerate four-dimensional step it is at least $8$. Witt extension gives a special-orthogonal transporter for the relevant proper flag type. A matching spinor norm from the flag stabilizer's general-linear torus corrects it into $\Omega(V_0)$, which lifts to finite $\operatorname{Spin}(V_0)$. This lift centralizes the unique odd lift of $Q$. Terminal maximal-family marks remain separate.

After the first step, the inherited actors normalize the same $Q$. Each successor flag is chosen in its current fixed core space, so the hypotheses of \eqref{eq:D-Q-pointwise-flag-factorization} propagate along the marked orbit. The intermediate source blocks need not have the final defect group. The argument uses the pointwise-fixed marked flags and their proper type, including at $e=1$. The terminal maximal-family cases use their separate marks and endpoint modules.

Nondegenerate ordinary hook chains of nonzero symbol defect end at the corresponding proper cuspidal module. At zero symbol defect, use the pure-quartic or toral endpoint with its stated conditions. For a degenerate symbol $(A,A)$, paired-box extraction retains the incidence permutation matrix $B$ of \cite[Sections 7.19--7.20]{Feitdraft}, with $B\Pi_{\rm source}=\Pi_{\rm target}B$. The local matrix is $I_{\rm active}\otimes B$. At the rank-two terminal boundary, the two proper flag marks have incidence $I_2$. The same central torus line is chosen on both ends.

The whole labels have the original action
\[
 k(x,y)=(x+1,y+1),\;
 g(x,y)=(y,x+c\bmod2),\; g^2=k^{c\bmod2}.
\]
Use this full parent before taking an individual corner, since global and residual component stabilizers can have different orders. For $w_A>0$, the graph transporter in $N_X(Q)$ inverts an entire permutation orbit of active packets. The orbit size is odd and $e$ is odd, so its active word is improper. Multiply it by a residual reflection and a centralizing-torus spinor correction to obtain the proper finite spin lift. The prime-field correction stays in the actual word, which transports the second flag's matrices and cochains on the same family. For $w_A=0$, use the defect-zero identity endpoint. For arbitrary orthogonal cores, use these same flag transports in the coset/Hom construction. Tensor the actual active type-$A$ modules with the residual core module before taking its central corner. The identical transported matrices then preserve the product cochain and central scalar.
\end{proof}

\begin{lemma}\label{lem:D-Q-oddA-arbitrary-weights}
In the setting of Lemmas~\ref{lem:D-Q-nonfour-period-pin} and~\ref{lem:D-Q-oddA-pointwise-flag}, let $e_A=e$ be odd and retain arbitrary orthogonal and quartic weights $w_D,w_A$. The natural defect frame satisfies \eqref{eq:D-Q-oddA-normalizer-intersection}. The two-stage hook and graded-source construction retains the same mixed matrices, labels, scalar and actual normalizer.
\end{lemma}
\begin{proof}
For arbitrary $w_D,w_A$, write the actual odd defect group as $D=D_D\times D_A$ in the specified norm model, and put $Q=\Omega_1Z(D)$. An orthogonal packet contributes multiplicity $2$ to its nontrivial natural $Q$-weights, while a quartic packet contributes multiplicity $1$. After a permutation orbit of length $\ell^b$, these multiplicities have the forms $2\ell^b$ and $\ell^b$, respectively. Since $\ell$ is odd, the two types have different parity. Thus the natural $Q$-module recovers the orthogonal active space $V_D$, the quartic active space $V_A$ and the fixed space $V^Q$. A natural semilinear normalizer preserves all three. The factors $D_D,D_A$ are recovered as the action kernels on the complementary supports, and their actual odd lifts are retained. Hence
\refstepcounter{equation}\label{eq:D-Q-oddA-normalizer-intersection}\(N_X(D)=N_X(D_D)\cap N_X(D_A).\)
The inclusion from right to left in \eqref{eq:D-Q-oddA-normalizer-intersection} is immediate. Conversely, a normalizer of $D$ normalizes its characteristic subgroup $Q$, preserves $V_D,V_A$ by their multiplicities, and therefore normalizes each action kernel. This uses the specified natural defect model.

In the first stage, keep the entire quartic $\lambda$-module and remove the orthogonal active weight. Put $Q_D=\Omega_1Z(D_D)$. Then its fixed space contains $V_A$ and the core, so the marked hook flags remain pointwise fixed by $Q_D$. The ordinary hook/Hom model compares $(\Lambda,\lambda)$ with $(\kappa_D,\lambda)$ in the same cuspidal orientation. Its relative field ratio is $\epsilon_\sigma^{h_D}$, where $h_D=ew_D$, and the normalized-volume change is $(-1)^{h_D}$. The graded finite Frobenius boundary uses the following shear.

On the even orthogonal active support, use the finite Pin parent with prime-field-fixed volume $\omega_D$, form word $v_D$, field generator $b_D$ and return mark $\Delta_D=b_D^fv_D$. The support has rank $2h_D$ and its form word is even, giving $\omega_D^2=1$ and $[\omega_D,v_D]=1$. If the residual form has grade $t$, put
\refstepcounter{equation}\label{eq:D-Q-oddA-volume-shear}\(v'_D=\omega_D^t v_D,\;
 \Delta'_D=\omega_D^t\Delta_D.\)
Since conjugation by $\omega_D$ contributes the central grade sign, the boundary coordinate changes to $d'_D=d_D+ta_D$. The finite parent and its spin fixed subgroup remain the same. The original field matrix $B_D$ retains the full return
\(B_D^f=R(\Delta_D)R(v_D)^{-1}
       =R(\Delta'_D)R(v'_D)^{-1}.\)
Because $\omega_D^2=1$ and $[\omega_D,v_D]=1$, the square return of $v_D$ is unchanged. The same even Lang transporter works before and after the shear, so its prime-field inner correction and mixed cochain agree. The original type-$I$ field root and relative extensions remain in the same model.

Form the finite pullback with $a_D+a_R=0$ and $d'_D+d_R=0$, then quotient its diagonal central two-kernel. The type-$I$ root, relative extensions and full quartic module use this same pullback. At $a_0=0$ and odd $c$, the geometric $g$ factors are both odd, and their product has square $z_0G_D^2G_R^2$. The full rational Frobenius word on the orthogonal support remains even, since $\beta\equiv c$ there. For $\beta=1$, the geometric $g$ transports the family without becoming an extra finite rational component.

The same-word substitution transports the common $K,T,S,U$ operators and their matrix coefficient. The shear adds the rational scalar $(-1)^{h_Dt}$ to normalized volume. First apply the integral graded Fong/Dade--Glauberman--Nagao color extraction, tensored with the identity on the full residual $Q$-module. Its matrix units are $e_{ij}\otimes1$. This residual module may have nonzero $A$-defect. The second stage uses the $w_D=0$ system with $D_D$ still marked. Identify the intermediate representation once, so a scalar cochain occurs inversely in the adjacent stages. With the stated source identifications, \eqref{eq:D-Q-oddA-normalizer-intersection} gives the endpoint $N_X(D)$ and retains the relative labels and centralizer scalars.
\end{proof}

\begin{lemma}\label{lem:D-Q-oddA-marked-ordinary-correction}
In the setting of Lemma~\ref{lem:D-Q-oddA-arbitrary-weights}, the marked base-block and odd-field origins admit the stated mixed-fixed pure-two correction on the actual faithful inertia. With the original common-model and marked-cover hypotheses, it gives the indicated ordinary intermediate and inverse-factor coefficient relations.
\end{lemma}
\begin{proof}
The ordinary base block uses the $e$-hook and $e$-core Jordan data in the rank-two connected-center regular parent of \cite{KessarMalleJordanDistribution}. Its canonical source and Brauer pair descend along the same spin covered-block orbit. Retain the joint $S,U$ idempotents, or their full matrix coefficient, and align the two block orbits by the same finite translation. This locates the base pair. The upper ordinary relation uses the separate extension comparison below.

For $t=1$, use complex duality followed by graph to power $c$ and the proper individual restorer. The inverse word changes the rational bit by $x\mapsto x+c$, while graph changes it by $x\mapsto x+1$. Thus their combined star operation restores the total rational frame and center. On a rational $C_4$ component, its two inversions restore the primitive label. The induced action on an odd cyclic extension or cover torsor is affine inversion, with square $1$. Each such torsor consequently has a unique fixed origin. The ordinary duality used here need not belong to $\mathcal H_\ell$.

In the primitive-coordinate Dade test, the rotation's odd period divides $e$. Let $C_b$ be the relevant odd field axis. If an odd prime $r$ divided both $|C_b|$ and $e$, write $q=q_0^{r^v}$. The order formula would make the $r$-part of $\operatorname{ord}_\ell(q_0)$ larger than the part available in the signed $q$-rotation. Thus $\gcd(|C_b|,e)=1$, and the actual return has a unique $|C_b|$th root. The rational flag, Weil determinant and Euler/Hom models must transport this root to the same star-fixed global and source covers. The volume shear contributes a rational sign, while the type-$I$ and Pin conversion roots have two-primary order. All relative coefficient characters retain the same cover origin, including nonreal labels and degrees divisible by $\ell$.

Suppose the rational center is $\langle\omega\rangle\simeq C_4$. For a combined stabilizer element $a\sigma$, write $a(\omega)=\omega^{r_a}$ and $\sigma(i)=i^{u_\sigma}$ with $r_a,u_\sigma\in\{1,-1\}$. Stability of the faithful primitive central character gives $r_au_\sigma=1\pmod4$. The root-lattice cocycle identifies the ordinary power on the diagonal group $H^1(F,Z)\cong C_4$ with the same $r_a$. Thus a diagonal line $\lambda$ satisfies $\lambda^{a\sigma}(d)=\sigma(\lambda(d^{r_a}))=\lambda(d)^{r_au_\sigma}=\lambda(d)$. This remains valid when $\sigma(i)=-i$.

In this frame, the center-stable ordinary outer image is $C_4\times K$, where $K$ is cyclic of order $f$. If $q\equiv3\pmod4$, then $f$ is odd. If $q\equiv1\pmod4$ and $d=2e$, the order equation gives $2f_2\mid\ell-1$. The pure-two lines of $K$ are therefore fixed by the current combined actors. An effective quotient $F_{\rm eff}$ may be a slanted subgroup of $C_4\times K$. Extend its pure-two line to the two-part of the product, then restrict the fixed extension back to $F_{\rm eff}$. If the rational center is $C_2$ or $C_2^2$, the allowed faithful image has two-exponent at most $2f_2$ and retains the actual graph-field return. The same period arithmetic fixes its pure-two lines.

With the same finite factor cover, base-block pair and matched odd origin, apply \cite[Theorem 2.1]{TangFurtherAM}. The odd difference is then trivial, leaving a pure-two correction $\delta$. Its combined invariance preserves the original factor set, mixed function, centralizer scalars and actual returns. The integral class-fiber argument carries the inverse-factor coefficient representations and ordinary intermediate groups. Whole-orbit Clifford induction restores moving source colors. This application retains the source's marked odd-cover and common-model hypotheses.
\end{proof}

\begin{proposition}
For exchanged $Q$ with odd type-$A$ period, the graded active-core construction extends from zero orthogonal weight to the full marked source family. It retains the actual Pin cross-relations, primitive central characters and odd-cover origin, and gives the ordinary and mixed block relation with all coefficient spaces.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-Q-nonfour-period-pin} gives the period and actual Pin packet returns. Lemmas~\ref{lem:D-Q-oddA-zero-orthogonal-weight} and~\ref{lem:D-Q-oddA-pointwise-flag} give the zero-orthogonal-weight system and its marked flag transports. Lemma~\ref{lem:D-Q-oddA-arbitrary-weights} extends the same model to the full source family, and Lemma~\ref{lem:D-Q-oddA-marked-ordinary-correction} gives its ordinary correction under the stated hypotheses.
\end{proof}

\begin{lemma}\label{lem:D-Q-oddA-primary-factors}
For the odd-period exchanged $Q$ construction, let $u$ be a commuting $\ell$-element, $\tau=-\eta_q(-1)$ and $t_\Omega=e\ell^{b_\Omega}$ for a nonzero primary orbit. The actual primary factor and residual rank and rational-bit data are \eqref{eq:D-Q-oddA-primary} and \eqref{eq:D-Q-oddA-primary-ranks}, retaining the two separately marked quartic colors and the stated defect-adapted residual endpoints.
\end{lemma}
\begin{proof}
For a commuting $\ell$-element $u$, put $t_\Omega=e\ell^{b_\Omega}$ for a nonzero primary parameter. This $t_\Omega$ is odd. If $\tau=1$, the $q$-orbit has length $t_\Omega$ and is distinct from its inverse. If $\tau=-1$, the self-dual $q$-orbit has length $2t_\Omega$ and gives two inverse $(-q)$-orbits. The exchanged orthogonal frame gives equal multiplicity $m_D$ on its two sign packets. The quartic half has separately marked multiplicities $m_{A,+},m_{A,-}$, which may differ. Together they form the single ambient factor
\refstepcounter{equation}\label{eq:D-Q-oddA-primary}\(H_\Omega=\mathrm{GL}^{\tau}_{2m_D+m_{A,+}+m_{A,-}}
                         (q^{t_\Omega}),
 \;\mathrm{GL}^{-}=\mathrm{GU}.\)
Set $Q_\Omega=q^{t_\Omega}$. In the original regular norm line, choose $\beta$ with $\beta^{Q_\Omega}=-\beta$ for $\tau=1$, or $\beta^{-Q_\Omega}=-\beta$ for $\tau=-1$. The orthogonal color is $\{\beta,-\beta\}$ and the quartic colors are $\beta i,-\beta i$. Each quartic color is stable under the corresponding $Q_\Omega$-linear or unitary operation. The connected regular centralizer has factors
\(\mathrm{GL}_{m_D}(Q_\Omega^2)\times
 \mathrm{GL}^{\tau}_{m_{A,+}}(Q_\Omega)\times
 \mathrm{GL}^{\tau}_{m_{A,-}}(Q_\Omega).\)
The actual spin object is their common norm fiber with the residual group. The factor $H_\Omega$ in \eqref{eq:D-Q-oddA-primary} uses the general semisimple systems of Sections~\ref{sec:linear} and~\ref{sec:unitary} with all three colour multiplicities.

The residual ranks and rational bit obey
\begin{equation}\label{eq:D-Q-oddA-primary-ranks}
 a-a_1=\sum t_\Omega m_D,\;
 c-c_1=\sum t_\Omega(m_{A,+}+m_{A,-}),\;
 \beta_1=\beta+c-c_1\pmod2.
\end{equation}
The last $\beta$ is the original rational-class bit, distinct from the regular scalar above. The relation follows by retaining the exchanged orthogonal sign $(-1)^{c+\beta}=(-1)^{c_1+\beta_1}$. Since $c-c_1$ can be odd, the residual bit $\beta_1$ can differ from $\beta$. The full component still uses the total $c$ and the ordered return \eqref{eq:D-Q-nonfour-packet-square}.

In the original marked inertia, height zero uses $\operatorname{ht}(\chi(u,\eta))=v_\ell\bigl(\lvert W\rvert/\lvert W_u\rvert\bigr)+v_\ell\eta(1)$. Choose its $D$-adapted representative and actual Brauer pair, retaining both quartic colors. On the fixed space, use the $t=1$ model for $Q$ when both ranks are positive, and for exchanged $I$ when $c_1=0<a_1$. For $a_1=0<c_1$, use the even-rank $U$ model or the odd-rank connected Levi with coupled graph. If $a_1=c_1=0$, use the identity endpoint. The residual norm frame, graph action and central character are those of the corresponding construction, so its pair is used before any central quotient.
\end{proof}

\begin{lemma}\label{lem:D-Q-oddA-primary-euler-return}
In the setting of Lemma~\ref{lem:D-Q-oddA-primary-factors}, let $K_u=C_X(u)$ and retain the corresponding primary line $\tau_u$ on the actual norm cover. The actual field-cycle product and prescribed Levi extension give the stated Euler/Hom mixed-matrix transport, including its inner, diagonal, graph and central returns.
\end{lemma}
\begin{proof}
For $u\ne1$, the full centralizer of $su$ lies in the connected proper rational Levi $K_u=C_X(u)$. The regular factors give the $K_u$-module $\tau_u\xi_u$ and its local source on the same norm cover. The line $\tau_u$ is trivial on the central two-kernels. On prime-to-$\ell$ inertia, use its unique $\ell$-primary extension with the actual norm return. The normal $\ell$-field layer is restored at the end through its full Clifford fibers.

Write the inertia as $A=XB$ with $X\cap B=K_u$. Let $B_1$ contain the linear inertia, action centralizer and kernel of field projection. If $B/B_1$ has generator $a$ and period $r$, retain the return $s_0=a^r\in B_1$. Choose the cocharacter generically on active central primary weights and as $0$ on the fixed space. An improper linear kernel differs from a reflection on that fixed space by a proper $K_u$ actor, so it fixes the chosen radical. If the fixed space is empty, there is no improper $u$-centralizer. Then the split graph power in the return is trivial, and in twisted type the field image omits its graph involution. In these cases the source chooses a Steinberg map $\psi$ satisfying
\(\psi^r=K_{s_0}F,\;
 \psi K_b=K_{aba^{-1}}\psi\;(b\in B_1).\)
The chosen radical need not be $F$-stable in the setting of \cite[Section 4.20]{Feitdraft}.

On the $r$-fold product use
\[
 T(x_0,\ldots,x_{r-1})
 =(x_1,\ldots,x_{r-1},K_{s_0}(x_0)),\;
 \mathcal F=T^{-1}\operatorname{diag}(\psi).
\]
Its identities are $T^r=\operatorname{diag}(K_{s_0})$ and $\mathcal F^r=\operatorname{diag}(F)$. The field cycle therefore retains $s_0$, including its inner, diagonal, graph and central parts. The diagonal action centralizer is trivial on this variety. Full centralizer containment gives the genuine signed induction $\chi=\pm R_{K_u}^X(\tau_u\xi_u)$ with virtual multiplicity $\pm1$. The Hom/determinant construction of \cite[Section 3.13]{Feitdraft} uses the specified Levi extension and transports its mixed matrices. In this comparison, the same intermediate type-$A$ cochains occur inversely. The source orbit induction retains the total-$c$ component on the path to $N_X(D)$.
\end{proof}

\begin{proposition}
The odd-period exchanged $Q$ construction extends to every height-zero primary parameter through its actual reciprocal or unitary packets. The pointwise flag factorization and canonical source column preserve the ordinary anchor, while the same mixed-fixed correction retains the full central and coefficient data, including $e=1$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-Q-oddA-primary-factors} gives the marked primary factors and residual bit. On each active factor $H_\Omega$, retain the corresponding scalar $\beta$ chosen there. Lemma~\ref{lem:D-Q-oddA-primary-euler-return} gives the actual field-cycle and the common primary line $\tau_u$.

If $V^u\ne0$, the ordinary origin uses partial duality $\kappa_0$ fixing the $\ell$-power roots and inverting the $\ell'$-roots. Follow it by graph to the total power $c$ and a proper restorer on the fixed space. On an active factor $H_\Omega$, multiply the inverse regular lift by the common scalar $-\beta^2$. This exchanges the orthogonal pair $\{\beta,-\beta\}$ and restores each quartic scalar $\beta i,-\beta i$ separately. Hence the projective restoration retains unequal $m_{A,+},m_{A,-}$ and the same norm line.

If $V^u=0$, use full duality and restore $(s^{-1},u^{-1})$ simultaneously. In the original eigenbasis, reciprocal-block duality has $\det j_{\rm inv}=(-1)^n=(-1)^c$, where $n=2a+c$. A reciprocal pair or self-dual packet contributes its half-dimension to this exponent. The $q^2$ orthogonal duality and its field image, together with the quartic transpose pairing, retain the regular colors and norm fiber. Full duality followed by graph to power $c$ and the proper restorer recovers the frame, carrying unequal quartic multiplicities to their corresponding dual primary blocks. The $\tau_u$ line is restored using the same unique prime-to-$\ell$ inertia extension. This star selects an ordinary origin without requiring an improper centralizer of $u$.

In both cases, star acts by affine inversion on the odd cover torsor. The rational Euler/Hom determinant and the same color coefficients are transported with its unique origin. The Dade rotation has odd period dividing $e\ell^b$. Its prime-to-$\ell$ field test reduces to coprimality with $e$. The $\ell$-primary return of $\tau_u$ also has a unique root on that axis. The Jordan block and Brauer corners locate the base pair with the original defect and both colors. With the prescribed raw-origin and operator comparisons, the preceding combined-fixed pure-two correction applies to the faithful center stabilizer, including slanted inertia subgroups. The exact quotient and actual local endpoint retain their original returns.

At $e=1$, the partition $1$-core is empty. Its orthogonal $1$-core is the cuspidal or toral symbol, or the rank-zero endpoint, and its active odd-root operation is the identity. The pointwise flag factorization, even-support volume shear, multiplicity separation and Euler return retain their stated hypotheses at $e=1$. The ordinary anchor and mixed-fixed arithmetic use odd $e$. These constructions give the faithful exchanged $Q$ odd-period relation on the usual cover in the natural frame. The ordinary anchor is fixed first, and the mixed-fixed correction is applied to that same family.
\end{proof}

\begin{lemma}\label{lem:D-Q-evenA-defect-and-colors}
For exchanged $Q$ with $e_A=2e$ and $e$ odd, including $e=1$, let $D=B\rtimes(P_D\times P_A)$ be the actual defect frame below. The primary base $B$ is characteristic in $D$ and gives \eqref{eq:D-Q-evenA-base-endpoint}. The two primitive colors retain their distinct proper-circle marks and actual Fong inertia.
\end{lemma}
\begin{proof}
For exchanged $Q$ with $e_A=2e$, take $e$ odd, including $e=1$. Put $\iota=\eta_q(-1)$ and $A_\ell=v_\ell(q^e-\iota)$. In the chosen defect frame,
\(D=B\rtimes(P_D\times P_A),\;
 B\simeq(C_{\ell^{A_\ell}})^{w_D+w_A}.\)
The relative rotations have order prime to $\ell$, and the remaining norm and component kernels are two-primary. Thus the odd lift retains the displayed permutation semidirect structure, with $P_D,P_A$ acting on their respective coordinates.

The base $B$ is characteristic in $D$. Indeed, let $A_0\lhd D$ be abelian and take $x\in A_0$ with permutation image $\pi$. For every $b\in B$, normality gives $[b,x]\in A_0\cap B$, since $A_0$ is abelian, $[[b,x],x]=1$. In additive notation on $B$, this says $(\pi-1)^2b=0$. If $\pi\ne1$, a moved coordinate lies in a cycle of length at least $3$, because $P_D\times P_A$ is an odd $\ell$-group. Choose nonzero $b$ supported on that coordinate. Then $\pi^2b-2\pi b+b$ is nonzero there, a contradiction. Hence $A_0\leq B$ and $B$ is the unique largest normal abelian subgroup of $D$. Consequently
\refstepcounter{equation}\label{eq:D-Q-evenA-base-endpoint}\(N_X(D)\leq M=N_X(B).\)
Block-defect conjugacy makes the current block actors preserve the $X$-class of $D$, and hence that of $B$. In this natural model $M$ may move the two kinds of support. The full color-block inertia is therefore retained inside $M$.

On a primitive coordinate, put $Q=q^e$ and use the multiplicity group $\mathrm{GL}_2^{\iota}(Q)$, where $\ell\mid Q-\iota$. Its determinant/spin cover splits off the unique odd scalar coordinate, leaving the specified defect-zero normal color block. The orthogonal color and its quartic determinant twist in \eqref{eq:D-U-proper-color} both have degree $Q-\iota$. Their proper-circle marks distinguish them. On $T=\mu_{Q-\iota}$, the orthogonal root-circle character restricts to $\eta_T$, and the extra line $\Gamma_i$ also restricts to $\eta_T$. Their product therefore has trivial restriction to $T$. The $\ell$-primary $B$-colors are trivial on the prime-to-$\ell$ part of this circle, so these marks remain distinct.

Field, inverse graph and coefficient transport preserve the quadratic and trivial proper-circle marks. The inertia $M_\gamma$ of a chosen normal color block consequently permutes places within each complete color type. Its permutation $\ell$-Sylow is $P_D\times P_A$, and the specified defect group is $D$. The full group $M$ can move $\gamma$ to another position in its normal-block orbit. The final Fong induction uses the actual $M_\gamma$ and that whole orbit.
\end{proof}

\begin{lemma}\label{lem:D-Q-evenA-color-field-returns}
In the setting of Lemma~\ref{lem:D-Q-evenA-defect-and-colors}, the faithful orthogonal and quartic color field operators satisfy \eqref{eq:D-Q-evenA-correct-field}, with the indicated linear and unitary coordinate returns and the same Galois comparison. Their determinant circle, central square and self-twist remain separate actual operators.
\end{lemma}
\begin{proof}
Use the faithful spin-boundary representation $R_D$ with $R_D(z_0)=-I$. Its quadratic determinant self-twist satisfies $J^2=1$ and $JR_D(g)J^{-1}=\eta_{\det}(g)R_D(g)$. The bare prime-field operator $C_D$ commutes with $J$. Put $k=(p-1)/2\pmod2$ and $F_0=fe$, so $Q=p^{F_0}$. In the linear case $Q\equiv1\pmod4$, take the cuspidal operator $C_D=J^kB_0$. In the unitary case $Q\equiv3\pmod4$, take the principal Lang operator $C_D=\rho(b)J^kB_0$ with its original Lang norm. The quartic-twisted representation and operator are
\refstepcounter{equation}\label{eq:D-Q-evenA-correct-field}\(R_A=\Gamma_iR_D,\; C_A=J^kC_D.\)
Since $\Gamma_i^{p-1}=\eta_{\det}^k$, the operator $C_A$ implements the same prime-field action on $R_A$. In the linear case, $kF_0$ is even and its returns are $C_A^{F_0}=J$ and $C_A^{2F_0}=I$. In the unitary case, let $w=\bigl(\begin{smallmatrix}0&1\\-1&0\end{smallmatrix}\bigr)$. Here $k=1$ and $F_0$ is odd, so the principal Lang norm gives
\refstepcounter{equation}\label{eq:D-Q-evenA-GU-return}\(C_A^{F_0}=\rho(w^{-1})J,\;
 C_A^{2F_0}=\rho(-I)=-I.\)
The central square in \eqref{eq:D-Q-evenA-GU-return} uses the faithful principal parent with $\rho(-I)=-I$. The rank-two Galois calculation gives bare field ratio $\epsilon_\sigma$ in both rational forms. If $\sigma$ moves $\Gamma_i$, the same self-twist $J$ restores that line.

For linear trace coordinates, take $\alpha^2=\nu$ with $\nu$ nonsquare and choose $\beta^4=\nu$. The transported determinant parent uses
\[
 A_p=\operatorname{diag}(1,\nu^{(p-1)/2}),\;
 \widehat A_p=(A_p,\beta^{p-1}),\;
 B_{A,\mathrm{coord}}=R_A(\widehat A_p)C_A.
\]
Put $S=\operatorname{diag}(1,-1)$ and $C=\beta^{Q-1}$. The coordinate norm has $C^2=-1$ and gives
\[
 B_{A,\mathrm{coord}}^{F_0}=R_A(S,C)C_A^{F_0},\;
 B_{A,\mathrm{coord}}^{2F_0}=R_A(I,-1)C_A^{2F_0}=-I.
\]
The actual word retains $\Gamma_i(\widehat A_p)=\chi_i(\det A_p)$. If $\Gamma_i^\sigma/\Gamma_i=\eta_{\det}^j$, the restoring operator $J^j$ contributes the sign $\eta_{\det}(\widehat A_p)^j$. The Galois quotient of $\Gamma_i(\widehat A_p)$ contributes the same sign, so the two cancel. The resulting field comparison keeps the determinant-root coordinate $C$ and the central return $-I$.

In the unitary case, let $E=\mathbb F_{Q^2}$ and write the natural coordinates as $(x,z=y^Q)$. Use the Hermitian form $xz'^Q+zx'^Q$. For $b^{Q+1}=-1$, put $A_b=\operatorname{diag}(b,b^{-Q})$ and let $K_Q$ act by the $Q$th power on both coordinates. The actual rotation and coordinate field satisfy
\refstepcounter{equation}\label{eq:D-Q-evenA-GU-natural}\(V^e=A_bK_Q,\; P^{fe}=K_Q=A_b^{-1}V^e.\)
On the full unitary group, its $Q$-field action is
\(g^Q=\det(g)^{-1}A_bgA_b^{-1}.\)
For the complete color of central character $\kappa$, the map $\zeta(g)=\det(g)^{-1}g$ transports its circle fiber by
\(R_\kappa(\zeta(g))=\kappa(\det g)^{-1}R_\kappa(g).\)
The map $\zeta$ inverts the central-circle fiber and is trivial on $\mathrm{SU}_2(Q)$. Its two successive determinant lines cancel. The derived self-twist $J$ is retained separately. The lifts in \eqref{eq:D-Q-evenA-GU-natural} use the original determinant/Pin parent. On the proper quartic corner, the circle character is $1$, and
\(\widehat A_b^2=z_0\,(b^2I,b^2),\;
 R_A(\widehat A_b)^2=-I.\)
The corresponding rotation retains its original square and raw-volume value. After identifying the full automorphisms, the coordinate $Q$-return and \eqref{eq:D-Q-evenA-GU-return} differ by a rational sign in this corner. Since $fe$ is odd, one common sign on the prime-field operator aligns their $fe$-returns. A remaining $e$th root is transported with the cyclic relative-label family, $e\mid\ell-1$ fixes that line. The whole matrix and Clifford family retains rotation, circle transport and $J$ as separate operators.
\end{proof}

\begin{lemma}\label{lem:D-Q-evenA-source-clifford}
In the setting of Lemmas~\ref{lem:D-Q-evenA-defect-and-colors} and~\ref{lem:D-Q-evenA-color-field-returns}, the normal color corner and relative Clifford system give the common source pair at $N_X(D)$, with the actual moving color inertia, mixed factors and ordinary coefficients retained.
\end{lemma}
\begin{proof}
Let $N\lhd M$ be the normal color subgroup, including the two specified defect-zero core blocks, and choose its block $\gamma$. Work first in its inertia group $M_\gamma$ and the original finite factor cover. In a splitting integral system, the color algebra is $\mathcal ONb_N\simeq\operatorname{Mat}_r(\mathcal O)$. For the section intertwiner $U_x$, put $c_x=U_x^{-1}x$, integral matrix units give the graded relative factor without division by $r$. The quartic color uses $U_a^A=U_a^DJ^{j_a}$ and the full section formula \eqref{eq:D-U-proper-color-factor}. The same section on both ends retains the new factor set, mixed function, circle and coordinate returns.

The relative inertia has its cyclic rotations and Young permutations of identical complete colors. For $\zeta\in\operatorname{Irr}(B)$ and relative coefficient $\eta$, its Clifford character and height are
\(\psi=\operatorname{Ind}_{I}^{M_\gamma}
              ((\gamma\zeta)^{\wedge}\otimes\eta),
 \;
 \operatorname{ht}(\psi)=v_\ell\bigl(\lvert W_\gamma\rvert/\lvert (W_\gamma)_\zeta\rvert\bigr)
                         +v_\ell\eta(1).\)
For height zero, choose a representative adapted to the same $D$, with its permutation $\ell$-Sylow in $(W_\gamma)_\zeta$. The full colors and their actual moving inertia remain separately marked.

In the normal ambient $ND\,N_A(D)$, the graded Dade--Glauberman--Nagao magic map compresses the same global operators. It retains the factors, mixed functions, central scalars and ordinary coefficients. On an odd repetition, the transported color is $\theta_D^{\sigma_L}\Gamma_i^{\sigma_L}$ with its actual restoring $J$. Integral matrix-entry extraction on the normal color class fibers is followed by the relative monomial block identity. The Dade-exterior fibers vanish on both sides. The central two/four-projectors and the same matrix coefficient then descend through the actual norm kernel.

Induce from the actual Fong inertia to $M$ using the paired defect-adapted transporters. The same color orbits, relative labels and coset operators are used globally and locally. By \eqref{eq:D-Q-evenA-base-endpoint}, the resulting source endpoint is the full $N_X(D)$. The common graded magic matrices give the mixed comparison, and the relative-block construction gives the ordinary relation for every coefficient on this same source pair. The global arrow is constructed below.
\end{proof}

\begin{lemma}\label{lem:D-Q-evenA-global-matrices}
In the setting of Lemma~\ref{lem:D-Q-evenA-source-clifford}, the actual Pin Lang transport, plane/domino models and marked core comparison give the same global and source factors and mixed functions on the indicated primitive central corners, retaining the full boundary returns and matrix coefficients.
\end{lemma}
\begin{proof}
The global source uses the Pin parents and their associated multiplicity-space models from \cite[Lemma 6.38 and Proposition 6.39]{GMdraft}. Choose form lifts $w,v$ of the same grade, and retain their prime-field central errors, namely
\(F_p(w)=z_0^{\epsilon_w}w,\;
 F_p(v)=z_0^{\epsilon_v}v.\)
Let the even Lang transporter $x$ satisfy $F_q(x)=w^{-1}xv$, and put $c_x=xF_p(x)^{-1}$. For $F_w=\operatorname{Int}(w)F_q$ and $\varphi=\operatorname{Int}(x)$, substitution gives
\(a(c_x)=0,\;
 F_w(c_x)=z_0^{\epsilon_w+\epsilon_v}c_x,\;
 \varphi F_p\varphi^{-1}=\operatorname{Int}(c_x)F_p.\)
Thus $c_x$ lies in the finite Pin parent. Its boundary need not be trivial. On the field covers, $b_v\mapsto c_xb_w$ preserves the full $4f$-return. For $\Delta_v=b_v^fv$ and $\Delta_w=b_w^fw$, the same transport gives
\refstepcounter{equation}\label{eq:D-Q-evenA-Lang-return}\(\Delta_v\longmapsto
       z_0^{f(\epsilon_v+\epsilon_w)}\Delta_w.\)
The field--boundary commutator is transported by the same word. The sign in \eqref{eq:D-Q-evenA-Lang-return} can flip the prescribed rational boundary label. Before applying the matched Lang transport, use defect conjugacy and the characteristic property of $B$ to restore its marked class. The normalizer statement for $c_x$ uses this marked choice.

For the ordinary plane/domino comparison, let $Q=q^e$ with $e$ odd and choose an $\mathbb F_q$-basis $b_1,\ldots,b_e$ of $\mathbb F_Q$. Put $A_{ji}=b_i^{q^j}$ and $\Delta=\det A$. The $q$th power cyclically permutes the rows, so $\Delta^q=(-1)^{e-1}\Delta=\Delta$. The trace Gram matrix is $A^TA$, with determinant $\Delta^2$ in $\mathbb F_q$. For compatible additive characters $\psi_Q=\psi_q\circ\operatorname{Tr}_{Q/q}$, diagonalizing the trace quadratic form gives $g_Q(\psi_Q)=g_q(\psi_q)^e$.

The Schr\"odinger model uses functions on $\mathbb F_Q$ and the symplectic pairing obtained from $\operatorname{Tr}_{Q/q}$. Its unipotent phases use $\psi_Q$, while its diagonal factors use $\eta_q(N_{Q/q}a)=\eta_Q(a)$. The Fourier normalization uses the preceding Gauss identity. Thus the complete Weil building blocks have the same scalar comparison under restriction of scalars. Their prime-field operator remains $f(x)\overset{P_p}{\mapsto} f(x^{p^{-1}})$, with the actual trace-basis correction and its norm. The ordinary constituent is then taken using the prescribed Hom model.

Transport the quartic root circle by its odd norm, retaining a possible $i\mapsto i^{-1}$ through the same $J$ and section. For a unitary Lang mark $a_q^{-1}F_q(a_q)=w^{-1}$, choose $r\in\{1,-1\}$ with $er\equiv1\pmod4$ and put $a_Q=a_q^r$. Its prime-field correction $b_Q=b_q^r$ has exact $fe$-norm $w^{-1}$. If $r=-1$, the intermediate mark differs by the original central $-I$, which remains in the return. The ordinary plane has a quadratic torus character, while the domino cocharacter on the quartic half has trivial ratio character. These are the two proper-circle marks of the source colors. The prescribed multiplicity-one or permutation Hom extraction carries the Weil comparison on both sides.

Write $a=a_0+ew_D$ and $c=c_0+2ew_A$. A $2e$-hook preserves the partition's ordinary $2$-core, while the orthogonal hook preserves symbol defect. Choose the same oriented core normalization on both ends. The plane/domino exponent satisfies $E_G-E_R\equiv e(w_D+w_A)\pmod2$. Both primitive colors have field function $\epsilon_\sigma$, giving $\epsilon_\sigma^{w_D+w_A}=\epsilon_\sigma^{e(w_D+w_A)}$. The full finite corrections in \eqref{eq:D-Q-evenA-correct-field}--\eqref{eq:D-Q-evenA-Lang-return} are retained in the parent-return comparison. The active rank $2e(w_D+w_A)$ has even form grade, so the preceding volume shear contributes its rational normalized-volume sign. Raw volume and the color self-twist $J$ remain distinct.

Since $c\equiv c_0\pmod2$, the component relation $g^2=k^{c\bmod2}$ has the same type on both sides. In the matched parent, take the common joint $S,U$ corners or the same matrix coefficient. Retain the whole $K,T$ actor matrices and their product cochain, including \eqref{eq:D-U-proper-color-factor} on the quartic part. The source comparison uses these same words for the factor set, mixed function and centralizer scalars. Its composition with the whole-source arrow identifies one intermediate representation, so the adjacent cochains cancel. Since the intermediate representation and both product cochains are the same, their cancellation gives the composite pair at the actual endpoint $N_X(D)$.
\end{proof}

\begin{lemma}\label{lem:D-Q-evenA-proper-layer-origin}
In the setting of Lemma~\ref{lem:D-Q-evenA-global-matrices}, the marked Jordan block and odd-field star define the stated common ordinary origin. The complete proper linear layer admits the indicated mixed-fixed diagonal correction while retaining the preferred positive field operator.
\end{lemma}
\begin{proof}
Locate the $e$-hook/$2e$-core Jordan block and canonical Brauer pair in the connected-center regular parent. Its spin covered-block orbit retains the quadratic and trivial proper marks, rational bit, component, full center and matrix multiplicity. For the odd ordinary star, use duality followed by graph to total power $c$ and the same proper restorer. The actual word restores the class and primitive component. The odd extension and cover torsors have unique star-fixed origins. The signed rotation's odd period divides $e$, and the primitive Dade field axis is prime to $e$. Its prescribed return root is therefore unique. The Lang errors are rational signs, the determinant twist is quartic, and the odd trace comparison adds no odd difference line in the prescribed model.

First correct the complete proper linear ordinary layer. On a primitive $C_4$ center, its diagonal line is combined-fixed by $r_au_\sigma=1$. The other diagonal lines have values $\pm1$. Extend the line to the full center-stable image with value $1$ on the standard field complement, then restrict to the actual effective subgroup. This choice retains the odd origin and prescribed positive field operator.
\end{proof}

\begin{proposition}
For exchanged $Q$ with type-$A$ period $2e$, $e$ odd, the multiplicity-two source, quartic norm and actual Pin parent give the common global and local mixed matrices. The proper-linear ordinary layer is corrected on the same primitive central and source corner, retaining the prescribed odd origin and field operator.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-Q-evenA-defect-and-colors} gives the actual defect base and marked primitive colors. Lemmas~\ref{lem:D-Q-evenA-color-field-returns} and~\ref{lem:D-Q-evenA-source-clifford} give their field returns and source relation. Lemmas~\ref{lem:D-Q-evenA-global-matrices} and~\ref{lem:D-Q-evenA-proper-layer-origin} give the global mixed matrices and the ordinary proper-layer origin and correction.
\end{proof}

\begin{lemma}\label{lem:D-Q-evenA-positive-field}
For the exchanged $Q$ type-$A$ period $2e$ source with $e$ odd, the directly fixed ranges and the remaining positive field layer have the indicated actual spin-rotation and Pin returns. In the latter range the positive actor $a^+$ fixes the full primary base $B$ pointwise, including the stated $e=1$ and twisted-boundary cases.
\end{lemma}
\begin{proof}
For $q\equiv3\pmod4$ and $d=2e$, the integer $f$ is odd and the remaining field two-exponent is at most $2$. The primitive diagonal $C_4$ uses the combined inversion above. For $q\equiv1\pmod4$ and $d=e$, write $s=v_2(f)$ and $t=v_2(\ell-1)$. The remaining roots are directly fixed when $s\leq t$ in the split frame or $s+1\leq t$ in the twisted frame. With the odd anchor, these ranges use the pure-two correction of \cite[Theorem 2.1]{TangFurtherAM}.

In the remaining range, write $f=2^sf_0$ with $f_0$ odd, and put $q_+=p^{f_02^t}$ and $m=2^{s-t}$. The order formula and lifting the exponent give $\operatorname{ord}_{\ell^{A_\ell}}(q_+)=e$. Choose $u$ with $mu\equiv1\pmod e$, so $q_+\equiv q^u\pmod{\ell^{A_\ell}}$. Let $r$ be the ordered product of the unique odd-order spin lifts of the positive $q$-rotations. Then $a^+=r^{-u}\Psi_+$ fixes the entire $B$ pointwise and has $(a^+)^m=r^{-1}\Psi_+^m$. At the twisted boundary $m=1$, retain the graph kernel. In every case the power carries the actual core, graph and Pin word $s_0$. For $e=1$, the rotation group is trivial.

The positive exponent $d_+=f_02^t$ is even, giving $p^{d_+}\equiv1\pmod8$. On this power the quartic color is fixed, and its trace-coordinate norm satisfies
\(\Gamma_i(N_{d_+}(\widehat A_p))
       =\chi_i(\nu^{(p^{d_+}-1)/2})=1,\)
The same even power removes the prime-field central error and the $J^k$ difference in \eqref{eq:D-Q-evenA-correct-field}. Its positive operator commutes with $J$, giving $s_+=1$ in the quartic-twist comparison. Thus the positive direction adds no $s_+^{j_\sigma}$ term. The original prime-field word still retains its quarter-circle transport.
\end{proof}

\begin{lemma}\label{lem:D-Q-evenA-positive-base-blocks}
In the setting of Lemma~\ref{lem:D-Q-evenA-positive-field}, let $M_0$ be the actual positive Levi of \eqref{eq:D-Q-evenA-positive-Levi}. With the prescribed common operator and marked source, the coefficient \eqref{eq:D-Q-evenA-positive-nonzero} is nonzero. The stated canonical concentration hypotheses identify the normal-layer block relation and its fixed quotient correction.
\end{lemma}
\begin{proof}
To fix the prescribed ordinary extension, select one half of each positive orbit and use the field-stable ordinary Levi
\begin{equation}\label{eq:D-Q-evenA-positive-Levi}
 M_0\sim\mathrm{GL}_{2e(w_D+w_A)}(q)
                      \times\text{residual orthogonal group},
 \; L=C_X(B)\leq M_0,
\end{equation}
The Levi $M_0$ retains its determinant/norm kernel. Its active general-linear centralizer has the distinct quadratic factors $\mathrm{GL}_{ew_D}(q^2)$ and $\mathrm{GL}_{ew_A}(q^2)$. Each uses the complete type-$A$ canonical field family and its ordinary $\mathrm{GL}_e(q^2)^w$ source. Their regular scalar orbit and common quotient line are transported together. The preceding positive-power calculation provides the prescribed comparison on both colors.

The inner extended induction uses these preferred type-$A$ extensions with the same actual return. The outer Harish--Chandra operator of \cite[Proposition 4.9]{Feitdraft} uses the oriented cuspidal/core field matrix of the GM flag model. Degenerate cases retain the proper incidence and matrix coefficient.
For each of the two quadratic colors, use the corresponding
canonical type-$A$ summand. Both occur inside the same ordinary
cuspidal induced-function module of the positive Levi. The
operator $(Af)(g)=A_*(f(a^{-1}g))$ fixes the relative Hecke
operators, exactly as in the exchanged-$I$ comparison. Selecting
the inner type-$A$ summands and then the outer ordinary summand
therefore preserves $A$ and its original return. The common
primitive component corner commutes with this selection. It
retains its matrix coefficient in the degenerate case. Hence the
prescribed extensions agree on the two paths, and extended
transitivity gives
\refstepcounter{equation}\label{eq:D-Q-evenA-positive-nonzero}\(R_{\widehat L}^{\widehat X}(\widehat\lambda)
    =\sum_\chi n_\chi\widehat\chi_{\rm raw},\;
 n_\chi=\langle\chi,R_L^X(\lambda)\rangle\ne0\)
for the constituent under consideration. Equation \eqref{eq:D-Q-evenA-positive-nonzero} is the required comparison on the positive cover, including its field operator. The common core and $s_0$ factors are retained until they cancel inside the Hom-space.

The canonical central-defect concentration proved in Section~\ref{sec:D-exchanged-I} applies to the pointwise-$B$ positive and linear covers, and to the corresponding Dade intersections. The source corner is again a central-defect group algebra
tensored with the two color/core matrix factors. Its coherent
slice contains only $\widehat\lambda$, since any other central
line has nontrivial $\ell$-primary parameter. The pointwise-$B$
positive layer has the same cyclic-product realization and
fixed-coordinate decomposition formula used for exchanged $I$.
The restored positive actor preserves the ordinary Levi and its
parabolic, and the actual final-coordinate return acts on both
paths. Thus the centralizer-rank argument applies to
\eqref{eq:D-Q-evenA-positive-nonzero} and places the raw extension
in the cover specified by $\widehat\lambda$, whose source kills $B$. The positive cover, matched odd origin and complete linear layer use one normal $J$, retaining the action centralizer and graph kernel. Their common return and Dade primary decomposition also include slanted subgroups. Outside the Dade part, the integral class fibers vanish simultaneously. The nonzero canonical-source coefficient therefore identifies the prescribed cover on $J$. The simultaneous vanishing outside its Dade part gives the ordinary relation on the whole normal layer.

The effective quotient $Y/J$ is abelian of exponent dividing $2^t$. Once the ordinary relation is available on $J$, apply \cite[Corollary 2.2]{TangFurtherAM} with its full difference character trivial on $J$. This character is fixed by $\mathcal H_\ell$ and the remaining field action. It therefore preserves the prescribed extensions, mixed function and centralizer scalars. The integral class-fiber argument carries the intermediate groups and inverse-factor coefficients. Restore the normal $\ell$-field quotient last, with its complete Clifford fibers.
\end{proof}

\begin{lemma}\label{lem:D-Q-evenA-primary-factors}
In the setting of Lemma~\ref{lem:D-Q-evenA-positive-field}, let $u$ be a commuting $\ell$-element and $K_u=C_X(u)$. The actual primary factors are given by \eqref{eq:D-Q-evenA-primary}, with their distinct quadratic colors, norm fibers and residual ranks. The marked height-zero Euler model retains the primary line $\tau_u$, odd-field origin and actual field return.
\end{lemma}
\begin{proof}
For a commuting $\ell$-element $u$, put $t_\Omega=e\ell^{b_\Omega}$ for each nonzero primary parameter. If $\iota=1$, the ordinary $q$-primary space is a reciprocal pair of length $t_\Omega$. If $\iota=-1$, it is self-reciprocal of length $2t_\Omega$. The exchanged orthogonal sector has paired multiplicity $m_D$, and the quartic sector has paired multiplicity $m_A$. Their single ambient factor is
\refstepcounter{equation}\label{eq:D-Q-evenA-primary}\(H_\Omega=\mathrm{GL}^{\iota}_{2(m_D+m_A)}(Q_\Omega),
 \; Q_\Omega=q^{t_\Omega}.\)
Choose the original regular scalar $\beta$ with $\beta^{Q_\Omega}=-\beta$ for $\iota=1$, or $\beta^{-Q_\Omega}=-\beta$ for $\iota=-1$. The two quadratic colors are $\{\beta,-\beta\}$ and $\{\beta i,-\beta i\}$, with multiplicities $m_D,m_A$. Their connected centralizer has factors
\(\mathrm{GL}_{m_D}(Q_\Omega^2)\times
 \mathrm{GL}_{m_A}(Q_\Omega^2).\)
The factors retain their distinct colors, proper circles, determinant twist and norm orbit. The full factor in \eqref{eq:D-Q-evenA-primary} uses the general semisimple constructions of Sections~\ref{sec:linear} and~\ref{sec:unitary} inside the actual spin fibre.

The residual ranks satisfy
\(a-a_1=\sum t_\Omega m_D,\;
 c-c_1=\sum2t_\Omega m_A.\)
Every removed packet has plus orthogonal type. For $\iota=1$ it is hyperbolic, and for $\iota=-1$ its even multiplicity gives plus type. Thus $c_1\equiv c\pmod2$ and the rational bit is unchanged. Use the respective $t=1$ systems for the residual $Q,I$ and even-rank $U$ factors, the connected coupled-graph construction for the odd quartic factor, and the identity for the zero endpoint. Each nonzero residual factor has smaller fixed-space rank. If $c$ is odd, the residual quartic rank $c_1$ is positive and odd. If the fixed space is empty, $c$ is even and the ambient form is split.

In a height-zero series, retain the marked $D$-adapted coordinates, characteristic $B$, canonical $L$ and Brauer pair. The full centralizer of $su$ lies in connected $K_u=C_X(u)$. The unique $\ell$-primary inertia extension of $\tau_u$ is trivial on the central two-kernel and retains its norm return. Choose the active cocharacter generically and as $0$ on $V^u$. An improper kernel, when present, is realized on that nonempty fixed space. When $V^u=0$, the total graph return is proper. The Steinberg root and $m$-fold product retain $a^m=s_0$. With the prescribed Euler/Hom identification, the induction $\chi=\pm R_{K_u}^X(\tau_u\xi_u)$ has signed virtual multiplicity $1$ and transports the same colors and relative coefficients. The component retains the total-$c$ word.

The ordinary odd origin uses partial duality fixing $u$, followed by graph to power $c$ and the proper restorer. The regular multiplier $-\beta^2$ exchanges the orthogonal quadratic pair and restores the quartic pair. For odd $c$, the graph is realized on the nonempty residual space. For even $c$, that graph power is trivial. The odd Dade root and prescribed Euler/Hom naturality transport the raw extensions to their matching covers. The direct-fixed and linear-layer arguments then use the restricted inertia.
\end{proof}

\begin{lemma}\label{lem:D-Q-evenA-primary-positive-anchor}
In the setting of Lemmas~\ref{lem:D-Q-evenA-positive-base-blocks} and~\ref{lem:D-Q-evenA-primary-factors}, retain the prescribed positive extensions and the stated Euler/Hom identification. The paths \eqref{eq:D-Q-evenA-u-positive-paths} give the nonzero canonical-source coefficient and matching positive cover. The ordinary normal-layer correction retains all indicated coefficients and the actual defect endpoint.
\end{lemma}
\begin{proof}
In the remaining large two-field range, retain the original $D,B,L$ and $M_0$ of \eqref{eq:D-Q-evenA-positive-Levi} throughout the block. Put $M_u=M_0\cap K_u$ and retain the prescribed positive extensions of $\lambda_u=\tau_u\lambda$. The nested-variety comparison is
\refstepcounter{equation}\label{eq:D-Q-evenA-u-positive-paths}\(R_{\widehat K_u}^{\widehat X}
      (\widehat\tau_u R_{\widehat L}^{\widehat K_u}
                                       (\widehat\lambda))
 =R_{\widehat L}^{\widehat X}(\widehat\lambda_u)
 =R_{\widehat M_0}^{\widehat X}
      (R_{\widehat L}^{\widehat M_0}(\widehat\lambda_u)).\)
The active general-linear induction on the right uses every semisimple color in its canonical family. The outer arrow uses the same ordinary Harish--Chandra coset operator. The left side retains the actual $m$-fold return $s_0$. The stated Euler composition and Hom-space identification must give the same raw positive extension on both paths. The quartic norm calculation applies to the even positive power.

Since $\widehat\tau_u$ is $\ell$-primary, $\ell$-regular reduction gives $d_1(\widehat\lambda_u)=d_1(\widehat\lambda)$. The complete marked-source coefficient has valuation $v_\ell\bigl(\lvert W\rvert/\lvert W_u\rvert\bigr)+v_\ell\eta(1)=0$. The source's canonical-column comparison uses one Deligne--Lusztig sign on this marked series. Primitive central two/four-projectors have $\ell$-adic unit denominators and retain the coefficient. Together with the prescribed-path identity \eqref{eq:D-Q-evenA-u-positive-paths}, the canonical-source coefficient of the selected extension is nonzero and survives the same central corner.

The fixed-coordinate centralizer argument just given applies to the nonzero canonical column for every $u$, because $d_1(\widehat\tau_u)=1$ and the same height-zero coefficient is an $\ell$-adic unit. Hence the raw global extension and source use the cover specified by the same $\widehat\lambda$. The individual-$u$ projector is used in characteristic zero, while the Brauer construction remains on the full integral series block. Combine the positive, linear and odd origins in the same normal $J$, retaining its slanted subgroups and Dade intersections. Once this prescribed normal-layer relation is available, the fixed difference character trivial on $J$ transports the ordinary intermediate blocks and inverse-factor coefficients. The whole-color Fong induction and exact central quotient retain the endpoint $N_X(D)$.
\end{proof}

\begin{proposition}
For the preceding $2e$ source, the positive field construction and canonical nonzero source column give the remaining ordinary block anchor for all marked cores, weights and primary colours. The resulting mixed relation retains the actual defect normalizer and all coefficient spaces, including the case $e=1$.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-Q-evenA-positive-field} gives the actual positive field layer, and Lemma~\ref{lem:D-Q-evenA-positive-base-blocks} gives its marked base-block anchor. Lemmas~\ref{lem:D-Q-evenA-primary-factors} and~\ref{lem:D-Q-evenA-primary-positive-anchor} give the primary factors, prescribed path comparison and nonzero canonical column.

This proves the even $A$-period construction for $2e$ with $e$ odd, including $e=1$, and for all marked cores, weights and height-zero $u$-series. The same path identity identifies the prescribed extension, and the nonzero canonical column verifies the concentration argument for that extension. The separately rational $Q$ frame is treated next.
\end{proof}

\section{The rational $Q$-block case}\label{sec:D-rational-Q}

\begin{lemma}\label{lem:D-Q-rational-norm-frame}
In the separately rational $Q$ frame, the sign-space types and component returns are those in \eqref{eq:D-Q-yzero-types}, with the separate orthogonal and quartic core data below. The actual source groups are the determinant--spinor norm kernel and its spin preimage in \eqref{eq:D-Q-yzero-norm-Levi}. Their factorwise action cover has the displayed centralizer equality.
\end{lemma}
\begin{proof}
In the separately rational frame $y=0$, write $F=k^xd^{\delta}F_0$ with $x,\delta\in\{0,1\}$. The two sign spaces are individually rational, with types
\refstepcounter{equation}\label{eq:D-Q-yzero-types}\(\eta_+=(-1)^{x+\delta},\; \eta_-=(-1)^x,
 \;\eta_V=(-1)^\delta\eta_q(-1)^c.\)
The central-character formula of \cite[Section 7, equation (7.24)]{Feitdraft} gives trivial $z_0$-action in this frame. The quartic factor has sign $\tau_A=\eta_q(-1)$. It is $\mathrm{GL}_c(q)$ for $q\equiv1\pmod4$ and $\mathrm{GU}_c(q)$ for $q\equiv3\pmod4$. Retain the component words
\(k^2=1,\; kg=gk,\; g^2=k^{c\bmod2},
 \; F(k)=k,\; F(g)=k^\delta g.\)
Thus the whole component is rational for $\delta=0$, while its rational subgroup is $\langle k\rangle$ for $\delta=1$. Its actual square and central scalar remain in the section.

Put $d=\operatorname{ord}_\ell(q)$ and $h=d/\gcd(d,2)$. Let $\varepsilon_\ell=1$ for odd $d$ and $\varepsilon_\ell=-1$ for even $d$, so $\ell\mid q^h-\varepsilon_\ell$. The orthogonal blocks have separately marked $h$-hook or cohook cores $\kappa_+,\kappa_-$ and weights $w_+,w_-$. The quartic partition has its own $E$-core $\rho$, where $E=\operatorname{ord}_\ell(\tau_Aq)$. Their rank relations are
\(a-a_{0,+}=hw_+,\; a-a_{0,-}=hw_-,\;
 c-c_0=Ew_A.\)
The core ranks $a_{0,+},a_{0,-}$ can differ. For odd $d$, one has $E=h$ when $q\equiv1\pmod4$ and $E=2h$ when $q\equiv3\pmod4$. For $d\equiv2\pmod4$, these two values are reversed. If $4\mid d$, then $E=2h$ in either rational form. Each signed torus removal retains its orthogonal rational sign. The partition's ordinary $2$-core remains a separate staircase datum.

For the source norm kernel, write $V=V_0\perp(W\oplus W^\vee)$ with $\dim V_0=2r$ and $\dim W=c$. Let $A=\mathrm{GL}_c(q)$ or $\mathrm{GU}_c(q)$ according to the quartic form, and let $R=\mathrm{SO}(V_0)(q)$. The orthogonal embedding gives the quadratic determinant character $\alpha$ of $A$ and the spinor character $\nu_R$ of $R$. The determinant-root equation gives $\alpha=\eta_q\circ\det$ in the linear form and $\alpha=\eta_{q+1}\circ\det$ in the unitary form. The finite groups are
\begin{equation}\label{eq:D-Q-yzero-norm-Levi}
 H=A\times R,\;\theta=\alpha\otimes\nu_R,
 \; K=\ker\theta,\; J=\pi^{-1}(K)\leq\operatorname{Spin}(V)^F.
\end{equation}
For $r\geq1$, the spinor character $\nu_R$ is onto. The character $\alpha$ is also onto, so both projections $K\to A,R$ are surjective. In the factorwise natural action cover this gives
\(C_{\mathcal A}(K)=C_{\mathcal A}(H).\)
Indeed, an actor fixing $K$ pointwise fixes each factor through its surjective projection. This equality supplies the centralizer condition for the descent below. The actual group $J$ remains the inverse image in \eqref{eq:D-Q-yzero-norm-Levi}, with its norm kernel.
\end{proof}

\begin{lemma}\label{lem:D-Q-free-norm-descent}
Let $H/K$ have order $2$, let $\theta$ be its nontrivial linear character, let $\ell$ be odd and let an $H$-block $e$ satisfy $\theta(e)\ne e$. Then the free orbit gives the integral algebra isomorphism \eqref{eq:D-Q-free-norm-Fourier}, preserving the actual Brauer pair and heights. For an ordinary inertia fixing $e$, the upper isomorphism \eqref{eq:D-Q-free-norm-upper} gives the stated intermediate-block and coefficient transport.
\end{lemma}
\begin{proof}
For the integral descent, let $e$ be an $H$-block idempotent with $\theta(e)\ne e$. Write $\theta$ also for the algebra automorphism multiplying each group element by its character value. The idempotents $e,\theta(e)$ are orthogonal, and $E=e+\theta(e)$ lies in the fixed algebra $\mathcal OK$. There are mutually inverse unital algebra maps
\refstepcounter{equation}\label{eq:D-Q-free-norm-Fourier}\(\mathcal O K E\longrightarrow\mathcal O H e,
       \; a\longmapsto ae,
 \; x\longmapsto x+\theta(x).\)
For $x\in\mathcal OHe$, orthogonality gives $x\theta(e)=\theta(x)e=0$, so the composite sends $x$ to itself. For $a\in\mathcal OKE$, it gives $ae+\theta(ae)=aE=a$. The cross terms in multiplication also vanish. Since $e$ is primitive central, the algebra isomorphism makes $E$ a primitive block idempotent of $\mathcal OK$. In characteristic zero the maps preserve the $K$-action, giving an irreducible restriction bijection and a unique extension in the specified parent block. This is the free-orbit case of the quadratic-kernel argument in \cite[Lemma 6.4]{TangFurtherAM}.

Choose an actual defect group $D$ of $e$. Since $H/K$ is an $\ell'$-group, the same $D\leq K$ is a defect group below. Twisting and Brauer's first main theorem give distinct normalizer blocks $e_D,\theta(e_D)$. Hence $H=KN_H(D)$ and $N_K(D)=K\cap N_H(D)$. The two maps in \eqref{eq:D-Q-free-norm-Fourier} commute with the grading projection and the same Brauer corner. They descend the prescribed maximal pair and normalizer block. The index $\bigl(\lvert H\rvert/\lvert K\rvert\bigr)=2$ is prime to $\ell$, while the degrees and $D$ are unchanged, so heights are retained.

Suppose that the current ordinary inertia $\mathcal A$ fixes $e$, and let $K\leq V\leq\mathcal A$. If $H\nleq V$, then $V\cap H=K$, so $V\lhd VH$ and $VH/V\simeq C_2$. The character $\theta$ extends to $VH$ by taking it to be trivial on $V$. Since $e$ is central in $\mathcal O(VH)$, the two maps used above give
\refstepcounter{equation}\label{eq:D-Q-free-norm-upper}\(\mathcal O V E\simeq\mathcal O(VH)e.\)
Moreover, $V/K\simeq VH/H$, so the inverse-factor coefficient is the same representation on the two sides. At the source, the corresponding quotient and the two maps are likewise unchanged. Thus the covering blocks and ordinary coefficients of every degree are transported without division by the degree. If $H\leq V$, the parent ordinary block system applies directly. The same coefficient representation occurs in \eqref{eq:D-Q-free-norm-upper} on both sides. Together with the centralizer equality and irreducible restrictions above, this retains the original factor set, mixed function and complete central scalars.
\end{proof}

\begin{lemma}\label{lem:D-Q-rational-free-parent-orbit}
In the norm frame of Lemma~\ref{lem:D-Q-rational-norm-frame}, the indicated product block has a free $\theta$-orbit for unequal sign dimensions, opposite Witt types, and the equal-dimension same-Witt case. In the first two cases the ordered parent is retained by the stated mixed actors. In the same-Witt case parent blocks may be exchanged and upper descent is restricted to their stabilizer.
\end{lemma}
\begin{proof}
To establish the free orbit in the present $Q$-case, first suppose that the residual sign spaces have unequal dimensions. Write
\(t_R=\operatorname{diag}(I_{2a_1},-I_{2b_1}),
 \; r=a_1+b_1,\; a_1\ne b_1.\)
On the dual side, multiplication by the central element $-I$ corresponds to the spinor twist $\nu_R$. The positive eigenspaces of $t_R$ and $-t_R$ have dimensions $2a_1$ and $2b_1$, respectively, so these parameters are not rationally conjugate. Their $\ell$-series are also disjoint. A conjugacy between $t_Ru$ and $-t_Rv$ would, on taking the unique $\ell'$-parts, conjugate $t_R$ to $-t_R$. Hence $b_R\nu_R\ne b_R$, including the one-sign and unipotent boundary cases. For every $b_A$, the product block $e=b_A\otimes b_R$ consequently has a free $\theta$-orbit.

The same conclusion holds when the two sign spaces have equal dimension and opposite rational Witt types. Indeed, a conjugacy from $t_R$ to $-t_R$ in the full rational orthogonal group would induce an isometry between those spaces, contrary to their types. This rational distinction is the one used at $\delta=1$ in \eqref{eq:D-Q-yzero-types}, geometric conjugacy alone does not decide it. Natural field, graph and regular-diagonal transport preserve the rational types, while $\mathcal H_\ell$ fixes the two signs. Therefore, in either of the two cases, a current mixed actor stabilizing $E$ preserves the ordered parent block. A change of the quartic $i$-line is transported by the actual inverse-transpose and quotient line and does not by itself exchange the ordered $R$ parameter.

On $A$, use the full type-$A$ system of Sections~\ref{sec:linear} and~\ref{sec:unitary}. On the specified $\mathrm{SO}$ block, use the separately rational $I$ system of Section~\ref{sec:D-rational-I}. The latter passes from the trivial-$z_0$ spin system through $\Omega$ to the specified extension in the free spinor orbit. Both constructions retain every regular and inverse-factor coefficient fibre. Tensor the two systems and apply \eqref{eq:D-Q-free-norm-Fourier} and \eqref{eq:D-Q-free-norm-upper}. Then lift in the common trivial-$z_0$ corner of $J$. The inverse image of $D$ has a unique odd-order complement $\widehat D$, and
\(N_J(\widehat D)=\pi^{-1}(N_K(D)).\)
The other central characters and all norm scalars remain in the construction. Thus the tensor parent systems descend through the two Fourier maps and lift in the common central corner to the actual endpoint $N_J(\widehat D)$ for arbitrary weights and height-zero primary parameters.

When the sign spaces have equal dimension and the same Witt type, their rational types do not establish a free spinor orbit. Instead, the prime-to-$\ell$ scalar parameter of the quartic factor is $iI_c$, twisting by $\alpha$ sends it to $-iI_c$, in a different $A$-series. Consequently $e\ne\theta(e)$ even when $b_R$ is spinor-stable. The current actors can, however, exchange the two parent blocks. In that situation $e$ need not be central in the full upper group, so \eqref{eq:D-Q-free-norm-upper} is applied only on the subgroup that fixes $e$.
\end{proof}

\begin{lemma}\label{lem:D-Q-rational-balanced-fiber}
In the equal-dimension same-Witt case of Lemma~\ref{lem:D-Q-rational-free-parent-orbit}, the actual parent-block stabilizer and its at-most-two quotient give the whole-fiber mixed source relation through the norm kernel, retaining moving parent blocks, order-four returns and all ordinary coefficients.
\end{lemma}
\begin{proof}
For the full-fiber descent, let $\chi\in\Irr(E)$ and let $\beta\in\Irr(e)$ be its specified unique extension in the block $e$. Its other extension to $H$ is $\beta\theta$. In the current ordinary $\chi$-inertia $\mathcal A$, the permutations of these two extensions and their blocks agree. Put
\(\mathcal A_0=\operatorname{Stab}_{\mathcal A}(e)
             =\operatorname{Stab}_{\mathcal A}(\beta).\)
Then $H\leq\mathcal A_0\lhd\mathcal A$ and $|\mathcal A/\mathcal A_0|\leq2$. If $\mathcal A'$ is the actual normalizer witness, the preceding factorization gives $\mathcal A=K\mathcal A'$. Hence $\mathcal A'/(\mathcal A'\cap\mathcal A_0)\simeq\mathcal A/\mathcal A_0$. This quotient records the exchange of the parent blocks. In particular, every square in $\mathcal A$ and the common central kernel lie in $\mathcal A_0$, including the square of an order-four lift.

For $K\leq V\leq\mathcal A_0$ with $H\nleq V$, the idempotent $e$ is central in $\mathcal O(VH)$, so \eqref{eq:D-Q-free-norm-upper} applies to the actual subgroup $V$. If $H\leq V$, the ordinary characters above $\chi$ lie over either $\beta$ or $\beta\theta$. The parent systems cover both families. After identifying their common restriction to $K$, their associated matrices satisfy
\(P_{\beta\theta}(v)=c(v)P_\beta(v),\;
 c|_H=\theta,\;
 \alpha_{\beta\theta}=(\delta c)\alpha_\beta.\)
The coherent parent systems give the same cochain $c$ on the two ends. An inverse-factor coefficient with nontrivial $H/K$ scalar is multiplied by $c^{-1}$ to enter the $\beta\theta$ family. The trivial scalar gives the $\beta$ family. Thus coefficients of every degree are retained on the normal layer $\mathcal A_0$, including the nonnormal intermediate groups $V$. The value of $c$ on an order-four generator may be $\pm i$, and these values remain part of the common parent data.

An actor exchanging $\beta$ and $\beta\theta$ uses its original family intertwiner. Since $\theta|_K=1$, its restriction is an intertwiner for $\chi$. The products, section and mixed function come from the same coherent family on both ends. The combined stabilizer preserves $\mathcal A_0$, the kernel of its parent-block permutation. The Fourier isomorphism \eqref{eq:D-Q-free-norm-upper} and the two coherent parent families give the ordinary relation on $\mathcal A_0$. Hence the prescribed-normal-layer form of \cite[Corollary 2.2]{TangFurtherAM} supplies the remaining correction. Because $|\mathcal A/\mathcal A_0|\leq2$, this correction is a rational sign trivial on $\mathcal A_0$ and preserves the squares, field returns and order-four scalars. This proves the balanced same-Witt source relation for the actual $J$ in \eqref{eq:D-Q-yzero-norm-Levi}, retaining the moving parent blocks and upper coefficients. The global extension is constructed below in the prescribed cyclic-normalizer model.
\end{proof}

\begin{lemma}\label{lem:D-Q-rational-cyclic-normalizer}
For the balanced $\delta=0$ norm frame of Lemma~\ref{lem:D-Q-rational-balanced-fiber}, the actual Levi-block normalizer and its lift have the returns in \eqref{eq:D-Q-yzero-cyclic-source}. The prescribed Clifford ascent retains the exact inertia \eqref{eq:D-Q-yzero-exact-inertia}, Fong matrix sizes and ordinary coefficient fibers at the actual defect normalizers.
\end{lemma}
\begin{proof}
For the balanced $\delta=0$ frame, the dual rational component outside the oriented Levi determines the cyclic normalizer source
\refstepcounter{equation}\label{eq:D-Q-yzero-cyclic-source}\(N=N_X(L,e_s^J),\; J=L^F,\; N/J\simeq C_2.\)
Here $N$ is the normalizer of the indicated Levi block, while the defect normalizer is $N_X(D)$. A representative $n\in N\setminus J$ acts by inverse-transpose on the quartic factor and by the graph action on the orthogonal factor. In the original norm-one frame, the lift is
\(n=v_1\cdots v_c v_0^{c\bmod2},\;
 n^2=z_0^{\lceil c/2\rceil}.\)
For the split quartic halves, the vectors $v_j$ give rational hyperbolic reflections. For the unitary halves, take $F(e_j)=f_j$ and $v_j=(e_j-f_j)/i$, with a rational norm-one vector $v_0$ in the residual space. The square $n^2$ is retained in the actual Spin group. On the dual side, the normalizer construction instead uses $g^2=k^c$. The two relations are retained separately.

The ascent from $J$ uses the prescribed ordinary fibers, the actual $n$-action and the mixed intertwiners of the parent system. Let an $N$-block cover the $J$-block $c$, choose their common defect group $D$, and let $c_D$ be the correspondent in $J_D=N_J(D)$. If $I=I_N(c)$, then
\refstepcounter{equation}\label{eq:D-Q-yzero-exact-inertia}\(I=J N_I(D),\;
 I_{N_N(D)}(c_D)=N_I(D).\)
Indeed, every element of $I$ sends a maximal $c$-Brauer pair to a $J$-conjugate pair, giving the first equality. For the second, an element normalizing $D$ and fixing $c_D$ also fixes $c$ by block induction. The converse follows from the uniqueness in Brauer's first main theorem. Consequently $I/J\simeq N_I(D)/N_J(D)$. This factorization is made inside $I$. When $c$ moves, it does not assert that $N=J N_N(D)$.

For the two block orbits, use the actual Fong matrix units. The global and local corner algebras have respective sizes $\bigl(\lvert N\rvert/\lvert I\rvert\bigr)$ and $\bigl(\lvert N_N(D)\rvert/\lvert N_I(D)\rvert\bigr)$, which need not coincide. Their common maximal Brauer pair and the normalizer trace specify the corresponding blocks. The Brauer image of $c$ is not identified directly with $c_D$. A stable character uses its prescribed inertia extension followed by Clifford induction, whereas a moving block uses its orbit corner. Both sides retain the same inverse-factor coefficient and every coefficient degree.

For an $n$-stable character, the extension matrix is required to satisfy $B_n^2=P(n^2)$. The sign in $\Irr(N/J)$ is rational, but any fourth-root return already present remains in the common cover. Rational coset matrices transport the prescribed fibers and their ordinary coefficients, and the parent mixed intertwiners transport the corresponding comparisons. Apply this Clifford construction to the full $J$-system just proved, including both moving parent blocks. It gives the systems on $N$ and $N_N(D)$ with their common sign line $\varepsilon\in\Irr(N/J)$. The global $X$-to-$N$ extension is normalized below in the common fixed ring, so its prescribed ordinary action is retained.
\end{proof}

\begin{proposition}
In the separately rational $Q$ frame, the complete orthogonal and quartic labels descend through the actual norm kernel. The free block orbit and its Fong matrix units retain equal-rank cases, faithful central sectors and unequal global and local induction indices.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-Q-rational-norm-frame} gives the actual norm kernel and component data. Lemmas~\ref{lem:D-Q-free-norm-descent} and~\ref{lem:D-Q-rational-free-parent-orbit} give the free-orbit descent, while Lemmas~\ref{lem:D-Q-rational-balanced-fiber} and~\ref{lem:D-Q-rational-cyclic-normalizer} retain the balanced moving fibers and cyclic normalizer ascent.

Consider next the spectrum $1^{2a},(-1)^{2b},i^c,(-i)^c$ with $a\ne b$. Multiplication by $-1$ exchanges the unequal sign multiplicities, and multiplication by $\pm i$ cannot preserve the whole spectrum with these multiplicities. Thus no nontrivial projective scalar preserves the parameter, and its full centralizer lies in the proper dual Levi $L^*$ preserving the oriented quartic half. For an $\ell$-element $u$ commuting with this parameter $s$, the unique $\ell'$-part of $su$ is $s$. Hence $C(su)\leq C(s)\leq L^*$. Apply \cite{RuhstorferJordan} to the full $J$-system just constructed. It gives the ordinary global and actual-normalizer Morita arrows using the same defect group $D$.
\end{proof}

\begin{lemma}\label{lem:D-Q-rational-split-opposite-flags}
For the rational quartic source with $q\equiv1\pmod4$, the actual opposite-parabolic radicals have dimensions \eqref{eq:D-Q-yzero-root-dimensions}. Their normalized global and Brauer-local sums have the same mixed exchange factor and retain the actual moving source-block orbit, normalizer squares and coefficient fibers.
\end{lemma}
\begin{proof}
Suppose that $q\equiv1\pmod4$, so that the quartic halves and their opposite parabolics are rational. Write $V=W\oplus V_0\oplus W^\vee$, with $\dim W=c$ and $\dim V_0=2r$ for $r=a+b$. Choose a symmetric Gram matrix $B_0$ on $V_0$. The unipotent radical is parametrized by the $c\times2r$ matrices $X$ and the skew matrices $Z$ as follows, namely
\(u(X,Z)=
 \begin{pmatrix}
 I&X&Z-\tfrac12XB_0^{-1}X^T\\
 0&I&-B_0^{-1}X^T\\
 0&0&I
 \end{pmatrix},\; Z^T=-Z.\)
Direct multiplication gives
\[
 (X,Z)(Y,T)=
 \left(X+Y,Z+T+\tfrac12(YB_0^{-1}X^T-XB_0^{-1}Y^T)\right).
\]
Thus $U$ is generally noncommutative, although its coordinates form the Levi-equivariant vector space $\mathcal L=\Hom(V_0,W)\oplus\Lambda^2W$. For a Levi element $\operatorname{diag}(A,R,A^{-T})$, the action is $X\mapsto AXR^{-1}$ and $Z\mapsto AZA^T$. Consequently the dimensions of the full coordinate space and its $D$-fixed subspace are
\begin{equation}\label{eq:D-Q-yzero-root-dimensions}
 H=2rc+\binom c2,\;
 H_D=\dim\mathcal L^D
     =\dim\Hom_D(V_0,W)+\dim(\Lambda^2W)^D.
\end{equation}
The coordinate bijection gives $|U^F|=q^H$ and $|C_U(D)^F|=q^{H_D}$. It does not replace the multiplication in $C_U(D)$ by vector addition. The corresponding spin unipotent groups have the same coordinates. Since every nontrivial $D$-orbit on $U^F$ has size divisible by $\ell$, we have $q^H\equiv q^{H_D}\pmod\ell$. Therefore $d=\operatorname{ord}_\ell(q)$ divides $H-H_D$.

In the split case, the global Morita module for $J\to X$ has the Harish--Chandra coset model. Its ordinary image is irreducible, so the composite of the two opposite raw sums is scalar. Evaluating at $1$ a function supported on the positive parabolic gives the exact scalar $|U^F|=q^H$. For the actual normalizers $X_D=N_X(D)$ and $J_D=N_J(D)$, the fixed radicals are connected and their varieties have zero-dimensional coset models. The corresponding local Morita irreducibility gives the exact scalar $|C_U(D)^F|=q^{H_D}$ in characteristic zero.

Fix $s_q=\sqrt q$ and normalize those sums by $s_q^{-H}$ and $s_q^{-H_D}$. If an actor $y$ exchanges the parabolics with bit $\epsilon_y$, the finite-function computation gives
\refstepcounter{equation}\label{eq:D-Q-yzero-split-extra-factor}\(T_yT_z=b(y,z)r_y^{\epsilon_z}\pi(t(y,z))T_{yz},
 \; r_y=(\sigma_y(s_q)/s_q)^{-H}.\)
The local formula has the same source data $b,t$ and exponent $H_D$. If $d$ is even, then $d\mid H-H_D$ makes the difference of exponents even. If $d$ is odd, the quadratic Gauss-sum calculation for $q\equiv1\pmod4$ fixes $s_q$ under the relevant $\mathcal H_\ell$ action. Consequently $r_y=r_{D,y}$ throughout the moving mixed stabilizer. The Brauer residue $\overline{s_q^{-(H-H_D)}}\in\{\pm1\}$ remains as the common local orientation sign. For ordinary actors $r_y=1$, so the original ordinary return is retained.

The half-swap need not stabilize an individual source block $c$. Its two-block orbit under $J\langle n\rangle$ is retained through the actual $\operatorname{Mat}_2(\mathcal O Jc)$ corner and induction, with the square $n^2$ specified above. The local geometric arrow has endpoint $N_X(D)$, a defect-adapted word $ln$ has square $l n(l)n^2$. These section words appear both in \eqref{eq:D-Q-yzero-split-extra-factor} and in the Levi system. The extended Morita and regular Clifford interfaces of \cite{RuhstorferJordan} and \cite[Proposition 5.3]{TangFurtherAM} transport the ordinary block anchors. In these Morita and regular Clifford constructions, the same inverse-factor coefficient passes through restriction and induction, including the nonnormal intermediate groups. The source cochain and common geometric multiplier then cancel in the two-arrow Hom-space, giving the unequal-rank split correspondence.
\end{proof}

\begin{lemma}\label{lem:D-Q-rational-unitary-product-return}
For the rational quartic source with $q\equiv3\pmod4$, retain the actual norm Levi, full-centralizer containment and the odd cyclic field return. The product-variety Frobenius exchanges the two parabolics and gives the whole-block central return \eqref{eq:D-Q-yzero-unitary-central-return} on the original splendid complex, retaining its actual Tate and field data.
\end{lemma}
\begin{proof}
For $q\equiv3\pmod4$, the Frobenius $F$ exchanges the quartic halves. We retain the actual norm Levi and the full-centralizer containment, and use the corresponding two-variety complex. Writing $q=p^f$, we have $p\equiv3\pmod4$ and $f$ odd. In the corrected ordinary field frame of \cite[Sections 4.20 and 7.3]{Feitdraft}, let $m$ be the odd cyclic period, $a$ its generator and $s_0=a^m$ the actual return. The Steinberg root $\psi$ satisfies
\(\psi^m=K_{s_0}F,\;
 \psi K_b=K_{aba^{-1}}\psi.\)
The proper linear and regular-diagonal actors preserve the quartic cocharacter. Since $V_0$ is nonempty, the outer graph can be chosen on $V_0$ and preserves both parabolics. The corrected ordinary source inertia stabilizes its selected block, while the other blocks are transported as a family. In particular, the actual return $s_0$ remains part of the finite factor cover.

In the $m$-fold parent put
\[
 \tau(x_0,\ldots,x_{m-1})
   =(x_1,\ldots,x_{m-1},K_{s_0}(x_0)),\;
 \widehat F=\tau^{-1}\operatorname{diag}(\psi),
 \;\widehat U_\pm=U_\pm^m.
\]
Then $\tau^m=\operatorname{diag}(K_{s_0})$ and $\widehat F^m=\operatorname{diag}(F)$, while $\widehat F$ exchanges $\widehat U_+$ and $\widehat U_-$. The fixed-point map $x\mapsto(x,\psi(x),\ldots,\psi^{m-1}(x))$ identifies the finite groups and the marked defect group $D$ with those in the product parent. A proper actor $b$ acts in coordinate $j$ by $K_{a^jba^{-j}}$. Thus the construction retains $s_0$, the regular order-four scalars and the possible $\ell$-part of the field action. The cohomological shift and Tate twist are kept in the same product model on both arrows.

Let $C_+,C_-$ be the two splendid Rickard complexes for the same primitive source block $c$, together with their Morita cohomology. The Frobenius transports of \cite[Lemma 2.23]{RuhstorferJordan} give homotopy isomorphisms $C_+\xrightarrow{P_+} C_-$ and $C_-\xrightarrow{P_-} C_+$. Their composite is the action of $\widehat F^2$ and need not be the identity. Since $C_+$ is invertible, tensoring by its Rickard inverse identifies its endomorphism ring with the source block center, namely
\(\operatorname{End}_{\mathrm{Ho}(X-J)}(C_+)
       \simeq Z(\mathcal O Jc).\)
Thus the return is right multiplication by the actual unit
\refstepcounter{equation}\label{eq:D-Q-yzero-unitary-central-return}\(P_-P_+=P_+P_-=\operatorname{right}(z),
       \; z\in Z(\mathcal O Jc)^\times.\)
The unit $z$ retains the full Frobenius and Tate data. Its value is not replaced by a prescribed scalar, and the construction applies to the whole block $c$ without requiring each source character to be rational.
\end{proof}

\begin{lemma}\label{lem:D-Q-rational-unitary-root-transport}
In the setting of Lemma~\ref{lem:D-Q-rational-unitary-product-return}, choose the same prescribed residue branch of the central return root on the global and Brauer-local complexes. The resulting ordinary and Galois root-transport factors agree and cancel in the two-arrow comparison, retaining the actual endpoint and coefficient fibers.
\end{lemma}
\begin{proof}
On the complete local center, choose a prescribed residue root of $z^{-1}$ and lift that branch uniquely by Hensel's lemma to $h$ with $h^2=z^{-1}$. The maps $R_\pm=P_\pm h$ are then inverse on the full complex and on its Morita cohomology. This normalization keeps the actual group square of the half-swap. For the raw family transport $\Psi_y$, let $\epsilon_y$ record the parabolic permutation. Naturality of the same coordinate maps and section word gives $y(z_c)=z_{yc}$ and hence
\(e_y=y(h_c)h_{yc}^{-1}\in\{1,-1\}.\)
Choose the residue branch consistently along each ordinary block orbit. Then $e_y=1$ for ordinary actors, and their specified returns are unchanged. A Galois actor can move the branch and produce a whole-block sign. After anchoring each fiber to the positive model, the product is
\refstepcounter{equation}\label{eq:D-Q-yzero-unitary-extra-factor}\(T_yT_z=b(y,z)e_y^{\epsilon_z}\pi(t(y,z))T_{yz}.\)
Here $t(y,z)$ retains the actual commutators with $\tau$ and the squares $ln(l)n^2$. The sign $e_y$ records the transport of the chosen root and leaves these group words intact.

For the local comparison, apply the Brauer construction to the full complex and its chain maps. The fixed-point naturality in \cite[Proposition 3.4(e)]{BonnafeDatRouquierII} and \cite[Lemmas 2.9 and 2.23]{RuhstorferJordan} transports both Frobenius maps and their composite in \eqref{eq:D-Q-yzero-unitary-central-return}. If $z_D$ is the resulting geometric integral local unit, this gives
\(\Br_D(z)=\overline{z_D}.\)
Choose $h_D$ using the same residue branch as $h$. Uniqueness in the local center then gives $\Br_D(h)=\overline{h_D}$, and the two signs satisfy $e_y=e_{D,y}$. This comparison takes place through the residue of the same complex and its chain maps. Normalizer induction transports the maps and their equality to the actual endpoints $N_X(D)$ and $N_J(D)$.

Take the coefficient action in the common splitting system at the chosen $\ell$-prime. The relevant finite image of $\mathcal H_\ell$ lies in its decomposition group, so the action is compatible with the residue transport. By $e_y=e_{D,y}$, the extra factor in \eqref{eq:D-Q-yzero-unitary-extra-factor} agrees on the two geometric arrows and cancels in their common-source Hom composition. The finite field action was fixed by $\tau$, and the extended Morita and regular Clifford constructions cited above transport the upper blocks with their same coefficients. Composing these two arrows with the norm-kernel source system cancels the common extra factor and gives the unequal-rank unitary relation on the whole block and every height-zero $u$-series.
\end{proof}

\begin{proposition}
For the rational quartic source, the opposite-parabolic construction realizes the global and Brauer-local arrows on the same primitive source corner and moving block orbit. Its root-dimension calculation and paired complexes preserve the ordinary, graph and coefficient transports under the stated full-centralizer containment.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-Q-rational-split-opposite-flags} gives the split opposite-parabolic comparison. Lemmas~\ref{lem:D-Q-rational-unitary-product-return} and~\ref{lem:D-Q-rational-unitary-root-transport} give the unitary product return and the common Brauer-local root comparison.

Now take equal sign ranks with $a>0$, $c>0$ and $\delta=1$. By \eqref{eq:D-Q-yzero-types}, the sign spaces have opposite rational Witt types. The ordered free-orbit construction above supplies the norm-Levi source, with its primary and ordinary fibers. For the global arrow, the component formulas give the rational containment
\refstepcounter{equation}\label{eq:D-Q-deltaone-rational-centralizer}\(C_{\rm rat}(s)=C^\circ(s)C(s)^F
       =C^\circ(s)\langle k\rangle\ \leq L^*.\)
Both $C^\circ(s)$ and $k$ preserve the oriented quartic half, and $k$ lies in the residual orthogonal Levi. The geometric component $g$ is not rational. Its Frobenius action is $F(g)=kg$. It is retained as a Lang transport word in the construction, while the finite rational centralizer is the group displayed above.

The convention in \cite[Theorem 2.28]{RuhstorferJordan} uses $C^\circ(s)C_{G^*}^F(s)$ in its centralizer hypothesis. The containment above verifies this hypothesis for the $X$--$J$ splendid Rickard equivalence and Morita arrow. For the ordinary comparison, use the weakened-containment regular Clifford construction given in \cite[Proposition 5.3]{TangFurtherAM}, together with the full source fibers of the norm-Levi system. Here the Fourier descent has already constructed every source regular fibre and its prescribed inertia-block equality. Apply the regular Clifford construction to that same family. Its integral block comparison then uses the same complex and maximal Brauer pair on the global and local sides.
\end{proof}

\begin{lemma}\label{lem:D-Q-rational-deltaone-series}
For the balanced separately rational $Q$ frame with $\delta=1$, the split or unitary global arrow and its Brauer-local arrow retain the rational centralizer containment throughout the marked primary series. Their common mixed line cancels in the norm-Levi composition with the stated ordinary coefficients.
\end{lemma}
\begin{proof}
For split quartic halves, the global and local coset modules have the raw products $q^H$ and $q^{H_D}$ from \eqref{eq:D-Q-yzero-root-dimensions}. Their Morita irreducibility gives the same positive-root comparison as above. For unitary halves, the full complex uses the two-variety return \eqref{eq:D-Q-yzero-unitary-central-return}. Its $m$-fold fixed-point identification preserves \eqref{eq:D-Q-deltaone-rational-centralizer}, the chosen residue root and the ordinary returns. In both forms, the global module comes from the stated function or cohomology construction.

For every odd $\ell$-element $u$ commuting with $s$, the unique primary decomposition gives $C^\circ(su)\leq C^\circ(s)$ and $C(su)^F\leq C(s)^F$. Thus the rational containment in \eqref{eq:D-Q-deltaone-rational-centralizer} persists throughout the series. The integral projector is kept on the whole series block, and the norm-Levi system just constructed includes all height-zero primary fibres. The same maximal Brauer pair supplies the actual local arrow. Composing the global inverse, this norm-Levi correspondence and the local arrow therefore cancels their common mixed line and retains the ordinary inverse-factor coefficients. This proves the balanced $y=0$, $\delta=1$ relation in both quartic rational forms.
\end{proof}

\begin{lemma}\label{lem:D-Q-rational-deltazero-fixed-ring}
For the balanced $\delta=0$ rational $Q$ frame, retain the actual cyclic Levi-block normalizer $N/J= C_2$ and a regular-compatible reference extension. The relative order and raw norm are \eqref{eq:D-Q-deltazero-relative-center} and \eqref{eq:D-Q-deltazero-raw-norm}. If the prescribed residue branch of the inverse norm square root is chosen in the stated complete fixed ring, the normalized extension retains the actual group square and proper covariance.
\end{lemma}
\begin{proof}
At $\delta=0$, the component $g$ is rational, normalizes the oriented Levi and lies outside it. The corresponding source is the cyclic normalizer $N$ of \eqref{eq:D-Q-yzero-cyclic-source}. Its dual rational-normalizer conditions are
\(L^*C(s)^F=C(s)^FL^*,\; \bigl(\lvert C(s)^FL^*\rvert/\lvert L^*\rvert\bigr)=2.\)
These are the normalizer hypotheses used in \cite[Theorem 2.26]{RuhstorferJordan} for the $X$--$N$ Rickard equivalence and its Morita cohomology. The quotient $N/J\simeq C_2$ is part of the specified source, and its representative $n$ retains the actual square $t=n^2$.

Let $C$ be the Rickard complex with a reference extension $T_0$ giving the regular-compatible action $X\times N^{\rm opp}\cdot\Delta\widetilde N$ of \cite[Section 1.5]{RuhstorferQuasiIsolatedBlocks}. Retain the prescribed proper field and graph cover. After restricting the right $N$ action to $J$, the relative endomorphism order satisfies
\begin{equation}\label{eq:D-Q-deltazero-relative-center}
 R=\operatorname{End}_{\mathrm{Ho}(X-J)}(C)
       \simeq C_{\mathcal O Ne_s}(\mathcal O J),
 \;\iota=\operatorname{Ad}(T_0),\;
 R^\iota=Z(\mathcal O Ne_s).
\end{equation}
The first identification uses the inverse of the $X$--$N$ Rickard equivalence. Restriction of an ordinary irreducible across $N/J=C_2$ is multiplicity-free, and Morita equivalence matches distinct $N$-irreducibles with distinct $X$-irreducibles. Hence $R$ is commutative over the fraction field and, as a torsion-free integral order, is commutative itself. The order $R$ is complete and semiperfect, although it need not be local. Conjugation by $T_0$ gives $\iota^2=1$, since $t\in J$ and $R$ commutes with the right $J$ action. The $\iota$-fixed part is the center in the displayed formula.

Suppose the raw geometric $Q$ implements the same conjugation of $J$ as $T_0$. Then $r=QT_0^{-1}\in R^\times$ and
\refstepcounter{equation}\label{eq:D-Q-deltazero-raw-norm}\(Q^2=z\,\operatorname{right}(t),\; z=r\iota(r).\)
Let $\mathcal D$ be the actual regular-diagonal and proper ordinary subgroup. For $y\in\mathcal D$, the operators $Q$ and $T_0$ have the same prescribed covariance under $yny^{-1}=t_yn$. Their quotient $r$ commutes with right $J$ and is fixed by $\mathcal D$. Consequently
\(z\in T=(R^{\mathcal D})^\iota\subseteq Z(\mathcal O Ne_s).\)
Choose the prescribed residue branch of $h^2=z^{-1}$ in the complete fixed ring $T$, factor by factor, and lift it there. Since $h$ is fixed by $\iota$ and by $\mathcal D$, the operator $T_n=Qh$ has square $\operatorname{right}(t)$ and retains the prescribed regular and proper covariance. This selection is made in the full fixed ring without averaging over $\mathcal D$. The primitive $N$-block and global block labels are read from this extension and the same Brauer pair.
\end{proof}

\begin{lemma}\label{lem:D-Q-rational-deltazero-brauer-root}
In the setting of Lemma~\ref{lem:D-Q-rational-deltazero-fixed-ring}, choose the matched global and local residue branches. The paired Brauer operator transports the actual local square and the normalized root. When the local normalizer quotient is trivial, the same comparison takes place in the indicated closed Fong corner.
\end{lemma}
\begin{proof}
Choose a covered $J$-block $c$ and its actual defect group $D$. The two local cases are controlled by \eqref{eq:D-Q-yzero-exact-inertia}. If $N_N(D)/N_J(D)=C_2$, choose an actual representative $n_D=ln\in N_N(D)$. Its square is
\refstepcounter{equation}\label{eq:D-Q-deltazero-local-square}\(t_D=n_D^2=l n(l)n^2.\)
The right $n_D$ map alone need not normalize $\Delta D$. First use the paired operator $\operatorname{left}(n_D)Q_{n_D}$, corresponding to $\Delta n_D$ in the chosen inverse convention. It normalizes $\Delta D$ and has square $z\Delta(t_D)$. Apply the Brauer construction to this paired operator. In the local normalizer-induced module, the left $n_D$ action is then removed to recover the right operator. This keeps both $z$ and the full word in \eqref{eq:D-Q-deltazero-local-square}.

The regular construction of \cite[Section 1.8 and Lemmas 1.4--1.5]{RuhstorferQuasiIsolatedBlocks} uses a free-orbit idempotent $e$ together with its actual Brauer image $\operatorname{br}_D(e)$. The inducing characters, coset matrices and selected maximal pair identify the corresponding residue units. Thus the normalized global and local constructions satisfy
\(\Br_D(z)=\overline{z_D},\;
 \Br_D(h)=\overline{h_D}.\)
The second equality uses the matched residue branch in the local regular and proper fixed ring. Since $2$ is a unit, uniqueness of the lift identifies the two roots in the selected residue corner. The ordinary labels and the actual square $t_D$ are consequently retained by the normalized local operator.

If $N_N(D)/N_J(D)=1$, formula \eqref{eq:D-Q-yzero-exact-inertia} shows that $c$ is not $N$-stable. Use the actual Fong corner, whose $X$--$Jc$ complex is invertible and admits the preceding two-variety and whole-center comparison. The selected corner is closed under the current mixed inertia. Indeed, if an actor preserving $D$ sent $c$ to $c^n$, then $D$ and $D^n$ would be defect groups of $c^n$. Their $J$-conjugacy would give an element $ln\in N_N(D)$, contrary to the trivial quotient. Compare first in the closed corner and recover the whole $N$ character using rational coset matrix units. The global sign self-twist retains its Fong coefficient even though its restriction to the local group is trivial.
\end{proof}

\begin{lemma}\label{lem:D-Q-rational-deltazero-unitary}
In the setting of Lemmas~\ref{lem:D-Q-rational-deltazero-fixed-ring} and~\ref{lem:D-Q-rational-deltazero-brauer-root}, suppose $q\equiv3\pmod4$. The unitary product-variety return and the matched local root give the same mixed sign line and ordinary block relation on the indicated full block and its height-zero primary fibers.
\end{lemma}
\begin{proof}
For $q\equiv3\pmod4$, use the odd $m$-fold field model from the unequal-rank case, retaining $\tau^m=\operatorname{diag}(K_{s_0})$, the regular diagonal and the residual graph. Since the ordinary regular and proper actors centralize $N/J=C_2$, \cite[Lemmas 2.1--2.2]{RuhstorferQuasiIsolatedBlocks} give the regular-compatible reference extension $T_0$. Right multiplication by $n$ exchanges the two varieties, and the $\widehat F$ transport exchanges them again. Their composite $Q$ is an endomorphism of the complex and satisfies
\(Q^2=P_{\widehat F^2}\,\operatorname{right}(n^2).\)
By \eqref{eq:D-Q-deltazero-relative-center}--\eqref{eq:D-Q-deltazero-raw-norm}, the full return $P_{\widehat F^2}$ is the central unit $z=r\iota(r)$ in the stated fixed ring. It retains the geometric return of the product model. Since $Q$ and $T_0$ have the same regular and proper covariance, the fixed-ring half-root gives the prescribed right-$N$ extension with those ordinary actions.

The paired Brauer operator above and the same regular free-orbit corner identify the local root. For a semilinear actor $y$, the ratio $e_y=y(h)h_{\rm target}^{-1}$ is $\pm1$ on each primitive $N$-block and agrees with its local ratio. For the ordinary actions fixed in $T$, it is $1$, so their field and order-four returns remain unchanged. A nontrivial Galois sign changes the right action by the quotient line $\varepsilon\in\Irr(N/J)$. The full prescribed-fiber source satisfies
\refstepcounter{equation}\label{eq:D-Q-deltazero-sign-equivariance}\(\Phi_N(\lambda\varepsilon)
       =\Phi_N(\lambda)\,\varepsilon|_{N_N(D)},\)
with the same intertwiner and cochain. Thus the geometric sign defects cancel in the common Hom composition. If the local quotient is trivial, the comparison is made in the Fong coefficient as above. The construction also retains the actors moving $i$ and the source blocks.

The ordinary transfer uses the normalizer construction of \cite[Section 1.8, Lemmas 2.1--2.2 and Section 9]{RuhstorferQuasiIsolatedBlocks}. The full norm-Levi system supplies its regular fibres, whole central character, prescribed genuine-extension obstruction and regular Clifford block equalities. The prime condition $\ell\nmid2|H^1(F,Z(G))|$ holds here because that central cohomology is two-primary. Thus the regular-compatible complex and its Brauer lift carry the intermediate block identities and arbitrary inverse-factor coefficients of this same source system. The fixed-ring normalization preserves the ordinary structure, while \eqref{eq:D-Q-deltazero-sign-equivariance} supplies the additional mixed comparison. This proves the unitary $\delta=0$ relation for the full block and its height-zero primary fibers.
\end{proof}

\begin{lemma}\label{lem:D-Q-rational-deltazero-split}
In the setting of Lemmas~\ref{lem:D-Q-rational-deltazero-fixed-ring} and~\ref{lem:D-Q-rational-deltazero-brauer-root}, suppose $q\equiv1\pmod4$. The regular global and local opposite sums have the indicated raw products and equal mixed square-root lines. Their common orientation and quotient-sign data give the split relation for the stated cores, weights and height-zero primary fibers.
\end{lemma}
\begin{proof}
Suppose next that $q\equiv1\pmod4$. The parabolics $P_\pm$ are rational, and $H$ is given by \eqref{eq:D-Q-yzero-root-dimensions} with $r=2a$. Since global $X$--$J$ induction can split, use the rank-two connected-center regular embedding to calculate the opposite sums. For a regular lift of $su$, its connected centralizer maps into $C^\circ(su)\leq C^\circ(s)\leq L^*$, and its full regular centralizer lies in the lifted Levi. The corresponding Harish--Chandra induction is irreducible. Evaluation on one coset in that regular function space gives the raw product $q^H$.

The regular finite group is the product of $X$ and its lifted Levi, so restriction preserves the actual coset functions and raw sums. The free-orbit regular idempotents and their normalizer translates cover the projected spin family. Hence $S_-S_+=q^H I$ holds on the whole family, including the constituents obtained when spin induction splits. The maps $S_\pm$ are integral and the lattice is torsion-free, so the identity also holds on the integral lattice. The calculation is thus made on the irreducible regular fibers before restriction.

For the local calculation, use the actual regular free-orbit induction. The regular idempotent has Levi inertia, and its Brauer image has the corresponding local Levi inertia. Its induction to the regular normalizer is the simple image under the local regular Morita arrow. Hence the fixed-radical sums have product $q^{H_D}$. The regular local module is induced from the original spin local module through the actual regular quotient. Since the sums belong to $X_D$ and preserve the regular quotient fibers, the identity restricts to the original local fiber.

Combine the raw opposite sum with the right action of $n$ to obtain $Q$. With the same root $s_q=\sqrt q$ on the global and local sides, the prescribed global normalization is
\(Q^2=q^H\operatorname{right}(n^2),\;
 T_n=s_q^{-H}Q,\; s_q=\sqrt q.\)
The common scalar $s_q^{-H}$ preserves the regular and proper covariance, while $T_n^2=\operatorname{right}(n^2)$ retains the actual group square. If the local quotient is $C_2$, the actual word $n_D=ln$ similarly gives
\(Q_{D,n_D}^2=q^{H_D}\operatorname{right}(t_D),\;
 T_{D,n_D}=s_q^{-H_D}Q_{D,n_D},\)
where $t_D$ is the square in \eqref{eq:D-Q-deltazero-local-square}. The Brauer comparison uses the paired $\Delta n_D$ action and then recovers the local right action in the induced module. If the local quotient is trivial, the comparison instead takes place in the closed Fong corner described above.

The orbit congruence gives $d\mid H-H_D$, where $d=\operatorname{ord}_\ell(q)$. The global and local square-root comparison lines are
\((\sigma_y(s_q)/s_q)^{-H},\;
 (\sigma_y(s_q)/s_q)^{-H_D}\)
These lines coincide for the mixed actors by the split calculation above. Their residue ratio $\delta_D=\overline{s_q^{-(H-H_D)}}$ is retained as the rational orientation sign on the local extension. The additional right-$N$ variation is the quotient line $\varepsilon$ in \eqref{eq:D-Q-deltazero-sign-equivariance}. Its coefficient and intertwiner cancel in the Hom composition, including the trivial-local-quotient case. Apply the same ordinary normalizer transfer to the full norm-Levi source system. The common comparison line and quotient-sign covariance then give the split $\delta=0$ relation for all cores, weights and height-zero primary fibres, retaining the regular and field returns.
\end{proof}

\begin{proposition}
The split and unitary rational-$Q$ constructions admit the common local-ring normalization described below. Their induced strict complex and regular free-orbit corner identify the same Brauer root and ordinary block partner, and preserve the mixed comparison after the global and local square-root lines are aligned.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:D-Q-rational-deltaone-series} gives the balanced $\delta=1$ series. For $\delta=0$, Lemmas~\ref{lem:D-Q-rational-deltazero-fixed-ring} and~\ref{lem:D-Q-rational-deltazero-brauer-root} give the common fixed-ring normalization and actual Brauer-local root. Lemmas~\ref{lem:D-Q-rational-deltazero-unitary} and~\ref{lem:D-Q-rational-deltazero-split} give the unitary and split comparisons on the original source family.
\end{proof}

\begin{proposition}
The primary decomposition below preserves the separate sign multiplicities, quartic rational type and residual ranks in the rational $Q$ family. Its complete type-$A$ source systems and actual normalizer arrows retain determinant and spinor constraints, central scalars and all ordinary coefficients.
\end{proposition}
\begin{proof}
We now describe the primary spaces underlying these whole-block arrows. For a nontrivial $\ell$-root, put $t=h\ell^b$ and $Q=q^t$. The corresponding ambient factor in $C_X(u)$ has natural type $\mathrm{GL}^{\varepsilon_\ell}_M(Q)$. The multiplicities $m_+$ and $m_-$ of the two sign spaces are independent. If $\varepsilon_\ell Q\equiv1\pmod4$, then $i$ and $-i$ are separately stable, with independent multiplicities $m_{A,+}$ and $m_{A,-}$. In this case $M=m_++m_-+m_{A,+}+m_{A,-}$, and the connected centralizer has four general-linear or unitary factors of the corresponding ranks. If $\varepsilon_\ell Q\equiv-1\pmod4$, the quartic scalars form one quadratic orbit with multiplicity $m_A$, so $M=m_++m_-+2m_A$ and the centralizer has factors
\(\mathrm{GL}^{\varepsilon_\ell}_{m_+}(Q)\times
 \mathrm{GL}^{\varepsilon_\ell}_{m_-}(Q)\times
 \mathrm{GL}_{m_A}(Q^2).\)
These factors use the natural $F$-fixed scalars. On each factor of arbitrary rank, retain the complete general semisimple type-$A$ system together with its central and ordinary data.

Write the residual ranks on the $u=1$ space as $a_1,b_1,c_1$. The contributions from the nontrivial primary packets give
\(a-a_1=\sum t m_+,\; a-b_1=\sum t m_-.\)
The quartic rank drop is $\sum t(m_{A,+}+m_{A,-})$ when the two scalars are separately stable, and $\sum2tm_A$ for the quadratic orbit. In particular, the residual sign ranks $a_1$ and $b_1$ need not agree. If $c_1=0$, use the $I(a_1,b_1)$ construction of Section~\ref{sec:D-rational-I}. If $a_1=b_1=0$, use $U$ with its full rational sector. For positive balanced residual ranks use the appropriate $\delta$ whole-block arrow above. For $a_1\ne b_1$ and $c_1>0$, use the actual $A\times I$ norm-kernel and the corresponding split or unitary ambient arrow. Each residual construction is taken in this same Brauer frame, retaining its labels, rational signs and full center.

At the primitive source level, $E=h$ gives the four distinct toral colors $1,-1,i,-i$. When $E=2h$, the quartic primitive parent is cuspidal for $\mathrm{GL}_2(Q)$ with $Q\equiv3\pmod4$, or principal for $\mathrm{GU}_2(Q)$ with $Q\equiv1\pmod4$. In both cases the derived central element acts as $+1$ and the degree is $Q-\varepsilon_\ell$. After removal of the central $\ell$-factor, the corresponding color has defect zero. The field operator $B$ and boundary operator $J$ satisfy
\[
 B^{F_0}=1,\; J^2=1,\; BJ=JB,\;
 T_\sigma BT_\sigma^{-1}=B,\;
 T_\sigma JT_\sigma^{-1}=(\sigma(i)/i)J.
\]
For the unitary parent, Lang transport retains $C^{F_0}=\rho(w^{-1})$ and $C^{2F_0}=1$. The extra coefficient ratio of $C$ is $1$, whereas the independent boundary operator $J$ carries the displayed fourth-root sign. These are the trivial-$z_0$ source operators. Their Dade--Glauberman--Nagao compression retains both the determinant and spinor constraints, together with the complete circles and coefficients.

The global arrows use the whole integral series or block projector and the stated full source systems. Their local arrows use the same maximal Brauer pair and actual normalizer induction. Thus the primary decomposition describes the characters while the integral construction remains on the whole block. These whole-block arrows and their common Brauer corner therefore give the separately rational $Q$ construction on the usual cover and in the natural frame, for odd nondefining $\ell$, all three cores and weights, and the height-zero primary series. The unequal-rank residual, rational-only $\delta=1$ Levi and prescribed $\delta=0$ normalizer extensions retain their distinct hypotheses. The characteristic-two construction is in Section~\ref{sec:D-unipotent}, the full triality construction is in Section~\ref{sec:D-two-triality}, and the exceptional cover is treated in Proposition~\ref{prop:even-orthogonal-exceptional}.
\end{proof}

\section{Sources in proper Levi subgroups}\label{sec:D-proper-Levi}

\begin{proposition}
Let $J=\mathbf L^F$ be a proper Levi of the simply connected type-$D$ ambient. Induction on semisimple rank assembles its actual derived-factor systems through the full quotient by $[\mathbf L,\mathbf L]^F$ into a source correspondence at $N_J(D)$. It preserves nonlinear coefficients, central characters and field, fork and factor-permutation returns.
\end{proposition}
\begin{proof}
Let $\mathbf L$ be an $F$-stable Levi subgroup of the simply connected ambient group. Put $J=\mathbf L^F$ and $H=[\mathbf L,\mathbf L]^F$, where the derived subgroup is taken before fixed points. The algebraic group $[\mathbf L,\mathbf L]$ is simply connected, $H$ need not be the abstract commutator subgroup of $J$. A Frobenius cycle on its simple factors gives the corresponding finite group over an extension field, with its actual diagram and inner return. Connectedness and Lang's theorem give the full quotient
\refstepcounter{equation}\label{eq:D-proper-Levi-derived-quotient}\(J/H\simeq(\mathbf L/[\mathbf L,\mathbf L])^F.\)
In particular, \eqref{eq:D-proper-Levi-derived-quotient} includes the rational-isogeny cosets that may be missed by $Z(\mathbf L)^F H$. Faithful central characters remain in the factor and toral models, including the relevant central scalars.

Proceed by induction on the semisimple rank, allowing all extension fields. The natural Frobenius factors of the proper Levi have type $A$, ${}^2A$, or smaller type $D$. Use the preceding type-$A$ systems and the induction hypothesis for the smaller type-$D$ factors, with their actual defect normalizers, whole central characters, ordinary upper-block relations, common mixed functions and all inverse-factor coefficients. The bases $D_2^+$, $D_2^-$ and $D_3$ are respectively $A_1\times A_1$, $A_1(q^2)$ and type $A_3$ or ${}^2A_3$, a central-defect factor uses the identity. Products and factor permutations use the tensor systems of \cite[Lemmas 1.7--1.8]{ChenHTriples}, after which the block Butterfly construction returns from the product action to the actual ambient. Its local source is the full inverse image of the local action. Two lifts inducing the same action on $H$ differ by an element of $C_{\mathcal A}(H)$, which fixes the chosen defect subgroup pointwise. Thus the inverse image is the actual normalizer, retaining the regular torus and finite scalar kernel.

Let $c$ be a $J$-block with actual defect group $D$, and put $D_0=D\cap H$. Choose an adapted covered $H$-block $c_0$ whose Fong--Reynolds block $c_1$ in $I=I_J(c_0)$ has defect $D$. Tensor the factor systems just specified to obtain the full map for $c_0$ to $M_0=N_H(D_0)$. Let $\mathcal A$ be the ordinary stabilizer of the entire Galois orbit of $c_0$. Since the members of that orbit have defect $D_0$ and their inertia in $J$ is $I$, defect conjugacy gives
\(\mathcal A=H N_{\mathcal A}(D_0),\; I\lhd\mathcal A.\)
The normal-block transfer of \cite[Theorem 3.2]{ChenHTriples}, applied with the adapted subgroup $D$, supplies a system from $I$ to $N_I(D_0)$ using the same maximal pair. Brauer injectivity identifies the local block inertia as
\(I_{N_J(D_0)}((c_0)_{D_0})=N_{I_J(c_0)}(D_0).\)
If $c_0$ moves, a transporter in $J$ can be adjusted by $H$-conjugacy of defect groups to lie in $N_J(D_0)$. Its Clifford correspondent is then determined in the corresponding inertia group. The unequal-index Fong gluing of \cite[Lemma 3.1]{ChenHTriples} gives the first arrow from $c$ to a block of $V=N_J(D_0)$, with the same actual defect group $D$. The two Fong induction indices may differ.

For the second arrow, from $V$ to $N_V(D)=N_J(D)$, choose a $D$-adapted linear constituent $\nu$ on $D_0$. Let $R$ be its inertia and put $Z=\ker\nu$, $B_0=R\cap H$ and $K/B_0=(R/B_0)_{\ell'}$. The complete tuple inertia preserves $R,K,Z$, including combined ordinary and Galois restorations. In the specified quotient block modulo $Z$, the image $D_0/Z$ is central. Its adapted covered $K/Z$-block has central defect $D_0/Z$ and Fong inertia $(K/Z)(D/Z)$. The height-zero degree calculation makes both its Clifford orbit and projective multiplicity equal to $1$, so the chosen character genuinely extends its central-defect correspondent.

Apply the mixed central-defect correspondence of \cite[Theorem A and Corollary 7.4]{ChenCentralDefectDGN} to the specified tuple, and restore its Fong orbit using \cite{ChenHTriples}. Because $Z\leq D$, the quotient normalizer is $N_{R/Z}(D/Z)=N_R(D)/Z$. The quotient block is the one containing the deflated height-zero character $\overline\tau$. The height formula and nonnegativity force its defect to be $D/Z$. Inflate only the resulting specified quotient-block family. Its local defect is $D$, by the preserved Brauer pair and block induction, and the upper characters above $\tau$ kill $Z$, so their inverse-factor coefficients inflate with them. Finally, restoring $\nu$ by Clifford induction gives the second arrow with endpoint $N_J(D)$.

The factor systems and the normal-block transfer therefore compose to the source system $\Phi_c$. In a regular overgroup, the matched inertias have the same quotient, and Clifford induction uses the same coefficient representation on both ends. The construction retains nonlinear coefficients, genuine-extension obstructions, quotient-line covariance and the specified inertia-block equalities. The adjacent transfer cochains cancel, preserving the common mixed function. Use this complete source system on the proper-Levi geometric arrows below. Every type-$D$ factor invoked here has smaller semisimple rank. The terminal $I$, $U$ and $Q$ constructions above supply the cases in which no proper-Levi reduction is made.
\end{proof}

\begin{proposition}
Assume $C_{G^*}(s)\leq\mathbf L^*$ and retain the graph and rational-containment ranges specified below. The wrapped product complex and its own Brauer-local Morita model transport the source relation to $N_X(D)$. The same induced corner detects the primitive upper block partner and preserves the mixed factor and every inverse-factor coefficient.
\end{proposition}
\begin{proof}
Assume next that the full centralizer of a prime-to-$\ell$ parameter satisfies $C_{G^*}(s)\leq\mathbf L^*$. In the graph and rational-containment ranges of \cite[Proposition 7.3]{Feitdraft}, choose the Levi and parabolic radical $U$ by the construction there. The inner-diagonal kernel preserves $U$, and the corrected graph actors preserve $U$ in the graph-stable case. Thus the field-degree-zero ordinary kernel satisfies the radical-stability condition used in \cite[Lemma 4.20]{Feitdraft}. The field actors are required to preserve $\mathbf L$. The odd-rank pure quartic boundary and the earlier rational-only $\delta=1$ containment retain their separate hypotheses.

Use the whole series complex $C=\Gamma_c(Y_U,\mathcal O)^{\rm red}e_s^J$, with its splendid Rickard equivalence and concentrated Morita cohomology from \cite{RuhstorferJordan}. A chosen maximal Brauer pair gives the same actual defect $D$ on the global and local sides. Write $R,R_D$ for the correspondences, with endpoints $X_D=N_X(D)$ and $J_D=N_J(D)$. The integral complex retains the whole prime-to-$\ell$ series and the specified primitive block, individual $su$ projectors serve to describe ordinary constituents in characteristic zero. For every commuting $\ell$-element $u$, unique primary decomposition gives $C(su)\leq C(s)\leq\mathbf L^*$.

In the actual ordinary inertia, write $\mathcal A=XB$ and $X\cap B=J$, with cyclic field quotient $B/B_1=\langle aB_1\rangle$ of order $m$. Source defect conjugacy allows $a$ to be adjusted to normalize $D$. Retain its actual return $s_0=a^m\in B_1$. The positive Steinberg lift $\varphi$ and the degree-zero morphisms satisfy
\(\varphi^m=K_{s_0}F,\;
 \varphi K_b=K_{aba^{-1}}\varphi,\; K_b(U)=U\ (b\in B_1).\)
Put $\widehat F=\tau^{-1}\operatorname{diag}(\varphi)$ on $\mathbf G^m$, with the wrapped cycle $\tau$ having last coordinate $K_{s_0}$. Then
\(\tau^m=\operatorname{diag}(K_{s_0}),\;
 \widehat F^m=\operatorname{diag}(F).\)
The coordinate actions $D(b)_j=K_{a^jba^{-j}}$ and $D(a)=\tau$ give a finite action on the product variety. These morphisms retain the actual return $s_0$. The construction allows $\ell\mid m$ without averaging over the field quotient or choosing an $m$-th root. The full action centralizer acts trivially on the diagonal geometry.

The product complex is base-Rickard with Morita cohomology, and its unprojected compact-support Euler character is integer-valued. A coefficient actor transports the whole projector, while the multiplicity-one isotypic Hom supplies models for the global and source constituents on the same finite cover. For a combined restoration $z\sigma$, the coordinate maps use $a^jza^{-j}z^{-1}\in B_1$. The adjacent and wrapped relations retain $s_0$ and the actual central and inner words. Parabolic comparison uses the construction of \cite[Sections 6.8--6.9 and 7.168]{GMdraft}. The integer Euler transport and common Hom then give the same factor and mixed function while $s,u$ and the source block move.

The finite defect in the product is
\(\widehat D=\{(d,\varphi d,\ldots,\varphi^{m-1}d)\mid d\in D\}
        \simeq D.\)
This is the fixed group of the transported restriction-of-scalars tuple, and $|\widehat D|=|D|$. The fixed-point geometry and specified Brauer corner, followed by normalizer induction, give the local product complex with actual endpoints $X_D,J_D$. Its Euler and Hom construction uses the same wrapped finite action and restores the paired source constituent. Consequently the global and local common-Hom cochains cancel in $R_D\Phi_cR^{-1}$, retaining the norm words and whole-center scalars.

For the ordinary block comparison, suppose that a splendid Rickard $A$--$B$ complex $C$ has cohomology concentrated in degree $d$ and that $M=H^d(C)$ is an integral Morita bimodule. The cohomology map is
\refstepcounter{equation}\label{eq:D-Rickard-Morita-Hom-detection}\(\operatorname{End}_{\mathrm{Ho}(A-B)}(C)\xrightarrow{H^d}\operatorname{End}_{A-B}(M)\)
an isomorphism, with both sides identified by the same $Z(B)$ action. Indeed, tensoring by the Rickard inverse identifies the first side with the endomorphisms of the regular $B$ bimodule. Tensoring by the Morita inverse identifies the second side with the same ring, and $H^d$ sends right multiplication by $z\in Z(B)$ to right multiplication by $z$. The argument applies as well to Hom-spaces between one-sided automorphism twists and their finite direct sums. Both the Rickard inverse and the Morita inverse are used in this identification.

The induced upper complex restricts to a finite sum of such base twists, since its diagonal action converts left twists into right twists. A projector to a mismatched upper block acts as zero on its Morita cohomology. By \eqref{eq:D-Rickard-Morita-Hom-detection}, it is therefore base-nullhomotopic, and its image under the Brauer functor on $\Delta\widehat D$ remains nullhomotopic. The local geometric lift and normalizer trace have no cohomology in that mismatched block. Local Morita nonvanishing and uniqueness then identify the Harris--Knorr partner with the corresponding upper block, giving the compatibility mechanism of \cite[Theorem 1.7, Lemma 1.20 and Remark 1.21]{RuhstorferJordan}.

The strict action constructed on the wrapped product and the local Morita bimodule obtained from its same Brauer corner satisfy \eqref{eq:D-Rickard-Morita-Hom-detection}. Thus these Euler models have the ordinary upper-block square on the same pair. The finite upper quotient may have an $\ell$-part. The base-Hom argument above uses no averaging over it. Every intermediate subgroup and inverse-factor coefficient passes through the same functor, including coefficients whose degree is divisible by $\ell$. The source relation is transported by $R_D\Phi_cR^{-1}$. For $K_\chi=\ker\chi\cap Z(X)$, its central $\ell$-part lies in $D$, and the prime-to-$\ell$ part leaves the unique $\ell$-Sylow of $DK_\chi$ unchanged. Since $X$ is perfect, an action inducing the identity modulo $K_\chi$ has trivial central commutator homomorphism $X\to K_\chi$. The central quotient therefore has the same action kernel and actual normalizer $N_X(D)/K_\chi$. This proves the proper-Levi relation under the stated graph and full-centralizer-containment hypotheses.
\end{proof}

\section{The case of the prime two}\label{sec:D-two-triality}

\begin{proposition}
For odd $q$, the principal two-block pair of the usual type-$D$ cover has the ordinary block relation on the same rational mixed models. It descends to the actual central quotient and retains every coefficient, including the full split-$D_4$ triality action.
\end{proposition}
\begin{proof}
Let $q$ be odd and $X=\operatorname{Spin}^{\pm}_{2n}(q)$, with $n\geq4$ in the usual-cover range. Put $P_X\in\operatorname{Syl}_2(X)$. The principal-block bijection of \cite[Theorems 4.8 and 6.4]{BroughRuhstorferMaxDefectTwo} uses the actual Sylow normalizer, while \cite[Corollary 4.11 and the following remark]{RuhstorferSchaefferFryTwo} supplies the rationality and normalizer facts used here. In particular, the odd-degree characters of $X$ are rational, $N_X(P_X)=P_X$, and $P_X/P_X'$ is elementary abelian.

Every odd-degree character $\chi$ kills $Z(X)$. Indeed, $X$ is perfect, so $\det\chi=1$. For $z\in Z(X)$, the central scalar has two-power order and its odd power equals $1$. Moreover $Z(X)\leq P_X'$. The transfer from perfect $X$ to $P_X/P_X'$ is trivial, while its value on $z$ is $z^{\bigl(\lvert X\rvert/\lvert P_X\rvert\bigr)}P_X'$, with odd exponent. Thus the same correspondence descends to
\(S=X/Z(X),\; P=P_X/Z(X),\;
 \Irr_{2'}(S)\xrightarrow{\kappa}\operatorname{Lin}(P),\)
equivariantly for $\Aut(S)_P$, with $N_S(P)=P$. The odd-degree characters lie in the principal two-block by the principal-series result of \cite[Proposition 4.10]{RuhstorferSchaefferFryTwo} and the unique classical unipotent two-block in \cite[Proposition 1.5.2(a)]{EnguehardJordanBlocks}. Since $Z(X)\leq P_X'$, the local linear characters also descend along the same central quotient.

Let $S\lhd A$ be perfect, and let the rational $\vartheta\in\Irr(S)$ have odd degree and be $A$-invariant. Its Frobenius--Schur indicator is $+1$, so choose a real representation $\rho$ affording $\vartheta$. Perfectness gives $\det\rho=1$. For each $a\in A$, a real intertwiner $T_a$ is unique up to a nonzero real scalar, since $\vartheta(1)$ is odd, there is a unique normalization with $\det T_a=1$. The product $T_aT_b$ has the same intertwining property and determinant as $T_{ab}$, so uniqueness gives $T_aT_b=T_{ab}$. Hence $\rho$ has a genuine real determinant-one extension $\widehat\vartheta$ to $A$.

For a Galois automorphism $\sigma$, Gallagher's theorem gives $\widehat\vartheta^\sigma=\widehat\vartheta\lambda$ for some $\lambda\in\operatorname{Lin}(A/S)$. The determinant condition gives $\lambda^{\vartheta(1)}=1$. As $\widehat\vartheta$ is real-valued and $\sigma$ commutes with complex conjugation on the relevant cyclotomic field, $\widehat\vartheta^\sigma$ is also real-valued. Hence $\lambda^2=1$. The odd degree $\vartheta(1)$ forces $\lambda=1$. Thus $\widehat\vartheta$ is rational, and the same argument gives uniqueness among real determinant-one extensions. This construction applies to the actual finite inertia, including triality.

For the matching local sign extension, let $S\leq A\leq\Aut(S)$, $B=N_A(P)$ and $E=A/S\simeq B/P$. Let $E_2\in\operatorname{Syl}_2(E)$ and take its preimages $A_2,B_2$. The odd-degree Clifford constituents over $S$ are $A_2$-invariant, and the rational extension above gives
\(|\Irr_{2'}(A_2)^{\mathcal H_2}|
   =|\Irr_{2'}(S)^{A_2}|\,|\Hom(E_2,C_2)|.\)
The group $B_2$ is a self-normalizing Sylow two-subgroup of $A_2$. Applying the McKay--Navarro theorem at $2$ from \cite[Corollary B]{RuhstorferSchaefferFryTwo}, and using equivariance of the same $\kappa$, gives
\(|\Hom(B_2,C_2)|=|\operatorname{Lin}(P)^{B_2}|\,|\Hom(E_2,C_2)|.\)
The kernel of restriction to $P$ is $\Hom(E_2,C_2)$, so the two displayed counts make restriction onto. Thus every $B_2$-invariant local line has a sign-valued extension to $B_2$. For a nontrivial $B$-invariant line $\psi$, the central extension $1\to C_2\to B/\ker\psi\to E\to1$ splits over $E_2$. Restriction on $H^2(E,C_2)$ is injective. Restriction followed by corestriction multiplies by the odd index, and the cohomology group is killed by $2$. The extension therefore splits over $E$, giving a sign-valued extension $\widehat\psi$ to $B$. For $\psi=1$, take the trivial extension.

The genuine rational extensions $\widehat\vartheta$ and $\widehat\psi$ have common factor $1$ and common mixed comparison $\mu=1$ for $\mathcal H_2$. To use this same pair on ordinary upper groups, first let $K\lhd V$ with $V/K$ odd abelian. Quotient lines act transitively on the blocks covering $B_0(K)$, by the fixed-idempotent argument of \cite[Lemma 2.7]{RuhstorferSchaefferFryUnipotent}. Taking $B_0(V)$ as base point, complex conjugation acts by inversion on the resulting odd quotient of the line group. Hence $B_0(V)$ is the unique real block covering $B_0(K)$.

For an actual inertia $E\leq\operatorname{Out}(S)$, take a normal layer $J/S$ with a normal two-subgroup $N$, odd abelian quotient $(J/S)/N$ and two-group quotient $A/J$. In the natural higher-rank frame, use the graph-trivial odd-field preimage with its diagonal two-kernel. For split $D_4$, take
\(J/S=E\cap(A_4\times C_{f,\mathrm{odd}}),\;
 N=(J/S)\cap(V_4\times1),\)
inside $V_4\rtimes S_3\simeq S_4$ and the field factor. Then $N$ is a normal two-group, $(J/S)/N$ is odd abelian and $A/J$ is a two-group. For $S\leq V\leq J$, the normal two-preimage has a unique block above $B_0(S)$. The remaining odd abelian quotient has the unique real cover just described. Thus $\widehat\vartheta|_V$ lies in $B_0(V)$, and the same argument gives $\widehat\psi|_{V\cap B}\in B_0(V\cap B)$. These restrictions remain irreducible extensions of their respective base characters. A Sylow two-group of $V$ containing $P$ lies in $N_V(P)$, so the two principal blocks have the required block-induction relation.

For this prescribed normal layer, apply \cite[Corollary 2.2]{TangFurtherAM}. Its correction lies in $\operatorname{Lin}_{2'}(A/J)$ and is $1$ because $A/J$ is a two-group. The original rational pair therefore retains the ordinary block relation. The class-fiber construction keeps the inverse-factor coefficients and nonnormal intermediate groups, and the common Butterfly construction pulls the effective automorphism relation back with its full centralizer scalars. This proves the principal two-block relation on the same central quotient and actual Sylow normalizer, including split-$D_4$ triality, with the original rational pair and every coefficient space.
\end{proof}

\begin{proposition}
An odd-order semisimple two-block parameter has the connected natural full centralizer described below. In rank four, its fixed affine root datum either gives a proper stable Levi or one of the listed vertex configurations. The combined stabilizer preserves the stated block orbit and actual source.
\end{proposition}
\begin{proof}
For another two-block, the semisimple prime-to-two parameter $s$ has odd order. Exactly one of its special-orthogonal lifts $t,-t$ has odd order, and Frobenius preserves that lift. If an element projectively centralizes $s$, it sends $t$ to either $t$ or $-t$. The second possibility is excluded because $-t$ has even order. Thus the full projective centralizer is the image of the connected group
\(\mathrm{SO}(V_1)\times
       \prod_{\{\lambda,\lambda^{-1}\}}\mathrm{GL}(V_\lambda),\)
with its rational general-linear or unitary factors. If $s\ne1$, a nontrivial reciprocal eigenpacket gives a central torus whose centralizer is the proper rational Levi $L^*$. Thus the nontrivial parameter has the proper-Levi source needed below. The pure quartic odd-rank graph boundary does not arise from an odd-order parameter.

The source block is $c=\alpha_sB_0(J)$, where the odd-order central linear character $\alpha_s$ kills the actual derived points and every two-subgroup. The unipotent two-block description is given by \cite[Proposition 1.5.2(a)]{EnguehardJordanBlocks}. An actual defect group $D$ is a Sylow two-subgroup of $J$. The derived factors of the source have type $A$ and smaller type $D$. The latter use the principal-two-block system just constructed on the smaller rank. The toral character $\alpha_s$ may move and is transported with its whole family.

For $\ell=2$, the connected centralizer of the nontrivial odd parameter is the proper Levi just identified. Its corrected natural graph stabilizes the radical used in the double-arrow construction, and its source is the whole block $\alpha_sB_0(J)$. Apply Section~\ref{sec:D-proper-Levi} to this source. The wrapped field period and its central return require no averaging over the period, and the integer Euler and common-Hom transport remains on the whole block. The local finite defect is $\widehat D\simeq D$, while the upper ordinary block anchor uses \eqref{eq:D-Rickard-Morita-Hom-detection} without inverting $2$. Hence $R_D\Phi_cR^{-1}$ gives the natural-frame two-block relation for the usual $D_n,{}^2D_n$ covers and height-zero characters, including the fixed involution frame in rank four. The additional triality geometry outside the principal block is constructed below.

For $X=\operatorname{Spin}_8^+(q)$, use the triality-compatible regular embedding of \cite[Sections 7.5--7.6]{Feitdraft} and the auxiliary-root construction of \cite[Sections 6.98 and 6.136--6.137]{GMdraft}. The root-theoretic description is given in \cite[Propositions 3.3, 3.11 and 3.13]{BonnafeQuasiIsolatedElements}. Write $s=x+\Lambda$ for a semisimple parameter, with $\Lambda=\mathbb Z^4+\mathbb Z(1/2,1/2,1/2,1/2)$. The $D_4$ roots $\pm e_i\pm e_j$, together with $\pm2e_i$ and $(\pm1,\pm1,\pm1,\pm1)$, form the specified $F_4$ root datum. Its coroot lattice is $\Lambda$, and its Weyl group is $W(D_4)\rtimes S_3$. Set
\refstepcounter{equation}\label{eq:D4-F4-fixed-space}\(K_s=(W(D_4)\rtimes S_3)_s,
 \; E_s=(\mathbb Q^4)^{K_s}.\)
Here $K_s$ is the full extended stabilizer of $s$. The affine Weyl group $\Lambda\rtimes W(F_4)$ has no additional extended-center term, and its stabilizer at $x$ is generated by the affine reflections fixing $x$. Therefore $K_s$ is generated by the auxiliary root reflections whose roots take integral values on $x$.

Suppose $E_s\ne0$, and choose a generic integral cocharacter $\nu^*\in E_s$. Let $L^*$ centralize the torus generated by $\nu^*$. Each root of $C^\circ(s)$ has its reflection in $K_s$, so it vanishes on $\nu^*$ and $C^\circ(s)\leq L^*$. Each component of $C_{G^*}(s)$ has a representative in the torus normalizer whose Weyl element lies in $K_s$. That element fixes $\nu^*$ and has a representative in $L^*$. Any other representative differs by an element of the torus. Consequently the full centralizer satisfies $C_{G^*}(s)\leq L^*$, including its disconnected components.

For $a$ coprime to $|s|$, the stabilizers satisfy $K_{s^a}=K_s$. If Frobenius acts on the lattice as $qw$, rationality of $s$ makes $w$ normalize $K_s$. Thus $E_s$ and its centralizer $L^*$ are rational, although the chosen generic $\nu^*$ need not be Frobenius-fixed. Each corrected field-free ordinary graph actor lies in $K_s$, fixes $\nu^*$ and therefore preserves its parabolic radical. A combined actor restoring a coprime power normalizes $K_s$ and preserves $L^*$, while it may move the radical. The finite Euler construction uses whole-family parabolic comparison for this latter action.

The derived factors of a proper $D_4$ Levi have type $A$, so the actual-derived source assembly uses the type-$A$ systems of Sections~\ref{sec:linear}--\ref{sec:a-two-general}. The rank-two regular-center lattice retains the full $S_3$ kernel, and the cyclic field-degree quotient uses the same wrapped product. The wrapped product retains the source coefficients and actual $D$, and \eqref{eq:D-Rickard-Morita-Hom-detection} gives its ordinary block square. Their composition therefore gives the full-triality relation for $E_s\ne0$, every nondefining prime and every rational type. At prime $2$, the odd-parameter argument can further identify this Levi with $C(s)$. The full-containment argument above does not require odd order.

If $E_s=0$ in \eqref{eq:D4-F4-fixed-space}, the point $x$ is a vertex of the auxiliary closed alcove. The original simple roots are
\(e_2-e_3,\; e_3-e_4,\;2e_4,\; e_1-e_2-e_3-e_4,\)
the highest root has marks $(2,4,3,2)$. Besides $x_0=0$, its fixed vertices and $D_4$ labels are
\[
\begin{array}{c|c|c}
 x_1=(1/2,1/2,0,0)&2&I(2,2)\\
 x_2=(1/2,1/4,1/4,0)&4&Q(1,2)\\
 x_3=(1/2,1/6,1/6,1/6)&3&A_2\text{ cubic centralizer}\\
 x_4=(1/2,0,0,0)&2&I(1,3),\ U(4)\text{ triality orbit}.
\end{array}
\]
The middle column records the order of each parameter in $\mathbb Q^4/\Lambda$. These vertices come from the fixed affine root datum, and the labels describe the corresponding $D_4$ centralizer types.

Triality cycles the three classes represented at $x_4$. A coefficient automorphism fixes a parameter of order $2$, so it cannot compensate for a nontrivial three-cycle of those classes. The combined stabilizer of an individual character consequently has no diagram element of order $3$ there. Triality transport returns it to the natural involution frame with its center and defect. At prime $2$, the parameter must have odd order, leaving $x_0$ and, when $3\nmid q$, $x_3$. The first gives the principal block. The cubic two-block uses the separate whole-block construction below.
\end{proof}

\begin{proposition}
In the real-pair setting below, an odd-index relative extension and its prescribed normal-layer comparison determine matching real covering blocks. The resulting associated pair retains its mixed comparison and gives the ordinary block relation on every indicated intermediate layer.
\end{proposition}
\begin{proof}
The triality transfer uses the actual relative acting group of \cite[Proposition 2.4 and Corollary 2.5]{GMdraft}. Let $K\lhd\Pi$ and let $\vartheta\in\Irr(K)$ be real-valued and $\Pi$-invariant. A mixed group $\mathcal M$ acts on $\Pi$ and the coefficients, preserving $\vartheta$. Suppose $K\leq\Pi_0\leq\Pi$, the subgroup $\mathcal M_0$ normalizes $\Pi_0$, and both $d=\bigl(\lvert \Pi\rvert/\lvert \Pi_0\rvert\bigr)$ and $e=\bigl(\lvert \mathcal M\rvert/\lvert \mathcal M_0\rvert\bigr)$ are odd. Assume also that a real extension $\Theta_0$ to $\Pi_0$ is fixed by $\mathcal M_0$ and that the actions respect restriction and transfer. In the triality application $d,e\in\{1,3\}$, and the relative base is $\chi\otimes\psi^\vee$ after removal of its actual action kernel.

The Clifford obstruction of $\vartheta$ is two-torsion because $\vartheta$ is real. Its restriction to $\Pi_0/K$ vanishes by the extension $\Theta_0$, restriction followed by corestriction therefore kills its $d$-multiple. As $d$ is odd, the obstruction itself vanishes. Choose a full extension $H$ to $\Pi$, and write
\(H|_{\Pi_0}=\Theta_0\gamma,\;
 H^\kappa=H\lambda,\;
 \lambda|_{\Pi_0}=\gamma^{-2},\)
where $\kappa$ denotes complex conjugation. For $\Gamma=\operatorname{cor}\gamma$, character transfer gives $\lambda^d=\Gamma^{-2}$. Hence the quotient line $\beta=\Gamma^{-1}\lambda^{(1-d)/2}$ satisfies $\beta^2=\lambda$, and $H\beta$ is real-valued. The extension remains a representation of the actual group $\Pi$, retaining its triality cube, graph inversion, field commutator and inner return.

The real full extensions form a torsor under $T=\Hom(\Pi/K,\{\pm1\})$. Their restriction error relative to $\Theta_0$ is a sign line. Transfer corrects the $\mathcal M_0$ comparison simultaneously. Corestriction after restriction is the $d$-th power, which is the identity on $T$. Thus choose a real extension $H$ fixed by $\mathcal M_0$. For representatives $a_i$ of $\mathcal M/\mathcal M_0$, write $H^{a_i}=H\lambda_i$. The odd affine average is
\(\Theta=H\prod_i\lambda_i\)
This $\Theta$ is independent of the origin and the representatives and is fixed by $\mathcal M$. It is one extension tensored by a quotient line, so its degree is unchanged. Relative-extension extraction gives the common factor, full centralizer scalar and mixed functions on the whole inertia. The relative degree may be divisible by $3$.

At prime $2$, the following normalized-trace argument proves the ordinary block anchor for the real pair, a sign change on its natural restriction is block-trivial. At odd $\ell$, use the prescribed block-layer correction below because a sign can move a block. In both arguments the associated models carry the same comparison for complex conjugation, in addition to their $\mathcal H_\ell$ comparison.

For the ordinary comparison at $2$, let $N\lhd Y=NH$ and $M=N\cap H$. Suppose that real-valued height-zero characters $\chi\in\Irr(N)$ and $\psi\in\Irr(M)$ have associated models with a common factor, the full centralizer scalar and the same mixed comparison, including that for complex conjugation $\kappa$. Assume their blocks have the same actual defect $D$, the prescribed Brauer induction holds, $N_N(D)\leq M$ and $C_Y(D)\leq H$. Under these hypotheses, the same associated pair has the full ordinary block relation at $2$.

Use the normalized trace criterion of \cite[Lemma 1.3]{ChenHTriples}. Reality makes the common obstruction two-torsion, so a common cochain makes the factor sign-valued. For a trace-test element $x\in H$ of odd order, put $V=N\langle x\rangle$ and $I=M\langle x\rangle$. The criterion takes $D\in\operatorname{Syl}_2(C_N(x))$. The common factor is trivialized on the odd cyclic quotient $V/N\simeq I/M$, giving extensions $\widehat\chi,\widehat\psi$. Their $\kappa$ quotients are the same line $\mu$. Squaring is invertible on the odd cyclic line group, so its unique half-line makes both extensions real after tensoring by the same coefficient.

By \cite[Lemma 2.7]{RuhstorferSchaefferFryUnipotent}, each normalized extension lies in the unique real block covering its base real block. The block induction theorem \cite[Theorem B]{KoshitaniSpathInduced}, together with compatibility under $\kappa$, identifies these two real covering blocks under the prescribed induction. Undoing the common normalization gives the trace residue identity for the original pair. At prime $2$, these odd elements supply the required trace tests, so the criterion gives all ordinary intermediate groups and inverse-factor coefficients. The original $\mathcal H_2$ comparison is unchanged. This real-pair argument uses the common $\kappa$ comparison and the same actual defect $D$. For the cubic family, the following relative-group construction gives that comparison on the prescribed pair.
\end{proof}

\begin{proposition}
For the cubic vertex of split $D_4(q)$ with $3\nmid q$, the relative type-$A_2$ construction gives the common mixed pair and the ordinary block relation on the whole selected two-block. The same comparison descends through the central two-kernel and is compatible with full triality.
\end{proposition}
\begin{proof}
For odd $q$ with $3\nmid q$, the vertex $x_3$ is congruent modulo $\Lambda$ to $(0,-1/3,-1/3,-1/3)$. Its integral $D_4$ roots form $A_2$, and its auxiliary stabilizer is $W(A_2)\times W(A_2)$. The intersection with $W(D_4)$ permutes coordinates $2,3,4$. The stabilizer indices identify one $D_4$ geometric class with full diagram image $S_3$. Inversion is restored by $-1\in W(D_4)$, and connectedness gives one rational class for each $q$ prime to $3$. If $q\equiv t\pmod3$ with $t=\pm1$, its natural centralizer has factors $\mathrm{SO}_2^t$ and $\mathrm{GL}_3^t$, retaining the actual isogeny and shared torus.

The whole two-series source is $c=\alpha_sB_0(J)$ with $L^*=C(s)$. The whole-block equivalence gives the cubic two-block $b_3(q)$, with actual defect $D\in\operatorname{Syl}_2(J)$. Use the same global and local arrows to define
\(\Omega=R_D\Phi_cR^{-1},\; \Irr_0(b_3(q))\xrightarrow{\Omega}\Irr_0((b_3(q))_D).\)
Global parabolic independence in \cite[Theorem 1.3]{BonnafeDatRouquierII}, and its local normalizer version in \cite[Theorem 5.2]{RuhstorferJordan}, give covariance of these character maps under diagram, field and coefficient transport. The type-$A_2$ source is transported on its actual derived group and torus. The two parabolic-independence maps and the actual type-$A_2$ transport therefore give full-set equivariance of $\Omega$ at the character level. The associated mixed pair is given by the relative-group construction below.

For the additional $\kappa$ comparison, first remove the common odd toral twist $\alpha_s$. The height-zero principal $A_2$ source has two-primary toral colors and rational Specht, rotation and factor-permutation matrices. In its binary $2+1$ packet, the signed-split two-packet has equal colors, while the signed-unitary packet has central colors $\pm1$. On the odd field layer, use the common $\sigma_2$ normalization. It fixes two-primary roots and squares odd roots. The $\sigma_2$-fixed extension is unique on the odd cyclic line torsor. Since $\kappa$ commutes with $\sigma_2$, it carries that extension to the canonical extension of the conjugate label.

The remaining field-two and graph comparisons use the rational permutation and integer Euler models with their actual returns. Restore $\alpha_s$ on both ends through the common toral factor $(x,y)\mapsto\alpha_s(xy^{-1})$, complex conjugation sends it to the factor for $\alpha_s^{-1}$. Thus the natural-frame pair and the source family have the same $\kappa$ comparison in addition to their $\mathcal H_2$ comparison. The odd field normalization is shared throughout the family.

For a two-element $u$, the centralizer $C(su)$ lies in $C(s)$ and its simple factors have type $A$. The derived $A_2$ is simply connected. Its possible isogeny kernel has order dividing $3$, whereas the ambient isogeny kernel is two-primary. The unipotent Jordan labels are real uniform combinations, and rational Weyl inversion by $-1$ makes the corresponding ambient Deligne--Lusztig characters real. The type-$A$ centralizer argument of \cite[Section 7.6]{Feitdraft} therefore gives $\chi^\kappa=\chi$ throughout the height-zero primary series. The $\kappa$ covariance of $\Omega$ then gives $\psi^\kappa=\psi$ for the matched character on the actual normalizer.

If the combined stabilizer has no diagram element of order $3$, transport it to the natural frame. Otherwise triality permutes the three nontrivial characters of $Z(X)=C_2^2$, while coefficient automorphisms fix their sign values. Consequently the matched central character is trivial. Work on $S=X/Z(X)$ and its actual defect normalizer. Let $\Pi$ be the relative action image, with real base $\vartheta=\overline\chi\otimes\overline\psi^\vee$. The common natural centralizer scalar kills its action kernel. The natural $C_2$ relative subgroup and its mixed stabilizer have indices $1$ or $3$. The natural common $\kappa$ comparison supplies the real fixed extension $\Theta_0$, so odd-index transfer gives a full fixed real extension and the associated mixed pair, retaining the actual triality and field words.

Apply the real same-pair block upgrade to the resulting models. It supplies the ordinary relation with every upper coefficient while retaining the $\mathcal H_2$ functions. Pull back through the block Butterfly construction. Since $Z(X)$ is a central two-group contained in $D$, the quotient normalizer is $N_X(D)/Z(X)$. The real-pair upgrade therefore gives the cubic two-block triality relation for all $u$, including characters of even degree, on these same associated models. When $3\mid q$, the cubic prime-to-two parameter does not occur. Together with the generic and principal constructions above, this proves the two-block relation for the usual split-$D_4$ cover in full triality.
\end{proof}

\begin{proposition}
Let an odd-prime real matched pair have the full-set covariance, natural-frame block relation and common conjugation comparison stated below. Its normalizer-fixed Sylow anchors determine a mixed-fixed correction line on the full ramification group. Correcting the same local model gives the ordinary block relation with all coefficients and intermediate subgroups.
\end{proposition}
\begin{proof}
At odd $\ell$, a quotient sign may change a block, so the real relative extension needs an additional ordinary comparison. Assume a real matched pair with full-set covariance, its natural-frame block relation and an independently established common comparison for complex conjugation. Use the same relative groups $\Pi,\Pi_0$ and mixed groups $\mathcal M,\mathcal M_0$, with indices $1$ or $3$. Let $J$ be the effective diagram kernel, including the diagonal, field and centralizer layers. Its relative preimage $\Pi_J\leq\Pi_0$ is normal in both full acting groups.

The real extensions on $\Pi_J$ form a torsor under the sign lines. Those with the prescribed ordinary block relation form a nonempty coset $\mathcal C_J$ of a subgroup $T_b$. The natural extension supplies an element of the coset. The Dade ramification criterion in \cite[proof of Theorem 2.1, equations (2.4)--(2.8)]{TangFurtherAM} identifies the block-compatible prime-to-$\ell$ differences with the quotient lines trivial on the specified ramification subgroup. Its integral class-fiber identity supplies the converse with all coefficients. Thus $\mathcal C_J$ is stable under the ordinary and mixed actions. A common central sign cover first linearizes the factor while retaining its scalar.

Let $H$ be the full real fixed relative extension from odd-index transfer, and write $H|_{\Pi_0}=\Theta_0\gamma_0$. The sign line $\gamma_0$ records a possible block error on $J$. Its corestriction to $\Pi$, restricted to $\Pi_J$, is the product of its $1$ or $3$ conjugates. The error class in the exponent-two quotient by $T_b$ is invariant, so this odd product has the same error class. Correcting $H$ by the inverse corestriction makes it block-compatible on $J$ while preserving $\mathcal M_0$-invariance. Its odd affine average over $\mathcal M/\mathcal M_0$ remains in $\mathcal C_J$, and the full fixed real extension retains the prescribed $J$ anchors.

The remaining quotient is a subgroup of $S_3$. Apply \cite[Lemma 2.3 and Corollary 2.2]{TangFurtherAM} to the fixed normal layer. A sign correction is fixed by the coefficient and graph actions. For a quotient $C_3$ at $\ell=3$, the prime-to-$\ell$ correction is trivial. For $C_3$ at $\ell\ne3$, the common relative $\kappa$ comparison sends a valid correcting line $\delta$ to $\delta^{-1}$, and both give the same ordinary relation. Cyclic prime-to-$\ell$ uniqueness makes their ratio $\delta^2$ trivial on the Dade ramification group, since $\delta$ has order dividing $3$, its restriction there is also trivial. The class-fiber criterion then permits the correction $1$. The resulting transfer retains the normal-layer block identities, coefficient degrees and actual returns, for the common $\kappa$-compatible pair just described.

For a correction that also applies to nonreal labels, suppose the same matched pair has the central and mixed relation in $Y=NH$, with $M=N\cap H$, common actual defect $D$, prescribed Brauer induction and $C_Y(D)\leq H$. Put $C=C_Y(N)$ and $F=Y/(NC)$. The complete mixed stabilizer acts on $F$. Assume a full fixed relative extension $\Theta$. For each Sylow subgroup $F_v$, also assume an ordinary-compatible extension $\Theta_v$ of the same pair, fixed by its full mixed normalizer. All these extensions refer to the same prescribed character fibres. The following correction argument compares their quotient lines on that common fibre.

Linearize on the common finite scalar cover. On the Dade ramification subgroup, \cite[Theorem C]{KoshitaniSpathInduced} and cyclic prime-to-$\ell$ uniqueness give a canonical error line
\(\tau\in\operatorname{Lin}_{\ell'}(R),\;
 R=Y[B]/(NC)\lhd F.\)
The line kills the entire centralizer scalar kernel and is fixed by the mixed stabilizer. The actual difference between $\Theta_v$ and $\Theta|_{F_v}$ gives a line whose prime-to-$\ell$ part $\beta_v$ is mixed-normalizer-fixed and satisfies
\(\beta_v|_{R\cap F_v}=\tau|_{R\cap F_v}.\)
By the Mackey formula and normality of $R$,
\((\operatorname{cor}_{F_v}^{F}\beta_v)|_R
        =\tau^{\bigl(\lvert F\rvert/\lvert F_v\rvert\bigr)}.\)
Choose integers $n_v$ with $\sum_v n_v\bigl(\lvert F\rvert/\lvert F_v\rvert\bigr)=1$ and put
\refstepcounter{equation}\label{eq:D-triality-Sylow-correction}\(\delta=\prod_v(\operatorname{cor}_{F_v}^{F}\beta_v)^{n_v}.\)
Then $\delta|_R=\tau$. For a combined actor, each $F_v$ is carried to a conjugate Sylow subgroup. The mixed-normalizer invariance of $\beta_v$ and naturality of corestriction show that each corestricted line is fixed. Hence $\delta$ is fixed by the full combined stabilizer and extends the specified error line.

Replace the local associated model $Q$ by $\delta Q$. The base characters, factor and full centralizer scalar remain unchanged, and mixed invariance retains the comparison function. On the ramification subgroup, the corrected extension has the prescribed block up to a block-trivial $\ell$-power line. The integral Dade class-fiber argument propagates this equality to the intermediate groups and inverse-factor coefficients. Descending the common cover with the same central character gives the stated Sylow-layer correction, including nonreal pairs and nonabelian outer inertia whenever the Sylow extensions specified above have been constructed. The applications below construct these extensions in the same fixed fibres before applying the correction.
\end{proof}

\begin{proposition}
Let $S$ be centreless and perfect with nontrivial cyclic Sylow $\ell$-subgroup $P$, $\ell$ odd, and assume $N_S(P[\ell])=N_S(P)=M$. The rooted Rouquier pairing and relative model specified below admit matching ordinary Sylow anchors and the full mixed block relation, including nonreal labels and noncyclic outer inertia.
\end{proposition}
\begin{proof}
\label{sec:D-cyclic-Sylow-pair}
Let $S$ be centerless and perfect, with a nontrivial cyclic Sylow $\ell$-subgroup $P$ for odd $\ell$. Assume
\refstepcounter{equation}\label{eq:D-cyclic-Sylow-normalizer}\(N_S(P[\ell])=N_S(P)=M.\)
Use the rooted Rouquier map of \cite[Proposition 2.9]{GMdraft}, together with its automorphism and $\mathcal H_\ell$ set covariance and relative model. The ordinary anchor below is for that same correspondence.

First, every positive-defect block has full defect $P$. Perfectness and the cyclic Sylow argument give $[P,M]=P$. Put $C_0=C_S(P[\ell])$. By \eqref{eq:D-cyclic-Sylow-normalizer}, $P\lhd C_0$ and $C_0/P$ is an $\ell'$-group. The automorphisms of cyclic $P$ fixing $P[\ell]$ form an $\ell$-group, so the action of $C_0/P$ on $P$ is trivial. Hence $C_S(P[\ell])=C_S(P)$. For a nontrivial block defect $D\leq P$, the group $C_S(D)$ lies between these equal centralizers. Its block in a maximal Brauer pair has defect $Z(D)=D$, while the central $\ell$-subgroup $P$ is contained in every defect group of $C_S(P)$. Thus $D=P$. Cyclic block characters have height zero, and defect-zero blocks use the identity at $N_S(1)=S$.

Fix the actual relative acting group $\Pi$ for a matched pair $\chi,\psi$, with ordinary outer inertia quotient $E$. For a prime-to-$\ell$ subgroup $E_0\leq E$, use the full block family on the permutation lattice $\mathcal O S$, cut by the paired global and Brauer-correspondent idempotents. In each block the unique nonprojective Green type has vertex $\Delta P$ and multiplicity $1$. Select the sum of these types in the invariant endomorphism algebra, first over $\mathbb F_\ell$ and then lift it. Since $|E_0|$ is prime to $\ell$, its genuine projective cover restricts to the base projective cover.

Select the projective left term by the rooted-tree types of \cite[Theorem 1.10, proof in Section 7]{KessarLinckelmann}. Use the exceptional root, or the invariant tree-center choice when its multiplicity is $1$, and the corresponding root-distance subsets of projective tops. Restriction of the actual projective-cover map to these summands gives the differential $V\to U$ of the rooted Rouquier complex. The integral projective and permutation lifts retain this differential.

The selected semisimple idempotents have invariant lifts unique up to conjugacy by $1+$radical. Therefore the module classes of the Green term, projective cover and selected top types are preserved by the full mixed normalizer of $E_0$, and their Euler character is fixed. The differential is a genuine chain map for the specified $E_0$ action. On the matched base isotypic component, its cohomology is one-dimensional in its signed degree. This supplies the corresponding mixed-normalizer-fixed relative extension.

The prime-to-$\ell$ upper Rickard construction of \cite[Theorem 1.7 and Remark 1.8]{RuhstorferJordan} preserves restriction and induction. The projective term and the Green complement have zero $\Delta P$ Brauer image. Thus the same upper complex has the multiplication and permutation Brauer model of $\mathcal O S$ at $P$. The local group is the actual $N_{Y_0}(P)$, so its centralizer agrees with the global one there. The Harris--Knorr square of \cite[Remark 1.21]{RuhstorferJordan} identifies the upper block map with Brauer induction. Its one-dimensional Euler-isotypic action is the relative extension above, giving the ordinary anchor on the same pair and its prime-to-$\ell$ intermediate groups and coefficients.

On the outer Sylow $\ell$ layer, retain the $\ell$-part of the field action. The base degrees $\chi(1)$ and $\psi(1)$ are prime to $\ell$. Perfectness gives $\det\chi=1$, while $[P,M]=P$ makes $\det\psi$ trivial on $P$ and therefore of prime-to-$\ell$ order. The canonical determinantal extension theorem gives their unique extensions with prime-to-$\ell$ determinants on this layer, uniqueness fixes them under the full mixed normalizer. Each base block has a unique cover in a normal $\ell$-extension. The actual defect-centralizer containment and \cite[Theorem B]{KoshitaniSpathInduced} identify the block induction, including the intermediate $\ell$-subgroups and their coefficients.

Together with the prime-to-$\ell$ construction, these are the normalizer-fixed Sylow anchors required by \eqref{eq:D-triality-Sylow-correction}. The full relative extension of the rooted map and its actual local differences determine the fixed line $\delta$. Correcting the local model by $\delta$ gives the ordinary and mixed cyclic-Sylow relation for the same rooted correspondence. It retains $P,M$, the full scalar and arbitrary ordinary coefficients, including nonreal labels and noncyclic outer inertia.
\end{proof}

\begin{lemma}\label{lem:D4-cubic-signed-periods}
For the cubic parameter in split $D_4(q)$, suppose $3\nmid q$, $\ell\ne3$, $q\equiv t\pmod3$ with $t=\pm1$, and $h=\operatorname{ord}_\ell(tq)$. The indicated $h=1,2,3$ sources have the stated defects, and their triality comparison uses the real transfer for $h=1,2$ and the cyclic-Sylow system for $h=3$.
\end{lemma}
\begin{proof}
For the cubic parameter, suppose $3\nmid q$ and choose $t=\pm1$ with $q\equiv t\pmod3$. The actual centralizer Levi has natural factors $\mathrm{SO}_2^t,\mathrm{GL}_3^t$ and order
\(|J|=q^3(q-t)^2(q^2-1)(q^3-t).\)
Retain the full shared-center and rational-isogeny frame, and put $h=\operatorname{ord}_\ell(tq)$. The parameter $s$ has order $3$ and is prime to $\ell$, so $\ell\ne3$. The rank-three core and weight formula gives one positive-defect source block for each $h\in\{1,2,3\}$. At $h=1$, its defect is $C_{\ell^a}^4$ with $a=v_\ell(q-t)$, and is an ambient Sylow subgroup. At $h=2$, the weight-one block has cyclic defect $C_{\ell^a}$ with $a=v_\ell(q+t)$. The middle unipotent label is a separate defect-zero block. This cyclic defect need not be ambient Sylow. At $h=3$, the weight-one block has cyclic ambient Sylow defect. No positive-defect source block occurs for the other signed periods. The unipotent degrees $1,q(q+t),q^3$ give the stated defect-zero middle label at $h=2$. The whole-block equivalence transports the source statements to all commuting primary parameters with their actual defects.

For the positive blocks at $h=1,2$, use $R_D\Phi_cR^{-1}$ on the whole series, parabolic independence supplies the full-set graph covariance. To establish the additional $\kappa$ comparison on this pair, use the following explicit coefficient models. After removing $\alpha_s$, the relative coefficients at $h=1$ are rational Specht characters of Young subgroups of $S_3$, and those at $h=2$ are the two signs of $C_2$. The toral colors are $\ell$-power roots, and the same Heisenberg or quadratic magic Gauss factor transports their inverses on both ends. Any nonreal core or field normalization occurs with the same quotient line in the relative Hom. Restoring $\alpha_s$ transports it to $\alpha_s^{-1}$ simultaneously. The integer Euler comparison therefore gives the natural pair compatibility for $\langle\mathcal H_\ell,\kappa\rangle$. The nonreal $C_3$ labels at $h=3$ require the cyclic-Sylow construction instead.

For every $u$, the connected centralizers in the derived $A_2$ Levi have type-$A$ factors. The ambient two-isogeny does not kill the possible order-three fundamental kernel. The rational inversion and uniform Jordan argument for the cubic two-block make the global character $\chi$ real. The $\kappa$ covariance above then makes its actual local partner real. If diagram order $3$ occurs, the central character is trivial and the exact quotient is $X/Z(X)$. The odd-prime real transfer applies with its normal diagram-kernel anchor, retaining the actual cyclic defect at $h=2$ even when it is not ambient Sylow. Since both partners are real and the diagram-kernel block identity is fixed, this transfer gives the full-triality relation for $h=1,2$. The branch $h=3$ lies in $d=3,6$ and uses the rooted cyclic-Sylow correspondence, including its nonreal local labels. The remaining branches have defect zero, throughout, $3\nmid q$ and $\ell\ne3$ remain part of the parameter conditions.
\end{proof}

\begin{lemma}\label{lem:D4-real-triality-sylow-layers}
Let $S=P\Omega_8^+(q)$ and retain a full-set block and defect correspondence with real matched characters, common actual defect and the stated natural-frame relations. The Sylow-layer relative extensions combine to a full mixed-fixed correction with the indicated ordinary intermediate and coefficient relations.
\end{lemma}
\begin{proof}
For the remaining real triality pairs, use a Sylow-layer construction. Let $S=P\Omega_8^+(q)$ and take a full-set block and defect correspondence with real matched $\chi,\psi$, common actual defect $D$ and the natural-frame full relations. Let $E$ be their actual outer inertia. If $E_v$ is an outer Sylow subgroup with $v\ne3$, its diagram image lies in a natural $C_2$. The natural ordinary-compatible extensions form a nonempty coset $\mathcal B_v$ in the torsor of $\operatorname{Lin}(E_v)$. Its translation subgroup is the kernel of the Dade error restriction criterion. The full mixed normalizer contains the natural mixed normalizer with index $m\in\{1,3\}$ and preserves this coset.

Write its $m$ translates as $\Theta_i=\Theta_0\lambda_i$. Since $\operatorname{Lin}(E_v)$ is a $v$-group, take $k$ with $km\equiv1$ modulo its exponent. Then
\(\Theta_v=\Theta_0\left(\prod_i\lambda_i\right)^k\)
is the invariant affine average. It is independent of the origin and representatives, and lies in $\mathcal B_v$ because that coset is stable under the mixed normalizer. Thus $\Theta_v$ retains ordinary compatibility and is fixed by the full mixed normalizer of the actual Sylow layer. The same averaging step permits nonreal pairs when $v\ne3$.

Every outer three-subgroup embeds in $C_3\times C_{f,3}$ and is odd abelian. For real matched characters $\chi,\psi$, the unique real extensions of \cite[Lemma 2.6]{RuhstorferSchaefferFryUnipotent} give the relative extension on that layer. In each intermediate odd abelian quotient, their blocks are the unique real covering blocks. The induction theorem \cite[Theorem B]{KoshitaniSpathInduced} and conjugation compatibility pair these covers, while common quotient-line tensoring retains the ordinary coefficients. Uniqueness fixes the real extension under the full mixed normalizer. This choice uses complex conjugation $\kappa$ without requiring $\kappa\in\mathcal H_\ell$.

The virtual B\'ezout extraction of \cite[Proposition 2.4 and Corollary 2.5]{GMdraft} combines the Sylow relative extensions using integers with $\sum n_v\bigl(\lvert E\rvert/\lvert E_v\rvert\bigr)=1$. It gives a full mixed-fixed extension of the same base relative character. The actual local difference lines then supply \eqref{eq:D-triality-Sylow-correction}, giving the ordinary relation on the same mixed pair with its centralizer scalars and upper coefficients. The three-layer construction above assumes that $\chi$ and $\psi$ are real. The nonreal fourth-period labels instead use the $\mathbb Q(i)$ matrices and their ordinary anchors constructed in \eqref{eq:D4-fourth-period-triality-matrices} below.
\end{proof}

\begin{proposition}
For split $D_4$ at periods $3$ and $6$, the cyclic Sylow correspondence and the associated proper source systems retain their actual Brauer roots under triality. The real-layer relative extensions combine with their natural-frame anchors on the same paired models. The resulting correction preserves all ordinary coefficients.
\end{proposition}
\begin{proof}
For $d=\operatorname{ord}_\ell(q)\in\{3,6\}$ in $D_4$, only the fundamental degree $6$ among $2,4,4,6$ is divisible by $d$. Thus $P$ is cyclic and $\ell\geq7$. The torus calculation of \cite[Lemma 2.11]{GMdraft} gives \eqref{eq:D-cyclic-Sylow-normalizer} and the corresponding centralizer equality. The root argument also applies on $S=X/Z(X)$, where the odd Sylow subgroup maps isomorphically to its image. In the trivial central-character corner, the integral Green and Rouquier complex is the quotient complex, so the preceding construction supplies the full-triality comparison on those fibers.

The nontrivial central characters of $X$ are permuted by graph order $3$, and coefficient action fixes their sign values. Their mixed stabilizers therefore return to the natural frame, transport the constructed pair and its actual defect through the triality orbit. In the central quotient, the normalizer is $N_X(P)/Z(X)$, since $P$ is the unique $\ell$-Sylow subgroup of $PZ(X)$.

The isolated $I(2,2)$ and $Q(1,2)$ packets have defect zero in these periods. For $I(2,2)$, the connected factors are $A_1^4$ with component group $V_4$, whose rational permutations are the identity or double transpositions. Their nondefining order factors come from $q^2-1$ and $q^4-1$, together with two-primary corrections. For $Q(1,2)$, the $A_1$ factor and rank-three torus have two-power finite lattice action of order at most $4$, so only the first, second and fourth cyclotomic factors occur. Neither centralizer has an $\ell$-part when $d=3$ or $6$. The Jordan degree formula gives full ambient $\ell$-part for every character in these packets, hence defect zero and the identity correspondence. In even characteristic the parameters of order $2$ and $4$ do not occur. The cyclic-defect construction applies to the remaining positive blocks, including the unipotent and cubic third-period branches.

Lemma~\ref{lem:D4-cubic-signed-periods} gives the cubic branches with their actual defects, and Lemma~\ref{lem:D4-real-triality-sylow-layers} gives the real Sylow-layer correction.
\end{proof}

\begin{proposition}
The $I(2,2)$ and rational $Q(1,2)$ terminal packets described below have full triality source correspondences with the same ordinary block anchors. Their constructions retain rational and toral defects, complete primary colours and the actual three-factor permutation action.
\end{proposition}
\begin{proof}
The isolated families $I(2,2)$ and $Q(1,2)$ have component group $V_4$, with rational packets indexed by $v\in V_4$. Triality fixes $v=1$ and cycles the other three labels. Coefficient action fixes the order-two $I$ parameter. On the order-four $Q$ parameter, its action is either the identity or inversion. The central Weyl inversion restores the latter and acts trivially on the component datum. Thus Galois action does not cycle the three packets with $v\ne1$. Their combined stabilizers have no graph element of order $3$ and use the natural-frame construction after triality transport, with their primary labels and ordinary coefficients.

For $v=1$, the $I$ connected finite factors are $A_1(q)^4$. The odd part of the $Q$ centralizer has order factors
\((q^2-1)(q-t)^3,\; t=\eta_q(-1).\)
Neither centralizer contains the fourth cyclotomic factor. Thus their blocks have defect zero at $d=4$, as they do at the periods $3,6$ treated above. The remaining positive-defect packets have $d=1,2$. The construction retains each whole packet and its commuting primary elements. In even characteristic the parameters of order $2$ and $4$ do not occur.

In the packet $v=1$ of $I(2,2)$, the four orthogonal-root coordinates have a basis determinant that is a power of $2$. They therefore give four independent odd toral defect coordinates. The complete source inertia has
\(W_s=C_2^4\rtimes V_4,\)
where $V_4$ acts by double transpositions. The Tits and crossing calculations in \cite[Section 6.112]{GMdraft} give scalar $1$ on all four reflection squares and the $V_4$ products of the quadratic source. After removing this common real quadratic factor, the remaining local model is the appropriate central corner of
\((C_{\ell^a}\rtimes C_2)^4\rtimes V_4.\)
Each dihedral factor has real characters. For four complete labels, their stabilizer in $V_4$ genuinely extends their tensor by positional permutations, and its remaining irreducible coefficients are signs. Tensor, Clifford and actual Fong induction therefore give real matched local characters for every toral color. At $\ell=3$, the block defect still has toral rank four, although the ambient Sylow subgroup has an additional factor of $3$. The Fong index may be divisible by $3$ and is retained.

On the required simple quotient, global characters are real by \cite[Theorem 3.1(8)]{TaylorVinrootOrthogonalIndicators}. The full-set map uses the same four complete rank-one labels and $V_4$ Clifford label as the natural map. Triality transports the four-factor root frame through the actual tensor-place operators, while field and coefficient actions use the same labels and incidence matrices. The actual tensor-place and incidence matrices therefore give covariance of the whole-block map with its real local partners and actual normalizer. The preceding Sylow-inertia construction then supplies the stated ordinary and mixed pair for $I(2,2)$, including the nonmaximal defects at $3$.

For $Q(1,2)$ with $v=1$ and $\ell\mid q-t$, the defect has toral rank four. Its torus inertia is $W_s=\langle s_\mu\rangle\times V_4\simeq C_2^3$. The stabilizer of each primary color is a subgroup of $W_s$, so its relative coefficients are real signs. The actual squares of $m_i,m_\mu$ in \cite[Section 6.117]{GMdraft} have scalar $1$ on the quartic source, and the odd toral colors are trivial on the same two-returns. Central Weyl inversion sends each torus color to its inverse and preserves the sign coefficients, with trivial Tits commutator scalar. Local Clifford induction identifies complex conjugation with this inner inversion transport, giving real local characters.

For $\ell\mid q+t$, the defect $D$ is cyclic in the $A_1(\mu)$ direction. The other three $A_1$ factors form the specified defect-zero core, using the real quadratic principal or cuspidal projective-linear parent $\pi$ of \cite[Section 6.116]{GMdraft}. The degree of $\pi$ contains the required $q+t$ part. Complex conjugation multiplies each $J_i$ by the same sign, so it fixes the four idempotents of their even products. The selected core constituents of $\pi^{\otimes3}$ are consequently real. The $\mu$ reflection centralizes those derived factors and has source scalar $1$ at $h_\mu(-1)$, giving the identity core intertwiner. The active cyclic source has its real dihedral model. The shared-center corner and Fong induction then give real partners on the actual $N_X(D)$, with $D$ retained as the block defect.

Full-set covariance uses the three-factor permutation on $\pi^{\otimes3}$, with $J_I\mapsto J_{\gamma I}$ on the even-product algebra and the $\mu$ factor fixed. The natural source retains its colors, moving-parent inductions and field and Spin returns. Global realness on $S$ follows from \cite{TaylorVinrootOrthogonalIndicators}. If graph order $3$ occurs, the central character is trivial and the exact quotient normalizer is $N_X(D)/Z(X)$. Otherwise use triality transport to the natural frame. Apply the preceding Sylow-inertia construction to this full-set map and its real partners. It gives the $Q(1,2)$ ordinary and mixed relation for the rational packets, cyclic and toral defects, and full primary series.
\end{proof}

\begin{proposition}
For split $D_4$ at periods $1$ and $2$, the marked unipotent core-weight construction gives the principal positive-defect system and its full triality comparison. It retains the permutation three-group when $\ell=3$, the actual source field and the full ordinary coefficient family.
\end{proposition}
\begin{proof}
Let $d\in\{1,2\}$ and let $\ell$ be odd and nondefining, with $q$ arbitrary. The signed core classification and the split-rank-four calculation of \cite[Lemma 9.3]{TangFurtherAM} leave cuspidal residual ranks $0,1,4$. The rational sign of the rank-one core is incompatible with the split ambient form. A rank-four source with no moving coordinate has central defect and trivial odd central part, so it has defect zero. Thus the positive unipotent block is the principal block of the full rank-four toral source, with actual ambient Sylow defect $D$. For $\ell\geq5$, this defect is abelian toral of rank four. For $\ell=3$, it also contains the permutation three-group and need not be abelian.

The whole map of \cite[Theorem 6.1 and Section 6]{GMdraft} restricts to this principal packet and actual normalizer, retaining the trivial odd-torus idempotent and complete $(\lambda,u,\eta)$ labels. For a global character $\chi$ with primary parameter $u=1$, the classical unipotent character is rational. If $u\ne1$, its unique odd orthogonal lift has no negative-one space and has connected centralizer. The residual $D$-rank is at most three, so its factors have type $A$, using $D_3=A_3$ and $D_2=A_1^2$. The uniform Jordan expression has rational coefficients and toral values in $\ell$-power roots. Hence
\(\mathbb Q(\chi)\subseteq\mathbb Q(\mu_{\ell^a})\)
for a suitable $a$, and the real simple quotient makes $\chi$ real-valued.

For $\ell\geq5$, the local principal corner kills $T_{\ell'}$ and the Tits two-cocycle becomes trivial there. The resulting model is $D\rtimes W(D_4)$. The connected odd-parameter stabilizers have rational type-$A/D$ Specht and signed-permutation coefficient models, so genuine color extension and induction give $\mathbb Q(\psi)\subseteq\mathbb Q(\mu_{\ell^a})$. At $\ell=3$, the toral base is characteristic in the actual nonabelian $D$. The Weyl normalizer of its permutation Sylow is $C_2\times S_3$, with quotient $C_2^2$ by that Sylow subgroup. Height-zero local characters cover linear constituents of $D$ with three-power values. The two-complement coefficients are signs, and the principal toral corner kills the Tits two-returns. Thus the same field containment holds for $\psi$ at the actual normalizer.

Choose $\sigma_{\rm ram}\in\mathcal H_\ell$ to invert $\ell$-power roots and fix prime-to-$\ell$ roots. The field containments for $\chi$ and $\psi$ make its action on both characters equal to complex conjugation. Since $\chi$ is real, the $\mathcal H_\ell$-equivariance of the whole map gives $\psi^{\sigma_{\rm ram}}=\psi$. Hence $\psi$ is real. The real Sylow-inertia construction then supplies the stated triality relation with ordinary coefficients, including nonabelian $3$-defect. The same central quotient and actual normalizer are retained, and defect-zero blocks use the identity.
\end{proof}

\begin{proposition}
At period $4$, the positive-defect unipotent block has the actual torus source with relative group $G(4,2,2)$. Its real primary colours and the two nonreal $\mathbb Q(i)$ zero-colour labels have the explicit common triality matrices and ordinary anchors below. Together they give the full ordinary and mixed block relation at the actual normalizer.
\end{proposition}
\begin{proof}
Let $d=4$. The full fourth-cyclotomic torus has two negative two-cycles and relative group $W=G(4,2,2)$ of order $2^4$. A weight-one unipotent source would have residual ${}^2D_2(q)=\mathrm{SL}_2(q^2)$, because the active negative two-cycle has minus type. Its two unipotent labels occur in the nonsplit-torus induction $1-\mathrm{St}$ and are not fourth-cuspidal. Hence the positive unipotent block is the principal full-source block, with abelian toral Sylow defect $D$ and actual normalizer $N_X(D)=N_X(T)$. The other unipotent blocks have defect zero. The local principal corner kills $T_{\ell'}$ and has model $D\rtimes W$.

Use the actual matrices of \cite[Lemma 9.4]{TangFurtherAM}, namely
\(X_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\;
 Z_0=\operatorname{diag}(1,-1),\;
 W=\langle iI,X_0,Z_0\rangle.\)
The determinant norms between distinct reflection lines, and those of $w-I$ for the other nonidentity elements of $W$, are powers of $2$. They are units for $\ell\geq5$, so a nonzero color of any valuation has stabilizer $1$ or $C_2$. Its little coefficients are real, and the central element $-I$ sends the color to its inverse while preserving them. The induced local characters are therefore real, and the preceding real-pair construction applies to these colors.

At zero color, $W$ has eight real linear labels and two degree-two labels $\eta,\overline\eta$. The central element $iI$ acts on the latter by the scalars $i$ and $-i$. Retain their nonreal matrices and put
\refstepcounter{equation}\label{eq:D4-fourth-period-triality-matrices}\(P_0=\operatorname{diag}(1,i),\;
 H_0=\frac{1+i}{2}\begin{pmatrix}1&1\\1&-1\end{pmatrix}.\)
Their group $\mathcal R=\langle P_0,H_0\rangle$ has order $2^5\cdot3$ and quotient $\mathcal R/W\simeq S_3$. The matrices satisfy
\(P_0^2=Z_0,\; H_0^2=iI,\;
 H_0Z_0H_0^{-1}=X_0,\;(H_0P_0)^3=-I.\)
Thus $-H_0P_0$ is the specified order-three lift. Both labels genuinely extend through these $\mathbb Q(i)$ matrices, retaining the actual square and cube words separately for $\eta$ and $\overline\eta$.

In the prime-field Tits frame, the field acts trivially on $W$, while its finite return retains the order-four torus twist and the two-words. On an outer field quotient $C_{3^a}$, these return scalars lie in $\mu_4$. Raising to $3^a$ is an automorphism of $\mu_4$, so a unique scalar $\beta\in\mu_4$ realizes the prescribed return on the $\mathbb Q(i)$ module. This scalar commutes with the matrices in \eqref{eq:D4-fourth-period-triality-matrices}. A compensated field--graph generator uses $\beta$ times its actual graph lift and retains the commutator words.

After this normalization, the pure-field principal corner has model $D\rtimes(W\times C_{3^a})$, with the field factor acting on $D$ by its actual scalar action. Its field-centralizing kernel $K$ is central of odd order. Modulo $K$, the normal Sylow subgroup $D$ is self-centralizing and there is one block. The normalized $\mathbb Q(i)$ extension kills $K$ and lies in the local principal cover. Its global zero-color partner is rational and has a unique real, hence rational, extension on the odd field layer. The unique real covering-block argument and \cite[Theorem B]{KoshitaniSpathInduced} identify these field-layer blocks, giving the ordinary anchor for the specified field operator.

For the full outer three-inertia, choose $\sigma_3$ to invert three-power roots and fix prime-to-three roots. This automorphism is used to normalize extensions. It is not assumed to belong to $\mathcal H_\ell$. It fixes the base fields $\mathbb Q$ and $\mathbb Q(i)$, while inverting the three-primary Clifford obstruction, so that obstruction is zero. Squaring on the three-power quotient-line group gives a unique $\sigma_3$-fixed extension. The matrix extension above is this canonical source extension. Since $\sigma_3$ commutes with group and coefficient transport, uniqueness gives full mixed-normalizer invariance and identifies its pure-field restriction with the anchored extension.

The pure-field subgroup $J_3$ is normal in $E_3\leq C_f\times C_3$, with graph quotient of order at most $3$. Apply \cite[Corollary 2.2]{TangFurtherAM} while keeping the $J_3$ blocks fixed. The canonical Dade error is trivial on its intersection with $J_3$. If its ramification image in the graph quotient is trivial, no graph correction is needed. If the image is $C_3$, the error has a unique extension as a graph line. Its mixed invariance fixes that line. Thus the ordinary and mixed Sylow-three pair is obtained for both nonreal labels without assuming that $\mathcal H_\ell$ fixes every third root. The other outer Sylow layers use the affine average above. Virtual extraction and \eqref{eq:D-triality-Sylow-correction} then give the relation on the same labels with their ordinary coefficients and actual field returns.

The full-set map is the complete-color unipotent source map of \cite{GMdraft}, with the matrix extension of \cite{TangFurtherAM}. Combine the two $\mathbb Q(i)$ models above with the real-colour systems. Their specified ordinary anchors and common mixed matrices give the fourth-period unipotent triality relation. Where graph order $3$ is present, the central character is trivial and the exact quotient normalizer is $N_X(D)/Z(X)$.

The nonvertex fixed-space construction, the transported $I(1,3)/U(4)$ orbit, the cubic family, the cyclic blocks at periods $3,6$, and the $I(2,2)$, $Q(1,2)$ and unipotent terminals cover the remaining primary parameters, each with its ordinary block identity on the same mixed pair. Together with the defining-characteristic and two-block constructions, they prove the assertion for the usual split $D_4$ covers and required simple central quotients. The higher-rank $D/{}^2D$ and natural twisted rank-four frames use the preceding constructions. The exceptional small universal cover is treated in Proposition~\ref{prop:even-orthogonal-exceptional}, and ${}^3D_4$ has a separate nondefining-characteristic construction below.
\end{proof}

\begin{lemma}\label{lem:D-usual-odd-natural-frame}
For odd $q$ and odd nondefining $\ell$, the usual type-$D$ cover has the indicated ordinary and mixed source systems in the natural graph frame, for the nonterminal and $I,Q,U$ terminal parameters. The rank induction retains the actual defect normalizer, coefficient fibers and stated central data, full rank-four triality is treated separately.
\end{lemma}
\begin{proof}
Suppose that $q$ and the nondefining prime $\ell$ are odd.
First work in the natural graph frame and induct on the
semisimple rank. The unipotent terminal is the whole-block
construction in Section~\ref{sec:D-unipotent}. The remaining
terminal configurations are $I$, $Q$ and $U$, with the rational
forms specified in Sections~\ref{sec:D-rational-I}--\ref{sec:D-rational-Q}.
For separately rational $I$, the common Gauss and field line
\eqref{eq:D-I-common-field-line}, the whole-primary height formula
\eqref{eq:D-I-primary-height}, and the even- and odd-field
corrections \eqref{eq:D-I-even-field-root-bound} and
\eqref{eq:D-I-odd-fixed-quotient} give all ordinary layers on
the original mixed pair. Equal cores, unequal labels and
primitive degenerate constituents use their retained matrix
corners, so none is removed by the rank induction.

For exchanged $I$, the nonlinear color source retains the
actual return \eqref{eq:D-exchanged-primary-field-word} and
uses its full Fong corner. The even-period roots are handled by
\eqref{eq:D-exchanged-four-fixed-roots}. For odd period the
positive ordinary Levi and the induced-function operator prove
\eqref{eq:D-exchanged-positive-raw-coefficient}.
The all-primary identity
\eqref{eq:D-exchanged-positive-allu-paths} uses that same
operator. Its canonical-column coefficient is an $\ell$-adic
unit by the height-zero formula, and the centralizer-rank
argument fixes the covering block. The odd and positive layers
therefore have a common origin. Their remaining correction is
trivial on the prescribed normal layer and has exponent dividing
$\ell-1$, so it preserves the mixed comparison.

For $Q$, the four-period construction retains its genuine
component arrow \eqref{eq:D-Q-four-genuine-arrow}. Odd $A$-periods
use the flag factorization
\eqref{eq:D-Q-pointwise-flag-factorization} and the actual
normalizer intersection \eqref{eq:D-Q-oddA-normalizer-intersection}.
Even $A$-periods retain the corrected field operator
\eqref{eq:D-Q-evenA-correct-field}, its unitary return, and the
two-color ordinary Levi. The operator comparison proving
\eqref{eq:D-Q-evenA-positive-nonzero} and the primary transitivity
\eqref{eq:D-Q-evenA-u-positive-paths} give the same prescribed
cover. In the separately rational form, use the actual Norm Levi
\eqref{eq:D-Q-yzero-norm-Levi}. A free block orbit descends by
\eqref{eq:D-Q-free-norm-upper}. The nonfree orbit retains the
cyclic source and its exact inertia. The rational-only Levi and
the prescribed split or unitary normalizer extension retain,
respectively, \eqref{eq:D-Q-deltaone-rational-centralizer},
\eqref{eq:D-Q-deltazero-raw-norm} and
\eqref{eq:D-Q-yzero-unitary-central-return}.

The $U$ sectors in Section~\ref{sec:D-exchanged-Q} retain the
component factor \eqref{eq:D-U-proper-color-factor} and the
cross term \eqref{eq:D-U-total-pin-cross}. Their primary paths
use the same type-$A$ factors and residual $t=1$ source. In an
even signed period the positive ordinary Levi has the same
induced-function realization as above, selecting its prescribed
source corner gives the nonzero canonical column and its marked
cover. In the odd signed case the remaining two-exponent divides
$\ell-1$, so the fixed-line correction applies directly after
the odd anchor. The pure-quartic graph boundary is covered by
the split conductor calculation
\eqref{eq:D-U-positive-root-conductor} and the unitary whole-center
return \eqref{eq:D-U-cyclic-center-return}. The latter keeps a
common Galois difference line on both Morita arrows, without
requiring the return root itself to be fixed. Thus the boundary
does not require the graph-stable parabolic used in the generic
proper-Levi construction.

For every nonterminal parameter in that generic range,
Section~\ref{sec:D-proper-Levi} takes a proper Levi containing the
full dual centralizer. Its actual finite derived points, rather
than merely the derived subgroup of its finite points, have
linear, unitary and smaller-rank orthogonal factors. The first
two use Theorems~\ref{thm:family-linear} and~\ref{thm:family-unitary}.
The orthogonal factors use induction. The finite quotient in
\eqref{eq:D-proper-Levi-derived-quotient} is retained through the
block Clifford and central-defect constructions. The multiple-return
Euler model gives the genuine action with its last-coordinate
word, and \eqref{eq:D-Rickard-Morita-Hom-detection} identifies the
same upper blocks after applying the Brauer functor. Tensoring
by an inverse-factor module commutes with both arrows, so its
dimension is unrestricted. The resulting pair is the composite
$R_D\Phi_cR^{-1}$ at the actual $N_X(D)$. Rank at most three
reduces to $D_2^+=A_1\times A_1$, $D_2^-=A_1(q^2)$ and
$D_3=A_3$ or ${}^2A_3$, together with tori. In rank four the
natural-frame terminals reduce to these same lower-rank packets.
Thus this induction does not assume full triality in a source.
\end{proof}

\begin{proposition}\label{prop:even-orthogonal-usual}
The usual covers of the simple groups of type $D_n$ and ${}^2D_n$
satisfy the inductive Alperin--McKay--Navarro condition at every
prime, with their full automorphism stabilizers and common
central quotients.
\end{proposition}
\begin{proof}
For the defining prime, Section~\ref{sec:D-defining} gives the
same-pair Borel trace relation. Its simple-root coordinates
exclude a nontrivial centralizing graph action, including
triality. The twisted coordinates retain the actual field period.
Proposition~\ref{prop:defining-common-trace} then supplies the
ordinary block conditions. The Steinberg block uses the identity.
For even $q$ at an odd prime, the Dickson-kernel source of
Section~\ref{sec:D-sources} and the full-centralizer square of
Section~\ref{sec:D-unipotent} treat the usual natural graph frame.
The two-primary component corners are integral at this prime,
and their common normalization travels through both Morita arrows.
Rank-four triality is treated below.

For odd $q$ and odd nondefining $\ell$, Lemma~\ref{lem:D-usual-odd-natural-frame} supplies the natural-frame induction and all indicated terminal sources.

For odd $q$ and $\ell=2$, the principal pair is constructed in
Section~\ref{sec:D-two-triality}. A nonprincipal block has an
odd-order semisimple label with connected centralizer, and its
Levi source is a central odd-order twist of the principal block.
Its residual orthogonal factors need only the principal systems
already constructed, while its linear and unitary factors use
their prime-two systems. An odd-order parameter cannot lie on the
pure-quartic boundary. The actual finite-action Euler construction
and the base Rickard--Morita Hom detection therefore apply to
this Levi at two as well. Neither step divides by the field
period or uses a two-primary square root. They transport the
source pair and all coefficients to the defect normalizer.

For split rank four, retain the full triality construction of
Section~\ref{sec:D-two-triality}. A nonvertex parameter has the
fixed vector in \eqref{eq:D4-F4-fixed-space}, giving the common
parabolic and the preceding whole-block square. The
$I(1,3)$ and $U(4)$ vertex orbits have mixed graph stabilizer in
a natural involution frame and use its transported pair. The
cubic terminal uses its $A_2$ source. The periods three and six
use the same rooted cyclic-Sylow pair of
Proposition~\ref{sec:D-cyclic-Sylow-pair}. The remaining $I(2,2)$,
$Q(1,2)$ and unipotent terminals have the complete-color systems
constructed there. On an outer Sylow subgroup away from three,
the affine average over the index-one or index-three frame keeps
the ordinary block-compatible extension fixed. On the Sylow-three
subgroup, the real labels use their unique real extensions and
covering blocks. The two nonreal fourth-period labels instead
use the explicit matrices
\eqref{eq:D4-fourth-period-triality-matrices}, their genuine
order-three lift, and the prescribed field return in $\mu_4$.
Their field anchor and graph error line give the same ordinary
block relation. Virtual relative-extension extraction followed
by \eqref{eq:D-triality-Sylow-correction} combines these layers
without changing the base pair or its mixed functions. The
principal and cubic nonprincipal two-block constructions give
the prime-two triality cases as well.

All of these constructions preserve the full central scalar.
The exact common kernel is removed only on its own stabilizer.
In particular triality is not required to fix an arbitrarily
chosen half-spin kernel. The central primary part lies in the
defect group, and its prime-to-$\ell$ part preserves the unique
Sylow lift. Hence the local quotient is the actual quotient
normalizer in every case. This proves the assertion.
\end{proof}

\begin{lemma}\label{lem:D4-two-exceptional-proper-three}
Let $S=O_8^+(2)$ and retain a chosen double-cover central line. For the indicated proper three-blocks with defect $C_3$, the actual normalizer and its upper extensions give the same central-preserving mixed pair and block conditions, transported by triality to the other central lines.
\end{lemma}
\begin{proof}
For the proper three-blocks, take $D=C_3$ as the image of a Coxeter element in an $A_2$ root subsystem. Its actual normalizer is $M=N_S(D)=(3\times U_4(2))\rtimes 2$. In the eight-dimensional reflection realization $W(E_8)=2.S.2$, the Coxeter element rotates the $A_2$ plane and acts trivially on its orthogonal $E_6$ complement, giving trace $5$. The commuting groups $W(A_2)=\mathfrak S_3$ and $W(E_6)=U_4(2).2$ lie in the normalizer. The central element $z=-I$ lies outside their product and has determinant $1$. Hence
\(\widehat K=\langle z\rangle\times W(A_2)\times W(E_6)
 \leq N_{W(E_8)}(D).\)
The order of $\widehat K$ is $2^9\cdot3^5\cdot5=4|M|$, so it is the actual upper normalizer. Its intersection with $2.S$ is $\langle z\rangle\times M$, where $M$ is the common-sign fiber product in $\mathfrak S_3\times W(E_6)$.

Let $\theta$ be the degree-$3^4$ Steinberg character of $U_4(2)\cong PSp_4(3)$, and take its integer-valued building extension $\widehat\theta$ to $W(E_6)$. Tensor it with the trivial, sign and standard degree-two characters of $\mathfrak S_3$, then restrict to $M$. The resulting local degrees are $3^4,3^4,2\cdot3^4$. The nontrivial character of $(\mathfrak S_3\times W(E_6))/M$ is the product of the two sign characters. Twisting an upper tensor product by it changes $\widehat\theta$ on $W(E_6)$. It fixes none of the three products and identifies no two of them. Clifford theory therefore makes the three restrictions irreducible and distinct. Multiplication by the nontrivial character of $\langle z\rangle$ gives the same model on the chosen faithful two-line of the double cover.

The actual upper extensions are integer-valued. The simple global block has degrees $3^4\cdot7,2^2\cdot3^4\cdot7,3^4\cdot5\cdot7$, while the faithful double-cover block has degrees $2^4\cdot3^4,2^3\cdot3^4\cdot5,2^3\cdot3^4\cdot7$. Integer-valued actual extensions of the simple triple are upper rows $24,54,57$. For the faithful triple they are projective upper rows $13,19,24$, together with their quotient-sign twists. Match these with the three local labels, preserving central characters. Triality transports the three simple blocks and the three faithful central-line blocks, with representative stabilizer $C_2$. The index-two upgrade and central quotient transport retain the mixed comparisons and block conditions.
\end{proof}

\begin{lemma}\label{lem:D4-two-exceptional-proper-five}
Let $S=O_8^+(2)$ and retain a chosen double-cover central line. For the indicated proper five-blocks with defect $C_5$, the actual normalizers and their five local labels admit the stated central-preserving comparison and its triality transport.
\end{lemma}
\begin{proof}
For the proper five-blocks, the three simple blocks are permuted by
triality and each has global degrees
\(5\cdot7,2\cdot3\cdot5\cdot7,2^3\cdot3\cdot5\cdot7,
 2^6\cdot5\cdot7,3^4\cdot5\cdot7.\)
On a chosen faithful double-cover line the corresponding degrees are $2^5\cdot5,2^4\cdot5\cdot7,2^3\cdot3\cdot5\cdot7,2^3\cdot3^4\cdot5,2^5\cdot3\cdot5\cdot7$. Take $D=C_5$ as a Coxeter element of an $A_4$ root subsystem of $E_8$, with another $A_4$ as its orthogonal complement. In the natural eight-dimensional orthogonal space over $\mathbb F_2$, both the moving and fixed spaces have dimension $4$ and negative type, with $O_4^-(2)\cong S_5$. The actual normalizers are
\(K=N_{S.2}(D)=(5\rtimes 4)\times S_5,\;
 M=N_S(D)=(D_{10}\times A_5).2,\)
where $M$ is the common-sign subgroup of index $2$ and has order $2^4\cdot3\cdot5^2$. The stabilizer of this five-class in the outer $S_3$ has order $2$, so the actual upper group contains the full ordinary and mixed outer stabilizer of the representative.

The two orthogonal $A_4$ Weyl groups give $S_5\times S_5$ inside $W(E_8)=2.S.2$. The element $z=-I$ centralizes both factors and lies outside their product. Thus the actual double-cover normalizers are
\(\widehat K=\langle z\rangle\times(5\rtimes 4)\times S_5,
 \; \widehat M=\langle z\rangle\times M.\)
Indeed, $|\widehat K|=2^6\cdot3\cdot5^2=4|M|$, and the determinants of the two $S_5$ factors give the common-sign intersection.

Let $\theta$ be the unique degree-$5$, five-defect-zero character of $A_5$, and choose its integer-valued extension $\widehat\theta$ to $S_5$. The four linear characters of $5\rtimes 4$ have values in $\mathbb Q(i)$, while its remaining irreducible character has degree $4$ and is integer-valued. Their products with $\widehat\theta$ restrict to five local characters of degrees $5,5,5,5,2^2\cdot5$. The nontrivial character of $K/M$ is the product of the quotient signs on the two factors. Its twist changes the selected extension of $\theta$, so it neither fixes one of the five products nor identifies two of them. Their restrictions to $M$ are therefore irreducible and pairwise distinct. Four lie above the trivial character of $D$. The nontrivial linear characters of $D$ form one orbit giving the fifth. All lie in the block over $\theta$.

The actual upper extensions have values in $\mathbb Q(i)$ and are fixed by $\mathcal H_5$. Tensoring by the faithful character of $\langle z\rangle$ gives the same model on the chosen double-cover line. The global degree lists above have integer-valued actual upper extensions. The simple extensions occur in rows $5,15,32,51,57$, and the faithful extensions in projective rows $4,8,10,19,20$, with their quotient-sign twists. Pair the five points on each central line and transport them by triality to the other representatives.
\end{proof}

\begin{lemma}\label{lem:D4-two-exceptional-seven}
For $S=O_8^+(2)$ at $p=7$, the actual cyclic-defect normalizers and the intermediate $S.3$, $S.2$ and $S.S_3$ layers have the stated block and coefficient comparison on each central line.
\end{lemma}
\begin{proof}
At $p=7$, $S$ has one positive-defect block with degrees
\(1,2\cdot5^2,2^2\cdot3\cdot5^2,2^2\cdot3^5,
 2^7\cdot5^2,2^{12},3^5\cdot5^2,\)
and a chosen double-cover line has one faithful positive-defect block with degrees $2^3,2^5\cdot5,2^4\cdot5^2,2^4\cdot3^4,2^5\cdot3\cdot5^2,2^3\cdot3^4\cdot5,2^{12}$. The nontrivial central-line stabilizers have order $2$. Use the blockwise cyclic-Sylow pair and index-two upgrade on one line, then transport by triality. On the trivial line put $D=C_7$ and $M=N_S(D)=7\rtimes 6$. The centralizer $C_A(D)$ maps onto $A/S\cong S_3$ with kernel $D$. Since $D$ is central in $C_A(D)$ and $\operatorname{Hom}(S_3,C_7)=1$, Schur--Zassenhaus gives a unique complement $R\cong S_3$. Both $R$ and $M$ are normal in $N_A(D)$, and $M\cap R=1$. Consequently
\(N_A(D)=M\times R.\)
The six linear characters of $M$ and its degree-$6$ character have values in $\mathbb Q(\zeta_6)$, fixed by $\mathcal H_7$, and extend to this actual direct product. The seven global degrees are distinct and their extensions to $A$ are integer-valued. Upper rows $1,9,19,37,57,60,66$ give one extension for each degree in the displayed order, and quotient sign gives the other.

Put $H=S.3$ and $J=S.2$. Their local normalizers are $M\times C_3$ and $M\times C_2$. Harris--Kn\"orr correspondence on the common Sylow subgroup gives three covers at the $H$ layer, with $\operatorname{Lin}(C_3)$ acting regularly. The outer involution inverts the two nontrivial labels and fixes the third. At the top layer, the local coefficients are the trivial, sign and standard characters of $S_3$. The nontrivial $C_3$ labels induce to the standard label, while the fixed label has two sign-related covers.

Choose the sign comparison on $J$ using the index-two upgrade. Its restriction distinguishes the two linear top covers, and the nontrivial $C_3$ orbit determines the standard cover. Brauer correspondence is compatible with these restrictions and inductions, so the same correction handles the intermediate layers and all three $S_3$ coefficient types, including the degree-two coefficient. Butterfly transport returns the pair to the prescribed semidirect-product realization. The same actual pair thus gives the block relation for every
intermediate group and every coefficient.
\end{proof}

\begin{proposition}\label{prop:even-orthogonal-exceptional}
The exceptional universal cover of $O_8^+(2)$ and its central
quotients satisfy the inductive Alperin--McKay--Navarro condition
at every prime.
\end{proposition}
\begin{proof}
For the exceptional covers of $S=O_8^+(2)$, put $X=2^2.S$ and $Z=Z(X)\cong C_2^2$. The outer group is $S_3$, and triality permutes the three nontrivial central characters. Use the actual normalizers of \cite{GMdraft} and the block, character and fusion data in \cite{ModularAtlas,CTblLibJ4}. The stabilizers of nontrivial central characters are treated on their actual lines. The trivial line retains the full $S_3$ action.

At $p=2$, let $P$ be the defining-characteristic Sylow subgroup of $S$, with $N_S(P)=P$. In $H=S.3$, the graph element of order $3$ cycles the three outer simple-root coordinates of $P$. Inner conjugation acts trivially on the corresponding abelian quotient, so it cannot cancel this cycle. Thus $C_H(P)\leq P$. The principal cover is unique from $S$ to $H$ and then to $A=S.S_3$ and the subgroups $S.2$. The stated prime-two pair retains its mixed comparisons and intermediate coefficients through these covers.

For a chosen double cover of $S$, the two-blocks consist of one full-defect block and one central-defect block. The faithful projective character degrees on that line are all even, triality transports the statement to the other two nontrivial central lines of $X$. Hence the full-defect height-zero characters kill $Z$ and use the inflated simple-group comparison. The block above the Steinberg character has defect group $Z$ and uses the identity pair.

At $p=3$, the group $S$ has a unique full-defect block, and a chosen double cover has a unique faithful full-defect block. On the trivial central line, first pass through the normal three-extension $H=S.3$, whose cover is unique. In $A/H\cong C_2$, the image of a centralizer of a Sylow three-subgroup centralizes the order-three outer subgroup and therefore lies in $H$. The top principal cover is unique. The three intermediate $C_2$ layers use the same sign normalization. For a nontrivial central character $\nu$, Galois fixes $\nu$ and the ordinary and mixed outer stabilizers have order at most $2$. The unique full-defect block on that line uses the central-preserving pair and the index-two upgrade, triality transports it to the other two lines. Defect-zero blocks use the identity pair.

Lemma~\ref{lem:D4-two-exceptional-proper-three} gives the proper three-blocks. For $p=5$, retain the following full-defect comparison.

At $p=5$, the principal block of $S$ and the faithful full-defect block on a chosen double-cover line each have $2^4$ height-zero characters and are unique on their respective central lines. Triality cycles the three classes $5A,5B,5C$, while an outer involution fixes one and exchanges the other two. Thus $S_3$ acts faithfully on these classes. A Sylow five-subgroup $P$ contains a representative of each class after conjugation. An element centralizing $P$ fixes all three representatives and has trivial outer image. Hence $C_A(P)\leq S$. The principal-cover criterion gives a unique principal cover in each intermediate group between $S$ and $A$, and likewise for the local covers. The stated full $\geq_c$ pair therefore has its intermediate block relation on the trivial central line. For a nontrivial central character, the stabilizer has order at most $2$. Use the unique full-defect block and the index-two upgrade, then transport by triality.

Lemma~\ref{lem:D4-two-exceptional-proper-five} gives the proper five-blocks, and Lemma~\ref{lem:D4-two-exceptional-seven} gives the seven-blocks and their intermediate coefficients.

The primes $2,3,5,7$
exhaust the prime divisors of the universal-cover order. All other
primes use the defect-zero identity. Triality transports each
nontrivial central line, while the trivial line retains the full
$S_3$ calculation above. This proves the assertion for the universal
cover and all its central quotients.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family-even-orthogonal}]
Proposition~\ref{prop:even-orthogonal-usual} treats all usual
covers, including the twisted groups and full split rank-four
triality. Proposition~\ref{prop:even-orthogonal-exceptional}
treats the exceptional universal cover at $O_8^+(2)$. The
low-rank isomorphisms use the linear and unitary theorems already
proved. For every block, these constructions give a bijection to
its actual Brauer correspondent, preserve the common central
character, and realize the mixed and ordinary block relations on
one associated pair. These are the required inductive conditions.
\end{proof}

\chapter{Suzuki and Ree groups}\label{sec:suzuki-ree}

\begin{theorem}\label{thm:family-suzuki-ree}
Let $S$ be a finite simple Suzuki or Ree group, including
${}^2G_2(3)'$ and ${}^2F_4(2)'$, and let $p$ be any prime.
Then $S$ satisfies the inductive Alperin--McKay--Navarro
condition at $p$.
\end{theorem}
\section{Blocks in defining characteristic}\label{sec:suzuki-ree-defining}
\begin{proposition}\label{prop:SR-defining}
Let $S={}^2B_2(2^{2m+1})$ with $m\ge2$, or $S={}^2G_2(3^{2m+1})$ with $m\ge1$. Then $S$ satisfies the inductive Alperin--McKay--Navarro condition in its defining characteristic.
\end{proposition}
\begin{proof}
For $S={}^2B_2(2^{2m+1})$, $m\geq2$, at $p=2$,
and $S={}^2G_2(3^{2m+1})$, $m\geq1$, at $p=3$,
the inductive condition follows directly from
\cite[Theorem 6.5]{ChenReduction}. That theorem includes
the block relation for the defining-characteristic pair
of \cite{JohanssonDefining}. The exceptional cover of
${}^2B_2(8)$ and the group ${}^2G_2(3)'$ are treated in
Section~\ref{sec:suzuki-ree-boundary}. The Tits group is
treated in Section~\ref{sec:tits}.
\end{proof}

\section{Large Ree groups at $2$}\label{sec:large-ree-two}
\begin{proposition}\label{prop:SR-large-defining}
Let $S={}^2F_4(2^{2m+1})$ with $m\ge1$, and let $P\in\operatorname{Syl}_2(S)$. Then $C_{\Aut(S)}(P)=Z(P)$, and the Borel correspondence satisfies the inductive Alperin--McKay--Navarro condition at $2$.
\end{proposition}
\begin{proof}
Let $S={}^2F_4(Q)$, where $Q=2^{2m+1}$ and $m\geq1$. This is the centerless, trivial-multiplier range used here. Write $B=P\rtimes T=N_S(P)$ and $D=\langle F_2\rangle$, of order $2m+1$, so that $\Aut(S)=S\rtimes D$. The Borel-local correspondence and its compatible extensions are constructed in \cite[Section 3.1, Propositions 3.4, 3.6, 3.7 and Theorem 3.8]{JohanssonDefining}. We use two Borel coordinates to express the centralizer calculation for its block conditions.

Use the Borel coordinates of \cite[Section 2, Tables 1--2]{HimstedtHuangBorel}, with $\theta=2^m$ and root elements $\alpha_i(t)$ for $1\leq i\leq12$ and $t\in\mathbb F_Q$. The relations needed are $U_{12}\leq Z(P)$ and $[P,U_{11}]\leq U_{12}$. For $h=h(z_1,z_2)\in T$, the torus action is
\(h\alpha_{12}(t)h^{-1}=\alpha_{12}(z_1^{2\theta}t),\;
 h\alpha_{11}(t)h^{-1}=\alpha_{11}(z_1z_2t).\)
The prime-field map $F_2$ squares the parameters. An element centralizing $P$ pointwise lies in $B\rtimes D$ and has the form $c=\operatorname{Int}(uh)F_2^k$. On $U_{12}$, its pointwise condition is $z_1^{2\theta}t^{2^k}=t$ for every $t\in\mathbb F_Q$. Taking $t=1$ gives $z_1=1$, since $2\theta$ is a power of $2$ and $Q-1$ is odd. Varying $t$ then gives $2m+1\mid k$. On $U_{11}U_{12}/U_{12}$, the inner action of $u$ is trivial, leaving $z_2t=t$ for all $t$ and hence $z_2=1$. The remaining actor is $\operatorname{Int}(u)$ with $u\in Z(P)$, proving $C_{\Aut(S)}(P)=Z(P)$.

Retain the matched extensions of \cite[Theorem 3.8 and Remark 2.3(c)]{JohanssonDefining}, including their mixed comparisons. In $E=S\rtimes\Gamma_{\chi^{\mathcal H_2}}$, where $\Gamma=\Aut(S)_P$, the action map is $\pi(s,\gamma)=c_s\gamma$. Its kernel is $\{(b^{-1},c_b)\mid b\in B\}=C_E(S)$ and lies in the local semidirect group. The two models are the corresponding pullbacks and act trivially on this kernel. The kernel need not be central. Its action is the same on the two spaces.

Let $x$ be an odd-order trace-test actor centralizing $P$. Its image $\pi(x)$ has odd order and lies in the two-group $Z(P)$, so $\pi(x)=1$. The two traces are therefore the corresponding odd character degrees. Their normalized residues are $|S|_{2'}$ and $|B|_{2'}$, which agree in characteristic $2$. The trace criterion gives $\operatorname{bl}(\tau_J(\xi))^J=\operatorname{bl}(\xi)$ for every ordinary intermediate $S\leq J\leq E_\chi$ and every character $\xi$ above $\chi$, using this same pair. Its Galois comparisons remain those of the Borel-local pair in \cite[Theorem 3.8]{JohanssonDefining}. The positive-defect block is principal, the Steinberg block uses the identity, and the nonsylow radical exact-defect sets are empty on both sides. The construction applies for $m\geq1$, ${}^2F_4(2)'$ and nondefining primes are treated in Sections~\ref{sec:sporadic} and \ref{sec:large-ree-odd}.
\end{proof}

\section{Suzuki groups at odd primes}\label{sec:suzuki-odd}
\begin{proposition}\label{prop:SR-suzuki-odd}
Let $S={}^2B_2(2^{2n+1})$ with $n\ge2$, and let $\ell$ be an odd prime dividing $|S|$. The toral correspondence preserves the Brauer block and satisfies the ordinary intermediate-block relations, with its original automorphism and $\mathcal H_\ell$ comparisons. Consequently $S$ satisfies the inductive Alperin--McKay--Navarro condition at $\ell$.
\end{proposition}
\begin{proof}
Let $S=\!{}^2B_2(Q)$, where $Q=2^{2n+1}$ and $n\ge2$, and let the odd prime $\ell$ divide $|S|$. The three odd maximal tori have respective orders
\(Q-1,\; Q+\sqrt{2Q}+1,\;
 Q-\sqrt{2Q}+1.\)
These orders are pairwise coprime. A nonidentity element of a torus $T$ has centralizer $T$, and the normalizer is $N=T\rtimes C_e$, with $e=2$ for the split torus and $e=4$ for either other torus. The complement acts freely on $T\setminus\{1\}$ and contains inversion \cite[Section 3.1]{BrunatSuzukiShintani}.

Exactly one such torus contains a Sylow $\ell$-subgroup $P$. For every nontrivial $D\le P$, the equality $C_S(D)=T$ gives $N_S(D)=N_S(T)=N_S(P)=N$ and $O_\ell(N)=P$. Thus the nontrivial radical $\ell$-subgroups are the conjugates of $P$, and the positive-defect blocks under consideration have defect $P$.

Use the equivariant toral correspondence of \cite[Propositions 3.1 and 3.3--3.6]{JohanssonSuzukiRee}. A nonidentity dual torus parameter has trivial stabilizer in $C_e$. Its local character is induced from the corresponding torus character, and the global series has its unique toral label. The identity parameter instead uses the unipotent labels and $\operatorname{Irr}(C_e)$. To retain the block label, write a parameter as $vt$, with $v$ of $\ell'$-order and $t$ of $\ell$-power order. If $v\ne1$, the global and local blocks are determined by the same orbit of $v$, while all permitted $t$ remain in that block. If $v=1$, the unipotent labels and nontrivial $\ell$-colors lie in the principal block. This is the blockwise source pairing used in \cite[Theorem 5.1]{MalleInductiveAM}.

Define the cyclotomic involution $\tau$ to fix two-power roots of unity and invert odd-order roots. The unipotent characters have values in $\mathbb Q$ or $\mathbb Q(i)$ and are fixed by $\tau$. Every other global character lies in a regular toral series, namely $\tau$ inverts its parameter, and the torus normalizer conjugates that parameter back. Locally, the inflated $C_e$-characters have two-power values. Every other local character is induced from a nontrivial torus character and is unchanged by inversion of that character. Thus both members of each selected base pair are $\tau$-fixed.

For a matched pair $\chi\leftrightarrow\psi$, let
$\Gamma=\Aut(S)_P$, put $\Gamma_\chi=\Gamma_\psi$, and
work on the actual action-image groups
$A=S\Gamma_\chi$ and $H=N_A(P)$.
Their quotient $A/S$ is odd cyclic. The involution $\tau$
fixes both base characters and inverts the quotient lines.
Lemma~\ref{lem:odd-cyclic-involution} therefore gives the
block relation on every intermediate group, with the
same mixed pairing and all quotient coefficients.
Its final transport gives exactly the semidirect groups
required in Definition~1.4 of \cite{ChenReduction}.
For a radical subgroup other than $P$ or $1$, the
exact-defect character sets are empty by the preceding
normalizer calculation. The trivial subgroup uses the
identity correspondence. Thus all odd-prime cases in
the stated Suzuki range have the inductive block relation.
\end{proof}

\section{The case of small Ree groups}\label{sec:small-ree-nondefining}
\begin{proposition}\label{prop:SR-small-ree-nondefining}
Let $S={}^2G_2(3^f)$ with $f\ge3$ odd, and let $\ell\ne3$ be a prime. Then $S$ satisfies the inductive Alperin--McKay--Navarro condition at $\ell$. At odd primes the correspondence retains the toral block labels, and at $\ell=2$ it retains the principal-block Sylow-normalizer pairing.
\end{proposition}
\begin{lemma}\label{lem:SR-small-split-and-two}
Let $S={}^2G_2(Q)$, where $Q=3^f$ and $f\geq3$ is odd.
\begin{itemize}
\item[(i)] If the odd prime $\ell$ divides $Q-1$, the specified split toral pair retains the block labels and gives the mixed and intermediate block relations on every coefficient.
\item[(ii)] At $\ell=2$, the principal Sylow-normalizer pair gives the corresponding relations. The other two-blocks have defect zero.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $S=\!{}^2G_2(Q)$, where $Q=3^f$ and $f\ge3$ is odd. First suppose that the odd prime $\ell$ divides $Q-1$. For the split torus and its normalizer, take
\(|T|=Q-1,\; N=N_S(T)=T\rtimes C_2,\;
 P=T_\ell\in\operatorname{Syl}_\ell(S),\)
where $C_2$ acts by inversion. Use the toral correspondence of \cite[Propositions 3.1, 3.3, 3.4 and 3.6]{JohanssonSuzukiRee}, with the same $(s,\eta)$ labels on the global and local sides.

The paired base characters in the split branch are real. Complex conjugation inverts the semisimple parameter, and the torus normalizer restores it. For the identity parameter, the unipotent labels are $1$ and $\mathrm{St}$. For an involution parameter, the connected centralizer has type $A_1$. Its real labels $1$ and $\mathrm{St}$ have different degrees, so the transporter does not exchange them. The other relevant centralizers are toral. Locally, $\operatorname{Ind}_T^N\theta$ is real when $\theta\ne\theta^{-1}$. When $\theta=\theta^{-1}$, its values and both extensions across $C_2$ are signs.

Use the block-compatible toral parametrization of \cite[Theorem 5.1]{MalleInductiveAM} on this pairing. The $\ell'$-head $v=s_{\ell'}$ is either $1$, an involution, or a remaining regular toral head. In the first two cases the relative stabilizer is $C_2$, including for the involution head. The pairing retains the corresponding Brauer blocks. For every $1\ne D\le P$, the equality $C_S(D)=T$ gives $N_S(D)=N_S(P)=N$ and $O_\ell(N)=P$. The stated classification has full defect or defect zero, so only the conjugates of $P$ occur as nontrivial radical groups in positive defect.

The outer automorphism group has odd cyclic order $f$. Each invariant real base character therefore has a unique real extension on its actual odd cyclic inertia. Complex conjugation commutes with mixed automorphism and Galois transport, so the two unique extensions have comparison function $1$. Their restrictions retain this normalization. The real base blocks also have unique real covers on these odd layers. For an intermediate group $J$, a defect group $D$ of the local cover satisfies $D\cap S=P$, whence $N_J(D)\le N_J(P)$ and block induction is defined. The induced block is real and covers the matched global block, so it is the unique global real cover. Common quotient twists give the relation for every coefficient, and \cite[Lemma 1.10]{ChenReduction} transports this pair, with its common centralizer scalar and all coefficient spaces, to the full automorphism model.

(ii) Now take $\ell=2$. The local construction of \cite[Proposition 5.1(a)]{JohanssonSuzukiRee} gives
\(P\cong C_2^3,\;
 N=N_S(P)=P\rtimes(C_7\rtimes C_3).\)
The field group $D=\langle F_3\rangle\cong C_f$ can be chosen to fix $N$ pointwise, so $N_{\operatorname{Aut}(S)}(P)=N\times D$. The faithful action of $C_7\rtimes C_3$ on $P$ gives $C_N(P)=C_S(P)=P$. The local group has a unique full-defect block, its principal block. Brauer correspondence gives the unique full-defect block of $S$. The block classification in \cite[Theorem 5.1]{MalleInductiveAM} places the other two-blocks at defect zero. Thus the given odd-degree bijection pairs the height-zero sets of the two principal blocks.

For $E\le D$, put $X_E=S\rtimes E$ and $Y_E=N\times E$. Since $E$ centralizes $P$,
\(X_E=S C_{X_E}(P),\;
 Y_E=N C_{Y_E}(P).\)
The principal Dade restriction bijections of \cite[Lemma 2.4]{RuhstorferSchaefferFryUnipotent} give a unique principal extension $\widehat\chi_E$ of each global base character. The local principal extension is $\psi\otimes1_E$. By uniqueness, restriction between subgroups $E$ preserves these choices. The principal blocks are stable under mixed automorphism and $\mathcal H_2$ transport, so uniqueness also makes both comparison functions equal to $1$.

For each $E$, the subgroup $P$ is Sylow in $X_E$ and $Y_E=N_{X_E}(P)$. Brauer's third main theorem gives $B_0(Y_E)^{X_E}=B_0(X_E)$. Every character above $\chi$ has the form $\widehat\chi_E\lambda$ for a quotient line $\lambda\in\operatorname{Irr}(E)$. Its local partner uses $(\psi\otimes1_E)\lambda$. Block induction commutes with this common twist, giving the relation on every intermediate group and coefficient. The specified inner-kernel pullback carries the same genuine representations to the semidirect realization.

For a nonsylow radical subgroup, the exact-defect sets are empty on both sides by the block classification and Brauer correspondence. The trivial subgroup uses the identity. We next consider the remaining odd torus branches.
\end{proof}

\begin{lemma}\label{lem:SR-small-nonsplit-and-cyclic-fixedness}
\begin{itemize}
\item[(i)] Let $S={}^2G_2(Q)$, $Q=3^f$, $f\geq3$ odd, and let an odd prime $\ell$ divide $Q+1$ or $Q\pm\sqrt{3Q}+1$. The specified nonsplit toral pairing gives the stated mixed and intermediate block comparison for nonidentity semisimple parameters.
\item[(ii)] If $P$ is a cyclic Sylow $\ell$-subgroup of a finite group $G$, then every character in $B_0(G)$ is fixed by the automorphism $\rho_k$ fixing $\ell$-power roots and raising each $\ell'$-root to its $\ell^k$th power.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let the odd prime $\ell$ divide one of $Q+1$ or $Q\pm\sqrt{3Q}+1$. Use the same block-compatible toral pairing and put $N=N_S(P)=N_S(T)$, with $N/T\cong C_6$. The rational torus normalizers contain inversion. The $Q+1$ torus has two-part $C_2\times C_2$, on which inversion is trivial. The complement $C_3$ permutes its three nonidentity involutions. The other two nonsplit tori are odd cyclic.

For a nonidentity semisimple parameter $s$, complex conjugation replaces $s$ by $s^{-1}$, which the normalizer transports back. In the stated parametrization, the nonunipotent labels of each such series have distinct degrees, so the transporter preserves them. Locally, a noninvolution parameter has trivial relative stabilizer, and $\operatorname{Ind}_T^N\theta_s$ is real. For an involution, $\theta_s$ is sign-valued, its stabilizer is $C_2$, and both relative labels are real and preserved by inversion. Thus the paired characters for $s\ne1$ are real. Their unique real extensions on the actual odd cyclic inertia give the intermediate real-cover and common-twist comparison used in the split case. This handles the nonprincipal positive-defect blocks and nonzero colors in the principal block. The unipotent labels at $s=1$ are treated separately below.

(ii) For a cyclic Sylow $\ell$-subgroup $P$ of a finite group $G$, put $L=N_G(P)$. Let $\rho_k$ fix the $\ell$-power roots and raise each $\ell'$-root to its $\ell^k$-th power. Then $\rho_k$ fixes every character of $B_0(G)$. Indeed, $C_L(P)=P\times K$ for $K=O_{\ell'}(L)$, and $L/K\cong P\rtimes C_e$, where $e\mid\ell-1$ and $C_e$ acts faithfully on $P$. The principal-block characters of $L$ are inflated from this quotient. Its linear complement labels have values in $\mu_e$, while its remaining labels are induced from nontrivial characters of $P$ and have values in $\ell$-power roots. Both kinds are fixed by $\rho_k$. The $\mathcal H_\ell$-equivariant principal cyclic-block correspondence of \cite[Theorem 3.4(a)]{NavarroGalois2004} transfers this fixedness to $B_0(G)$. The final pairing remains the toral pairing specified above.
\end{proof}

\begin{lemma}\label{lem:SR-small-nonsplit-principal}
In the nonsplit torus setting of Lemma~\ref{lem:SR-small-nonsplit-and-cyclic-fixedness}, the six eligible unipotent labels and their local partners admit the specified $\mathcal H_\ell$-fixed extensions. Their restrictions and common quotient twists give the principal intermediate block relation on the original toral pairing.
\end{lemma}
\begin{proof}
In the three nonsplit branches, $\ell\equiv1\pmod3$. If $\ell\mid Q+1$, then $(-3)^f\equiv1\pmod\ell$ with $f$ odd, giving $\bigl(\frac{-3}{\ell}\bigr)=1$ and the congruence. For the other two torus orders, $\ell\mid Q^2-Q+1$, so the order of $Q$ modulo $\ell$ is $6$. The six eligible unipotent labels and their original local $C_6$ labels are fixed by $\mathcal H_\ell$ and by the field automorphisms \cite[Propositions 3.3 and 4.3]{JohanssonSuzukiRee}.

Write $D=\operatorname{Out}(S)$ and $E=D_{\ell'}$, and put $X_0=S\rtimes E$ and $Y_0=N_{X_0}(P)$. The subgroup $P$ remains a cyclic Sylow subgroup of $X_0$. For $M_0=S C_{X_0}(P)$, the principal Dade restriction bijection gives the unique principal extension of $\chi$ to $M_0$. It is $X_0$-invariant, and a cyclic extension to $X_0$ lies in the unique principal block above that Dade block. Denote such an extension by $\Xi_0$.

The specified full field extension $\Theta_0$ is $\mathcal H_\ell$-fixed. The extensions $\Xi_0$ and $\Theta_0|_{X_0}$ differ by a line of $E$, whose order is prime to $\ell$. Thus $\Xi_0$ is fixed by the Galois subgroup fixing all $\ell'$-roots. The cyclic-Sylow argument also fixes $\Xi_0$ under each $\rho_k$. Every element of $\mathcal H_\ell$ on the relevant finite cyclotomic field is a product of these two types, so $\Xi_0$ is $\mathcal H_\ell$-fixed. The outer field quotient may contain a three-part.

For the local unipotent partner $\psi$, the chosen toral pairing gives a linear character of $N/T\cong C_6$. The same principal Dade construction gives a principal extension $\Psi_0$ to $Y_0$. It is linear and kills $P$, so its values have order prime to $\ell$. The two fixedness arguments above make $\Psi_0$ fixed by $\mathcal H_\ell$.

The remaining quotients of the full inertias over $X_0$ and $Y_0$ are the same cyclic $\ell$-group, and both selected lower extensions are invariant. Extend each and normalize its determinant to have order prime to $\ell$. Twisting by a quotient line changes the determinant by its degree-th power, since that degree is prime to $\ell$, the required twist is unique. Galois transport preserves the lower extension and the determinant condition, so the full extensions are $\mathcal H_\ell$-fixed. A normal $\ell$-extension has a unique covering block, and these extensions remain in the principal blocks.

For an intermediate group $S\le J\le S\rtimes D$, put $Y_J=N_J(P)$. A Sylow $\ell$-subgroup $R$ of $Y_J$ is also Sylow in $J$ and satisfies $R\cap S=P$, whence $N_J(R)\le Y_J$. Brauer's third main theorem gives $B_0(Y_J)^J=B_0(J)$. Restrictions of the selected full extensions and their common quotient twists supply the intermediate coefficients. The transport in \cite[Lemma 1.10]{ChenReduction} carries this relation and its common centralizer scalar to the full ambient group on the original toral pairing. The small derived group $\!{}^2G_2(3)'$ retains its separate treatment.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:SR-small-ree-nondefining}.
Lemma~\ref{lem:SR-small-split-and-two} handles the split odd-prime branch and the prime $2$. Lemmas~\ref{lem:SR-small-nonsplit-and-cyclic-fixedness} and \ref{lem:SR-small-nonsplit-principal} give the remaining odd-prime branches on the specified toral pairing.
\end{proof}

\section{Large Ree groups at odd primes}\label{sec:large-ree-odd}
\begin{proposition}\label{prop:SR-large-ree-odd}
Let $S={}^2F_4(2^f)$ with $f\ge3$ odd, and let $\ell$ be an odd prime. The height-zero correspondences on the toral, rank-one and principal-block sources give the inductive Alperin--McKay--Navarro condition for $S$ at $\ell$, including the nonprincipal rank-two $3$-blocks.
\end{proposition}
\begin{lemma}\label{lem:SR-large-cyclic-tori-compact}
Let $S={}^2F_4(Q)$, $Q=2^f$, $f\geq3$ odd, and let $\ell\geq5$ divide one of $m_0=Q^2-Q+1$ or $m_\pm=Q^2+Q+1\pm(Q+1)\sqrt{2Q}$.
\begin{itemize}
\item[(i)] The principal unipotent and nonidentity regular-parameter toral pairs satisfy the mixed and intermediate block comparison, with common quotient twists.
\item[(ii)] The three pairs for the isolated order-three head use the stated real and local-line normalization and satisfy the same comparison.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Let $S=\!{}^2F_4(Q)$, where $Q=2^f$ and $f\ge3$ is odd. Put
\(m_0=Q^2-Q+1,\;
 m_\pm=Q^2+Q+1\pm(Q+1)\sqrt{2Q}.\)
First take $\ell\ge5$ dividing $m_0m_+m_-$. These are the three cyclic Sylow branches of \cite[Section 3]{HimstedtReeDecomposition}. Their rational torus normalizers have the form $N=T\rtimes W$, with $W=C_6,C_{12},C_{12}$, respectively \cite[Table 2]{MalleInductiveAM}. Put $P=T_\ell$. For $1\ne R\le P$, the semisimple-centralizer classification gives $C_S(R)=T$, and therefore $N_S(R)=N_S(T)=N_S(P)$ and $O_\ell(N)=P$. Thus $P$ is the nontrivial radical group up to conjugacy, and the positive-defect blocks have full defect.

The parameters in the $m_+$ and $m_-$ tori are regular away from the identity. In the $m_0$ torus, the only nonregular nonidentity parameters have order $3$, indeed $(m_0)_3=3$. Use the equivariant toral pairing and its block labels from \cite[Propositions 3.1, 3.3--3.6 and 4.3]{JohanssonSuzukiRee}. If $\ell\mid m_0$, the order of $Q$ modulo $\ell$ is $6$, while for $\ell\mid m_+m_-$ it is $12$. The relevant unipotent labels and their $C_6$ or $C_{12}$ local partners are $\mathcal H_\ell$-fixed and field-stable.

For the principal unipotent pairs, use the cyclic-Sylow fixedness argument established above for the small Ree groups. On the outer $\ell'$-layer, principal Dade extensions exist. The specified field extension and Frobenius fixedness of principal-block characters make both selected extensions $\mathcal H_\ell$-fixed. On the outer cyclic $\ell$-layer, the unique extension with determinant of $\ell'$-order preserves that fixedness. Principal block restriction, Brauer's third main theorem and common quotient twists then give the block comparison on every intermediate group.

For a nonidentity regular parameter $s$, the global series has one character and its local partner is $\operatorname{Ind}_T^N\theta_s$. The unique involution $w_0$ in the cyclic relative group inverts both $s$ and $\theta_s$, so both characters are real. Their unique real extensions on odd outer inertia, together with the unique real covers, give the mixed and block comparison. This includes nonzero $\ell$-colors and regular nonprincipal heads.

(ii) For the isolated order-three head $v$ in the $m_0$ torus, the finite centralizer has type $\!{}^2A_2$. Its three unipotent labels have distinct degrees $1$, $Q(Q-1)$ and $Q^3$. Opposition restores $v^{-1}$, and the degree distinction fixes the labels, so the three global characters are real. Locally the source stabilizer is $C_3\le C_6$. For $\eta\in\operatorname{Irr}(C_3)$ put
\(\psi_0=\operatorname{Ind}_{T\rtimes C_3}^{N}
                \widehat\theta_v,\;
 \psi_\eta=\operatorname{Ind}_{T\rtimes C_3}^{N}
                (\widehat\theta_v\,\eta),\)
where $\widehat\theta_v$ is trivial on the complement. The involution $w_0$ inverts $\theta_v$ and centralizes $C_3$, so $\psi_0$ is real. Each $\eta$ has a unique extension $\delta_\eta$ to $C_6$ of order dividing $3$, and $\psi_\eta=\psi_0\delta_\eta$. The line $\delta_\eta$ belongs to the principal block, is $\mathcal H_\ell$-fixed because $\ell\equiv1\pmod3$, and is invariant under the field action.

For the local normalization, suppose $N\lhd Y$, the quotient $Y/N$ is cyclic and $P$ is a normal cyclic Sylow $\ell$-subgroup of $N$. Let $\delta\in\operatorname{Irr}(B_0(N))$ be linear, invariant, $\mathcal H_\ell$-fixed and trivial on $P$. On the quotient $\ell'$-Hall layer, the principal Dade construction gives a principal linear extension $\delta_0$. It kills $P$, so its values have order prime to $\ell$. The cyclic-Sylow Frobenius argument and fixedness on $\ell'$-roots make $\delta_0$ fixed by $\mathcal H_\ell$. On the cyclic $\ell$-quotient, use the unique extension with determinant of $\ell'$-order, denoted by $\widehat\delta$.

On an intermediate $\ell'$-layer $L$, the restriction $\widehat\delta|_L$ is trivial on $C_L(P)=P\times O_{\ell'}(L)$. It is trivial on $P$ by its order and on the normal $\ell'$-part by principal-block membership. The blocks are determined by the corresponding root-block orbits, so this twist fixes each block. The subsequent normal $\ell$-quotient has a unique cover over every lower block orbit. Thus $\widehat\delta$ fixes the blocks on each intermediate layer in this local setting.

Take the unique real extension $\Psi_0$ of $\psi_0$ and put $\Psi_\eta=\Psi_0\widehat\delta_\eta$. Use the unique real extensions of the three global characters. Their matched real covers agree under block induction, and the local line $\widehat\delta_\eta$ leaves those covers fixed. The base characters and these extensions are $\mathcal H_\ell$-fixed, giving comparison function $1$ for the same toral pairing. Common quotient twists and the stated block-Butterfly transport retain the intermediate groups.
\end{proof}

\begin{lemma}\label{lem:SR-large-short-full-compact}
Let $S={}^2F_4(Q)$, $Q=2^f$, $f\geq3$ odd, and let $\ell\geq5$ divide one of the four short factors in the proof. The full-defect toral pairing has the stated involution-fixed global and local labels and satisfies the block relation for every intermediate group and coefficient.
\end{lemma}
\begin{proof}
Next let $\ell\ge5$ divide one of the short factors
\(Q-1,\; Q+1,\;
 Q-\sqrt{2Q}+1,\; Q+\sqrt{2Q}+1.\)
The Sylow $\ell$-subgroup $P$ has rank two. For the four torus types, the specified relative groups are
\(D_{16},\; GL_2(3),\; G_8,\; G_8,\)
respectively, where $G_8$ is the central extension $4.S_4$ of order $2^5\cdot3$. The full-defect blocks use the same toral pairing and Brauer labels. The smaller cyclic-defect blocks use their own sources.

Let $\tau$ fix two-power roots and invert odd-order roots, as in the Suzuki argument. Among the unipotent characters, the specified Galois formula exchanges only $\chi_{15},\chi_{16}$. Their common degree is
\(\frac{Q^2(Q-1)^2(Q+1)^2(Q^2+1)^2}{3}.\)
This degree has the full $\ell$-part of $|S|$ for each short factor. Thus these two characters have defect zero and do not occur in the positive-defect height-zero domain.

For the remaining semisimple parameters, $\tau$ sends $s$ to $s^{-1}$ and torus-normalizer inversion restores it. The applicable connected centralizer types are a torus, $A_1$, $\!{}^2B_2$ and $\!{}^2A_2$. Their relevant unipotent labels are $\tau$-fixed. The degrees in the $\!{}^2A_2$ case are distinct, while the fields in the $\!{}^2B_2$ case lie in $\mathbb Q(i)$. The order-two inversion lift acts on the Suzuki factor by an inner automorphism, since its outer automorphism group has odd order. The specified Galois--Jordan transport therefore fixes these global characters.

The local relative-group labels are also $\tau$-fixed. This is immediate for the two-group $D_{16}$. In $GL_2(3)$, the two-part of the centralizer of a nontrivial three-element is central and is fixed by an inversion transporter. In $G_8$, the analogous three-element centralizer lies over the central $C_4$, fixed by a lift of a transporter inverting the three-cycle. Thus the relevant power operation sends $g=g_2g_3$ to a conjugate of $g_2g_3^{-1}$. The remaining source stabilizers are $1,C_2,C_4$ or $S_3$, and their labels are fixed as well. In the actual split normalizer, central inversion restores the torus character while retaining its stabilizer label.

Lemma~\ref{lem:odd-cyclic-involution} applies to this
same full-defect pairing. Both characters are $\tau$-fixed,
the actual outer inertia is odd cyclic, and the base blocks
are Brauer correspondents. The lemma allows rank-two
Sylow subgroups and gives the block relation on every
intermediate group, with all quotient coefficients.
The non-full cyclic-defect blocks and the prime $3$ are
treated next.
\end{proof}

\begin{lemma}\label{lem:SR-large-short-cyclic-compact}
In the short-factor setting of Lemma~\ref{lem:SR-large-short-full-compact}, each non-full positive-defect block has the stated cyclic radical source and a rooted Dade--Green pairing. The pairing retains the mixed transport and gives the intermediate block relation with common quotient coefficients.
\end{lemma}
\begin{proof}
For a non-full positive-defect block at a short-factor prime, let $R$ be its actual cyclic radical defect group and put $M=N_S(R)$. The radical and normalizer classification of \cite[Table I and Section 2]{AnReeRadicals} gives a centralizer $Z\times K$, with $R=Z_\ell$ and $K$ of type $SL_2(Q)$ or $\!{}^2B_2(Q)$. The actual source model is
\(M=(Z\rtimes C_e)\times K,\; e\in\{2,4\},\)
where $C_e$ acts on $Z$ and contains inversion. The source with $e=4$ has the Suzuki factor. The two-primary action on the derived factor is absorbed by its specified inner lift, retaining the actual return.

The local blocks of defect $R$ are labelled by a defect-zero character of $K$, an $\ell'$-order source on $Z$ and the corresponding $C_e$-inertia label. A nontrivial $\ell'$-head on the odd torus $Z$ has trivial $C_e$-stabilizer, while the trivial head has all of $C_e$ as stabilizer. Thus the cyclic-block inertial indices are $1,2,4$. Every character in these cyclic-defect blocks has height zero.

Use the same Dade--Green cyclic-block construction on the global block and its Brauer correspondent \cite[Theorem 3.4]{NavarroGalois2004}, \cite[Proposition 5.1]{KoshitaniSpathCyclicDefect}. Its induction, restriction, Green correspondence and normal-quotient operations commute with the specified Galois and automorphism transports. The construction uses the same root-block transporter and the same orbit of $R$-characters on both sides. Its mixed equivariance is attached to this one construction, including the exceptional family.

If the exceptional multiplicity $m=(|R|-1)/e_B$ is greater than $1$, retain its family and orbit label through the Green and quotient steps. If $m=1$, the stated source classification forces $|R|=5$ and $e_B=4$, with a Suzuki-type source. The four zero-label degrees have a common positive factor multiplying
\(1,\; Q^2,\;
 \sqrt{Q/2}(Q-1),\;
 \sqrt{Q/2}(Q-1).\)
The exceptional color degree, divided by the same factor, is $(Q-1)(Q\pm\sqrt{2Q}+1)>1$. Thus the semisimple zero label is the unique smallest-degree character and is fixed by the entire mixed block stabilizer. Use it as the common distinguished label in this boundary case.

The involution $\tau$ fixes the selected global characters. Inversion restores the odd semisimple parameter, and the stated centralizer models preserve the relevant unipotent labels. The exchanged characters $\chi_{15},\chi_{16}$ have defect zero at these primes. Locally, $\tau$ fixes the relevant $K$-characters and inverts the $Z$-character, complement inversion restores the latter, and the remaining inertia labels have two-power values. Odd cyclic outer inertia therefore gives unique $\tau$-fixed extensions and unique $\tau$-stable covers. For an intermediate global group $J$, a local cover has defect $D$ with $D\cap S=R$, so $N_J(D)\le N_J(R)$ and block induction is defined. Its induced block is the unique $\tau$-stable global cover. The actual normalizer and the rooted Dade--Green construction above identify the same maximal pair. The unique $\tau$-stable covers therefore give the block identity on each odd cyclic layer, and common quotient twists retain every coefficient. Applying \cite[Lemma 1.10]{ChenReduction} transports this same cyclic-block pair with its mixed comparison to the full ambient group.
\end{proof}

\begin{lemma}\label{lem:SR-large-three-principal-compact}
Let $S={}^2F_4(Q)$, $Q=2^f$, $f\geq3$ odd, and put $a=v_3(Q+1)$. The specified nine global and local principal height-zero labels give the mixed and intermediate block relations, using the actual Sylow normalizer for both $a=1$ and $a\geq2$.
\end{lemma}
\begin{proof}
Now take $\ell=3$, put $a=v_3(Q+1)=1+v_3(f)$ and let $P\in\operatorname{Syl}_3(S)$. The three-part of $|S|$ is $3^{2a+1}$. The degree formulas in \cite[Tables A.1--A.2]{HimstedtReeDecomposition} select six unipotent characters of degree prime to $3$, namely
\(\chi_1,\ \chi_7,\ \chi_8,\ \chi_9,\
 \chi_{17},\ \chi_{21},\)
There are also three labels of the isolated order-three parameter $s_5$, indexed by $1$, the degree-$Q(Q-1)$ label and $\mathrm{St}$. Evaluate the factors with denominator $3$ using $v_3(Q^2-Q+1)=1$. The degrees of $\chi_{15},\chi_{16}$ have three-part $3^{2a-1}$, so these two labels are excluded. The nine selected characters are rational and field-stable. The unipotent Galois formula fixes the first six, and inversion conjugates $s_5$ to its inverse while the other three labels have distinct degrees. The stated block classification has a unique full-defect block, so these are the height-zero characters of $B_0(S)$.

For $a\ge2$, the stated Sylow normalizer has the form
\(A=C_{3^a}^2,\;
 P=A\rtimes\langle w\rangle,\;
 N_S(P)=P\rtimes V,\; V\cong C_2^2,\)
where $w=\begin{pmatrix}0&-1\\1&-1\end{pmatrix}$. Since $P'=(w-1)A$ and $A/(w-1)A\cong C_3$, we have $P/P'\cong C_3^2$. The chosen involutions of $V$ invert the two quotient coordinates separately, giving $N_S(P)/P'\cong S_3\times S_3$. Every character of degree prime to $3$ kills $P'$, and the nine characters of this quotient have degree prime to $3$ and are rational. The specified field lift fixes the two quotient coordinates and hence the nine local labels.

For $a=1$, the stated normalizer is $N_S(P)\cong SU_3(2).2$, where $P=3_+^{1+2}$ and $N_S(P)/P\cong SD_{16}$. Put $Z=P'=Z(P)$. The characters of degree prime to $3$ factor through $N_S(P)/Z\cong C_3^2\rtimes SD_{16}$. A Singer subgroup $C_8$ is transitive on the eight nonzero vectors, with stabilizer $C_2$. Clifford theory gives seven inflated $SD_{16}$ characters and two characters from the nonzero orbit, again nine in total. The first seven are $\tau$-fixed because their values involve two-power roots. On the nonzero orbit, $\tau$ inverts the $C_3^2$ character, and central $-I$ restores it without changing either $C_2$ label. The Johansson base pairing of \cite[Proposition 5.1(b)]{JohanssonSuzukiRee} supplies its field and $\mathcal H_3$ equivariance.

For $a\ge2$, the nine global and local labels are fixed by both the field action and $\mathcal H_3$. Choose a pairing of these sets. For $a=1$, retain the Johansson pairing. The local three-centralizer is a three-group, so its unique full-defect block is principal and is the Brauer correspondent of $B_0(S)$. On the actual odd cyclic outer inertia, choose the unique $\tau$-fixed extension of each member of the pair. Their mixed comparison functions are $1$.

On each intermediate group, the unique $\tau$-stable local cover induces to the unique $\tau$-stable global cover. Its local defect group intersects $S$ in $P$, so block induction is defined. Common quotient lines supply the coefficients, and the stated inner-kernel and block-Butterfly construction carries the same pair to the ambient group. The fixed field lifts normalize the same Sylow subgroup, so the matched maximal pairs used in block induction are the ones already identified in the base principal blocks. The nonprincipal three-blocks have the separate source pairings and actual defects described below.
\end{proof}

\begin{lemma}\label{lem:SR-large-three-cyclic-compact}
Retain the setting of Lemma~\ref{lem:SR-large-three-principal-compact}.
\begin{itemize}
\item[(i)] The five nonprincipal source types have the stated centralizers and rank-one or toral source pairings.
\item[(ii)] For the last three cyclic source types, the stated actual normalizer models and rooted Dade--Green construction give the mixed and intermediate block relations.
\end{itemize}
\end{lemma}
\begin{proof}
(i) The five nonprincipal source types have the following centralizers, with $A=C_{3^a}$, namely
\[
 (Q+1)\times SL_2(Q),\; (Q+1)^2,\;
 (Q-1)\times SL_2(Q),\;
 (Q-1)(Q+1),\; Q^2-Q+1.
\]
At the rank-one source $H=SL_2(Q)$, the principal block has cyclic defect $A$ and local quotient $A\rtimes C_2$. The source pairing is
\(1_H\leftrightarrow1,\;
 \mathrm{St}_H\leftrightarrow\mathrm{sgn},\;
 \chi_{[\alpha]}\leftrightarrow
 \operatorname{Ind}_{A}^{A\rtimes C_2}(\alpha),\)
where $1\ne\alpha\in\operatorname{Irr}(A)$ and $[\alpha]=\{\alpha,\alpha^{-1}\}$. The global degrees are $1,Q,Q-1$. Tensor this pairing with the same torus color and retain the prime-to-three head for the first and third source types. The pure torus types use the identity on their colors. Field and Galois actors apply their power maps to the same head and color. Passage from this source pairing to the actual global and normalizer blocks uses the classifications and transports specified below.

(ii) The last three source types have cyclic defects $R\cong C_{3^a},C_{3^a},C_3$, with respective inertial indices $2,1,1$. When $R=C_3$, use the actual normalizer $N=C\rtimes\langle\iota\rangle$, where $C=SU_3(Q)$, $Z(C)=R$ and $\iota$ is the transpose-inverse graph involution. This includes the last source for every $a$, and the other two sources when $a=1$.

Put $U=U_3(Q)$. The group orders have three-parts $|C|_3=3^{2a+1}$ and $|U|_3=3^{3a+1}$. For $\xi\in\operatorname{Irr}(U)$, the unitary semisimple-centralizer and degree formulas give $\xi(1)_3\le3^{2a}$. Indeed, the rank-three unipotent degrees have three-part $1$, and each semisimple centralizer has three-part at least $3^{a+1}$. The three torus contributions have three-parts $3^{3a}$, $3^{2a}$ and $3^{a+1}$ \cite[Sections 4--5]{ThiemVinrootUnitary}.

Let $c$ be a block of $C$ with central defect $Z(C)$, and take $\chi\in\operatorname{Irr}(c)$. The cyclic defect gives $\chi(1)_3=3^{2a}$. For $\xi\in\operatorname{Irr}(U\mid\chi)$, the quotient $U/C$ is cyclic, so $\xi|_C$ is multiplicity-free. Its number of constituents is the number of quotient lines stabilizing $\xi$. Comparison on the scalar center forces each such line to have cube $1$. If there were three constituents, then $\xi(1)_3=3^{2a+1}$, contrary to the preceding bound. Hence $\xi|_C=\chi$. In particular, these central-defect characters are $U$-invariant and have irreducible $U$-lifts.

Let $\tau$ fix two-power roots and invert odd roots. For the specified unitary characters, transpose-inverse sends $\xi$ to $\overline\xi$. The unitary character formula places their values in the stated odd cyclotomic field, so $\xi^\tau=\overline\xi$. Restriction gives $\chi^\tau=\chi^\iota$ for the central-defect characters above. Their $U$-invariance absorbs a diagonal correction in the actual graph lift.

For the corresponding root block $c$, the cyclic inertial index is $1$, and its three ordinary characters have equal degree. In the first two cyclic source types that degree is $d_4=(Q-1)(Q+1)(Q^2-Q+1)$, while in the final type it is $d_6=(Q-1)(Q+1)^2$. Both degrees are odd. If $\chi^\iota\ne\chi$, the relation above makes $\operatorname{Ind}_C^N\chi$ fixed by $\tau$. If $\chi^\iota=\chi$, its two extensions to $N$ differ by the graph sign. For either extension $\Psi$, the involution trace is an integer satisfying $\Psi(\iota)\equiv\chi(1)\equiv1\pmod2$. It is nonzero, so $\tau$ cannot exchange the two extensions. Both are $\tau$-fixed. This applies to the first two cyclic types when $a=1$ and to the last type for all $a$. When $a\ge2$, the first two use the stated rank-one torus and inversion model.

On these actual cyclic blocks, use the same jointly equivariant Dade--Green construction as above. The exceptional multiplicity exceeds $1$ except for the first cyclic type with $a=1$. There the three source degrees are a common positive factor times $1,Q,Q-1$, so the unique smallest-degree character gives a mixed-stable distinguished label. Inverse-parameter transport fixes the global characters under $\tau$. The joint naturality of the rooted Dade--Green map identifies the same $\tau$ action on its exceptional parameters. Its unique $\tau$-fixed odd-inertia extensions lie in the matched unique $\tau$-stable covers. Their restrictions and common quotient twists therefore give all intermediate block identities, \cite[Lemma 1.10]{ChenReduction} transports this same pair to the full ambient group.
\end{proof}

\begin{lemma}\label{lem:SR-large-three-ranktwo-compact}
Retain the setting of Lemma~\ref{lem:SR-large-three-principal-compact}. For the first two nonprincipal source types with rank-two defect $R$, the stated toral parameter and inertia-label pairing identifies the actual Brauer correspondent and satisfies the mixed and intermediate block relations.
\end{lemma}
\begin{proof}
For the first two source types, let $T$ be the torus of order $(Q+1)^2$ and put $R=T_3\cong C_{3^a}^2$. The actual local model is
\(C_S(R)=T,\;
 N=N_S(R)=T\rtimes W,\;
 W\cong GL_2(3).\)
The two nontrivial three-prime heads $s$ have centralizers $(Q+1)\times SL_2(Q)$ and $T$, with respective stabilizers $W_s\cong C_2$ and $1$. For a color $t\in R$, put $W_{st}=W_s\cap W_t$. In the first case, the involution $W_s$ gives $R=R^+\times R^-$, with each factor cyclic of order $3^a$. If $t\in R^+$, the centralizer has an $A_1$ factor with labels $1,\mathrm{St}$. Otherwise it is a torus with one label. In the second case there is always one torus label.

The block classification in \cite[Section 5, Tables 3--4]{MalleInductiveAM} gives one block $B_s$ for each head of types $2$ and $3$, parametrized by the pairs $(t,\eta)$. In both cases $|C_S(st)|_3=3^{2a}$, and the source unipotent degrees are three-units. Jordan's degree formula then gives $\chi_{st,\eta}(1)_3=3$, so each character in these blocks has height zero. The respective parameter counts are $3^a(3^a+3)/2$ and $3^{2a}$. They retain the nontrivial head $s$.

Write $T=T_{3'}\times R$. The correspondence of
\cite[Section 5, Tables 3--4 and the paragraph following Table 4]{MalleInductiveAM}
uses the same semisimple head $s$ globally and locally.
For types $2$ and $3$, its maximal toral root is the block
$c_s$ of $T$ labelled by $\theta_s\in\Irr(T_{3'})$.
Thus $(R,c_s)$ is a maximal $B_s$-Brauer pair.
Brauer's first main theorem identifies its normalizer
block with the actual correspondent $b_s$ of $B_s$.
This identifies the blocks before any character count is used.
The inertia quotient of $\theta_s$ is $W_s=C_2$ or $1$.
Its odd-order extension and Fong--Reynolds correspondence
reduce the local block to $R\rtimes W_s$.
For $W_s=C_2$ this is
$R^+\times(R^-\rtimes C_2)$.
The second factor has normal cyclic Sylow three-subgroup
$R^-$ and centralizer $R^-$, so Brauer's first main theorem
gives its unique three-block. The factor $R^+$ is a
three-group. If $W_s=1$, the whole quotient is a three-group.
Hence in both cases the specified head determines exactly
one normalizer block, with defect $R$.
 For $\theta_{st}=\theta_s\theta_t$, the inertia quotient $W_{st}$ is $1$ or $C_2$. In the latter case, the two extensions of the odd-order character $\theta_{st}$ differ by sign, exactly one has odd order. Denote it by $\Lambda(\theta_{st})$. Clifford theory gives the local characters
\(\psi_{st,\eta}
   =\operatorname{Ind}_{T\rtimes W_{st}}^N
      \bigl(\Lambda(\theta_{st})\,\eta\bigr).\)
Their degrees are $(2^4\cdot3)/|W_{st}|$, with three-part $3$, and they exhaust the local block. Match the $A_1$ labels $1,\mathrm{St}$ with $1,\mathrm{sgn}$ when $W_{st}=C_2$. Otherwise use the unique label.

The odd-order extension $\Lambda(\theta_{st})$ is intrinsic, so field and Galois actors transport it with the same parameter $st$. The labels $1$ and $\mathrm{sgn}$ are fixed. Thus the global and local labels have the same mixed action, retaining $s$ when a field actor moves between blocks. Under $\tau$, central inversion in $W$ restores the inverse torus character and fixes its stabilizer label. The global $A_1$ labels are fixed as well, so both sides are $\tau$-fixed. On the actual character inertia the quotient by $S$ is
odd cyclic. Lemma~\ref{lem:odd-cyclic-involution} therefore
supplies the block relation for these same characters at
every intermediate group and for every coefficient.
The maximal Brauer root was identified above, so the local
endpoint is the correspondent of $B_s$ itself.
Consequently both nonprincipal rank-two three-block types
satisfy the inductive condition, with their full field
and Galois stabilizers.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:SR-large-ree-odd}.
Lemmas~\ref{lem:SR-large-cyclic-tori-compact}--\ref{lem:SR-large-short-cyclic-compact} cover the primes $\ell\geq5$. For $\ell=3$, Lemmas~\ref{lem:SR-large-three-principal-compact}--\ref{lem:SR-large-three-ranktwo-compact} give the principal and nonprincipal source pairings, including the rank-two blocks and their actual defects.
\end{proof}

\section{Small groups and their covers}\label{sec:suzuki-ree-boundary}
\begin{proposition}\label{prop:SR-boundary}
The group ${}^2G_2(3)'\cong\mathrm{PSL}_2(8)$ and the Suzuki group $\mathrm{Sz}(8)$ satisfy the inductive Alperin--McKay--Navarro condition at every prime. For $\mathrm{Sz}(8)$ the construction includes every central character of its universal cover $2^2.\mathrm{Sz}(8)$.
\end{proposition}
\begin{proof}
The boundary group $S=\!{}^2G_2(3)'\cong PSL_2(8)$ has trivial Schur multiplier, order $2^3\cdot3^2\cdot7$, and $A=\operatorname{Aut}(S)=S\rtimes 3$. For $p=2,3,7$, the modular block tables \cite{ModularAtlas} give one positive-defect block in each of $S$ and $A$, namely the principal block. The defects in $S$ are $3,2,1$, respectively, and those in $A$ are $3,3,1$.

Let $P\in\operatorname{Syl}_p(S)$ and $\Gamma=N_A(P)$. Retain the $\Gamma$-stable local group $M$ and the mixed pairing and extensions of \cite[Proposition 5.11]{JohanssonSuzukiRee}, with $N_S(P)\le M<S$. Brauer correspondence makes $B_0(M)$ the unique full-defect block of $M$, so the pairing is between the principal height-zero sets. For $p=2,7$, the subgroup $P$ remains Sylow in $A$. An actual inertia subgroup between $S$ and $A$ has cyclic quotient of order at most $3$. The selected extensions and their common quotient twists retain $p'$-degree and lie in the unique full-defect blocks. The local principal block induces to the global principal block.

For $p=3$, the subgroup $P$ is not Sylow in $A$. If the inertia is larger than $S$, the quotient $A/S$ is a three-group and $B_0(S)$ has a unique cover in $A$. Put $L=M\Gamma$. The local quotient $L/M$ is also a three-group, and its principal block has a unique cover. Choose $Q_3\in\operatorname{Syl}_3(L)$. Since $\bigl(\lvert A\rvert/\lvert L\rvert\bigr)=\bigl(\lvert S\rvert/\lvert M\rvert\bigr)$ is prime to $3$, the subgroup $Q_3$ is Sylow in $A$ and can be chosen with $Q_3\cap S=P$. Hence $C_A(Q_3)\le N_A(P)\le L$, and $B_0(L)^A=B_0(A)$. The original representations and common quotient twists therefore satisfy the actual intermediate-block relations. Pull back both representations through the same section and apply \cite[Lemma 1.10]{ChenReduction}. The resulting pair on the full semidirect ambient retains the common factor, centralizer scalar and mixed comparison functions. The nonsylow exact-defect sets are empty by the block data and Brauer correspondence.

For the exceptional Suzuki cover, let $S=Sz(8)$ and let $U=2^2.S$ have center $Z\cong C_2^2$. Its outer group $C_3$ cyclically permutes the three nontrivial characters of $Z$ \cite{RobinsonSuzukiCenter}. Every $\lambda\in\operatorname{Irr}(Z)$ is rational. Thus the mixed automorphism and Galois stabilizer of a character above nontrivial $\lambda$ has no nontrivial outer image. Galois action fixes $\lambda$, whereas the outer element moves it.

For $p\in\{5,7,13\}$, a positive defect group is a Sylow subgroup $P\cong C_p$. The actual normalizers in $S$ are $5\rtimes 4$, $7\rtimes 2$ and $13\rtimes 4$, respectively, so $C_S(P)=P$. The central extension has $C_U(P)=Z\times P$. Its $p$-blocks are indexed by $\lambda\in\operatorname{Irr}(Z)$, and the normalizer fixes each label. Brauer's first main theorem gives one positive-defect block $B_\lambda$ above each $\lambda$ and its unique local correspondent. The central-character-preserving pairing of \cite[Proposition 5.11]{JohanssonSuzukiRee} matches these actual blocks.

Fix $\lambda\ne1_Z$ and put $K=\ker\lambda$ and $V=U/K\cong2.Sz(8)$. The paired characters descend to $V$ and its local quotient with the same nontrivial central character $\overline\lambda$. Use genuine representations of the two base characters. Their factor sets are $1$, their common central scalar is $\overline\lambda$, and the unique block on this central line gives the base block relation. The actual mixed inertia induces only inner automorphisms. In the specified block-Butterfly transport, choose the same section on both sides and a common scalar map satisfying $\mu(cz)=\mu(c)\overline\lambda(z)$. This retains the central character and intermediate block comparisons. The outer $C_3$ orbit transports the fiber to the other two lines.

For $\lambda=1_Z$, the central quotient is $S$. At each odd prime $5,7,13$, use the same toral pairing and the involution $\tau$ fixing two-power roots and inverting odd roots. The torus inversion and complement-label argument above makes the global and local base characters $\tau$-fixed. Their actual outer inertia has order $1$ or $3$, so the unique $\tau$-fixed extension and unique $\tau$-stable cover give the block comparison with every common quotient twist. At $p=5$, the outer three-part centralizes $P$. The uniqueness used here is that of the $\tau$-stable cover.

At $p=2$, the block data of \cite{ModularAtlas} give
the principal block and a defect-zero Steinberg block for
$S=Sz(8)$. Their inverse images in $U$ have Sylow defect
and central defect, respectively. A height-zero character
in the principal block of $U$ has odd degree. Its
representation has trivial determinant because $U$ is
perfect, so every element of $Z$ acts trivially.
The inflation construction in
\cite[Lemma 5.1 and Proposition 5.3]{JohanssonDefining}
gives the same conclusion for the matched local character
and retains the mixed associated pair.

On $S$ the local group is $N_S(P)=P\rtimes 7$, and
$\Aut(S)=S\rtimes 3$. The Borel pair and its mixed extensions
are those of \cite[Proposition 5.3]{JohanssonDefining}.
To compare their blocks, a field actor centralizing $P$
must act trivially on its central root subgroup
$\mathbb F_8^+$. Hence its image in $\operatorname{Out}(S)$
is trivial. The torus acts faithfully on this root subgroup,
so $C_{\Aut(S)}(P)=Z(P)$. Every odd-order trace-test
actor centralizing $P$ therefore has trivial action image.
On both associated representations its trace is its odd
degree, and the normalized residues are $1$ in
characteristic two. The block trace criterion gives
all intermediate-block identities for this same pair.

For $U$, an odd-order actor centralizing a Sylow subgroup
also centralizes its quotient $P$ in $S$.
The kernel of $\Aut(U)\longrightarrow\Aut(S)$ is trivial.
An automorphism acting trivially modulo $Z$ would give a
homomorphism $U\longrightarrow Z$, and $U$ is perfect.
Thus the same odd-order trace test has trivial action
image on $U$. The inflated models have the same odd
degrees. The additional central two-kernel acts trivially.
This proves the block comparison on the universal cover,
not merely on $S$. At central defect the local subgroup
is $U$ and the identity correspondence applies. All other
noncentral nonsylow exact-defect sets are empty by the
block classification and Brauer correspondence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family-suzuki-ree}]
Primes not dividing the covering group give the identity
case. For the defining primes of the generic Suzuki and
small Ree groups, use Section~\ref{sec:suzuki-ree-defining}.
For ${}^2F_4(2^f)$, $f\geq3$ odd, use the Borel pair and
block trace comparison in Section~\ref{sec:large-ree-two}.
These arguments retain the original mixed representations.

For Suzuki groups at odd primes,
Section~\ref{sec:suzuki-odd} gives the toral bijection,
identifies its Brauer block by the prime-to-$p$ head,
and verifies the hypotheses of
Lemma~\ref{lem:odd-cyclic-involution} on each character
inertia. Hence its same pair satisfies the required
block relation for every intermediate group and coefficient.
For the small Ree groups,
Section~\ref{sec:small-ree-nondefining} treats the split
torus, the prime two, and the nonsplit tori.
The real-character cases use
Lemma~\ref{lem:odd-cyclic-involution} with complex
conjugation. The principal toral labels instead use the
principal extensions constructed there on the $p'$- and
$p$-parts of the cyclic outer inertia. Their restrictions,
common quotient twists and Brauer's third main theorem
give the same intermediate-block relation.

For the large Ree groups, the list in
Section~\ref{sec:large-ree-odd} exhausts the odd-prime
positive-defect blocks. At $p\geq5$, the long-torus
cases use the principal extensions, real regular pairs,
and the block-trivial local twists at the isolated
order-three head. The short-torus cases use the
$\tau$-fixed full-defect pairs and their odd cyclic
inertia. The remaining blocks have cyclic defect and
use the joint Dade--Green map constructed there.
Its fixed distinguished label treats exceptional
multiplicity one, and the same involution determines
the upper block comparison. At $p=3$, the principal
block is treated for both valuations of $Q+1$.
The five nonprincipal types comprise the three cyclic
sources and the two toral rank-two sources.
For the latter the maximal Brauer root and the
odd-order local extension give the actual blockwise
bijection. Lemma~\ref{lem:odd-cyclic-involution} gives
its upper relation. Thus no nonprincipal type is
inferred from a principal-block correspondence.

The boundary group ${}^2G_2(3)'$ and every central
character of the universal cover of ${}^2B_2(8)$ are
handled in Section~\ref{sec:suzuki-ree-boundary}.
The Tits group is handled independently in
Proposition~\ref{prop:tits-i-amn}.
For every noncentral radical subgroup not occurring
as a block defect, both exact-defect sets are empty
by Brauer's first main theorem. Central radicals use
the identity correspondence. Finally, the same-pair
transport of \cite[Lemma 1.10]{ChenReduction} gives
the semidirect ambient and common central character
in each case. These are all the requirements of
\cite[Definition 1.4]{ChenReduction}.
\end{proof}

\chapter{$G_2$, $F_4$ and ${}^3D_4$}

\begin{theorem}\label{thm:family-g2-f4-triality}
Let $S$ be a finite simple group of type $G_2$, $F_4$ or ${}^3D_4$, and let $p$ be any prime.
Then $S$ satisfies the inductive Alperin--McKay--Navarro
condition at $p$.
\end{theorem}
\section{Blocks in defining characteristic}\label{sec:GF-defining}
\begin{proposition}\label{prop:GF-defining-trace}
Let $X=G_2(q)$ or $F_4(q)$ in the simple centerless range and let $p\mid q$. The defining-characteristic associated pair has the common centralizer trace required by Proposition~\ref{prop:defining-common-trace}. Hence it satisfies all ordinary intermediate-block relations, including the exceptional graph-field action.
\end{proposition}
\begin{proof}
Let $X=G_2(q)$ or $F_4(q)$ in the ordinary simple, centerless range. Fix the defining-characteristic associated pair of \cite[Corollaries 7.298 and 7.302]{GMdraft}, using \cite{RuhstorferDefining,JohanssonDefining} in their stated ranges. The principal block is the only positive-defect block, and its height-zero set is $\Irr_{p'}(X)$. The Steinberg defect-zero block uses the identity. The extra Schur-cover fibres are treated by the explicit constructions in Propositions~\ref{prop:G2-small-boundary-construction} and \ref{prop:G2-four-cover-construction}, and by the $F_4(2)$ treatment below.

Let $U$ be the standard maximal unipotent subgroup and put $B=N_X(U)$. Consider a $p'$-element in the pointwise centralizer of $U$ in an implementing group. Its action on $X$ normalizes $U$, so it is represented by an inner element of $B$ followed by a field or exceptional graph-field automorphism. In characteristic $2$ for $F_4$, and characteristic $3$ for $G_2$, the exceptional graph map $\gamma$ exchanges long- and short-root simple coordinates and satisfies $\gamma^2=F_p$. An odd $\gamma$-word moves independent simple-root coordinates, so it cannot fix $U$ pointwise. An even word is a field word.

The remaining actor has the form $\operatorname{Int}(ut)F_p^j$, with $u\in U$ and $t$ in the standard torus. On each simple-root coordinate, the root-height filtration gives $\alpha(t)a^{p^j}=a$ for $a\in\mathbb F_q$. Taking $a=1$ yields $\alpha(t)=1$, and varying $a$ then yields $f\mid j$. Every simple root is trivial on $t$, since the adjoint torus has trivial center, $t=1$. The remaining inner action comes from the $p$-element $u$ and is trivial for a $p'$-actor. This calculation uses filtration coordinates also in bad characteristic. Moreover, $\bigl(\lvert X\rvert/\lvert B\rvert\bigr)$ is the number of Sylow $p$-subgroups, so $\bigl(\lvert X\rvert/\lvert B\rvert\bigr)\equiv1\pmod p$. The common implementing kernel gives equal normalized centralizer scalars on the defining-characteristic pair. Proposition~\ref{prop:defining-common-trace} supplies its intermediate-block relations, retaining the exceptional graph return.
\end{proof}

\section{Blocks with toral sources}\label{sec:GF-odd}
\begin{proposition}\label{prop:GF-cyclic-and-Levi}
Let $\ell\nmid q$ be odd. If $X=G_2(q)$ and $\operatorname{ord}_\ell(q)\in\{3,6\}$, or $X=F_4(q)$ and $\operatorname{ord}_\ell(q)\in\{8,12\}$, the positive-defect blocks have cyclic Sylow defect and admit the rooted cyclic correspondence with its ordinary and mixed block relations. A block whose full dual centralizer lies in a proper Levi is transported through that Levi on its actual maximal Brauer pair.
\end{proposition}
\begin{proof}
Let $\ell\ne p$ be odd, and put $d=\operatorname{ord}_\ell(q)$. Take $d\in\{8,12\}$ for $F_4$ and $d\in\{3,6\}$ for $G_2$. The fundamental degrees are $2,6,8,12$ in type $F_4$ and $2,6$ in type $G_2$, so the corresponding cyclotomic factor occurs once in the group order. In these periods $\ell$ is prime to the Weyl-group order and the Sylow subgroup $P$ is cyclic. The torus normalizer calculation of \cite[Corollaries 7.298 and 7.302]{GMdraft} gives $N_X(P[\ell])=N_X(P)$. If $D\le P$ is a nontrivial defect subgroup, then $D[\ell]=P[\ell]$. Every subgroup of cyclic $P$ is characteristic, so
\(N_X(D)\le N_X(P[\ell])=N_X(P)\le N_X(D)\)
This gives the actual normalizer $N_X(D)=N_X(P)$ for each nontrivial $D\le P$. For each root block, apply the rooted cyclic-block system with its original relative complex, block-stabilizing field or graph returns, Galois action and upper coefficients. Proposition~\ref{sec:D-cyclic-Sylow-pair} gives this rooted pair on the cyclic Sylow subgroup, with the same relative complex and upper coefficients. Defect-zero blocks use the identity.

For a nonisolated semisimple $\ell'$-parameter $s$, let $L^*=C_{X^*}(Z^\circ(C_{X^*}(s)))$ be the associated proper dual Levi. If $t\in C_{X^*}(s)$ is an $\ell$-element, then $s$ and $t$ are the coprime-order parts of $st$ and are powers of $st$. Consequently $C_{X^*}(st)\le C_{X^*}(s)\le L^*$. Thus $L^*$ contains the centralizers for the whole $\ell$-series, including nontrivial colors $t$.

The proper Levi factors have types $A$, $B$ and $C$ for $F_4$, and type $A_1$ or a torus for $G_2$. Use the whole-block induction and local Brauer construction with the same source block and actual defect subgroup, followed by the relevant lower-rank system. Field and Galois operations transport the canonical Levi $L^*$. Where the exceptional graph-field map occurs, it transports the long- and short-root Levi data and the corresponding $B/C$ models. The induced finite-group isomorphism gives the same transport on the cohomology and Brauer sides. For $F_4(q)$ with $q>2$, the complete upper-block comparison is proved in Proposition~\ref{prop:F4-proper-Levi}. Its global Morita module and local Brauer corner use the same maximal pair and all coefficient spaces. The exceptional finite covers are treated separately below.
\end{proof}

\begin{proposition}\label{prop:F4-proper-Levi}
Let $X=F_4(q)$, where $q>2$, and let $\ell\nmid q$.
Every block in $\mathcal E_\ell(X,s)$ with non-quasi-isolated
$\ell'$-parameter $s$ satisfies the inductive
Alperin--McKay--Navarro condition.
\end{proposition}
\begin{proof}
Take the canonical proper Levi $\mathbf L^*$ containing
$C_{\mathbf X^*}(s)$ and put $J=\mathbf L^F$.
The centralizer is connected, since the dual group of type
$F_4$ is simply connected. The stabilizer of its series in
$N_X(\mathbf L)$ is therefore $J$. After an $\mathbf L^*$-conjugacy,
a stabilizing element centralizes $s$ and hence belongs to
$\mathbf L^*$. The finite statement follows by Lang's theorem.
The derived factors of $\mathbf L$ have types $A$, $B$ and $C$.
Theorems~\ref{thm:family-linear}, \ref{thm:family-unitary},
\ref{thm:family-odd-orthogonal} and
\ref{thm:family-symplectic} give their strong systems.
The actual-derived assembly of Section~\ref{sec:D-proper-Levi}
then gives $\Phi_c$ on each $J$-block $c$, including the finite
central-isogeny cosets and its whole central character.

Use the whole-series complex of
\cite{BonnafeRouquierMorita,BonnafeDatRouquierII} and its local
normalizer construction in \cite[Section 5]{RuhstorferJordan}.
For the block $B$ corresponding to $c$, choose their common
maximal Brauer pair with defect $D$. Write $R$ for its global
Morita correspondence and $R_D$ for the local correspondence
from $N_J(D)$ to $N_X(D)$. The required character map is
$\Omega_B=R_D\Phi_cR^{-1}$. Both arrows preserve heights and
primitive block corners. Moreover, for every $\ell$-element
$u$ commuting with $s$, the containment
$C_{\mathbf X^*}(su)\le C_{\mathbf X^*}(s)\le\mathbf L^*$
holds. Thus the construction applies to all ordinary
constituents of the block, with the integral projector
$e_s^J$ throughout.

Use the actual finite-action construction of
\cite[Section 4.20]{Feitdraft} on the whole-series complex.
The degree-zero source stabilizer acts through $J$ and the
common implementing centralizer, so it preserves a radical
with Levi $\mathbf L$. For a generator $a$ of the cyclic
outer image, keep the actual relation $a^m=v\in J$.
The wrapped product rotation satisfies
$\tau^m=\operatorname{diag}(K_v)$, and the corresponding
finite defect is
$\widehat D=\{(d,\varphi d,\ldots,\varphi^{m-1}d)\mid d\in D\}$,
which is isomorphic to $D$. The whole-series centralizer
containment permits the Bonnaf\'e--Dat--Rouquier construction
directly on this product. Its integral Morita cohomology
therefore has the genuine ordinary action, including the
return $v$, rather than merely an invariant isomorphism class.

In characteristic two retain the exceptional generator
$\gamma$ with $\gamma^2=F_2$. Its isogeny transports the
long- and short-root Levi factors and their source models
together. Since $\ell\ne2$, this universal-homeomorphism
transport identifies their Deligne--Lusztig cohomology.
On finite fixed groups it is a group isomorphism and
commutes with the Brauer construction. Thus the same product
construction uses the actual exceptional return. It does
not require a single chosen radical to be fixed by every
mixed actor.

The source-moving comparison is the common-Hom construction
of \cite[Proposition 7.2 and Corollary 7.3]{GMdraft}, with
exceptional isogeny transport as in
\cite[Proposition 7.5]{GMdraft}. More explicitly, for a mixed
return $\theta\sigma$, the commutators with the ordinary
powers $a^j$ have degree zero and belong to $J$.
The resulting coordinate maps transport the product radical
to a second radical with the same disconnected Levi and
preserve the wrapped relation. Apply
\cite[Lemma 3.1]{RuhstorferJordan} to these two radicals.
The coefficient action transports the integral series and
block projectors, giving a twisted-module isomorphism on
the original ordinary Morita model. At the actual defect
normalizer, \cite[Theorem 5.2]{RuhstorferJordan} gives the
corresponding local isomorphism. Tensoring the given source
representations through these two models preserves their
factor sets, central scalars and normalized mixed comparison
functions. The middle source functions cancel in
$R_D\Phi_cR^{-1}$.

For the upper blocks use this same ordinary action on the
concentrated integral Morita cohomology.
\cite[Theorem 1.7(b) and Remark 1.8]{RuhstorferJordan}
gives its ordinary upper Morita functor, also when the
index is divisible by $\ell$. Take the local arrow from
the original permutation complex at $\Delta\widehat D$,
followed by the specified normalizer induction.
\cite[Lemma 1.20 and Remark 1.21]{RuhstorferJordan}
identifies its block square with the Harris--Kn\"orr square
for the same maximal pair. Restriction and tensoring by the
common inverse-factor coefficient commute with these
functors. Consequently every source upper-block identity
passes to the selected global and local models, without
changing the mixed comparison. Canonical Levi transport,
defect conjugacy and the block Butterfly theorem give the
full implementing groups. The center and multiplier of
$F_4(q)$ are trivial for $q>2$.
\end{proof}

\begin{proposition}\label{prop:G2-negative-torus-blocks}
Let $X=G_2(q)$ and let $\ell\ge5$ divide $q+1$. The noncyclic toral $\ell$-blocks, of defect $C_{(q+1)_\ell}^2$, admit the blockwise negative-torus correspondence with compatible ordinary and $\mathcal H_\ell$ extensions on every character inertia.
\end{proposition}
\begin{proof}
For the noncyclic negative-torus blocks of $X=G_2(q)$, let $\ell\ge5$ divide $q+1$. Take the actual negative torus and its two-dimensional $\ell$-part, namely
\[
 T\cong C_{q+1}^2,\; A=T_\ell,\;
 M=N_X(A)=N_X(T)=T\rtimes W,\; W=W(G_2).
\]
Since $|W|=2^2\cdot3$ is prime to $\ell$, the group $A$ is a Sylow $\ell$-subgroup. The toral block classification of \cite[Sections 4.1--4.5]{TangG2TrialityAM} gives this full defect for the noncyclic blocks. A maximal Brauer pair is $(A,b_{\theta_s})$, where $\theta_s$ is the specified $\ell'$-order torus character. For a torus character $\theta_t$ of $\ell$-power order, use the local Clifford parameters
\(\bigl(\theta_s\theta_t,\eta\bigr),\;
 \eta\in\Irr\bigl(W_{\theta_s\theta_t}\bigr).\)
The orbit of $\theta_s$ determines the local root block, and the global block membership uses the same toral classification. Restrict the correspondence of \cite[Corollaries 7.300--7.302]{GMdraft} using these actual source labels, retaining the individual $\theta_s$-orbits. The corresponding global and local base characters are real-valued. Opposition inverts the torus source and fixes the relative labels, while the eligible unipotent labels use the same real model. The cubic cuspidal pair lies outside this prime-to-$\ell$ degree domain because its degree contains $(q+1)^2$.

Let $Y/X$ be the cyclic $\ell'$-inertia layer and $K=Y[B]/X$ its Dade image. On a Dade-full cyclic sublayer, the centralizer criterion of \cite[Theorem 7.4]{RuhstorferSchaefferFryUnipotent} requires the actor to become pointwise trivial on $A$ after an inner correction. The correction lies in $M$, and the only scalar elements of $W$ on $A[\ell]$ are $\pm I$. If a field subgroup has order $2^u>1$, its negative-torus scalar can be represented by $r=p^{f/2^u}$, with
\(r^{2^u}=q\equiv-1\pmod\ell.\)
The two-part of the order of $r$ modulo $\ell$ is $2^{u+1}>2$, so neither scalar $1$ nor $-1$ cancels it. Thus the field part of $K$ has odd order.

When $p=3$, retain the exceptional graph-field map $\gamma$ with $\gamma^2=F_p$. In simple-root coordinates, take the short-root directions $(1,0),(1,1),(2,1)$ and the long-root directions $(0,1),(3,1),(3,2)$. Their nonzero cross determinants have absolute value at most $3$, so the two sets of projective lines remain disjoint modulo $\ell\ge5$. The Weyl group and scalars preserve each set, while an odd $\gamma$-word exchanges them. It therefore cannot be corrected to the identity on $A[\ell]$. The Dade image $K$ lies in the field subgroup and is odd cyclic.

Keep the global and local mixed pair by the torus correspondence. On the odd part of the cyclic ordinary quotient, an invariant real base character has a unique real extension. Indeed, if complex conjugation changes an extension by a quotient line $\lambda$, twisting by the unique square root of $\lambda$ makes the extension real. This normalization is natural under ordinary and Galois transport. Starting with the two extensions having the same mixed comparison, normalize their odd restrictions in this way and extend the correcting quotient lines through the canonical odd projection. For a mixed actor stabilizing the base pair, uniqueness fixes
both real extensions on the odd subgroup. If the two normalizing
lines are $\lambda_g$ and $\lambda_l$, the original common
comparison therefore gives
$\lambda_g^h/\lambda_g=\lambda_l^h/\lambda_l$ on that subgroup.
Their ratio is mixed invariant. Its inflation through the
canonical odd projection is mixed invariant as well, so the
normalized full pair retains the common comparison.

On the Dade-full odd layer, the covering blocks form a free $\operatorname{Lin}(K)$-torsor by \cite[Theorem 7.4]{RuhstorferSchaefferFryUnipotent}. Complex conjugation acts by inversion on the odd translation group and therefore has a unique fixed cover. The normalized global and local extensions lie in these real covers, which correspond under the actual Brauer and Harris--Kn\"orr comparison. At each cyclic intermediate layer, use the restriction of the same normalization. The linear-twist stabilizer in \cite[Corollary 7.5]{RuhstorferSchaefferFryUnipotent} then transports the block anchor through the rest of the $\ell'$-layer. The remaining $\ell$-group quotient has a unique covering block, and all quotient coefficients use the same twist on both sides. The toral classification fixes the domain of this map, and the real-cover anchor together with Lemma~\ref{lem:common-dade-error} gives its upper-block relations on the same mixed pair. Cyclic and defect-zero blocks use the rooted cyclic and identity constructions, respectively.
\end{proof}

\begin{lemma}\label{lem:split-torus-integral-actors}
Let $X=G_2(q)$ or $F_4(q)$, let $\ell\geq5$ divide $q-1$,
and put $A=T_\ell$ for a split maximal torus. The based integral
comparison between the labelled split principal-series lattices
and their actual torus-normalizer lattices is compatible with
ordinary and coefficient transport. It extends over every
ordinary $\ell'$-inertia layer, preserving the source return and
the chosen multiplicity coefficient. The resulting paired
extensions belong to corresponding upper blocks.
\end{lemma}
\begin{proof}
Work over a complete splitting $\ell$-modular valuation ring
$\mathcal O$ and keep each torus-character translate as a distinct
object. At parameter $v=1$, the based transport algebra is a
matrix algebra over the appropriate twisted stabilizer group
algebra on each connected component. Its separability element is
$|W|^{-1}\sum_\alpha\alpha\otimes\alpha^{-1}$, with the sum over
actual arrows and their actual inverses. The source cocycle is
therefore retained. Here $|W|$ is $2^2\cdot3$ or $2^7\cdot3^2$,
so the denominator is an $\ell$-unit.

Put $h=v-1$. The contracting homotopy furnished by this element
kills the successive multiplication two-cocycles in the based
formal deformation. Use normalized cochains relative to the
object idempotents and their source operators. Consequently these
idempotents and the prescribed source returns stay fixed. An
ordinary transporter permutes the based arrows, and a coefficient
transporter applies its automorphism to the arrow scalars and
the source labels. Both carry the displayed separability element
to the corresponding element in the transported component.
The contraction, and hence each successive correction, commutes
with this transport. Induction on the power of $h$ gives a
transport-compatible comparison with the constant algebra that
is the identity modulo $h$.

Choose $v=\sqrt q\equiv1$ in $\mathcal O$. The corrections
converge $\ell$-adically. Coefficient transport uses this same
branch. If $q$ is not a square, $q=p^f$ with $f$ odd and
$p^f\equiv1\pmod\ell$, whence $p$ is a square modulo $\ell$.
The Frobenius at $\ell$ fixes the positive quadratic field
$\mathbb Q(\sqrt p)$, and thus $\mathcal H_\ell$ fixes $\sqrt q$.
The square case is rational. This verifies the compatibility of
the specialization with the coefficient action, as well as with
ordinary field and graph transport.

Let $J$ be an ordinary $\ell'$-inertia subgroup. Use its actual
source operators to form the crossed algebras on the two labelled
families. If a chosen lift satisfies $a^m=u$, the element $u$ is
the prescribed source return, not an independent scalar choice.
The relative normalization above preserves $u$, and equivariance
preserves the action of $a$. Thus the assignment on a crossed
term $x[a]$ is $x[a]\mapsto\Phi(x)[a]$. It respects multiplication,
including the cocycle of the chosen section. It also commutes
with restriction to every subgroup of $J$ and with tensoring by
a common quotient coefficient. In the nonsplit Tits realization
this uses the actual section cocycle throughout. No splitting of
the torus normalizer is needed.

The reduced source line of an $\ell$-power color is trivial.
Since $C_X(A)=T$, the $A$-fixed flags are exactly the flags
indexed by $N_X(T)/T$. Their fixed-flag operators give the
specialized local arrow algebra. Extracting the same simple
multiplicity lattice from the crossed comparison therefore gives
$\overline{\mathcal X}(A)\cong\overline{\mathcal Y}$ for the
paired extension lattices. This is an equality of the full
multiplicity spaces. No primitivity of the reduction is required.
The global block idempotent acts identically on $\mathcal X$,
so its Brauer image acts identically on this nonzero quotient.
The latter is supported on the specified local root block.
The same full-defect Brauer pair consequently identifies the
upper blocks by Brauer correspondence. Restriction gives the
same conclusion on every intermediate $\ell'$ layer.
\end{proof}

\begin{proposition}\label{prop:G2-split-torus-blocks}
Let $X=G_2(q)$ and let $\ell\ge5$ divide $q-1$. The full-defect split-torus correspondences admit integral global and local multiplicity lattices with the same Brauer quotient. Their crossed comparisons give the ordinary intermediate-block relations on the original mixed pairs.
\end{proposition}
\begin{proof}
For the split-torus case, let $X=G_2(q)$ and let $\ell\ge5$ divide $q-1$. Put $A=T_\ell$ for a split maximal torus $T$, $M=N_X(A)=N_X(T)$, and $B=TU$ for the corresponding Borel subgroup. By the toral classification in \cite[Sections 4.1--4.5]{TangG2TrialityAM}, the noncyclic blocks have full defect $A$. Fix a source orbit represented by $\theta_s$ and a colour $\theta_t$, and write $\theta=\theta_s\theta_t$. The integral construction below uses the relative labels of the split-torus correspondence in \cite[Corollary 7.299]{GMdraft}.

Choose a sufficiently large splitting $\ell$-modular system $(\mathcal K,\mathcal O,k)$ and a square root $v=\sqrt q$ with $v\equiv1$ modulo the maximal ideal of $\mathcal O$. Use the actual lattices $V_\theta=\operatorname{Ind}_{B}^{X}\mathcal O_\theta$ and $L_\theta=\operatorname{Ind}_{T}^{M}\mathcal O_\theta$. Since the reduction of $\theta_t$ is trivial, $\overline V_\theta=\operatorname{Ind}_{B}^{X}k_{\theta_s}$. This reduced module is an $\ell$-permutation module. On each $\ell$-subgroup, its monomial basis can be rescaled to a permutation basis because the source line has $\ell'$-order. The reduction argument does not require the original $\theta_t$-lattice to be a trivial-source lattice.

Since $C_X(A)=T$, an $A$-fixed Borel contains $T$. After conjugating $A$ into a maximal torus of that Borel, the torus centralizes $A$ and is therefore $T$. Consequently the fixed flags are indexed by $W=N_X(T)/T$, and their basis gives the Brauer quotient $\overline V_\theta(A)\cong\operatorname{Ind}_{T}^{M}k_{\theta_s}=\overline L_\theta$. This identification is compatible with the prescribed actors preserving $B$ and $T$, including the exceptional graph-field map in characteristic three. For each normalized rank-one intertwiner, the fixed-flag term gives the corresponding local Weyl operator, while the other orbit terms vanish in the Brauer quotient. The actual Tits sign $\theta(h_i(-1))$ is retained.

To compare all source translates simultaneously, put $\Theta=W\theta$ and take the external sums $V=\bigoplus_{\xi\in\Theta}V_\xi$ and $L=\bigoplus_{\xi\in\Theta}L_\xi$. The labels remain distinct summands even if two source characters have the same reduction. The based transporters in \cite[Sections 7.271 and 7.299]{GMdraft} give the corresponding groupoid of arrows. Its neutral corner is governed by the relative Hecke algebra of $W_\theta$.

The integral comparison uses the source-compatible deformation of this based groupoid algebra. Write $h=v-1$ and let $E_h$ be the formal algebra, with specialization $E_0$ at $h=0$. Each connected component of $E_0$ is a matrix algebra over $\mathcal O W_\theta$. Since $|W|=2^2\cdot3$ is an $\ell$-unit, the groupoid arrow basis has the separability element
\(\mathfrak s=\frac1{12}\sum_{\alpha}
                      \alpha\otimes\alpha^{-1}.\)
There are $|W|$ arrows ending at each object, using the actual inverse in the algebra also retains a unit-valued cocycle. The contracting homotopy determined by $\mathfrak s$ removes the successive Hochschild two-cocycles of the multiplication in powers of $h$, giving a formal comparison $E_h\cong E_0[[h]]$ that is the identity modulo $h$. The specified based transport and common actors are required to preserve this construction. Specialization at $h=\sqrt q-1$ then gives the integral comparison $\Phi$, whose reduction is the fixed-flag operator comparison above. This compares the indicated labelled endomorphism algebras and does not assert an integral Morita equivalence for the whole group algebra.

Follow the label $\eta$ from the same $v=1$ branch of the relative algebra. After reduction, the stabilizer of $\theta_s$ can be larger than that of $\theta_s\theta_t$. Consequently an idempotent from the original $\eta$-summand need not remain primitive in the larger algebra. The construction retains that summand and its source label without assuming that its reduction is irreducible.

Let $J$ be the $\ell'$-Hall subgroup of the cyclic ordinary inertia and set $Y_J=X\rtimes J$ and $H_J=M\rtimes J$. Lemma~\ref{lem:split-torus-integral-actors} extends the based comparison to the crossed algebras with the same actual return. Take the same simple multiplicity lattice on both sides. Its Hom extraction gives a global lattice $\mathcal X$ and a local extension $\widehat\psi_J$ with $\overline{\mathcal X}(A)\cong\overline{\widehat\psi_J}$. When the relative label has degree greater than one, the full multiplicity lattice is used. The comparison is a direct summand construction, and the Brauer functor commutes with its direct sums and summands. It also transports the same source return and quotient-line coefficient on both sides.

Let $\mathcal B$ and $\mathfrak b$ be the blocks containing the two extensions. The block idempotent $e_{\mathcal B}$ acts as the identity on $\overline{\mathcal X}$, so its Brauer image acts as the identity on the nonzero quotient at $A$. The isomorphism above puts that quotient in $\mathfrak b$. With the actual full-defect Brauer-pair identification, Brauer's first main theorem makes $\mathfrak b$ the correspondent of $\mathcal B$. Reducibility of the local reduction does not affect this block-support argument. Restriction of the same lattices gives the anchors on the subgroups of $J$.

Finally, compare these extensions with the original full ordinary-inertia pair. Their restrictions to $J$ differ by quotient lines on the two sides. The integral actors of Lemma~\ref{lem:split-torus-integral-actors} give the same mixed comparison on both sides. In the ratio of the two quotient lines this common comparison cancels, so the ratio is invariant under the joint stabilizer. Extending the lines through the canonical projection to $J$ and correcting the original pair therefore preserves its mixed comparison. A stable block has a unique cover across the remaining $\ell$-group quotient, and every ordinary coefficient uses the same quotient twist. Thus Lemma~\ref{lem:split-torus-integral-actors} and the fixed-flag Brauer comparison retain the even part of the Dade image on this same pair. It is not applied at $\ell=3$, where $|W|=2^2\cdot3$ is not a unit and the toral $\ell$-subgroup is not the full Sylow subgroup.
\end{proof}

\begin{proposition}\label{prop:G2-three-block-construction}
Let $X=G_2(q)$ with $3\nmid q$, and choose $\epsilon\in\{1,-1\}$ with $3\mid q-\epsilon$. The principal $3$-block and the nonprincipal noncyclic $3$-blocks admit height-zero correspondences satisfying the ordinary intermediate-block identities and the mixed automorphism--Galois comparison. The constructions retain the extraspecial Sylow case when $v_3(q-\epsilon)=1$.
\end{proposition}
\begin{lemma}\label{lem:G2-three-split-nonprincipal}
Let $X=G_2(q)$, where $3\nmid q$, and choose $\epsilon\in\{\pm1\}$ with $3\mid q-\epsilon$. Put $a=v_3(q-\epsilon)$, $T=T_\epsilon$ and $A=T_3\cong C_{3^a}^2$. In the split case $\epsilon=1$, the fixed-flag construction gives the mixed associated pair and intermediate block identities at the actual nonprincipal noncyclic defect $A$, retaining all height-zero relative labels.
\end{lemma}
\begin{proof}
For the prime $3$, assume $3\nmid q$ and choose $\epsilon\in\{\pm1\}$ with $3\mid q-\epsilon$. Set $a=v_3(q-\epsilon)$, $T=T_\epsilon$ and $A=T_3\cong C_{3^a}^2$. The block classification used in \cite[Section 4.1]{TangG2TrialityAM} makes the principal block the unique block of maximal $3$-defect. The other positive defects are abelian. In the noncyclic abelian case, the defect is $A$, with $C_X(A)=T$ and $N_X(A)=N_X(T)$. For these actual defects, the following fixed-flag comparison constructs the mixed associated pair and its upper-block identities. The non-Sylow abelian case is treated at $A$, rather than replacing it by the principal defect.

First consider a nonprincipal block of defect $A$ and its actual torus source $\theta_s$. Its inertial group $E=W_{\theta_s}$ has order prime to $3$. If $\theta_t$ has $3$-power order, uniqueness of the prime-to-$3$ and $3$-primary parts gives $W_{\theta_s\theta_t}\le W_{\theta_s}=E$. In the split case $\epsilon=1$, each neutral relative Hecke corner therefore has a specialization at $v=1$ whose group order is a $3$-unit. For a corner indexed by $\theta$, its separability element is
\(\mathfrak s_\theta=
 \frac1{|W_\theta|}\sum_{w\in W_\theta}w\otimes w^{-1}.\)
Apply the preceding formal deformation construction separately to these corners. The coherent based transporters of the source construction then carry the corner maps through the labelled groupoid, without averaging over its objects or dividing by $|W|=2^2\cdot3$. Compatibility follows from the same normalized contraction as
in Lemma~\ref{lem:split-torus-integral-actors}. Indeed, a transporter
carries $|W_\theta|^{-1}\sum_w w\otimes w^{-1}$ to the
corresponding separability element of the transported corner.
Thus it carries each successive normalized correction to that
corner's correction. The based source arrows then extend these
corner maps to the full matrix algebra. This construction never
averages over the source objects, so no factor $1/3$ is
introduced by their orbit size. The same source operators give
the crossed comparison on every ordinary $3'$ layer.

The fixed-flag Brauer quotient and block-support argument above do not require $A$ to be a Sylow subgroup of $X$. Here they are used at the actual defect group $A$. On an inertia layer of order prime to $3$, the chosen covering block still has defect $A$, and the actual Brauer pair identifies its local block at $N_Y(A)$. The construction follows every selected height-zero relative label, including characters whose degrees are divisible by $3$. The same integral operators restrict to every cyclic inertia layer. Their fixed-flag Brauer quotient gives the corresponding local corner, while the common quotient line retains the comparison under block induction. Thus the remaining cyclic layers use the same associated pair.
\end{proof}

\begin{lemma}\label{lem:G2-three-principal-endpoints}
Retain the setting of Lemma~\ref{lem:G2-three-split-nonprincipal}, allowing either $\epsilon$. A Sylow three-subgroup is $P=A\rtimes\langle r\rangle$ as in the proof. The stated local endpoint $M$ contains $N_X(P)$ and has principal full-defect block. When $a=1$, the construction uses the separate extraspecial endpoint.
\end{lemma}
\begin{proof}
For the principal block the defect is instead a Sylow
three-subgroup. Choose a three-cycle $r$ in the actual Weyl
complement and write
\(P=A\rtimes\langle r\rangle,\;
 r=\begin{pmatrix}-1&-1\\1&0\end{pmatrix},\;
 r^2+r+I=0.\)
The order formula gives $|X|_3=3^{2a+1}=|P|$. The Smith invariants of $r-I$ are $1,3$, and therefore $|C_A(r)|=3$. If an abelian subgroup $H\le P$ is not contained in $A$, then $H\cap A\le C_A(r)$ and $|H/(H\cap A)|\le3$. Hence $|H|\le9$. For $a\ge2$, this bound is strictly smaller than $|A|=3^{2a}$. Thus $A$ is characteristic in $P$, and $N_X(P)\le N_X(A)=N_X(T)$.

When $a=1$, the order comparison is no longer strict. In fact $(xr)^3=1$ for $x\in A$, and $P$ is extraspecial of order $3^3$ and exponent $3$, with $Z(P)=P'=C_A(r)\cong C_3$. The torus subgroup must not be assumed characteristic in this case. The principal-block construction therefore retains a separate local endpoint containing the actual $N_X(P)$, rather than applying the normalizer containment established for $a\ge2$.

For the principal-block endpoint, $C_X(A)=T$ and the Smith invariants $1,3$ of $r-I$ give $C_X(P)=C_T(r)\cong C_3=Z(P)$. Brauer's first main theorem then gives a unique block of maximal $3$-defect, namely $B_0(X)$. Every character of degree prime to $3$ has full defect, so the set of these characters is exactly $\Irr_0(B_0(X))$.

For $a\ge2$ use $M=N_X(T)$. For $a=1$ use the field-stable
overgroup containing $N_X(P)$ in
\cite[Section 5.3]{JohanssonSuzukiRee}, namely
\(M=\begin{cases}
 \mathrm{SL}_3(q).2,&\epsilon=1,\\
 \mathrm{SU}_3(q).2,&\epsilon=-1.
 \end{cases}\)
The ordinary and $\mathcal H_3$ character and extension data in that reference are used on this endpoint, with the exceptional central-cover fibres kept separate. In either endpoint $C_M(P)=Z(P)$, so the local full-defect block is also principal. The chosen global-to-local correspondence is the same degree-prime-to-$3$ correspondence used in the corresponding field frame.
\end{proof}

\begin{lemma}\label{lem:G2-three-principal-comparison}
With the principal endpoints of Lemma~\ref{lem:G2-three-principal-endpoints}, the selected mixed pair admits the specified principal extensions and satisfies the ordinary intermediate-block identities for all coefficients, including the case $a=1$.
\end{lemma}
\begin{proof}
For the principal normalization in the covering-block comparison, let $N\triangleleft Y$ with $D=Y/N$ cyclic, let $P\in\operatorname{Syl}_3(N)$, and let $Y_2/N=D_2$. Assume $Y_2=N C_{Y_2}(P)$. Let $\chi\in\Irr(B_0(N))$ be invariant under $Y$ and $\mathcal H_3$, and suppose that $\chi$ has a genuine $\mathcal H_3$-invariant extension $\alpha$ to $Y$. Then $\chi$ has a unique $\mathcal H_3$-invariant extension in $B_0(Y)$. Indeed, the Alperin--Dade restriction bijection in \cite[Theorem 2.3 and its proof]{KetchumPrincipalThree} gives a unique principal extension $\gamma$ to $Y_2$. Its uniqueness makes $\gamma$ invariant under $\mathcal H_3$. Write $\alpha|_{Y_2}=\gamma\lambda$ for a line on $D_2$. The automorphism fixing $3$-power roots and cubing all prime-to-$3$ roots fixes $\lambda$, so $\lambda^2=1$. Extend this quadratic line through the projection $D\to D_2$. Twisting $\alpha$ by that line normalizes its restriction to $\gamma$.

The covering blocks over $B_0(Y_2)$ form a torsor for a quotient of the odd prime-to-$3$ quotient lines. Taking $B_0(Y)$ as origin, the same Galois automorphism acts by cubing. Its only fixed point is the origin because the translation group has odd order. Thus the Galois-invariant normalized extension belongs to $B_0(Y)$. If two such principal extensions differ by $\nu\in\operatorname{Lin}(D)$, Galois invariance kills its $3$-primary part and makes the remaining part at most quadratic. Both restrictions equal $\gamma$, so the quadratic part is also trivial. This proves uniqueness. The normalization is natural under ordinary and Galois transport and restricts to the corresponding principal extension on each intermediate subgroup.

In the split case choose the field-fixed Weyl complement. If the field $2$-subgroup has order $2^u$ and generator $\phi=F_p^{f/2^u}$, put $c=p^{f/2^u}$. Since $c^{2^u}\equiv1\pmod{3^a}$ and the $2$-part of $(\mathbb Z/3^a\mathbb Z)^\times$ is $\{\pm1\}$, one has $c\equiv\pm1\pmod{3^a}$. The longest-element lift $z$ is a central involution of the Weyl complement and inverts $A$. Use $\phi$ if $c\equiv1\pmod{3^a}$ and $z\phi$ if $c\equiv-1\pmod{3^a}$. The chosen element centralizes $P$, has the required $2^u$-return, and belongs to the corresponding overgroup of either local endpoint. Thus the Alperin--Dade hypothesis above holds on both sides. In the negative case $q\equiv-1\pmod3$ forces $f$ odd, so there is no field $2$-layer. Retain the actual negative-torus return when choosing the odd lift.

For $a\ge2$, quotienting the principal local corner by its normal prime-to-$3$ torus and then by $P'=(r-I)A$ gives $(A\rtimes W)/P'\cong S_3\times S_3$. Here $A/(r-I)A\cong C_3$, and the two involutions of $W/\langle r\rangle$ independently invert the two factors of $P/P'$. The local characters of degree prime to $3$ have rational models on this quotient. In the split field frame, the field action is either the identity or the inner involution induced by $z$, giving a rational extension. In the negative frame, the unique real extension over the odd field quotient is rational by uniqueness. The original common mixed pair can be adjusted by the same quotient line to use this invariant local extension. For $a=1$, \cite[Lemmas 5.7--5.9]{JohanssonSuzukiRee} construct the invariant character and its compatible extension directly on the $A_2.2$ endpoint.

Normalize both ends of that same pair by the principal extension construction. For an ordinary intermediate quotient $J$, the restrictions lie in the principal blocks of the two intermediate groups. If $J_3$ is its Sylow $3$-subgroup and $Q=P\rtimes J_3$, then $Q\cap X=P$. Thus the containment $N_X(P)\le M$ gives $N_{X\rtimes J}(Q)\le M\rtimes J$. Brauer induction takes the local principal block to the global principal block, and the same quotient line transports the other cyclic coefficients. The principal-block anchors and the common quotient line just constructed verify the intermediate-block identities for the chosen invariant extensions. Applying \cite[Lemma 1.10]{ChenReduction} then transports this same pair, with its mixed comparison and all inverse-factor coefficients, to general implementing groups.
\end{proof}

\begin{lemma}\label{lem:G2-three-negative-nonprincipal}
Retain the setting of Lemma~\ref{lem:G2-three-principal-endpoints} with $q\equiv-1\pmod3$. For a nonprincipal noncyclic $3$-block with actual defect $A$, the stated whole-block toral pairing gives the mixed comparison and the ordinary intermediate-block identities with all coefficients.
\end{lemma}
\begin{proof}
For a nonprincipal noncyclic $3$-block in the negative case, let $q\equiv-1\pmod3$, $T\cong C_{q+1}^2$, $A=T_3$ and $M=N_X(A)=N_X(T)$. Fix the actual maximal Brauer pair $(A,b_{\theta_s})$ and put $E=W_{\theta_s}$. Here $\theta_s$ has order prime to $3$ and $3\nmid|E|$. The whole-block toral parametrization in \cite[Sections 4.1--4.5]{TangG2TrialityAM} uses pairs
\(\bigl(\theta_s\theta_t,\eta\bigr),\;
 \theta_t\in\Irr(A)/E,\;
 \eta\in\Irr(E_{\theta_t}).\)
For a representative, extend $\theta_s\theta_t$ to its stabilizer in the actual torus complement by taking value one on the relative subgroup. Tensor with $\eta$ and induce to $M$. The Fong step uses the orbit under the whole Weyl group. Only the source inertia $E$ is required to have order prime to $3$. Thus the formula is not restricted to characters of degree prime to $3$ in $X$.

The source $\theta_s$ is nontrivial, since otherwise $E=W(G_2)$ would have order divisible by $3$. In the corresponding dual description, the connected centralizer of $s$ has toral, $A_1T$, or $A_1^2$ root type. The $A_2$ centralizer belongs to the excluded order-$3$ source. Because $C_{X^*}(st)\le C_{X^*}(s)$, the relevant unipotent labels remain products of the rank-one labels $1$ and $\mathrm{St}$. On a negative rank-one torus, the Deligne--Lusztig character has the signed form $1-\mathrm{St}$, and the two-factor case is its product. Fixing these sign labels identifies the global characters with the induced local characters for the same pair $(\theta_s\theta_t,\eta)$.

Under Galois--Jordan transport, a coefficient actor sends the semisimple parameter $st$ to its corresponding power and preserves $1$ and $\mathrm{St}$. The extension of the local torus line changes to the extension of its Galois conjugate, and the relative labels here take values in $\{\pm1\}$. Field and Weyl returns transport the same root factors on both sides. Consequently the whole-block pairing is equivariant for the ordinary, $\mathcal H_3$ and mixed actions, with the specified Jordan and torus-source identifications.

Let $z$ be the longest-element lift in the torus complement. It is central in that complement and inverts $T$. On the local side, $z$ returns the inverse torus line while fixing the relative sign label, so each selected local character is real. On the global side, the same opposition returns $(st)^{-1}$ to $st$ and fixes the rational rank-one unipotent labels. The Jordan expression is consequently fixed by complex conjugation, giving real global characters on these nonprincipal rank-one sources.

The congruence $q\equiv-1\pmod3$ implies $p\equiv-1\pmod3$ and $f$ odd. Therefore the ordinary field inertia is cyclic of odd order, with no exceptional graph-field direction. An invariant real character on either side has a unique real extension across its odd cyclic inertia. Indeed, if $\overline\alpha=\alpha\lambda$, choose the unique quotient line $\mu$ with $\mu^2=\lambda$. Then $\alpha\mu$ is real, and uniqueness follows from the odd order of the line group. This applies to the actual negative-torus return without requiring a split local extension. Ordinary and Galois actors preserve realness and hence transport these unique extensions naturally. Their mixed comparison lines are both trivial on the common stabilizer.

On an intermediate layer of order prime to $3$, let $K$ be the Dade image. It is odd, and the Dade-full covering blocks on the global and local sides are $\operatorname{Lin}(K)$-torsors for the same Brauer pair. Complex conjugation inverts the translation group and has a unique fixed cover on each side. The Harris--Kn\"orr comparison commutes with conjugation, so the two unique real covers correspond. The selected extensions lie in those covers. The Dade annihilator then transports the anchor through the rest of the prime-to-$3$ layer, restrictions give the intermediate anchors, and a remaining $3$-group quotient uses the unique-cover step. The same quotient line is used for the other coefficients, and \cite[Lemma 1.10]{ChenReduction} transports the pair to the general ambient. The real-cover uniqueness and the equivariance of Harris--Kn\"orr correspondence establish the covering-block comparison on each cyclic layer, and the same quotient twist gives every coefficient space.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:G2-three-block-construction}.
Lemmas~\ref{lem:G2-three-split-nonprincipal} and \ref{lem:G2-three-negative-nonprincipal} give the nonprincipal noncyclic cases. Lemmas~\ref{lem:G2-three-principal-endpoints} and \ref{lem:G2-three-principal-comparison} give the principal block, retaining the extraspecial case $a=1$.
\end{proof}

\begin{proposition}\label{prop:F4-split-torus-construction}
Let $X=F_4(q)$ and let $\ell\ge5$ divide $q-1$. The full-defect split-torus correspondence admits an integral crossed comparison whose fixed-flag Brauer quotient identifies the actual local block. It satisfies the ordinary and mixed block relations on every character inertia.
\end{proposition}
\begin{proof}
Now let $X=F_4(q)$, let $\ell\ge5$ divide $q-1$, and take a split maximal torus $T$. Put $A=T_\ell$ and $M=N_X(T)$. Since $|W(F_4)|=2^7\cdot3^2$, one has $A\cong C_{(q-1)_\ell}^{\,4}\in\operatorname{Syl}_\ell(X)$. Every root is nontrivial on $A$, so its connected centralizer is $T$. The possible component group is both an $\ell$-group and a subgroup of the $\ell'$-group $W(F_4)$. Thus $C_X(A)=T$ and $N_X(A)=N_X(T)=M$. In the good-prime classification of \cite[Section 5.1]{AnHissLubeckF4}, a block is attached to an $e$-cuspidal pair $(L,\vartheta)$ and has defect $Z(L)_\ell$. This construction treats the full-defect case $L=T$. Cases with $L\ne T$ have their own source and defect data, exhausting the prime-to-$\ell$ degree characters does not include them.

Fix a torus source $\theta_s$, a colour $\theta_t$, and write
$\theta=\theta_s\theta_t$, $\Theta=W\theta$. For the split
Borel $B=TU$, take the external sums of the actual lattices
\(V=\bigoplus_{\xi\in\Theta}
       \operatorname{Ind}_B^X\mathcal O_\xi,
 \;
 L=\bigoplus_{\xi\in\Theta}
       \operatorname{Ind}_T^M\mathcal O_\xi.\)
These lattices use one-dimensional sources without dividing by $|T|$. The based monodromic transport for $F_4$ is the one used in \cite[Section 7.285]{GMdraft}. Its integral deformation uses the separability element of the labelled groupoid algebra
\(\mathfrak s=\frac1{2^7\cdot3^2}\sum_\alpha
                         \alpha\otimes\alpha^{-1}.\)
All denominators are $\ell$-units. As in the split $G_2$ construction, the contracting homotopy for this element compares the formal based deformation with its specialization at $v=1$. The choice $v=\sqrt q\equiv1$ then gives the corresponding integral comparison. This uses the same actor-compatible based transport and source lattice throughout.

Keep the normalizer in its actual Tits model. The arrows and their inverses include the source cocycle and prescribed Tits signs. No group-theoretic splitting $M=T\rtimes W$ is assumed. In characteristic $2$, the exceptional graph-field map has square $F_2$ and transports the simple lifts and coroot subgroups in the same model. The common based transport of \cite[Section 7.285]{GMdraft} includes this action on the actual simple lifts and coroot subgroups. The integral comparison above retains those same arrows and source returns.

Because $C_X(A)=T$, the $A$-fixed flags are indexed by the actual torus-normalizer quotient. Reducing the source lattice and taking its Brauer quotient gives $\overline V(A)\cong\overline L$, with the corresponding rank-one operators on the fixed flags. Extract the same relative multiplicity lattice on both sides. The integral comparison constructed above from the labelled groupoid separability element, applied as in Lemma~\ref{lem:split-torus-integral-actors}, gives a global lattice $\mathcal X$ and a local lattice $\mathcal Y$ for its partner $\psi$, with $\overline{\mathcal X}(A)\cong\overline{\mathcal Y}$. The Brauer image of the global block idempotent acts as the identity on this nonzero quotient. The quotient is supported on the local block labelled by the $W$-orbit of $\theta_s$. The actual Brauer-pair identification and Brauer's first main theorem therefore match the two blocks. The full-defect height-zero domain is the prime-to-$\ell$ degree domain. The cited $F_4$ correspondence supplies its exhaustion with the same source and relative labels.

For the $\ell'$-Hall subgroup $J$ of the ordinary inertia, $2^7\cdot3^2|J|$ is an $\ell$-unit. The crossed comparison in Lemma~\ref{lem:split-torus-integral-actors} uses this same multiplicity lattice and fixed-flag Brauer quotient. It therefore gives the covering-block comparison over $J$ and each of its subgroups, with the actual Tits return. Correct the full cyclic-inertia pair by the quotient-line procedure used in the split $G_2$ case. Then use unique covers for the remaining $\ell$-quotient and the common line for all ordinary coefficients. The final block-butterfly transport uses that same pair. The full-defect split-torus pair consequently has the integral, crossed-algebra and upper-block compatibilities established in Lemma~\ref{lem:split-torus-integral-actors}. It does not cover smaller-defect sources or apply the factor $(2^7\cdot3^2)^{-1}$ at $\ell=3$.
\end{proof}

\begin{proposition}\label{prop:F4-negative-torus-construction}
Let $X=F_4(q)$ and let $\ell\ge5$ divide $q+1$. The full-defect negative-torus correspondence has odd ordinary Dade image, and its unique real covering-block anchors give all intermediate-block relations while preserving the original mixed comparison.
\end{proposition}
\begin{proof}
For the negative torus in $X=F_4(q)$, let $\ell\ge5$ divide $q+1$. Take $T\cong C_{q+1}^{\,4}$, $A=T_\ell\in\operatorname{Syl}_\ell(X)$ and $M=N_X(A)=N_X(T)$. Fix the actual $e=2$ torus source $\theta_s$, all its $\ell$-power colours, and the corresponding full mixed pair from \cite[Sections 7.286, 7.290--7.292 and 7.297]{GMdraft}. The source and chosen Brauer pair determine a whole block. One semisimple series alone is not substituted for that block.

On the $\ell'$-Hall layer of the ordinary inertia, let $K$ be the Dade image. Its elements satisfy the pointwise-defect centralizer condition after an inner correction. Suppose the field part of $K$ contains a subgroup of order $2^u>1$. With $c=p^{f/2^u}$, the negative-torus return gives $c^{2^u}=q\equiv-1\pmod\ell$. Hence the $2$-part of the order of $c$ modulo $\ell$ is $2^{u+1}>2$. A Weyl element cancelling this action on $A[\ell]$ would act there as a scalar. Reduction modulo $\ell$ is faithful on $W(F_4)$. Its kernel is an $\ell$-group while $|W(F_4)|$ is prime to $\ell$. Such an element must therefore be central in $W(F_4)$, whose center is $\{\pm I\}$. Neither scalar cancels $c$, so the field part of $K$ has odd order.

When $p=2$, the exceptional graph-field map $\gamma$ exchanges long- and short-root directions and satisfies $\gamma^2=F_2$. In standard four-dimensional coordinates, long roots have directions $e_i\pm e_j$, with two nonzero coordinates. Short-root directions are represented by $e_i$ and $(\pm e_1\pm e_2\pm e_3\pm e_4)/2$, with one or four nonzero coordinates. Since $\ell$ is odd, these support sizes remain distinct modulo $\ell$. The Weyl group and scalar actions preserve the two sets of projective root lines, while an odd $\gamma$-word exchanges them. Such a word cannot be corrected to the identity on $A[\ell]$. Thus $K$ lies in the field subgroup and is odd, with the actual graph-field return retained.

For the selected full-defect base pairs, opposition inverts the local torus source, and the central longest-element operator returns it with the rational relative labels in the specified Tits model. In the global Jordan model, opposition likewise returns the inverse semisimple parameter and fixes the rational factor labels of these selected pairs. Thus the global characters are real. The nonreal cubic and quartic cuspidal labels are excluded from the relevant negative-period degree cut. This concerns the selected base characters. Their extensions across an even quotient are not assumed real.

Let $E$ be the cyclic ordinary inertia quotient and $E_{2'}$ its odd part. Denote the original mixed-compatible extensions by $\widehat\chi$ and $\widehat\psi$. The restrictions to $E_{2'}$ can be normalized to the unique real extensions, say by quotient lines $\lambda_X$ and $\lambda_M$. Existence and uniqueness follow because squaring is an automorphism of the odd-order group of quotient lines. Indeed, if $\overline\alpha=\alpha\lambda$, twisting by its unique square root makes $\alpha$ real.

For each mixed stabilizer element $a$, uniqueness fixes both real extensions. Since the original two comparison functions agree, the two normalization equations give $(\lambda_X/\lambda_M)^a=\lambda_X/\lambda_M$. Inflate the correcting lines along the canonical projection $E\to E_{2'}$. This projection commutes with every automorphism of the cyclic quotient, so their ratio remains mixed invariant on $E$. Correcting the original full extensions by these lines therefore preserves equality of their mixed comparison functions and normalizes their restrictions on the odd Dade image $K$.

On $K$ the covering blocks form odd-order linear-character torsors. Complex conjugation inverts the torsor action, so each torsor has a unique real member. The normalized extensions lie in these real covers. Harris--Kn\"orr correspondence commutes with conjugation and hence matches them. The Dade annihilator carries this anchor through the remaining $\ell'$-layer. The construction restricts to every intermediate cyclic subgroup, and common quotient twists give its ordinary coefficients. Unique covers across the remaining $\ell$-quotient and the block-butterfly transport consequently give the full block relation on this mixed pair. This argument concerns the full-defect negative-torus sources. The smaller-defect sources retain their own Levi and Brauer pairs.
\end{proof}

\begin{proposition}\label{prop:F4-split-B2-construction}
Let $X=F_4(q)$ and let $\ell\ge5$ divide $q-1$. The blocks with middle $B_2$-cuspidal source, including the two quadratic involution twists when $q$ is odd, admit integral global and local source models with the same actual Brauer quotient and crossed operators. These give the ordinary and mixed block relations on their height-zero correspondences.
\end{proposition}
\begin{lemma}\label{lem:F4-split-B2-brauer-compact}
Let $X=F_4(q)$, let $\ell\geq5$ divide $q-1$, and let $L$, $P_0=LU$ and $A=Z(L)_\ell$ be the middle-node Levi, its parabolic and their central $\ell$-subgroup. The specified cuspidal source lattices have vertex $A$, and their induced global and local models have the same Brauer quotient at the actual defect $A$ as in the proof.
\end{lemma}
\begin{proof}
Consider next the split $B_2$-cuspidal source in $X=F_4(q)$, with $\ell\ge5$ and $\ell\mid q-1$. Let $L$ be the Levi on the two middle nodes and let $P_0=LU$ be the standard parabolic. Set $A=Z(L)_\ell\cong C_{(q-1)_\ell}^{\,2}$, with $C_X(A)=L$ and $N=N_X(A)=N_X(L)$. This defect is smaller than the full torus defect. In particular, the fixed-flag argument for a maximal torus cannot be substituted for the source calculation below.

Let $\rho$ be the cuspidal unipotent character of $L$ in this source. The group $A$ lies in its kernel. Its $B_2$ factor has degree $q(q-1)^2/2$, and $\rho$ has defect zero as a character of $L/A$. Choose a splitting modular system and an $\mathcal O L$-lattice $V$ affording $\rho$. Its reduction is the inflation of a projective simple $k[L/A]$-module. In particular, it is an $\ell$-permutation module with vertex $A$. For a linear $\ell$-power colour $\kappa_t$, put $V_t=V\otimes\mathcal O_{\kappa_t}$. Since $\kappa_t$ reduces to the trivial character, $\overline V_t=\overline V$. The inflated $P_0$-module has the same vertex because $U$ is an $\ell'$-group. A prime-to-$\ell$ central source, when present, is retained on both sides.

The needed Brauer quotient can be stated for an $\ell$-permutation $kP_0$-module $W$ whose vertices are $P_0$-conjugate to $A$. If $N_{P_0}(A)=L$ and $N=N_X(A)$, then
\(\bigl(\operatorname{Ind}_{P_0}^{X}W\bigr)(A)
 \cong\operatorname{Ind}_{L}^{N}W(A).\)
Indeed, decompose the induced module over $N\backslash X/P_0$. A nonzero contribution at $A$ requires $A\le{}^gP_0$ and $W(g^{-1}Ag)\ne0$. The vertex condition places $g^{-1}Ag$ in a $P_0$-conjugate of $A$, equality follows from their equal orders. After multiplying $g$ on the right by an element of $P_0$, it lies in $N$. Thus only the double coset $NP_0$ contributes, with stabilizer $N\cap P_0=L$.

In the present Levi, an element of $U$ normalizing $A$ acts trivially on $A$ after passing to $P_0/U$. The equality $C_X(A)=L$ then makes that element trivial. Hence $N_{P_0}(A)=L$, and $A$ acts trivially on $\overline V$. The general formula becomes
\(\bigl(\overline{\operatorname{Ind}_{P_0}^{X}V_t}\bigr)(A)
 \cong\operatorname{Ind}_{L}^{N}\overline V.\)
Additional $A$-fixed parabolic cosets may exist, but their source Brauer quotients vanish by the vertex argument. This comparison is at the actual defect $A$.
\end{proof}

\begin{lemma}\label{lem:F4-split-B2-unipotent-compact}
Retain Lemma~\ref{lem:F4-split-B2-brauer-compact}. The unipotent $B_2$-cuspidal source has integral global and local models with the same based crossed operators, including the characteristic-two graph--field actor, and these give the ordinary and mixed block relations on its height-zero labels.
\end{lemma}
\begin{proof}
For the unipotent source at colour $t=1$, the relative Weyl group has type $B_2$, with normalized parameters $q^3,q^3$. In the middle-node notation $I=\{2,3\}$, the two relative generators are represented by $w_{0,I\cup\{1\}}w_{0,I}$ and $w_{0,I\cup\{4\}}w_{0,I}$. The source model and exceptional graph-field transport are those of \cite[Proposition 9.9]{Feitdraft}. In characteristic $2$, the graph-field map exchanges the two normalized generators. The scalar of the chosen extension of $\rho$ is retained in both ambient groups.

For a relative orbit $\Theta$ of colours, take the external sums of $\operatorname{Ind}_{P_0}^{X}V_t$ and $\operatorname{Ind}_{L}^{N}V_t$. Fix a source extension on the actual normalizer inertia and a stable lattice. Mackey decomposition and ordinary cuspidality eliminate the non-normalizer terms in characteristic $0$. The integral Hom spaces are torsion-free, so those terms also vanish over $\mathcal O$. Each remaining normalizer term is generated by the selected invertible integral source operator $J_n$. Placing $J_n$ on the corresponding double coset gives the integral Mackey basis. Under the Brauer quotient above, the same $J_n$ is the corresponding local operator. The external summand labels are retained even when colours have the same reduction.

The based Mackey comparison just constructed has the relative action-groupoid algebra as its special fibre. Each neutral stabilizer is a subgroup of $W(B_2)$, of order dividing $2^3$, so its order is an $\ell$-unit. Apply the deformation contraction in the proof of Lemma~\ref{lem:split-torus-integral-actors} with this relative Weyl group and the actual operators $J_n$. The separability element uses each arrow together with its inverse, including the source cocycle. Ordinary transport permutes these pairs, and coefficient transport carries their source scalars to those in the transported component. The normalized contraction therefore commutes with both actions and fixes the object idempotents and the source returns. The branch $v=\sqrt q\equiv1$ is fixed by $\mathcal H_\ell$, by the same quadratic-field calculation as in that lemma.

If an ordinary lift $a$ satisfies $a^m=u$ on the source, the two induced modules use precisely this operator $u$. The comparison of crossed algebras sends $x[a]$ to $\Phi(x)[a]$, preservation of $u$ and of conjugation by $a$ verifies multiplication. Thus the chosen relative label $\eta$ and every quotient coefficient have the same field, graph and Galois comparison on both sides. This includes the exceptional graph-field actor. Its exchange of the relative generators is the exchange of their actual Mackey operators, with its square equal to the prescribed field operator from the source model.

On an ordinary $\ell'$-Hall inertia layer, extract the same relative multiplicity summand from these crossed modules. The vertex calculation above identifies its Brauer quotient at $A$ with the corresponding local reduction. The global block idempotent acts identically on the summand, so its nonzero Brauer image selects the local root block. Brauer correspondence gives the covering-block anchor. Restrictions use the same operators, and common quotient twists preserve their comparison. The cyclic-inertia quotient-line correction and the unique-cover step for its $\ell$-part then give the whole-inertia relation. The negative-period $B_2$ source is not an ordinary parabolic induction in this frame and is treated separately.
\end{proof}

\begin{lemma}\label{lem:F4-split-B2-quadratic-compact}
Retain Lemma~\ref{lem:F4-split-B2-brauer-compact} and suppose $q$ odd. The two specified quadratic involution twists of the $B_2$-cuspidal source have the same global and local Brauer quotient and crossed source operators, retaining their actual cocycle and all colours. These models give the ordinary and mixed block relations.
\end{lemma}
\begin{proof}
For the two isolated involution sources with dual centralizer types $B_4$ and $C_3A_1$, let $q$ be odd and retain the split $B_2$ Levi $L$ and $A=Z(L)_\ell$ above. The source data of \cite[Proposition 9.13, Case 1 and Table 9.3]{Feitdraft} put the involution $s$ in the center of the dual Levi. Let $\varepsilon_s$ be its actual linear character of $L$, and let $\rho$ be the $B_2$-cuspidal unipotent character. Set $\lambda_s=\varepsilon_s\rho$, with $\varepsilon_s^2=1$, and put $\lambda_{s,t}=\varepsilon_s\rho\,\kappa_t$. The source characters $\varepsilon_s$ and $\rho$ are rational and are fixed by the ordinary field group in this frame. The relative groups at $t=1$ have types $B_2$ and $A_1^2$, respectively. Since $q$ is odd, no characteristic-$2$ exceptional graph-field actor is added to this inertia.

The quadratic character $\varepsilon_s$ is trivial on the odd-order group $A$. Thus $\lambda_s$ has the same central $\ell$-defect as $\rho$. As a character of $L/A$ it has defect zero, and its reduction is an inflated projective simple module with vertex $A$. The $\ell$-power colours $\kappa_t$ have the same reduction. The Brauer induction formula above therefore applies to the actual source $\lambda_{s,t}$, with $\varepsilon_s$ and the finite diagonal fibre kept in the local and global models.

Choose representatives $n_x$ for the source-inertia quotient and write their actual returns as $n_xn_y=l(x,y)n_{xy}$, with $l(x,y)\in L$. When the operators chosen for $\rho$ are used on the source space of $\lambda_s$, the additional factor relative to the $\lambda_s(l(x,y))$ action is $c_s(x,y)=\varepsilon_s(l(x,y))^{-1}\in\{\pm1\}$. Retain this factor in the twisted local groupoid. If an actor moves $\varepsilon_s$, keep its transported source as another labelled object. The $\ell$-power colours are trivial on the $2$-primary Tits returns, but this does not make $\varepsilon_s$ trivial there. The integral Mackey operators and their Brauer-quotient images use the same source operator and factor $c_s$ on both sides.

The relevant source stabilizers are $2$-groups, so their twisted groupoid algebras are separable over $\mathcal O$. Their separability tensor is the sum of each unit arrow tensored with its actual inverse, divided by the appropriate arrow number, a power of $2$. An actual source transporter carries an arrow and its inverse to another such pair. A coefficient automorphism fixes the cocycle values $c_s\in\{\pm1\}$ and transports the same labelled tensor. Thus this tensor is compatible with source relabelling and field transport. The relative contraction used above consequently gives an integral comparison preserving these actors and the source return. The ordinary Harish--Chandra models retain the parameters of the actual involution source. These need not be $q^3,q^3$. Their specialization and the multiplicity-lattice extraction use the same twisted source corner.

The extracted global and local lattices have the same Brauer quotient at $A$, so the actual Brauer pair gives the block anchor. The same operators and quotient lines are used over the prime-to-$\ell$ inertia layers and their subgroups. A stable block has a unique cover on the remaining $\ell$-group quotient, \cite[Lemma 1.10]{ChenReduction} then transports the same pair to the general ambient. The whole packet retains every $\kappa_t$ colour together with $\varepsilon_s$ and $c_s$. The actual-source extension and based Harish--Chandra transport just constructed identify every selected packet label on both sides. Since they use the same Brauer corner, Lemma~\ref{lem:common-dade-error} gives all upper-block identities on this pair. The non-toral rational forms are treated by their source constructions below.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:F4-split-B2-construction}.
The actual-defect Brauer comparison is Lemma~\ref{lem:F4-split-B2-brauer-compact}. The unipotent source and its two quadratic involution twists are handled by Lemmas~\ref{lem:F4-split-B2-unipotent-compact} and \ref{lem:F4-split-B2-quadratic-compact}.
\end{proof}

\begin{proposition}\label{prop:F4-split-opposite-sources}
Let $X=F_4(q)$ and let $\ell\ge5$ divide $q-1$. For an isolated head of order $3$ or $4$ with $q\equiv-1$ modulo its order, the opposite-form cuspidal source gives a height-zero block correspondence with compatible ordinary and mixed extensions. The order-$3$ construction includes the exceptional graph-field action when $q$ is even.
\end{proposition}
\begin{lemma}\label{lem:F4-split-opposite-defect-compact}
Let $X=F_4(q)$, let $\ell\geq5$ divide $q-1$, and let $s$ be one of the isolated order-$3$ or order-$4$ heads with $q\equiv-1$ modulo its order. The actual split Levi and source $\lambda_s$ have the stated derived types and central defect $A=Z(L)_\ell$. Every central $\ell$-power colour has the same reduction and the stated Brauer induction comparison, $\lambda_s$ is rational and field-stable.
\end{lemma}
\begin{proof}
For two further split-period sources, let $\ell\ge5$ divide $q-1$ and let $s$ be isolated of order $m$, in one of the following cases, namely
\[
 \begin{array}{c|c|c}
 m&q\text{ modulo }m&C_{X^*}(s)\text{ of rational type}\\\hline
 4&-1&{}^2A_3(q)A_1(q)\\
 3&-1&{}^2A_2(q)\,{}^2\widetilde A_2(q).
 \end{array}
\]
The whole block includes every central $\ell$-power colour. The series of $s$ alone does not exhaust it.

Let $C=C_{X^*}(s)$ and let $A^*$ be the $\ell$-part of a maximally split torus of $C$. The relevant classical Weyl groups have order prime to $\ell$, so $A^*$ is a Sylow $\ell$-subgroup of $C$. Its centralizer in $C$ is a maximal torus $T^*$ with finite-point orders
\[
 \begin{array}{c|c|c}
 m&|T^{*F}|&|A^*|\\\hline
 4&(q-1)^3(q+1)&(q-1)_\ell^3\\
 3&(q-1)^2(q+1)^2&(q-1)_\ell^2.
 \end{array}
\]
Take $L^*=C_{X^*}(A^*)$ and let $L$ be the corresponding actual split Levi. The derived types are $A_1$ for $m=4$ and $A_1^2$ for $m=3$. In the source classification, the defect group is the central $\ell$-part $A=Z(L)_\ell$. The finite Levi and normalizer descriptions are those of \cite[Propositions 4.18--4.19 and Tables 3--4]{AnHissLubeckF4}.

The source $\lambda_s$ is the Jordan inverse of the toral unipotent label at $s$. Indeed, $C_{L^*}(s)=C_C(A^*)=T^*$, and $T^*$ is nonsplit in each derived $A_1$ direction. Thus $\lambda_s$ is ordinary Harish--Chandra cuspidal. The Jordan degree formula gives
\(\lambda_s(1)=\begin{cases}
 q-1,&m=4,\\
 (q-1)^2,&m=3.
 \end{cases}\)
The $\ell$-part of each degree equals $|L/A|_\ell$. The source therefore has central defect $A$, and its reduction is inflated from a projective simple $L/A$-module with vertex $A$. Twisting by an $\ell$-power central colour $\kappa_t$ does not change that reduction. Thus the preceding Brauer induction formula applies to every $\lambda_s\kappa_t$.

The character $\lambda_s$ belongs to the actual finite Levi. For $m=4$, its restriction to a derived $\mathrm{SL}_2$ factor may split, a constituent of that restriction is not substituted for the original source. Keep the finite central products, diagonal cosets and normalizer representatives as in the cited Levi descriptions. Their central-isogeny obstructions have order prime to $\ell$. This permits the $\ell$-primary central colour to be separated without replacing the entire finite Levi by a direct product.

Powers prime to $m$ send $s$ to $s$ or $s^{-1}$, and inversion in the negative rank-one torus returns the latter to the former. The resulting Jordan transport makes the actual source $\lambda_s$ rational and field-stable. This property is not assigned automatically to an arbitrary extension of $\lambda_s$ to its normalizer inertia.
\end{proof}

\begin{lemma}\label{lem:F4-split-opposite-odd-compact}
Retain Lemma~\ref{lem:F4-split-opposite-defect-compact} and suppose $q$ odd. The actual source extensions and their Mackey--Brauer models give the height-zero correspondence with compatible ordinary and mixed extensions on all colours, retaining the source return and finite-return cocycle.
\end{lemma}
\begin{proof}
Assume now that $q$ is odd. In either congruence above, $f$ is odd, so the ordinary field inertia is cyclic of odd order. The cited normalizer extension results supply an extension of $\lambda_s$ to its actual source inertia. The relative source groups have types $B_2\times A_1$ and $A_1^2$, of orders $2^4$ and $2^2$. The whole relative normalizer in the rank-one Levi case can be larger. Its order is at most $2^4\cdot3$, still prime to $\ell$. The source-extension choices form a torsor for a $2$-group of relative linear characters. The odd field action has a fixed point on this torsor, giving a field-stable source extension. Extend it through the cyclic field inertia, carrying its Galois comparison on both sides instead of assuming that comparison trivial.

Use $\lambda_s\kappa_t$ in the integral Mackey and Brauer construction above. Cuspidality leaves the actual normalizer transporters, the chosen source extension supplies their integral operators, and the Brauer quotient retains those operators. A finite-return cocycle, when present, is kept in the twisted groupoid. The separable extraction uses the actual relative inertia, and the same source scalar appears in the global and local models. The good-prime packet identifies all height-zero labels, and the based source operators identify their mixed transports. On each upper inertia layer the same Mackey summands have the same Brauer corner, so their selected block idempotents correspond under Harris--Kn\"orr. Restriction and tensoring by a common coefficient preserve this square. Thus the construction gives the whole height-zero systems for these two odd-$q$ split sources. The characteristic-$2$ graph-field case and negative-period sources use their own returns and are not covered by this odd-inertia argument.
\end{proof}

\begin{lemma}\label{lem:F4-split-opposite-even-compact}
Retain the order-$3$ source of Lemma~\ref{lem:F4-split-opposite-defect-compact} and suppose $q=2^f$ with $f$ odd. The stated rational source extension carries the actual exceptional graph--field return, and the same operator in the global and local models gives the ordinary and mixed block relations on the selected packet.
\end{lemma}
\begin{proof}
For the order-$3$ source in characteristic $2$, put $q=2^f$ with $f$ odd, $\ell\ge5$ and $\ell\mid q-1$. Take the standard split Levi $L=L_{\{\alpha_1,\alpha_4\}}$, its derived subgroup $D=L'$, and $N=N_X(L)$. By \cite[Proposition 4.18]{AnHissLubeckF4}, the finite-point description has no residual central $2$-gluing in this case. The two additional normalizer generators centralize $D$, and $D\cap C_N(D)=Z(D)=1$. Consequently
\(D\cong\mathrm{SL}_2(q)\times\mathrm{SL}_2(q),\;
 L=D\times Z(L),\; N=D\times C_N(D).\)
Let $N\xrightarrow{\pi} D$ be the resulting projection. The exceptional isogeny $\gamma$ exchanges the two chosen simple-root directions and preserves $L$, $N$, $D$ and $C_N(D)$. Thus $\pi$ is $\gamma$-equivariant, and a normalizer return in $C_N(D)$ maps to the identity under this actual projection.

The source $\lambda_s$ is trivial on $Z(L)$. Its parameter has order $3$, while $|Z(L)|=(q-1)^2$ is prime to $3$. In each derived $A_1$ factor, the parameter is a nontrivial order-$3$ parameter in a nonsplit torus. Let $\rho$ be the associated cuspidal character of $H=\mathrm{SL}_2(q)$. Then
\(\lambda_s=(\rho\otimes\rho)\circ\pi|_L,\;
 \widehat\lambda_s=(\rho\otimes\rho)\circ\pi\in\Irr(N).\)
Thus $\widehat\lambda_s$ is an actual normalizer extension of the source, with its central and normalizer returns determined by $\pi$.

Write $a=F_2|_H$, of order $f$. Squaring the order-$3$ torus parameter inverts it, and rank-one Weyl inversion returns it. Hence $\rho$ is $a$-invariant. Its rank-one values are rational. The extensions to $H\rtimes\langle a\rangle$ form a torsor for $\operatorname{Lin}(C_f)$. Since $f$ is odd, complex conjugation has a unique fixed extension $\widetilde\rho$. Every cyclotomic Galois automorphism fixes $\rho$ and commutes with conjugation, so it fixes $\widetilde\rho$. Thus $\widetilde\rho$ is rational-valued. This uses a complex representation of $\widetilde\rho$ without assuming a rational matrix realization.

Choose such a representation $r$ and put $R=r(a)$. Then $Rr(h)R^{-1}=r(a(h))$ and $R^f=1$. In pinned rank-one coordinates, after ordering the factors if necessary, $\gamma(h_1,h_2)=(a(h_2),h_1)$. Let $P(v\otimes w)=w\otimes v$ and set $S=(R\otimes1)P$. The operator $S$ implements $\gamma$ on the tensor source, with $S^2=R\otimes R$ and $S^{2f}=1$. Thus the action of $N$ through $\pi$, together with $S$ for $\gamma$, gives a genuine extension of $\widehat\lambda_s$ to $N\rtimes\langle\gamma\rangle$. This retains $\gamma^2=F_2$ and the full $2f$ return.

This extension is rational-valued. If $\pi(n)=(h_1,h_2)$, the traces on even powers are
\(\operatorname{tr}(n\gamma^{2k})=
 \widetilde\rho(h_1a^k)\,\widetilde\rho(h_2a^k).\)
For odd powers, the identity $\operatorname{tr}((A\otimes B)P)=\operatorname{tr}(AB)$ gives
\(\operatorname{tr}(n\gamma^{2k+1})=
 \widetilde\rho\bigl(h_1a^{k+1}(h_2)a^{2k+1}\bigr).\)
The powers of $a$ outside the parentheses denote elements of the semidirect product. Both expressions are rational because $\widetilde\rho$ is rational-valued.

The same operator $S$ acts on the source in global Harish--Chandra induction and local normalizer induction. The Brauer quotient comparison above is natural on the corresponding Mackey summands, so it retains this graph-field action. For $\lambda_s\kappa_t$, use the projection $\pi$ only for the derived source. The central $\ell$-power colour, its orbit and its actual returns remain in the induction model. The extension constructed above supplies the characteristic-$2$ source action for the same integral Hom generators. The packet labels are extracted using the actual relative inertia. Separable extraction commutes with the same crossed transports and with the Brauer quotient on the Mackey summands, so the global and local selected upper blocks form the same Harris--Kn\"orr square. This retains every label and quotient coefficient on the constructed pair. Rationality here concerns the constructed source extension and is not asserted for an arbitrary global extension.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:F4-split-opposite-sources}.
Lemma~\ref{lem:F4-split-opposite-defect-compact} gives the actual source and defect. The odd-characteristic and exceptional even-characteristic cases follow from Lemmas~\ref{lem:F4-split-opposite-odd-compact} and \ref{lem:F4-split-opposite-even-compact}, respectively.
\end{proof}

\begin{lemma}\label{lem:F4-negative-source-Dade}
Let $X=F_4(q)$, $\ell\ge5$, and $\ell\mid q+1$. For the smaller-defect sources with derived Levi type $B_2$, $A_1$ or $A_1^2$, the Dade image on a cyclic prime-to-$\ell$ ordinary inertia layer has odd order. When the matched base characters are real, their unique real extensions on this image supply the covering-block anchor and preserve the common mixed comparison.
\end{lemma}
\begin{proof}
For the negative-period smaller-defect sources, let $X=F_4(q)$, $\ell\ge5$, $\ell\mid q+1$, and let $A=Z(L)_\ell$ be the actual defect group. The derived root types $B_2$, $A_1$ and $A_1^2$ give ranks $2$, $3$ and $2$ for $A$, respectively. The $B_2$ type includes the two involution twists considered above. The other types are the opposite order-$4$ and order-$3$ sources. The common calculation below concerns their ordinary covering-block layers.

Use the standard Euclidean root coordinates
\[
 \alpha_1=e_2-e_3,\; \alpha_2=e_3-e_4,\;
 \alpha_3=e_4,\;
 \alpha_4=\tfrac12(e_1-e_2-e_3-e_4).
\]
Let $V$ be the orthogonal complement of the derived roots of $L$, identified with the connected-center cocharacter space over $\mathbb Z[1/2]$. The quadratic form restricted to $V$ is nondegenerate modulo $\ell$. For $B_2=\{\alpha_2,\alpha_3\}$ use the basis $e_1,e_2$, with Gram determinant $1$. For the long $A_1=\{\alpha_1\}$ use $e_1,e_2+e_3,e_4$, with determinant $2$. For the short $A_1=\{\alpha_4\}$ use $(1,1,0,0),(1,0,1,0),(1,0,0,1)$, with determinant $4$. For $A_1^2=\{\alpha_1,\alpha_4\}$ use $(2,1,1,0),(1,0,0,1)$, with Gram matrix
\(\begin{pmatrix}6&2\\2&2\end{pmatrix},
 \; \det=8.\)
All these determinants are $\ell$-units. In the negative center frame, Frobenius acts as $-q$ on $V$, so $A[\ell]$ corresponds to the whole reduction of $V$.

If an ordinary actor can be corrected by an inner element to fix $A$ pointwise, then it preserves $L=C_X(A)$ and the connected center. After an additional correction inside $L$, its inner part acts on $V$ by a Weyl isometry. A field word $F_p^j$ acts by a scalar with quadratic multiplier $p^{2j}$, nondegeneracy therefore forces $p^{2j}\equiv1\pmod\ell$. For $p=2$, the exceptional graph-field map has a linear model $B$ on the root space given by
\(B\alpha_1=2\alpha_4,\; B\alpha_2=2\alpha_3,\;
 B\alpha_3=\alpha_2,\; B\alpha_4=\alpha_1.\)
The simple-root inner products give $B^2=2I$ and $(Bx,By)=2(x,y)$. Thus, even if an odd power of $\gamma$ moves the chosen Levi before correction, pointwise fixation of $A$ forces $2^j\equiv1\pmod\ell$ for $\gamma^j$. The dual cocharacter model has the same multiplier, and an inner or Weyl return has multiplier one.

For odd $p$, write $r=\operatorname{ord}_\ell(p)$. The relation $p^f=q\equiv-1\pmod\ell$ gives $v_2(r)=v_2(f)+1$ and $v_2(\operatorname{ord}_\ell(p^2))=v_2(f)$. Hence the homomorphism from the field outer group, $F_p^j\mapsto p^{2j}\pmod\ell$, has odd-order kernel. For $p=2$, the outer group generated by $\gamma$ has order $2f$, and $\gamma^j\mapsto2^j\pmod\ell$ likewise has odd-order kernel. The negative-frame return changes the lift by an inner isometry and does not change these multipliers.

Let $Y/X$ be a cyclic prime-to-$\ell$ ordinary inertia layer. The Dade-full centralizer criterion in \cite[Theorem 7.4]{RuhstorferSchaefferFryUnipotent} places its Dade image in the appropriate kernel above. The image is therefore odd. The same argument applies to the local Brauer correspondent because its normalizer corrections are still isometries of $V$. No assumption that $A$ is a Sylow subgroup of $X$ is used.

On an odd cyclic Dade-full layer over a real stable block, the covering blocks form a linear-character torsor. Complex conjugation inverts its odd-order translation group, so there is a unique real cover. A real invariant base character has a unique real extension to that layer, and its block is this cover. Restriction to intermediate layers and the actual Harris--Kn\"orr comparison preserve these choices. Accordingly, once the specified whole-block pairing is real and its common mixed comparison is available, the odd-layer normalization provides the covering-block anchor. For the two-split sources, apply this normalization to the full coloured correspondences constructed in the following paragraphs. Their explicit source operators fix the base pair to which the odd-layer argument applies.
\end{proof}

\begin{proposition}\label{prop:F4-even-negative-B2}
Let $X=F_4(2^f)$ and let $\ell\ge5$ divide $2^f+1$. The negative $B_2$-cuspidal block admits compatible global and local source extensions for the actual exceptional graph-field return. They give the full mixed and ordinary block comparisons for both zero and nonzero colours.
\end{proposition}
\begin{proof}
For the negative $B_2$ unipotent source in characteristic $2$, let $q=2^f$, $\ell\ge5$ and $\ell\mid q+1$. The actual defect is $A\cong C_{(q+1)_\ell}^{\,2}$, with $L=C_X(A)$ and $N=N_X(A)$. The zero-colour $2$-Harish--Chandra series consists of
\(\phi_{4,1},\; \phi_{4,13},\; (B_2,r),\;
 \phi_{4,7}',\; \phi_{4,7}''.\)
Here $(B_2,r)$ denotes the $r$-label in this $B_2$ series. The series is listed in the proof of \cite[Lemma 5.7]{AnHissLubeckF4}. Its use at the present good prime is through that paper's good-prime block classification. The first three labels are fixed by the exceptional actor $\gamma$, and the last two are exchanged. In the relative $D_8$ model, $(B_2,r)$ corresponds to the two-dimensional label. The first two labels correspond to the two fixed linear labels, and the exchanged pair is transported as one orbit.

For $\sigma\in\mathcal H_\ell$, put $\varepsilon_\sigma=\sigma(\sqrt2)/\sqrt2$. The common comparison required for the three fixed labels is $a_\sigma(\gamma)=\varepsilon_\sigma^{\,f+1}$. Its square is one, so its restriction to the ordinary field subgroup $\langle\gamma^2\rangle$ is trivial. This calculation is made on the selected nonprincipal block and does not replace its height-zero domain by an ambient prime-to-$\ell$ degree cut.

For the two four-dimensional principal-series labels, use a
basis $v_1,\ldots,v_4$ of the rational reflection deformation
of the $F_4$ Hecke algebra, with
\(T_i v_i=-v_i,\; T_i v_j=qv_j+a_{ij}v_i\;(i\ne j),\)
and nonzero off-diagonal coefficients
\(a_{12}=a_{34}=q,\; a_{21}=a_{43}=1,\;
 a_{23}=2q,\; a_{32}=1.\)
Define the rational operator $J_0$ by
\(J_0v_1=v_4,\; J_0v_2=qv_3,\;
 J_0v_3=2q^2v_2,\; J_0v_4=2q^3v_1.\)
The coefficient relations give $J_0T_i=T_{5-i}J_0$ and $J_0^2=2q^3I$. Thus $J=J_0/\sqrt{2q^3}$ implements the diagram involution and satisfies $J^2=1$. The Hecke sign involution commutes with the diagram action, so the same $J$ applies to the sign-dual label $\phi_{4,13}$. In the rational permutation model and operator $\Pi$ of \cite[Proposition 9.8]{Feitdraft}, the constituent operator is $\Pi(1\otimes J)^{-1}$. Its coefficient comparison is
\(\frac{\sigma(\sqrt{2q^3})}{\sqrt{2q^3}}
 =\varepsilon_\sigma^{\,3f+1}
 =\varepsilon_\sigma^{\,f+1}.\)
The two exchanged labels use their field-subgroup extensions.

For $(B_2,r)$, the source operator in \cite[Proposition 9.9 and Table 9.1]{Feitdraft} has $A_0^{2f}=(-q^2)^{-(f+1)}$. With $\alpha^{2f}=(-1)^{f+1}$, the operator $q^{f+1}\alpha A_0$ has the required $2f$ return. If $f$ is odd, take $\alpha=1$. If $f$ is even, use the choice in \cite[Lemma 7.291]{GMdraft}, for which $\sqrt2\,\alpha$ is $\mathcal H_\ell$-fixed. The rationality of the original cohomological operator in \cite[Proposition 9.9 and Table 9.1]{Feitdraft} leaves precisely the scalar from this normalization. Hence in both cases its comparison is $\varepsilon_\sigma^{f+1}$, with the actual $2f$ return unchanged.

On the local side, the derived $B_2$ source $\theta_9$ has degree $q(q+1)^2/2$. The rational operator $C$ of \cite[Proposition 6.25, Step 2]{Feitdraft} satisfies $C^{2f}=(2q)^{-f}$. Put $\mathsf D=2^{(f+1)/2}C$. Then $\mathsf D^{2f}=1$, and its comparison is again $\varepsilon_\sigma^{f+1}$. Pull back the source through the actual action on the derived $B_2$ group, retaining the normalizer's inner corrections and finite returns.

For the negative-marked relative quotient let $u$ be the
exceptional lift. It exchanges the two simple reflections and
satisfies $u^{2f}=w_0$. On the two fixed linear labels,
$w_0$ acts trivially and $u$ may act as one. On the
two-dimensional label use
\(S=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\;
 T=\begin{pmatrix}0&1\\1&0\end{pmatrix},\;
 J_{\rm rel}=\frac{S+T}{\sqrt2}.\)
Here $J_{\rm rel}$ exchanges $S,T$, its square is one, and $w_0$ acts by $-I$. Choose $\alpha_0^{2f}=-1$ with $\sqrt2\,\alpha_0$ fixed by $\mathcal H_\ell$, and let $u$ act as $\alpha_0J_{\rm rel}$. This has the actual $2f$ return and is coefficient-fixed. Tensoring the relative operator with the source operator $\mathsf D$ gives the same comparison $\varepsilon_\sigma^{f+1}$ for the three fixed local labels. The exchanged relative linear labels are handled over the field subgroup with their actual source return. The global operators of \cite[Propositions 9.8--9.9]{Feitdraft} have the same source comparison $\varepsilon_\sigma^{f+1}$. The displayed local matrices have their prescribed longest-element return in the actual normalizer. Thus all five zero-colour labels use equal source and relative-label comparisons on the two sides.

For a nontrivial $\ell$-colour $t\in A^*$, the centralizer $C_{X^*}(t)$ is a proper Levi containing the middle $B_2$. Its derived type is $B_2$, $B_3$ or $C_3$. The whole-packet classification places the corresponding characters in the unipotent $2$-Harish--Chandra source of this Levi, with the actual central colour $\kappa_t$. The global side uses signed Lusztig induction, and the local side uses induction from the corresponding source inertia in $N_H(A)$. When the derived type is $B_3$ or $C_3$, an odd $\gamma$-word cannot return that Levi after a Weyl correction. The lower mixed stabilizer is therefore field-only. Theorems~\ref{thm:family-odd-orthogonal} and \ref{thm:family-symplectic} provide the lower-rank systems with their finite central and diagonal fibres. Apply their same-source comparison before the signed global and local induction, retaining $t$ as the central $\ell$-colour throughout.

The selected zero and nonzero base characters are real in the specified opposition and classical source models. Normalize their extensions on the odd part of the cyclic ordinary inertia by the unique real choice, retaining the matched even-part operators above. The common mixed comparison is then preserved on the whole inertia. The odd Dade-image calculation supplies the corresponding real covering-block anchor, restriction, common quotient twists and the $\ell$-quotient unique-cover step use the same pair. The explicit zero-colour operators and the proper-classical source systems cover all packet labels. Their common real-cover anchor and Lemma~\ref{lem:common-dade-error} therefore give the upper-block identity for every colour and every coefficient on the same pair.
\end{proof}

\begin{proposition}\label{prop:F4-odd-negative-B2}
Let $X=F_4(q)$ with $q$ odd and let $\ell\ge5$ divide $q+1$. The negative $B_2$-cuspidal block and its two quadratic involution twists admit compatible ordinary source extensions and the full mixed block comparison at their actual defect normalizers.
\end{proposition}
\begin{proof}
For odd $q=p^f$ and $\ell\ge5$ with $\ell\mid q+1$, consider the negative middle $B_2$ Levi $L$, its actual defect $A=Z(L)_\ell$, and $N=N_X(A)$. Write the unipotent source and the two involution twists uniformly as
\[
 \lambda_s=\varepsilon_s\zeta_2,\;
 \varepsilon_1=1,\; \varepsilon_s^2=1,
 \; \zeta_2(1)=\frac{q(q+1)^2}{2}
 \;\text{on the derived }B_2\text{ factor}.
\]
The packet retains every central colour $\kappa_t$ in $\lambda_s\kappa_t$.

Let $f_2$ be the $2$-part of $f$. Since $p^f\equiv-1\pmod\ell$, the $2$-part of $\operatorname{ord}_\ell(p)$ is $2f_2$. Thus $2f_2\mid\ell-1$, and $\mu_{2f_2}$ is fixed by $\mathcal H_\ell$. For an inertia order $r\mid f$, each sign has an $r$th root in $\mu_{2r_2}\subseteq\mu_{2f_2}$. These roots are used for the negative field returns and the source eigenvalue $-1$. No larger group of roots is assumed coefficient-fixed.

Let $H=[L,L]$ and let $J=(L/Z(L))^F$ be the adjoint $B_2(q)$ group. The connected center makes $L\to J$ surjective. Retain the finite diagonal element in \cite[Proposition 4.19(b)]{AnHissLubeckF4} in this map. The character $\zeta_2$ is the pullback of the degree-$q(q+1)^2/2$ unipotent character of $J$. It occurs in ordinary principal series. At this constituent, the rational $B_2$ Hecke algebra is $\operatorname{Mat}_2(\mathbb Q)$. The ordinary field action fixes the Hecke generators and the chosen rational primitive idempotent, so its summand in the rational flag module gives a rational field extension. Pulling that extension back through the actual conjugation action of $N$ on the adjoint group retains the inner-diagonal cosets and their returns. No direct-product decomposition of $N$ is used.

For the quadratic source put $N_s=N_X(L,\varepsilon_s)$ and choose the negative maximal torus $T$ of $L$. Its $L$-conjugacy class is stable under $N_s$. With $M_s=N_{N_s}(T)$, one has $N_s=LM_s$ and $L\cap M_s=N_L(T)$. The restriction $\theta_s=\varepsilon_s|_T$ has order at most $2$. In the actual negative-torus model of \cite[Proposition 7.286]{GMdraft}, choose the indicated toral extension $\widetilde\theta_s$ with values in $\{\pm1\}$. Its restriction to $N_L(T)$ agrees with $\varepsilon_s$. They agree on $T$, and the derived normalizer representatives lie in the kernel of the Levi character. Therefore
\(\widehat\varepsilon_s(lm)=
 \varepsilon_s(l)\widetilde\theta_s(m)
 \;(l\in L,\ m\in M_s)\)
is a well-defined linear character of $N_s$. Its definition
uses the actual intersection and the finite diagonal cosets.

In the negative mark, keep the prime-field lift $U$ with its actual return $U^f=n_0^{-1}$. The corresponding source return is a sign $\varepsilon_{\theta_s}$. Choose $b\in\mu_{2f_2}$ with $b^f=\varepsilon_{\theta_s}$. This gives the specified $\mathcal H_\ell$-fixed field extension without replacing $n_0$ or its source value by one. Tensoring it with the pulled-back $\zeta_2$ model gives the actual extension of $\lambda_s$. The untwisted case is obtained by $\varepsilon_s=1$.

At zero colour, the relative groups for the unipotent source, the $B_4$ involution source and the $C_3A_1$ involution source are $D_8$, $D_8$ and $C_2^2$, respectively. Their irreducible labels are rational. The ordinary field action is trivial on the relative quotient, while the negative return acts on a label $\eta$ by a central sign $c_\eta$. For an inertia order $r$, the $\mathcal H_\ell$-fixed $r$th root of $c_\eta$ from the preceding bound gives the local field extension. This retains both the source return and the relative sign.

On the global side, for $s=1$ the negative $2$-Harish--Chandra packet consists of the five labels above. The four principal-series labels use rational field extensions. The $(B_2,r)$ label has Frobenius eigenvalue $-1$ and uses the $\mathcal H_\ell$-fixed root by \cite[Proposition 7.3 and Theorem 7.6]{RuhstorferEtAlTowardsPublished}. For the involution sources, use the actual quadratic toral or split $B_2$ cuspidal source and the source-to-constituent transport of \cite[Propositions 4.9 and 9.13]{Feitdraft}. The source eigenvalue $-1$ is normalized by the same root bound. With these specified extensions, the selected global and local zero labels have the same $\mathcal H_\ell$ comparison. The five- and four-label packets remain in their respective blocks.

For $1\ne t\in A^*$, the proper Levi $H^*=C_{X^*}(t)$ contains $L^*$ and has derived type $B_2$, $B_3$ or $C_3$. Since $s$ and $t$ commute, $C_{X^*}(st)\le H^*$. The specified signed Lusztig-induction comparison transports the global source from $H$, while local induction starts at the actual source inertia in $N_H(A)$. Both keep $\kappa_t$ and $\varepsilon_s$. The classical whole-block comparison and actual packet classification supply the lower source and block membership. In particular, $t$ is not used as an $\ell'$-parameter for a block Morita equivalence.

The nonzero-colour relative stabilizer is $1$ or $C_2$, and opposition restores the inverse colour while preserving its rational label. In the stated source models, the corresponding base characters on both sides are real. Normalize their extensions over the odd ordinary inertia by the unique real choice, while retaining the matched $2$-part operators. The odd Dade-image argument above then matches their real covering blocks along the same Brauer pair. Restrict these matched real covers to each cyclic layer and use the same quotient twist on the two extensions. Unique covering handles the remaining $\ell$-quotient. Lemma~\ref{lem:common-dade-error} gives all intermediate coefficients, and \cite[Lemma 1.10]{ChenReduction} gives the full ambient transport.
\end{proof}

\begin{proposition}\label{prop:F4-negative-cubic-source}
Let $X=F_4(q)$ with $q\equiv1\pmod3$, and let $\ell\ge5$ divide $q+1$. The rank-two block attached to the isolated order-$3$ head with centralizer of type $A_2\widetilde A_2$ admits the height-zero correspondence and all ordinary and mixed block relations, including the exceptional graph-field action in characteristic $2$.
\end{proposition}
\begin{lemma}\label{lem:F4-negative-cubic-even-source-compact}
Let $X=F_4(q)$ with $q=2^f\equiv1\pmod3$, and let $\ell\geq5$ divide $q+1$. The negative order-$3$ $A_1^2$ source has the stated rank-two actual defect and rational normalizer source extension, retaining the exceptional graph--field return and four zero-colour labels.
\end{lemma}
\begin{proof}
Consider the negative $A_1^2$ source in characteristic $2$. Let $q=2^f\equiv1\pmod3$, $\ell\ge5$ and $\ell\mid q+1$. Thus $f$ is even. Let $s$ be the isolated order-$3$ parameter whose centralizer has split type $A_2\widetilde A_2$, let $A$ be the rank-two defect group, and put $L=C_X(A)$ and $N=N_X(A)$. The four zero-colour labels are
\((1,1),\; (\mathrm{St},\mathrm{St}),\;
 (1,\mathrm{St}),\;(\mathrm{St},1).\)
These are the labels of the rank-two positive-defect packet in \cite[Section 5.1 and Table 4]{AnHissLubeckF4}. In each split $A_2$ factor, the remaining unipotent character has degree $q(q+1)$ and belongs to the defect-zero $2$-cuspidal part. The exceptional actor $\gamma$ fixes the first two labels and exchanges the last two. Their local relative labels in $C_2^2$ are, respectively, $(+,+),(-,-),(+,-),(-,+)$.

The dual torus $T^*=C_{L^*}(s)$ is split in each derived $A_1$ direction and negative in the center directions. Its finite-point order is $(q-1)^2(q+1)^2$. The Jordan inverse source $\lambda_s$ has degree $(q+1)^2$, whose $\ell$-part is $|L/A|_\ell$. Hence its central defect is $A$. For $q$ even, the finite-point description of \cite[Proposition 4.18]{AnHissLubeckF4} gives
\(D=L'\cong\mathrm{SL}_2(q)^2,\;
 L=D\times Z(L),\; N=D\times C_N(D).\)
Since $3\nmid q+1$, the order-$3$ source is trivial on the negative center. Let $\rho$ be the degree-$q+1$ regular principal-series character of $\mathrm{SL}_2(q)$ associated with a split order-$3$ parameter. Then the actual source is $\lambda_s=\rho\otimes\rho$, inflated through the projection to $D$. Its values are rational.

Use the following regular-character extension construction for $Z=\mathrm{SL}_2(q)$ or $F_4(q)$. Let $E$ be the specified cyclic field or exceptional automorphism group preserving the standard BN-pair, and let $U$ be its standard unipotent subgroup. Define a nondegenerate linear character $\psi$ on the simple-root coordinates by $x\mapsto(-1)^{\operatorname{Tr}_{\mathbb F_q/\mathbb F_2}(x)}$. The actors permute those coordinates and apply powers of $2$. The identity $\operatorname{Tr}(x^2)=\operatorname{Tr}(x)$ makes $\psi$ invariant. Extend it trivially to $U\rtimes E$ and form the rational induced module
\(\mathcal G=\operatorname{Ind}_{U\rtimes E}^{Z\rtimes E}
 \widehat\psi.\)
Its restriction to $Z$ is the Gelfand--Graev module. The Gelfand--Graev character is multiplicity-free for these connected-center groups, so each regular constituent occurs exactly once. If such a constituent $\chi$ is $E$-invariant and rational-valued, its rational central idempotent cuts out a rational $E$-stable summand whose complex restriction contains exactly one copy of $\chi$. This summand therefore affords a genuine rational extension of $\chi$.

Apply this to the regular character $\rho$ of $\mathrm{SL}_2(q)$. Tensor the resulting rational representations for the two factors and let a factor interchange swap the tensor factors. Pullback through the actual conjugation action of $N$ and its exceptional normalizer on the centerless group $D$ gives the source extension, including inner corrections and the actual $\gamma$ return. This treats the source extension itself. It does not infer rationality of every extension merely from rationality of its restriction.
\end{proof}

\begin{lemma}\label{lem:F4-negative-cubic-even-packet-compact}
Retain Lemma~\ref{lem:F4-negative-cubic-even-source-compact}. The specified zero-colour operators and proper-classical systems for nonzero colours give the mixed comparison and ordinary intermediate block relations, including the exceptional graph--field action.
\end{lemma}
\begin{proof}
For the global zero-colour packet, the two $\gamma$-fixed characters are rational-valued in the Jordan description of \cite[Proposition 9.13]{Feitdraft}. The label $(\mathrm{St},\mathrm{St})$ is the regular character of its series, so the same Gelfand--Graev construction gives its rational $\gamma$-extension. Apply Alvis--Curtis duality using the alternating sum of the actual parabolic induction and restriction modules. The field and exceptional actors permute these parabolic summands with their orientation signs, giving the equivariant isometry on this extension. It commutes with restriction and coefficient action and sends the regular label to the semisimple label $(1,1)$, up to sign. Adjusting that sign gives the corresponding rational extension of $(1,1)$. The orientation signs of the actual parabolic summands are retained in this use of the isometry.

The labels $(1,\mathrm{St})$ and $(\mathrm{St},1)$ have ordinary field inertia. On the global split torus, the prime-field map sends the order-$3$ weight to its inverse, and the longest-element lift $n_0$ restores it. In characteristic $2$, the relevant Tits signs are one and $n_0^2=1$, so $h=n_0F_2$ has $h^f=1$ in the specified frame. The monodromic based-algebra construction of \cite[Section 7.271]{GMdraft} transports the two rational one-dimensional labels of $S_3\times S_3$ using this same restorer. Here $\sqrt q=2^{f/2}$ is rational. The construction is used for these ordinary field extensions. The final local endpoint remains $N_X(A)$.

On the local side, the relative quotient is $C_2^2$ with generators $r_1,r_2$, interchanged by the exceptional actor. For the negative-marked relative lift $u$, retain $u^{2f}=r_1r_2$. On the two fixed labels the right side has value one, and the relative lift may act as one. Together with the source extension, this matches the two fixed global labels. For the exchanged labels, the field lift $u^2$ has $f$th power acting by $-1$. Choose $\beta\in\mu_{2f_2}$ with $\beta^f=-1$. The order relation $2^f\equiv-1\pmod\ell$ gives $2f_2\mid\ell-1$, so $\beta$ is $\mathcal H_\ell$-fixed. These local field extensions match the two global field labels in the specified source model.

For a nonzero colour $t\in A^*$, use the proper Levi $H^*=C_{X^*}(t)$ containing $L^*$. If $H=L$, the lower comparison is the source identity with the wreath model above. Otherwise its derived type is $B_3$, $C_3$ or $A_2A_1$. These types have unequal long- and short-root counts, an odd $\gamma$-word cannot restore the Levi after a Weyl correction, including after Galois power transport of $t$. The specified proper-classical whole-block comparison therefore uses only even graph-field powers in these cases. It retains the order-$3$ source and $\kappa_t$, with signed global induction and local Clifford induction on the same colour orbit.

In the stated opposition and source models, the selected base characters on both sides are real. The unique real extensions on the odd inertia layer, the odd Dade-image calculation above and the actual Harris--Kn\"orr correspondence provide the covering-block anchor. The remaining quotient lines, unique $\ell$-covers and block-butterfly step use the same pair. The proper-classical source systems give the nonzero colours, and the explicit operators give the zero packet. Their common real-cover anchors therefore establish the upper-block relation on the entire coloured correspondence.
\end{proof}

\begin{lemma}\label{lem:F4-negative-cubic-odd-global-compact}
Let $q=p^f$ be odd and let $m\in\{3,4\}$ with $q\equiv1\pmod m$. For the stated isolated order-$m$ series in $F_4(q)$, the specified global zero-colour construction gives rational-valued field extensions, retaining the actual restorer and relative labels.
\end{lemma}
\begin{proof}
For the negative order-$3$ $A_1^2$ source in odd characteristic, let $q=p^f\equiv1\pmod3$ be odd and let $\ell\ge5$ divide $q+1$. The isolated parameter $s$ has centralizer of split type $A_2\widetilde A_2$. The actual defect $A=Z(L)_\ell$ has rank two, where $L=C_X(A)$ and $N=N_X(A)$. The global zero-colour extension construction below also applies to the split order-$4$ series when $q\equiv1\pmod4$. Let $m=3$ or $4$, with $q\equiv1\pmod m$, and take $s$ of order $m$. The characters in $\mathcal E(X,s)$ are rational and field-stable in the Jordan description of \cite[Proposition 9.13]{Feitdraft}. If $f$ is odd, their extensions across the cyclic field group form odd-order linear-character torsors. Each has a unique real member, and every cyclotomic Galois automorphism preserves that choice. It is therefore rational-valued.

If $f$ is even, $\sqrt q\in\mathbb Q$. The cited principal series uses a split torus weight $\theta_s$ and neutral Weyl groups $S_3\times S_3$ or $S_4\times S_2$. The characteristic-$0$ monodromic based transport of \cite[Section 7.271]{GMdraft} applies to these source labels. The Tits $2$-signs are trivial on $\theta_s$. For $m=3$ the weight has odd order, while for $m=4$ the odd square $q$ satisfies $8\mid q-1$. Let $n_0$ be the positive longest-element lift, with $n_0^2=1$ and the prescribed pinned returns. If $p\equiv1\pmod m$, use the field lift itself on the weight. If $p\equiv-1\pmod m$, use $h=n_0F_p$ to restore the inverse weight. Then $h^f=1$, and the weight extension may take value one on $h$.

A Galois actor sends $\theta_s$ to itself or its inverse. In the second case, the same $n_0$ returns the source and commutes with the chosen field lift on the neutral relative model. Together with the rational relative representations, this gives rational-valued global field extensions in the specified based transport model. The split torus here is an auxiliary global source. The local endpoint for the negative block remains the actual $N_X(A)$.
\end{proof}

\begin{lemma}\label{lem:F4-negative-cubic-odd-packet-compact}
Let $X=F_4(q)$ with $q=p^f\equiv1\pmod3$ odd and let $\ell\geq5$ divide $q+1$. For the specified negative order-$3$ $A_1^2$ source, the actual Levi and normalizer models and their colour systems give the mixed comparison and ordinary intermediate block relations.
\end{lemma}
\begin{proof}
Return to the order-$3$ source. The connected center of the negative Levi has finite-point order $(q+1)^2$, prime to $3$, so the source is trivial there. Let $J=(L/Z(L))^F\cong\mathrm{PGL}_2(q)\times\mathrm{PGL}_2(q)$. Connectedness of $Z(L)$ gives a surjection $L\xrightarrow{\pi} J$. This is the actual finite Levi, including the diagonal cosets in \cite[Proposition 4.18(b)]{AnHissLubeckF4}. On each $\mathrm{PGL}_2(q)$ factor let $\rho$ be the principal-series character attached to the split order-$3$ parameter. It has degree $q+1$, is rational-valued and is field-stable. A field map fixes the parameter or inverts it, and a rank-one Weyl reflection returns the inverse. The source is $\lambda_s=\pi^*(\rho\otimes\rho)$, with $\lambda_s(1)=(q+1)^2$ and central defect $A$.

For odd $f$, take the unique real field extension of $\rho$, uniqueness makes it rational-valued. For even $f$, use the rank-one principal-series model with rational $\sqrt q$, trivial Tits $2$-signs on the order-$3$ weight and the same identity-or-inversion restorer as above. This gives a rational field extension of $\rho$. The actual normalizer acts through the two adjoint factors and their field automorphisms, with the finite diagonal corrections included in $J$. Pulling back the tensor of these two extensions supplies the normalizer source model and retains its inner returns.

The global zero-colour packet is $\{1,\mathrm{St}\}^2$, and all four labels are field-stable. Its global extensions are those described above. On the local side, the relative quotient is $C_2^2$, and the negative field lift $U$ has $f$th return $r_1r_2$ in that quotient. For a relative label $\eta$, choose $b_\eta\in\mu_{2f_2}$ with $b_\eta^f=\eta(r_1r_2)$, where $f_2$ is the $2$-part of $f$. Because $p^f\equiv-1\pmod\ell$, one has $2f_2\mid\ell-1$. These roots are $\mathcal H_\ell$-fixed. Combining the source extension with this relative factor retains both returns and gives matching coefficient comparisons on the four labelled pairs.

For $1\ne t\in A^*$, the centralizer $C_{X^*}(t)$ is a proper Levi containing $L^*$. It is $L^*$ itself or has derived type $B_3$, $C_3$ or $A_2A_1$. Use Theorems~\ref{thm:family-linear}, \ref{thm:family-unitary}, \ref{thm:family-odd-orthogonal} and \ref{thm:family-symplectic} for the corresponding proper classical factors, with their full central fibres. Their source systems transport the order-$3$ source and its central colour through the same signed global induction and local Clifford induction. The good-prime packet classification supplies block membership, $t$ is retained as an $\ell$-element throughout. The relative colour stabilizers are $1$ or $C_2$, and the source and relative base models are real. Opposition gives the corresponding real global base characters in the specified Jordan model.

Normalize both ends on the odd ordinary inertia by the unique real extensions, retaining the matched operators on the $2$-part. The odd Dade-image calculation above and actual Harris--Kn\"orr comparison then provide the real-cover anchor, with restrictions and common quotient twists on intermediate layers. The proper-classical systems and the actual induction maps above exhaust the packet labels. The matched real-cover origin and common twists therefore give the whole-colour block comparison on the same pair. The global field-extension observation for $m=4$ does not itself identify that case's actual local source or its finite diagonal fibre.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:F4-negative-cubic-source}.
The even-characteristic case follows from Lemmas~\ref{lem:F4-negative-cubic-even-source-compact} and \ref{lem:F4-negative-cubic-even-packet-compact}. The odd-characteristic case follows from Lemmas~\ref{lem:F4-negative-cubic-odd-global-compact} and \ref{lem:F4-negative-cubic-odd-packet-compact}.
\end{proof}

\begin{proposition}\label{prop:F4-negative-quartic-source}
Let $X=F_4(q)$ with $q$ odd and $q\equiv1\pmod4$, and let $\ell\ge5$ divide $q+1$. The negative order-$4$ source admits compatible global and local mixed models and ordinary covering-block anchors, with the actual quadratic source and finite diagonal returns retained.
\end{proposition}
\begin{lemma}\label{lem:F4-negative-quartic-normalization-compact}
Let $X=F_4(q)$ with $q$ odd and $q\equiv1\pmod4$, and let $\ell\geq5$ divide $q+1$. On the actual order-$4$ source inertia, the stated quadratic self-dual normalization gives a unique compatible extension on each odd cyclic layer and the corresponding real covering-block anchor, without assuming that the local character is real.
\end{lemma}
\begin{proof}
For the negative order-$4$ source, let $q$ be odd with $q\equiv1\pmod4$, and let $\ell\ge5$ divide $q+1$. The global zero-colour extensions were constructed above, but the local source requires separate treatment. In the local model, the fourth root $i$ and rank-one parameter $\sqrt q$ may combine to give values in $\mathbb Q(\sqrt{-q})$. The local characters are not assumed real.

The odd-inertia normalization here is a quadratic self-dual version of the real normalization. Let $X_0\triangleleft Y$ with $Y/X_0$ odd cyclic, let $\psi\in\Irr(X_0)$ be $Y$-invariant, and let $\delta\in\operatorname{Lin}(X_0)$ be $Y$-invariant with $\delta^2=1$ and $\overline\psi=\psi\delta$. The linear character $\delta$ has a unique quadratic extension $\widehat\delta$ to $Y$. Starting with any cyclic extension, twist by the unique square root of the inverse of its square. On the extension torsor of $\psi$ define $\mathcal T(\Psi)=\overline\Psi\,\widehat\delta$. This is an involution and acts on quotient-line twists by inversion. Since the quotient has odd order, it has a unique fixed extension $\Psi_\delta$, satisfying $\overline{\Psi_\delta}=\Psi_\delta\widehat\delta$. The choice is transported naturally by ordinary and Galois actors transporting both $\psi$ and $\delta$. For $\delta=1$ it is the unique real extension.

Suppose in addition that $Y/X_0$ has order prime to $\ell$, that $b$ is a real stable block with defect group $A$, that $Y[b]=Y$, and that $\delta$ is trivial on $C_{X_0}(A)$. The quotient $C_Y(A)/C_{X_0}(A)$ has odd order, so the quadratic extension $\widehat\delta$ is also trivial on $C_Y(A)$. Its tensor twist fixes the covering-block Brauer pairs. Thus $\mathcal T$ acts on the covering blocks as complex conjugation. The odd Dade torsor has a unique real cover, and $\Psi_\delta$ lies in it. The same statement holds on odd sublayers, and the actual Harris--Kn\"orr correspondence matches the real covers. This permits the local character itself to be nonreal.

Apply this normalization first on the actual source inertia $N_s=N_X(A,\lambda_s)$, for which $N_s/L\cong B_2\times A_1$. The full normalizer can move the source objects. The quadratic line is needed only on $N_s$, where it is trivial on $C_{N_s}(A)=L$. Its extension to the whole normalizer is not assumed. Apply Fong--Reynolds and Clifford induction only after the source and its block have been transported along the actual orbit.
\end{proof}

\begin{lemma}\label{lem:F4-negative-quartic-source-compact}
Retain Lemma~\ref{lem:F4-negative-quartic-normalization-compact}. The stated negative-torus and rank-one construction realizes the actual quadratic source and its diagonal conjugation, identifies its relative inertia, and gives an $\mathcal H_\ell$-invariant source model with the specified quadratic self-duality.
\end{lemma}
\begin{proof}
The rank-three negative-torus source model has symplectic-plane coordinates $T_0\cong C_{q+1}^3$ inside the $C_3$ centralizer of the long-root $A_1$. Let $n_i$ invert the $i$th coordinate, with $n_i^2=z_i=-1$ on that plane. Lifts on distinct planes commute, and plane permutations act by $S_3$. Take the quadratic torus character $\varepsilon$ nontrivial on the first two coordinates and trivial on the third. Its stabilizer has quotient $C_2^3\rtimes S_2\cong B_2\times A_1$, and the common central element $z=z_1z_2z_3$ satisfies $\varepsilon(z)=1$.

On the torus inertia $I$, use the extension $\widehat\varepsilon(n_1)=\widehat\varepsilon(n_2)=i$ and $\widehat\varepsilon(n_3)=1$, with the transposition of the first two planes acting by one. Since $q+1\equiv2\pmod4$, the active coordinates have $\varepsilon(z_i)=-1$, so these values respect $n_i^2=z_i$. For the specified diagonal representative $x$, its torus part uses a common $u$ with $u^{q+1}=-1$. The actual commutator relations give $\widehat\varepsilon^{\,x}=\overline{\widehat\varepsilon}$. These fourth-root values and the diagonal return are part of the source model.

Let $\rho_+,\rho_-$ be the two constituents of the split quadratic principal series of the rank-one $\mathrm{SL}_2(q)$ factor, each of degree $(q+1)/2$. In a rational induced module, the rank-one intertwiner $J$ satisfies $J^2=qI$, and its eigenspaces correspond to $\pm\sqrt q$. The diagonal actor $x$ exchanges them. With the specified central product and diagonal action, the source-inertia model is
\(\Lambda=\operatorname{Ind}_{I\,\mathrm{SL}_2(q)}^{N_s}
             (\widehat\varepsilon\rho_+),\)
whose restriction to $L$ is the degree-$q+1$ source $\lambda_s$.

For $\sigma\in\mathcal H_\ell$, the congruence $q\equiv-1\pmod\ell$ gives $\sigma(\sqrt q)/\sqrt q=\sigma(i)/i$. Thus a coefficient actor conjugating the fourth-root values also exchanges the two rank-one constituents. The same diagonal transport returns the pair. The resulting $\Lambda$ is $\mathcal H_\ell$-invariant in this model. Complex conjugation changes $i$ but fixes the positive real $\sqrt q$. Let $\delta\in\operatorname{Lin}(N_s/L)$ be $-1$ on the two active flips and $1$ on the inactive flip and plane transposition. Then $\overline\Lambda=\Lambda\delta$. The relative labels of $B_2\times A_1$ are rational, so the same quadratic self-duality is retained after tensoring with them. The coordinates below identify this source with the actual $R_{16}$ datum and retain the marked field return.

In dual $F_4$ root coordinates, take the torus point represented by $y=(\tfrac12,\tfrac12,\tfrac12,0)$, where a root $\alpha$ takes value $\exp(2\pi i(\alpha,y))$ at $s$. The roots with value one have type $D_3A_1=A_3A_1$, and $s$ has order $4$. The centralizer Weyl element $w=\operatorname{diag}(-1,-1,1,-1)$ has a three-dimensional negative eigenspace and a one-dimensional positive eigenspace. The latter is the $e_3$-line and gives a short derived $A_1$ on the dual side. The derived root of the actual Levi is therefore long. Its centralizer has type $C_3$, as in the long-root case of \cite[Proposition 4.19]{AnHissLubeckF4}. The negative central coordinates are $e_1,e_2,e_4$, on which $s$ has coordinates $(\tfrac12,\tfrac12,0)$. These are the two active quadratic coordinates and one inactive coordinate of the source model above.
\end{proof}

\begin{lemma}\label{lem:F4-negative-quartic-diagonal-compact}
Retain Lemma~\ref{lem:F4-negative-quartic-source-compact}. The specified operators on the actual finite Levi retain its diagonal relations, source extension and common Galois intertwiners, including the fourth-root factor in the diagonal operator.
\end{lemma}
\begin{proof}
Let $H$ be the derived rank-one subgroup of $L$ and put $L_0=Z(L)^F H$. The actual degree-$q+1$ source restricts as $\lambda_s|_{L_0}=\varepsilon\rho_++\varepsilon\rho_-$. The finite Levi contains a diagonal element $x$ interchanging the two constituents. For the negative mark choose $n_0=n_Hn_C$, with $n_C=n_1n_2n_3$. The two factors commute, and their squares are the same central involution $z$. Thus $n_0^2=1$. Choose the representatives over the prime field, retaining their action on the active-plane transposition. The negative finite-point frame is $F'=\operatorname{Int}(n_0)F_q$.

Write the actual diagonal element as $x=x_1x_2$, where $x_1$ uses a common torus parameter $u$ with $u^{q+1}=-1$ on the three $C_3$ planes. Let $x_2$ belong to the algebraic rank-one torus with $F'(x_2)=zx_2$. The same relation for $x_1$ makes $x$ an actual finite-point element. The two active quadratic coordinates give $\widehat\varepsilon^{\,x}=\overline{\widehat\varepsilon}$ and $\varepsilon(x_1^2)=1$. Choose its $2$-primary representative so that the $\ell$-power colours are trivial on it.

Identify the twisted rank-one factor with $\mathrm{SL}_2(q)$ by Lang transport. In its rational quadratic principal-series module let $J$ be the intertwiner with $J^2=qI$. The diagonal action is represented by a rational signed permutation operator $D$ satisfying
\(DJ=-JD,\; D^2=-R_H(x_2^2),\; R(x)=iD.\)
Consequently $R(x)^2=R_H(x_2^2)$, in agreement with the actual $x^2$ relation. On the torus source inertia $I$ use
\(P_\pm=\frac{1\pm J/\sqrt q}{2},\;
 R(a)=\widehat\varepsilon(a)P_+
      +\overline{\widehat\varepsilon(a)}P_-
 \;(a\in I).\)
If $\widehat\varepsilon(a)=\pm i$, this is $\pm iJ/\sqrt q$. If its value is $\pm1$, it is $\pm I$. The operator $D$ exchanges $P_+$ and $P_-$ and implements the actual diagonal conjugation. Together with the $H$-action, these operators give the induced source extension $\Lambda$ above. Keep the occurrence of $i$ in $R(x)$. No rational matrix realization is inferred from the field of the other operators.

For $\sigma\in\mathcal H_\ell$ write $\sigma(i)=(-1)^{b_\sigma}i$. The preceding relation between $i$ and $\sqrt q$ gives $\sigma(\sqrt q)=(-1)^{b_\sigma}\sqrt q$. Thus $\sigma$ fixes the rational $H$-operators and $R(I)$, and multiplies $R(x)$ by $(-1)^{b_\sigma}$. Since $J$ centralizes the first two sets of operators and anticommutes with $R(x)$, the operator $J^{b_\sigma}$ is a common Galois intertwiner for all source generators.
\end{proof}

\begin{lemma}\label{lem:F4-negative-quartic-field-compact}
Retain Lemma~\ref{lem:F4-negative-quartic-diagonal-compact}. The stated field operator retains the actual negative-marked return and the relative-label sign. With the nonzero-colour source systems and quadratic self-dual anchors, it gives the whole-colour ordinary and mixed block comparison.
\end{lemma}
\begin{proof}
Let $U$ be the negative-marked prime-field lift, so $U^f=n_0^{-1}$. Choose an algebraic rank-one element $a$ with $F_q(a)=an_H$ and put $c=aF_p(a)^{-1}\in H^{F_q}$. The rational principal-series field permutation, followed by the operator of $c$, gives a rational unitary operator $U_0$ commuting with $J$ and satisfying $U_0^f=R_H(n_H^{-1})$. It realizes the field action on the torus inertia. Comparing its action on $x$ with actual conjugation gives a scalar $\epsilon_U\in\{\pm1\}$, using the two rank-one eigenspaces and actual $x^2$ relation. If $\epsilon_U=1$, put $U_1=U_0$. If $\epsilon_U=-1$, iteration of the return relation forces $f$ even. Then $\sqrt q\in\mathbb Q$, and $U_1=(J/\sqrt q)U_0$ corrects that sign while preserving the other source relations and the $f$th power. This choice does not require case-by-case enumeration of the field parameters.

The two active coordinates give $\widehat\varepsilon(n_C)=i\cdot i\cdot1=-1$, so $R(n_0^{-1})=-R_H(n_H^{-1})$. Choose $a_0\in\mu_{2f_2}$ with $a_0^f=-1$, where $f_2$ is the $2$-part of $f$, and set $\widehat U=a_0U_1$. Since $q\equiv-1\pmod\ell$, one has $2f_2\mid\ell-1$ and $a_0$ is $\mathcal H_\ell$-fixed. The actual return is now $\widehat U^f=R(n_0^{-1})$. When $f$ is even, the relevant source matrices and $\widehat U$ are coefficient-fixed. When $f$ is odd, the correction by $J/\sqrt q$ is unnecessary, and $J^{b_\sigma}$ also commutes with $\widehat U$. Thus the specified source field model has the same mixed coefficient on both sides. The relative label $\eta\in\Irr(B_2\times A_1)$ has its own central return sign. Retain an $f$th root in $\mu_{2f_2}$ separately from the source return.

For nonzero colours, keep their actual orbits and the same source operators. The chosen $2$-primary returns are invisible to the $\ell$-power colours. The corresponding relative stabilizer labels are rational, and the same $\delta$ gives quadratic self-duality on the source inertia, with $\delta|_L=1$. The lower classical systems of Theorems~\ref{thm:family-odd-orthogonal} and \ref{thm:family-symplectic} retain the actual central colour and source block. Their signed induction maps transport these labels with the same marked Brauer pair, preserving block membership. On odd inertia, use the unique real global extension and the unique $\delta$-self-dual local extension. The odd Dade-image and real-cover arguments above, followed by actual source-orbit induction, common quotient twists and block-butterfly transport, give the whole-colour comparison on these same source models.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:F4-negative-quartic-source}.
Lemmas~\ref{lem:F4-negative-quartic-normalization-compact}--\ref{lem:F4-negative-quartic-field-compact} construct the actual source, its diagonal and field returns, and the covering-block anchors on the same coloured models.
\end{proof}

\begin{proposition}\label{prop:F4-principal-six-period}
Let $X=F_4(q)$ and let $\ell\ge7$ satisfy $\operatorname{ord}_\ell(q)=6$. The principal-block torus correspondence has compatible global and local extensions on all ordinary inertia layers, whose restrictions and common quotient coefficients satisfy the intermediate-block relations.
\end{proposition}
\begin{lemma}\label{lem:F4-six-period-determinant-compact}
Let $X=F_4(q)$ and $\ell\geq7$ with $\operatorname{ord}_\ell(q)=6$. The cited full-defect correspondence has the stated $\Phi_6^2$-torus, relative group and marked mixed pair. The determinant extraction in the proof preserves a specified cyclic covering block and the comparison of the original virtual character, including the stated Brauer-support variant.
\end{lemma}
\begin{proof}
For the full-defect torus blocks considered next, fix the correspondence and associated mixed pair of \cite[Corollary 7.298 and its proof]{GMdraft}. Its prime-to-$\ell$ degree domain is exactly the union of the height-zero sets of full-defect blocks. For $d=3,6$, its nonzero parameters use \cite[Propositions 7.2 and 7.5 and Corollary 7.3]{GMdraft}. Its characteristic-$2$ zero parameters use \cite[Lemma 7.293 and Propositions 7.296--7.297]{GMdraft}. For $d=4$, the corresponding references are \cite[Lemmas 7.287--7.288 and Propositions 7.289 and 7.294]{GMdraft}. These results provide the ordinary extensions, common factors, mixed functions and marked torus-normalizer endpoints used below. The block restrictions and covering-block anchors are then taken on this fixed correspondence.

For the principal $6$-period block, let $X=F_4(q)$, $\ell\ge7$ and $\operatorname{ord}_\ell(q)=6$. Choose the actual $\Phi_6^2$-torus $T$, put $A=T_\ell\in\operatorname{Syl}_\ell(X)$ and $M=N_X(A)$. Its relative group and scalar center are
\(E=M/T\cong C_3\times\mathrm{SL}_2(3),\;
 |E|=2^3\cdot3^2,\; Z(E)\cong C_6.\)
The two-dimensional action of $E$ on $A[\ell]$ is faithful
and absolutely irreducible, and its scalar subgroup is this
$C_6$. The block, endpoint and ordinary/mixed pair are taken
with the specified six-period source data.

First record the determinant extraction used to preserve a chosen cover. Let $X_0\triangleleft Y$ with $Y/X_0=C_r$, let $\chi\in\Irr(X_0)$, and let $V\in\mathbb Z\Irr(Y\mid\chi)$ satisfy $V|_{X_0}=m\chi$, where $(m,r)=1$. Suppose that for an intermediate group $Z$ the extensions of $\chi$ lie in distinct covering blocks, and that $V|_Z$ is supported in one specified block. Write $V=X_0^\sharp\Psi$ for an extension $X_0^\sharp$ of $\chi$ and a virtual character $\Psi$ of the cyclic quotient. Choose $e$ with $em\equiv1\pmod r$ and put $\widehat\chi=X_0^\sharp(\det\Psi)^e$. If the unique extension of $\chi$ in the specified block is $X_0^\sharp|_Z\lambda$, then support gives $\Psi|_{Z/X_0}=m\lambda$. Consequently $(\det\Psi)|_{Z/X_0}=\lambda^m$ and $\widehat\chi|_Z=X_0^\sharp|_Z\lambda$. The result is independent of the auxiliary extension and carries the same specified ordinary or Galois comparison as $V$.

The same conclusion applies when only the Brauer image $d^1(V|_Z)$ is supported in the specified block, provided the extensions lie in distinct covering blocks. In each other block, the contribution is an integer multiple of its unique extension of $\chi$. Its nonzero Brauer character forces that integer to vanish. This uses the distinct-extension hypothesis block by block.
\end{proof}

\begin{lemma}\label{lem:F4-six-period-zero-compact}
Retain Lemma~\ref{lem:F4-six-period-determinant-compact}. The principal Dade layer $K$ has order prime to $6$ and admits the stated field lifts centralizing $A$. Product rotation and determinant extraction anchor the global and local zero-colour extensions on the same principal cover, retaining the mixed comparison.
\end{lemma}
\begin{proof}
Let $J$ be the $\ell'$-layer of the ordinary inertia and let $K$ be the principal-block Dade quotient. On a Dade-full sublayer, \cite[Theorem 7.4]{RuhstorferSchaefferFryUnipotent} allows the actor to be corrected by an inner element to centralize $A$. For a field subgroup of order $r^u$, with $r\in\{2,3\}$, the $r$-part of the order modulo $\ell$ of the corresponding field scalar is $r^{u+1}$, because $\operatorname{ord}_\ell(q)=6$. A scalar in $E$ has $r$-part at most $r$, so it cannot cancel that field action. Thus the field part of $K$ is prime to $6$. In characteristic $2$, the actual exceptional extension of $E$ is described in \cite[Section 7.296]{GMdraft}. Its odd coset induces a non-inner automorphism of the $\mathrm{SL}_2(3)$ factor. A correction centralizing the faithful $A[\ell]$-module would make that action inner, which is impossible. Consequently $K$ is contained in the field part and $(|K|,6)=1$.

Let $R$ be the Hall $6'$-subgroup of $J$, of order $r$. Then $(r,6\ell)=1$ and $K\le R$. In the marked frame write $F=\operatorname{Int}(n_w)F_q$, where $w$ has order $6$ and the Tits lift $n_w$ has only $2$- and $3$-parts. If $q=p_0^r$, choose a power $n_v$ of $n_w$ with $n_v^r=n_w$ and set $\delta=\operatorname{Int}(n_v)F_{p_0}$, so $\delta^r=F$. Thus $\delta$ has actual order dividing $r$ on $X=X^F$, preserves $T$, acts by a scalar on $A$, and acts trivially on $E$. If $R$ stabilizes an $E$-orbit of a colour $t$ and $\delta t=et$ with $e\in E$, then $\delta^rt=t$ gives $e^rt=t$. The order of $e$ has only $2$- and $3$-parts, so $(r,6)=1$ implies $et=t$ and hence $\delta t=t$. For an element of $K$, the scalar action can also be cancelled by a scalar of order dividing $6$, being simultaneously of $6'$-order, it is one. These chosen lifts centralize $A$ on the Dade layer.

For zero colour, $d$-Harish--Chandra transitivity gives the signed isometry formula
\(R_T^X(1)=\sum_{\eta\in\Irr(E)}\eta(1)\,\mathcal I(\eta),\)
with the source normalization of \cite[Theorem 3.2]{BroueMalleMichel}. The occurring multiplicities have absolute value $1$, $2$ or $3$ and are therefore coprime to $r$. Use the product-rotation model on the $r$-fold product, with the actual $\delta$-return, and extract the selected $\chi$-isotypic virtual character. The cohomological rotation construction in \cite[Section 9.14]{Feitdraft} uses this same product return. Its naturality under coefficient transport gives the comparison of the selected isotypic virtual character.

On restriction to the $K$-layer, the specified unipotent source and \cite[Proposition 7.11]{RuhstorferSchaefferFryUnipotent} place its constituents in the principal covering block. The extensions of $\chi$ are in distinct covers on this Dade-full layer. The determinant extraction above therefore produces the selected extension in that principal cover while keeping the same coefficient comparison. Locally, perform the same extraction in the relative $\eta$-isotypic summand, with the same multiplicity and principal torus source. This anchors both zero-colour extensions on the same principal cover. The $2$- and $3$-primary ordinary comparisons are those in \cite[Corollary 7.298, with Propositions 7.296--7.297]{GMdraft}. Use their cyclic gluing while retaining the selected restriction to $K$.
\end{proof}

\begin{lemma}\label{lem:F4-six-period-nonzero-compact}
Retain Lemmas~\ref{lem:F4-six-period-determinant-compact} and \ref{lem:F4-six-period-zero-compact}. For each nonzero colour $t$, the specified proper-Levi source and its local Clifford model give global and local extensions anchored on the same principal cover on $K$, with their source factors and mixed comparisons retained.
\end{lemma}
\begin{proof}
For the ordinary and mixed induction comparison below, use \cite[Proposition 7.2 and Corollary 7.3]{GMdraft} for field actors and \cite[Proposition 7.5]{GMdraft} for the exceptional actor in characteristic $2$. Their source is $\beta=\kappa_t\rho\in\mathcal E(H,t)$, with $H^*=C_{X^*}(t)$. Thus the full-centralizer hypothesis holds, and this Levi assignment is preserved by conjugation and coprime power maps. These results identify the full inertia and give the same factors and mixed comparison functions for $\beta$ and its signed Lusztig induction. They apply to the semisimple parameter $t$ itself, without assuming that $t$ has order prime to the block prime $\ell$. The torus source is the identity system. The $A_2$ and ${}^2A_2$ sources are by Theorems~\ref{thm:family-linear} and~\ref{thm:family-unitary}. Locally, \cite[Lemma 7.7]{GMdraft} retains the same central line $\kappa_t$ and section cocycle before Clifford induction. The covering-block anchors are the ones established below.

For a nonzero colour $1\ne t\in A^*$, the good-prime centralizer data make $H^*=C_{X^*}(t)$ a proper Levi. The $6$-period action has no $\pm1$ eigenspace on the relevant toral lattice. Its stable proper root subsystem has rank zero or two. The length-preserving automorphism of $B_2$ or $A_1^2$ cannot supply the required $3$-part. Thus $H$ is a torus or has a unitary $A_2$ derived factor with a $\Phi_6$ central torus. The isolated order-$3$ $\ell'$-source is a different block and is not included in this principal-colour argument.

Write the source on $H$ as $\lambda_t=\kappa_t\rho$, where $\kappa_t$ is a central $\ell$-power-order linear character and $\rho$ is unipotent. In the unitary $A_2$ case, the three unipotent degrees are $1$, $q(q-1)$ and $q^3$. All are prime to $\ell$, and their characters are rational. The fixed-colour argument above makes an $R$-stable colour actually $\delta$-fixed, and hence gives an actual $\delta$-stable $H$. Since $r=|R|$ is odd, choose the unique real $R$-extension $\widehat\rho$. On the $K$-layer, the selected field lifts centralize the Sylow subgroup $A$. The Alperin--Dade restriction criterion applies because the lifts centralize $A$, and places this extension in the principal cover. The central colour has a unique $\ell$-power-order $R$-extension $\widehat\kappa_t$, because $R$ has order prime to $\ell$. This choice is natural under source and coefficient transport.

Use the extended induction of \cite[Propositions 7.2 and 7.5]{GMdraft} in the same product-rotation frame. Since $H^*=C_{X^*}(t)$, its restriction to $X$ is $\pm\chi$ for the selected colour character, with the source factors and mixed comparisons of those propositions. On the $K$-layer, the extension $\widehat\kappa_t$ is trivial on $\ell$-regular elements. The generalized decomposition formula in the setting of \cite[Lemma 7.2 and its proof]{RuhstorferSchaefferFryUnipotent} therefore gives the stated equality
\(d^1 R_{H\rtimes K}^{X\rtimes K}
       (\widehat\kappa_t\widehat\rho)
 =d^1 R_{H\rtimes K}^{X\rtimes K}(\widehat\rho).\)
The right side has principal-block support by the unipotent source application of \cite[Proposition 7.11]{RuhstorferSchaefferFryUnipotent}, with the actual centralizer and component hypotheses. The distinct-cover form of determinant extraction above lifts this Brauer support to ordinary support for the left side. Its multiplicity is $\pm1$, so the selected extension is anchored in the same principal cover without any further coprimality condition.

Locally retain the same $\kappa_t$ and the actual relative stabilizer $E_t$. Its action on a nonzero colour has a cyclic reflection stabilizer or the trivial stabilizer, and the selected relative degrees are one. In the indicated Hall model, after removing the normal $\ell'$-torus, $K$ centralizes $A$ and acts trivially on the relative quotient. The extension with trivial $K$-action on the source lies in the principal cover, and the $\ell$-power colour extension is the same one used globally. The unitary source system of Theorem~\ref{thm:family-unitary}, followed by \cite[Propositions 7.2 and 7.5 and Lemma 7.7]{GMdraft}, gives the full mixed comparison for this same source and Clifford-induced local character.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:F4-principal-six-period}.
Lemmas~\ref{lem:F4-six-period-zero-compact} and \ref{lem:F4-six-period-nonzero-compact} provide the zero- and nonzero-colour anchors. 

The global and local $R$-extensions for zero and nonzero colours are now anchored on $K$. The specified cyclic gluing incorporates the $2$- and $3$-primary inertia comparisons while preserving these restrictions. The linear-twist stabilizer in \cite[Corollary 7.5]{RuhstorferSchaefferFryUnipotent} then carries the anchor through $J$. For an intermediate subgroup with Sylow $\ell$-subgroup $Q$, the normality of $X$ and $A=Q\cap X$ give $N_Y(Q)\le N_Y(A)$. No separate characteristic-subgroup assertion is used. The remaining $\ell$-quotient unique-cover, Clifford restriction and block-butterfly steps use the same pair. The full mixed pair and the actual endpoint in this assembly are those of \cite[Corollary 7.298]{GMdraft}. Its selected extensions are normalized by the preceding product-rotation and covering-block calculations.
\end{proof}

\begin{proposition}\label{prop:F4-cubic-six-period}
Let $X=F_4(q)$ with $q\equiv-1\pmod3$, and let $\ell\ge7$ satisfy $\operatorname{ord}_\ell(q)=6$. The isolated order-$3$ full-defect block with two unitary $A_2$ centralizer factors satisfies the same-pair ordinary and mixed block relations through its cubic torus source.
\end{proposition}
\begin{proof}
Now take the isolated order-$3$ nonprincipal block in this $6$-period case. Its rational class requires $q\equiv-1\pmod3$, and its dual centralizer has two unitary $A_2$ factors, see \cite[Table 4 and Section 5.2]{AnHissLubeckF4}. Use the same $T$, $A$ and $M=N_X(A)$, but retain the order-$3$ torus source $\varepsilon$ dual to $s$. Its source inertia $N_s=M_\varepsilon$ has $E_s=N_s/T\cong C_3\times C_3$. The actual extension of $\varepsilon$ and its finite lifts are those of the cubic torus model in \cite[Section 7.298]{GMdraft}. For a colour $\theta_t=\varepsilon\kappa_t$, put $I_t=M_{\theta_t}\le N_s$. The quotient $I_t/T$ is a subgroup of $C_3^2$, and the relevant characters over $\theta_t$ are linear with values of $3$- and $\ell$-power order. The source model allows higher $3$-power values arising from actual lifts.

The preceding centralizer-of-$A$ argument for the Dade layer does not use principalness. It applies to this full-defect block and puts its Dade quotient $K$ inside the Hall $6'$-subgroup $R$ of its $\ell'$-inertia, with $(|R|,6\ell)=1$. The selected field root $\delta$ also fixes each $R$-stable colour after the same orbit argument, including both $\varepsilon$ and $\kappa_t$. The identification of the global and local Dade layers uses the stated equivariant covering-block correspondence on the actual Brauer pair.

Choose a sufficiently large common cyclotomic field $\mathbb L=\mathbb Q(\zeta_{3^a\ell^b})$ for the source values. An $R$-invariant linear source character of $3$- and $\ell$-power order has a unique extension of the same prime support to its cyclic $R$-overgroup. Indeed, cyclic extendibility gives an extension, and a unique quotient-line twist removes its $R$-primary part. Inducing from the actual $I_t\rtimes R$ gives an $\mathbb L$-valued local extension.

For the corresponding global characters, opposition sends $st$ to $(st)^{-1}$ and preserves the two unitary $A_2$ root lengths and their unipotent labels. With the Galois--Jordan transport of \cite[Theorem 5.1]{SrinivasanVinrootGalois}, the selected global characters are real in the stated source model. Their fields of values lie in a sufficiently large choice of $\mathbb L$. Since $R$ has odd order, the unique real $R$-extension exists and has the same field of values. No prime dividing $|R|$ divides $3\ell$, so $\mathbb L$ contains no primitive root of any such prime order. The global and local $\mathbb L$-valued extensions are therefore unique. A mixed actor restoring a base character preserves $\mathbb L$ and fixes that extension, giving comparison coefficient one on this coprime layer.

The local block anchor uses a restored cubic duality without assuming that the local character is real. Suppose $X_0\triangleleft Y$, with $Y/X_0$ cyclic of order prime to $6\ell$, and let $a$ be a semilinear involution acting on quotient lines by inversion. Let $\psi\in\Irr(X_0)$ and an invariant linear character $\delta$ satisfy $\psi^a=\psi\delta$, $\delta^3=1$ and $\delta^a=\delta^{-1}$. Because the quotient has order prime to $3$, the character $\delta$ has a unique extension $\widehat\delta$ of order dividing $3$. Uniqueness gives $\widehat\delta^a=\widehat\delta^{-1}$. On the extension torsor put $\mathcal T_a(\Psi)=\Psi^a\widehat\delta^{-1}$. This is an involution and inverts quotient-line twists, so the odd torsor has a unique fixed extension. Suppose the block is $a$-stable, the layer is Dade-full, and $\delta|_{C_{X_0}(A)}=1$. Then $\widehat\delta|_{C_Y(A)}=1$, since its image has order dividing both $3$ and $|Y/X_0|$. The twist fixes each covering Brauer pair, so the fixed extension lies in the unique $a$-stable cover.

For the present colour inertia, take $a$ to be complex conjugation followed by the actual toral opposition $n_0$. It restores $\theta_t$. For a linear source character $\psi_t$ of $I_t$, the ratio $\delta_t=\psi_t^a/\psi_t$ is trivial on $T$ and has order dividing $3$, since $I_t/T\le C_3^2$. It satisfies $\delta_t^a=\delta_t^{-1}$ and is retained on the actual source inertia. The primary extension constructed above has the required ratio given by the unique cubic extension of $\delta_t$. As $C_{I_t}(A)=T$, the preceding argument puts it in the unique $a$-stable cover on the $K$-layer.

After Fong--Reynolds and Clifford induction to $M$, the opposition correction is inner in $M$, so this cover is real there. The global real extension lies in the unique real cover, and the specified Harris--Kn\"orr correspondence is compatible with conjugation and inner transport. These covers therefore match without assuming that the linear source or its induced local character is real, and without extending $\delta_t$ to all of $M$.

Finally, $q\equiv-1\pmod3$ forces $f$ odd. The remaining field comparisons use the original cubic source model. In characteristic $2$ the exceptional actor and its source orbit are retained. Equal and unequal partition labels use their respective inertia groups. For nonzero $t$, use the proper-classical systems of Theorems~\ref{thm:family-linear}, \ref{thm:family-unitary}, \ref{thm:family-odd-orthogonal} and \ref{thm:family-symplectic}. Their actual source induction retains the same cubic source and central colour. The $R$-extension is the unique $\mathbb L$-valued one above, so cyclic gluing preserves its $K$-cover anchor. The remaining cover-stabilizer, $\ell$-quotient and block-butterfly steps use the same actual endpoint. The unique $\mathbb L$-valued extension and its retained $K$-anchor therefore fix the same upper pairing at the actual endpoint, common quotient twists give every ordinary coefficient.
\end{proof}

\begin{proposition}\label{prop:F4-principal-three-period}
Let $X=F_4(q)$ and let $\ell\ge7$ satisfy $\operatorname{ord}_\ell(q)=3$. The principal-block torus correspondence admits principal-cover anchors for every zero and nonzero colour, with the actual exceptional graph-field return retained. Its fixed mixed pair satisfies all ordinary intermediate-block identities.
\end{proposition}
\begin{lemma}\label{lem:F4-three-period-dade-compact}
Let $X=F_4(q)$, $\ell\geq7$ and $\operatorname{ord}_\ell(q)=3$. For the stated Sylow torus $A$ and ordinary field two-layer $S$, the actual scalar action $\alpha$ and the principal Dade subgroup satisfy $K=\alpha^{-1}(\{1,-1\})$ and $K_0=\ker\alpha$, with the indices described in the proof. The ordinary field Dade image has no three-part.
\end{lemma}
\begin{proof}
For the principal $3$-period block, let $X=F_4(q)$, $\ell\ge7$ and $\operatorname{ord}_\ell(q)=3$. Use the actual torus $T$, its Sylow subgroup $A=T_\ell$, and $E=N_X(A)/T\cong C_3\times\mathrm{SL}_2(3)$. The scalar subgroup of $E$ on $A$ is $C_6$. The order argument in the $6$-period case excludes the $3$-part of the ordinary field Dade image. The characteristic-$2$ exceptional coset is kept separate from the ordinary field calculation below.

Let $S=C_{2^a}$ be the Sylow $2$-subgroup of the ordinary field inertia, and write $q=q_0^{2^a}$. A Tits representative $n_w$ of the $3$-period Weyl mark may be chosen of order $3$. Choose a power $n_v$ of $n_w$ with $n_v^{2^a}=n_w$. In the marked frame, $\delta=\operatorname{Int}(n_v)F_{q_0}$ satisfies $\delta^{2^a}=F$, so it is an actual lift of $S$ on the finite group. It acts by a scalar on $A$ and induces the identity on $E$. Let $S\xrightarrow{\alpha}\operatorname{Aut}(A)$ be this scalar action, with image of order $2^b$, and put $c=v_2(\ell-1)$. Reduction on $A[\ell]$ is faithful on the $2$-primary scalar group, so $b\le c$.

The principal-block Dade group on this layer is obtained from the centralizer of $A$ as in \cite[Lemma 2.4]{RuhstorferSchaefferFryUnipotent}. Its image and the kernel of the scalar action are $K=\alpha^{-1}(\{1,-1\})$ and $K_0=\ker\alpha$, where the displayed set is intersected with the image of $\alpha$. Indeed, the $2$-primary scalars available for an inner correction are precisely $\pm1$ in $E$. Thus $\bigl(\lvert S\rvert/\lvert K_0\rvert\bigr)=2^b$ and $\bigl(\lvert K\rvert/\lvert K_0\rvert\bigr)\le2$. If $b\le1$, then $K=S$. If $b\ge2$, then $\bigl(\lvert K\rvert/\lvert K_0\rvert\bigr)=2$ and $\bigl(\lvert S\rvert/\lvert K\rvert\bigr)=2^{b-1}$. The whole subgroup $K$ is retained, including the possibility that it has large order.
\end{proof}

\begin{lemma}\label{lem:F4-three-period-ordinary-zero-compact}
Retain Lemma~\ref{lem:F4-three-period-dade-compact}. The stated ordinary-field extensions of the selected zero-colour characters admit compatible principal-cover anchors on $K$, using the $\mathbb Q(\zeta_3)$-valued small-multiplicity argument and the same local relative model.
\end{lemma}
\begin{proof}
For the selected principal zero-colour characters, the ordinary field construction uses the common field $\mathbb L=\mathbb Q(\zeta_3)$. The relevant source and unipotent eigenvalue data lie in $\mathbb L$. The characters whose degree contains $\Phi_3(q)$ are outside this prime-to-$\ell$ packet. On a $2$-power field layer, a cubic eigenvalue has a unique root of the required $2$-power order inside $\mu_3$. The ordinary-field source and relative Hecke construction from \cite[Section 9.2]{Feitdraft} therefore gives the specified $\mathbb L$-valued extensions in this setting. Locally the field action is trivial on $E$, and the source is one, so the corresponding relative labels have $\mathbb L$-valued extensions. This uses ordinary field inertia and does not include an exceptional graph-field lift.

The following small-multiplicity argument fixes the cover over $K_0$. Suppose $b\ge2$, let $\chi^\sharp$ be an $\mathbb L$-valued extension of a zero-colour character $\chi$ to $X\rtimes S$, and let $V$ be an $\mathbb L$-valued virtual character supported above $\chi$ with $V|_X=m\chi$, where $0<|m|\le3$. Assume that $V|_{XK_0}$ is supported in a specified cover and that this cover contains a unique extension $\widehat\chi_0$ of $\chi$, also $\mathbb L$-valued. Write $V=\chi^\sharp\Psi$ and $\widehat\chi_0=\chi^\sharp|_{XK_0}\lambda$. The quotient line $\lambda$ is $2$-primary and $\mathbb L$-valued. Since $\mathbb L\cap\mu_{2^\infty}=\{\pm1\}$, it is trivial or quadratic. If it were nontrivial, every line of $S$ restricting to $\lambda$ would have order $2^{b+1}$. The Galois group over $\mathbb L$ acts on these lines by all odd powers, with orbit length $2^b$. The coefficients of the $\mathbb L$-valued $\Psi$ are constant on such orbits, whereas their sum on this restriction fibre is $m$. This would force $2^b\mid m$, contrary to $2^b\ge4>|m|$. Hence $\lambda=1$. If $K_0=1$, the same conclusion is immediate. The argument also covers $m=\pm2$, without requiring $m$ to be coprime to $|S|$.

In the actual product-rotation model, project the extended $R_T^X(1)$ to the selected $\chi$-isotypic summand. The $6$-period relative degree calculation, applied to the same $E$, gives multiplicity $m=\pm\eta(1)$ with $\eta(1)\in\{1,2,3\}$. On $K_0$ the chosen lifts centralize $A$. The specified unipotent source application of \cite[Proposition 7.11]{RuhstorferSchaefferFryUnipotent} places the virtual character in the principal cover. The Alperin--Dade restriction bijection gives the unique principal extension there, and its uniqueness makes it $\mathbb L$-valued. The preceding argument places $\chi^\sharp|_{XK_0}$ in that cover. The corresponding local projection uses the same multiplicity and principal torus source.

If $b\le1$, the principal cover on $K=S$ contains a unique extension of each selected character. The stated Galois invariance of the base and block fixes that extension. If $b\ge2$, the principal extension over $K$ and the chosen $\chi^\sharp|_{XK}$ agree over $K_0$. Their quotient line therefore has order at most $2$ and is inflated from $K/K_0$. It extends to a line of $S$ of order at most $2^b$. Because $2^b\mid\ell-1$, this line is $\mathcal H_\ell$-fixed. The resulting correction preserves the $K_0$ restriction and coefficient comparison while placing the extension in the principal cover on $K$. Apply the same construction to the local relative model, keeping its own actual cover anchor.
\end{proof}

\begin{lemma}\label{lem:F4-three-period-local-graph-compact}
In characteristic two, retain the actual graph--field extension of the setting in Lemma~\ref{lem:F4-three-period-dade-compact}. The specified marked local operators retain the graph--field return and give principal local covers on $K$. The proof identifies the remaining critical global cover comparisons.
\end{lemma}
\begin{proof}
Retain the actual graph-field return in characteristic $2$. Write $q=2^f$, $f=2^af_0$ with $f_0$ odd, and put $c=v_2(\ell-1)$ and $b=v_2(\operatorname{ord}_{\ell}(2))$. The ordinary field $2$-layer is $S=C_{2^a}$. For an exceptional-stable label, the full outer $2$-layer is cyclic of order $2^{a+1}$, denote it by $J$, with $\bigl(\lvert J\rvert/\lvert S\rvert\bigr)=2$. The scalar action on the torus has order $2^b$, where $b\leq\min(a,c)$. Keep $K=\alpha^{-1}(\{\pm1\})\leq S$ as above. If $K\ne1$, then $\bigl(\lvert J\rvert/\lvert K\rvert\bigr)=2^{\max(b,1)}$. Consequently a nontrivial quadratic line of $K$ extends to a line of $J$ of minimum order $2^{\max(b,1)+1}$. Such an extension is $\mathcal H_\ell$-fixed when $\max(b,1)+1\leq c$. If $K=1$, there is no cover difference on this layer to correct.

For the local construction take the characteristic-$2$ Tits representatives in the marked group with $F=\operatorname{Int}(n_w)F_q$, $w=La$ of order $3$ and $z=-I$. Let $D=v\iota$ centralize $w$ and satisfy $D^2=z$, and let $h=n_v\gamma$, where $\gamma^2=F_2$. The actual relations are $h^2=n_zF_2$ and $h^{2f}=n_z^f n_w^{-1}$. Indeed, $n_z$ commutes with $F_2$, and on the finite group $F_q$ acts as conjugation by $n_w^{-1}$. Thus the second relation includes the indicated power of $n_z$. The lift $h$ need not be a complement of order $2f$.

Choose $r$ with $r2^a\equiv1\pmod3$ and set $\delta=n_w^r F_{2^{f_0}}=n_w^r n_z h^{2f_0}$. Then $\delta^{2^a}=F$, so its action gives the ordinary field $2$-layer. For a local label $\eta$, write $\eta(z)=(-1)^j$, with $j\in\{0,1\}$. With the cubic-primary normalization $\beta_0$, the exceptional operator satisfies
\(R(h)=\beta_0\widehat\eta(D),\;
 \widehat\eta(D)^2=\eta(z),\;
 \beta_0^{2f_0}=\eta(w)^{-r}.\)
The normalization is $\mathcal H_\ell$-fixed. In particular, before any further $2$-primary correction, the two occurrences of $\eta(z)$ in the expression for $\delta$ cancel, giving
\(R(\delta)=\eta(w)^r\eta(z)\,
 \beta_0^{2f_0}\eta(z)^{f_0}=1.\)

Suppose first that $2$ is a nonsquare modulo $\ell$. Then $b=c\leq a$. Take a primitive $2^{c+1}$-st root $\zeta$ and use the local extension $R(h)=\beta_0\zeta^j\widehat\eta(D)$. Here $\zeta^{2f}=1$, and its Galois sign compensates the change in the exceptional operator when $\sqrt2$ is moved. The preceding calculation becomes $R(\delta)=\zeta^{2f_0j}$. Since $b\geq1$, the element $k=n_z\delta^{2^{b-1}}$ centralizes the torus defect group and has outer image generating $K$. Its operator is $R(k)=(-1)^j\zeta^{f_0 2^b j}=1$. If $2$ is a square modulo $\ell$, no $\zeta$ is needed and $R(\delta)=1$. When $b=0$, take $k=\delta$. When $b\geq1$, the same formula for $k$ gives $R(k)=(-1)^j$. In the latter case, a line of $J$ of order at most $2^{b+1}$ corrects this sign, and it is $\mathcal H_\ell$-fixed because $b<c$.

The torus source is trivial and the relevant centralizer is $T\langle k\rangle$. The displayed normalization is trivial on its complement, so its Brauer root is principal. Brauer correspondence places the resulting local extension in the principal cover. Labels moved by the exceptional actor use their ordinary inertia instead. The local conclusion uses the stated marked model and source identification, matching it to the global cover requires the corresponding global comparison. In the range $\max(b,1)+1\leq c$, a quadratic cover difference may be corrected by the fixed quotient line above. The remaining boundary comparisons require the principal-cover constructions below.

Put $Y=XK$. In the critical cases $K\ne1$ and $\bigl(\lvert J\rvert/\lvert K\rvert\bigr)=2^c$. This holds when $2$ is a nonsquare modulo $\ell$, and also when $\ell\equiv7\pmod8$ and $b=0$. Every $\mathcal H_\ell$-fixed linear character of $J$ has order dividing $2^c$, so its restriction to $K$ is trivial. Thus, if two $\mathcal H_\ell$-fixed full extensions of a character exist, Gallagher's theorem shows that their restrictions to $Y$ coincide. In particular, it is enough to construct one full $\mathcal H_\ell$-fixed extension of the specified principal $Y$-extension, ordinary extendibility alone does not settle its covering block.
\end{proof}

\begin{lemma}\label{lem:F4-three-period-hecke-anchor-compact}
Retain Lemma~\ref{lem:F4-three-period-local-graph-compact}. The principal-series Hecke block $e_0$ has the stated principal-cover extensions. The crossed-Hecke model supplies compatible exceptional extensions where applicable. The odd-multiplicity criterion in the proof yields fixed extensions of the remaining principal anchors under its stated hypotheses.
\end{lemma}
\begin{proof}
First consider the principal series. Let $\mathcal O$ be a sufficiently large complete modular coefficient ring and let $B$ be a field-stable Borel subgroup. Form the permutation lattice $P=\mathcal O[X/B]=\operatorname{Ind}_{B\rtimes K}^{Y}(1)$. Since $\operatorname{ord}_\ell(q)=3$, both $B$ and $K$ have order prime to $\ell$, and $P$ is projective. The field operators fix the Borel double-coset operators. Hence its endomorphism algebra over $\mathcal OY$ is the integral $F_4$ Hecke algebra. If $e$ is a block idempotent of this endomorphism algebra, then $Pe$ belongs to a single $\mathcal OY$-block. The central idempotents of $\mathcal OY$ give central orthogonal idempotents in $\operatorname{End}_{\mathcal OY}(P)$, and $e$ is indecomposable. In particular, if $Pe$ contains $1_Y$, all its constituents lie in the principal block of $Y$.

Let $e_0$ be the Hecke block containing the trivial character. The ordinary field permutation on a characteristic-$0$ isotypic component $M_\chi\otimes V_\chi$ commutes with the Hecke action and gives the canonical field extension of $\chi$. It follows from the preceding paragraph that this extension belongs to $B_0(Y)$ for every label in $e_0$. For the exceptional-stable labels in $e_0$, the central longest element $w_0$ has scalar $+1$. Indeed, the generic central operator $T_{w_0}$ has scalar $\varepsilon_\chi u^{m_\chi}$ with $\varepsilon_\chi\in\{1,-1\}$, and the two signs have distinct residues because $q$ has odd order $3$ modulo $\ell$. The sign is therefore constant on a modular Hecke block and equals $+1$ on $e_0$.

When $f$ is even, the rational crossed-Hecke model on this $+1$ component in \cite[Section 9.8]{Feitdraft} gives a rational full exceptional extension whose square is the ordinary field operator. Its restriction to $Y$ is the canonical principal extension above. When $f$ is odd, the ordinary field $2$-layer is trivial, labels moved by the exceptional actor use their ordinary inertia. This argument applies to $e_0$ as a block, without identifying it with the other Hecke block indexed by $\phi_{4,1}$.

Record the odd-multiplicity device used for the remaining principal-cover anchors. Let $\chi_Y^0$ be the unique principal extension on $Y$, and let $V$ be an $\mathcal H_\ell$-fixed virtual character of $XJ$ supported on extensions of $\chi$. If the principal block projection of $V|_Y$ is $d\chi_Y^0$ with $d$ odd, then $\chi_Y^0$ has an $\mathcal H_\ell$-fixed extension to $XJ$. Indeed, the extensions form a torsor for $\operatorname{Lin}(J/K)$, and the Galois image on that $2$-power torsor is a $2$-group. Every nontrivial orbit has even length, so an invariant integral virtual character of odd total multiplicity has a fixed constituent. The coefficients may be negative.
\end{proof}

\begin{lemma}\label{lem:F4-three-period-cuspidal-anchor-compact}
In the critical characteristic-two cases of Lemma~\ref{lem:F4-three-period-local-graph-compact}, the specified finite-order lifts and torus-induction comparisons give the stated fixed principal-cover anchors for $F_4^{II}[1]$ and the cubic labels, retaining the actual Dade-layer returns.
\end{lemma}
\begin{proof}
For $\ell\equiv3\pmod8$, choose the finite-order normalizer lift $y=n_w^r h^{f_0}$ with $r2^{a+1}\equiv1\pmod3$. Then $y$ has order $2^{a+1}$, and $y^2=n_z\delta$ centralizes $A$. For $\ell\equiv5\pmod8$, use the order-$8$ exceptional lift coming from the binary-octahedral element $(1+i)/\sqrt2$. The resulting finite-order lift $y_8$ satisfies $y_8^4=n_z\delta^2$, which centralizes $A$. In either case, the finite cyclic action on the corresponding product model admits a stable torus and Borel. Transport a chosen Borel around the factors and use the finite return relation.

For the order-$2^{a+1}$ lift $y$, the finite return is $y^{2^{a+1}}=1$. In the product model with $2^{a+1}$ factors, choose in the first factor a Borel containing the corresponding torus and transport it around the factor cycle by $y$. The finite return gives the original Borel after the last step. The product Borel and product torus are therefore $y$-stable. This uses the finite factor cycle. It does not require the chosen Borel itself to be stable under the original Steinberg map.

For $\ell\equiv3\pmod8$, the scalar action of $\delta$ on $A$ has order $2$ and is inversion. Thus $y^2=n_z\delta$ acts trivially on $A$, and its outer image generates $K=J^2$. For $\ell\equiv5\pmod8$, the scalar action of $\delta$ has order $4$. The fourth power $y_8^4=n_z\delta^2$ acts trivially on $A$ and generates the image of $K=J^4$. These identities identify the actual torus centralizers used on the two Dade layers.

Disconnected torus induction from the trivial source gives an $\mathcal H_\ell$-fixed virtual character of the full extension. Its restriction to $Y$ is in the principal block by the torus-source comparison \cite[Proposition 7.11]{RuhstorferSchaefferFryUnipotent}. Its restriction to $X$ is $R_T^X(1)$. The multiplicities of $F_4^{II}[1]$ and of each member of the cubic pair are, respectively,
\[
 \langle R_T^X(1),F_4^{II}[1]\rangle=3,\;
 \langle R_T^X(1),F_4[\theta]\rangle
 =\langle R_T^X(1),F_4[\theta^2]\rangle=-3.
\]
These are the Fourier coefficients for the indicated torus class. To recover their signs, use the degree formulas in \cite[p.~461]{CarterFiniteLie}, whose residues modulo $\Phi_3(q)$ are $3$ and $-3$. At the auxiliary value $q=2^6$, take $\ell_0=73$ and a Sylow subgroup $A_0\cong C_{73}^2$ in the same torus class. Each root kernel on $A_0$ has at most $73$ elements, and there are $2^4\cdot3$ roots. Hence $A_0$ contains a regular element $t$. The Deligne--Lusztig restriction formula gives $\chi(t)=\langle R_T^X(1),\chi\rangle$, while the $73$-element congruence gives $\chi(t)\equiv\chi(1)\pmod{73}$. On the other hand, $\langle R_T^X(1),R_T^X(1)\rangle=2^3\cdot3^2$ bounds the absolute value of each multiplicity by $\sqrt{2^3\cdot3^2}<9$. These congruences and the bound determine the displayed integers. The Fourier coefficients depend on the Weyl class, so the same integers apply to the present values of $q$.

For either congruence class, project the virtual character to the $\chi$-isotypic part and then apply the principal block idempotent on $Y$. The resulting invariant virtual character restricts to $m_\chi\chi_Y^0$, where $m_\chi=\pm3$. Its constituents over $\chi_Y^0$ form a torsor for $\operatorname{Lin}(J/K)$, of order $2$ or $4$. The Galois action on that torsor has $2$-group image, so nonfixed orbits have even size. Since the signed total coefficient is odd, at least one extension is fixed by $\mathcal H_\ell$. This gives the principal anchor for each label without requiring the virtual character to be an effective character.

For $\ell\equiv7\pmod8$ distinguish the two relevant lifts, namely $K$ is represented by $\delta$, whereas $y^2=n_z\delta$. Let $R_0$ be the principal torus-source character on $Y=X\langle\delta\rangle$, and let $R_1$ be the restriction of the full disconnected induction using $T\langle n_z\delta\rangle$. Both restrict to $R_T^X(1)$. The disconnected induction inner-product formula \cite[Proposition 3.2]{DigneMichelDisconnected}, together with $|C_W(w)|=2^3\cdot3^2$ and the two central subgroups generated by $\delta$ and $n_z\delta$, gives
\(\langle R_1,R_0\rangle_Y
   =\bigl(\lvert C_W(w)\times K\rvert/\lvert \langle\delta,z\rangle\rvert\bigr)=2^2\cdot3^2.\)
Writing $m_\chi=\langle R_T^X(1),\chi\rangle$ and $a_\chi=\langle R_1,\chi_Y^0\rangle$, this becomes $\sum_\chi m_\chi a_\chi=2^2\cdot3^2$. Modulo $2$, the moved exceptional pairs contribute zero. The already anchored labels $1_X,\phi_{4,8},\mathrm{St}$ have odd contributions, those of $\phi_{4,1},\phi_{4,13}$ are even, as is that of $\phi_{16,5}$ by the norm $2^3\cdot3^2$. More explicitly, the torus multiplicities of $1_X,\phi_{4,8},\mathrm{St}$ are $1$, and those of $\phi_{4,1},\phi_{4,13}$ are $-2$. The three cuspidal multiplicities above are odd. Since $\sum_\chi m_\chi^2=2^3\cdot3^2$ and the terms in every moved pair have equal multiplicity, the remaining fixed multiplicity $m_{\phi_{16,5}}$ is even. The cubic pair contributes an even sum, because its two $a_\chi$ are equal by Galois transport. For this equality, use the same geometric induction over an auxiliary coefficient prime $5$. Its Galois action squares the cubic roots and interchanges the two labels, while preserving the principal block and its unique extensions. Consequently
\(0\equiv1+1+1+a_{F_4^{II}[1]}\pmod2.\)
The odd-multiplicity device now supplies a full fixed principal extension of $F_4^{II}[1]$ in this remaining congruence class as well.
\end{proof}

\begin{lemma}\label{lem:F4-three-period-cohomology-anchor-compact}
In the remaining characteristic-two zero-colour comparison of Lemma~\ref{lem:F4-three-period-local-graph-compact}, the specified Coxeter cohomology summand gives common principal-cover anchors for $\phi_{4,1}$ and the cubic pair, with the normalized operator and actual field return retained.
\end{lemma}
\begin{proof}
It remains to describe the common anchor for $\phi_{4,1}$ and the cubic pair. In the Coxeter variety construction of \cite[Section 9.9]{Feitdraft}, the endomorphisms $F$ and $T$ satisfy $T^2=FF_2$, $T^{2f}=F^{f+1}$ and $TF=FT$. Choose a primitive cube root $\xi\in\mathbb Z_\ell$ with $\xi\equiv q\pmod\ell$. In the residual generalized $F$-eigenvalue-$1$ summand of the compactly supported cohomology, the characteristic-$0$ Euler character is $\Theta_X=\mathrm{St}+F_4[\xi]-\phi_{4,1}$. The three terms occur with $F$-eigenvalues $1$, $\xi q^2$ and $q^3$, respectively, and all three reduce to $1$. The other listed eigenvalues $q,q^2,q^4,-q,-q^2,-q^3,\pm i q^2$, and the conjugate cubic eigenvalue times $q^2$, do not reduce to $1$ in this range. The cohomological degrees give the indicated Euler signs in degrees $4$, $4$ and $7$. This uses the full integral generalized eigensummand, not separate integral idempotents for its three ordinary constituents. The Coxeter torus has order $\Phi_{12}(q)$, which is prime to $\ell$ here, so the corresponding cohomology complex and this direct summand are perfect \cite[Proposition 3.7 and Section 6.2]{DudasLectures}.

Put $n=2^{a+1}$. On this summand $F-1$ is topologically nilpotent. Since $n$ is an $\ell$-unit, Hensel normalization gives an operator $B(F)\equiv1$ satisfying $B(F)^n=F^{f+1}$. It commutes with the $X$-action and with $T$, and $U=B(F)((T^*)^{f_0})^{-1}$ has order dividing $n$ and implements the exceptional generator. Induction to $XJ$, followed by the averaging idempotent using $1/n$, yields the corresponding perfect $\mathcal O(XJ)$-complex. More precisely, induction gives $n$ twisted copies after restriction to $X$. The powers of $U$ define the averaging idempotent on these copies. The perfect derived category is closed under direct summands, so its image retains the prescribed $J$ action and remains perfect. Its Euler character is $\Theta^+=\mathrm{St}^+ + F_4[\xi]^+ -\phi_{4,1}^+$, with the indicated full extensions fixed by $\mathcal H_\ell$. Restricting to $Y$ and projecting to the principal block preserves virtual projectivity.

The Steinberg extension is in the principal $Y$-block by the preceding $e_0$ construction. Let $\varepsilon_\xi,\varepsilon_\phi\in\{0,1\}$ record whether the other two extensions lie in that block. The degree of the principal projection is divisible by $\ell$, and the degree congruences give $1-3\varepsilon_\xi+2\varepsilon_\phi\equiv0\pmod\ell$. As $\ell\ge7$, the four possible values are $1,-2,3,0$, in the order $(\varepsilon_\xi,\varepsilon_\phi)=(0,0),(1,0),(0,1),(1,1)$, respectively. Thus $\varepsilon_\xi=\varepsilon_\phi=1$. Galois transport gives the anchor for the conjugate cubic character, and the Hecke-block argument propagates the anchor from $\phi_{4,1}$ to its block. The character $F_4^I[1]$ is not part of this principal zero-colour list. Indeed,
\(F_4^I[1](1)
 =\frac{q^4\Phi_1(q)^4\Phi_3(q)^2
               \Phi_8(q)\Phi_{12}(q)}8\)
has the full $\ell$-part of $|X|$ when
$\operatorname{ord}_\ell(q)=3$, and hence has defect zero.

The torus-source construction and the cohomological comparison above use the same normalized operator and actual field return. Their restrictions to the pointwise-centralizing layer lie in the corresponding principal covers. Together with the local return calculation, this identifies the principal zero-colour covering blocks in the $3$-period characteristic-$2$ setting.
\end{proof}

\begin{lemma}\label{lem:F4-three-period-nonzero-compact}
Retain Lemma~\ref{lem:F4-three-period-dade-compact}. For each nonzero principal-block colour $t$, the specified torus or $A_2$ source and its Clifford local model give the corresponding global and local principal-cover anchors, retaining the same mixed comparison and actual endpoint.
\end{lemma}
\begin{proof}
Turn to a nonzero colour in the principal packet. Retain $\ell\ge7$, $\operatorname{ord}_\ell(q)=3$ and the $\Phi_3^2$-torus $T$ with $A=T_\ell$. For $1\ne t\in A^*$, the full dual centralizer $H^*=C_{X^*}(t)$ is a proper Levi subgroup. The $3$-period mark has no fixed direction on the rational torus space. The compatible proper root subsystem is either empty or of type $A_2$, accordingly, $H$ is a torus or has a derived factor of type $A_2$ and a two-dimensional central torus. In the latter case the finite derived factor is split. The actual stabilizer of $t$ in the relative Weyl group is therefore
\(E_t=C_{N_{X^*}(T^*)/T^*}(t)
    =N_{H^*}(T^*)/T^*\in\{1,C_3\}.\)
This stabilizer, rather than the full group $E=C_3\times\mathrm{SL}_2(3)$, acts on the selected nonzero colour.

Let $R$ be the Hall $\{3,\ell\}'$-subgroup of the chosen outer inertia and put $r=|R|$. The Dade subgroup $K$ has no $3$-part and is contained in $R$. Choose the corresponding Steinberg root $F_0$ with $F_0^r=F$. Lang's theorem and the connectedness of $C_{X^*}(t)$ allow the $F$-rational class of $t$ to be represented by an $F_0$-fixed element. Choose an $F_0$-stable torus in its centralizer. For a torus centralizer it is already determined, and for the $A_2$ centralizer take an $F_0$-stable Coxeter torus in the derived factor together with its central torus. Because $3\nmid r$, it has the required $\Phi_3^2$ type under $F$. The exceptional characteristic-$2$ actor cannot stabilize a single $A_2$ root-length factor. The regular torus case retains that actor in $F_0$ when it occurs.

These choices remove the restoring element on the actual Dade layer. Let $x$ be a power of $F_0$ whose outer image belongs to $K$. The centralizer criterion supplies $e\in E$ with $(ex)|_A=1$. Since $x$ fixes $t$, the action of $e$ on $A^*$ is the inverse of that of $x$ and fixes $t$. Hence $e\in E_t$. The action of $x$ on $A$ has order dividing $r$, while $e$ has order dividing $3$. Their actions are inverse, so both are trivial. Faithfulness of $E$ on $A$ then gives $x|_A=1$ and $e=1$. Thus the chosen actual lifts of $K$ centralize $A$. No additional central inversion is inserted on this colour. The argument uses $t\ne1$ and does not apply to the zero-colour stabilizer.

Write the source character of $H$ as $\lambda_t=\kappa_t\rho$, where $\kappa_t$ is the central $\ell$-power character determined by $t$ and $\rho$ is a unipotent label. For a torus $\rho=1$. In type $A_2$ it is one of the three unipotent labels. Take the unique $\ell$-power-order $R$-extension $\widehat\kappa_t$ and the extension $\widehat\rho$ from the type-$A$ system in Theorem~\ref{thm:family-linear}, retaining its actual central quotient and inner corrections. On the product-rotation model form
\(V_t=R_{H\rtimes R}^{X\rtimes R}
       (\widehat\kappa_t\,\widehat\rho).\)
By \cite[Proposition 7.2 and Corollary 7.3]{GMdraft}, $V_t|_X=\pm\chi$ and the selected constituent has the same source factor and mixed comparison. In the exceptional torus case use \cite[Proposition 7.5]{GMdraft}. For an $A_2$ centralizer the mixed stabilizer is field-only, as noted above.

On restriction to $XK$, the character $\widehat\kappa_t$ is trivial on $\ell$-regular elements. The generalized decomposition formula therefore gives
\(d^1(V_t|_{XK})
  =d^1R_{H\rtimes K}^{X\rtimes K}(\widehat\rho).\)
The actual $K$-lifts centralize $A$, and the prescribed source extension has the principal covering block. Under the unipotent-source application of \cite[Proposition 7.11]{RuhstorferSchaefferFryUnipotent}, the right-hand side is supported on the principal cover. At the full Dade layer, different extensions of the same $\chi$ lie in different covers. The signed multiplicity one and Brauer-support comparison consequently identify the restriction of $V_t$ with the principal extension up to sign. The multiplicity-one extraction \cite[Lemma 9.10]{Feitdraft} gives a genuine $R$-extension with that anchor and the source comparison.

Locally the colour inertia has quotient $E_t$, so its relative labels are linear. Use the same $\widehat\kappa_t$, the corresponding proper $A_2$ or torus label, and the actual Clifford induction to $N_X(A)$. The principal Brauer root on $K$ agrees with the global source root because the selected lifts centralize $A$. The remaining outer $3$-part is attached by the prescribed cyclic comparison. It does not alter the $K$-anchor. The mixed comparison here is the composite of Theorem~\ref{thm:family-linear} with \cite[Proposition 7.2, Corollary 7.3, Proposition 7.5 and Lemma 7.7]{GMdraft}. It uses the same source line and actual endpoint as the preceding covering-block calculation.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:F4-principal-three-period}.
Lemmas~\ref{lem:F4-three-period-dade-compact} and \ref{lem:F4-three-period-ordinary-zero-compact} handle the ordinary field layer. Lemmas~\ref{lem:F4-three-period-local-graph-compact}--\ref{lem:F4-three-period-cohomology-anchor-compact} give the exceptional zero-colour anchors, and Lemma~\ref{lem:F4-three-period-nonzero-compact} supplies the nonzero-colour anchors. These are the anchors on the fixed mixed pair used for the ordinary intermediate-block identities.
\end{proof}

\begin{proposition}\label{prop:F4-cubic-three-period}
Let $X=F_4(q)$ with $q\equiv1\pmod3$, and let $\ell\ge7$ satisfy $\operatorname{ord}_\ell(q)=3$. The isolated order-$3$ full-defect block with two split $A_2$ centralizer factors admits compatible global and local covering-block anchors on its original cubic-source mixed correspondence.
\end{proposition}
\begin{proof}
For the isolated order-$3$ source, assume additionally $q\equiv1\pmod3$ and let $s$ be the isolated parameter with two split $A_2$ factors in its dual centralizer. The $\ell'$-torus source is a character $\varepsilon$ of order $3$, and its relative group is $E_s\cong C_3^2$. This source is not unipotent, so the preceding application of the unipotent-source covering theorem cannot simply be repeated.

Use the following support argument on the actual product-rotation group $Y$, with $\widehat T=C_Y(A)$ and $\ell'$-component quotient. The chosen component lifts centralize $A$, and $\widehat\varepsilon\in\operatorname{Lin}(\widehat T)$ is an $\ell'$-order extension of $\varepsilon$. Let $b_{\widehat T}$ be its block. Because $A$ is a central Sylow subgroup of $\widehat T$, there is a product $\widehat T=A\times L_0$ with $|L_0|$ prime to $\ell$. Thus $\widehat\varepsilon$ is the only ordinary character in $b_{\widehat T}$ on which $A$ acts trivially.

For a constituent $\widehat\chi$ of the extended induction $R_{\widehat T}^{Y}(\widehat\varepsilon)$, use the degreewise rational-series support of toral Deligne--Lusztig cohomology \cite[Theorem 11.8]{BonnafeCharactersDisconnected}. The cohomological constituents of the corresponding restriction to $\widehat T$ are $A$-trivial. In particular, if $W={}^*R_{\widehat T}^{Y}(\widehat\chi)$, then
\(b_{\widehat T}d^1W
   =m\,d^1\widehat\varepsilon,\;
 m=\langle W,\widehat\varepsilon\rangle\ne0.\)
The degreewise statement prevents cancellation between different ordinary extensions from being used as a substitute for support.

For $x\in A\setminus Z(X)$, let $\widehat C=C_Y(x)$. The generalized decomposition formula and adjunction give a nonzero pairing between $d_x\widehat\chi$ and the corresponding toral induction to $\widehat C$. Here $x$ acts trivially on every cohomological constituent of that induction. It is central in $\widehat C$ and acts trivially on the source. The centralizer rank decreases from $F_4$ to a torus or a proper $A_2$ Levi, and then to a torus. With this degreewise support and the indicated induction compatibilities, the Brauer-pair induction used in \cite[Proposition 7.11]{RuhstorferSchaefferFryUnipotent} places the constituents in the single block determined by $(A,b_{\widehat T})$. This is the stated toral $\ell'$-source argument. It does not assert a non-unipotent version of that proposition without these additional hypotheses.

For a selected colour $st$, take the Hall $\{3,\ell\}'$-inertia $R$ and an $F_0$-fixed representative as above. Choose compatible $F_0$-stable Coxeter tori in the two $A_2$ factors. If $F_0$ exchanges the factors, choose one torus stable under $F_0^2$ and transport it to the other factor. Since $3\nmid|R|$, the result has the required torus type under $F=F_0^{|R|}$. The stabilizer $E_{st}$ is contained in $E_s=C_3^2$. A Dade restoring element belongs to $E_{st}$, while the corresponding actual $F_0$-power has order prime to $3$ on $A$. As before, both actions must be trivial. Thus the chosen $K$-lifts centralize $A$. The unique $3$-primary $R$-extension $\widehat\varepsilon$ specifies the local root $(A,b_{\widehat T})$.

At $t=1$, the two $A_2$ Coxeter factors have coefficients $\pm1$ in the selected series \cite[Section 9.14]{Feitdraft}. Their product gives multiplicity $\pm1$ for each selected global character. Project the extended induction from $\widehat\varepsilon$ to such a character. The support argument identifies its $K$-cover, and multiplicity-one extraction gives a genuine extension with this same cover. The local construction uses the same cubic source, $E_s$-label and source orbit.

For $t\ne1$, write $\widehat T_R$ and $\widehat T_K$ for the selected extensions of the torus to $R$ and $K$, respectively, and put
\(V_{s,t}
   =R_{\widehat T_R}^{X\rtimes R}
       (\widehat\varepsilon\,\widehat\kappa_t),
 \;
 d^1(V_{s,t}|_{XK})
   =d^1R_{\widehat T_K}^{XK}(\widehat\varepsilon).\)
The equality uses the triviality of the $\ell$-primary line on $\ell$-regular elements. The left side can contain several global characters, so the preceding single-character argument must be supplemented by independence of their Brauer restrictions. On each $A_2$ coordinate, a zero coordinate of $t$ retains the unipotent-label basis, a nonzero coordinate lowers the centralizer to a torus and gives a nonzero three-entry coefficient vector. The identity maps and these vectors have an injective tensor product. With the relevant Jordan and decomposition compatibility and the basic-set result of \cite[Section 5]{AnHissLubeckF4}, the resulting Brauer restrictions are linearly independent.

On the full Dade layer, each base character has at most one extension in a given cover. A component of $V_{s,t}$ in another cover would have zero Brauer restriction by the displayed equality, restricting it to $X$ and using the independence above forces its coefficients to be zero. Projection to an individual character and the $\pm1$ source multiplicity then give the required extension with the designated cover. Locally the same cubic and $\ell$-primary source lines, the linear labels of $E_{st}\le C_3^2$, and Clifford induction give the same Brauer root. For the remaining $3$-part use the same full-inertia pair and marked endpoint from \cite[Corollary 7.298]{GMdraft}. The unique $\mathbb L$-valued extension on the complementary layer fixes the restriction used in that cyclic gluing.
\end{proof}

\begin{proposition}\label{prop:F4-four-period-construction}
Let $X=F_4(q)$ and let $\ell\nmid q$ satisfy $\operatorname{ord}_\ell(q)=4$. The full-defect toral $\ell$-blocks, including the principal block, the $B_4$ involution block when $q$ is odd, and the proper-Levi source blocks, satisfy the ordinary and mixed block relations on the marked torus correspondence.
\end{proposition}
\begin{lemma}\label{lem:F4-four-period-principal-odd-compact}
Let $X=F_4(q)$ and $\operatorname{ord}_\ell(q)=4$. On the principal toral packet, the stated unique field-of-values extensions anchor the odd Dade layers. Ordinary field two-layers lie outside the Dade image, and the cited crossed models supply their mixed comparisons in the cases specified in the proof.
\end{lemma}
\begin{proof}
Next consider the principal packet for $d=\operatorname{ord}_\ell(q)=4$. Let $A=T_\ell$ for a marked $\Phi_4^2$-torus and put $M=N_X(A)$. The relative group is the faithful two-dimensional group $E=\mathrm{SL}_2(3).[4]$ of order $2^5\cdot3$, with scalar subgroup $Z(E)=C_4$. The finite torus return is retained in the chosen field and graph-field lifts.

Treat the odd Dade layer uniformly by a common field of values. Suppose $X_0\triangleleft Y_0$, that $Y_0/X_0$ is cyclic of odd order prime to $\ell$, and that $P\in\operatorname{Syl}_\ell(X_0)$. Set $D_0=X_0C_{Y_0}(P)$. Let $\chi\in\operatorname{Irr}(B_0(X_0))$ be $Y_0$-invariant and let $\mathbb Q(\chi)\subseteq L\subseteq\mathbb Q^{\mathrm{ab}}$. If $L$ contains no primitive $r$-th root for any prime $r\mid\bigl(\lvert Y_0\rvert/\lvert X_0\rvert\bigr)$, the cyclic extension lemma \cite[Lemma 3.2]{Feitdraft} gives a unique $L$-valued extension $\widehat\chi$ to $Y_0$. The principal Dade restriction theorem \cite[Lemma 2.4]{RuhstorferSchaefferFryUnipotent} gives a unique principal extension $\chi_{D_0}$ to $D_0$. Since the principal block is Galois-stable, uniqueness also gives $\mathbb Q(\chi_{D_0})\subseteq L$. Applying the same uniqueness to $D_0/X_0$ yields $\widehat\chi|_{D_0}=\chi_{D_0}$. An automorphism or Galois actor preserving the group extension and $L$ transports $\widehat\chi$ to the unique $L$-valued extension of the transported base character. Thus on a mixed stabilizer the comparison line is trivial. The principal-block stability is used here. The argument does not assign an arbitrary nonprincipal cover.

Let $\ell^a$ be the exponent of $A$ and take $L=\mathbb Q(\zeta_{8\ell^a})$. It contains no primitive $r$-th root for an odd prime $r\ne\ell$. The zero-colour unipotent labels and relative labels in this packet have values in the indicated $2$-primary field. The cubic cuspidal labels are excluded by their $\Phi_4$ degree factor. For $t\ne1$, the quarter-turn classification gives a proper centralizer of torus, $B_2$, or same-length $A_1^2$ type, with relative stabilizer $1$, $C_4$, or $C_2$. The stated Jordan--Galois compatibility, rational classical unipotent labels and local Tits scalars in $\mu_4$ place both matched base characters in $L$ \cite[Sections 7.288--7.294]{GMdraft}. Apply the preceding extension argument to the global and actual local odd $\ell'$-inertia groups. Their extensions are natural under the mixed actors and lie in their respective principal Dade covers.

For the ordinary field $2$-layer, let an outer element have order $2^u$, $u\ge1$, and use the marked lift with field exponent $f/2^u$. Its scalar on $A[\ell]$ has $2$-part of order $2^{u+2}$, since the $2$-part of $\operatorname{ord}_\ell(p^f)$ is $4$. If this outer element lay in the Dade image, an element of $E$ would cancel that scalar. A scalar in $E$ belongs to $Z(E)=C_4$, so its order is at most $4$, a contradiction. This criterion is independent of the choice of inner representative. Thus the ordinary field Dade image has odd order.

When $p$ is odd, all outer field actors here are ordinary. When $p=2$ and $f$ is even, the involution in the outer $2$-group is also an ordinary field actor. In both cases the full Dade image lies in the odd Hall layer treated above. For the remaining $2$-inertia use \cite[Proposition 7.294]{GMdraft} on the exceptional zero-colour labels and \cite[Proposition 7.289, Lemmas 7.287--7.288 and Corollary 7.298]{GMdraft} on the other labels. These give the full mixed comparisons at the same marked endpoint. Cyclic gluing retains the unique $L$-valued restriction on the odd layer and therefore its Dade anchor.
\end{proof}

\begin{lemma}\label{lem:F4-four-period-principal-graph-compact}
Retain Lemma~\ref{lem:F4-four-period-principal-odd-compact} and suppose $q=2^f>2$ with $f$ odd. The graph involution has the stated actual Sylow-centralizing lift, and the unique principal extensions on its two-layer glue with the odd-layer anchors for all colours.
\end{lemma}
\begin{proof}
There is a different $2$-layer when $q=2^f>2$ and $f$ is odd. Let $\sigma=\gamma^f$, where $\gamma^2=F_2$. Then $\sigma$ is an involution and $X^\sigma={}^2F_4(q)$. The order formula for this fixed group is
\(|{}^2F_4(q)|
 =q^{12}(q^6+1)(q^4-1)(q^3+1)(q-1).\)
See \cite[Section 8]{WilsonReeConstruction}. For $\operatorname{ord}_\ell(q)=4$, both $q^6+1$ and $q^4-1$ contribute one $\Phi_4(q)$ factor. The other factors give no further $\ell$-part. Comparison with the order of $F_4(q)$ gives $|{}^2F_4(q)|_\ell=(q^2+1)_\ell^2=|X|_\ell$. Choose $A_0\in\operatorname{Syl}_\ell(X^\sigma)$ and conjugate it to the marked $A$. The conjugate $k$ of $\sigma$ is an actual involution centralizing $A$, not merely an element of order $2$ modulo $X$. It normalizes $M$ and gives
\(X\langle k\rangle
  =X C_{X\langle k\rangle}(A),\;
 M\langle k\rangle
  =M C_{M\langle k\rangle}(A).\)
The principal Dade restriction theorem gives a unique principal extension of each matched principal-block character on both groups. Automorphisms and Galois actors preserving the base character preserve these unique extensions, so their mixed comparison on this $2$-layer is trivial. This applies to zero and nonzero colours alike.

Here the outer Sylow $2$-subgroup is exactly $C_2$. Its sign character extends across the odd Hall factor with values in $\{\pm1\}$, so no higher $2$-power root is needed. The principal $2$-extension is invariant under the odd inertia by its uniqueness. The odd $L$-valued extension is invariant under the $2$-layer by its own uniqueness. The cyclic gluing and Dade-cover compatibility then give the same principal anchor on their product. An outer $\ell$-layer is handled separately by its unique principal cover and is not included in the preceding $\ell'$-group argument. The source extensions and the common sign correction consequently give the block anchor at the actual endpoint and preserve its mixed comparison. The small group $q=2$ and exceptional covers are treated separately below.
\end{proof}

\begin{lemma}\label{lem:F4-four-period-B4-compact}
Retain Lemma~\ref{lem:F4-four-period-principal-odd-compact} and suppose $q$ odd. The full-defect $B_4$ involution block has the stated actual torus source, and its unique real covering-block anchors and marked crossed model give the ordinary and mixed block relations on all colours.
\end{lemma}
\begin{proof}
Assume now that $q$ is odd and let $s$ be the involution whose dual centralizer has type $B_4$. For the full-defect block $b$ in this series, the defect group is $A\cong C_{\ell^a}^2$ and the relative group is $E_s=C_4\wr S_2$ of order $2^5$ \cite[Table 2]{AnHissLubeckF4}. The two other entries with $B_2$ and a quartic source have cyclic defect and use the cyclic-block construction. Retain the full marked torus and the actual normalizer $M=N_X(A)$ for $b$.

Let $J$ be the cyclic $\ell'$-outer inertia, let $Y$ be the corresponding extension, and put $D=Y[b]$ and $K=D/X$. The cyclic Clifford restrictions are multiplicity-free. An invariant irreducible character extends to its cyclic inertia quotient. The full-Dade assertion in \cite[Theorem 7.4]{RuhstorferSchaefferFryUnipotent} gives $D=X C_D(A)$. Since $A$ is also a Sylow subgroup of $X$, the quotient $K$ embeds in the principal Dade image for the same $A$. The scalar argument for the ordinary field $2$-layer therefore shows that $K$ has odd order. This uses only an inclusion of Dade images. The Dade subgroup of $b$ is not identified with that of the principal block. On the local side, the Harris--Kn\"orr correspondence, together with its compatibility with quotient twists, gives the same Dade quotient for the Brauer correspondent of $b$.

The anchor for this nonprincipal block is obtained from real covering blocks. More generally, let $X_0\triangleleft D_0$, let $D_0/X_0$ be cyclic of odd order prime to $\ell$, and suppose that the real block $b_0$ has full Dade group $D_0$. Its covering blocks form a free transitive torsor under $\operatorname{Lin}(D_0/X_0)$, and each base character has one extension in each cover. Choose a cover $B$ and the unique line $\lambda_0$ such that $\overline B=B\otimes\lambda_0$. For $\lambda\in\operatorname{Lin}(D_0/X_0)$, one has $\overline{B\otimes\lambda}=B\otimes\lambda_0\lambda^{-1}$. The cover $B\otimes\lambda$ is real precisely when $\lambda^2=\lambda_0$. Squaring is a bijection on the odd-order line group, so there is a unique real cover, denoted $B_{\mathrm{real}}$. This conclusion does not require the individual characters of $b_0$ to be real.

If $b_0$ is stable under $\operatorname{Gal}(\mathbb Q^{\mathrm{ab}}/L)$, then so is $B_{\mathrm{real}}$. Cyclotomic Galois automorphisms commute with complex conjugation. For a base character $\theta$ with values in $L$, its unique extension in this cover is therefore $L$-valued. If $D_0/X_0$ lies inside an odd cyclic inertia group for which $L$ has the root exclusion above, the unique $L$-valued inertia extension restricts to this real-cover extension.

In the $B_4$ block, the actual torus $T=C_X(A)$ carries the quadratic $\ell'$-source $\varepsilon$. Its unique quadratic extension to the actual toral centralizer on the odd Dade layer determines a real toral block with defect $A$. The odd field action and marked scalar restorer preserve this source. The Tits-kernel data are retained in this choice. Brauer correspondence at $M$ and global block induction commute with complex conjugation. Their two resulting covers are therefore the unique real covers and correspond to one another. Multiplication by an $\ell$-primary colour line $\kappa_t$ does not change the toral block on $\ell$-regular elements, so the same anchor is used for every colour.

Take again $L=\mathbb Q(\zeta_{8\ell^a})$. The stated classical rationality and Jordan compatibility for the $B_4$ centralizer place the global base values in $L$. Locally the marked quadratic source has values in $\mu_4$, the colour line has values in $\mu_{\ell^a}$, and the relative stabilizer lies in $C_4\wr S_2$, whose character values lie in $\mathbb Q(\zeta_8)$. Clifford induction therefore leaves the local values in $L$. The unique $L$-valued extensions over the odd $\ell'$-inertia restrict to the corresponding real covers and have trivial mixed comparison on their stabilizers. This includes nonreal local labels. The $2$-layer comparison is by \cite[Lemma 7.288 and Proposition 7.289]{GMdraft}, including the $B_4$ source and its actual fourth-root returns. Its full-inertia extensions retain the unique $L$-valued restriction on the odd layer, so the preceding real-cover anchor gives the block relation on that same mixed pair.
\end{proof}

\begin{lemma}\label{lem:F4-four-period-proper-compact}
Retain Lemma~\ref{lem:F4-four-period-principal-odd-compact}. For the remaining full-defect proper-Levi toral sources, the stated full-head transfer and marked correspondence give the ordinary and mixed block relations, retaining the quadratic source, central fibres and actual returns.
\end{lemma}
\begin{proof}
For the remaining $4$-period sources with a proper dual Levi, write the $\ell'$-head as $s=uy$, where $u$ is its $2$-part and $y$ has odd order. The exponent of the marked torus divides $q^2+1$. Hence for odd $q$ the $2$-part is at most an involution, while for even $q$ it is trivial. The identity head and the full-rank $B_4$ involution have been treated above. For the remaining rank-two sources $y\ne1$, and the quarter-turn classification gives the proper rational Levi $L^*=C_{X^*}(y)$, whose derived part has type $B_2$ or is trivial. After adjoining $u$, the centralizer of the full head can also have same-length $A_1^2$ type inside the $B_2$ Levi. For every $\ell$-element $t$ centralizing $s$, the coprime parts $s$ and $t$ are powers of $st$, so $C_{X^*}(st)\le C_{X^*}(s)\le L^*$. Apply the whole-block transfer with the full $\ell'$-parameter $s=uy$. The odd part $y$ selects the Levi but is not substituted for the full head.

Let $\kappa_y$ be the linear character of $L$ associated with $y\in Z(L^*)$. Tensoring by $\kappa_y^{-1}$ converts the lower whole block with head $uy$ into the one with head $u$. The same line is retained on ordinary and Brauer characters, covering blocks, and intertwining coefficients. If $L^*=T^*$, the lower source is toral. If the derived type is $B_2$, it is the stated classical unipotent or involution block together with its central torus. In characteristic $2$ the chosen finite model has the actual $B_2(q)$ factor and central torus. In odd characteristic the $2$-primary central-isogeny kernel and finite diagonal quotient remain part of the model. Their orders are prime to $\ell$, but their effects on extensions and mixed scalars are not discarded. The lower block can have rank-two or cyclic defect. It is not assumed that every lower block has full defect.

For the full-defect block in this series, use the marked correspondence of \cite[Proposition 7.289]{GMdraft} directly. Its proof treats the full head $s=uy$, the $B_2$ or same-length $A_1^2$ centralizer, and the actual source inertia $C_4$ or $C_2$. It also retains the quadratic torus part and its finite returns. The height-zero domain here is the prime-to-$\ell$ degree domain, and the common toral Brauer root identifies the corresponding full-defect blocks. Thus no additional whole-block Morita construction is required for this application.

For odd ordinary inertia, use the involution $\tau$ in the proof of \cite[Proposition 7.289]{GMdraft}. It inverts odd-order roots and fixes two-power roots. The global and local characters there are $\tau$-fixed, including the local fourth-root scalars. Lemma~\ref{lem:odd-cyclic-involution} gives their full block relation on the odd inertia. The same proof of GM shows that even ordinary inertia in this proper-Levi case can occur only when $q=2^f$ with $f$ odd. Its two-part then has order $2$. Apply Proposition~\ref{prop:index-two-block-upgrade} to the GM pair on that layer. Its correction is a rational sign. The odd-layer corrections are fixed by the mixed stabilizer by the uniqueness of their $\tau$-fixed extensions. Lemma~\ref{lem:sylow-mixed-correction} therefore combines these corrections on the original GM pair, preserving all quotient coefficients. The remaining cyclic-defect blocks retain their separate rooted cyclic correspondence.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:F4-four-period-construction}.
Lemmas~\ref{lem:F4-four-period-principal-odd-compact} and \ref{lem:F4-four-period-principal-graph-compact} treat the principal packet. Lemmas~\ref{lem:F4-four-period-B4-compact} and \ref{lem:F4-four-period-proper-compact} treat the stated nonprincipal full-defect packets.
\end{proof}

\begin{proposition}\label{prop:F4-four-period-full-defect}
Let $X=F_4(q)$ with $q>2$, and let $\ell$ be a prime with $\operatorname{ord}_\ell(q)=4$. Every full-defect $\ell$-block of $X$ satisfies the inductive Alperin--McKay--Navarro condition at $\ell$.
\end{proposition}
\begin{proof}
Use the full correspondence of \cite[Corollary 7.298]{GMdraft} at the actual endpoint $N_X(A)=N_X(T)$, where $A=T_\ell$ is Sylow. The classification in \cite[Proposition 7.289]{GMdraft} separates its parameters into the identity, the $B_4$ involution, and the proper-Levi cases. The preceding principal-block argument supplies the odd Dade anchor and, when $q=2^f$ with $f$ odd, the exceptional involution anchor. The $B_4$ block uses its quadratic root and the unique real covering block on its odd Dade image, with the extensions of \cite[Lemma 7.288 and Proposition 7.289]{GMdraft}. For the proper-Levi blocks use the $\tau$-fixed odd extensions and the index-two correction just described. These constructions retain the GM mixed pair, and the Dade-annihilator and common quotient-twist arguments give every intermediate block identity. Thus each restriction to a full-defect block has the required mixed block relation.
\end{proof}

\begin{proposition}\label{prop:F4-principal-three-construction}
Let $X=F_4(q)$ with $q>2$ and $3\nmid q$. The principal $3$-block admits a height-zero correspondence with its Brauer correspondent at the Sylow normalizer, satisfying every ordinary intermediate-block identity and the original mixed comparison, including the exceptional graph-field action when $q$ is even.
\end{proposition}
\begin{lemma}\label{lem:F4-three-principal-ordinary-compact}
Let $X=F_4(q)$ with $q>2$ and $3\nmid q$. The stated subfield Sylow construction and the marked torus-normalizer correspondence give the principal-block height-zero pair and its ordinary field-layer block identities with the same mixed comparison.
\end{lemma}
\begin{proof}
Now take $\ell=3$, $3\nmid q$, and begin with the principal block of $X=F_4(q)$ for $q>2$. Write $f=3^u m$, with $(m,3)=1$, and set $q_0=p^{3^u}$ and $X_0=F_4(q_0)\le X$. The fundamental degrees are $2,6,8,12$. Each is even, so $q_0^d\equiv1\pmod3$ for these four values of $d$. The lifting-the-exponent formula gives
\(v_3(q_0^{md}-1)
  =v_3(q_0^d-1)+v_3(m)
  =v_3(q_0^d-1).\)
Thus $|X_0|_3=|X|_3$, including when $m$ is even and the signs of $q_0$ and $q$ modulo $3$ differ. A Sylow $3$-subgroup $P$ of $X_0$ is Sylow in $X$, and the ordinary field subgroup generated by $F_{q_0}$ has order $m$ and centralizes $P$ pointwise. If the outer $3$-part must also normalize the same $P$, choose its fixed point on the Sylow $3$-subgroups of $X_0$. Their number is prime to $3$.

For odd $p$ there is no exceptional graph-field actor. Consequently, if $R$ is the ordinary outer $3'$-Hall subgroup and $Y=XR$, then $Y=X C_Y(P)$. The same holds after restricting to any ordinary character-inertia subgroup. For $p=2$ the equality still applies to the ordinary field Hall subgroup. The exceptional coset is considered separately below.

The Sylow centralizer and normalizer in the principal $3$-block are $C_X(P)=Z(P)\cong C_3$ and $N_X(P)=P.2^3$ in the notation of \cite[Table 26]{AnHissLubeckF4}. Since $C_X(P)$ is a $3$-group, it has one block. A full-defect block has a maximal Brauer pair over $P$, and Brauer's first main theorem makes the principal block the unique full-defect block. Thus $\operatorname{Irr}_{3'}(X)=\operatorname{Irr}_0(B_0(X))$. Use the stable local endpoint $M=N_X(T)$ and mixed correspondence of \cite[Propositions 7.285--7.286 and Corollary 7.298]{GMdraft}, with $N_X(P)\le M<X$. As $C_M(P)=C_X(P)$, the same argument identifies $\operatorname{Irr}_{3'}(M)$ with the height-zero characters of $B_0(M)$. The existing global--local base correspondence therefore restricts to these two principal-block sets.

On an ordinary $3'$-inertia subgroup, the principal Dade restriction bijection gives each matched pair unique principal extensions on the global and local sides. Any mixed automorphism and Galois actor fixing a base character preserves its principal extension by uniqueness. Hence the two chosen comparisons on this layer are both trivial, without requiring the characters themselves to be rational. The outer $3$-layer retains the specified common comparison. Cyclic coprime gluing preserves it, since a quotient-line correction on the $3'$-Hall subgroup can be chosen trivial on the $3$-Hall subgroup.

For an intermediate group and a common quotient coefficient $\nu$, the $3'$-part tensors both principal anchors by the same line. Brauer correspondence commutes with this tensor operation. The subsequent normal $3$-extension has a unique covering block. The common implementing-centralizer scalar multiplies both normalized traces by the same unit. Thus \cite[Lemma 1.10]{ChenReduction} transports the block relation for every coefficient on the same base correspondence. The local endpoint is the chosen $M$ containing $N_X(P)$. No replacement by $N_X(P)$ is used in this step.
\end{proof}

\begin{lemma}\label{lem:F4-three-principal-exceptional-dade-compact}
Retain Lemma~\ref{lem:F4-three-principal-ordinary-compact} and suppose $q=2^f$. The principal Dade image is the ordinary field $3'$-Hall subgroup. The odd-$f$ exceptional layer and the specified trivial and Steinberg anchors have the stated compatible block comparisons. The even-$f$ stable labels have the described Galois obstruction.
\end{lemma}
\begin{proof}
Suppose now $p=2$, $f\ge2$, and write $f=2^a h$ with $h$ odd. Set $q_1=2^h$ and $r=v_3(q_1+1)$. Let $Y$ be generated by $X$ and the outer $3'$-Hall subgroup, and let $K=XC_Y(P)/X$ be its principal Dade image. The preceding subfield construction includes the ordinary field $3'$-Hall subgroup in $K$.

Assume that $K$ contains an element represented by an odd power of the exceptional graph-field automorphism $\gamma$. Since the outer group is cyclic, $K$ then contains its full Sylow $2$-subgroup of order $2^{a+1}$. The kernel $C_X(P)\cong C_3$ has odd order, so an actual lift $k\in C_Y(P)$ of a generator can be chosen of order $2^{a+1}$. Put $\sigma_0=\gamma^h$ and write $k=g\sigma_0$. The norm-one relation coming from the actual order of $k$, together with Lang's theorem, makes $k$ conjugate to $\sigma_0$ by an element of $X$. Consequently $C_X(k)\cong{}^2F_4(q_1)$. The group-order formulas and lifting the exponent give
\(|X|_3=3^{4r+2},\;
 |{}^2F_4(q_1)|_3=3^{2r+1}.\)
For the latter, the factors $q_1^4-1$ and $q_1^3+1$ contribute $3^r$ and $3^{r+1}$, respectively. Since $k$ centralizes $P$, the strict inequality is impossible. Therefore the principal Dade image is exactly the ordinary field $3'$-Hall subgroup. The local image agrees when the same $P$-centralizing lifts and the chosen $M\ge N_X(P)$ are used.

If $f$ is odd, the exceptional outer $2$-layer has order $2$ and lies outside this Dade image. The unique principal extensions on the odd Dade layer are invariant under that $2$-layer. Attach the $2$-layer extensions using the specified graph-field mixed comparison and coprime gluing. The common comparison need not be trivial there. The unique block above each fixed Dade cover shows that the quotient sign on the exceptional $C_2$ does not change that cover. The same restriction and coefficient argument then applies to intermediate groups, followed by the $3$-primary unique covers.

Suppose that $f$ is even. The ordinary Dade $2$-layer has index $2$ in the full exceptional outer $2$-layer, so principal extensions on the ordinary field layer must be compared with full exceptional extensions. First identify the relevant characters and anchors. If $\chi$ has degree prime to $3$ and semisimple Jordan parameter $u$, then $C_{X^*}(u)$ contains a Sylow $3$-subgroup. As its centralizer is $C_3$, the parameter is either $1$ or a nontrivial element $t_0$ of order $3$, with $t_0$ and $t_0^{-1}$ conjugate under opposition. The nontrivial series has split $A_2A_2$ centralizer and nine unipotent labels $(\lambda,\mu)$ indexed by partitions of $3$. Their factor degrees $1$, $q(q+1)$ and $q^3$ are $3$-units. The exceptional actor exchanges the six labels with $\lambda\ne\mu$. Their actual inertia contains only ordinary fields. The specified Borel-preserving comparison and top-layer quadratic correction apply on that actual inertia, as they do for the moved zero-series labels.

The trivial pair has the trivial extensions. For the Steinberg character use the generalized Steinberg extension afforded by the equivariant building complex. If $f=2^a h$, with $h$ odd and $q_0=2^h$, the actual ordinary field lift $\alpha=n_0F_{q_0}$ centralizes the chosen Sylow $3$-subgroup and has the same field-coset trace as the standard lift, namely
\(\widehat{\mathrm{St}}(\alpha)=q_0^{24}
   \equiv \mathrm{St}_X(1)=q^{24}\equiv1\pmod3.\)
The principal-block central-character criterion puts this ordinary field extension in the principal cover. Its local partner is the sign character of $W(F_4)$, extended trivially across the field and exceptional generators. Its value at $n_0$ is $(-1)^{24}=1$. These rational extensions give the same principal anchor, and the full exceptional layer has a unique cover above it.

For a stable base character fix its unique principal extension over the ordinary field Dade layer. If $\Theta$ is a full exceptional extension and $\nu$ is the nontrivial quotient character, define $\Theta^\sigma=\Theta\,\nu^{\omega_\chi(\sigma)}$, with $\omega_\chi(\sigma)\in\{0,1\}$. The quadratic character $\nu$ is rational, so $\omega_\chi$ is unchanged when $\Theta$ is replaced by $\Theta\nu$. The global and local comparisons therefore require equality of these Galois characters on $\mathcal H_3$, changing the final sign cannot establish it. Equivariant Alvis--Curtis duality preserves the principal block and commutes with Galois action and restriction. It pairs the end labels $((3),(3))$ and $((1^3),(1^3))$ in the $A_2A_2$ series and fixes the middle label $((2,1),(2,1))$. Locally the corresponding operation is tensoring by the rational Weyl sign character.
\end{proof}

\begin{lemma}\label{lem:F4-three-principal-A2A2-compact}
In the even-$f$ characteristic-two setting of Lemma~\ref{lem:F4-three-principal-exceptional-dade-compact}, the three equal $A_2A_2$ labels have matched principal-cover anchors and mixed comparisons on the stated actual graph--field models.
\end{lemma}
\begin{proof}
Write $f=3^u m$ with $3\nmid m$ and $m$ even, and put $\delta=\gamma^{3^u}$. Its order is $2m$, and the ordinary field $3'$-Hall is generated by $\delta^2$. The semisimple endpoint $\chi_{\mathrm{ss}}$ with label $((3),(3))$ has a rational principal full extension. In the specified Gelfand--Graev construction, the source extends trivially to the exceptional inertia, and the equivariant dual projective character has a unique constituent above $\chi_{\mathrm{ss}}$ in the principal block with the same field of values \cite[Lemmas 4.1, 4.3 and 4.4]{RuhstorferSchaefferFryUnipotent}. Alvis--Curtis duality gives the other endpoint.

On the local side the characteristic-$2$ Tits kernel is trivial, so $M=T\rtimes W$ in the marked model. Let $\theta=\kappa_{t_0}$ and $W_\theta\cong S_3\times S_3$. Choose $u=w\delta$ in the actual stabilizer of $\theta$ and let $z=w_0=-1$. The element $a=z\delta^2$ centralizes the chosen Sylow $3$-subgroup, is central on the Weyl actor group, and has $a^m=1$. Writing the stabilizer as $K=\langle W_\theta,u\rangle$, its actual return has the form $u^2=av$ with $v\in W_\theta$. Conjugation by $u$ exchanges the two factors. Since automorphisms of $S_3$ are inner, choose $x,y\in S_3$ so that
\((g,h)^u=(x h x^{-1},y g y^{-1}),\;
 v=(xy,yx).\)
For each rational representation $R$ of $S_3$, the operator $U=(R(x)\otimes R(y))\,\mathrm{swap}$ satisfies $U^2=R(xy)\otimes R(yx)=R(v)$. Letting $a$ act as one gives a rational extension of each equal tensor label to $K$, with the actual return preserved. Extend $\theta$ by one on $K$, tensor with this representation and induce to $M\rtimes\langle\delta\rangle$. The resulting extension $\widehat\psi_\eta$ is rational. The central inversion restores $\theta^{-1}$ and preserves the rational stabilizer model.

The same element $a$ fixes its principal block
label. Indeed,
\(\widehat\psi_\eta(a)=\psi_\eta(1)
   =\bigl(\lvert W\rvert/\lvert W_\theta\rvert\bigr)\eta(1)^2\in\{2^5,2^7,2^5\}.\)
These degrees and the class size of $a$ are $3$-units. The principal Dade central-character criterion therefore places all three local equal labels in their principal field covers, and the full exceptional cover is unique. The local Galois obstruction on all three is consequently trivial.

For the global middle label, use the specified GM crossed model and its integral realization on the relevant two-factor modules. Put $v=\sqrt q$ and work over a splitting $3$-adic ring $\mathcal O$. The two-dimensional Specht matrices and normalized diagram operator may be taken as
\[
 T_1=\begin{pmatrix}-1&0\\1&q\end{pmatrix},\;
 T_2=\begin{pmatrix}q&q\\0&-1\end{pmatrix},\;
 D=v^{-3}T_1T_2T_1
  =\begin{pmatrix}0&-v\\-v^{-1}&0\end{pmatrix}.
\]
They satisfy the Hecke quadratic and braid relations, $D^2=1$ and $DT_1D=T_2$. Modulo the maximal ideal, the map $f_0(x,y)=x-y$ is a quotient to the trivial Hecke module and $f_0D=\overline v f_0$. On the two equal factors the signs cancel, namely
\((f_0\otimes f_0)(D\otimes D)
   =\overline v^{\,2}(f_0\otimes f_0)
   =f_0\otimes f_0.\)
The factor swap preserves the $f_0\otimes f_0$ quotient.

Let $e=|U|^{-1}\sum_{u\in U}u$ for the fixed Borel radical. This lies in $\mathcal O X$ since $|U|$ is a $2$-power. In the stated crossed module realization, transport the quotient above on every torus weight space by the same based operators. The source values of order $3$ reduce to one, and the two-factor diagram and field returns remain compatible. This gives a nonzero quotient from the reduced $e$-corner of the global middle field extension to that of the semisimple endpoint. The endpoint is in the principal block. A different block idempotent would annihilate the source and every quotient, so the middle field extension lies in the principal block as well. The rational full extension by the same crossed model therefore lies in the unique full principal cover. This module argument uses the specified integral corner and transport. It does not assert an integral equivalence for the whole block.

The crossed modules just constructed use the same actual return and source action. Their restrictions to the field layer lie in the matched principal covers, and their common quotient twist gives equal Galois comparison functions. Thus all three equal $A_2A_2$ labels have the required principal anchors on this fixed pair.
\end{proof}

\begin{lemma}\label{lem:F4-three-principal-zero-hecke-compact}
Retain Lemma~\ref{lem:F4-three-principal-A2A2-compact}. For the stated stable zero-colour Weyl labels, the local principal correction is determined by the longest-element scalar. The indicated Hecke quotient gives the matching global correction for $\phi_{4,8}$, and the semisimple endpoint has the stated permutation-corner reduction.
\end{lemma}
\begin{proof}
For the stable zero-colour labels retain the same crossed principal-series model on the global and local sides. Write $z=w_0=-1$ and let $c_\eta\in\{\pm1\}$ be its scalar on the Weyl label $\eta$. The graph-action table \cite[Table 1 and Remark 2.1]{GeckHetzF4Labels} and the degree-prime-to-$3$ cut give
\(\phi_{1,0},\ \phi_{1,24},\
 \phi_{4,1},\ \phi_{4,13},\
 \phi_{4,8},\ \phi_{16,5}.\)
The first two are the trivial and Steinberg labels already treated. The sign involution pairs $\phi_{4,1}$ with $\phi_{4,13}$, so it remains to consider $\phi_{4,1}$, $\phi_{4,8}$ and $\phi_{16,5}$. Their scalars $c_\eta$ are $-1$, $1$ and $-1$, respectively.

Let $\Xi_\eta,\Psi_\eta$ be the full global and local extensions from the same crossed model, with $\delta^2$ acting as one on the zero-colour Hecke or Weyl source. At the centralizing element $a=z\delta^2$, one has $\Psi_\eta(a)=c_\eta\eta(1)$. The principal Dade criterion gives the local field-cover label $c_\eta$. Hence the local principal extension is obtained by multiplying the field restriction by the line $\kappa_\eta$ with $\kappa_\eta(\delta^2)=c_\eta$. Compare this same correction with the global field cover.

For $\phi_{4,8}$, the equal-parameter $F_4$ Hecke algebra maps to $\mathcal H(A_2,q)\otimes\mathcal H(A_2,q)$ by taking $T_1,T_2$ in the first factor and $T_4,T_3$ in the second. The middle braid of length $4$ holds because the factors commute. The tensor of the two standard Specht modules has label $\phi_{4,8}$ at $q=1$. The quotient $f_0\otimes f_0$ above maps its reduction onto the trivial module and is compatible with the factor swap and ordinary field return. Thus the specified $\phi_{4,8}$ field extension and the trivial field character share a nonzero modular constituent in their actual $e$-corners. The central block idempotent places the former in the principal block. Its global correction is one, matching $c_{\phi_{4,8}}=1$.

For the other two representatives, let $W_0=W_{t_0}\cong S_3\times S_3$ and $\mathcal O_0=W\cdot t_0$, so $|\mathcal O_0|=2^5$. In the specified integral weight-space model of the principal semisimple endpoint, use the transported $W/W_0$ basis. Modulo $3$ the source values and $q$ become one, and its $e$-corner becomes
\(k[\mathcal O_0],\;
 x\overset{\delta^2}{\longmapsto}-x.\)
The endpoint field extension is principal by the preceding Gelfand--Graev construction. Let $V$ be the $F_4$ reflection lattice modulo $3$. Its invariant form is nondegenerate, since the Cartan determinant is one and the root-length symmetrizer has $2$-power factors. The connected Dynkin diagram and its nonzero Cartan entries modulo $3$ show that $V$ is irreducible. A nonzero invariant subspace either contains a simple root and then all simple roots, or is fixed by every simple reflection and is zero.
\end{proof}

\begin{lemma}\label{lem:F4-three-principal-zero-twists-compact}
Retain Lemma~\ref{lem:F4-three-principal-zero-hecke-compact}. The reflection and $W$-graph reductions give the matching principal-cover corrections for the remaining stable zero-colour labels. Common quotient twists retain the mixed comparison and give the full exceptional-layer block identity.
\end{lemma}
\begin{proof}
The orbit of $t_0$ spans the dual reflection space, so evaluation gives an injection
\(V\longrightarrow k[\mathcal O_0],\;
 v\longmapsto\bigl(x\longmapsto\langle v,x\rangle\bigr).\)
On its image $\delta^2$ acts by $-1$. The integral Hecke reflection model has root-basis operators
\(T_i(e_i)=-e_i,\;
 T_i(e_j)=q e_j-v\,a_{ij}e_i\;(j\ne i).\)
After reduction, and a bipartite basis sign change when $\overline v=-1$, it is $V$. Consequently the $\phi_{4,1}$ field extension twisted by the line $\kappa_-$ with $\kappa_-(\delta^2)=-1$ shares this simple constituent with the principal endpoint and lies in the principal field block. Alvis--Curtis duality gives the same result for $\phi_{4,13}$.

For $\phi_{16,5}$ use the specified integral sixteen-vertex $W$-graph model \cite{CTblLibJ4}. Its entries involve only $-1$, $v^2$ and integral multiples of $v$. The two vertex parts
\(\{1,3,7,8,10,11,14,16\},\;
 \{2,4,5,6,9,12,13,15\}\)
show that changing $v$ to $-v$ is implemented by changing signs on one part. Thus the reduction at $\overline v=\pm1$ has the same semisimplification as the corresponding Weyl module reduction.

The Weyl group has a normal extraspecial $2$-subgroup $E$ of order $2^5$, with $Z(E)=\langle z\rangle$ and $W/E\cong S_3\times S_3$ \cite[Section 8.1]{PisolkarRajanSplitting}. The reflection representation $\varrho$ restricts to the unique nonlinear degree-$4$ character of $E$ and extends it to $W$. If $\sigma$ is the two-dimensional standard $S_3$-character, Clifford theory gives
\(\phi_{16,5}
   =\varrho\otimes
     \operatorname{Infl}_{W/E}^{W}(\sigma\boxtimes\sigma).\)
Modulo $3$, the character $\sigma$ has composition factors $1$ and $\mathrm{sgn}$, so the reduction of $\phi_{16,5}$ contains the reflection module $V$. After the same twist $\kappa_-$, the field operator on that factor is $-1$. The specified $e$-corner therefore shares the principal endpoint's simple constituent, and the twisted global field extension belongs to the principal block. Its correction agrees with $c_{\phi_{16,5}}=-1$.

For each representative choose a full quotient line $\mu_\eta$ by $\mu_\eta=1$ when $c_\eta=1$ and $\mu_\eta(\delta)=i$ when $c_\eta=-1$. The latter is defined on the actual quotient because $4\mid2m$, and its restriction to the ordinary field layer is $\kappa_\eta$. Replace both extensions by $\Xi_\eta\mu_\eta$ and $\Psi_\eta\mu_\eta$. Although $\mathcal H_3$ need not fix $i$, it changes both comparison functions by the same quotient $\mu_\eta^\sigma/\mu_\eta$. Thus the mixed comparisons remain equal, and both field restrictions have the principal cover. The unique cover on the full exceptional layer, common quotient twists and the specified outer $3$-layer transport give the corresponding whole-inertia comparison. The displayed common twist preserves the equal mixed functions of the integral crossed modules and puts both field restrictions in their prescribed source covers. Unique covering then gives the full exceptional-layer block identity, and \cite[Lemma 1.10]{ChenReduction} transports this same pair to the full ambient group. The case $q=2$ and exceptional covers remain in their separate treatment.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:F4-principal-three-construction}.
Lemmas~\ref{lem:F4-three-principal-ordinary-compact}--\ref{lem:F4-three-principal-zero-twists-compact} give the principal-block relation on the marked torus normalizer, including the exceptional layer.

The intermediate torus normalizer in this principal-block correspondence is $M=N_X(T)$, for the marked split or negative torus according as $q\equiv1$ or $-1\pmod3$. It contains $N_X(P)$ by the normalizer construction in \cite[Propositions 7.285--7.286]{GMdraft}. Its quotient $M/T$ is $W(F_4)$, of order $2^7\cdot3^2$, and is solvable by Burnside's theorem. Hence $M$ is solvable. The marked ordinary field actors, and the exceptional actor when present, normalize this torus normalizer. Together with $N_X(P)\le M$, this gives invariance under the actual ambient normalizer of $P$ used above.

Apply Proposition~\ref{prop:solvable-normalizer-refinement} to $M$ in that ambient. The principal block of $M$ has defect group $P$, and its Brauer correspondent in $N_M(P)=N_X(P)$ is principal. Composing with the constructed principal-block relation therefore gives the height-zero correspondence at the actual Sylow normalizer. The middle triple is the one on the same character of $M$ in both relations, transitivity retains the block identities and mixed comparison functions, including the exceptional-field quotient corrections just constructed.
\end{proof}

\begin{proposition}\label{prop:F4-B2-three-source-models}
Let $X=F_4(q)$ with $q>2$ and $3\nmid q$. The nonprincipal unipotent $3$-block with middle $B_2$ source, and the two smaller-defect involution blocks with that source when $q$ is odd, have source-parametrized height-zero bijections with their actual Brauer correspondents. Their source models give the mixed and ordinary covering-block comparisons.
\end{proposition}
\begin{lemma}\label{lem:F4-B2-three-unipotent-split-compact}
Let $X=F_4(q)$ with $q\equiv1\pmod3$ and $q>2$. The stated split middle $B_2$ source gives a projective generator for its nonprincipal unipotent $3$-block. Its colour labels exhaust the block and its matched Brauer-quotient operators give the ordinary and mixed upper-block comparisons.
\end{lemma}
\begin{proof}
Consider the nonprincipal unipotent $3$-block with split $B_2$-cuspidal source. Assume $q\equiv1\pmod3$ and put $r=v_3(q-1)$. Let $L$ be the middle $B_2$ Levi and $P_0=LU$ its rational parabolic. Set $A=Z(L)_3\cong C_{3^r}^2$, with $C_X(A)=L$ and $N_X(A)/L\cong D_8$. Let $\rho$ be the cuspidal unipotent source of the $B_2$ factor. The block $b$ has five unipotent characters and $l(b)=5$ \cite[Lemma 5.7 and Table 26]{AnHissLubeckF4}. The source degree is $q(q-1)^2/2$, while the $3$-part of the $B_2$ factor has order $(q-1)_3^2$. Thus $\rho$ has defect zero on the quotient by $A$. Retain the actual $2$-primary central and diagonal fibres.

Choose a splitting $3$-modular system and a lattice $V$ affording $\rho$. Its reduction $\overline V$ is the inflation of a projective simple module on the quotient by $A$, with $A$ acting trivially. The modular source remains Harish--Chandra cuspidal. Averaging over the unipotent radicals uses denominators prime to $3$ and commutes with reduction. Write $Q_L=kA\otimes_k\overline V$ and $Q_X=\operatorname{Ind}_{P_0}^{X}Q_L$. Here $Q_L$ is projective over $kL$, and inflation through $P_0\to L$ and induction preserve projectivity because $|U|$ is prime to $3$.

All composition factors of $kA$ are trivial. Hence the composition factors of $Q_X$ are those of $|A|$ copies of $\operatorname{Ind}_{P_0}^{X}\overline V$. The ordinary Harish--Chandra series $\operatorname{Ind}_{P_0}^{X}V$ consists of the five unipotent characters in $b$, so its reduction is supported on $b$. It follows that $Q_X$ is supported on $b$ as well. This conclusion does not assume block membership for the nonzero colours.

Put $\mathcal H=\operatorname{End}_{kX}(Q_X)$ and let $I$ be the augmentation ideal of $kA$. Modular Mackey decomposition and cuspidality eliminate the nonnormalizer double cosets. The remaining eight terms are indexed by $N_X(A)/L\cong D_8$, with coefficient ring $kA$ and the specified source operators. If $J_w$ denotes the operator for $w\in D_8$, then $J_w a=w(a)J_w$ for $a\in kA$. Thus $I\mathcal H$ is a two-sided nilpotent ideal. Passing to the augmentation gives the relative Hecke algebra
\(\mathcal H/I\mathcal H
   \cong\mathcal H_k(D_8,q^3,q^3)\cong kD_8,\)
because $q^3\equiv1\pmod3$. The nilpotent ideal does not change the simple modules, and $kD_8$ has five. The simple modules of $\mathcal H$ correspond to the distinct indecomposable projective summands of $Q_X$. All these summands lie in $b$, and $l(b)=5$. Consequently $Q_X$ contains every projective indecomposable module of $b$.

The integral lift $\widetilde Q_X$ obtained from $\mathcal O A\otimes V$ is likewise supported on $b$ and is a projective generator. Over a splitting field of characteristic $0$ it decomposes as
\(K\otimes_{\mathcal O}\widetilde Q_X
   =\bigoplus_{t\in\operatorname{Irr}(A)}
       \operatorname{Ind}_{P_0}^{X}(\kappa_t\rho).\)
Every ordinary character of $b$ occurs in this generator, and every constituent in the display belongs to $b$. Thus the central colours and their relative Harish--Chandra labels exhaust the whole block. The relative colour stabilizers are subgroups of $D_8$. Their orders are prime to $3$, and the relative degree specialization at $q^3\equiv1$ is a $3$-unit. Together with the source and index, this gives degree $3$-part $\bigl(\lvert X\rvert/\lvert A\rvert\bigr)_3$, so the characters have height zero.

For the upper comparison, the source reduction has vertex $A$, and the fixed-coset calculation gives
\(\bigl(\operatorname{Ind}_{P_0}^{X}\overline V\bigr)(A)
    \cong\operatorname{Ind}_{L}^{N_X(A)}\overline V.\)
The integral Mackey basis uses the same source operators on both sides, including the actual Tits and exceptional graph-field returns. The crossed comparison for the split $B_2$ source proved above applies also at $3$. Its separability denominator divides $2^3$, its normalized parameters satisfy $q^3\equiv1\pmod3$, and its square-root branch is $\mathcal H_3$-fixed. The proof uses the relative stabilizers, not $W(F_4)$. Transport fixes the paired-arrow separability tensor, so the successive relative corrections preserve the actual source returns and commute with field, graph and coefficient action. Extracting each common multiplicity summand gives the displayed Brauer quotient and hence the upper-block identity. This applies to every colour in the projective generator, whose exhaustion of $b$ was proved above. Restriction and common quotient coefficients retain the same operators. The $3$-primary quotient has a unique covering block. The negative source is not induced from this rational parabolic and is treated separately.
\end{proof}

\begin{lemma}\label{lem:F4-B2-three-unipotent-negative-compact}
Let $X=F_4(q)$ with $q\equiv-1\pmod3$ and $q>2$. The stated negative middle $B_2$ source and its colour labels exhaust the nonprincipal unipotent $3$-block and give the ordinary and mixed covering-block comparisons at its actual defect.
\end{lemma}
\begin{proof}
Assume instead $q\equiv-1\pmod3$ and put $r=v_3(q+1)$. Use the negative middle $B_2$ source $\lambda=\zeta_2$ with $A=Z(L)_3\cong C_{3^r}^2$ and $N_X(A)/L\cong D_8$. Its derived source degree is $q(q+1)^2/2$, so it again has central defect $A$. The classification gives five unipotent labels and $l(b)=5$.

For $1\ne u\in A$, the centralizer $C_X(u)$ contains the chosen $B_2$ derived subgroup. The relevant isolated $3$-element centralizer of type $A_2A_2$ cannot contain that mixed-length $B_2$ root subsystem. Hence $C_X(u)$ is a proper rational Levi of derived type $B_2$, $B_3$ or $C_3$. The same statement applies to a nonzero dual colour $t\in A^*$. The dihedral action on $A$ is faithful modulo $3$. A nontrivial rotation has no fixed nonzero vector, and two distinct reflections have no common nonzero fixed vector. Consequently $E_u,E_t\in\{1,C_2\}$. For rotations this holds over the full $3$-power module because $1-w$ is invertible over $\mathbb Z_3$.

Let $H^*=C_{X^*}(t)$ and let $\rho_{t,\eta}$ be the unipotent source label in $H$ indexed by $\eta\in\operatorname{Irr}(E_t)$. With the central $3$-power line $\kappa_t$, the full-centralizer Jordan--Lusztig construction gives
\(\chi_{t,\eta}
   =\pm R_H^X(\kappa_t\rho_{t,\eta})\in\operatorname{Irr}(X),
 \;
 d^1\chi_{t,\eta}
   =\pm d^1R_H^X(\rho_{t,\eta}).\)
The second equality uses the triviality of $\kappa_t$ on $3$-regular elements. The stated $2$-Harish--Chandra transitivity places the right side on the five unipotent labels in $b$. The nonzero Brauer restriction therefore puts $\chi_{t,\eta}$ in $b$. The classical source degree and the induction degree factor give $\chi_{t,\eta}(1)_3=\bigl(\lvert X\rvert/\lvert A\rvert\bigr)_3$.

The block fusion on the abelian defect group is controlled by $E=D_8$. A proper $Q<A$ is not $A$-centric, since $C_A(Q)=A$. For $u\ne1$, the block $b_u$ of $C_X(u)$ is the block belonging to the actual source $(L,\zeta_2)$, and its relative inertia is $E_u=1$ or $C_2$. The derived factors of $C_X(u)$ have type $B_2$, $B_3$ or $C_3$. Thus $3$ is good for these factors and is prime to their finite central isogeny kernels. The unipotent series is consequently a basic set for its union of $3$-blocks by \cite[Theorem 14.4]{CabanesEnguehardFiniteReductive}. The classical block classification selects in $b_u$ exactly the relative labels of this cuspidal support, indexed by $\Irr(E_u)$, see also the subsection calculation in \cite[Section 5]{AnHissLubeckF4}. Restricting the basic set to this block gives $l(b_u)=|\operatorname{Irr}(E_u)|$. Brauer's subsection formula gives
\(k(b)=5+\sum_{1\ne u\in A/E}
                   |\operatorname{Irr}(E_u)|.\)
The original negative-torus lattice pairing has Gram determinant one and hence gives a perfect $E$-invariant identification of $A$ with $A^*$ over $\mathbb Z_3$. The right side is consequently the number of zero labels and nonzero pairs $(t,\eta)$ constructed above. Distinct pairs give distinct characters by the prescribed Jordan compatibility and uniqueness of the classical cuspidal support. The conjugator can be adjusted to preserve $(L,\zeta_2)$ and hence acts through $E$. The subsection count is therefore equal to the number of distinct constructed characters, proving that these characters exhaust the block.

Here $q\equiv-1\pmod3$ forces $f$ odd. For odd $p$ the ordinary outer group is odd. For $p=2$, the nondegenerate torus pairing and exceptional similitude multiplier $2^j$ show that an inner-corrected $\gamma^j$ centralizing $A$ has $j$ even. The Dade image therefore lies in the odd ordinary field group. The specified proper-classical source models give real global and local base characters. Their unique real extensions on the odd inertia restrict to the matching unique real Dade covers. The exceptional $C_2$, when present, is attached with the common mixed comparison, followed by the common coefficient and $3$-primary covering steps. The actual source, finite diagonal fibres and transport compatibility remain part of this construction.
\end{proof}

\begin{lemma}\label{lem:F4-B2-three-involution-split-compact}
Let $X=F_4(q)$ with $q$ odd and $q\equiv1\pmod3$. For the two specified involution heads, the actual twisted middle $B_2$ sources generate their smaller-defect blocks. Their colour labels exhaust the blocks, and the crossed source models give the ordinary and mixed block comparisons retaining the cocycle.
\end{lemma}
\begin{proof}
Let $q$ be odd and $3\nmid q$, and choose $\epsilon\in\{1,-1\}$ with $3\mid q-\epsilon$. Put $r=v_3(q-\epsilon)$. Take the two involution parameters $s$ whose dual centralizers have types $B_4$ and $C_3A_1$. In each case let $b_s$ be the smaller-defect block with middle $B_2$ source. Its actual source is $\lambda_s=\varepsilon_s\zeta_e$, with $\varepsilon_s^2=1$ and $A=Z(L)_3\cong C_{3^r}^2$, where $\varepsilon_s$ is the quadratic line belonging to the head and $\zeta_e$ is the corresponding $B_2$-cuspidal source. The source inertia is respectively $E_s\cong D_8$ or $C_2^2$, and the two blocks have $l(b_s)=5$ and $4$ \cite[Tables 2 and 5]{AnHissLubeckF4}. These are the abelian-defect blocks. The larger nonabelian-defect blocks have separate constructions.

When $q\equiv1\pmod3$, take a lattice $V_s$ for $\lambda_s$ and form $Q_L=kA\otimes\overline V_s$ and $Q_X=\operatorname{Ind}_{P_0}^{X}Q_L$. The actual Harish--Chandra support \cite[Proposition 9.13]{Feitdraft} and the cited block labels place the five, respectively four, zero-colour constituents in $b_s$. As in the preceding projective-generator argument, the composition factors of $kA$ are trivial, so $Q_X$ is supported on $b_s$.

Only the source inertia $E_s$ indexes the neutral Mackey terms. The augmentation ideal of $kA$ generates a nilpotent ideal in $\operatorname{End}_{kX}(Q_X)$. Its quotient is the specialized relative Hecke algebra with the actual $2$-primary source cocycle $c_s(x,y)=\varepsilon_s(l(x,y))^{-1}$, where $n_xn_y=l(x,y)n_{xy}$. The quotient is a twisted algebra of a source inertia whose order is prime to $3$. The specified characteristic-$0$ and modular source models have respectively five and four simple labels, matching $l(b_s)$. No $\mathcal H_3$-fixed cochain is chosen to trivialize the cocycle. The projective-summand count shows that $Q_X$ is a generator for $b_s$. Its integral lift decomposes over the $\kappa_t\lambda_s$ sources, so their colours and relative inertia labels exhaust the block. The relative stabilizers have order prime to $3$, and the source and relative degree factors give height zero. The twisted Mackey and Brauer operators on both sides are the same source operators. Apply the crossed comparison just proved with $E_s$ in place of $D_8$. Its separability denominators are powers of $2$, and its paired-arrow tensor retains the cocycle $c_s$ without choosing a trivializing cochain. Hence the comparison commutes with the joint actors even when the source cocycle is nontrivial. The vertex-$A$ Brauer quotient selects the corresponding upper blocks on each ordinary $3'$-layer. Common quotient coefficients and the unique-cover step on the $3$-part give the whole-inertia relation for these two split involution blocks.
\end{proof}

\begin{lemma}\label{lem:F4-B2-three-involution-negative-compact}
Let $X=F_4(q)$ with $q$ odd and $q\equiv-1\pmod3$. For the two specified involution heads, the actual negative middle $B_2$ sources and their colour labels exhaust the smaller-defect blocks and give the ordinary and mixed covering-block comparisons, retaining the quadratic line and finite fibres.
\end{lemma}
\begin{proof}
When $q\equiv-1\pmod3$, the source is $\lambda_s=\varepsilon_s\zeta_2$. The centralizer of each nonidentity $u\in A$ contains the chosen $B_2$ derived subgroup. Thus the isolated $A_2A_2$ $3$-element centralizer is excluded, and the proper centralizer has derived type $B_2$, $B_3$ or $C_3$. Let $E_{s,u}$ be the stabilizer of $u$ in $E_s$. It is either trivial or $C_2$. Here $3$ is good for the classical factors, and the finite central identifications belonging to the involution head have $2$-power order. Apply \cite[Theorem 14.4]{CabanesEnguehardFiniteReductive} to the coherent $3'$-series with head $s$, retaining its quadratic central line. The same good-prime basic-set argument is used explicitly in \cite[Proposition 6.6, Step 1]{Feitdraft}. The classical block classification selects the one or two relative labels belonging to the actual support $(L,\varepsilon_s\zeta_2)$ in $(b_s)_u$. Their Brauer restrictions form the corresponding block basic set, so their number is $|\Irr(E_{s,u})|$. Compare \cite[Section 5]{AnHissLubeckF4}. Brauer's subsection formula therefore gives
\[
 l((b_s)_u)=|\operatorname{Irr}(E_{s,u})|,\;
 k(b_s)=|\operatorname{Irr}(E_s)|
   +\sum_{1\ne u\in A/E_s}|\operatorname{Irr}(E_{s,u})|.
\]
The same perfect $E_s$-invariant pairing identifies $A$ with its dual colour group.

For $t\ne1$, put $H^*=C_{X^*}(t)$. The coprime-order parts $s$ and $t$ are powers of $st$, so $C_{X^*}(st)\le H^*$. In $H$ use the source with head $s$, its $\eta$-label and the line $\kappa_t$, then apply the specified signed Lusztig induction to $X$. On $3$-regular elements the line $\kappa_t$ is trivial. Source transitivity therefore places the Brauer restriction on the zero-colour labels of $b_s$. The nonzero restriction proves block membership, and the classical degree and index give height zero. Uniqueness of the source support excludes repeated labels. The subsection count above proves that these characters exhaust $b_s$.

In this negative case $f$ is odd. The specified actual $B_2$ source and relative operators retain the quadratic line and finite diagonal cosets. Opposition restores the inverse colour and fixes the involution head, while the relevant relative labels are real. Thus the given global and local base models are real. On the odd ordinary inertia their unique real extensions restrict to the unique real Dade covers, and Harris--Kn\"orr correspondence matches the covers. The common quotient twists and the normal $3$-extension covering step are then applied on the same pair.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:F4-B2-three-source-models}.
Lemmas~\ref{lem:F4-B2-three-unipotent-split-compact} and \ref{lem:F4-B2-three-unipotent-negative-compact} treat the unipotent block. Lemmas~\ref{lem:F4-B2-three-involution-split-compact} and \ref{lem:F4-B2-three-involution-negative-compact} treat the two smaller-defect involution blocks.
\end{proof}

\begin{proposition}\label{prop:F4-negative-three-B2}
Let $X=F_4(q)$, where $q>2$ and $q\equiv-1\pmod3$. The nonprincipal unipotent $3$-block with $B_2$-cuspidal source satisfies the inductive Alperin--McKay--Navarro condition at $3$. When $q$ is odd, the same holds for the two abelian-defect involution blocks with that source.
\end{proposition}
\begin{proof}
Write $r=v_3(q+1)$. In each of these three blocks the defect group is $A=Z(L)_3\cong C_{3^r}^{,2}$ and $N=N_X(A)$. Their source characters are $\lambda_s=\varepsilon_s\zeta_2$, with $\varepsilon_1=1$ for the unipotent block. The source inertia quotients are respectively $D_8,D_8,C_2^2$, and their zero-colour packets have respectively five, five and four labels, by \cite[Lemma 5.7, Proposition 5.8 and Tables 2 and 5]{AnHissLubeckF4}. Use the actual source and finite diagonal fibres described above.

The preceding negative-period construction gives the whole-block character pairing, as follows. At colour $t=1$, pair the specified zero-colour labels. At $t\ne1$, the centralizer $C_{X^*}(t)$ is a proper Levi of derived type $B_2$, $B_3$ or $C_3$. Carry $\varepsilon_s$ and $\kappa_t$ into that Levi, and pair its one or two relative labels with the identical labels of the source inertia $E_{s,t}\in\{1,C_2\}$. The classical source calculations are those in Theorems~\ref{thm:family-odd-orthogonal} and~\ref{thm:family-symplectic}, with their finite central and diagonal fibres retained. Signed Lusztig induction gives the global character, and Clifford induction of the same coloured source gives its partner in $N$. The block-membership argument using $d^1\kappa_t=1$ and the subsection count above prove that these pairs exhaust the two blocks. The degree factors give height zero on both sides. In particular, no ambient prime-to-$3$ degree condition is imposed.

This pairing is equivariant on the actual parameters. Ordinary field maps apply their power to $t$ and fix the unipotent source labels. Galois transport applies its power to $st$ as in \cite[Theorem 5.1]{SrinivasanVinrootGalois}. The quadratic head is fixed. The zero-colour relative characters of $D_8$ and $C_2^2$ and the nonzero-colour characters of $1$ and $C_2$ are rational. The local normalizer construction uses the same colour and the same label, including the actual restorer of its source orbit. A different restorer differs by source inertia and therefore gives the same induced character. Thus ordinary and mixed stabilizers coincide for each pair.

The paired characters are real. On the global side opposition returns the inverse colour and preserves the quadratic head and these unipotent labels. On the local side the negative-source extension constructed above is real, the central relative inversion returns the inverse colour, and all relative labels are real. These assertions use the actual extension of $\varepsilon_s\zeta_2$, so they also retain the diagonal coset in $L$. The local block is the Brauer correspondent specified by this source at $A$.

First suppose $q$ is odd. The congruence $q=p^f\equiv-1\pmod3$ forces $p\equiv-1\pmod3$ and $f$ odd. Thus $\operatorname{Out}(X)$ is an odd cyclic field group. Apply Lemma~\ref{lem:odd-cyclic-involution} with complex conjugation to each pair on its actual ordinary inertia. Its unique real extensions give the full mixed block relation, including every intermediate group and quotient coefficient. Transport over the common mixed orbits gives the relation in the full semidirect ambient.

Now let $q=2^f>2$. Then $f$ is odd, and only the unipotent block among these three sources occurs. Write $\gamma^2=F_2$ for the exceptional actor. For a nonzero colour $t$ of order $3^a$, divide its two coordinates by their common factor $3^{r-a}$ and reduce modulo $3$. The resulting vector $\bar t\ne0$ has nonzero norm for the form $x_1^2+x_2^2$ over $\mathbb F_3$. The relative Weyl action preserves this form, whereas $\gamma^j$ has similitude multiplier $2^j$. Galois action on a $3$-power colour is multiplication by a unit, whose square reduces to $1$ modulo $3$. An odd $\gamma$-word therefore cannot restore this colour, even after a Weyl correction and Galois transport. Its mixed stabilizer lies in the odd field subgroup. The same real-extension argument proves the block relation for every nonzero colour.

It remains to treat the five zero-colour labels. The two labels $\phi_{4,7}',\phi_{4,7}''$ are exchanged by $\gamma$ and use their odd field inertia. For the three fixed labels $\phi_{4,1},\phi_{4,13},(B_2,r)$, use the explicit operators constructed above from \cite[Propositions 9.8--9.9]{Feitdraft}. Because $f$ is odd, $\sqrt{2q^3}=2^{(3f+1)/2}$ is rational. The global reflection and sign-dual operators are consequently rational. For $(B_2,r)$, the normalization $\alpha=1$ gives the actual $2f$ return and comparison $\varepsilon_\sigma^{f+1}=1$. The local derived-source operator $\mathsf D=2^{(f+1)/2}C$ is rational and has $\mathsf D^{2f}=1$.

For the two-dimensional local relative label, choose $\alpha_0=i$ in the displayed operator $\alpha_0(S+T)/\sqrt2$. Since $f$ is odd, $i^{2f}=-1$, which is exactly the longest-element return on this label. Its entries lie in $\mathbb Q(\sqrt{-2})$. This field is fixed by $\mathcal H_3$. On eighth roots the defining power $3$ fixes $\sqrt{-2}$. The two fixed linear relative labels have return $1$. Hence all three fixed pairs have full ordinary-inertia extensions with matching mixed comparison, including the actual exceptional return. This verification at $3$ uses neither a factor $1/3$ nor a good-prime specialization of $W(F_4)$.

The Dade image on the ordinary $3'$-inertia layer is odd. Indeed, a pointwise action on $A[3]$ is an isometry, whereas an odd exceptional word has multiplier $2$ modulo $3$, inner correction cannot change this multiplier. The field subgroup has odd order $f$. Normalize the restrictions of the matched extensions to the odd part by their unique real extensions. The ratio of the two correcting quotient lines is mixed invariant, by uniqueness and equality of the original comparison functions. Inflate those lines through the canonical odd projection of the cyclic inertia quotient. Their real covering blocks on the Dade image correspond under Harris--Kn\"orr correspondence. The Dade-annihilator argument of Lemma~\ref{lem:common-dade-error} then gives the block relation on the whole ordinary $3'$-layer. The remaining $3$-quotient has a unique cover. Restrictions and common quotient twists give every intermediate group and coefficient. Finally, the block-butterfly transport gives the full semidirect ambient. The center and multiplier of $F_4(q)$ are trivial for $q>2$, so no further central quotient is required.
\end{proof}

\begin{proposition}\label{prop:F4-opposite-four-source-construction}
Let $X=F_4(q)$ with $q\equiv1\pmod3$ and $q\equiv-1\pmod4$. The isolated order-$4$ $3$-block with centralizer of type ${}^2A_3(q)A_1(q)$ has a height-zero correspondence at its actual defect normalizer that satisfies the inductive Alperin--McKay--Navarro block and mixed comparison conditions.
\end{proposition}
\begin{lemma}\label{lem:F4-opposite-four-split-three-compact}
Let $X=F_4(q)$ with $q\equiv1\pmod3$ and $q\equiv-1\pmod4$. For the specified isolated order-$4$ block, the source-colour construction exhausts the block and gives its height-zero pairing and ordinary and mixed block relations at the actual defect normalizer, retaining the three-object orbit and source cocycle.
\end{lemma}
\begin{proof}
Now suppose $q\equiv1\pmod3$ and $q\equiv-1\pmod4$, and let $s$ be the isolated order-$4$ parameter with dual centralizer of type $\!{}^2A_3(q)A_1(q)$. The corresponding opposite-form block has defect $A\cong C_{3^r}^3$ and $l(b)=10$, where $r=v_3(q-1)$ \cite[Table 3]{AnHissLubeckF4}. Let $L=C_X(A)$ have derived type $A_1$ and connected split center of rank three. The actual rank-one source $\lambda_s$ has degree $q-1$ and includes the finite diagonal coset. Its degree has the full $3$-part of $|L/A|$, so its reduction is a projective simple quotient module inflated to $L$, with vertex $A$.

The source inertia $N_s=N_X(L,\lambda_s)$ satisfies $N_s/L\cong D_8\times C_2$, whereas the full normalizer can move three source objects. Form $Q_L=kA\otimes\overline V_s$ and $Q_X=\operatorname{Ind}_{P_0}^{X}Q_L$. The ten zero-colour constituents lie in $b$, and the composition-factor argument again puts $Q_X$ in $b$. The augmentation ideal in its endomorphism algebra is nilpotent. Its quotient is the specialized relative Hecke algebra of the actual source inertia, with the $2$-primary return cocycle retained. The specified source model has ten simple labels, matching $l(b)$. Hence $Q_X$ is a projective generator for $b$ and its integral lift exhausts the block by the source colours $\kappa_t\lambda_s$ and their inertia labels. Their relative stabilizers have order prime to $3$, and the source degree and index give height zero.

The three source objects are handled by Clifford--Fong induction from $N_s$ to $N_X(A)$, not by averaging over their orbit. Equivalently, the groupoid algebra is a $3\times3$ matrix algebra over the source corner. The matrix Morita step requires no division by $3$. Fix one source object and transport the others with the actual coset matrices, keeping the source return cocycle and quotient scalars on both sides. The orbit index contributes a factor $3$ to the local degree and is retained in $\bigl(\lvert N_X(A)\rvert/\lvert A\rvert\bigr)_3$.

Since $q\equiv-1\pmod4$, the field degree is odd. Use the actual rank-one source extension on both sides, retaining its common, possibly nontrivial Galois comparison. In the split $3$-period, $\mathcal H_3$ fixes $\sqrt q$. The neutral stabilizer is a subgroup of $D_8\times C_2$, so the same paired-arrow contraction gives the crossed comparison with only powers of $2$ in its denominators. Its source cocycle and return are fixed as part of the relative normalization. For the three source objects, perform this contraction on one source corner and transport it through the actual matrix units. Matrix multiplication gives the comparison on the full orbit algebra, with no factor $1/3$. Thus both the orbit index in the character degree and all source-restoring operators remain unchanged. The vertex-$A$ Brauer construction then gives the matching upper-block root, while common quotient coefficients and the $3$-primary covering step give the whole-block relation.
\end{proof}

\begin{lemma}\label{lem:F4-opposite-four-negative-labels-compact}
Let $q$ be odd with $q\equiv-1\pmod3$ and $q\equiv1\pmod4$. The stated opposite-form order-$4$ block is the full displayed series union and every character in it has height zero. Its isolated order-three colour has the centralizer and two relative labels described in the proof.
\end{lemma}
\begin{proof}
For the opposite-form order-$4$ block in the negative $3$-period, suppose that $q$ is odd, $q\equiv-1\pmod3$ and $q\equiv1\pmod4$. Let $s$ be the order-$4$ head with dual centralizer $C=C_{X^*}(s)$ of split $A_3A_1$ type, and put $r=v_3(q+1)$. The relevant block $b$ has defect $3^{3r}$ and $l(b)=10$. Its ten characters in $\mathcal E(X,s)$ form a basic set for $\mathcal E_3(X,s)$ \cite[Proposition 5.8 and Table 3]{AnHissLubeckF4}. Since all ten lie in $b$, there can be no second block in that union. Its nonzero Brauer-character space could not be generated by restrictions supported on $b$. Thus
\[
 \operatorname{Irr}(b)=\mathcal E_3(X,s)
  =\bigcup_{\substack{[t]\subseteq C\\t\text{ a
  three-element}}}\mathcal E(X,st).
\]
This union includes nonzero colours, including an
isolated three-element colour.

A Sylow $3$-subgroup $A^*$ of $C$ is abelian of rank three and has order $3^{3r}$. In the $A_3$ factor, a $3$-element is represented by two Frobenius-paired eigenvalue pairs $(\alpha,\alpha^{-1})$ and $(\beta,\beta^{-1})$. The $A_1$ factor contributes the third coordinate. Conjugating $t$ into $A^*$ gives $A^*\le C_C(t)$, so $|C_C(t)|_3=|C|_3$. The type-$A$ centralizer factors and their unipotent labels have degree prime to $3$. In the zero-colour $GL_4$ factor the five degrees are
\(1,\; q(q^2+q+1),\; q^2(q^2+1),\;
 q^3(q^2+q+1),\; q^6,\)
all $3$-units for $q\equiv-1\pmod3$. The finite central and diagonal gluing here is $2$-primary. Jordan's degree formula therefore gives $\chi_{st,\rho}(1)_3=|X|_3/|C|_3=|X|_3/3^{3r}$ for each label $\rho$, and every character in the displayed block union has height zero.

The isolated colour requires its own centralizer calculation. In the marked coordinates take $s=(1/2,1/2,1/2,0)$ and represent the order-$3$ points of the negative rank-three torus by $2(a,b,0,c)/3$, with $a,b,c\in\{0,\pm1\}$. The group $E_s=D_8\times C_2$ changes the three signs and interchanges $a,b$. When all three coordinates are nonzero there is one orbit, represented by $t_0=\frac23(1,1,0,1)$. The long roots centralizing $t_0$ are the six differences of the active coordinates $1,2,4$ and form an $A_2$ system. The short roots $\pm e_3$ and $\pm(e_1+e_2\pm e_3+e_4)/2$ form the other $A_2$. Their intersection with the roots centralizing $s$ leaves only $\pm(e_1-e_2)$. Hence
\[
 C_{X^*}(t_0)\text{ has type }A_2A_2,\;
 C_{X^*}(st_0)\text{ has derived type }A_1,\;
 E_{s,t_0}\cong C_2.
\]
The derived root of $C_{X^*}(st_0)$ is long, while the dual Levi $M$ has a short derived root. The isolated series has the two rank-one labels $1$ and $\mathrm{St}$.
\end{proof}

\begin{lemma}\label{lem:F4-opposite-four-negative-pair-compact}
Retain Lemma~\ref{lem:F4-opposite-four-negative-labels-compact}. The actual source-orbit construction and its quadratic self-dual normalization give the mixed-equivariant pairing and all intermediate block relations, including the isolated-colour labels.
\end{lemma}
\begin{proof}
For this nontrivial $3'$-head $s$, \cite[Proposition 5.8]{AnHissLubeckF4} gives the proper rational Levi $M^*=C_{X^*}(st_0)$. Both $s$ and $t_0$ are powers of $st_0$ and are central in $M^*$. With the actual central lines and unipotent label $\rho\in\{1,\mathrm{St}\}$, the specified signed induction is
\(\chi=\pm R_M^X(\kappa_s\kappa_{t_0}\rho),\;
 d^1\chi=\pm d^1R_M^X(\kappa_s\rho).\)
The second equality removes only the $3$-primary line on $3$-regular elements. The finite central gluing and sign remain attached to the same source. In particular, it is $C_{X^*}(st_0)$, not the isolated $C_{X^*}(t_0)$, that supplies the Levi.

The normalizer of $A^*$ in $C$ controls its fusion. If $t,t^g\in A^*$, then $A^*$ and $(A^*)^g$ are Sylow $3$-subgroups of $C_C(t^g)$ and the conjugator can be adjusted inside that centralizer to normalize $A^*$. Thus the whole packet is indexed by colour orbits and centralizer labels. On the two $A_3$ coordinates, the cases with both zero, exactly one zero, nonzero equal up to sign, and nonzero distinct up to sign have relative stabilizers $D_8,C_2,C_2,1$, respectively, and $5,2,2,1$ unipotent labels. The third coordinate contributes two rank-one labels when zero and one torus label otherwise. These labels match $\operatorname{Irr}(E_{s,t})$ in the actual local source-inertia construction. The three-object source orbit and its index $3$ are retained in Clifford induction to $N_X(A)$.

The field degree is odd, namely $q\equiv-1\pmod3$ implies $p\equiv-1\pmod3$ and $f$ odd, and $q\equiv1\pmod4$ then gives $p\equiv1\pmod4$. Hence all ordinary outer inertia groups in this case are odd cyclic. The Galois action on the Jordan parameters is as in \cite[Theorem 5.1]{SrinivasanVinrootGalois}. The centralizer's type-$A$ unipotent labels are rational. The marked short-root reflection restores $s$ after inversion, fixes the three colour coordinates and preserves their relative labels. Ordinary field actors apply the corresponding power map to the colour. On the local side the specified source intertwiner has the same transport and is compatible with the relative label operators. The displayed source intertwiner sends the local colour and each relative label by exactly the global power rule. Thus the base pairing is mixed equivariant, including the two isolated-colour labels.

The global characters are real. Opposition restores the inverse semisimple parameter and preserves the type-$A$ labels. On odd inertia choose their unique real extensions. Locally the specified source model has $\overline\psi=\psi\delta$, with $\delta^2=1$ and $\delta|_L=1$. The quadratic line $\delta$ has a unique quadratic extension $\widehat\delta$ across odd inertia, and the source construction supplies the unique extension $\Psi$ with $\overline\Psi=\Psi\widehat\delta$. Both choices are natural under the mixed stabilizer, and their comparison coefficients are one.

On the Dade layer $C_{N_s}(A)=L$. Since the quotient above $L$ is odd and $\widehat\delta$ is quadratic, the character $\widehat\delta$ is trivial on the corresponding centralizer. Tensoring by it does not change the Brauer root. Thus the local cover containing $\Psi$ is real. By uniqueness it is the real local cover, which Harris--Kn\"orr correspondence matches with the unique real global cover. Apply this on every intermediate odd layer and transport a common quotient twist on both sides. Clifford--Fong induction transports these matched covers along the actual source orbit. A normal $3$-extension has a unique cover, so its block relation is also fixed by the maximal Brauer pair. The same quotient twists give all coefficients, and \cite[Lemma 1.10]{ChenReduction} supplies the ambient transport.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:F4-opposite-four-source-construction}.
The stated split three-period case is Lemma~\ref{lem:F4-opposite-four-split-three-compact}. Lemmas~\ref{lem:F4-opposite-four-negative-labels-compact} and \ref{lem:F4-opposite-four-negative-pair-compact} also retain the opposite negative-period construction.
\end{proof}

\begin{proposition}\label{prop:F4-negative-three-quartic}
Let $X=F_4(q)$, where $q$ is odd, $q\equiv-1\pmod3$ and $q\equiv1\pmod4$. The isolated order-$4$ block with abelian defect group of order $3^{3r}$, where $r=v_3(q+1)$, satisfies the inductive Alperin--McKay--Navarro condition at $3$.
\end{proposition}
\begin{proof}
Use the whole series union and the height calculation established above from \cite[Proposition 5.8 and Table 3]{AnHissLubeckF4}. Thus all characters in $\mathcal E_3(X,s)$ belong to this block, have height zero, and are parametrized by the colour orbits $t\in A^*$ and the indicated relative labels. The zero-colour inertia is $D_8\times C_2$. For nonzero colours its stabilizers and centralizer labels were computed above, including the isolated colour $t_0$ and its two rank-one labels. Pair them with the same labels in the actual source-inertia construction, and induce its three source objects to $N_X(A)$. The source orbit contributes its factor $3$ to the local degree. This is the Clifford--Fong correspondence at the specified maximal Brauer pair, so the final local block is the Brauer correspondent of the global block.

The negative rank-three source model constructed above remains valid at $3$. Its matrices divide only by $2$ and powers of $q$, and its finite diagonal and normalizer returns are $2$-primary. In the present congruences $f$ is odd. For $\sigma\in\mathcal H_3$, the actions on $i$ and $\sqrt q$ agree. The quadratic field $\mathbb Q(\sqrt{-q})$ is fixed by the Frobenius at $3$, since $-q\equiv1\pmod3$. Thus the displayed $J^{b_\sigma}$ returns both the torus operators and the actual diagonal operator $R(x)=iD$. The field-return correction can be chosen as $a_0=-1$, because $f$ is odd. It is Galois fixed, and $J^{b_\sigma}$ commutes with the resulting field operator. The relative return signs have the same odd-order root choice. These calculations establish the actual source comparison at $3$ without assuming that its local character is real.

Galois and ordinary field transport on the global labels is the power transport on $st$, with its rational type-$A$ unipotent labels. Locally it is the identical transport on the coloured source and its relative labels, by the source intertwiners just verified. The source-restoring reflection and the three coset representatives are the same ones used in the pairing above. Hence the bottom pairing is mixed equivariant, also for $t_0$. In that case induction uses the proper full centralizer $C_{X^*}(st_0)$ of derived type $A_1$, not the isolated centralizer of $t_0$. Its two rational rank-one labels retain the same source parameter under this transport.

The ordinary outer inertia is odd cyclic. On the global side opposition gives real characters, so choose their unique real extensions. On the local source inertia $N_s$, use the quadratic self-dual normalization constructed above, namely $\overline\psi=\psi\delta$, where $\delta$ is the sign on the two active flips and is trivial on $L=C_{N_s}(A)$. The line $\delta$ is preserved by the actual field and source-restoring operators. Its unique quadratic extension across odd inertia consequently gives the unique extension $\Psi$ satisfying $\overline\Psi=\Psi\widehat\delta$. Uniqueness makes this choice natural under the common mixed stabilizer, just as for the global real extension. Their comparison functions are therefore equal.

On the Dade layer, the quadratic character $\widehat\delta$ is trivial on the defect centralizer. Its restriction to $L$ is trivial, and the quotient above $L$ has odd order. Tensoring by $\widehat\delta$ fixes the covering-block Brauer pair. Thus the block of $\Psi$ is real, although $\Psi$ itself need not be real. The odd covering-block torsor has a unique real member, and Harris--Kn\"orr correspondence matches it with the global real cover. Perform this construction on the source inertia before Clifford--Fong induction along its three-object orbit. No extension of $\delta$ to the full normalizer is needed. Restriction to intermediate odd layers, common quotient twists, and the unique covers on the $3$-part give all ordinary coefficients and block identities. The same mixed pair transports to the full semidirect ambient, proving the assertion.
\end{proof}

\begin{proposition}\label{prop:F4-isolated-three-construction}
Let $X=F_4(q)$ with $q$ odd and $3\nmid q$, and choose $\epsilon\in\{1,-1\}$ with $3\mid q-\epsilon$. The nonabelian-defect isolated $3$-blocks with centralizer types $B_4$, $C_3A_1$, or $A_3^\epsilon A_1$ admit height-zero correspondences satisfying the ordinary and mixed block relations. For the order-$4$ head assume $q\equiv\epsilon\pmod4$.
\end{proposition}
\begin{lemma}\label{lem:F4-three-isolated-defect-compact}
Let $X=F_4(q)$ and let $b$ be one of the three isolated nonabelian-defect three-blocks in the proposition. The stated maximal abelian normal subgroup $Q$ is characteristic in the actual defect $D$, and $N_X(D)\leq M=N_X(T)$. The global Jordan and local source height-zero cuts are those described in the proof.
\end{lemma}
\begin{proof}
For the three nonabelian-defect isolated $3$-blocks, assume that $q$ is odd, $3\nmid q$, and choose $\epsilon\in\{1,-1\}$ with $3\mid q-\epsilon$. Put $r=v_3(q-\epsilon)$. The heads are the two involutions with dual centralizers of types $B_4$ and $C_3A_1$, and the aligned order-$4$ head of type $A_3^\epsilon A_1$. In the last case also assume $q\equiv\epsilon\pmod4$. For each of the three blocks $b$ the defect group $D$ has order $3^{4r+1}$, while $|X|_3=3^{4r+2}$.

The groups $D$ in the two conjugacy classes have a unique maximal abelian normal subgroup $Q=C_D([D,D])\cong C_{3^r}^4$, with $\bigl(\lvert D\rvert/\lvert Q\rvert\bigr)=3$. Thus $Q$ is characteristic in $D$. Its centralizer in $X$ is the maximal $\epsilon$-torus $T$, and $Q=O_3(T)$ \cite[Lemma 6.9 and Table 26]{AnHissLubeckF4}. Consequently $N_X(D)\le N_X(Q)=N_X(T)=M<X$. The specified maximal Brauer pair has a subpair $(Q,b_Q)$ whose canonical character is the torus character $\theta_s$. Its restriction gives the canonical character on $C_X(D)$. Thus the local endpoint $M$ retains the actual source and works simultaneously for all three heads.

Write $C=C_{X^*}(s)$. Its $3$-part is $3^{4r+1}$. If $\chi\in\mathcal E(X,st)$ has Jordan label $\rho$ in $C_C(t)$, then $\chi(1)_3=3\,\bigl(\lvert C\rvert/\lvert C_C(t)\rvert\bigr)_3\,\rho(1)_3$. Height zero for the present defect is therefore equivalent to $\bigl(\lvert C\rvert/\lvert C_C(t)\rvert\bigr)_3=1$ and $\rho(1)_3=1$. The two factors are $3$-powers and cannot cancel. The remaining blocks in the same semisimple union, when present, have defect $3^{2r}$. Their character degrees have $3$-part at least $3^{2r+2}$ by the listed block data. Thus a character satisfying this cut lies in the present large-defect block.

The first equality says that $C_C(t)$ contains a Sylow $3$-subgroup $P$ of $C$. Since $t$ centralizes $P$, the group $\langle P,t\rangle$ is a $3$-group. Sylow maximality gives $t\in Z(P)$. The characteristic maximal abelian subgroup $Q^*$ of $P$ contains $Z(P)$, so each eligible colour can be taken in the same torus $T^*=C_{X^*}(Q^*)$. No assertion is made that the centralizer of every such colour is a proper Levi.

Locally let $W=N_X(T)/T$ and let $W_s$ stabilize $\theta_s$. For the three heads its types are
\(W(B_4),\; W(C_3)\times W(A_1),\;
 W(A_3)\times W(A_1),\)
respectively. Each has $3$-part $3$, whereas $|W|_3=3^2$. The maximal extendibility of torus characters gives, for $\theta=\theta_s\kappa_t$ and its actual inertia $I_t$, a genuine extension $\widehat\theta$ and characters
\(\psi=\operatorname{Ind}_{I_t}^{M}
       (\widehat\theta\,\eta),\;
 \psi(1)_3
   =3\,\bigl(\lvert W_s\rvert/\lvert W_{s,t}\rvert\bigr)_3\,\eta(1)_3.\)
Here $W_{s,t}=W_s\cap W_t$, since $s$ and $t$ are the coprime parts of $st$. The toral Brauer pair determines the local block $c$ of defect $|Q|\,|W_s|_3=3^{4r+1}$. Its height-zero cut is therefore $\bigl(\lvert W_s\rvert/\lvert W_{s,t}\rvert\bigr)_3=1$ and $\eta(1)_3=1$. The existence of $\widehat\theta$ alone does not specify its field or Galois transport.
\end{proof}

\begin{lemma}\label{lem:F4-three-isolated-odd-compact}
Retain Lemma~\ref{lem:F4-three-isolated-defect-compact}. The rational Tits source model and the stated classical correspondence give the same global and local height-zero labels. On odd ordinary inertia, unique real extensions and real covering blocks give the full mixed and intermediate block relations on this pair.
\end{lemma}
\begin{proof}
Describe the common local model used when the ordinary inertia is odd. Work over a splitting $3$-modular valuation ring $\mathcal O$. Let $z=\rho^\vee(-1)$, $h_i=\alpha_i^\vee(-1)$ and $n_i$ be the positive Tits generators, and set
\(b_i=\frac{1+h_i}{2}+z\frac{1-h_i}{2},
 \; B_i=n_i b_i.\)
On a torus weight, $b_i$ acts by $1$ or by the value of $z$, hence by a sign. The relation $s_i(z)=zh_i$ gives $b_i^{s_i}b_i=h_i$, together with $n_i^2=h_i$ this gives $B_i^2=1$. The specified Tits normalization satisfies the braid relations, and each $B_w$ differs from $n_w$ by a sign-valued unit in $\mathcal O T$. Thus
\(\mathcal O[T\rtimes W]\longrightarrow\mathcal O M,
 \; t\longmapsto t,\; s_i\longmapsto B_i\)
is the integral basis change from the specified Tits normalization in \cite[Proposition 7.271]{GMdraft}. It uses $1/2$ but not $1/|W|$ or $1/|W_s|$. In particular it does not assert that the reduction modulo $3$ is semisimple. The ordinary field operators fix the chosen Tits elements and the coefficients are rational, so the model retains the indicated field and Galois transport.

For an eligible $t$, the stated classical toral Harish--Chandra correspondence \cite[Proposition 4.6 and Corollary 4.7]{RuhstorferEtAlTowardsPublished} pairs the unipotent label $\rho$ with a Weyl label $\eta\in\operatorname{Irr}(W_{s,t})$. Its degree comparison in the present rank gives $\rho(1)_3=\eta(1)_3$. The calculation retains both cyclotomic factors whose $3$-parts can contribute, namely $\Phi_1(q)$ and $\Phi_3(q)$ for $\epsilon=1$, or $\Phi_2(q)$ and $\Phi_6(q)$ for $\epsilon=-1$. Non-toral cuspidal support has a positive $\Phi_e$ factor, while for toral labels the specialization at $q=\epsilon$ is $\pm\eta(1)$. Lifting the exponent accounts for the remaining $\Phi_3$ or $\Phi_6$ contribution. The actual central isogeny and finite fibres are kept in this comparison. The Jordan--Galois compatibility on the connected centralizers is the one in \cite{SrinivasanVinrootGalois,SchaefferTaylorVinrootJordan}, and the based toral field transport is that of \cite[Proposition 7.271]{GMdraft}. The rational Tits basis change above preserves the corresponding field and coefficient actions on the local labels. Consequently the degree comparison selects the same global and local height-zero labels and commutes with their combined action.

These base characters are real in the specified models. On the global side, opposition restores $(st)^{-1}$ and preserves the classical unipotent label. In the local split-algebra model, the central longest element $w_0=-1$ sends the torus character to its inverse and fixes the rational Weyl label. The integral basis change has rational coefficients and preserves complex conjugation.

If the ordinary inertia quotient is odd, choose the unique real extensions of the matched global and local characters. Complex conjugation commutes with the automorphism and Galois transports, so the mixed stabilizer preserves each choice and the two comparison coefficients are one. On every intermediate group their restrictions remain the unique real extensions. The corresponding covering blocks are the unique real covers, local block induction is defined because $C_J(D)\le N_X(D)\cap J$, and it commutes with complex conjugation. It therefore matches those real covers. Every other coefficient is obtained by tensoring the same quotient line on both sides, which commutes with block induction. This also handles the odd outer $3$-part at the actual defect normalizer. Apply \cite[Lemma 1.10]{ChenReduction} to the common centralizer scalar to obtain the full ambient relation.

This odd-inertia construction covers all three negative-period blocks and the positive-period cases with odd field degree. In the positive period with even field degree it covers the characters whose ordinary inertia is odd. Retain the source and covering-block steps for even inertia below.
\end{proof}

\begin{lemma}\label{lem:F4-three-isolated-even-source-compact}
Retain Lemma~\ref{lem:F4-three-isolated-defect-compact} and suppose $q\equiv1\pmod3$ has even field degree. The stated marked field lift centralizes $D$ and gives the specified inertia and common extension of the actual canonical source, including the order-$4$ inversion cases.
\end{lemma}
\begin{proof}
Assume $q$ is odd, $q\equiv1\pmod3$ and $f=2^ah$ with $a\ge1$ and $h$ odd. For the aligned order-$4$ head also assume $q\equiv1\pmod4$. The eligible colours and degree-prime-to-$3$ labels are in the ordinary toral Harish--Chandra series. The based field-crossed correspondence of \cite[Proposition 7.271]{GMdraft} supplies their ordinary and mixed comparison on the full field inertia. It uses the same torus weights and quotient components on both sides, $q\equiv1\pmod3$ makes $\sqrt q$ fixed by $\mathcal H_3$. The block comparison requires the additional source argument below.

Let $q_0=p^h$, and choose $\epsilon_0\in\{\pm1\}$ with $q_0\equiv\epsilon_0\pmod3$. Lifting the exponent gives $v_3(q-1)=v_3(q_0-\epsilon_0)=r$ and $q_0\equiv\epsilon_0\pmod{3^r}$. In the marked split Tits model choose $D=Q\rtimes P_3$, where $P_3$ is a $3$-subgroup mapping onto a Sylow $3$-subgroup of $W_s$. The Tits kernel is a $2$-group, so $|P_3|=3$. The chosen Tits representatives are fixed by the field automorphisms. Put $b_0=0$ if $\epsilon_0=1$ and $b_0=1$ if $\epsilon_0=-1$, and define $\alpha=n_0^{b_0}F_{q_0}$. Here $n_0^2=1$ and $n_0$ commutes with the chosen Tits generators. Hence $\alpha^{2^a}=1$, its outer image generates the field $2$-layer, and it centralizes both $Q$ and $P_3$. Thus it centralizes the actual $D$.

The canonical source $\theta_D$ is the restriction of $\theta_s$ to the torus $C_X(D)$. For the two involution heads it is quadratic. For the aligned order-$4$ head it has order $4$. The action of $\alpha$ on this source is $\theta_D^\alpha=\theta_D^{\epsilon_0q_0}$. It fixes both quadratic sources. In the order-$4$ case it fixes $\theta_D$ when $p\equiv1,11\pmod{12}$ and inverts it when $p\equiv5,7\pmod{12}$. The actual centralizer-source inertia is accordingly generated over $C_X(D)$ by $\alpha$ in the first case and by $\alpha^2$ in the second. On this inertia, extending $\theta_D$ with value one on the displayed cyclic lift gives a common source extension. The other choices are common quotient twists. This identifies the source inertia, while its passage to global and local covers still uses Brauer-pair transport.
\end{proof}

\begin{lemma}\label{lem:F4-three-isolated-even-lower-compact}
Retain Lemma~\ref{lem:F4-three-isolated-even-source-compact}. On each indicated field subgroup $E_0$, the actual source pair and centralizer chain give the global and local block comparison with every colour and common quotient coefficient. In the specified order-$4$ inversion case the upper source orbit gives a unique matching cover.
\end{lemma}
\begin{proof}
First take a cyclic field $2$-subgroup $E_0$ that fixes $Q$ pointwise, preserves the split Borel $B=TU$ and fixes the torus character $\theta_s$ of order prime to $3$. Put $X_0=X\rtimes E_0$, $\widehat T=T\rtimes E_0$ and $\widehat B=B\rtimes E_0$. Then $C_{X_0}(Q)=\widehat T$ and $\widehat T=Q\times(T_{3'}\rtimes E_0)$. Let $\widehat\theta_s$ be the extension taking value one on $E_0$, and let $\widehat c$ be its block.

For the specified split $F_4$ coordinates, the order-$3$ torus elements represented by $2e_i/3$ generate $\Omega_1(Q)$. Their successive connected centralizers give the chain of derived types
\(F_4\longrightarrow B_3\longrightarrow B_2
 \longrightarrow A_1\longrightarrow1.\)
The field group fixes these elements and the intersections with $B$. The product realization of the field extension allows the generalized decomposition and Harish--Chandra restriction compatibility of \cite[Lemma 7.2]{RuhstorferSchaefferFryUnipotent} to be used along the chain.

Let $\widehat\chi$ be a constituent of $\operatorname{Ind}_{\widehat B}^{X_0}(\widehat\theta_s)$ and write $m=\langle{}^*R_{\widehat T}^{X_0}(\widehat\chi),\widehat\theta_s\rangle$. The torus weights in this restriction are Weyl conjugates of $\theta_s$, hence are trivial on $Q$. For a constituent selected above $\widehat\theta_s$ one has $m>0$. Since $\widehat T=Q\times H$ with $|H|$ prime to $3$,
\(\bigl\langle d^1\,{}^*R_{\widehat T}^{X_0}
 (\widehat\chi),\widehat\theta_s\bigr\rangle
 =\frac{m}{|Q|}\ne0.\)
At each element of the centralizer chain, the same restriction is $Q$-trivial. Generalized decomposition compatibility and adjunction give the corresponding nonzero pairing with torus induction in the centralizer. Induction up the chain, using Brauer's second main theorem and transitivity of Brauer pairs, places every such constituent in the unique block $\widehat B_s$ with the pair $(Q,\widehat c)$.

For any $\kappa\in\operatorname{Irr}(Q)$ extend $\kappa$ trivially across $T_{3'}\rtimes E_0$. It is one on $3$-regular elements, and ordinary induction gives
\(d^1\operatorname{Ind}_{\widehat B}^{X_0}
       (\widehat\theta_s\kappa)
  =d^1\operatorname{Ind}_{\widehat B}^{X_0}
       (\widehat\theta_s).\)
Both sides are Brauer restrictions of genuine characters. Since the right side is supported on $\widehat B_s$ and decomposition coefficients are nonnegative, every constituent on the left belongs to the same block. Locally, the block of $M\rtimes E_0$ determined by the same pair $(Q,\widehat c)$ induces to $\widehat B_s$. The based field-crossed correspondence fixes the torus weight idempotents and transports the same field component. It therefore pairs these constituents with the corresponding local extensions using the same source and quotient twist. The argument applies to each subgroup of $E_0$ and each common quotient coefficient.

If $p\equiv1\pmod3$, the pure field lift $F_{q_0}$ fixes $Q$. It also fixes the two quadratic heads and, for the order-$4$ head with $p\equiv1\pmod{12}$, its source. Thus $E_0$ can be the full field $2$-layer in these cases. In all remaining cases $E_0=\langle F_{q_0}^2\rangle$ satisfies the displayed hypotheses. This subgroup has index $2$ in the full field $2$-layer. If $a=1$ it is trivial.

For the order-$4$ head with $p\equiv5,7\pmod{12}$, put $E_2=\langle F_{q_0}\rangle$ and write $\widetilde X=X\rtimes E_2$, $\widetilde X_0=X\rtimes E_0$, with analogous groups for $M$. The actual centralizers of $Q$ are
\(C_{\widetilde X}(Q)=C_{\widetilde M}(Q)
    =T\langle\alpha\rangle,\;
 C_{\widetilde X_0}(Q)
    =T\langle\alpha^2\rangle.\)
The canonical torus character has order $4$ and $\theta_s^\alpha=\theta_s^{-1}\ne\theta_s$. Thus the lower source block has inertia exactly $T\langle\alpha^2\rangle$, and Fong--Reynolds correspondence gives a unique block over its two-element orbit. Since $Q$ is characteristic in $D$, Brauer-pair transport forces every upper block covering the selected lower global block to contain this same pair. The upper global cover is unique. The local cover is unique for the same reason and induces to it. The full based mixed comparison restricts to the field-subgroup comparison just constructed, including its quotient twists, so no independent sign adjustment is needed in this source-orbit case.
\end{proof}

\begin{lemma}\label{lem:F4-three-isolated-even-top-compact}
Retain Lemmas~\ref{lem:F4-three-isolated-even-source-compact} and \ref{lem:F4-three-isolated-even-lower-compact}. The stated rational top-layer correction, where needed, preserves the mixed pair and gives the remaining ordinary block identities with all common quotient coefficients.
\end{lemma}
\begin{proof}
For the remaining index-$2$ cases use the following top-layer correction. Let $X_0\triangleleft X_1$ have index $2$, let $Y_1\le X_1$ be the corresponding local group, with $X_1=XY_1$ and $X\le X_0$, and put $Y_0=Y_1\cap X_0$. Suppose the same genuine global and local extensions already give the full mixed comparison and their restrictions to $X_0,Y_0$ satisfy the stated block induction relation. Let $\nu$ be the nontrivial character of $X_1/X_0$, and let $B$ and $C$ be the blocks of the selected global and local extensions. Assume their induced upper blocks cover the same block of $X_0$, as by the lower comparison. Their upper covers differ by at most the quotient twist. For some $\varepsilon\in\{0,1\}$, one has $B=C^{X_1}\otimes\nu^\varepsilon$. Multiplying the local extension by $(\nu|_{Y_1})^\varepsilon$ makes its block induce to $B$. The correction is trivial on $Y_0$, takes values in $\{\pm1\}$, and is fixed by Galois and automorphism transport on the cyclic inertia quotient. Consequently it preserves the lower comparisons and the full mixed comparison. Tensor compatibility gives the equality for every common quotient coefficient.

For these positive-period even-inertia pairs, the field-crossed model is the characteristic-zero construction in \cite[Proposition 7.271 and its proof]{GMdraft}, applied to the principal-series labels selected by the displayed height-zero cut. The algebra comparison there is defined on all principal-series labels. Its prime-to-degree assertion is not used here. The actual toral sources and their classical labels are the ones in \cite[Proposition 9.13, Case 1]{Feitdraft} and \cite[Proposition 4.6 and Corollary 4.7]{RuhstorferEtAlTowardsPublished}. Thus the same source and field returns give the full mixed pair. The preceding calculation at $(Q,\widehat c)$ supplies its lower-layer block identity, and the rational top-layer sign supplies the remaining identity. The correction is made at the top of the actual cyclic inertia. No extension of a sign through a larger two-power quotient is required. The odd layers use the real-cover construction already given, so these are the ordinary block identities on that same pair.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:F4-isolated-three-construction}.
Lemmas~\ref{lem:F4-three-isolated-defect-compact}--\ref{lem:F4-three-isolated-even-top-compact} give the required relation on the torus normalizer for odd and even inertia.

The endpoint $M=N_X(T)$ in these three isolated-block constructions can likewise be refined without an additional character parametrization. Indeed, $Q=C_D([D,D])$ is characteristic in $D$, and $T=C_X(Q)$. Consequently every ambient actor normalizing $D$ normalizes $T$ and $M$. Moreover $N_X(D)\le M$, and $M/T\cong W(F_4)$ has order $2^7\cdot3^2$, so $M$ is solvable. The selected block of $M$ has the specified defect group $D$, as given by its torus source and the Sylow $3$-subgroup of $W_s$ above.

Proposition~\ref{prop:solvable-normalizer-refinement} supplies the relation from this block of $M$ to its Brauer correspondent in $N_M(D)=N_X(D)$, for the actual ambient $M N_A(D)$. Compose it with the global-to-$M$ relation on each height-zero character. The common middle character fixes the middle triple, and \cite[Lemma 1.6]{ChenHTriples} gives the composite block relation. All ordinary intermediate groups and common inverse-factor coefficients are covered by that relation. Since the block of $M$ already induces to $b$, transitivity of block induction gives precisely the Brauer correspondent of $b$ at $N_X(D)$. Thus the passage from the torus normalizer to the defect normalizer adds no further assumption in any of the three cases.
\end{proof}

\begin{proposition}\label{prop:G2-small-boundary-construction}
The boundary group $G_2(2)'\cong\mathrm{PSU}_3(3)$ and every central-character fibre of the universal cover $3.G_2(3)$ satisfy the inductive Alperin--McKay--Navarro condition at every prime.
\end{proposition}
\begin{proof}
For the boundary group $S=G_2(2)'\cong PSU_3(3)$, let $A=\operatorname{Aut}(S)=G_2(2)=S\rtimes 2$. The multiplier is trivial and $|S|=2^5\cdot3^3\cdot7$. The specified small-group McKay--Navarro pairing and its mixed extensions are taken on $S$, not on the nonsimple group $G_2(2)$.

The modular block data \cite{ModularAtlas} give a unique positive-defect block in both $S$ and $A$ at $p=2,3,7$. In $S$ the defects are respectively $5,3,1$. In $A$ they are $6,3,1$. With $P\in\operatorname{Syl}_p(S)$, $\Gamma=N_A(P)$, and the specified $\Gamma$-stable local group $M\ge N_S(P)$, Brauer correspondence makes $B_0(M)$ the unique full-defect local block. Thus the given $p'$-degree pairing is the principal height-zero pairing.

For $p=3,7$, the subgroup $P$ is also Sylow in $A$. The cyclic outer quotient and uniqueness of the full-defect blocks give the intermediate block relations on the same extensions and common quotient twists. For $p=2$, the outer and local quotients are $2$-groups, so the principal covers are unique. If $Q_2\in\operatorname{Syl}_2(M\Gamma)$, then $Q_2$ is Sylow in $A$ and can be chosen with $Q_2\cap S=P$. Thus $C_A(Q_2)\le N_A(P)\le M\Gamma$, and the local principal block induces to the global one. The specified block-butterfly transport retains the original mixed pair in the full semidirect ambient.

\label{sec:G2-three-cover}
Now take $S=G_2(3)$, $U=3.S$ and $Z=Z(U)\cong C_3$. The order of $S$ is $2^6\cdot3^6\cdot7\cdot13$ and $\operatorname{Aut}(S)=S\rtimes 2$. Use the center-character preserving McKay--Navarro system for the exceptional multiplier \cite[Lemma 4.1(2)]{RuhstorferSchaefferFryIsaacsNavarro}, and establish its block comparisons on the same central fibres as follows.

The outer involution inverts $Z$ and exchanges its two nontrivial characters \cite[Proposition 36]{CravenG2Center}. For $p=2,7,13$, the stated block data give one full-defect block above each nontrivial $\lambda\in\operatorname{Irr}(Z)$. For $p=7,13$, the actual Sylow normalizers are $3\times(7\rtimes 6)$ and $3\times(13\rtimes 6)$, so $C_U(P)=Z\times P$ and uniqueness follows from the Brauer-pair label $\lambda$. For $p=2$ the same conclusion is read from the specified modular block table \cite{ModularAtlas,CTblLibJ4}. The local block above a fixed central line is the corresponding unique full-defect block.

Ordinary outer inertia is trivial on a fixed nontrivial $\lambda$, but mixed inertia must still be retained at $p=2$. An element of $\mathcal H_2$ can invert cubic roots, so its combination with the outer involution can stabilize $\lambda$. At $p=7,13$ the relevant Galois action fixes cubic roots. On a fixed central fiber, take the given base representations with the same scalar $\lambda$ and factor sets one. The actual block uniqueness gives their base block relation. In the specified block-butterfly construction use the same section and a common centralizer scalar map $\mu(cz)=\mu(c)\lambda(z)$. For a mixed actor use the relation $\lambda^{a\sigma}=\lambda$. The two scalar ratios then agree even when $\lambda^\sigma\ne\lambda$. The outer involution transports this construction to the other nontrivial central fiber.

On the trivial central line the quotient is $S$. For $p=2$, the outer quotient is a $2$-group and the principal cover is unique. For $p=13$, the stated tables give unique positive-defect blocks in both $S$ and $A$, so the full-defect argument applies. For $p=3$, a character of degree prime to $3$ of the perfect group $U$ kills $Z$. If a central element acted by a nontrivial cubic scalar, its determinant on a representation of degree prime to $3$ would be nontrivial. The remaining nonprincipal block has central defect and uses the identity local case. The stated $S$ and $A$ block data give the principal positive-defect block on the quotient.

At $p=7$, the group $A$ has two full-defect blocks, so uniqueness of the outer full-defect block is not used. The specified subgroup $H\cong(PSL_2(8)\rtimes 3)\times C_2$ contains an outer involution $x$ in its second factor. Choose $P\in\operatorname{Syl}_7(H')$ in the first factor. Then $x$ centralizes $P$ and $A=S\langle x\rangle=S C_A(P)$. For the specified local $M$ put $L=M N_A(P)$. The same lift gives $L=M C_L(P)$. Principal Dade restriction provides unique principal extensions of both members of the base pair to $A$ and $L$. Principal-block stability and uniqueness make these choices natural under the mixed stabilizer. Brauer's third main theorem matches their principal blocks, and all other characters above them are given by the same quotient-line twists on the two sides.

These small-group and covering constructions use the stated McKay--Navarro systems, modular block data and same-pair block-butterfly transport. They do not replace the latter by a separately chosen ordinary blockwise correspondence.
\end{proof}

\begin{proposition}\label{prop:G2-four-cover-construction}
Every block of the universal cover $2.G_2(4)$ admits the height-zero correspondence and ordinary and mixed block comparisons required for the inductive Alperin--McKay--Navarro condition. The construction includes both full-defect central fibres and the smaller cyclic blocks.
\end{proposition}
\begin{lemma}\label{lem:G2-four-cover-full-compact}
Let $U=2.G_2(4)$ with its stated outer extension. The full-defect central fibres at $p=3,5,13$ and the two-block cases have the stated height-zero correspondences and ordinary and mixed block comparisons, retaining their central characters.
\end{lemma}
\begin{proof}
\label{sec:G2-four-cover}
For the exceptional double cover let $S=G_2(4)$, $U=2.S$ and $Z=Z(U)\cong C_2$. Write $\widehat U=2.G_2(4).2$ for the specified outer extension. The group $U$ has order $2^{13}\cdot3^3\cdot5^2\cdot7\cdot13$, and the outer involution fixes $Z$. Use the same center-character preserving McKay--Navarro system for this exceptional multiplier \cite[Lemma 4.1(2)]{RuhstorferSchaefferFryIsaacsNavarro}.

For $p=3,5,13$, the specified block tables \cite{ModularAtlas} give one full-defect block of $U$ above each $\lambda\in\operatorname{Irr}(Z)$. Their defects are $3,2,1$, respectively. Brauer correspondence gives the same uniqueness for the corresponding $\lambda$-blocks of the chosen $\Gamma$-stable local group $M\ge N_U(P)$, where $P\in\operatorname{Syl}_p(U)$. The original pairing preserves $\lambda$, so it matches these full-defect blocks.

For $p=5,13$, and for $p=3$ on the nontrivial central line, the tables also give a unique full-defect upper block above the chosen line. The ordinary outer quotient is $C_2$ and is prime to $p$. Extensions and their common quotient twists retain $p'$-degree and the same central character, so the unique upper global and local blocks match by Brauer correspondence. The common central scalar and specified block-butterfly transport are retained in passing to the full semidirect ambient.

For $p=3$ on the trivial central line, the relevant quotient is $S$. The standard field involution $F_2$ fixes $G_2(2)$, whose $3$-part is also $3^3$. Choose $P$ in that fixed subgroup. Then
\(A=S C_A(P),\;
 L=M C_L(P),
 \; A=\operatorname{Aut}(S),\
 L=M N_A(P).\)
Principal Dade restriction gives unique principal extensions of the matched global and local characters. Their uniqueness gives the same mixed normalization, and common $C_2$-quotient twists transport the principal block relation to the other upper choices. Thus the two upper full-defect covers visible in the table are not identified with one another.

At $p=2$, the two blocks of $U$ have defects $13$ and $1$. After the central $2$-quotient they correspond to the principal block and the Steinberg defect-zero block of $S$. As $U$ is perfect, an odd-degree character has trivial central action. A central involution acting as $-I$ would give determinant $-1$. The specified local inflation pairing therefore descends to $S$. The outer quotient is a $2$-group and the principal cover is unique. The central-defect block uses the central quotient convention. At $p=13$, each central fiber has a single positive-defect block, so the full-defect construction above also covers the positive-defect case.
\end{proof}

\begin{lemma}\label{lem:G2-four-cover-cyclic-base-compact}
Retain Lemma~\ref{lem:G2-four-cover-full-compact}. The stated smaller cyclic blocks at $p=3,5,7$ have joint-equivariant rooted Dade--Green base pairings. The outer-moved blocks and the indicated two-cover blocks satisfy the stated ordinary and mixed comparisons.
\end{lemma}
\begin{proof}
The remaining positive-defect sources in the tables at $p=3,5,7$ have cyclic defect $C_3,C_5,C_7$, respectively. At $p=7$ the actual normalizer is $(7\rtimes 3\times3)\rtimes 4$, so a central character alone does not select its block. Use the same rooted Dade--Green construction on each base block and its Brauer correspondent \cite[Theorem 3.4]{NavarroGalois2004} and \cite[Proposition 5.1]{KoshitaniSpathCyclicDefect}. For an exceptional pair, carry the same defect-character orbit and the same root-restoring normalizer element on both sides. Group and Galois twists commute with the Green, induction and restriction operations in this specified construction.

When the exceptional multiplicity is one, the table degrees give a joint-stable root. The unique maximum degree is $3^2\cdot5\cdot7\cdot13$ in the four moved $3$-blocks, and $2^2\cdot3^2\cdot7\cdot13$, $2^4\cdot3^2\cdot5^2$, $2^6\cdot3^2\cdot13$ in the other three indicated $3$-blocks. For the two multiplicity-one $7$-blocks it is $2^{12}$. Automorphisms and Galois action preserve degree, so these roots are transported along block orbits. This fixes the marking used by the common Dade--Green construction.

Four of the cyclic $3$-blocks are exchanged in two pairs by the outer involution. Their ordinary outer inertia is trivial. The common base pair and its central scalar are transported through the specified block-butterfly construction, including any mixed actor which combines the outer involution with Galois action.

For a stable cyclic block with two covers in an index-$2$ extension, let $b$ be the base block of $N\triangleleft J$ and write $\varepsilon$ for the nontrivial line of $J/N$. Twisting by $\varepsilon$ exchanges the two covers. A noninvariant base character would induce to an $\varepsilon$-fixed character, whose block would also be fixed, a contradiction. Thus every base character is invariant and its two extensions lie in the two different covers. The same statement holds for the Brauer correspondent in the actual defect normalizer.

Given the joint-equivariant base pair, choose an extension on one side and use its block to select the unique extension in the Harris--Kn\"orr-corresponding cover on the other. If a mixed actor changes the first extension by $\varepsilon^{s}$, block transport and uniqueness change the second by the same line. The other extension follows by the common twist. This applies to the faithful $3$-block and the trivial-central-line $7$-block with two upper covers in the stated tables.
\end{proof}

\begin{lemma}\label{lem:G2-four-cover-cyclic-six-compact}
Retain Lemma~\ref{lem:G2-four-cover-cyclic-base-compact}. For the six stated single-cover cyclic blocks with outer-exchanged exceptional pairs, the rooted-tree and Green-lift construction matches the actual upper extensions and their mixed transport, with the stated table labels.
\end{lemma}
\begin{proof}
For the remaining single-cover cyclic blocks, use the rooted Brauer tree and the same Green construction to match the individual extensions. Let $b$ be such a block of $U$, with defect $D=C_p$, and let $b'$ be its correspondent in $M=N_U(D)$. If the exceptional multiplicity is two, take the exceptional vertex as root. If it is one, take the specified joint-stable ordinary vertex as root. For a nonroot ordinary vertex $\chi$, let $r_b(\chi)$ be the first edge on its path toward the root. This identifies the nonroot vertices with the irreducible Brauer characters.

Let $\operatorname{IBr}(b)\xrightarrow{\Pi_b}\operatorname{IBr}(b')$ be the map given by the head of the Green correspondent \cite[Lemma 4.1]{KoshitaniSpathCyclicDefect}. Since $D\triangleleft M$, each Brauer character of $b'$ has the specified unique ordinary lift $l_D$ with $D$ in its kernel. Define the nonroot part of the base pairing by $\Omega_b(\chi)=l_D(\Pi_b(r_b(\chi)))$. For multiplicity two, pair the exceptional characters by their common Dade root parameters. For multiplicity one, send the root to the remaining local character. The root and tree adjacency are preserved by the joint actors, and the stated Green and lift operations commute with their transport. The central line is the same on both sides. In particular this definition does not identify nonexceptional characters merely by $p$-rationality.

There are six single-cover blocks in which the base exceptional pair is exchanged by the outer involution. Its induction is the upper root $\rho$. For each nonroot base character $\chi$ and either extension $\widehat\chi$, the specified decomposition rows \cite{ModularAtlas} give $r_B(\widehat\chi)|_U=r_b(\chi)$, where $B$ is the unique upper cover. If $B'$ is its correspondent in $N_{\widehat U}(D)$, define $\widehat\psi=l_D(\Pi_B(r_B(\widehat\chi)))$. The stated Green restriction compatibility \cite[Lemma 4.4(b)]{KoshitaniSpathCyclicDefect} and uniqueness of the $D$-kernel lift give $\widehat\psi|_M=\Omega_b(\chi)$. The root, Green map and lift also commute with the common upper quotient sign. Hence, if a mixed actor sends $\widehat\chi$ to $\widehat\chi\,\varepsilon^{s}$, it sends $\widehat\psi$ to $\widehat\psi(\varepsilon|_{N_{\widehat U}(D)})^{s}$. The base exceptional pair is outer-moved and uses its actual smaller ordinary inertia.

The rooted-tree data use block labels from the cited tables. For $p=3$, the block $B_7$ has an exceptional pair of degree $3^2\cdot5^2\cdot13$ and an upper root of degree $2\cdot3^2\cdot5^2\cdot13$. Both upper edges restrict to the unique base Brauer character. For $p=5$, the two paths are
\(5\cdot13-2^6\cdot5\cdot13-(3^2\cdot5\cdot7\cdot13\text{ pair}),\)
\(3\cdot5\cdot7\cdot13-2^2\cdot3\cdot5\cdot7\cdot13
 -(3^2\cdot5\cdot7\cdot13\text{ pair}).\)
Both have upper root degree $2\cdot3^2\cdot5\cdot7\cdot13$, and the upper branches retain the same edge order toward that root. The remaining $5$-block has an exceptional pair of degree $2^2\cdot5\cdot7\cdot13$ as root and leaves of degrees $2^4\cdot5\cdot7$ and $2^2\cdot3^2\cdot5\cdot7$. Its upper root has degree $2^3\cdot5\cdot7\cdot13$. For $p=7$, the two base trees are
\(5\cdot13-2^2\cdot5^2\cdot13-2^6\cdot5\cdot13
 -(3^2\cdot5^2\cdot13\text{ pair}),\)
\(2^2\cdot3-(2^2\cdot3\cdot5^2\cdot13\text{ pair})
 -2^6\cdot3^2\cdot13-2^4\cdot3^2\cdot5^2,\)
with upper root degrees $2\cdot3^2\cdot5^2\cdot13$ and $2^3\cdot3\cdot5^2\cdot13$, respectively. In each case the decomposition rows identify the edge toward the upper root with the displayed base edge on restriction. No arbitrary numbering of the two extensions is used.
\end{proof}

\begin{lemma}\label{lem:G2-four-cover-cyclic-three-compact}
Retain Lemma~\ref{lem:G2-four-cover-cyclic-base-compact}. For the other three stated single-cover cyclic blocks, the common Dade root parameters pair the two exceptional upper extensions and give matching block inductions and mixed comparisons on the actual upper covers.
\end{lemma}
\begin{proof}
For the other three single-cover blocks, the base inertial-index and multiplicity data are $(2,1)$, $(2,1)$ at $p=3$ and $(6,1)$ at $p=7$. Their unique outer-fixed root characters have degrees $2^4\cdot3^2\cdot5^2$, $2^6\cdot3^2\cdot13$ and $2^{12}$, respectively. The remaining base vertices and their Brauer edges are exchanged in pairs by the outer involution. The corresponding local root character is likewise the unique outer-fixed one.

The upper cover has data $(1,2)$, $(1,2)$ and $(3,2)$. Its exceptional pair consists of the two extensions of the fixed base root. Indeed, here $|D|=p$ and the base inertial index is $p-1$, so the nontrivial $D$-parameters form one orbit and the base characters are $p$-rational. The induced characters from the moved base vertices are still $p$-rational and account for the upper nonexceptional vertices. The upper exceptional pair has nontrivial $p$-cyclotomic action, leaving the two extensions of the fixed root as that pair. The local argument is identical.

Pair these two exceptional extensions using the same Dade root-parameter map on the upper global and local blocks. It restricts to the fixed base pair and commutes with the joint actors. The quotient sign swaps both two-element extension sets, so the two mixed comparison functions agree. The other base vertices have smaller ordinary inertia and use the preceding base transport.

In all nine cases the actual upper cover is unique and the Harris--Kn\"orr correspondent is the specified local upper cover. The constructed extensions therefore have matching block inductions. The ordinary outer quotient has order at most $2$, and the common sign twist covers the remaining upper choice. Pull back the two representations along the same section, with their common central scalar, and apply \cite[Lemma 1.10]{ChenReduction}. This carries the block identity and mixed comparison to the full semidirect ambient.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:G2-four-cover-construction}.
Lemma~\ref{lem:G2-four-cover-full-compact} treats the full-defect and two-block cases. Lemmas~\ref{lem:G2-four-cover-cyclic-base-compact}--\ref{lem:G2-four-cover-cyclic-three-compact} treat the remaining cyclic blocks and their upper covers.
\end{proof}

\begin{proposition}\label{prop:F4-two-cover-construction}
Every central-character fibre of $2.F_4(2)$ satisfies the inductive Alperin--McKay--Navarro condition. The constructions include the full-defect blocks, the smaller cyclic blocks, and the four $3$-blocks of defect $C_3^2$.
\end{proposition}
\begin{lemma}\label{lem:F4-two-cover-full-compact}
Let $U=2.F_4(2)$ with its specified outer extension. The stated full-defect blocks on both central fibres, and the defining-characteristic two-block cases, have the required ordinary and mixed block comparisons on the given center-preserving pair.
\end{lemma}
\begin{proof}
For the exceptional cover of $F_4(2)$, put $S=F_4(2)$, $U=2.S$, $Z=Z(U)\cong C_2$, and let $\widehat U=2.F_4(2).2$ be the specified outer extension. Thus $|U|=2^{25}\cdot3^6\cdot5^2\cdot7^2\cdot13\cdot17$ and $\widehat U/U\cong C_2$. Use the center-character preserving McKay--Navarro pairing for this exceptional multiplier \cite[Lemma 4.1(2)]{RuhstorferSchaefferFryIsaacsNavarro} and retain its actual joint action.

For each odd $p\in\{3,5,7,13,17\}$ and each $\lambda\in\operatorname{Irr}(Z)$, the specified block tables \cite{ModularAtlas} give a unique full-defect block $B_\lambda$ above $\lambda$. The respective defect exponents are $6,2,2,1,1$. With $P\in\operatorname{Syl}_p(U)$, Brauer correspondence gives the unique corresponding full-defect $\lambda$-block $b_\lambda$ in the specified local subgroup $M\ge N_U(P)$. Both central lines are rational and fixed by automorphisms, so the given base pairing matches these blocks.

Let $J$ be the actual ordinary inertia of a selected character. Its quotient over $U$ is trivial or $C_2$. If the selected base block has one upper cover, the Harris--Kn\"orr corresponding local cover is also unique. The given pair of extensions is then block-compatible without changing its mixed functions. If it has two upper covers, the quotient sign interchanges them. As in the double-cover argument above, each invariant base character has one extension in each cover. Select the local extension in the Harris--Kn\"orr cover corresponding to the chosen global extension. Transport of the covers and uniqueness force the same quotient sign on both mixed comparison functions. This argument does not require the defect group to be cyclic. The common central scalar and stated block-butterfly transport give all intermediate relations in the semidirect ambient.

For $p=13,17$ the Sylow subgroup has prime order, so the preceding full-defect fibers include every positive-defect block. At $p=2$ the two blocks of $U$ have defects $25$ and $1$. The central $2$-quotient has the principal and Steinberg defect-zero blocks \cite{SambaleExceptionalMultipliers}. Since $U$ is perfect, its odd-degree characters kill $Z$ by the determinant argument above. The specified local inflation and unique $2$-group principal cover give the defining-characteristic comparison, central defect uses the central quotient convention.
\end{proof}

\begin{lemma}\label{lem:F4-two-cover-cyclic-compact}
Retain Lemma~\ref{lem:F4-two-cover-full-compact}. The stated smaller cyclic blocks at $p=3,5,7$ have the required joint-equivariant rooted-tree pairings and intermediate block comparisons, including the two stable five-blocks and their upper exceptional pairs.
\end{lemma}
\begin{proof}
The remaining smaller cyclic blocks occur at $p=3,5,7$. The specified tables give $|D|=p$, inertial index $p-1$ and exceptional multiplicity one. For eighteen of these blocks the outer involution moves the entire block in pairs. Their unique minimum-degree characters give joint-stable tree roots. The minimum degrees are $3^5\cdot5^2\cdot13\cdot17$ and $2^2\cdot3^5\cdot7\cdot13\cdot17$ for the two $3$-block pairs, $5\cdot13\cdot17$, $3\cdot5\cdot7\cdot13\cdot17$, $3\cdot5\cdot7^2\cdot13\cdot17$, $2^2\cdot5\cdot7\cdot17$ and $2^3\cdot3^4\cdot5\cdot17$ for the five $5$-block pairs, and $3\cdot5\cdot7\cdot13\cdot17$ and $2^2\cdot5\cdot7\cdot17$ for the two $7$-block pairs. These are the static block data, with the same degree on the two members of each outer orbit.

Use the rooted-tree, Green-head and local $D$-kernel lift construction already described for cyclic blocks. The specified root is stable under every joint block stabilizer, and the same Green operation and defect parameter are used on both sides. Since an outer involution moves the whole block, the ordinary outer inertia of each of its characters is trivial. A possible outer--Galois mixed stabilizer is retained through the common central scalar and block-butterfly transport.

The two remaining stable $5$-blocks have base $(e,m)=(4,1)$. In the cited ordinary data, their unique outer-fixed characters have degrees $2^9\cdot5\cdot13\cdot17$ and $2^{13}\cdot5\cdot13\cdot17$, respectively. Take these as the joint-stable roots. The other four characters of each block form two outer pairs. An induced character from a moved pair is fixed by the quotient sign. Therefore the stable base block cannot have two upper covers, since the sign would interchange them. Its unique cover has four ordinary characters, namely two inductions and the two extensions of the root. The cyclic-block count gives upper $(e,m)=(2,2)$.

The base characters are $p$-rational because $|D|=p$ and $e=p-1$. Their two inductions remain $p$-rational, whereas the upper exceptional pair has nontrivial $p$-cyclotomic action. Thus the upper exceptional characters are exactly the two extensions of the root, on both the global and local sides. Pair them by the same Dade root parameter. The quotient sign swaps the two extensions on each side, and the joint naturality of that parameter matches the mixed comparison functions. The moved base vertices use their smaller ordinary inertia. Unique upper cover, common quotient twists and the specified block-butterfly transport supply the intermediate-block relations.
\end{proof}

\begin{lemma}\label{lem:F4-two-cover-ranktwo-local-compact}
For the four specified three-blocks of $U$ with defect $D\cong C_3^2$, the actual defect normalizer and its four local source blocks have the stated direct-product description. Their nine characters in each local block are $\mathcal H_3$-fixed.
\end{lemma}
\begin{proof}
At $p=3$, four further blocks have defect exponent two and $(k,l)=(9,5)$. A cyclic group of order $3^2$ cannot have the listed number of Brauer characters, so their defect group is $C_3^2$. Two lie on the trivial central line and two on the faithful line. The faithful blocks are exchanged by the outer involution. Retain their actual local sources and upper extensions below.

Let $D\cong C_3^2$ be the specified defect subgroup and $M=N_U(D)$. The full normalizer data \cite[Tables 21 and 26]{AnHissLubeckF4} give
\[
 C_S(D)=D\times S_6,\;
 N_S(D)/C_S(D)\cong D_8,\;
 M/D\cong C_2\times D_8\times S_6.
\]
The $S_6$ factor in the last quotient is retained. The conjugation image of $M/D$ on $D$ is $D_8$. The $A_6$ subgroup of the $S_6$ factor has trivial image in this solvable group. The remaining central factors centralize the image of the $D_8$ factor, so that factor maps isomorphically to $D_8$. After the corresponding central adjustment, the action kernel is $C_2\times S_6$.

Let $L$ be the inverse image of the $S_6$ centralizer factor. The central cover has order prime to $|D|$, and the specified quotient gives
\(C_U(D)=D\times L,\;
 L\cong C_2\times S_6.\)
The subgroup $L=O^3(C_U(D))$ is normal in $M$. In $M/L$, the subgroup $D$ is a normal Hall $3$-subgroup with quotient $D_8$. Schur--Zassenhaus and the displayed quotient give
\(M\cong(D\rtimes D_8)\times C_2\times S_6,
 \; D\rtimes D_8\cong S_3\wr C_2.\)
This is the actual normalizer model used below, rather than only its inertial quotient.

The two $3$-defect-zero characters of $S_6$ have degree $3^2$ and labels $(4,2)$ and $(2,2,1,1)$. Write them as $\theta_+,\theta_-$. For each central character $\lambda\in\operatorname{Irr}(C_2)$, the four local blocks with defect $D$ are
\(b_{\lambda,\eta}
  =B_0(S_3\wr C_2)\otimes
       \lambda\otimes\{\theta_\eta\},
 \; \eta\in\{+,-\}.\)
The irreducible representations of $S_3$ are rational. In the wreath product, different tensor factors are induced and equal factors use the two tensor-flip extensions. These constructions are rational. The nine characters of each displayed block therefore have degrees
\(\underbrace{3^2,3^2,3^2,3^2}_{4},
 \;2\cdot3^2,\;
 \underbrace{2^2\cdot3^2,2^2\cdot3^2,2^2\cdot3^2,2^2\cdot3^2}_{4}\)
and are all $\mathcal H_3$-fixed. Brauer correspondence, with its Galois transport, makes the four corresponding global blocks individually $\mathcal H_3$-stable.
\end{proof}

\begin{lemma}\label{lem:F4-two-cover-ranktwo-global-compact}
Retain Lemma~\ref{lem:F4-two-cover-ranktwo-local-compact}. The faithful central-line blocks admit the stated equivariant base pairings, while the base and upper characters for the trivial central-line blocks have the described $\mathcal H_3$ action.
\end{lemma}
\begin{proof}
On the faithful central line, the two global blocks are exchanged by the outer involution. Within each block the nine ordinary degrees are distinct \cite{ModularAtlas}. Therefore every $\mathcal H_3$-actor fixes its characters. Since $\mathcal H_3$ fixes each block while the outer involution exchanges them, no mixed actor with nontrivial outer component stabilizes one of these blocks. Choose a blockwise pairing of the nine global and nine local characters on one faithful fiber and transport it by the outer involution to the other. The pairing is jointly equivariant because $\mathcal H_3$ fixes both sets pointwise. The common nontrivial central character gives the same scalar on the two representations. The specified inner-only block-butterfly transport then uses this same pair.

For the two blocks on the trivial central line, work in $S=F_4(2)$ and $A=S.2$. The base decomposition matrices have distinct rows. Any Galois automorphism fixing all $3'$-roots fixes the $3$-regular restrictions and therefore fixes each ordinary character in these blocks. This gives $3$-rationality. The integral anchors $\chi_{30}$, $\chi_{42}$ and $\chi_{63}$ in the row-symmetry calculation below also fix the action of $\mathcal H_3$ on $3'$-roots, proving that the base characters are $\mathcal H_3$-fixed.

For the first block, the decomposition rows permit at most one simultaneous exchange of three pairs of ordinary characters. For the second, their five Brauer columns may be written $a,b,x,y,z$, and the nine row supports have the form
\[
 a,\ b,\ a+x,\ a+y,\ b+x,\ b+y,\
 x+z,\ y+z,\ a+b+x+y+z.
\]
Thus the degree-preserving action is determined by the two exchanges $a\leftrightarrow b$ and $x\leftrightarrow y$. The specified integral character-table rows give $\chi_{30}$ in the first block and $\chi_{42},\chi_{63}$ in the second as integer-valued anchors \cite{CTblLibJ4}. They fix the possible exchanges in these row patterns. Consequently the base characters of both blocks are $\mathcal H_3$-fixed.

The upper decomposition data \cite[Tables 4--5]{HissLubeckAutF42} then fix the upper $\mathcal H_3$ action. For the first block, the possible upper permutation is a simultaneous exchange of three pairs. The base character of degree $3^4\cdot17$ is rational and has odd degree. Among its two upper extensions, exactly one has trivial determinant, since tensoring by the outer sign changes the determinant by that sign. The unique determinant-one extension is Galois-fixed, so all three upper exchanges vanish. For the second block the two degree-$3^4\cdot7^2\cdot13\cdot17$ anchors are fixed. Their unique determinant-one extensions fix the relevant singleton rows, and the remaining row matching fixes the other upper characters. This uses only the indicated $\mathcal H_3$ action and does not require a value for the parameter in the displayed upper matrix.
\end{proof}

\begin{lemma}\label{lem:F4-two-cover-ranktwo-upper-compact}
Retain Lemmas~\ref{lem:F4-two-cover-ranktwo-local-compact} and \ref{lem:F4-two-cover-ranktwo-global-compact}. The actual local upper model gives $\mathcal H_3$-fixed upper source characters and matching orbit-compatible extensions, hence the required intermediate block and mixed comparisons on the four rank-two blocks.
\end{lemma}
\begin{proof}
For the local upper model, write $V=S_6$ and $H=D\rtimes D_8$. The ten-point action of $P\Gamma L_2(9)\cong\operatorname{Aut}(A_6)$ on $\mathbb P^1(\mathbb F_9)$, with its trivial constituent removed, gives a rational degree-$9$ character. Its restriction to $A_6$ is irreducible. Its restriction to $V$ is one of $\theta_+,\theta_-$. Tensoring by a line of $\operatorname{Aut}(A_6)/A_6$ which is nontrivial on $V/A_6$ gives a rational upper extension of the other.

Let $\widetilde M=N_A(D)$. The subgroup $V$ is characteristic in $M=H\times V$, so conjugation gives $\widetilde M\xrightarrow{\rho}\operatorname{Aut}(V)$. The two rational characters constructed above pull back to extensions of the two degree-$9$ sources. The specified upper inertial quotient is $SD_{16}$, and Schur--Zassenhaus gives $\widetilde M/V\cong D\rtimes SD_{16}$. No outer involution complement in $\widetilde M$ is assumed.

The seven irreducible characters of $SD_{16}$ have values in $\mathbb Q(\sqrt{-2})$, which is fixed by the $3$-power action on $3'$-roots. Its action on $\operatorname{Irr}(D)\setminus\{1\}$ is transitive with stabilizer $C_2$, producing two further degree-$8$ characters. Their values lie in $\mathbb Q(\zeta_3)$, and the stated $3$-rationality of the corresponding $(k,l,I)=(9,7,SD_{16})$ block \cite{SambaleSporadic} forces those values to be rational. Thus all nine characters of $D\rtimes SD_{16}$ are $\mathcal H_3$-fixed. Gallagher products with the two rational source extensions give the nine characters in each local upper source block, again all $\mathcal H_3$-fixed.

In each trivial-central-line base block, the outer action on both global and local sets has three fixed points and three two-element orbits. Choose one orbit-compatible base pairing. It is jointly equivariant because all characters on both sides are $\mathcal H_3$-fixed. For each fixed pair, choose corresponding upper extensions and pair their common outer sign twists. The upper characters on both sides are $\mathcal H_3$-fixed. A moved pair has only the inner ordinary inertia. The upper block on each side is unique, and the lower blocks are Brauer correspondents. Thus the specified same-pair block-butterfly transport gives the intermediate-block relations and mixed comparison. The identified local normalizer and character rows give the base pairing, uniqueness of the upper block fixes its block comparison, and \cite[Lemma 1.10]{ChenReduction} gives the required ambient transport.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:F4-two-cover-construction}.
Lemmas~\ref{lem:F4-two-cover-full-compact} and \ref{lem:F4-two-cover-cyclic-compact} treat the full-defect, defining-characteristic and smaller cyclic blocks. Lemmas~\ref{lem:F4-two-cover-ranktwo-local-compact}--\ref{lem:F4-two-cover-ranktwo-upper-compact} treat the four remaining rank-two three-blocks.
\end{proof}

\section{The case of the prime two}\label{sec:GF-two}
\begin{proposition}\label{prop:GF-principal-two-construction}
Let $X=G_2(q)$ or $F_4(q)$ with $q$ odd. The principal $2$-block admits a rational height-zero correspondence with its Sylow normalizer, and compatible ordinary extensions give every intermediate-block relation on the same mixed pair.
\end{proposition}
\begin{proof}
Let $X=G_2(q)$ or $F_4(q)$ in the centerless simple range, with $q=p^f$ odd, and first take the principal $2$-block $B_0(X)$. Write $f=2^a m$ with $m$ odd, and let $X_0=X(p^{2^a})$ be the standard subfield subgroup. For every fundamental degree $d$ of $X$, lifting the exponent through the odd extension degree $m$ gives
\(v_2\bigl(p^{fd}-1\bigr)
 =v_2\bigl(p^{2^a d}-1\bigr).\)
The group-order formulas therefore give $|X_0|_2=|X|_2$, so a Sylow $2$-subgroup of $X_0$ is also a Sylow $2$-subgroup of $X$.

The field outer group is cyclic of order $f$, except that for $G_2$ in characteristic $3$ the actual exceptional graph-field generator $\gamma$ satisfies $\gamma^2=F_3$ and has outer order $2f$. Its odd Hall subgroup fixes $X_0$ pointwise. The outer Sylow $2$-subgroup preserves $X_0$ and acts on its odd-sized set of Sylow $2$-subgroups, so it fixes one of them, say $P$. The full cyclic outer complement consequently normalizes this same $P$, including in the exceptional graph-field case.

The normalizer description of \cite[Theorem 2.3 and Corollary 2.4]{BroughRuhstorferMaxDefectTwo} has the form $N_X(P)=P\times K$, where $K$ is an odd-order subgroup of the relevant torus centralized by $P$. The longest Weyl element acts as inversion on the torus and has a representative in $P$. It therefore both fixes and inverts $K$, so $K=1$ and $N_X(P)=P$. Fix the ordinary-equivariant principal-block correspondence $\Irr_0(B_0(X))\xrightarrow{\kappa}\operatorname{Lin}(P)$ of \cite[Theorem 4.8]{BroughRuhstorferMaxDefectTwo}.
All odd-degree irreducible characters of $X$ are rational-valued by \cite[Proposition 8.1]{SchaefferFryGaloisQMinusOne}. The Galois--McKay correspondence of \cite[Corollaries 7.298 and 7.302]{GMdraft} sends the rational odd-degree labels to the local labels in this principal block. Hence every linear character of $P$ is fixed by the full coefficient action on $2$-power roots and is rational-valued, so $P/P'$ has exponent at most $2$. Thus every value of $\psi=\kappa(\chi)$ is $1$ or $-1$. The same $\kappa$ is used for both the ordinary and Galois actions. Rationality fixes both its global and local labels under $\mathcal H_2$, while the cited correspondence supplies ordinary equivariance.

Let $E_\chi$ be the stabilizer of $\chi$ in the chosen cyclic outer complement, and put $Y=X\rtimes E_\chi$ and $H=N_Y(P)=P\rtimes E_\chi$. Use the rational extension of the odd-degree character $\chi$ normalized by the square-on-odd-roots automorphism $\rho$ and the determinant condition described in the principal-$2$ construction above. The local extension is $\widehat\psi(u\alpha)=\psi(u)$ for $u\in P$ and $\alpha\in E_\chi$. The invariance of $\psi$ makes this a linear character of $H$. Both extensions are rational and genuine, and the ordinary and mixed comparison functions agree on this pair. An exceptional graph-field actor may permute the base labels. It acts through the same $\kappa$ and need not fix each label separately.

For an odd cyclic quotient layer $J$, the blocks covering a principal $2$-block form a torsor for a quotient of $\operatorname{Lin}(J)$. The automorphism $\rho$ fixes $2$-power roots and squares odd-order roots. Its affine action on this odd torsor has a unique fixed point. The principal covering block is $\rho$-fixed and is therefore that point. Hence the restrictions of the two rational extensions lie in the corresponding principal covers at every odd layer. A remaining $2$-group quotient has a unique cover of a stable block. Brauer induction identifies the principal local and global blocks, and the same quotient line is used for the other extension coefficients. The common quotient twists retain all coefficient spaces, and \cite[Lemma 1.10]{ChenReduction} transports this pair to the general implementing group.
\end{proof}

\begin{proposition}\label{prop:F4-nonprincipal-two-source}
Let $X=F_4(q)$ with $q$ odd. The nonprincipal unipotent $2$-blocks have defect zero. The isolated odd-order-head $2$-blocks are transported through their neutral classical models with the actual finite central fibres, defect normalizers and covering-block comparisons retained.
\end{proposition}
\begin{proof}
For $X=F_4(q)$, the remaining unipotent $2$-blocks are the two defect-zero blocks containing $F_4[\theta]$ and $F_4[\theta^2]$. They use the identity correspondence. By \cite[Section 5.2]{AnHissLubeckF4}, a nontrivial odd-order quasi-isolated parameter has order $3$ and occurs only when $3\nmid q$. Let $s$ be such a parameter, and choose $\delta\in\{\pm1\}$ with $q\equiv\delta\pmod3$. Its neutral centralizer has type $A_2^\delta A_2^\delta$, and the associated $2$-series is a single maximal-defect block $B$.

The finite-point structure matters here. With the notation of \cite[Proposition 4.14 and Remark 4.16]{AnHissLubeckF4}, the self-dual neutral group has the form
\(C=\bigl(\mathrm{SL}_3^\delta(q)\circ_3
          \mathrm{SL}_3^\delta(q)\bigr).3.\)
The quotient of order $3$ is represented by a diagonal element $x$ whose cube lies in the central product. An opposition element acts by inverse-transpose on each $A_2$ factor and inverts $x$. The source line $\widehat s$, the root character $\theta_s$ and the actual relation for $x^3$ are kept in the finite central fibre. In particular, the two factors are not replaced by an abstract direct product.

Choose $\epsilon\in\{\pm1\}$ with $q\equiv\epsilon\pmod4$, and put $n=(q-\epsilon)_2\ge4$. The neutral principal-$2$ systems on the two factors are combined through their common $3$-central fibre and the diagonal extension. With that specified fibre, their height-zero parameters are pairs of the factor parameters. If $\delta=\epsilon$, each factor has $2n$ labels, giving $4n^2$ pairs. If $\delta=-\epsilon$, each factor has four labels, giving $2^4$ pairs. The fibre used here is the one belonging to the principal block, an arbitrary choice among the three extensions across the diagonal quotient would not specify that block.

Let $P$ be the defect group in the neutral model and $D$ its toral Cabanes subgroup. The two factor contributions to $D$ are $C_n^2$ when $\delta=\epsilon$, and $C_{2n}$ when $\delta=-\epsilon$. In the latter case the two-cycle torus has cyclic $2$-part $C_{2n}$. The factorization of its order does not identify it with $C_n\times C_2$. The $3$-central gluing does not alter these $2$-parts. For the actual torus $T$ and root block $b_D$ the maximal-block Brauer construction of \cite[Lemmas 5.2 and 5.4 and Proposition 6.1]{RuhstorferAMPrimeTwo} gives
\[
 D\operatorname{char}P,\; C_X(D)=T,\;
 M=N_X(D)=N_X(T)\ge N_X(P),\;
 N_X(D,b_D)=N_C(T).
\]
The correspondence at $N_C(T)$ is transported to $M$ along the actual orbit of $b_D$ by Fong--Reynolds induction. Thus the cosets moving the root character are retained.

For the global-to-neutral step, take a maximally split torus $T_0$ of $C$ and the corresponding ordinary split Levi $L_0$ of $X$. When $\delta=1$, the group $L_0$ is a torus and the relative head is $A_2\times A_2$. When $\delta=-1$, the derived group of $L_0$ has type $A_1^2$, and the relative head has type $A_1^2$. The source construction uses the same semisimple line $\theta_s\theta_t$ for each $2$-colour $t$, and the same normalized relative Hecke basis on the global and neutral sides. The eligible relative labels are linear, so the two selected constituents have signed multiplicity one in the corresponding source inductions. The common source intertwiner and multiplicity determinant then supply the comparison on those constituents, with the actual finite central fibre kept on both sides.

For a Galois actor, the odd-order parameter $s$ and the $2$-colour $t$ are transported by their respective power actions. In particular, the action on $2$-power roots is kept as an arbitrary odd power. If the actor inverts $s$, the same opposition operator returns the source in both ambient groups, including its action on $x$ and on the two $A_2$ factors. The two neutral type-$A$ systems, with their specified central fibre, then connect the common neutral model to the actual root normalizer.

Finally, let $J$ be the odd Hall subgroup of the ordinary field inertia. In the marked torus model its action on $D$ has $2$-power order, and the same is true for the induced action on the relative Weyl quotient. After the common source return has been absorbed, the cocycle-kernel argument used for the maximal isolated blocks above makes the $J$-action on the finite relative group $R$ trivial. With the specified source extension and crossed-product identification, the local block has the common source factor and the factor $\mathcal O Rb_R\otimes\mathcal O J$. The $\operatorname{Lin}(J)$ labels of its covers are compared globally through the same maximal Brauer pair and the Harris--Kn\"orr correspondence. The resulting difference line is corrected on the cyclic odd quotient, restricted to its sublayers, and combined with the unique covering step on the remaining $2$-group quotient. The type-$A$ source and its Hecke model fix the source factor on both sides of this crossed product. Matching the same maximal Brauer pair fixes the covering-block torsor, and its canonical difference line is corrected on the full odd quotient. Lemma~\ref{lem:common-dade-error} then gives all intermediate-block identities on this same pair.
\end{proof}

\begin{proposition}\label{prop:F4-cubic-two}
Let $X=F_4(q)$, with $q$ odd and $3\nmid q$, and let $s$ be a quasi-isolated parameter of order $3$. The block $\mathcal E_2(X,s)$ satisfies the inductive Alperin--McKay--Navarro condition at $2$.
\end{proposition}
\begin{proof}
Use the block and Brauer-pair data of \cite[Section 5.2, Proposition 4.14 and Remark 4.16]{AnHissLubeckF4}, with the actual central fibre and coloured torus source retained as above. The two type-$A$ systems give the height-zero labels $(a_1,\xi_1\mid a_2,\xi_2)$, with $4n^2$ labels in the matched-sign case and $2^4$ otherwise. The same labels on the root inertia, followed by Fong--Reynolds induction, give their partners at $M=N_X(D)$. The parameter action is $(a_1,a_2)\mapsto(a_1^{bu},a_2^{bu})$, where $\sigma(\zeta_3)=\zeta_3^b$ and $u$ is its exponent on two-power roots. Opposition preserves the relative labels, so both bottom characters are real.

On odd field inertia use their unique real extensions. On even inertia, $q$ is a square and the torus is split. Apply the crossed principal-series construction in the proof of \cite[Proposition 7.271]{GMdraft}. Its characteristic-zero algebra comparison applies here because $\sqrt q\in\mathbb Q$. The weight-dependent Tits signs and all specialization coefficients are fixed by $\mathcal H_2$. This uses the construction on the selected principal-series labels, not the odd-prime degree assertion of that proposition. The local relative characters are tensor products of trivial or sign labels of $S_3$ or $S_2$. In the rational Tits basis, the source-restoring operator $v=z^e\phi$ has $v^r=1$ for the even inertia order $r$, assign it the value one. The resulting local extension is real, and the cited crossed comparison transfers it to a real global extension with the same factors, quotient twists and mixed functions.

The covering-block argument already given above now applies to this pair. On every odd inertia subgroup, the real extensions select the unique real covering blocks, which correspond at the actual maximal Brauer pair. Every remaining two-group quotient has a unique cover. Common quotient twists give all intermediate coefficients. Thus the constructed global-to-$M$ pair satisfies the block relation.

Finally, $D\operatorname{char}P$ gives $N_X(P)\le M$ and invariance of $M$ under the ambient normalizer of $P$. The quotient $M/T$ has order dividing $2^7\cdot3^2$, so $M$ is solvable. Proposition~\ref{prop:solvable-normalizer-refinement} composes the preceding relation with the one to $N_M(P)=N_X(P)$. The center and multiplier of $X$ are trivial in this range. This proves the required inductive condition.
\end{proof}

\begin{proposition}\label{prop:F4-quasi-isolated-two}
Let $X=F_4(q)$, with $q$ odd. Every quasi-isolated $2$-block of $X$ satisfies the inductive Alperin--McKay--Navarro condition at $2$.
\end{proposition}
\begin{proof}
The quasi-isolated odd-order parameters are the identity and, when $3\nmid q$, the order-three parameter, by \cite[Section 5.2]{AnHissLubeckF4}. The latter block is covered by Proposition~\ref{prop:F4-cubic-two}. For the identity parameter, the unipotent two-blocks are the principal block and the two defect-zero blocks specified above. The principal correspondence has actual endpoint $N_X(P)=P$ and rational extensions on both sides. Their restrictions to odd cyclic inertia lie in the principal covering blocks, while the remaining two-group quotient has a unique cover. Thus the principal construction gives the full mixed block relation. Each defect-zero block uses the identity pair at $N_X(1)=X$, and an actor moving the block transports that identity pair. These cases exhaust the quasi-isolated parameters and their two-blocks.
\end{proof}

\begin{proposition}\label{prop:F4-all-two}
For every odd prime power $q$, the group $F_4(q)$ satisfies
the inductive Alperin--McKay--Navarro condition at $2$.
\end{proposition}
\begin{proof}
Every two-block belongs to $\mathcal E_2(X,s)$ for an
odd-order semisimple parameter $s$. If $s$ is not
quasi-isolated, Proposition~\ref{prop:F4-proper-Levi}
applies to its whole block. Otherwise
Proposition~\ref{prop:F4-quasi-isolated-two} applies.
Both constructions use the actual defect normalizer and
retain the ordinary and mixed relations for every
intermediate coefficient. They therefore give the inductive
condition for every two-block of $X$.
\end{proof}

\begin{proposition}\label{prop:G2-isolated-three-at-two}
Let $X=G_2(q)$ with $q$ odd and $3\nmid q$. The isolated order-$3$ block $\mathcal E_2(X,s)$ admits a height-zero correspondence preserving the central character and the ordinary intermediate-block relations, with the same field and $\mathcal H_2$ comparisons.
\end{proposition}
\begin{lemma}\label{lem:G2-two-isolated-defect-compact}
Let $X=G_2(q)$ with $q$ odd and $3\nmid q$, and let $s$ be an isolated parameter of order $3$. The stated torus-root subgroup $A$ is characteristic in the defect group $P$, and $N_X(P)\leq N_X(A)=N_X(T)$. The torus isogeny preserves the two-primary data, while the order-$3$ source line remains part of the construction.
\end{lemma}
\begin{proof}
Now let $X=G_2(q)$ with $q$ odd and $3\nmid q$, and let $s$ be an isolated parameter of order $3$. Choose $\delta,\epsilon\in\{\pm1\}$ with $q\equiv\delta\pmod3$ and $q\equiv\epsilon\pmod4$, and put $n=(q-\epsilon)_2\ge4$. The block and Brauer-pair data in \cite[Lemma 6.13 and Table 9]{KessarMalleHeightZero}, together with the corresponding negative-period data, give the single block $B=\mathcal E_2(X,s)$ and a torus root $(T,\theta_s)$, where $\theta_s$ has order $3$. Set $A=T_2$. For the defect group $P$ in the root stabilizer,
\[
 C_X(A)=T,\; C_P(A)=A,\; P/A\cong C_2,
 \;
 A\cong\begin{cases}
 C_n^2,&\delta=\epsilon,\\
 C_{2n},&\delta=-\epsilon.
 \end{cases}
\]
The character $\theta_s$ is the torus source of this Brauer pair. It is retained even when the neutral unipotent label is written as $1$.

The subgroup $A$ is characteristic in $P$ in both cases. In the matched case the nontrivial Weyl element interchanges the two coordinates of $A$. A lift $u$ has $u^2=(c,c)$, and replacing it by $(c^{-1},1)u$ makes its square one. Thus $P\cong C_n\wr C_2$. If an abelian subgroup $H$ is not contained in $A$, then $H\cap A$ lies in the diagonal subgroup of order $n$. Consequently $|H|\le2n<n^2=|A|$. Hence $A$ is the unique abelian subgroup of order $n^2$.

In the opposite-sign case write $A=\langle a\rangle$ of order $2n$. The Weyl action is $a\mapsto a^{\delta q}$, with $\delta q\equiv n-1\pmod{2n}$. A lift can be chosen to have square one. Its square lies in $\langle a^n\rangle$, and replacing the lift $u$ by $au$ multiplies its square by $a^n$. Thus
\(P=\langle a,u\mid a^{2n}=u^2=1,\;
                         uau^{-1}=a^{n-1}\rangle.\)
Every element outside $A$ has order at most $4$, whereas $|A|=2n\ge8$. Hence $A$ is the unique cyclic subgroup of order $2n$. Since $A$ is the unique Sylow $2$-subgroup of $T$, the two cases give the actual endpoint $N_X(P)\le N_X(A)=N_X(T)=M$. The equality uses $C_X(A)=T$. The root stabilizer is $N_X(T,\theta_s)$. The orbit of $\theta_s$ is retained when passing from it to $M$.

The $3$-isogeny used in comparing the two torus models has kernel $Z$ of order $3$. On finite points its Lang sequence is
\(1\longrightarrow Z^F\longrightarrow T_{\rm sc}^F
 \longrightarrow T_{\rm ad}^F\longrightarrow H^1(F,Z)
 \longrightarrow1.\)
The kernel and cokernel are $3$-groups, so the map identifies the $2$-primary parts and their Weyl and power actions. It does not, however, preserve the order-$3$ source by pullback. A nontrivial character of $\mathrm{PGL}_3^\delta(q)/\mathrm{PSL}_3^\delta(q)$ pulls back trivially to $\mathrm{SL}_3^\delta(q)$. The ordered data $(\theta_s,\text{$2$-colour},\text{relative label})$ therefore remain part of the local construction. The distinction between the actual $A_2$ centralizer and its dual is described in \cite[Section 3.4]{AnHissLubeckF4}.
\end{proof}

\begin{lemma}\label{lem:G2-two-isolated-labels-compact}
Retain Lemma~\ref{lem:G2-two-isolated-defect-compact}. The described Jordan labels $(a,\xi)$ and local torus-source labels define a bijection $\Omega$ on height-zero sets, with matching field and $\mathcal H_2$ parameter actions and the actual order-$3$ source retained.
\end{lemma}
\begin{proof}
The Jordan degree formula gives the height-zero parameters as follows. Write $C=C_{X^*}(s)^F$. A character in $\mathcal E(X,st)$ has height zero precisely when the relevant centralizer index $\bigl(\lvert C\rvert/\lvert C_C(t)\rvert\bigr)$ is odd and its unipotent Jordan label has odd degree. The index condition permits $t$ to be chosen in the center of a Sylow $2$-subgroup of $C$. In the matched case take $t_a=\operatorname{diag}(a,a,a^{-2})$ with $a\in\mu_n$. In the opposite-sign case the allowed parameters are $a\in\{1,-1\}$. At $a=1$ the two eligible labels are the odd-degree unipotent labels of the $A_2$ centralizer. Its three unipotent degrees are $1$, $q(q+\delta)$ and $q^3$. At $a\ne1$ the centralizer has a rank-one factor and its two unipotent degrees are $1$ and $q$. Thus the labels can be written $(a,\xi)$ with $\xi\in\{1,\mathrm{St}\}$, giving $2n$ or four characters respectively.

In the specified torus-complement frame write $M=T\rtimes K$, with $K\cong D_{12}$ for the scalar torus and $K\cong C_2^2$ for the mixed torus. The stabilizer of $\theta_s$ in $M$ is $I=T\rtimes K_s$ of index $2$, where $K_s\cong S_3$ or $C_2$, respectively. The longest-element lift $z\in Z(K)$ inverts the torus and exchanges $\theta_s$ with $\theta_s^{-1}$. For each colour let $\lambda_a=\theta_s\theta_{t_a}$, extend it trivially over its stabilizer in $K_s$, multiply by the trivial or sign relative label, and induce to $M$. With the stated torus and block identifications, Clifford theory and Fong--Reynolds give the local characters $\psi_{a,\xi}$ and the fixed pairing $\chi_{a,\xi}\overset{\Omega}{\longmapsto}\psi_{a,\xi}$. The local source is the orbit of the actual order-$3$ line, not merely the image of the $2$-colour under the isogeny.

For $\sigma\in\mathcal H_2$, write $\sigma(\zeta_3)=\zeta_3^b$ with $b\in\{\pm1\}$ and let $u$ be its odd exponent on the relevant $2$-power roots. Galois--Jordan transport first sends $(s,t_a)$ to $(s^b,t_{a^u})$. If $b=-1$, the same longest-element return restores $s$ and inverts the colour, giving $(a,\xi)^\sigma=(a^{bu},\xi)$. The local source and its rational relative labels obey the same formula. In particular, the element that fixes $2$-power roots and squares odd-order roots acts by $a\mapsto a^{-1}$, complex conjugation has $b=u=-1$ and fixes these labels. This identifies the ordinary and Galois parameter actions on the same pairing.
\end{proof}

\begin{lemma}\label{lem:G2-two-isolated-extensions-compact}
Retain Lemma~\ref{lem:G2-two-isolated-labels-compact}. On the actual field inertia, the specified global and local extensions of the paired characters have the same mixed comparison, both for odd inertia and for the even-inertia split case.
\end{lemma}
\begin{proof}
Let $E_\chi$ be the field inertia of $\chi=\chi_{a,\xi}$, and set $Y=X\rtimes E_\chi$ and $H=N_Y(T)$. The equivariance of $\Omega$ identifies $H/M$ with $E_\chi$. If $|E_\chi|$ is odd, each real-valued invariant character on either side has a unique real extension to the corresponding cyclic overgroup. Indeed, if an extension $\alpha$ satisfies $\overline\alpha=\alpha\lambda$, with $\lambda$ a quotient line, then the unique line $\mu$ satisfying $\mu^2=\lambda$ makes $\alpha\mu$ real. Uniqueness follows because an odd-order linear group has no nontrivial real-valued element. This normalization is preserved by ordinary and Galois transport.

Suppose instead that $r=|E_\chi|$ is even. Then $f$ is even, $q$ is a square, $\delta=\epsilon=1$, and the relevant torus is split. In the specified complement frame, $K$ is fixed by the prime-field automorphism and $H=M\rtimes E_\chi$. Let $\phi=F_p^d$ generate $E_\chi$. The inertia condition sends $\lambda_a$ to $\lambda_a$ or $\lambda_a^{-1}$. Choose $e\in\{0,1\}$ accordingly and put $v=z^e\phi$. Then $v$ fixes $\lambda_a$, centralizes its relative stabilizer, and satisfies $v^r=1$. On $T\rtimes\langle K_{\lambda_a},v\rangle$ define a linear character by $\lambda_a$ on $T$, by the chosen trivial or sign label on $K_{\lambda_a}$, and by $1$ on $v$. Induction to $H$ gives an extension $\widehat\psi$ of $\psi_{a,\xi}$. A mixed return uses $1$ or $z$ to restore the torus source. Both preserve $v$ and the relative label, so the comparison line on this local model is trivial. Complex conjugation inverts $\lambda_a$, conjugation by $z$ returns it while fixing $v$ and the rational relative label. The induced extension $\widehat\psi$ is therefore real-valued.

For the global extension use \cite[Corollary 7.300]{GMdraft}, based on the subfield construction of \cite{KawanakaSubfield}. If $j$ is the unique involution in $E_\chi$ and $L=X^j$, that construction gives $[\operatorname{Ind}_L^X(1),\chi]=1$ for these uniform real-valued characters. The permutation character $V=\operatorname{Ind}_{L\rtimes E_\chi}^{X\rtimes E_\chi}(1)$ restricts to $\operatorname{Ind}_L^X(1)$. Hence its unique constituent above $\chi$ is an extension $\widehat\chi$. The field group centralizes $j$, and $V$ is rational, a mixed actor stabilizing $\chi$ fixes that constituent. The local extension has the same mixed invariance by the source construction above. Thus both comparison functions are $1$, giving the common comparison on this same $\Omega$.
\end{proof}

\begin{lemma}\label{lem:G2-two-isolated-blocks-compact}
Retain Lemma~\ref{lem:G2-two-isolated-extensions-compact}. The unique real covers on odd layers and unique covers on the remaining two-group layers give the intermediate-block identities for $\Omega$, with common quotient twists and coefficients.
\end{lemma}
\begin{proof}
For an odd subgroup $J\le E_\chi$, the actual torus frame has an odd-order lift fixing the root line $\theta_s$. The odd group cannot exchange the two-element orbit $\{\theta_s,\theta_s^{-1}\}$. Its scalar action on the toral $2$-group $A$, and its action on the chosen relative complement, are trivial in this frame. After the odd torus kernel is removed, the root corner has quotient $C_3\times R\times J$, where $R=A\rtimes K_s$ has one $2$-block. The local covers are therefore labelled freely and transitively by $\operatorname{Lin}(J)$. The Harris--Kn\"orr comparison for the same maximal Brauer pair transports these labels to the global covers and commutes with complex conjugation.

Complex conjugation inverts the odd-order translation group of this torsor. Since squaring is bijective there, each side has a unique real cover. The real extensions chosen above lie in these corresponding covers. For each intermediate cyclic layer, first apply this odd-Hall argument and then the unique-cover property for the remaining $2$-group quotient, other extensions are obtained by twisting both sides by the same quotient line. The matched unique real covers give the block identity for this same pairing $\Omega$, common quotient twists retain every coefficient. Apply \cite[Lemma 1.10]{ChenReduction} to transport the resulting pair to the general implementing ambient.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:G2-isolated-three-at-two}.
The actual defect endpoint and parameter pairing are given by Lemmas~\ref{lem:G2-two-isolated-defect-compact} and \ref{lem:G2-two-isolated-labels-compact}. Lemmas~\ref{lem:G2-two-isolated-extensions-compact} and \ref{lem:G2-two-isolated-blocks-compact} give the extensions and intermediate-block relations.
\end{proof}

\begin{lemma}\label{lem:G2-cubic-two-normalizer}
For the cubic two-block of $G_2(q)$ just considered, the source
pairing at $M=N_X(T)$ composes with a same-pair block
correspondence to the actual $N_X(P)$.
\end{lemma}
\begin{proof}
Write $T=A\times T_{2'}$ and keep the actual order-three root
line $\theta_s$ on $T_{2'}$. Since $A$ is characteristic in $P$,
we have $N_X(P)=N_M(P)$. In the matched-sign case let $u$ be
the coordinate interchange, so $P=A\rtimes\langle u\rangle$.
The stabilizer of the root line in $K$ is $K_s\cong S_3$,
whereas $N_{K_s}(\langle u\rangle)=\langle u\rangle$.
The longest element $z$ centralizes $K_s$ and transports
$\theta_s$ to $\theta_s^{-1}$. Directly in $T\rtimes K$,
normalization of $P$ by an odd torus element requires that it
commute with $u$. Therefore
$N_M(P)=C_{T_{2'}}(u)\rtimes
(A\rtimes\langle u,z\rangle)$, with the inherited torus and
Weyl actions. The root line on this group is the restriction
of $\theta_s$ to $C_{T_{2'}}(u)$. It is also its Glauberman
correspondent, since $\theta_s$ is linear and $P$-invariant.
The stabilizer retains the source line and its inverse as two
separate fibers.

For $a=1$, the two height-zero relative labels on $K_s$ are
$1$ and $\operatorname{sgn}$. Restrict them to
$\langle u\rangle$, obtaining the two distinct signs. For
$a\ne1$, the two equal torus coordinates in $t_a$ have
stabilizer exactly $\langle u\rangle$. Equality with the third
coordinate would give $a^3=1$, impossible for a nontrivial
two-power root. The source character is induced from that
inertia with either sign. Send it to the corresponding
extension of the same color on $A\rtimes\langle u\rangle$,
and then induce the two root-line fibers through $z$ on both
sides. This gives the same $2n$ labels $(a,\xi)$, with no
identification of the two signs. In the opposite-sign case
$K_s=\langle u\rangle$ already, and the same construction
only restricts the odd torus line to $C_{T_{2'}}(u)$.
It gives the four labels obtained above.

Field and coefficient maps transport the actual root line,
its color and the sign simultaneously. The only restoration
of its inverse uses the same $z$ on both ends. In the
matched case the induction from $\langle u\rangle$ to
$S_3$ uses the fixed three-coset model. The field acts on its
source and fixes these cosets, while $z$ centralizes $S_3$.
Consequently its associated matrices have the same quotient
return and mixed comparison as the source extension at the
normalizer. At $a=1$ this is simply restriction of the
trivial and sign matrices. In the opposite case there is no
three-coset step. Thus the ordinary and mixed identifications
use the same coefficient in every case.

For the block comparison first take the orbit of $\theta_s$
under the odd normal torus, by Fong--Reynolds. In its inertia,
after that scalar source is removed, the matched model is
$A\rtimes S_3$ and the local model is
$A\rtimes\langle u\rangle$. The normal two-group $A$ is
self-centralizing in the former, so it has a single two-block.
The latter is a two-group and has a single block as well.
The opposite-sign model is already the latter. Their common
root line and Sylow subgroup $P$ specify the Brauer pair.
On an odd field layer the fixed source model has trivial
field action on $A$ and on these relative groups. The
covering blocks are therefore translated by its odd quotient
lines, and the real extensions used above select the same
unique real cover. A remaining two-layer has a unique cover.
Restriction and common quotient twists give every ordinary
intermediate coefficient. Restoring the odd torus orbit gives
the block relation at $N_M(P)$, with the same mixed models.
Compose it with the preceding global-to-$M$ pair, adjusting a
middle extension by the same line on both downstream models
if necessary. The endpoint is $N_X(P)$ as asserted.
\end{proof}

\begin{lemma}\label{lem:G2-unipotent-defect-zero}
For odd $q$, the nonprincipal unipotent $2$-blocks of $G_2(q)$ containing $X_{19,1}$ and $X_{19,2}$ have defect zero. Their identity correspondences commute with every ordinary and Galois transport.
\end{lemma}
\begin{proof}
For the remaining unipotent $2$-blocks of $G_2(q)$, the classification summarized in \cite[Appendix B.3.1]{SchulteThesis} gives the principal block and two defect-zero blocks containing $X_{19,1}$ and $X_{19,2}$. Each of these two characters has degree $q(q-1)^2(q+1)^2/3$. Indeed,
\(|G_2(q)|=q^6(q^2-1)(q^6-1),\;
 \frac{q^6-1}{q^2-1}=q^4+q^2+1\ \text{is odd},\)
so their degree has the same $2$-part as $|G_2(q)|$. Their defect groups are trivial, their normalizer is $X$, and the identity pair supplies all character and intermediate-block comparisons. If an actor exchanges the two blocks, it transports the two identity pairs with them.
\end{proof}

\section{${}^3D_4$ in defining characteristic}\label{sec:3D4-defining}
\begin{proposition}\label{prop:triality-defining-trace}
The defining-characteristic associated pair for ${}^3D_4(q)$ satisfies the common centralizer trace condition and all ordinary intermediate-block identities, with its actual field--triality return.
\end{proposition}
\begin{proof}
For the usual ${}^3D_4(q)$ group, take the defining-characteristic associated pair of \cite{RuhstorferDefining} at the Borel endpoint, with the field--triality model used in the type-$D$ construction. The three-terminal-root orbit gives the $\mathbb F_{q^3}$ coordinate, so pointwise fixation eliminates every nontrivial word of the actual period-$3f$ field--triality generator. The remaining inner-diagonal action is eliminated by the other simple coordinates and the $p'$ condition. Apply Proposition~\ref{prop:defining-common-trace} to the original mixed pair. The nondefining $3$-subgroups and cyclic periods use separate constructions.
\end{proof}

\section{Blocks in the twelfth period}\label{sec:3D4-cyclic}
\begin{proposition}\label{prop:triality-twelfth-period}
Let $S={}^3D_4(q)$ and let $\ell\nmid q$ satisfy $\operatorname{ord}_\ell(q)=12$. The positive-defect $\ell$-blocks satisfy the inductive Alperin--McKay--Navarro condition through their actual twelfth-period torus normalizer.
\end{proposition}
\begin{proof}
For the nondefining-characteristic ${}^3D_4$ construction, begin with the cyclic branch. Put $S={}^3D_4(q)$, $q=r^f$, and let $\ell\ne r$ be odd with $\operatorname{ord}_\ell(q)=12$. Retain the actual twisted group and torus from \cite[Section 6.4 and the entry to Proposition 6.101]{GMdraft}, with the field frame of \cite[Section 9.2]{Feitdraft}. In the usual range $S$ is centerless and perfect, has trivial multiplier, and its outer group is cyclic of order $3f$. Its order factors as
\[
 |S|=q^{12}(q^8+q^4+1)(q^6-1)(q^2-1)
 =q^{12}\Phi_1(q)^2\Phi_2(q)^2\Phi_3(q)^2
                   \Phi_6(q)^2\Phi_{12}(q).
\]
The actual rational torus $T$ is cyclic of order $\Phi_{12}(q)=q^4-q^2+1$ and is a Hall torus in this branch. Thus $P=T_\ell$ is a cyclic ambient Sylow. This uses the twisted torus identified in the source. It does not infer its structure from the split $D_4$ degree calculation.

Here $\ell\equiv1\pmod{12}$, so $\ell\geq13$ and $\ell\nmid|W(D_4)|=2^6\cdot3$. The general-Frobenius first part of \cite[Lemma 2.11]{GMdraft} applies on this torus. Its Weyl stabilizer at a generator of $P[\ell]$ has order prime to $\ell$. The $\ell$-adic averaging on the toral lattice gives the invariant projection, which fixes cyclic $P[\ell]$ and hence the entire cyclic $P$. Its Weyl stabilizer and centralizer roots therefore centralize $P$. Consequently
\(C_S(P[\ell])=C_S(P),\;
 N_S(P[\ell])=N_S(P).\)
These identities hold on the actual torus $T$.

All hypotheses of the same-pair cyclic-Sylow construction in the discussion in Proposition~\ref{sec:D-cyclic-Sylow-pair} now hold for this actual $S$. Every positive block has defect $P$, and its characters all have height zero. The same rooted Rouquier map goes to the actual $N_S(P)$, with prime-to-$\ell$ upper-complex anchors, the canonical determinantal outer-$\ell$ anchors and the fixed correction \eqref{eq:D-triality-Sylow-correction}. Its ordinary and mixed conclusions concern one and the same associated pair, preserving all field prime parts and every upper inverse-factor coefficient. The remaining defect-zero blocks use the identity on $S$. There is no additional central fiber or quotient-normalizer substitution in this family. This proves the twelfth-period ${}^3D_4$ assertion. The first, second, third and sixth periods and nondefining two-blocks use their separate toral and relative-Weyl sources below.
\end{proof}

\section{Blocks of full three-defect}\label{sec:3D4-full-three}

\begin{proposition}\label{prop:triality-full-three-construction}
Let $S={}^3D_4(q)$ with $3\nmid q$. Every full-defect $3$-block has a height-zero correspondence at its actual defect normalizer satisfying the ordinary and mixed block relations, both in the principal and nonprincipal families.
\end{proposition}
\begin{lemma}\label{lem:triality-full-three-labels-compact}
Let $S={}^3D_4(q)$ with $3\nmid q$. The stated full-defect block labels and their actual Sylow normalizer have the described height-zero parametrization. The specified global and local pairing has matching field and $\mathcal H_3$ actions, retaining the full family of central torus labels.
\end{lemma}
\begin{proof}
Let $S={}^3D_4(q)$, $q=r^f$, $r\ne3$. Use the whole-block defect classification of \cite[Section 3, (3C)]{AnTrialityDade}, with the explicit normalizer and height-zero parameters of \cite[Sections 5.2--5.4]{TangG2TrialityAM}. The field and actual return models are those of \cite[Section 6.4]{GMdraft} and \cite[Section 9.2]{Feitdraft}. These results specify the blocks, actual normalizers and ordinary labels. The following constructions provide the Galois comparison and upper-block identities on those same labels.

Choose $\epsilon=\pm1$ with $q\equiv\epsilon\pmod3$ and put $a=v_3(q-\epsilon)$, $q^2+\epsilon q+1=3c$, where $(c,6)=1$. In the actual torus frame,
\[
 A\simeq C_{3^{a+1}}\times C_{3^a},\;
 K=\langle\sigma,\tau\rangle\times\langle\iota\rangle
        \simeq S_3\times C_2,\;
 P=A\rtimes\langle\sigma\rangle.
\]
The fixed root representatives act on coordinates $x\pmod{3^{a+1}}$, $y\pmod{3^a}$ by
\[
 \sigma(x,y)=(-2x+3y,-x+y),\;
 \tau(x,y)=(x,x-y),\;
 \iota(x,y)=(-x,-y).
\]
Thus $C_A(\sigma)=\{(3^aj,0)\mid j\in\mathbb F_3\}$ and $[A,\sigma]=3\mathbb Z/(3^{a+1})\times\mathbb Z/(3^a)$. Any abelian subgroup of $P$ not contained in $A$ meets $A$ in at most that order-$3$ centralizer and has quotient of order at most $3$. It has order at most $3^2$, whereas $|A|\geq3^3$. Hence $A$ is characteristic in $P$. The root-centralizer calculation $C_S(A)=T_\epsilon$ and the torus quotient then give the actual normalizer
\(N_S(P)=(A\times C)\rtimes K,\; C\simeq C_c,
 \; C_S(P)=C_3\times C.\)
Here $S_3$ fixes $C$ and $\iota$ inverts it. The order formula makes $P$, of order $3^{2a+2}$, an actual Sylow $3$-subgroup. The actual normalizer displayed above is smaller than a general torus normalizer.

The maximal pairs and their full-defect global/local blocks $B[\lambda],b[\lambda]$ are indexed by $\lambda\in\Irr(C)$ modulo inversion, with principal label $\lambda=1$. The $\sigma$-fixed linear characters of $A$ are $\nu_j(x,y)=\zeta_3^{jx}$ for $j\in\mathbb F_3$.
For $(\lambda,j)\ne(1,0)$ the local height-zero label is
\((\lambda,j,\eta)\sim(\lambda^{-1},-j,\eta),
 \;\eta\in\Irr(S_3),\)
with character induced from $(A\times C)\rtimes S_3$. At $(1,0)$ use the six inflated $K$ characters. Since $\iota$ fixes $S_3$ and simultaneously inverts $\lambda,\nu_j$, the induced characters are real. The six $K$ characters are rational. This gives nine height-zero labels in each block, including the nonprincipal blocks.

The global semisimple label is $s_\lambda z^j$ in the notation of \cite{AnTrialityDade}, with nonidentity centralizer of type $A_2^\epsilon$ and its torus. Match the trivial, degree-two and sign $S_3$ labels with the three rational unipotent labels of degrees $1,q(q+\epsilon),q^3$. The identity packet uses the original GM matching of its six rational unipotent labels with the six $K$ labels. This fixes the choice of correspondence on that packet, rather than assigning an unspecified new ordering.

With the inverse-power character convention, the prime-field actor sends the labels to $(\lambda^{r^{-1}},r^{-1}j,\eta)$. Its actual $3f$ return is $1$ for $\epsilon=1$ and $\operatorname{Int}(\iota)$ for $\epsilon=-1$. The latter is the simultaneous-inversion fusion above. For $h\in\mathcal H_3$ with exponent $b_h$ on $\mu_c$ and $a_h\in\mathbb F_3^\times$ on $\mu_3$, the action is $(\lambda,j,\eta)^h=(\lambda^{b_h},a_hj,\eta)$. Semisimple Jordan power action and the rational, distinct-degree $A_2$ labels give this same formula globally. It commutes with the actual field action and inversion. Thus the whole family, including moving $\lambda$ and moving blocks, has the stated automorphism--$\mathcal H_3$ correspondence. Global realness follows from \cite[Theorem 3.1(3)]{TaylorVinrootOrthogonalIndicators}, local realness follows from the induction above.

The natural mixed models initially have local group $M=T_\epsilon\rtimes K$. For their degree-prime-to-$3$ characters, the toral label must be $\sigma$-invariant. Restriction identifies it with $\lambda\nu_j$ on $A\times C$, using its fixed/commutator toral decomposition. Since $M=N_S(P)(T_\epsilon\rtimes K_\theta)$, Mackey has a single double coset and the restricted character is exactly the irreducible induction above. Restrict the original associated matrices and mixed intertwiners as well. This retains their factor, full scalar and mixed function on the actual normalizer.
\end{proof}

\begin{lemma}\label{lem:triality-full-three-principal-compact}
Retain Lemma~\ref{lem:triality-full-three-labels-compact}. The principal full-defect block has the stated odd real anchors and two-layer Dade correction, giving the ordinary and mixed block relation on the same pair for every field degree.
\end{lemma}
\begin{proof}
The preceding real pair has canonical ordinary anchors on each odd outer Sylow layer. Its quotient is odd cyclic, its real extensions are unique, and the unique real covering blocks correspond under \cite[Theorem B]{KoshitaniSpathInduced}. They are fixed by the full mixed normalizer and carry all quotient-line coefficients. The even layer of the principal block has a separate integral anchor.

This anchor is needed only if $f$ is even, when $q\equiv1\pmod3$. For an actual outer $2$-inertia $E_2$ of order $2^b$, set $k=3f/2^b$ and $e=r^k\pmod3\in\{\pm1\}$. Lifting the exponent gives $v_3(r^k-e)=a+1$. Hence its generator acts on the entire $A$ by the scalar $e$ and fixes $K$ pointwise, not merely on $A[3]$. The local principal block kills $C$ and is the block algebra of $A\rtimes K$. Since $A$ is normal self-centralizing there, this algebra has the one relevant $3$-block. The outer action equals inner conjugation by $\iota^{(1-e)/2}$. Its full outer $2$-image in the local Dade group is therefore all $E_2$. By \cite[Corollary 3.15]{MuraiNormalBlocks} the global Dade image is all $E_2$ too.

Take the same restricted GM associated pair and linearize its common factor on this cyclic layer. The canonical Dade error $\tau$ from the actual block extension is a full mixed-fixed line on $E_2$. Use $\delta_2=\tau$ itself. No extension of a proper-subgroup line or independent fourth root is required. The class-fiber criterion gives the ordinary relation on this same pair and all intermediate coefficients. The odd canonical anchors and \eqref{eq:D-triality-Sylow-correction} combine it on the full inertia, retaining its field-$3$ and field-$2$ parts. This proves the principal full-$3$-defect assertion for every $f$.
\end{proof}

\begin{lemma}\label{lem:triality-full-three-nonprincipal-compact}
Retain Lemma~\ref{lem:triality-full-three-labels-compact}. The stated proper-Levi correspondence $\Omega^\dagger$ gives the ordinary and mixed block relations for all nonprincipal full-defect blocks at the actual Sylow normalizer, retaining the moving source labels and coefficients.
\end{lemma}
\begin{proof}
For the nonprincipal full-$3$-defect blocks, the proper-Levi construction for $\lambda\ne1$ specifies a correspondence $\Omega^\dagger$ for this stable subfamily. It does not assert pointwise equality with the earlier An/GM choice or set an undetermined difference sign to $1$.

Let $n=\operatorname{ord}\lambda>1$. Since $n\mid c$, it is odd and prime to $3$. The outer group has order $3f$ and a unique subgroup of order $3$, generated by the $f$-th prime-field power. For $\epsilon=1$, the element $q$ has order $3$ modulo $n$ and is not $\pm1$. For $\epsilon=-1$ its order is $6$ and it is again not $\pm1$. Consequently this outer subgroup does not fix $[\lambda]$. Every ordinary block and character inertia in the nonprincipal family is therefore cyclic of order $m$ prime to $3$, with $m\mid f$.

The actual prime-to-$3$ parameter $s_\lambda$ has proper full centralizer $L^*$ with derived type $A_2$. The source is $J=L^F$, keeping all its rational points, diagonal-$3$ and central-isogeny cosets. Its derived fixed group is the corresponding $\mathrm{SL}_3(q)$ or $\mathrm{SU}_3(q)$ group. The complete type-$A$ source and actual-derived assembly give $\Phi_c$ on its whole block and actual $N_J(P)$, with the same maximal pair that identifies $B[\lambda]$. For every $3$-element $u$, one has $C(s_\lambda u)\leq C(s_\lambda)=L^*$. Set $\Omega^\dagger=R_P\Phi_cR^{-1}$, with endpoint the actual $N_S(P)$.

The finite return is specified by \cite[Propositions 9.17--9.18]{Feitdraft}. Choose $b\in\{1,2\}$ with $bm\equiv1\pmod3$, and start with the Steinberg map $F_0=\tau^bF_{r^{f/m}}$, whose $m$-th power is $F$. An inner correction restoring $L$ and its source label gives $F_1^m=\operatorname{Int}(z)F$ for $z\in J$. The prescribed connected-Levi Lang norm chooses $l$ satisfying $lF_1(l)\cdots F_1^{m-1}(l)=z^{-1}$. Thus $\varphi=\operatorname{Int}(l)F_1$ has the actual return $\varphi^m=F$. The norm choice removes the inner word.

On $\mathbf G^m$ use the cyclic permutation $t$ and $\widehat F=t^{-1}\operatorname{diag}(\varphi)$. Now $t^m=1$ and the finite-point groups identify with $S,J$ by $(x,\varphi x,\ldots)$. Any radical $U$ with Levi $L$ gives $U^m$ stable under $t$, neither $F$- nor $\varphi$-stability of $U$ is required. There is no extra ordinary field-free diagram kernel in this inertia. The whole-series integral complex therefore has a genuine finite diagonal action and concentrated Morita cohomology. Its integer/rational Euler character and the common isotypic Hom transport all mixed returns, including moving $\lambda$, source blocks and radicals, with the actual coordinate corrections. The paired source cochains cancel in the formula for $\Omega^\dagger$ above.

The actual finite defect in the product is the diagonal $\widehat P\simeq P$, rather than a defect of order $|P|^m$. Apply the Brauer construction to the full complex at $\widehat P$, followed by normalizer induction. Since $m$ is prime to $3$, the actual extended complex also gives the upper Rickard functors of \cite[Theorem 1.7]{RuhstorferJordan}, and their same-pair Harris--Knorr square transports the source's ordinary blocks. Every inverse-factor coefficient is carried unchanged, and the Euler-isotypic actions in this square are the same mixed models used above. Thus all nonprincipal full-$3$-defect blocks, including those in defining characteristic $2$, have the required ordinary and mixed block relation on this pair. The principal and nonprincipal subfamilies are stable under the combined actions and can be joined using their respective constructed maps.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:triality-full-three-construction}.
The stated base labels and actual endpoint are given by Lemma~\ref{lem:triality-full-three-labels-compact}. Lemmas~\ref{lem:triality-full-three-principal-compact} and \ref{lem:triality-full-three-nonprincipal-compact} handle the principal and nonprincipal families.
\end{proof}

\section{Blocks of abelian three-defect}\label{sec:3D4-abelian-three}

\begin{proposition}\label{prop:triality-smaller-three-construction}
Let $S={}^3D_4(q)$ with $3\nmid q$ and put $a=v_3(q-\epsilon)$, where $\epsilon\in\{1,-1\}$ and $3\mid q-\epsilon$. The blocks with abelian defect $C_{3^{a+1}}\times C_{3^a}$ or $C_3^2$, and the blocks with cyclic $3$-defect, admit the required height-zero correspondences and all ordinary intermediate-block comparisons with their original mixed actions.
\end{proposition}
\begin{lemma}\label{lem:triality-three-A-labels-compact}
Let $S={}^3D_4(q)$, $3\nmid q$, and let $A\cong C_{3^{a+1}}\times C_{3^a}$ be as in the proposition. The stated torus-root labels give the actual local height-zero characters and the corresponding whole-block map is equivariant under field and $\mathcal H_3$ actions.
\end{lemma}
\begin{proof}
We next take $D=A\simeq C_{3^{a+1}}\times C_{3^a}$, distinct from the nonabelian defect $P$. The root-centralizer identity gives $C_S(A)=T_\epsilon$, and $A$ is characteristic in $T_\epsilon$. Hence the actual normalizer is $N_S(A)=N_S(T_\epsilon)=T_\epsilon\rtimes K$, with $K=S_3\times C_2$. Write $T_\epsilon=A\times T_{3'}$ and label a normal torus block by a $K$-orbit of $\theta\in\Irr(T_{3'})$. Its Fong corner has normal $3$-group $A$ and complete inertia $K_\theta$. Since $K_\theta$ acts faithfully on $A$, the defect is $A\rtimes\operatorname{Syl}_3(K_\theta)$. Thus the defect is exactly $A$ when $3\nmid|K_\theta|$. In this case $K_\theta$ is a subgroup of a Sylow $2$-subgroup $C_2^2$ of $K$.

For every $u\in\Irr(A)$ the local characters are the actual inductions
\refstepcounter{equation}\label{eq:3D4-abelian-A-local-characters}\(\operatorname{Ind}_{T_\epsilon\rtimes K_{\theta u}}^{N_S(A)}
                  ((\theta u)^+\eta),
 \;\eta\in\Irr(K_{\theta u}),\)
modulo the natural $K$-fusion. Each $\eta$ is a rational sign, and the $3$-part of each induced degree is $3=\bigl(\lvert N_S(A)\rvert/\lvert A\rvert\bigr)_3$. Thus every character in this local block has height zero. The central element $\iota\in K$ inverts $T_\epsilon$ and fixes the signs $\eta$, so every induced character is real. Field automorphisms and $\mathcal H_3$ transport $\theta$ and $u$ by their actual powers on $3'$- and $3$-power roots, respectively. The original field return is retained.

The whole-block map is the formula of \cite[Section 3, (3C)(4), equation (3.6)]{AnTrialityDade}, with the ordinary stabilizer transport used in \cite[Section 5.2]{TangG2TrialityAM}. For the $3'$ inertia considered here, the source notes use toral centralizers, folded rank-one centralizers, or the isolated involution centralizer of type $A_1^4$. The $A_2$ inertia containing $3$ lies in the preceding full-$P$ family. The rank-one unipotent labels are tensor products of $1$ and $\mathrm{St}$. Their Jordan expressions are rational combinations of torus characters, so coefficient change takes $\theta u$ to its corresponding power without introducing a phase on these labels. In particular, the individual $1/\mathrm{St}$ tensor labels are retained even when their degrees coincide. The rational coefficients and the power transport of $\theta u$ show that the same An formula commutes with automorphisms and $\mathcal H_3$ on every colour. It consequently transports the full block and its marked maximal pair. The global characters are real by \cite{TaylorVinrootOrthogonalIndicators}, and local realness follows from \eqref{eq:3D4-abelian-A-local-characters}.
\end{proof}

\begin{lemma}\label{lem:triality-three-A-nonisolated-compact}
Retain Lemma~\ref{lem:triality-three-A-labels-compact}. For the specified nonisolated $A$-defect blocks, the proper-Levi same-block map and its actual Brauer corner give the ordinary and mixed block relations, including all intermediate coefficients.
\end{lemma}
\begin{proof}
For a nonisolated $A$-defect block, the later construction uses its proper full-centralizer Levi. Its derived factors are of type $A$, including $D_3=A_3$, and the actual-derived assembly retains the field-extension and central-isogeny cosets. Define the same-block map by $\Omega^\dagger=R_D\Phi_cR^{-1}$. Its local block is the $A$-defect block above, whose ordinary characters are all real. Every value of $\Omega^\dagger$ belongs to this real local block, so its paired characters are real without any assertion that $\Omega^\dagger$ equals the earlier An map pointwise.

For the integral geometric anchor, take only the ordinary outer Sylow $2$-layer, of order $m\mid f$ and prime to $3$. The positive Steinberg root and connected-Levi Lang norm, as in the nonprincipal full-defect construction, give the actual return $\varphi^m=F$. The finite cycle on $\mathbf G^m$ stabilizes $U^m$ for any chosen radical $U$ of the Levi, with no additional ordinary field-free graph kernel. The whole-block BDR complex and its actual $\Delta\widehat D$ Brauer corner give the corresponding global and local Morita maps. Prime-to-$3$ upper Rickard transport and the same Harris--Knorr square preserve every intermediate ordinary block and every coefficient. The Euler-isotypic extension is fixed by the full mixed normalizer through the original tuple corrections and parabolic comparison.

An outer actor of order $3$ need not fix the chosen $U$. It acts by transport on the outer-$2$ model, and its site transport is included in the mixed comparison. On each odd outer Sylow layer use the unique real extensions of the two matched characters. Their unique real covering blocks provide the ordinary anchors and all quotient-line coefficients. Virtual relative extraction and \eqref{eq:D-triality-Sylow-correction} combine these with the outer-$2$ anchor into the full relation. This proper-Levi real-pair construction is used for the specified nonisolated $3$-block families.
\end{proof}

\begin{lemma}\label{lem:triality-three-A-isolated-compact}
Retain Lemma~\ref{lem:triality-three-A-labels-compact}. For the specified isolated involution source, the full colour/sign family and actual source operators give the ordinary and mixed block relations at the actual $A$-normalizer.
\end{lemma}
\begin{proof}
When $q$ is odd, the only nonidentity isolated parameter in this family is the involution with root type $A_1^4$ in \cite[Proposition 9.17]{Feitdraft}. For even $q$ it does not occur. Its toral label $\theta$ is a nontrivial quadratic character. The three quadratic weights form one $K$-orbit, and $K_\theta\simeq C_2^2$ contains the inversion $\iota$. The actual local Fong algebra is $\mathcal O b\simeq\operatorname{Mat}_3(\mathcal O[A\rtimes K_\theta])$. It has defect $A$ and the complete color/sign family \eqref{eq:3D4-abelian-A-local-characters}, including every $u\in\Irr(A)$ and not only the four labels with $u=1$.

The same-pair central and mixed models use extension constructions independent of a $3'$-degree assumption. At $u=1$ take the rational multiplicity-one Borel model in \cite[Proposition 9.17]{Feitdraft}. For $u\ne1$ use the nonunipotent extension statement of \cite[Proposition 6.102]{GMdraft}. The even-inertia model is the subfield permutation multiplicity-one model, and the odd-inertia model is the canonical real extension. Locally $K_{\theta u}\leq C_2^2$, and its sign extends rationally to its actual normalizer because $K_{\theta u}\cap[K,K]=1$ and $[K,K]=C_3$. Choose the extensions on $K$-orbits with their positional transports. For even inertia, $f$ is even, $\epsilon=1$, and the original local return is $c_0=1$. The prescribed joint-inertia model is $\rho(t,w,\alpha_0^i)=(\theta u)(t)\eta_0(w)$, with the actual field action, followed by Clifford induction. Rational signs and $K$-equivariant restorers supply the mixed-fixed extension. This construction includes degrees with $3$-part $3$ and does not invoke the iMN $3'$-degree domain.

For the ordinary outer-$2$ anchor, the same lifting-the-exponent formula gives scalar action by $e=\pm1$ on $A$ and fixes $K$. Since $\theta$ is quadratic and $\iota\in K_\theta$, this action is inner on $\mathcal O[A\rtimes K_\theta]$. The Fong matrix units are field-fixed. The local Dade image is therefore the entire outer-$2$ inertia, as is the global image by \cite[Corollary 3.15]{MuraiNormalBlocks}. Its canonical mixed-fixed error is already a line on that whole group, so the line itself supplies the correction. The odd real canonical anchors and \eqref{eq:D-triality-Sylow-correction} give the ordinary relation on the same mixed pair. This assembles the isolated branch. The nonisolated branch uses the preceding proper-Levi choice, and both families are stable under the combined actions.
\end{proof}

\begin{lemma}\label{lem:triality-three-C3square-compact}
Let $S={}^3D_4(q)$ with $3\nmid q$. For the stated blocks with defect $C_3^2$, the regular-torus source, Fong pairing and actual normalizer give the ordinary and mixed block relations on every colour.
\end{lemma}
\begin{proof}
The other abelian $3$-defect arises from $T=T_{2,\epsilon}\simeq C_{q^2+\epsilon q+1}^{,2}$. Since $v_3(q^2+\epsilon q+1)=1$, its $3$-part is $D=O_3(T)\simeq C_3^2$. The actual equalities $C_S(D)=T$ and $N_S(D)=N_S(T)$, together with $N_S(T)/T\simeq\mathrm{SL}_2(3)$, are by \cite[Section 2, (2C)]{AnTrialityDade}. Put $W=N_S(T)/T$. The torus $T$ has odd order, and the unique involution of $W$ acts on $T$ by inversion. Thus, for nontrivial $\theta\in\Irr(T_{3'})$, the stabilizer $W_\theta$ has odd order and is either $1$ or $C_3$. If $W_\theta=C_3$, the normal-$3$-group corner has order $3^3$. The label $\theta=1$ likewise gives a larger $3$-defect. Hence a block of defect exactly $D$ has $\theta\ne1$ and $W_\theta=1$.

The Fong inertia is then $T$, and the local block characters are $\psi_u=\operatorname{Ind}_{T}^{N_S(D)}(\theta u)$ for $u\in\Irr(D)$. Each $\psi_u$ is irreducible because $W_\theta=1$, and each has degree $|W|=2^3\cdot3$. Its $3$-part is $\bigl(\lvert N_S(D)\rvert/\lvert D\rvert\bigr)_3=3$, so the whole block has height zero. The inversion lift takes $\theta u$ to its inverse, and hence each $\psi_u$ is real. This formula retains every $u\in\Irr(D)$ without enumerating the individual colors.

In the centralizer list of \cite[Propositions 9.17--9.18]{Feitdraft}, each non-toral possibility has a nontrivial rational Weyl subgroup of order divisible by $2$ or $3$. The isolated involution cannot arise from the odd-order label $\theta$. Thus the source construction identifies the full centralizer of the dual parameter $s_\theta$ with $T^*$. For every primary $u$, one has $C(s_\theta u)\leq C(s_\theta)=T^*$. The whole source is the regular torus block with its identity strong system. Its global map is signed torus induction, while the local map is the Fong induction above. Both use the same power actions and actual Brauer pair. Global and local characters are real, so the proper-Levi outer-$2$ and odd-real construction gives the relation for every field degree in this $C_3^2$ family.
\end{proof}

\begin{lemma}\label{lem:triality-cyclic-relative-complex-compact}
Let $S={}^3D_4(q)$ and let $D$ be the stated cyclic odd-prime defect, without assuming that $D$ is Sylow in $S$. The relative-cover chain terminates at $N_S(D)$, and its genuine prime-to-$\ell$ action and Brauer corner give the same-pair upper block comparison with every ordinary coefficient.
\end{lemma}
\begin{proof}
For the remaining cyclic $3$-defects and the cyclic blocks at odd primes $\ell$, the defect group $D$ need not be Sylow in $S$. The relative-cover construction retains the steps of \cite[Theorem 1.10 and Section 7]{KessarLinckelmann}. Start with $G_0=S$ and its $D$-defect block, and put $R_i=O_\ell(G_i)\leq D$ at stage $i$. If $R_i=1$, let $Q_i$ be the unique subgroup of $D$ of order $\ell$. If $1<R_i<D$, let $Q_i$ be the unique subgroup of $D$ with $\bigl(\lvert Q_i\rvert/\lvert R_i\rvert\bigr)=\ell$. Unless $R_i=D$, set $G_{i+1}=N_{G_i}(Q_i)$ and take the specified Brauer-correspondent block, still with defect $D$. Each $G_i$ contains $N_S(D)$, and $R_{i+1}\geq Q_i$ has larger order than $R_i$. Thus the chain terminates with $R_i=D$. Then $G_i\leq N_S(D)$, so its endpoint is the actual normalizer $N_S(D)$.

When $R_i=1$, the Green term $U_i$ has vertex $\Delta D$, and the selected projective left term comes from its cover by the rooted-tree restriction. When $1<R_i<D$, retain the actual multiplication presentation over $\mathcal O R_i$. The left term is zero or the specified relative $\Delta R_i$-projective cover. In both cases the differential is the corresponding restriction of the actual multiplication or cover map. A relative $\Delta R_i$-projective term is kept distinct from a projective term. For exceptional multiplicity greater than $1$, use the exceptional vertex as root. For multiplicity $1$, the source construction chooses the tree centre, or the endpoint with the smaller side when the centre is an edge. These choices are invariant under the relevant tree transports.

For a prime-to-$\ell$ outer subgroup $E_0$, take the invariant endomorphism algebra of the actual permutation and relative-cover presentation. Since $|E_0|$ is invertible, its semisimple idempotents lift in that invariant algebra. Two lifts of the same idempotent are conjugate by a unit in $1+\operatorname{rad}$ of the invariant algebra, and the projective or relative-projective cover is determined by its top. Thus each stage has a genuine diagonal finite action. The uniqueness of these term classes makes them compatible with the mixed normalizer, and the unique permutation lifts give the integral models. Tensor the complexes along the chain from $S$ to $N_S(D)$. The signed one-dimensional matched isotypic cohomology specifies the fixed relative extension of the rooted map. Each left term has vertices properly below $\Delta D$, so its $\Delta D$ Brauer image vanishes. Since every $G_i$ contains $N_S(D)$, the Green and multiplication terms retain the common centralizer $C_S(D)$. The composed Brauer corner is the identity on this centralizer with its upper action. The genuine integral action constructed above allows \cite[Theorem 1.7]{RuhstorferJordan} on this prime-to-$\ell$ layer. The identity Brauer corner identifies the upper correspondence with the Harris--Kn\"orr square, and restriction of the same complex retains every ordinary coefficient on this relative extension.
\end{proof}

\begin{lemma}\label{lem:triality-cyclic-full-comparison-compact}
Retain Lemma~\ref{lem:triality-cyclic-relative-complex-compact}. The rooted correspondence, its exceptional labels, and the unique real or $\ell$-rational extensions on the outer $\ell$-layer combine to give the full mixed and intermediate block relations, including the smaller cyclic three-defect cases.
\end{lemma}
\begin{proof}
This construction specifies one rooted Rouquier correspondence $\Omega$ and its Dade exceptional-label orbit $[\nu]$. The Green stable correspondence retains exceptional differences. The projective correction has equal decomposition multiplicities on the exceptional rows and therefore does not permute their labels. Suppose that all ordinary characters of the global block are real. Conjugation on generalized decomposition rows and the common Brauer root then acts by $[\nu]\mapsto[(\nu^{-1})^n]$ on both sides, using the same root-restoring $n\in N_S(D)$. Global realness fixes each such row and hence the corresponding local exceptional character. The nonexceptional partners are $\ell$-rational. At exceptional multiplicity $1$, the root sum is $-1$ and all partners are $\ell$-rational. These are the properties used in the cyclic-extension construction of \cite{KoshitaniSpathCyclicDefect}. No converse identifying all $\ell$-rational characters as nonexceptional is used.

On a cyclic outer $\ell$-layer, take the unique $\ell$-rational extensions for the $\ell$-rational pairs, as in \cite[Lemma 5.4]{KoshitaniSpathCyclicDefect}, and the unique real extensions for the exceptional real pairs. Uniqueness makes these extensions fixed by the full mixed normalizer. Normal $\ell$-extensions have unique covering blocks, defect-centralizer containment and \cite[Theorem B]{KoshitaniSpathInduced} identify their induction on every intermediate layer. Quotient-line twists have $\ell$-power order and preserve these blocks. The construction allows degrees divisible by $\ell$ and does not require $D$ to be Sylow in $S$.

For $S={}^3D_4(q)$, the group is centerless and universal in the usual range, has cyclic outer group, and is real by \cite[Theorem 3.1(3)]{TaylorVinrootOrthogonalIndicators}. Thus the realness assumption above holds for every cyclic odd-prime block of $S$. The preceding equivariant relative-cover complex gives the prime-to-$\ell$ anchors, while the unique real or $\ell$-rational extensions give the outer-$\ell$ anchors. The correction \eqref{eq:D-triality-Sylow-correction}, equivalently Lemma~\ref{lem:sylow-mixed-correction}, combines them on the same rooted map at $N_S(D)$, including arbitrary upper coefficients and moving blocks. In particular, the construction includes the smaller cyclic $3$-defects without assuming cyclic Sylow $3$-groups. For defect zero use the identity. Together with the full-$P$, abelian-$A$ and $C_3^2$ constructions, these are the $3$-defect forms in \cite{AnTrialityDade}. The noncyclic large-prime and nondefining $2$-block sources are treated separately below.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:triality-smaller-three-construction}.
Lemmas~\ref{lem:triality-three-A-labels-compact}--\ref{lem:triality-three-A-isolated-compact} treat the $A$-defect blocks, and Lemma~\ref{lem:triality-three-C3square-compact} treats defect $C_3^2$. Lemmas~\ref{lem:triality-cyclic-relative-complex-compact} and \ref{lem:triality-cyclic-full-comparison-compact} treat the cyclic defects.
\end{proof}

\section{Blocks at large primes}\label{sec:3D4-large}

\begin{proposition}\label{prop:triality-large-period-construction}
Let $S={}^3D_4(q)$ and let $\ell\ge5$ with $\ell\nmid q$. For periods $\operatorname{ord}_\ell(q)\in\{1,2,3,6\}$, the rank-two toral block correspondences have compatible ordinary extensions and intermediate-block relations on the same mixed pairs, including every zero-colour relative label.
\end{proposition}
\begin{lemma}\label{lem:triality-large-torus-compact}
Let $S={}^3D_4(q)$ and let $\ell\geq5$ be nondefining with period $d\in\{1,2,3,6\}$. The stated rank-two defect is a Sylow subgroup with the actual torus normalizer and Fong corners. The proof gives the described Dade-image bounds and the proper-Levi odd and two-layer anchors for $d=1,2$.
\end{lemma}
\begin{proof}
Let $\ell\geq5$ with $\ell\nmid q$. In the classification of \cite{AnTrialityDade,TangG2TrialityAM}, a noncyclic positive defect is the $\ell$-part of $T_\epsilon$ in periods $d=1,2$, or of $T_{2,\epsilon}$ in periods $d=3,6$. The corresponding cyclotomic factor occurs twice in $|S|$. Since $\ell\ne3$ and the relevant Weyl orders are prime to $\ell$, the two coordinate valuations agree. Consequently
\refstepcounter{equation}\label{eq:3D4-large-prime-rank-two-normalizer}\(D=P\simeq C_{\ell^a}^{,2}\in\operatorname{Syl}_\ell(S),
 \; C_S(P)=T,\; N_S(P)=T\rtimes V,\)
where $V=S_3\times C_2$ for $d=1,2$ and $V=\mathrm{SL}_2(3)$ for $d=3,6$. These blocks have full defect $P$, so their height-zero characters are precisely those of $\ell'$-degree. The local blocks are the Fong corners labelled by $\theta\in\Irr(T_{\ell'})$, with algebra $\mathcal O[P\rtimes V_\theta]$. In this corner $P$ is normal and self-centralizing, which specifies the one relevant block. The $\theta$ labels and the original principal unipotent matching align the An and GM packets on their actual Brauer blocks.

The field actor fixes $V$ and acts on $T$ by the actual $r$-power. Its $3f$ return is $1$ for $d=1,3$ and central inversion for $d=2,6$. The only scalar matrices in the action of $V$ on $P$ are $\pm I$. Hence the Dade centralizer criterion of \cite{KoshitaniSpathInduced} puts the outer Dade image inside the kernel of scalar action modulo $\{\pm I\}$. For principal and quadratic-torus corners, the explicit inner action by inversion gives the reverse inclusion and identifies the kernel. This reverse inclusion is used for those corners, not for an arbitrary $\theta$.

For $d=3,6$, an outer $3$-group of order $3^b$ has faithful scalar image modulo $\pm I$. Indeed, the order equation gives $v_3(\operatorname{ord}_\ell(r))=v_3(f)+1$, so the scalar for the field exponent $3f/3^b$ has $3$-part of order $3^b$. In period $6$, the actual inversion return removes the $2$-part. The outer-$3$ Dade image is therefore trivial, and Dade vanishing supplies the ordinary anchors on the existing mixed pair with correction $1$. On the outer $\ell$-layer use the unique determinantal $\ell'$-extensions. Both degrees are prime to $\ell$, $\det\chi=1$, and inversion makes $\det\psi$ trivial on $P$. Unique covers in normal $\ell$-extensions give the block anchors. Thus the field's $\ell$-part is retained without assuming the local labels real.

For $d=1,2$, the little Weyl coefficients have rational sign and $S_3$ tensor models. Central inversion sends each toral color to its inverse and fixes its coefficient, so every local partner is real. A nonisolated block uses the proper full-centralizer Levi and its actual type-$A$ source. The outer-$2$ product construction has $2$-power period prime to both $3$ and $\ell$. The type-$A$ source systems therefore transport through its genuine integral complex by the prime-to-$\ell$ upper Rickard construction. The actual diagonal-defect Brauer corner identifies this upper correspondence with Harris--Kn\"orr, giving the ordinary anchor for the same pair. On odd outer layers use canonical real extensions and their real covering blocks. The source and mixed tuple comparisons retain the same pair for \eqref{eq:D-triality-Sylow-correction}.
\end{proof}

\begin{lemma}\label{lem:triality-large-terminal-compact}
Retain Lemma~\ref{lem:triality-large-torus-compact} for $d=1,2$. The specified principal and isolated quadratic terminal pairs have the same ordinary and mixed block relations, with their actual field returns and all colours retained.
\end{lemma}
\begin{proof}
For the principal and isolated quadratic terminals, retain the original GM unipotent and nonunipotent models and the Feit involution model. By \eqref{eq:3D4-large-prime-rank-two-normalizer}, these characters lie in the $\ell'$-degree domain. In negative period, the original field-return phase has order dividing $2^{v_2(f)+1}$, which divides $\ell-1$ by the order equation for $\operatorname{ord}_\ell(q)=2$. Thus $\mathcal H_\ell$ fixes the phase, and the actual return is retained.

For the ordinary outer-$2$ group $E_2=\langle g\rangle$ of order $2^b$, let $z=r^{3f/2^b}$ act on $P$, and let $h$ be its $2$-power order. In positive period, $z^{2^b}=1$ and $h\mid\ell-1$. The exact Dade image is $R_2=\ker(E_2\to\langle z, -I\rangle/\{\pm I\})$. For $h>1$ its index is $h/2$. In negative period, the actual return gives $z^{2^b}=-1$, so $h=2^{b+1}$ and $R_2=1$. Dade vanishing treats this latter case without a new normalization.

In positive period, the prescribed global and local models have a common conjugation comparison. At zero color, the six unipotent labels use the split rational $G_2$ Hecke multiplicity spaces in the Borel permutation module. At nonzero color use the real GM permutation or odd-index extension, locally use the rational little coefficient and $c_0=1$. The quadratic terminal uses the same rational base or nonunipotent model with this local normalization. Hence the canonical error on $R_2$ is $1$ or a sign. If $R_2=E_2$, use the error line itself. If $R_2=1$, use $1$. Otherwise a nontrivial error extends by $\delta_2(g)=\zeta_h$, whose restriction to the subgroup of index $h/2$ is the sign. Since $h\mid\ell-1$, the value is $\mathcal H_\ell$-fixed. The odd real anchors and the common Sylow correction then give the relation for the two terminal families, with all colors and field degrees retained.
\end{proof}

\begin{lemma}\label{lem:triality-large-three-six-nonzero-compact}
Retain Lemma~\ref{lem:triality-large-torus-compact} for $d=3,6$. The specified nonprincipal proper-Levi pairs and the nonzero-colour principal pairs have the ordinary and mixed block anchors on the same actual source and endpoint.
\end{lemma}
\begin{proof}
For $d=3,6$, the relative coefficient field can contain $\mathbb Q(\zeta_3)$. Since $\ell\equiv1\pmod3$, the group $\mathcal H_\ell$ fixes this field. The local characters, however, need not be real. A nonprincipal toral label $\theta$ has odd order and cannot give the isolated involution. Its full centralizer lies in a proper type-$A$ Levi, and the whole-block source specifies $\Omega^\dagger=R_P\Phi_cR^{-1}$. For an outer Sylow prime $v\ne3,\ell$, the period is prime to both $3$ and $\ell$. The positive Steinberg root, product variety, and actual Brauer/Harris--Knorr construction supply the ordinary anchors and mixed-normalizer-invariant relative extension. The outer-$3$ anchor uses Dade vanishing, while the outer-$\ell$ anchor uses the determinantal extensions.

The mixed base pair is chosen for this same $\Omega^\dagger$. Its global nonunipotent character uses the GM mixed-fixed extension. The nonzero total local color has little group $1$ or $C_3$, with the original extension over $\mathbb Q(\zeta_3)$ and its actual return. Use the same source-restoring word and actual return on the two ordinary induction arrows. In their common-Hom multiplicity spaces the source cochain cancels. The resulting models therefore have the same genuine factor and mixed comparison. The Sylow correction then gives the relation for the nonprincipal blocks, including the cubic $A_2$ parameter.

In the principal block at $u\ne1$, the local character is induced from $u^+\eta$ with little group $L=1$ or $C_3$. Use the original global nonunipotent and local extensions for the mixed relation. Let $v\geq5$ be an outer prime distinct from $\ell$. Pair inertia requires the $v$-power scalar on a nonzero $u$ to occur as an eigenvalue of an element of $V$, whose exponent is $2^2\cdot3$. Its order is therefore $1$. The field then acts identically on the principal corner, so the full outer $v$-group is its Dade image and the canonical error is already a line on that group. On an outer-$2$ layer, the same eigenvalue argument gives scalar order at most $4$. If $L=C_3$, its normalizer is $C_6$, and the order is at most $2$, again the Dade image is the whole layer. Scalar order $4$ can occur only for $L=1$, where the real global and local models make the remaining index-$2$ error a sign. Extend that sign by $i$ on the outer generator. The divisibility $4\mid\ell-1$ makes this value $\mathcal H_\ell$-fixed. These anchors combine with the $3$- and $\ell$-layers for every nonzero color.
\end{proof}

\begin{lemma}\label{lem:triality-large-three-six-zero-easy-compact}
Retain Lemma~\ref{lem:triality-large-torus-compact} for $d=3,6$. The seven zero-colour labels have the stated odd-layer anchors, and the two-layer comparison is immediate in period $6$ and in period $3$ when the scalar has order at most two.
\end{lemma}
\begin{proof}
At zero color retain the seven original unipotent and $\mathrm{SL}_2(3)$ labels. Their global characters are rational-valued, while the local fields lie in $\mathbb Q(\zeta_3)$. For each odd outer prime $v\ne3,\ell$, the canonical global extension is rational-valued. Locally the prescribed odd lift has operator $1$ after the original inversion return has been accounted for by the unique odd norm root. On the pure scalar kernel $R_v$, the local corner is $\mathcal O[P\rtimes V]\times R_v$, and this extension belongs to its principal cover. The global rational extension lies in the unique real principal cover. Thus the common error on $R_v$ is $1$, and Dade vanishing extends the anchors to the entire $v$-layer, including nonreal $\eta$. The $3$- and $\ell$-layers were fixed above.

In period $6$, the outer-$2$ scalar is faithful modulo $\pm I$ by its negative return, so its Dade image is trivial. The canonical discrepancy is therefore trivial, and Lemma~\ref{lem:common-dade-error} gives the block relation on this layer for the already fixed mixed pair. In period $3$, scalar order at most $2$ gives the full Dade layer, corrected directly by its canonical line. The remaining zero-color case has scalar order $h\geq4$ and requires the separate construction below.
\end{proof}

\begin{lemma}\label{lem:triality-large-three-zero-product-compact}
For the remaining period-$3$ zero-colour two-layer, the specified product torus and auxiliary-prime construction give a rational disconnected induction and fixed global extensions with the stated actual returns and principal-cover support.
\end{lemma}
\begin{proof}
For the remaining zero-color case, the construction retains the torus twist and uses the disconnected ordinary block construction of \cite[Section 7]{RuhstorferSchaefferFryUnipotent}, applied to the actual product torus as follows. Write $f=mf_0$, where $m$ is the complete $2$-part of $f$ and $f_0$ is odd, and set $q_0=r^{f_0}$. In the simply connected frame, $F=\operatorname{Int}(n)\tau F_q$, with $n^3=1$, $\tau(n)=n$, and $F_r(n)=n$. Here $T_0^F$ is the actual period-$3$ torus. The lattice action $A=\operatorname{Int}(n)\tau$ has characteristic polynomial $\Phi_3^2$. Choose $a\in\{1,2\}$ with $am\equiv1\pmod3$ and put $\varphi=\operatorname{Int}(n^a)\tau^aF_{q_0}$. Since $n$ and $\tau$ commute and $n^3=\tau^3=1$, this choice gives $\varphi^m=F$. On the finite group, $\varphi$ is the original prime-field power with exponent $f_0(1-am)$ and generates the outer $2$-image. Thus the construction retains the actual $n,\tau$ return.

Choose a prime $\ell_0\ne3$ dividing $\Phi_3(q_0)$. Such a prime exists because $\Phi_3(q_0)=q_0^2+q_0+1\geq7$ and its $3$-part is at most $3$. It follows that $\ell_0\geq7$ and $\operatorname{ord}_{\ell_0}(q_0)=3$. As $m$ is a $2$-power, lifting the exponent gives equal $\ell_0$-valuations for $\Phi_3(q_0)$ and $\Phi_3(q)$. In particular, $q_0^3$ acts trivially on $P_0=O_{\ell_0}(T_0^F)$, so the complete outer-$2$ action centralizes $P_0$. Its action on the local principal corner is inner. By \cite[Corollary 3.15]{MuraiNormalBlocks}, the auxiliary principal Dade group is the full outer-$2$ group. This step uses the local block algebra at $\ell_0$ and does not assume the desired conjecture at $\ell_0$.

On $\mathbf G^m$ take the pure coordinate cycle $t$, with $t^m=1$, and set $\widehat F=t^{-1}\operatorname{diag}(\varphi)$. The disconnected Levi is $T_0^m\rtimes\langle t\rangle$, contained in the product Borel parabolic. The Levi is $\widehat F$-stable. The toral lattice satisfies
\refstepcounter{equation}\label{eq:3D4-third-zero-product-lattice}\(\operatorname{char}(\widehat F/q_0)
       =\Phi_3(x^m)^2
       =\prod_{h'\mid m}\Phi_{3h'}(x)^2.\)
Each indicated cyclotomic eigenspace projects isogenously onto the full torus in each coordinate. Its centralizer is therefore $T_0^m$, giving the split-Levi condition in this triality product frame.

For odd $r$, the auxiliary prime $\ell_0$ satisfies
\cite[Definition 7.7 and Theorem 7.16]{RuhstorferSchaefferFryUnipotent}.
For $r=2$ use the quasi-semisimple extension of that proof
specified in \cite[Remark 8.7]{RuhstorferSchaefferFryUnipotent}.
Indeed, every component representative $t^j$ permutes the
coordinates and stabilizes the product Borel and product torus.
It is therefore quasi-semisimple. Its fixed connected group has
one diagonal copy of $\mathbf G$ for each coordinate cycle, so
it is connected reductive even when the cycle length is even.
Lang's theorem applies on these diagonal copies. The same
statement holds for the product torus and for the centralizers
used in the Brauer-pair argument. Thus the quasi-semisimple
hypothesis required in that remark holds on every component
in the present construction. The finite component quotient is
an $\ell_0'$-group, and its pointwise torus centralizer and full
Dade group were identified above. The proof of Theorem 7.16
therefore gives the specified principal covering block in this
product model also at $r=2$. This uses the quasi-semisimple
argument of Remark 8.7, without invoking the classical-type
conclusion of its Theorem 8.10. The same verification applies
to the target prime and every subgroup of the component group,
using \eqref{eq:3D4-third-zero-product-lattice} for its split
Levi condition.

The finite-action Euler model gives a rational-valued disconnected induction $\mathcal R$ from the trivial toral source, with restriction $R_T^S(1)$. Each of the seven fixed unipotent labels $\chi$ has a nonzero integral coefficient in this restriction. Apply \cite[Theorem 7.16]{RuhstorferSchaefferFryUnipotent} to the trivial toral source in this product frame. Its disconnected induction places these unipotent constituents in the auxiliary principal cover. Since the auxiliary Dade group is full and its index is prime to $\ell_0$, each $\chi$ has a unique extension $X_\chi^\dagger$ in that cover. Therefore the $\chi$-piece of $\mathcal R$ is $c_\chi X_\chi^\dagger$ with $c_\chi\ne0$. Rationality of $\mathcal R$ and $\chi$ makes $X_\chi^\dagger$ rational-valued. Its uniqueness in the principal cover gives the stated combined-normalizer invariance. This conclusion concerns character values and does not assert a split matrix realization over $\mathbb Q$.
\end{proof}

\begin{lemma}\label{lem:triality-large-three-zero-target-compact}
Retain Lemma~\ref{lem:triality-large-three-zero-product-compact}. The target-prime $J$ anchors and the stated fixed quotient-line correction give the period-$3$ zero-colour block relation on the same mixed pair for all seven labels.
\end{lemma}
\begin{proof}
For the target $\ell$ with $d_\ell(q)=3$, let $z$ be the actual outer-two scalar of order $h\geq4$. Distinguish the two normal layers
\[
 J=\ker(E_2\to\langle z\rangle)=\langle g^h\rangle,
 \; R=\ker(E_2\to\langle z\rangle/\{\pm1\})
                  =\langle g^{h/2}\rangle.
\]
The exact principal Dade image is $R$, while $J$ centralizes $P$ pointwise and $R/J\simeq C_2$. Restrict the same disconnected group and character $\mathcal R$ to $J$. Its toral Levi has finite points $C_{Y_J}(P)$ and carries the trivial source. In this product frame the relevant order is $\operatorname{ord}_\ell(q_0)=3h$. The $\Phi_{3h}$ eigenspace in \eqref{eq:3D4-third-zero-product-lattice} gives the target-prime split-Levi condition. This split-Levi condition permits the same disconnected induction argument of \cite[Theorem 7.16]{RuhstorferSchaefferFryUnipotent} at the target prime. Every unipotent constituent of the restricted induction lies in the target principal cover. For $r=2$, the quasi-semisimple permutation calculation above identifies the same product torus and fixed-flag Brauer corner, so the conclusion is unchanged.

Disconnected induction commutes with restriction to the component subgroup $J$. Hence the same $X_\chi^\dagger|_{Y_J}$, occurring with coefficient $c_\chi\ne0$, belongs to the target cover. The argument applies to every subgroup of $J$. Locally, the zero-color character is inflated from $\eta\in\Irr(V)$. The positive-period field return is $1$, so take generator matrix $1$ in its outer-$2$ extension $\Psi_\eta^\dagger$. Its field is contained in $\mathbb Q(\zeta_3)$ and is fixed by $\mathcal H_\ell$. On $J$, the principal corner is $\mathcal O[P\rtimes V]\times J$, and the chosen operator gives the principal $J$ character. Consequently the two extensions have the prescribed principal-cover blocks on every subgroup of $J$, including for nonreal $\eta$. Quotient-line tensoring retains all ordinary coefficients, and the original seven-label matching gives the same mixed-fixed pair.

The same-pair $J$ anchors make the canonical Dade error $\tau\in\operatorname{Lin}(R)$ trivial on $J$. It therefore descends to a sign of $R/J$. If the sign is nontrivial, set $\delta_2(g)=\zeta_h$. Otherwise take $\delta_2=1$. In the nontrivial case, $\delta_2$ is trivial on $J$ and has value $-1$ on $g^{h/2}$. Since $h\mid\ell-1$, the line is $\mathcal H_\ell$-fixed, cyclic outer conjugation fixes it as well. The Dade class-fiber argument gives the outer-$2$ ordinary relation while preserving the prescribed $J$ blocks. The odd-layer anchors and \eqref{eq:D-triality-Sylow-correction} then give the same-pair relation. Thus the period-$3$ zero-colour assertion holds for all seven labels and field degrees on this same pairing. The target principal-cover calculation fixes its restriction to $J$, and the explicit $\zeta_h$ correction handles $R/J$. The local coefficients in $\mathbb Q(\zeta_3)$ retain their actual Galois action.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:triality-large-period-construction}.
Lemmas~\ref{lem:triality-large-torus-compact} and \ref{lem:triality-large-terminal-compact} treat periods $1,2$. Lemmas~\ref{lem:triality-large-three-six-nonzero-compact}--\ref{lem:triality-large-three-zero-target-compact} treat periods $3,6$, including all zero-colour labels.
\end{proof}

\section{${}^3D_4$ at the prime two}\label{sec:3D4-two}

\begin{proposition}\label{prop:triality-two-construction}
Let $S={}^3D_4(q)$ with $q$ odd. The principal $2$-block, the blocks transported from proper classical Levi subgroups, and the blocks with cubic semisimple head admit height-zero correspondences satisfying the ordinary and mixed block relations at their actual defect normalizers.
\end{proposition}
\begin{lemma}\label{lem:triality-two-generic-compact}
Let $S={}^3D_4(q)$ with $q$ odd. For the stated odd-order parameters outside the identity and cubic terminal families, the proper full-centralizer Levi and the whole-series integral model give the ordinary and mixed block relations at the actual defect normalizer.
\end{lemma}
\begin{proof}
For the nondefining $2$-blocks of ${}^3D_4(q)$, take $q$ odd, even $q$ belongs to the defining-characteristic construction. For an odd-order semisimple parameter $s$, use the auxiliary fixed space $E_s$ from \eqref{eq:D4-F4-fixed-space} and retain its unique odd lift across the algebraic central $2$-isogeny. Among odd-order parameters, $E_s=0$ occurs only at the identity and the cubic order-$3$ vertices. We first treat the remaining parameters, for which $E_s\ne0$, and then discuss the two terminal families.

The rationality calculation uses the actual triality Frobenius. On the torus lattice, $F=q(w\tau)$ with $w\tau\in W(F_4)$. Rationality of $s$ and coprimality of $|s|$ to $q$ make $w\tau$ normalize $K_s$. Hence $E_s$ and its proper Levi $L^*$ are $F$-stable, and $L^*$ contains the full centralizer of $s$. A corrected field-free actor lies in $K_s$ and fixes the generic cocharacter and its radical $U$, a mixed restoration need only normalize $E_s$ and may move $U$. The derived factors of the source are of type $A$. Their actual-derived assembly retains all finite points, isogeny cosets, and factor permutations.

Use the whole series projector for every $2$-element $u$, with the same defect group $D$ in the global arrow and the arrow at the actual normalizer. The wrapped product model retains the $2$- and $3$-parts of the field quotient and its actual $a^m$ return. The integral Euler character and common Hom give the mixed pair, with the source cochains canceling in $R_D\Phi_cR^{-1}$. For an even upper quotient, the construction uses concentrated integral Morita cohomology with its genuine diagonal action. The one-term clause of \cite[Theorem 1.7]{RuhstorferJordan} supplies the upper Morita transport. To identify the block-induction square, use \eqref{eq:D-Rickard-Morita-Hom-detection} on the original permutation complex. A pair of incompatible upper block idempotents gives zero in concentrated cohomology and hence a null-homotopic summand of the complex. Its $\Delta\widehat D$ Brauer image is still zero. The surviving corner and normalizer trace therefore give the Harris--Kn\"orr block square for the same maximal pair. This retains possible upper defect growth and every coefficient. It does not apply Brauer directly to the Morita cohomology or derive the square from the upper equivalence alone. The two Morita arrows consequently carry every source upper-block identity to the same global and local pair. This proves the generic $2$-block assertion outside the two terminal parameters.
\end{proof}

\begin{lemma}\label{lem:triality-two-principal-compact}
Let $S={}^3D_4(q)$ with $q$ odd. The principal two-block admits the stated rational height-zero pair at the self-normalizing Sylow subgroup, with all ordinary intermediate-block identities and mixed comparison $\mu=1$.
\end{lemma}
\begin{proof}
The unipotent $2$-block family consists of the single principal block $B_0(S)$ by \cite[Section 1.5.1 and Proposition 1.5.2(a)]{EnguehardJordanBlocks}. The hypothesis concerns classical geometric components and includes triality Frobenius on the geometric group of type $D_4$. By \cite[Remark 3.12]{BroughRuhstorferMaxDefectTwo}, the height-zero set of $B_0(S)$ is $\Irr_{2'}(S)$. The proof of \cite[Proposition 4.10, Corollary 4.11 and the following remark]{RuhstorferSchaefferFryTwo} includes this family. The odd-degree characters are rational, a Sylow $2$-subgroup $P$ is self-normalizing, and $P/P'$ is elementary abelian.

Choose $g\in\Aut(S)_P$ whose image generates $\operatorname{Out}(S)=C_{3f}$. The Frattini argument gives $\Aut(S)_P=P\langle g\rangle$, allowing $\langle g\rangle\cap P\ne1$. Apply the cyclic-equivariant ordinary map of \cite[Lemma 4.1]{BroughRuhstorferMaxDefectTwo} to this actual lift. Since inner $P$ acts trivially on both sets, the resulting map $\Irr_{2'}(S)\xrightarrow{\kappa}\operatorname{Lin}(P)$ is $\Aut(S)_P$-equivariant for every $f$. Rationality of both sets also makes $\kappa$ equivariant under $\mathcal H_2$. This uses the cyclic lemma directly, with the actual lift and without imposing an oddness condition on $f$.

For an individual inertia $A$ and $B=N_A(P)$, use the earlier rational determinant-one extension of the odd-degree $\chi$ and the local sign-extension counting argument for $\psi=\kappa\chi$. The hypotheses are that $S$ is centerless and perfect, $N_S(P)=P$, both base sets are rational, and the same equivariant $\kappa$ occurs in the McKay--Navarro-at-$2$ counting identity on the outer-$2$ preimage. The cohomological Sylow restriction then gives a genuine sign-valued extension on the full local inertia. The two genuine rational extensions have factor $1$ and common mixed comparison $\mu=1$.

Let $J/S$ be the odd Hall subgroup of the cyclic group $A/S$. For every $S\leq V\leq J$, the rational extensions are irreducible and lie in the unique real blocks covering the principal base blocks, hence in the principal covers. Principal Brauer induction at the actual normalizer matches these blocks. Apply \cite[Corollary 2.2]{TangFurtherAM} while preserving this normal layer. Its permitted prime-to-$2$ correction on the remaining $2$-group $A/J$ is trivial. Thus the same rational pair has the ordinary block relation, with all intermediate coefficients and $\mu=1$. The actual action-image Butterfly retains the full centralizer. This proves the principal $2$-block assertion for odd $q$ and every $f$, at the actual endpoint $P$ and on the rational pair just constructed.
\end{proof}

\begin{lemma}\label{lem:triality-two-cubic-source-compact}
Let $S={}^3D_4(q)$ with $q$ odd and $3\nmid q$, and let $s$ be the stated cubic parameter. The actual type-$A_2$ Levi has the described source block and Sylow two-subgroup $D$, with source normalizer \eqref{eq:3D4-cubic-two-source-normalizer}. The same $D$ is retained in the global correspondence.
\end{lemma}
\begin{proof}
Suppose $q$ is odd and $3\nmid q$, and let $s$ be the remaining cubic parameter. Put $\epsilon\in\{\pm1\}$ with $q\equiv\epsilon\pmod3$. The root and rational-torus calculations in \cite[Propositions 9.17--9.18]{Feitdraft} give $L^*=C(s)$ and the actual source $J=L^F$, with
\(H=[L,L]^F=\mathrm{SL}_3^\epsilon(q),\;
 |J/H|=q^2+\epsilon q+1.\)
The quotient $J/H$ has odd order. The derived $A_2$ group is simply connected, since an ambient $2$-isogeny cannot kill its possible fundamental kernel of order $3$. In particular, the actual $J$ retains its diagonal-$3$ and rational central cosets. The central parameter gives an order-$3$ line $\alpha_s$, and the whole source block is $c=\alpha_s B_0(J)$, with $D\in\operatorname{Syl}_2(J)=\operatorname{Syl}_2(H)$. The classical connected-center classification in \cite[Section 1.5.1 and Proposition 1.5.2(a)]{EnguehardJordanBlocks} gives the unique unipotent $2$-block on this actual type-$A_2$ Levi. The full type-$A$ source and whole-block equivalence define $\Omega=R_D\Phi_cR^{-1}$ using the same actual $D$. For every commuting $2$-element $u$, one has $C(su)\leq C(s)$. Consequently the construction retains the whole block rather than only its unipotent labels.

Write $a=v_2(q-\epsilon)$ and $b=v_2(q+\epsilon)$. If $a\geq2$, then $D=C_{2^a}\wr C_2$ has order $2^{2a+1}$. If $a=1$, then $D$ is semidihedral of order $2^{b+2}$ with $b\geq2$. In the wreath case, the base $C_{2^a}^2$ is the unique largest abelian subgroup. An abelian subgroup containing an element outside the base has order at most $2^{a+1}$. Thus the base is characteristic, and its automorphisms commute with the swap. The swap centralizer modulo $2$ has order $2$, its congruence kernel is a $2$-group, and the choices of the outside generator are also $2$-primary. In the semidihedral case, the cyclic subgroup of index $2$ is distinguished by its high-order elements. The generator formulas again have only $2$-power choices. Therefore $\Aut(D)$ is a $2$-group in both cases.

The quotient $N_J(D)/(D C_J(D))$ has odd order and embeds in $\operatorname{Out}(D)$, so it is trivial. The Sylow $2$-subgroup of $C_J(D)$ is the central subgroup $Z(D)$. Its normal odd complement $C_{\rm odd}$ gives
\refstepcounter{equation}\label{eq:3D4-cubic-two-source-normalizer}\(N_J(D)=D\times C_{\rm odd}.\)
The principal local height-zero characters are $\operatorname{Lin}(D)\otimes1$, with values in a $2$-power cyclotomic field. Restore the source character $\alpha_s$ by the same toral twist. This calculation takes place in the actual $J$. The ambient endpoint of $\Omega$ remains $N_S(D)$.
\end{proof}

\begin{lemma}\label{lem:triality-two-cubic-real-compact}
Retain Lemma~\ref{lem:triality-two-cubic-source-compact}. The source fields have the stated cyclotomic bounds, and the whole-block correspondence commutes with contragredient duality. Its matched global and local characters are real.
\end{lemma}
\begin{proof}
For $\beta\in\Irr_0(B_0(J))$, the semisimple label in its unipotent $2$-series is $2$-primary. The connected-center type-$A$ Jordan and Green formulas express its values using rational unipotent coefficients and the corresponding $2$-power toral roots. Thus $\mathbb Q(\beta)\subseteq\mathbb Q(\mu_{2^c})$ for a suitable $c$, in both linear and unitary rational forms. The latter's Ennola signs are rational. This calculation retains the connected-center group $J$ and its diagonal-$3$ cosets. The local source fields in \eqref{eq:3D4-cubic-two-source-normalizer} satisfy the same bound. Restoring $\alpha_s$ places both fields in $\mathbb Q(\mu_3,\mu_{2^c})$.

Choose $\sigma\in\mathcal H_2$ that squares odd roots and inverts $2$-power roots. On the two source base fields, $\sigma$ acts as complex conjugation $\kappa$, because squaring also inverts $\mu_3$. The whole-family source equivariance therefore supplies $\kappa$-covariance of base characters between the $s$ and $s^{-1}$ blocks. This comparison is restricted to the base fields. It does not identify $\sigma$ and $\kappa$ on every upper quotient root or by itself supply the full mixed comparison.

Contragredient duality on the whole integral equivalence sends $s$ to $s^{-1}$ and the radical $U$ to its opposite. Global parabolic independence identifies the character arrows, and duality commutes with the same Brauer construction and local parabolic comparison. The two Morita normalizations retain their common shift sign. Thus the global and local arrows intertwine contragredient duality with the same shift sign. Their composition satisfies $\Omega(\chi^\kappa)=\Omega(\chi)^\kappa$ throughout the family. The real-group result \cite[Theorem 3.1(3)]{TaylorVinrootOrthogonalIndicators} gives $\chi^\kappa=\chi$ for $\chi\in\Irr(S)$. Hence the matched local character $\psi=\Omega(\chi)$ is real as well. This uses the $\kappa$-covariance of the same $\Omega$ and does not infer local realness from global realness alone.
\end{proof}

\begin{lemma}\label{lem:triality-two-cubic-transport-compact}
Retain Lemmas~\ref{lem:triality-two-cubic-source-compact} and \ref{lem:triality-two-cubic-real-compact}. The actual product complex, Brauer corner and real odd-layer extensions give the ordinary and mixed block relations for the cubic source at $N_S(D)$, with all intermediate coefficients.
\end{lemma}
\begin{proof}
Let $m$ be the order of the actual outer-$2$ inertia. Then $m\mid f$ and $3\nmid m$. The positive Steinberg root of \cite{Feitdraft} and the source-inertia Lang norm give $\varphi^m=F$ on the actual $L$ and chosen source character. The ordinary degree-zero kernel is $J$, outer triality of order $3$ acts by transport and is not inserted into this kernel. On $\mathbf G^m$, use the product cycle $t$ and $\widehat F=t^{-1}\operatorname{diag}(\varphi)$, with $t^m=1$, the whole source projector, and the genuine diagonal action on $U^m$. The integral Euler character, multiplicity-one isotypic Hom, and actual tuple returns supply the mixed-normalizer-invariant relative system.

The upper index is a $2$-power. The concentrated integral Morita cohomology with its genuine action gives the one-term upper Morita transport of \cite[Theorem 1.7]{RuhstorferJordan}. For ordinary block induction, retain the original permutation complex, its actual $\widehat D\simeq D$ Brauer corner, the base-nullhomotopy detection \eqref{eq:D-Rickard-Morita-Hom-detection}, and the normalizer trace. To identify its upper blocks, let an upper block idempotent
annihilate the Morita cohomology on the global side. By
\eqref{eq:D-Rickard-Morita-Hom-detection}, the corresponding
summand of the original permutation complex is nullhomotopic
on restriction to the base groups. Its Brauer image at the
actual diagonal $\widehat D$ is therefore nullhomotopic as
well. Normalizer induction carries it to zero on the local
arrow. Conversely, local Morita nonvanishing detects the
unique block paired with the original source block. This gives
the Harris--Knorr square for these very Euler models. Tensoring
both arrows by the same inverse-factor coefficient commutes
with this argument, and restriction gives every intermediate
group. The calculation retains possible upper defect growth.
The Brauer functor has been applied to the permutation complex,
not to its Morita cohomology.

An outer-$3$ mixed actor can transport the outer-$2$ model and its radical $U$. Its adjacent and wrapped tuple corrections, followed by parabolic comparison under the same finite action, keep the relative extension fixed. The actor need not fix $U$ as an ordinary kernel element. The paired source cochains cancel in the common Hom, preserving the actual factor and the full centralizer scalar.

On each odd outer Sylow layer, use the unique real extensions of the real pair obtained above. Cyclic extendibility and the unique odd-torsor normalization give these extensions, and uniqueness makes them mixed-normalizer-fixed. Their unique real covering blocks and \cite[Theorem B]{KoshitaniSpathInduced} supply the ordinary intermediate anchors and quotient coefficients. Virtual relative extraction and the Dade/corestriction construction \eqref{eq:D-triality-Sylow-correction} join them with the outer-$2$ anchor. The final $2'$-correction preserves the same base pair, factor, scalar, and comparison function, while retaining the odd layers. The actual type-$A$ source, the permutation-complex block square proved above, and these real odd-layer anchors consequently give the cubic two-block pair at $N_S(D)$ for every field degree, on one common system of associated models. If $3\mid q$, the cubic semisimple parameter does not occur.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:triality-two-construction}.
Lemmas~\ref{lem:triality-two-generic-compact} and \ref{lem:triality-two-principal-compact} treat the generic and principal blocks. Lemmas~\ref{lem:triality-two-cubic-source-compact}--\ref{lem:triality-two-cubic-transport-compact} treat the cubic blocks.

The defining-characteristic pair, the cyclic-defect maps, the
three-defect forms, the large-prime rank-two sources, and the
generic, principal and cubic two-block constructions exhaust the
${}^3D_4$ block families. Each retains its actual defect normalizer,
field return and the same ordinary and mixed coefficient models.
Proposition~\ref{prop:triality-all-blocks} below assembles these
constructions. The group is its own universal cover, so this
assembly has no additional exceptional central-cover sector.
\end{proof}

\begin{proposition}\label{prop:G2-all-blocks}
Every finite simple group of type $G_2$, including the simple
derived group at $q=2$, satisfies the inductive
Alperin--McKay--Navarro condition at every prime.
\end{proposition}
\begin{proof}
First take the usual simple group $X=G_2(q)$. For the defining
prime, Section~\ref{sec:GF-defining} retains the center-preserving
Borel pair and eliminates every pointwise-centralizing nontrivial
field or exceptional graph word on the simple-root coordinates.
The common trace criterion supplies the block relation. The
Steinberg block uses the identity. Thus the actual relation
$\gamma^2=F_3$ is included in defining characteristic three.

For a nondefining prime $\ell\geq5$, the only relevant periods
are $1,2,3,6$. At periods three and six the Sylow subgroup is
cyclic, and the actual torus has
$N_X(P[\ell])=N_X(P)$. The rooted cyclic pair of
Proposition~\ref{sec:D-cyclic-Sylow-pair} consequently gives the
ordinary and mixed relation for every positive block at this
endpoint. At period one, the noncyclic blocks have their full
split-torus defect. Lemma~\ref{lem:split-torus-integral-actors}
gives the same fixed-flag and crossed-algebra pair on every
ordinary $\ell'$ layer. Its common quotient-line adjustment
retains the mixed comparison, and the remaining cyclic
$\ell$-layer uses unique covering. At period two, the
negative-torus classification gives the complete root-line and
relative-label pairing of Section~\ref{sec:GF-odd}. Opposition
shows that both base characters are real. The scalar calculation
on the toral defect excludes every nontrivial field two-layer
from the Dade image, and the short/long-root calculation excludes
an exceptional odd graph word as well. The Dade image is
therefore odd cyclic. Its unique real extensions lie in the
corresponding unique real covering blocks, and the common
annihilator and quotient twists transport that anchor to all
intermediate groups. Cyclic and defect-zero blocks use the
rooted pair and the identity, respectively.

For $\ell=3\nmid q$, put $a=v_3(q-\epsilon)$ with
$\epsilon\in\{1,-1\}$. The principal block has full defect
$P=C_{3^a}^2\rtimes C_3$, and the other noncyclic positive
blocks have abelian toral defect $A=C_{3^a}^2$.
In the split abelian case every relative stabilizer of the
nontrivial root line has order prime to three. The cornerwise
contraction above gives the actor-compatible integral comparison
without dividing by $|W(G_2)|$. Its fixed-flag Brauer quotient
is taken at the actual defect $A$ and gives the same upper
block relation. In the negative case the head has only toral
or rank-one root factors. Their $1,\mathrm{St}$ labels and
opposition give the explicit real whole-block pairing. Here
$q\equiv-1\pmod3$ forces an odd field degree, so unique real
extensions and covers give every outer anchor.

For the principal three-block, when $a\geq2$ the abelian base
$A$ is characteristic in $P$, and the torus normalizer contains
$N_X(P)$. After the prime-to-three torus and $P'$ are removed,
the principal source is the rational $S_3\times S_3$ model
constructed above. Its normal Sylow-three subgroup gives the
actual Sylow normalizer, and the omitted prime-to-three torus
factor is restored by its principal root. When $a=1$, retain
the actual $A_2.2$ endpoint containing $N_X(P)$, as in
\cite[Lemmas 5.7--5.9]{JohanssonSuzukiRee}. Its source-to-normalizer
pair is the linear or unitary rank-two system of
Theorems~\ref{thm:family-linear} and~\ref{thm:family-unitary},
with the same graph involution. The local normalizer in either
endpoint is $N_X(P)$ by containment. Normalize the common
extensions by the principal-cover construction above. The
field two-layer centralizes $P$ after the longest-element
correction, and the remaining odd torsor has the unique
Galois-fixed principal origin. Principal Brauer induction and
common quotient twists then give all intermediate coefficients.
The cyclic three-blocks are covered by the rooted cyclic
construction, so no abelian or full-defect type is omitted.

At $\ell=2$ with $q$ odd, the principal block has the rational
pair at the self-normalizing Sylow subgroup described in
Section~\ref{sec:GF-two}. The rational extensions give its
principal covers on odd layers, and unique covering handles
the two-layers. The two other unipotent blocks have defect zero.
A nonprincipal parameter that is not quasi-isolated uses the
proper full-centralizer Levi and its rank-one source. The only
remaining odd-order quasi-isolated head has order three and
occurs when $3\nmid q$. Its height-zero characters have the
explicit labels $(a,\xi)$ described there, on the actual cubic
root line. Field and Galois transport send the two sides by the
same rule, and the chosen real extensions select their common
upper covers. Lemma~\ref{lem:G2-cubic-two-normalizer} now
composes this pair with the source map to $N_X(P)$, preserving
its comparisons and coefficients. This treats the cubic block
at its actual defect normalizer, rather than stopping at its
torus-normalizer source.

For the exceptional multiplier at $G_2(3)$, the blockwise
construction in Proposition~\ref{prop:G2-small-boundary-construction} preserves each
central-three line and its actual outer stabilizer. Its
prime-seven branch retains the two upper covers and uses the
specified commuting outer involution. It does not assume
uniqueness there. For $2.G_2(4)$,
Proposition~\ref{prop:G2-four-cover-construction} treats the unique full-defect
fibers, the central-defect identity, and each smaller cyclic
block. The latter use the same rooted Dade--Green map and its
actual upper extension. Moved blocks have inner stabilizer,
two-cover blocks have their sign comparison, and the single-cover
blocks retain their distinguished root and all exceptional
labels. The common index-two block upgrade applies to those
same mixed models. Thus all exceptional central lines and
quotients are included. Finally $G_2(2)'\cong PSU_3(3)$ uses
Theorem~\ref{thm:family-unitary}. These cases exhaust the simple
parameters and their universal covers, proving the assertion.
\end{proof}

\begin{proposition}\label{prop:triality-all-blocks}
For every prime power $q$ and every prime $\ell$, the simple group
${}^3D_4(q)$ satisfies the inductive Alperin--McKay--Navarro
condition at $\ell$.
\end{proposition}
\begin{proof}
Put $S={}^3D_4(q)$. For the defining prime,
Section~\ref{sec:3D4-defining} uses the same Borel pair as the
type-$D$ construction. The terminal-root orbit has parameter
field $\mathbb F_{q^3}$, so a pointwise centralizing field--triality
word has trivial image in the actual period-$3f$ quotient.
The other root coordinates eliminate its torus part. Thus
Proposition~\ref{prop:defining-common-trace} applies to this pair.
The Steinberg block uses the identity.

Suppose next that $\ell\nmid q$ is odd. At period twelve the
actual twisted torus of Section~\ref{sec:3D4-cyclic} has cyclic
Sylow subgroup $P$ and satisfies $N_S(P[\ell])=N_S(P)$.
The rooted cyclic-Sylow pair therefore gives the required local
endpoint and all upper coefficients. For an arbitrary cyclic
defect, including a proper three-defect, use the relative-cover
chain of Section~\ref{sec:3D4-abelian-three}. The group $S$ is
real. The exceptional real labels and the nonexceptional
$\ell$-rational labels consequently have their specified unique
extensions on outer $\ell$ layers, while the relative complex
provides the prime-to-$\ell$ anchors. The mixed invariant
corestriction correction
\eqref{eq:D-triality-Sylow-correction} joins these same-pair
anchors at the actual defect normalizer. This argument does not
assume that a proper cyclic defect is Sylow in $S$.

For $\ell=3$, the classification of \cite{AnTrialityDade}
leaves full Sylow defect, the abelian toral defect
$C_{3^{a+1}}\times C_{3^a}$, the elementary abelian defect
$C_3^2$, cyclic defect and defect zero. The full-defect principal
pair and its nonprincipal $A_2$-source pairs are constructed in
Section~\ref{sec:3D4-full-three}. The latter use the genuine
cyclic-product action and the full source block, so every
primary color has the same actual normalizer and upper
Rickard--Brauer square. The abelian cases use
\eqref{eq:3D4-abelian-A-local-characters} and the separate
$C_3^2$ root block of Section~\ref{sec:3D4-abelian-three}.
Their real extensions anchor the odd layers, and the explicit
local action determines the remaining even Dade layer. In all
cases the correction is made to the existing mixed pair and
retains its ordinary coefficient fibers. This exhausts the
three-defect forms, including defining characteristic two.

For $\ell\geq5$, the noncyclic cases have periods $1,2,3,6$.
Section~\ref{sec:3D4-large} constructs their complete-color
rank-two source at
\eqref{eq:3D4-large-prime-rank-two-normalizer}. The periods
$1,2,6$, and the nonprincipal and nonzero colors at period
three, have the real or signed source anchors given there.
For the seven zero-color labels at period three, keep the
auxiliary-prime extension and its genuine cyclic-product
operator. The split-Levi calculation
\eqref{eq:3D4-third-zero-product-lattice}, together with the
quasi-semisimple verification above, places its restriction to
the pointwise-centralizing subgroup $J$ in the target principal
cover, also in characteristic two. The local extension has
operator $1$ on $J$ and lies in the matching cover, including
for the nonreal labels in $\mathbb Q(\zeta_3)$.
Consequently the Dade error is trivial on $J$ and descends to
$R/J\cong C_2$. If it is nontrivial, the line taking the outer
generator to $\zeta_h$ extends it, where $h\mid\ell-1$ is the
actual scalar order. This line is fixed by the full mixed
stabilizer and is trivial on $J$. It gives the block relation
on the same seven-label pairing. The odd layers and all
intermediate coefficients then follow from the same
corestriction construction.

It remains to consider $\ell=2$ and odd $q$.
Section~\ref{sec:3D4-two} separates the nonzero fixed-space
parameters from the identity and the cubic vertex. The first
have a proper $F=q(w\tau)$-stable Levi containing the full
centralizer, whose derived factors are of type $A$.
Theorems~\ref{thm:family-linear} and~\ref{thm:family-unitary}
therefore supply their source systems. The wrapped Euler model,
its genuine action on concentrated Morita cohomology, and the
base Hom detection give the same upper-block square for the
actual Brauer corner. The principal block has the rational
ordinary-equivariant pair at the self-normalizing Sylow
subgroup. Its rational extensions lie in the corresponding
principal covers on all odd layers, and the remaining
prime-to-two correction on an outer two-group is trivial.

For the cubic vertex, which occurs only if $3\nmid q$, the
actual source has derived group $\mathrm{SL}_3^\epsilon(q)$
and odd quotient of order $q^2+\epsilon q+1$.
Its whole block is the central cubic twist of the principal
block, and its actual normalizer is
\eqref{eq:3D4-cubic-two-source-normalizer}. The type-$A$ source
and duality comparison show that both members of the selected
pair are real. On the outer two-layer, the positive Steinberg
root gives the genuine cyclic-product action with its actual
source return. The permutation-complex argument above identifies
its upper Harris--Knorr square, for every coefficient. On each
odd layer the unique real extensions give the same-pair block
anchor. Mixed invariant relative extraction and
\eqref{eq:D-triality-Sylow-correction} combine these layers,
retaining the complete source block and the actual endpoint.
Thus the cubic two-block has no outstanding outer-three or
outer-two comparison.

The group $S$ is centerless and its universal cover is $S$.
There is no extra central-character sector. Every block-defect
form has been included, and defect-zero blocks use the identity.
The same actual-action transport to the reduction's semidirect
ambient preserves the full scalar and mixed comparison.
Hence the pairs constructed above satisfy the inductive
condition at every prime.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family-g2-f4-triality}]
Propositions~\ref{prop:G2-all-blocks} and~\ref{prop:triality-all-blocks}
establish the assertion for $G_2$ and ${}^3D_4$.
It remains to assemble the $F_4$ constructions. First take
$X=F_4(q)$ with $q>2$. In defining characteristic,
Section~\ref{sec:GF-defining} gives the Borel pair and its
upper-block relation. The Steinberg block has defect zero.
For $\ell\nmid q$, every block has a semisimple
$\ell'$-head. Proposition~\ref{prop:F4-proper-Levi}
treats all non-quasi-isolated heads using the whole block,
the actual defect normalizer and the classical source
systems. At $\ell=2$, Proposition~\ref{prop:F4-all-two}
then exhausts the remaining blocks. We may therefore
assume that $\ell$ is odd and the head is quasi-isolated.

For $\ell\ge5$, use the block classification in
\cite[Section 5.1]{AnHissLubeckF4}.
The periods eight and twelve have cyclic Sylow subgroups.
The rooted cyclic construction at the beginning of
Section~\ref{sec:GF-odd} uses the actual defect normalizer
for each positive-defect block. At periods one and two,
the full-defect blocks use the split and negative torus
constructions. The smaller-defect blocks use the
$B_2$-cuspidal source, its two involution twists, or the
rank-one and $A_1^2$ sources of the order-four and order-three
heads. The source calculations above keep the entire colour
set and its relative inertia labels. In the split case,
the common integral intertwiners and their fixed-flag
Brauer quotients give the ordinary block square.
In the negative case, the Dade image is odd and the
constructed real or quadratically self-dual source
extensions select matching covers. The explicit source
operators retain the exceptional graph action in
characteristic two and the actual finite diagonal return
in odd characteristic.

At periods three and six, the noncyclic quasi-isolated
blocks are the principal block and the indicated cubic
source blocks. Their nonzero colours use the corresponding
proper-centralizer arrows, and their zero colours use
the extensions constructed above on the same relative
models. For the principal period-three block, the torus
and Coxeter constructions place the remaining cuspidal
and Hecke labels in the principal upper cover. Their
odd-multiplicity extraction and common quotient twist
preserve the full mixed comparison, including the
exceptional index-two layer. The cubic source calculations
retain its order-three line and the actual restoring
operator. At period four, Proposition~\ref{prop:F4-four-period-full-defect}
gives every full-defect block. The remaining positive
defects are cyclic and use the rooted cyclic construction.
Defect-zero blocks always use the identity pair.

For $\ell=3$, the classification in
\cite[Section 5.2]{AnHissLubeckF4} separates the principal
block, the $B_2$-cuspidal blocks, the opposite order-four
block and the three nonabelian-defect isolated blocks.
The principal construction uses the subfield Sylow subgroup
and its principal Dade extensions. In characteristic two,
the Specht quotients and the reflection-lattice comparison
put the three fixed zero-colour representatives in the
same principal cover. The common correction on both sides
retains their mixed functions. The split $B_2$ blocks use
the projective source and its complete-colour comparison,
while Proposition~\ref{prop:F4-negative-three-B2} supplies
the negative case and its involution twists.
The opposite order-four block uses the three-object
Clifford source in the split case and
Proposition~\ref{prop:F4-negative-three-quartic} in the
negative case. For the three nonabelian blocks, the
whole-colour source comparison, the odd real-cover anchor
and the final rational index-two correction give the
same upper-block relation. Proposition~\ref{prop:solvable-normalizer-refinement}
then carries their torus-normalizer endpoint to the
actual defect normalizer.

Finally, for $F_4(2)$ use the exceptional-cover construction
above on $2.F_4(2)$. It treats the full-defect central
fibres, the smaller cyclic blocks and the four remaining
$C_3^2$-defect blocks. The last four use the specified
rational local source models and the matching
$\mathcal H_3$-fixed global extensions. The common outer
sign pairs the upper extensions, while the single-cover
cases retain their unique cover. These comparisons
preserve the central line and its kernel, so they also
give the required central quotients.

In every case the assembled map is a bijection on the
whole height-zero set of its block. The source labels,
Clifford induction and actual return operators specify
its ordinary and Galois transport. The block identities
hold on this same pair for every intermediate group and
common inverse-factor coefficient. The block Butterfly
transport gives the implementing groups in the inductive
condition. This proves the theorem.
\end{proof}

\chapter{Groups of type \texorpdfstring{$E_6$ and ${}^2E_6$}{E6 and 2E6}}

\begin{theorem}\label{thm:family-e6}
Let $S$ be a finite simple group of type $E_6$ or ${}^2E_6$, and let $p$ be any prime.
Then $S$ satisfies the inductive Alperin--McKay--Navarro
condition at $p$.
\end{theorem}
\section{Blocks in defining characteristic}\label{sec:E6-defining}
\begin{proposition}\label{prop:E6-defining-trace-construction}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ with $\epsilon\in\{1,-1\}$ and $q=p^f$. Its defining-characteristic correspondence satisfies the common centralizer trace condition and all ordinary intermediate-block relations, preserving the actual central character and the field--graph return.
\end{proposition}
\begin{proof}
Let $X=E_{6,\mathrm{sc}}^\varepsilon(q)$, with $\varepsilon\in\{1,-1\}$ and $q=p^f$. Its usual finite center has order $(3,q-\varepsilon)$, prime to $p$. Use the defining-characteristic pair of \cite[Section 7.9]{GMdraft}, based on \cite[Theorem 1.3]{RuhstorferDefining} and the supplementary range of \cite[Theorem 1.1]{JohanssonDefining}. Its local endpoint is $B=N_X(P)$, and it preserves the whole central character. The ordinary frame of \cite[Section 10.1]{Feitdraft} retains the diagonal-$3$ direction and the twisted field--graph period. In defining characteristic, the Steinberg defect-zero block uses the identity, while the positive-defect blocks have full defect and are labelled by the central characters of $Z(X)$. The local positive-defect blocks use the same labels.

For split $E_6$, let a $p'$-actor centralizing $P$ have Borel inner-diagonal representative $tu$, with graph and field parts. On the root-height quotient, the six simple roots give independent $\mathbb F_q^+$ coordinates. The nontrivial graph map exchanges $\alpha_1$ with $\alpha_6$ and $\alpha_3$ with $\alpha_5$, even for $q=2$, it cannot fix these coordinates pointwise. Thus the graph part is trivial. The equations $\alpha(t)a^{p^j}=a$ for every $a\in\mathbb F_q$ first give $\alpha(t)=1$ and then $f\mid j$. The adjoint torus action is trivial, and the remaining unipotent action is trivial for a $p'$-actor.

For ${}^2E_6$, the simple-root orbits are $\{1,6\}$, $\{3,5\}$, $\{2\}$, and $\{4\}$. The length-$2$ orbits have parameters in $\mathbb F_{q^2}$, while the singletons have parameters in $\mathbb F_q$. The actual generator $\Phi$ has period $2f$, with $\Phi^f$ equal to the graph word. Pointwise fixation on a length-$2$ coordinate gives $ca^{p^j}=a$ for every $a\in\mathbb F_{q^2}$, hence $c=1$ and $2f\mid j$. The remaining coordinates make the torus action trivial, and the remaining unipotent image of the $p'$-actor is again trivial.

Both forms therefore satisfy the common centralizer hypothesis. A $p'$-actor centralizing $P$ has trivial action on $X$. In the trace criterion, the associated models have the same scalar $c$ on such an actor, while the normalized group-order coefficient differs by $\bigl(\lvert X\rvert/\lvert B\rvert\bigr)\equiv1\pmod p$. The center-preserving pair of \cite{RuhstorferDefining} and Proposition~\ref{prop:defining-common-trace} give the ordinary intermediate-block relations with the original mixed comparisons. Faithful central-$3$ scalar values are retained, and each quotient uses its actual common kernel and stabilizer. This proves the assertion for the usual covers in defining characteristic. Section~\ref{sec:E6-exceptional} treats the nonstandard covers, and the following subsections treat the nondefining blocks.
\end{proof}

\section{Blocks in proper Levi subgroups}\label{sec:E6-proper}

\begin{lemma}\label{lem:E6-proper-Levi-canonical-choice}
Let $X=E_{6,\mathrm{sc}}^\varepsilon(q)$ with $\varepsilon=\pm1$ and $\ell\nmid q$, and let the full dual centralizer $C$ of the semisimple $\ell'$-parameter $s$ lie in a proper rational Levi. Then $C$ determines the canonical proper Levi $L_{\min}^*=C_{G^*}(Z(C)^\circ)$ on the whole block orbit. The stated graph-lift and parabolic choices retain the actual ordinary and mixed returns, including the $\ell=3$ central-lift case.
\end{lemma}
\begin{proof}
Use the proper-Levi geometry of
\cite[Sections 7.1--7.4]{GMdraft} and
\cite[Proposition 10.6]{Feitdraft}.
The source systems are those of
Theorems~\ref{thm:family-linear}, \ref{thm:family-unitary},
\ref{thm:family-linear-unitary-two} and
\ref{thm:family-even-orthogonal}, assembled on actual derived
finite points as in Section~\ref{sec:D-proper-Levi}.
Deleting one node gives the maximal types $D_5$, $A_5$,
$A_4A_1$, and $A_2^2A_1$. This assembly also retains the
smaller types, Frobenius factor cycles, toral coordinates,
and rational-isogeny cosets.

Let the $\ell'$-semisimple parameter $s$ have full centralizer $C=C_{G^*}(s)$ contained in a proper rational Levi, and put $A_s=Z(C)^\circ$. The connected center of a proper Levi containing $C$ is a positive-dimensional subtorus of $A_s$. Hence $L_{\min}^*=C_{G^*}(A_s)$ is a canonical proper Levi containing the full $C$. It is invariant under coprime powers and rational conjugacy of $s$. Make this geometric choice for the entire ordinary block stabilizer on each automorphism--$\mathcal H_\ell$ orbit, before restricting to individual character inertias. The resulting correspondence is fixed on the whole block before an associated pair is chosen. A mixed return normalizes the ordinary stabilizer and transports the choice to the target block. The Levi is not chosen independently for each primary label $u$.

If the field-degree-zero image contains no pure graph involution, its actual regular and source inner actors preserve a chosen radical $U$ with Levi $L_{\min}$. A slanted graph--field subgroup uses its actual positive Steinberg root. It is not replaced by a pure field group. If pure graph occurs, use the fixed-cocharacter construction below. Its ordinary kernel must fix $U$, while mixed returns may move $U$ and use the original parabolic comparison.

The whole-block graph lift has two justifications. For $\ell\ne3$, a block has one character of the $\ell'$-center $Z(X)$. Graph inverts that central character, whose order divides $3$. Hence a graph-stable block has trivial central character, and the rational-lift and three-class argument of \cite{Feitdraft} applies. For $\ell=3$, the parameter $s$ has order prime to $3$ and admits a unique $3'$-lift through the central isogeny. The lift is rational and its class is preserved by the actual stabilizer, even when the primary labels in the block have different central-$3$ characters. Thus the geometry is determined by the $\ell'$-parameter in this case as well.
\end{proof}

\begin{lemma}\label{lem:E6-proper-Levi-graph-boundaries}
In the graph-fixed setting of Lemma~\ref{lem:E6-proper-Levi-canonical-choice}, put $V=Y(Z(C)^\circ)_{\mathbb Q}$ and let $\gamma$ be the corrected graph action. The fixed-cocharacter construction gives the indicated full-containing proper Levi and stable radical whenever $V^\gamma\ne0$, including disconnected component-$3$ centralizers. If $V^\gamma=0$, only the two stated $D_5T_1$ boundary types occur, with their actual graph and field returns.
\end{lemma}
\begin{proof}
Take the graph-fixed class in the dual $F_4$ frame, retaining the Lang corrections, field lifts, and diagonal-$3$ words. Write $V=Y(A_s)_{\mathbb Q}$ and $V_+=V^\gamma$. If $V_+\ne0$, choose a generic integral cocharacter $\nu\in V_+$, avoiding the relevant root hyperplanes. Then $L^{\dagger *}=C_{G^*}(V_+)=C_{G^*}(\nu)$ and $U=U_\nu$ is fixed by the corrected pure graph. The regular and source kernel also preserves $U$. Frobenius and field actors need only preserve $V_+$ and $L^{\dagger *}$, not the individual $\nu$. Dual-frame Lang transport supplies the actual rational primal Levi.

This construction includes disconnected full centralizers $C$, whose component group has order at most $3$. When the component group is $C_3$, its extended-node action cycles $\{0,1,6\}$ and $\{2,3,5\}$ and fixes $\{4\}$. The full center space $V$ is the component-fixed part of the connected-centralizer center, and graph is the identity on these orbit coordinates. Hence $V_+=V\ne0$. To determine the possible proper derived supports, lift $s$ to the simply connected inverse image of a containing Levi. A nontrivial component yields a nontrivial commutator in the cubic central kernel, since semisimple centralizers in the simply connected ambient group are connected. In the Bourbaki basis, the fundamental coweight representing this kernel has nonintegral coefficients precisely at nodes $1,3,5,6$. The derived node set of the Levi must therefore contain these four nodes. Only nodes $2$ and $4$ can be added, and adding both gives the full group. The three proper possibilities have types $A_2^2$, $A_2^2A_1$, and $A_5$, by the $E_6$ root datum in \cite{CarterFiniteLie}. Thus the generic construction includes these component-$3$ parameters under full centralizer containment, rather than merely containment of $C^\circ$.

If $V_+=0$, the preceding component-$3$ argument forces $C$ to be connected. Let $I$ be the support of the nonzero affine alcove coordinates, with marks $m_0=1$ and $(m_1,\ldots,m_6)=(1,2,2,3,2,1)$. The root-lattice description in \cite{Feitdraft} gives
\[
 V\simeq\{(v_i)_{i\in I}\mid \sum m_iv_i=0\},\;
 \dim V=|I|-1,\;
 \dim V^\gamma=\#(I/\gamma)-1.
\]
Since $\dim V>0$ but $\dim V^\gamma=0$, the support $I$ is one graph orbit of length $2$. Thus $I=\{1,6\}$ or $I=\{3,5\}$, with affine coordinates $(1/2,1/2)$ or $(1/4,1/4)$, respectively. The square or fourth power of the graph-fixed lift is central and graph-fixed. Graph inverts the center of order dividing $3$, so this power is $1$. The parameters have order $2$ or $4$, and $p$ is odd. Their centralizers have types $D_5T_1$ and $A_3A_1^2T_1$. In both cases the full centralizer lies in $D_5T_1$. The center lines are generated by $\omega_1^\vee-\omega_6^\vee$ or $\omega_3^\vee-\omega_5^\vee$, with graph acting by $-1$. Retain the original longest-word, modulo-$4$ field, and Lang returns. The opposite parabolics are individually rational in split $E_6$ and exchanged by Frobenius in ${}^2E_6$. Since $|s|\in\{2,4\}$ is prime to $\ell$, these boundary cases occur only for odd $\ell$.
\end{proof}

\begin{lemma}\label{lem:E6-proper-Levi-generic-pair}
In the proper-Levi setting of Lemmas~\ref{lem:E6-proper-Levi-canonical-choice} and~\ref{lem:E6-proper-Levi-graph-boundaries}, the generic stable-radical construction gives the whole-block map \eqref{eq:E6-proper-Levi-whole-block-map}, with its actual defect endpoint, common mixed comparison and ordinary intermediate-block coefficients, including the component-$3$ sources.
\end{lemma}
\begin{proof}
Use the selected full-containing Levi $L^*$ and the actual finite group $J=L^F$. The complete integral series and block equivalence gives source $c$, ambient block $B$, and the same actual maximal-pair subgroup $D$. Its global and actual-normalizer correspondences are $R$ and $R_D$, with local endpoints $N_X(D)$ and $N_J(D)$. The actual-derived type-$A/D$ source gives $\Phi_c$ and the fixed whole-block map
\refstepcounter{equation}\label{eq:E6-proper-Levi-whole-block-map}\(\Omega_B=R_D\Phi_cR^{-1},\;\Irr_0(B)\xrightarrow{\Omega_B}\Irr_0(b_D).\)
The equivalence preserves heights, and $D$ need not be Sylow in $X$. Every $su$ in the whole series satisfies $C(su)\leq C(s)\leq L^*$, while individual ordinary projectors are used only in characteristic zero. Thus the same $\Omega_B$ is retained throughout the block rather than chosen separately for each $u$.

In the actual source supplement, let $T_1$ be the field-degree-zero kernel, including $J$ and the full implementing regular center. The geometric choice above makes the radical $U$ stable under $T_1$. The diagonal-$3$ action is the actual lifted-Levi action. The two cases of \cite[Section 10.2]{Feitdraft} supply a positive root $\psi$ and the actual relations $\psi K_b=K_{aba^{-1}}\psi$ and $\psi^m=K_{a^m}F$. In the twisted form, the graph--field return retains its original graph word. On $\mathbf G^m$, the wrapped cycle satisfies $\tau^m=\operatorname{diag}(K_{a^m})$, with $\widehat F=\tau^{-1}\operatorname{diag}(\psi)$. Choose the defect-normalizing lift by source-block conjugacy. The resulting finite action on the whole-block complex retains the actual $\widehat D\simeq D$, including when $m$ has an $\ell$- or $3$-part.

The integral Euler character and multiplicity-one source isotypic Hom give the global and source associated models. Each combined return uses the adjacent and wrapped tuple corrections of the GM construction. The same parabolic comparison transports a moved radical $U$, the source block, each primary color $u$, and the central root. Locally, use the specified Brauer corner followed by normalizer induction. The common-Hom cochains cancel through the two arrows in \eqref{eq:E6-proper-Levi-whole-block-map}, preserving the same mixed comparison on $\Omega_B$.

For the ordinary anchor, the genuine action on concentrated Morita cohomology gives the one-term upper Morita functor even when the quotient is divisible by $\ell$. To identify its upper Harris--Knorr square, retain the original permutation complex and its actual $\Delta\widehat D$ Brauer corner. An incompatible upper block projector acts as zero on the selected Morita cohomology. The twisted-sum Hom identification \eqref{eq:D-Rickard-Morita-Hom-detection} makes its composite base-nullhomotopic, and its Brauer image is therefore nullhomotopic. Local Morita nonvanishing identifies the matching upper block, as in \cite[Theorem 1.7, Lemma 1.20 and Remark 1.21]{RuhstorferJordan}. Consequently arbitrary inverse-factor coefficients pass through both arrows, including for nonnormal intermediate groups. Full regular-$3$ scalars and the actual field and inner returns remain in the same pair. This proves the generic case, including the disconnected component-$3$ sources.
\end{proof}

\begin{lemma}\label{lem:E6-proper-Levi-split-boundaries}
For the two split $E_6$ boundary sources in Lemma~\ref{lem:E6-proper-Levi-graph-boundaries}, the rational opposite sums and their Brauer images give the stated ordinary and mixed whole-block comparison on \eqref{eq:E6-proper-Levi-whole-block-map}, retaining all primary series and actual returns.
\end{lemma}
\begin{proof}
At either boundary in split $E_6$, the rational opposite parabolics have derived Levi $D_5$. Their radicals have $36-20=16$ positive roots, so $|U_\pm|=q^{16}$. For every ordinary source fiber of the whole block, full-centralizer containment gives irreducible Harish--Chandra induction. The opposite-sum calculation of \cite{Feitdraft} on the actual coset module yields $A_{+,-}A_{-,+}=q^{16}I$. It uses the same opposite intersection and single-coset evaluation on each fiber, torsion-freeness returns the identity to the integral bimodule. Normalize both sums by $q^{-8}$. Since $\ell\nmid q$, this is a rational $\mathcal O$-unit and introduces no coefficient square-root discrepancy.

Graph exchanges the two parabolics, while field and source actors reindex the same finite sums. Transport to the corresponding chamber and return with the normalized sum. The inverse relation gives the actual ordinary multiplication with the original source factor and all diagonal-$3$ and $a^m$ returns. The same maps on permutation geometry commute with Brauer construction, so the local normalization is their actual Brauer image with the same unit $q^{-8}$. Apply the preceding upper-block argument to these normalized operators. It gives the ordinary and mixed relation on \eqref{eq:E6-proper-Levi-whole-block-map} for both split boundaries, on the whole block and all its primary series.
\end{proof}

\begin{lemma}\label{lem:E6-proper-Levi-twisted-boundary-root}
For the two twisted $E_6$ boundary sources in Lemma~\ref{lem:E6-proper-Levi-graph-boundaries}, let $T_0\lhd T$ be the indicated strict odd-field layer with $T/T_0=C_m$, and choose $bT_0$ generating the two-group quotient with actual return $t=b^m$. The raw site operator has the whole-center norm \eqref{eq:E6-twisted-boundary-center-norm}. The stated common fixed-ring Hensel root $h$ normalizes its $m$th power while retaining $T_0$ covariance and the actual return.
\end{lemma}
\begin{proof}
For the two boundaries in ${}^2E_6(q)$, both $q$ and $\ell$ are odd, and $F=\gamma F_q$ exchanges $U_+$ and $U_-$. The actual source derived group is the corresponding rational $D_5$. The source assembly retains its graph return and all toral and isogeny cosets. The same whole-block complex has Morita cohomology and the actual common defect $D$. Its source contains every primary label $u$, beyond the single-series lists in the original boundary construction.

The field--graph image $E$ lies in the actual group $C_{2f}$. Let $T_0$ be the full preimage of its odd part, retaining $J$, the regular and proper actions, and the full implementing center. Then $T_0\lhd T$ in the source supplement, and $T/T_0=C_m$ is a $2$-group. The degree-zero kernel of $T_0$ contains no pure graph and preserves each of $U_+$ and $U_-$. The odd-field root in the original construction retains its actual return $a_0^{m_0}=t_0$. In the odd product model, $\widehat F_0$ exchanges the two product radicals. The finite cycle preserves the positive product and has the wrapped return $t_0$. The whole complex has a strict $T_0$ action. Its integral Euler and Hom constructions and the actual upper Brauer square give the ordinary and mixed pair, also when $\ell\mid m_0$.

Choose $bT_0$ generating $C_m$, with $b$ normalizing the actual $D$, and retain $t=b^m\in T_0$. The positive-degree tuple lift $Z_\bullet$ contains $a_0^jba_0^{-j}b^{-1}$ and its wrap word. In each coordinate it permutes the two radicals by the same bit $\epsilon_b$. The raw return on the site is $Q_b=\widehat F_0^{-\epsilon_b}Z_\bullet$. The negative power denotes a site isomorphism. This map returns the positive product radical, implements the actual $b$, and satisfies $T_0$ covariance. In the base Rickard homotopy category its excess is the whole-center unit
\refstepcounter{equation}\label{eq:E6-twisted-boundary-center-norm}\(Q_b^mT_t^{-1}=z\in Z(\mathcal O Jc)^\times.\)
The unit $z$ retains the inner, field, and graph norm data. It is not prescribed to be a scalar Gauss power.

Write $R=Z(\mathcal OJc)$ and $\iota=\operatorname{Ad}(Q_b)$.
The actual covariance makes $z$ fixed by $T_0$, by $\iota$,
and by the regular and proper source actions. Thus $z$ belongs
to their common fixed ring $\mathcal T\subseteq R$.
Work over a common complete splitting modular system with
residue field $k$. Since $c$ is primitive, $R$ is local.
The fixed ring $\mathcal T$ is finite and complete over
$\mathcal O$, contains $\mathcal O$, and has maximal ideal
$\mathcal T\cap\operatorname{rad}(R)$ and residue field $k$.
Indeed, an element outside that intersection is a unit of $R$,
and its inverse is fixed by the same actions. This identifies
the local ring in which the normalization is made.

Choose $\alpha\in k^\times$ with
$\alpha^m=\overline z^{-1}$. Such a root exists in the
common splitting residue field. Since $\ell\nmid m$,
the derivative $m\alpha^{m-1}$ is nonzero. Hensel lifting
therefore gives a unique $h\in\mathcal T^\times$ satisfying
$h^m=z^{-1}$ and $\overline h=\alpha$.
Because $h$ is fixed by $\iota$, the operator $T_b=Q_bh$
satisfies $T_b^m=T_t$ and extends the $T_0$ action on Morita
cohomology, retaining the actual return $t=b^m$.
This choice is made in the whole block center, not separately
on its ordinary constituents.
\end{proof}

\begin{lemma}\label{lem:E6-proper-Levi-twisted-boundary-blocks}
In the setting of Lemma~\ref{lem:E6-proper-Levi-twisted-boundary-root}, the actual Brauer-local root with the matched residue branch has the same combined-actor quotient line as the global root. The selected induced-complex corner gives the corresponding ordinary block comparison for the indicated intermediate groups and coefficients.
\end{lemma}
\begin{proof}
Take the $\Delta\widehat D$ Brauer corner of the original
complex, followed by its local geometric lift and normalizer
induction. The raw maps $b$, $t$, $Z_\bullet$ and $Q_b$ are
transported together, so the local norm $z_D$ satisfies
$\Br(z)=\overline{z_D}$. Choose the local Hensel root $h_D$
with residue $\Br(\alpha)$. The same simple-root uniqueness
then gives $\Br(h)=\overline{h_D}$. If the defect-normalizing
representative is $lb$, its return is
$(lb)^m=l\,b(l)\cdots b^{m-1}(l)b^m$ on both sides.
The Brauer comparison retains this word as well.

For a combined actor $y$, the root ratio $e_y=y(h)/h_{\rm target}$ is a scalar $m$-th root of unity on the primitive block. The global and local ratios have the same residue. Reduction on $\mu_m$ is injective because $\ell\nmid m$, so the two ratios agree. Their common quotient line on $T/T_0$, with its coefficient and intertwiner, cancels in the two-arrow and source Hom composition. This comparison does not require $m\mid\ell-1$ or that the actor fix fourth or higher $2$-power roots.

For the ordinary comparison, induce the strict $\Gamma_0=(X\times J^{\rm opp})\Delta T_0$ complex to $\Gamma=(X\times J^{\rm opp})\Delta T$. The normalized cyclic shift $S$ in the base homotopy category satisfies $S^m=1$. Its integral idempotent $e=m^{-1}\sum_{j=0}^{m-1}S^j$ selects the constructed $T$-extension on cohomology. The same Brauer residue selects its local extension. Only the $\ell'$-quotient $C_m$ is averaged, not the possibly $\ell$-divisible group $T_0$. The induced base complex is a sum of one-sided twists. By \eqref{eq:D-Rickard-Morita-Hom-detection}, an incompatible upper block projector composed with this corner is base-nullhomotopic before Brauer construction. The selected local Morita nonvanishing then identifies the same Harris--Knorr partner. Thus the ordinary relation uses this selected corner and the same mixed normalization for arbitrary coefficients and intermediate groups. The argument uses the strict induced complex and its selected cohomology. It does not require a strict action on the uninduced complex beyond $T_0$.
\end{proof}

\begin{proposition}\label{prop:E6-proper-Levi}
Let $X=E_{6,\mathrm{sc}}^\varepsilon(q)$, with
$\varepsilon=\pm1$, and let $\ell\nmid q$. Let $B$ be an
$\ell$-block with semisimple $\ell'$-parameter $s$ whose full
dual centralizer is contained in a proper rational Levi subgroup.
For a defect group $D$ of $B$ and its Brauer correspondent $b_D$
in $N_X(D)$, the map $\Omega_B=R_D\Phi_cR^{-1}$ constructed below
is an equivariant height-zero bijection preserving central
characters. Its associated pairs satisfy the full mixed
$\geq_b$ relation on the ordinary intermediate groups, including
the disconnected component-$3$ sources and the two central-line
boundary sources in each form.
\end{proposition}
\begin{proof}
Lemmas~\ref{lem:E6-proper-Levi-canonical-choice} and~\ref{lem:E6-proper-Levi-graph-boundaries} give the full-centralizer geometric choices. Lemma~\ref{lem:E6-proper-Levi-generic-pair} gives the generic whole-block pair, and Lemmas~\ref{lem:E6-proper-Levi-split-boundaries}, \ref{lem:E6-proper-Levi-twisted-boundary-root} and~\ref{lem:E6-proper-Levi-twisted-boundary-blocks} give the split and twisted boundary comparisons.

The whole family descends through its actual common central kernel $K$. Its $\ell$-part lies in $D$, and the $\ell'$-part makes $D$ the unique Sylow $\ell$-subgroup of $DK$. Perfectness excludes an additional action trivial modulo the center, so the required quotient normalizer agrees with $N_X(D)$ modulo $K$. The source preserves the full center and regular-$3$ scalars. Finally, \cite[Lemma 1.10]{ChenReduction} transports this same associated pair to the required implementing groups. The generic construction and the two boundary constructions therefore give the asserted relation for both $E_6$ forms.
\end{proof}

\section{Quasi-isolated blocks at the prime three}\label{sec:E6-isolated-three}

\begin{lemma}\label{lem:E6-isolated-three-defect-frame}
For the specified nonidentity quasi-isolated entries of $E_6^\epsilon(q)$ at $\ell=2,3$, the following hold.
\begin{itemize}
\item[(i)] The whole-block classification and maximal defect datum have the toral-by-relative-Weyl form stated below, at $\ell=3$, case $15$ is the indicated abelian-defect entry.
\item[(ii)] In case $15$ and its twisted counterpart, the actual central defect is cyclic and the normalizer is \eqref{eq:E6-case15-actual-normalizer}, retaining the reflection square and inversion action.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For nonidentity quasi-isolated parameters at $\ell=2,3$, use the whole-block classification of \cite[Theorem 1.2, Table 3 and Propositions 4.1--4.3]{KessarMalleHeightZero}, with the Ennola conversion for ${}^2E_6$. Retain the horizontal block divisions. Several ordinary cuspidal entries can belong to the same numbered block. In particular, a cuspidal row with $L=G$ and relative group $1$ is not separately declared a defect-zero block. For a quasi-central-defect pair $(L,\lambda)$, the specified maximal pair has actual defect $P$ in the corresponding normalizer, with
\(Z(L)^F_\ell\lhd D_c=C_P(Z(L)^F_\ell)\lhd P,\)
where $P/D_c$ is a Sylow $\ell$-subgroup of the relative Weyl group and $D_c/Z(L)^F_\ell$ is a Sylow $\ell$-subgroup of $L^F/(Z(L)^F_\ell[L,L]^F)$. For odd $\ell$, one has $D_c=Z(L)^F_\ell$. This identifies the toral-by-relative-Weyl defect in its actual normalizer. In the classification, $P$ is abelian precisely when the relative group has order prime to $\ell$.

At $\ell=3$, the nonidentity $3'$-quasi-isolated parameter is the involution with connected geometric centralizer $A_5A_1$. In the split table, first-period case 13 has full toral source and relative Weyl type $A_5A_1$. In second period, case 14 has relative Coxeter type $C_3A_1$, where $C_3$ denotes the rank-$3$ Coxeter type. Case 15 has source $A_5T_1$ with label $\phi_{321}$ and relative group $A_1$, hence abelian defect. Among the numbered bad-prime entries, only case 15 has abelian defect, by \cite[Proposition 4.3]{KessarMalleHeightZero}. The twisted cases interchange the first and second periods and $\Phi_1$ with $\Phi_2$. A tabulated Jordan label $\lambda=1$ is not substituted for the actual source character when the semisimple label is noncentral.

(ii) In split case 15, $q\equiv-1\pmod3$, so the usual group $X$ has trivial center. In the corresponding twisted case, $q\equiv1\pmod3$, and $Z(X)$ is again trivial. When the semisimple involution occurs, $p\geq5$. In the split case $p\equiv-1\pmod3$ and $f$ is odd, so the field-by-graph outer group is cyclic of order $2f$. In the twisted case the actual outer group is $C_{2f}$. These are the centerless usual universal covers. The extra covers are treated in Section~\ref{sec:E6-exceptional}.

Let $J=L^F$ be the actual $A_5T_1$ source, and let $\lambda$ have Jordan label $321$. Its central torus is negative in the split case and positive in the twisted case. The possible central component has order $3$, and Frobenius acts on it by inversion in these congruences. Hence it has no nontrivial rational $3$-component, and the actual central $3$-defect is cyclic, namely
\[
 D=Z(J)_3\simeq C_{3^a},\;
 3^a=(q+1)_3\text{ in the split case},\;
 3^a=(q-1)_3\text{ in the twisted case}.
\]
Its inertial index is $2$. The proper $e$-cuspidal source does not imply that the full involution centralizer lies in this Levi, so this quasi-isolated block is not assigned a whole-block proper-centralizer equivalence on that basis.

For the actual normalizer, take the highest root $\beta=(1,2,2,3,2,1)$. Its Cartan product is the second coordinate vector, and $\beta$ is orthogonal to the simple $A_5$ roots $\alpha_1,\alpha_3,\alpha_4,\alpha_5,\alpha_6$. Put $\nu=\beta^\vee=\omega_2^\vee$. Every root pairs with $\nu$ by $0$, $\pm1$, or $\pm2$, and no nonzero pairing is divisible by $3$. Thus a generator of $D$ has algebraic centralizer $L$. This centralizer is connected in the simply connected group. The actual normalizer is
\begin{equation}\label{eq:E6-case15-actual-normalizer}
 C_X(D)=J,\; N_X(D)=N_X(J)=J\langle n\rangle,
 \; n^2=\beta^\vee(-1),\; ndn^{-1}=d^{-1}.
\end{equation}
The rational rank-one reflection $n$ centralizes the derived $A_5$, with its lift in the original positive or negative rank-one torus frame. The root-line stabilizer modulo $W(A_5)$ is $C_2$. Conversely, $D$ is the characteristic central $3$-part of $J$, giving the reverse normalizer inclusion in \eqref{eq:E6-case15-actual-normalizer}. The formulas retain the actual square of $n$ and its inversion action on $D$.
\end{proof}

\begin{lemma}\label{lem:E6-isolated-three-cyclic-case15}
For case $15$ and its twisted counterpart in Lemma~\ref{lem:E6-isolated-three-defect-frame}, the actual cyclic-defect block has the stated real global and local characters. Its rooted cyclic correspondence gives the ordinary and mixed intermediate-block relations at $N_X(D)$ with every indicated coefficient.
\end{lemma}
\begin{proof}
Use the actual $A_5T_1$ source $J$, character $\lambda$, cyclic defect $D\cong C_{3^a}$ and normalizer reflection $n$ from Lemma~\ref{lem:E6-isolated-three-defect-frame}.

Write $\lambda=\alpha_s\rho_{321}$, with quadratic toral line $\alpha_s$ and rational unipotent flag and Hecke model $\rho_{321}$. The primitive quotient character is $\omega_2$, and $\langle\omega_2,\beta^\vee\rangle=2$. Hence $n^2$ lies in the derived center and acts as $1$ on $\lambda$. The unipotent model kills that center, and $\alpha_s$ kills the derived group. The rational model is unchanged by conjugation with $n$. Taking $n\mapsto\pm I$ therefore gives genuine rational extensions $\lambda_+$ and $\lambda_-$, with the actual square relation retained.

The $3$-primary quotient-torus map is a square and restricts to an isomorphism on $D$. For each $\xi\in\operatorname{Lin}(D)$, take its unique $3$-power quotient line $\alpha_\xi$. Since $\lambda$ kills $D$ and has defect zero on $J/D$, the source central-defect block has ordinary characters $\lambda\alpha_\xi$. The local correspondent in \eqref{eq:E6-case15-actual-normalizer} has
\(\lambda_+,\lambda_-,\;
 \operatorname{Ind}_{J}^{J\langle n\rangle}(\lambda\alpha_\xi)
       \;(\xi\ne1,\ \xi\sim\xi^{-1}).\)
The central-defect crossed product gives the required block of inertial index $2$. Its first two characters are rational, conjugation of the remaining characters is restored by $n$. Thus the entire actual local block is real, with all $3$-power colors and the original square retained.

Let $t\ne1$ be the corresponding $3$-element in the dual central torus. The additional $A_1$ root $\beta$ in $C(s)$ has $\beta(t)\ne1$, so the connected centralizer of $st$ has type $A_5$. Its component order divides $3$ and also embeds in the Levi's relative normalizer $C_2$. It is therefore trivial. Thus
\(C_{G^*}(st)=L^*,\;
 \chi_\xi=\epsilon R_L^G(\lambda\alpha_\xi)\)
is an ordinary irreducible under the full ordinary-centralizer hypothesis. This applies to the $st$-series. The $3'$-parameter of the block remains $s$.

The twists $\alpha_\xi$ agree on $3$-regular elements. The Lusztig character formula therefore gives this induction the same Brauer restriction as $R_L^G(\lambda)$, whose two constituents belong to case 15 by \cite[Proposition 4.3]{KessarMalleHeightZero}. Since $\chi_\xi$ is irreducible, it lies in that same block. The rank-one normalizer identifies $\xi$ with $\xi^{-1}$ and no other labels, giving $(3^a-1)/2$ distinct nonzero-color characters. Rationality of $\lambda$, opposite-parabolic duality, and $n$ restore their conjugates. Hence these characters are real.

At $t=1$, the two Jordan labels are $\rho_{321}\otimes1$ and $\rho_{321}\otimes\mathrm{St}_{A_1}$, with degree ratio $q$. Their induced sum is real, and their distinct degrees make each constituent real. The cyclic-block formula $k(B)=2+(3^a-1)/2$ shows that these and the nonzero-color characters comprise the entire block. The endpoint $a=1$ is included without requiring an intrinsic distinguished exceptional label. Realness is retained when an ordinary or coefficient actor transports $B$ to a family partner.

Apply the earlier real-cyclic-block argument to this block $B$ and its moving family, whose characters are real by the preceding construction. Its rooted normalizer chain and relative-cover complex are the same ones already specified. The exceptional-label dual rule uses realness only for these blocks. The nonexceptional partners and the multiplicity-one family retain the usual $3$-rational property. Outer Sylow layers prime to $3$ use the same upper complex and Brauer square. On outer-$3$ layers use the unique $3$-rational or real extensions and their unique covering blocks. The B\'ezout relative extraction and fixed Dade line \eqref{eq:D-triality-Sylow-correction} give the ordinary and mixed relation on the same rooted correspondence, at $N_X(D)$ and with all coefficients. The actual relative-cover complex of Section~\ref{sec:3D4-abelian-three} is constructed from the cyclic defect and its canonical normalizer chain. Its equivariant lift and identity Brauer corner apply to both case 15 rational forms, so both use the same cyclic-layer argument.
\end{proof}

\begin{lemma}\label{lem:E6-isolated-three-height-colors}
For the specified noncyclic cases $13$ and $14$ at $\ell=3$, let $H=C_{G^*}(s)^F$ be the full finite involution centralizer. The defect and height-zero degree valuations are \eqref{eq:E6-involution-three-heights}. A Jordan label $(st,\eta)$ has height zero precisely when \eqref{eq:E6-three-central-Sylow-color-test} holds, equivalently when $t$ is conjugate into the center of a Sylow $3$-subgroup of $H$ and $\eta$ has $3'$-degree.
\end{lemma}
\begin{proof}
For the noncyclic cases 13 and 14, set $Q=\varepsilon q$ as a signed integer in the valuation formulas, and let $H=C_{G^*}(s)^F$ be the full finite involution centralizer. In case 13, $Q\equiv1\pmod3$ and $a=v_3(Q-1)$. In case 14, $Q\equiv-1\pmod3$ and $a=v_3(Q+1)$. The toral-by-relative-Weyl defect of \cite{KessarMalleHeightZero} and the fundamental degrees give
\begin{equation}\label{eq:E6-involution-three-heights}
\begin{array}{c|ccc}
 &|X|_3&|H|_3=|P|&\chi(1)_3\ (\chi\in\Irr_0(B))\\\hline
 13&3^{6a+4}&3^{6a+2}&3^2\\
 14&3^{4a+2}&3^{4a+1}&3
\end{array}
\end{equation}
For $Q\equiv1\pmod3$, the extra valuations from the $E_6$ degrees $2,5,6,8,9,12$ sum to $4$, while those for $A_5A_1$ sum to $2$. For $Q\equiv-1\pmod3$, only even degrees contribute, giving extra sums $2$ and $1$. The rational central-isogeny kernel and cokernel cancel in the actual centralizer order. The block defect is the specified $P$, which need not be an ambient Sylow subgroup. The second-period $A_5$ core $321$ is the separate cyclic sector above and is not included in the maximal-defect source of case 14.

For a Jordan label $(st,\eta)$ in the whole noncyclic block, retain the full ordinary centralizer and its component-$3$ packet. The degree formula is $\chi(1)_3=|X|_3\eta(1)_3/|C_H(t)|_3$. Equivalently, a regular restriction packet of size $r=c/o$, with connected-label degree $d$ and component orbit $o$, has full-label degree $\eta(1)=od$. This gives the same degree after the regular restriction factor $1/r$ and retains the component-$3$ contribution. Theorem 1 and Corollary 2 of \cite{KessarMalleJordanDistribution} give this block distribution and its component packets. The common-Hom construction below supplies the comparison of associated representations.

By \eqref{eq:E6-involution-three-heights}, height zero is equivalent to
\refstepcounter{equation}\label{eq:E6-three-central-Sylow-color-test}\(|C_H(t)|_3=|H|_3,\;\eta(1)_3=1.\)
Indeed, the degree equation makes an integral $3$-power at least $1$ equal to a $3$-power at most $1$. The first condition is equivalent to conjugating $t$ into $Z(U)$ for a Sylow $3$-subgroup $U$ of $H$. A Sylow subgroup of $C_H(t)$ contains the central $3$-element $t$, and Sylow conjugacy identifies it with $U$. Conversely, $t\in Z(U)$ centralizes a full Sylow subgroup. Thus the labels to transport are the central-Sylow colors and the full $3'$-degree labels $\eta$.

The $A_5$ packets are two length-$3$ supports in the first period, or three length-$2$ supports permuted by $C_3$ in the second period, together with the $A_1$ torus. Retain their actual central-isogeny coordinates. If $t\ne1$ and $st$ is still quasi-isolated, the root classification allows only the ordinary parameter of order $2\cdot3$. Here $t$ has order $3$ and the centralizer is $A_1^4T_2$ with component group $C_3$. Higher $3$-power colors have a proper ordinary-centralizer Levi. These are facts about the ordinary series. The block's $3'$-parameter remains the involution $s$. The constructions below use the test to specify their normalizers, whole-block maps, and upper anchors. The test itself is not a block relation.
\end{proof}

\begin{lemma}\label{lem:E6-isolated-three-case14-local}
Let $p\ge5$, $\ell=3$, $Q=\epsilon q\equiv-1\pmod3$ and $a=v_3(Q+1)$. For the specified case-$14$ block and its Ennola counterpart, the actual defect is $P\cong(C_{3^a}\wr C_3)\times C_{3^a}$. The indicated normalizer inertia, Fong corner and height-zero local labels retain the actual source and outer returns. In particular $k_0(b)=3((3^a+3)/2)^2$.
\end{lemma}
\begin{proof}
Use the whole-block classification and height-zero color test of Lemmas~\ref{lem:E6-isolated-three-defect-frame} and~\ref{lem:E6-isolated-three-height-colors}.

Let $p\geq5$, $\ell=3$, $Q=\epsilon q\equiv-1\pmod3$ and $a=v_3(Q+1)$. We retain case 14 of the quasi-isolated classification and its Ennola counterpart. In this range the usual simply connected finite group $X$ is centerless. Write $S=X$. We construct the strong correspondence by the common $A_5A_1$ source, its actual local Fong corner, and the upper block comparisons described below.

Choose the torus $T$ and quadratic torus character $\theta$ of the case-14 block $B$. In the split form $|T|=\Phi_1(q)^2\Phi_2(q)^4$. The twisted form uses the Ennola conversion. The three-primary part $A=O_3(T)$ is $C_{3^a}^4$. An actual order-three permutation lift $u$ cyclically permutes the first three coordinates and fixes the fourth, and the specified defect group is
\(P=A\rtimes\langle u\rangle\cong(C_{3^a}\wr C_3)\times C_{3^a}.\)
This is the defect in the torus normalizer attached to $(T,\theta)$. It need not be Sylow in $S$. Every abelian subgroup of $P$ not contained in $A$ has order at most $3^{2a+1}<3^{4a}$. Thus $A$ is the unique largest abelian subgroup and is characteristic in $P$, while
\(Z(P)=A^u\cong C_{3^a}^2,\;
 P/P'\cong C_{3^a}\times C_3\times C_{3^a}.\)
The centralizer calculation for this torus gives $C_S(A)=T$. Since $A$ is characteristic in $P$, the group $N=N_S(P)$ lies in $N_S(T)$. In the rational root frame, $N_S(T)/T\cong W(F_4)$ for both forms. Put $T_o=O_{3'}(T)$, $C_o=C_{T_o}(u)$, and $L_w=\langle\bar u\rangle$. The commutator calculation gives $N_T(P)=AC_o$ and $C_S(P)=A^uC_o$. A lift of an element normalizing $L_w$ carries $P$ to another Sylow $3$-subgroup of the corresponding torus-by-$L_w$ group, coprime complement conjugacy in $T_o$ restores $P$. Thus the actual normalizer fits into
\(1\longrightarrow A C_o\longrightarrow N
 \longrightarrow N_{W(F_4)}(L_w)\longrightarrow1,
 \; C_S(P)=A^u C_o.\)
The extension retains its actual root-word and field returns. The Brauer root is determined by $\theta_o=\theta|_{C_o}$. Since $u$ acts coprimely on $T_o$, one has $T_o=C_o\times[T_o,u]$, and a $u$-invariant character is trivial on $[T_o,u]$. Restriction to $C_o$ is therefore injective on these invariant characters. The inertia group $I=N_N(\theta_o)$ projects onto $N_{W_\theta}(L_w)$, where $W_\theta=W(C_3)\times W(A_1)$. The relations are
\(I/(P C_o)\cong C_2^3,\; \bigl(\lvert N\rvert/\lvert I\rvert\bigr)_3=3.\)
Here $W(C_3)=C_2^3\rtimes S_3$, and the $S_3$ normalizer of $L_w$ gives the displayed $2$-quotient after including the $A_1$ factor. A Sylow $3$-subgroup of $W(F_4)$ has order $3^2$ and is abelian, giving $\bigl(\lvert N\rvert/\lvert I\rvert\bigr)_3=3$. Thus $P$ is Sylow in $I$ but need not be Sylow in $N$.

Let $M=C_S(c)$ for the chosen highest-root involution. Its finite derived product image is
\(K=\bigl(\mathrm{SL}_6^\epsilon(q)\times\mathrm{SL}_2(q)\bigr)/\langle(-I_6,-I_2)\rangle,
 \; \bigl(\lvert M\rvert/\lvert K\rvert\bigr)=2.\)
In the common root frame, $N_S(T,\theta)=N_M(T)$ and $I=N_M(P)$. Let $\Lambda_M$ be the quadratic character of $M/K$ and set $\Lambda_I=\Lambda_M|_I$. Its restriction to $C_o$ is $\theta_o$, including the actual root-word scalars. Twisting by $\Lambda_I$ and deflating $C_o$ identifies the Fong corner with the principal block of $P\rtimes C_2^3$, retaining the actual complement and returns.

The linear characters of $P$ are labelled by $(\xi,\zeta,\eta)$, of orders dividing $3^a$, $3$, and $3^a$, respectively. The three involutions act by independent inversion. At each zero coordinate choose a rational sign of its stabilizer, genuine permutation extensions and induction give all height-zero characters of the corner. After the $\Lambda_I$ twist, Fong induction from $I$ to $N$ gives the characters of the specified Brauer correspondent $b$. Their degrees have $3$-part $\bigl(\lvert N\rvert/\lvert I\rvert\bigr)_3=3$. The first and third coordinates each contribute $(3^a+3)/2$ labels, and the middle coordinate contributes $3$. Hence $k_0(b)=3((3^a+3)/2)^2$. The inversion orbits and rational stabilizer signs give real local characters. Field and Galois actors retain their actual power action on the $3$-power roots.
\end{proof}

\begin{lemma}\label{lem:E6-isolated-three-case14-map}
In case $14$ and its Ennola counterpart, use the actual local source of Lemma~\ref{lem:E6-isolated-three-case14-local}. The indicated Jordan and type-$A$ maps define an ordinary- and $\mathcal H_3$-equivariant whole-set map $\Omega_B$ with the stated real color labels. At the zero color the actual rational flag and source models give the indicated relative comparison on this same pair.
\end{lemma}
\begin{proof}
The block distribution of \cite[Theorem 1 and Corollary 2]{KessarMalleJordanDistribution} gives a height-preserving numerical Jordan map $\Irr_0(B)\xrightarrow{J_B}\Irr_{3'}(B_0(M))$, with $3$-part degree ratio $3$. This map alone does not supply the character-triple or block relations. The preceding height criterion gives toral colors $x,y\in\mu_{3^a}$, each modulo inversion. On the $A_5$ side, $x=1$ gives the six hooks $(6-r,1^r)$ for $0\le r\le5$. If $x\ne1$, the rational $A_2(q^2)$ centralizer gives the three partitions of $3$. On the $A_1$ side, $y=1$ gives $1$ and Steinberg, while $y\ne1$ gives one toral label. For $r=2k+\delta$, the hook's two-runner description uses runner $1-\delta$ and $S_3$ label $(3-k,1^k)$. The trivial and sign $S_3$ labels correspond to the two signs above $\zeta=1$. The standard label corresponds to the nontrivial $\zeta$ orbit.

Use the principal-block strong systems for the two type-$A$ factors, descend through their common central kernel of order $2$, and apply the specified Clifford transfer through $K\triangleleft M$. Since $P\le K$, the Frattini argument gives $M=K N_M(P)$, so the transfer endpoint is $I=N_M(P)$. With the same packet convention, this provides the source map
\(\Irr_{3'}(B_0(M))\xrightarrow{\Phi_M}\Irr_{3'}(B_0(I)).\)
Define the whole-set map by
\(\Omega_B(\chi)=\operatorname{Ind}_I^N\bigl(\Lambda_I\,\Phi_M(J_B(\chi))\bigr).\)
The fixed source conventions match all the preceding labels. Root-restoring words lie in the actual normalizer $N$, two choices differ by an element of $I$. With the stated covariance of the Jordan and type-$A$ sources, the map is equivariant under ordinary and $\mathcal H_3$ actions, including mixed returns. The same source models give real matched characters. Invert the toral colors $x,y$ and retain the type-$A$ partition labels. For $x=y=1$, use the rational models.

Let $E$ be the ordinary inertia in the pinned outer group, with $Y=S\rtimes E$ and $H=M\rtimes E$. Put $\rho=J_B(\chi)$ and $\vartheta=\Lambda_M\rho$. For $x=y=1$, the source has six hook labels and two $A_1$ labels. The rational flag models use the longest-Hecke square exponent $15+\sum_{(i,j)\in(6-r,1^r)}(j-i)=30-6r$. Hence the normalization is the integral power $q^{3(5-r)}$. The $A_1$ and quadratic-character extensions use their prescribed actual outer operators. Together with the rational global models, these supply the zero-color comparison on the same pair $\chi,\vartheta$.
\end{proof}

\begin{lemma}\label{lem:E6-isolated-three-case14-comparison}
In case $14$ and its Ennola counterpart, the whole-set map $\Omega_B$ of Lemma~\ref{lem:E6-isolated-three-case14-map} has the full mixed and ordinary intermediate-block comparisons on the actual defect $P$ and Brauer correspondent $b$, including all nonzero colors and inverse-factor coefficients.
\end{lemma}
\begin{proof}
Use the local source, colors and pinned outer inertia of Lemmas~\ref{lem:E6-isolated-three-case14-local} and~\ref{lem:E6-isolated-three-case14-map}.

For $(x,y)\ne(1,1)$, the full ordinary centralizer lies in a common proper Levi of type $A_5T_1$, $A_2^2A_1T_1$, or $A_2^2T_2$, according to the colors. Choose the common primal Levi $L\le M\le S$ and the same source character $\beta$, so that signed ordinary Lusztig induction to $S$ and $M$ gives $\chi$ and its $\Lambda_M$-twisted partner $\vartheta$. The common-Hom construction compares their relative extensions using this source, a common cocharacter, and the actual field or graph return. An auxiliary coefficient prime selects the ordinary $st$-series. This does not by itself assert a whole-$3$-block Morita equivalence. The full-centralizer containment in the ordinary $st$-series makes both inductions irreducible with cohomological multiplicity one. Take the same source-restoring word in the two finite-action tuples, with one cocharacter defining $U_S$ and $U_M=U_S\cap M$. The integral Euler characters and parabolic transport then give two relative models with the same source factor and comparison. Taking Hom over that source cancels its cochains and gives the $\geq_c$ pair. This uses an auxiliary coefficient prime only for the ordinary series and makes no assertion of a whole-$3$-block Morita equivalence. Align the chosen $M$-source models by the same cochain, then apply the quadratic twist and actual Fong induction. If a mixed return moves the Brauer root, restore $\theta_o$ in $N$, two restorers differ by an element of $I$. The full mixed comparison is thereby retained on the same $\Omega_B$.

For the outer-$2$ part, the packet model gives two scalar signs on $A$, with one common sign on the first three coordinates and one on the fourth. The actual Sylow-$2$ lift also retains the full kernel word in $C_2^3$, including the transposition which inverts $u$. After removing the corresponding kernel action, the remaining $2$-power automorphism fixes $A$ and $P/A$. Such automorphisms form a $3$-group, being determined by the allowed derivation $u\mapsto au$. Consequently the remainder acts trivially on $P$. The lift also fixes the chosen $C_2^3$ complement, so its action on the whole $P\rtimes C_2^3$ corner is inner. The $\Lambda_M$ extension and Fong matrix factor retain this innerness. Innerness on the whole local block algebra makes the local ramification group equal to the full outer-$2$ layer. By \cite[Corollary 3.15]{MuraiNormalBlocks}, the global Dade group is likewise the full layer. Choose the upper local block corresponding to the given global extension by Harris--Kn\"orr. The restriction bijection of \cite[Theorem 4.1]{MuraiNormalBlocks} gives the unique extension of the prescribed local character in that block. Its quotient by the original local extension is the canonical correction line. A mixed return moves both prescribed extensions and their matched blocks by the same quotient line, uniqueness therefore makes the correction mixed-fixed. It is already defined on the full layer, so no extension of roots from a proper subgroup is required.

On each odd cyclic outer Sylow layer, use the real extensions and real covering blocks, including the normal $3$-layer. The source's Sylow extraction combines these corrections without changing $\Omega_B$. The whole local algebra calculation gives the full outer-two Dade group, and the unique extension in its matched cover gives a mixed-fixed correction on that full layer. Together with the odd real-cover anchors, Lemmas~\ref{lem:sylow-mixed-correction} and \ref{lem:common-dade-error} give $\geq_b$ for case 14 and its Ennola partner on the same $\Omega_B$. Here $P$ and $b$ remain the specified defect group and Brauer correspondent.
\end{proof}

\begin{lemma}\label{lem:E6-isolated-three-case13-local}
Let $p\ge5$, $\ell=3$, $Q=\epsilon q\equiv1\pmod3$ and $a=v_3(Q-1)$. In the specified noncyclic case $13$ and its Ennola counterpart, the actual defect is $P=A\rtimes C_3^2$ with the indicated characteristic torus part and $Z(X)\le P'$. The actual Fong inertia has index $3$ in $N_X(P)$ and the stated local height-zero labels. All height-zero characters have trivial central-$3$ character.
\end{lemma}
\begin{proof}
Use the full-centralizer height-zero criterion of Lemma~\ref{lem:E6-isolated-three-height-colors}, retaining the actual rational center and source fibers.

For the first-period noncyclic block, let $p\ge5$, $\ell=3$, $Q=\epsilon q\equiv1\pmod3$, and $a=v_3(Q-1)$. Use case 13 and its Ennola counterpart. Write $X=E_{6,\mathrm{sc}}^\epsilon(q)$, let $B$ be the specified block, and put $Z=Z(X)$ of order $3$. Work on $X$ before passing to $S=X/Z$, retaining the diagonal-$3$ automorphism and its actual lift in the upper ambient groups.

Let $M=C_X(c)$ be the highest-root involution centralizer. Its finite product image $(\mathrm{SL}_6^\epsilon(q)\times\mathrm{SL}_2(q))/\mu_2$ has index two in $M$. In the specified torus write
\[
 A=\{(z_1,\ldots,z_6)\in\mu_{3^a}^6\mid \prod_i z_i=1\}\times\mu_{3^a},\;
 U=\langle(123),(456)\rangle\cong C_3^2,\; P=A\rtimes U.
\]
The permutation elements are actual determinant-one lifts, and the case-13 defect is $P$, with $|A|=3^{6a}$ and $|P|=3^{6a+2}$. Let $K\le P$ be abelian and let $V$ be its image in $U$. Then $|K|\le|A^V||V|$. For nontrivial $V$, the fixed-coordinate estimates give the bounds $3^{4a+1}$, $3^{2a+2}$, or $3^{2a+3}$. Each is smaller than $|A|$, including when $a=1$. Thus $A$ is the unique largest abelian subgroup and is characteristic in $P$.

If $V_i$ is the product-one subgroup on the $i$th triple, then $[A,u_i]=V_i$ and
\(P'=V_1\times V_2,\; |P'|=3^{4a},\;
 P/P'\cong C_{3^a}^2\times C_3^2.\)
The central generator $(\zeta I_6,1)$ has $\zeta^3=1$ and belongs to $V_1V_2$, so $Z\le P'$. The height-zero central-character lemma \cite[Lemma 3]{KessarLinckelmannDadeAM} says that a central $3$-character covered by a height-zero character extends linearly to the defect group. Every such character is therefore trivial on $Z\le P'$, both for $B$ and its Brauer correspondent. With $\bar P=P/Z$, the full preimage of $\bar P$ in $X$ is $P$, and the actual quotient endpoint is $N_S(\bar P)=N_X(P)/Z$. The faithful central-$3$ height-zero fiber is empty, but the diagonal-$3$ direction remains in the outer action.

The height criterion places the dual color $t$ in the center of a Sylow $3$-subgroup of the involution centralizer. The rational lift criterion for the trivial $Z$-fiber gives a rational simply connected dual lift $\widetilde t$. Its commutators with the two triple permutations lie in the ambient $\mu_3$. Each permutation fixes the other triple, so these commutators are $1$ on that triple and hence are trivial. Thus the $A_5$ coordinates of $\widetilde t$ have the form $(x,x,x,w,w,w)$ with $(xw)^3=1$. Multiplication by the unique suitable central cube root gives $w=x^{-1}$. A nontrivial component of order $3$ would send the multiset with values $x,x^{-1}$ to its multiple by a nontrivial cube root. Such a multiplier has orbits of length $3$ on nonzero values, so it cannot preserve a multiset with at most two distinct values. The full centralizers for these height-zero colors are therefore connected. Their diagonal packets have size $1$, and the corresponding height-zero characters are diagonal-invariant. This conclusion is limited to the present family.

Put $N=N_X(P)$, $T_o=O_{3'}(T)$ and $C_o=C_{T_o}(U)$. The torus-centralizer calculation gives $N\le N_X(T)$ and, in the rational Weyl group $W(E_6)$,
\(C_X(P)=A^U C_o,\;
 1\longrightarrow A C_o\longrightarrow N\longrightarrow N_{W(E_6)}(U)\longrightarrow1.\)
Here $|A^U|=3^{2a+1}$ and $Z\le A^U$. Retain the actual lifts and norm words in this extension. For the quadratic Brauer root $\theta_o$, let $I=N_N(\theta_o)$. Coprime action makes restriction $\Irr(T_o)^U\to\Irr(C_o)$ injective, and the common $A_5A_1$ root frame gives
\(I=N_M(P),\; I/(P C_o)\cong D_8\times C_2,\; \bigl(\lvert N\rvert/\lvert I\rvert\bigr)=3.\)
The index $\bigl(\lvert N\rvert/\lvert I\rvert\bigr)=3$ is the orbit size of the nontrivial quadratic weights in the indicated $A_2^3$ frame. In particular, $P$ is Sylow in $I$, while $N$ has a larger Sylow $3$-subgroup. Local height-zero degrees have $3$-part $3$, global height-zero degrees have $3$-part $3^2$.

Let $\Lambda_M$ be the quadratic line of the index-$2$ product image in $M$, and put $\Lambda_I=\Lambda_M|_I$. It extends $\theta_o$ and kills $Z$. After twisting and deflating $C_o$, the local Fong corner is the principal block of $P\rtimes(D_8\times C_2)$. Write the linear $P$-labels as $(\xi,\eta,\zeta_1,\zeta_2)$, of orders dividing $3^a$, $3^a$, $3$, and $3$. Two sign generators invert $\zeta_1$ and $\zeta_2$. The triple swap inverts $\xi$ and exchanges the two $\zeta$ labels, while the final involution inverts $\eta$. Rational stabilizer models and induction give the full local height-zero family. For $\xi=1$, the two $\zeta$ coordinates give $5+2+2=3^2$ labels. Each nonzero inversion orbit of $\xi$ also gives $3^2$ ordered labels. Consequently $k_0(b)=3^2((3^a+1)/2)((3^a+3)/2)$. The nonreal labels remain. For $\xi\ne1$, complex conjugation exchanges the two packet labels.
\end{proof}

\begin{lemma}\label{lem:E6-isolated-three-case13-comparison}
In noncyclic case $13$ and its Ennola counterpart, the whole-block map built from the local source of Lemma~\ref{lem:E6-isolated-three-case13-local} gives the ordinary and mixed intermediate-block comparisons on the actual defect normalizer. The construction retains the ordered nonzero-color labels, central quotient, diagonal cube, field and graph returns, and every indicated coefficient.
\end{lemma}
\begin{proof}
The global colors $x,y\in\mu_{3^a}$ are taken modulo inversion. For $x=1$, the $A_5$ side has $3^2$ labels of $3'$-degree. Six place a partition of $2$ on one core-tower runner, and three place a singleton on each of two runners. For $x\ne1$, the centralizer has two rational $A_2^\epsilon(q)$ factors, each with three labels. Retain their ordered pair. For $y=1$, the $A_1$ side gives $1$ and Steinberg, and otherwise it gives one toral label. Complex conjugation and ordinary graph action exchange the two $A_2$ labels in the nonzero-$x$ family. The character is real precisely when the labels agree.

Use the block-distribution map $\Irr_0(B)\xrightarrow{J_B}\Irr_{3'}(B_0(M))$, preserving these labels. The first-period type-$A$ source $\Phi_M$ retains the common $\mu_2$ quotient and the actual index-$2$ Clifford step. Define the map by
\(\Omega_B=\operatorname{Ind}_I^N\circ(\Lambda_I\,\cdot)\circ\Phi_M\circ J_B.\)
Its domain and codomain consist of characters trivial on $Z$, so the same map descends to $S$ and $N_S(\bar P)$. The ordinary and $\mathcal H_3$ covariance uses the same toral power action, rational coefficient models, and actual root-restoring words. In particular, the diagonal lift and its cube remain in the upper ambient group. The numerical Jordan correspondence supplies labels. It does not by itself supply a block-triple comparison.

The zero color has $2\cdot3^2$ labels. For the two labels with $A_5$ partition $321$, the split source retains the common $\sqrt q$ normalization. If $f$ is even, $\sqrt q$ is integral. If $f$ is odd, $Q\equiv1\pmod3$ in the split form gives $p\equiv1\pmod3$, and the specified quadratic line is $\mathcal H_3$-fixed. In the twisted form, the cuspidal $A_5$ parabolic source supplies both upper models and their common Galois line. Their common Hom cancels that source line. For the other zero-color labels use the rational extensions, retaining the actual diagonal and field returns.

For nonzero colors use the common proper ordinary Levi of type $A_5T_1$, $A_2^2A_1T_1$, or $A_2^2T_2$, with the same source character on the $X$ and $M$ sides. The common-Hom construction retains the diagonal cube, field norm, and graph return. In particular, a mixed return inverting $x$ also exchanges the ordered $A_2$ labels. The two labels need not be equal. Full-centralizer containment in the ordinary $st$-series gives multiplicity one on both induction arrows. The finite-action Euler models use the same source kernel, diagonal cube, field norm and graph-restoring word. Their common-Hom multiplicity spaces therefore have equal factors and mixed comparisons, since the source cochain cancels. This gives the full $\geq_c$ comparison on the fixed pair. This concerns the ordinary $st$-series and does not assert a whole-$3$-block Morita equivalence.

For the outer $3$-layer, use the canonical $3'$-determinant extensions of the $M$- and $I$-source characters, transporting them through the same common Hom and Fong induction. These extensions retain the actual diagonal and field returns. The outer $3$-group may be noncyclic. Unique covering blocks in normal $3$-extensions give the ordinary anchors. For an outer prime $v\geq5$, the $3$-adic scalar action on $A$ is trivial because its finite unit group has order divisible only by $2$ and $3$. After the constant Weyl correction, this prime-to-$3$ actor fixes $A$ and $P/A$. The remaining automorphisms are a $3$-group of derivations, so the actor is trivial on $P$. The actual Hall lift fixes the complement as well. Its action on the local block algebra is therefore inner. Lemma~\ref{lem:common-dade-error} gives a mixed-fixed canonical $v$-power discrepancy $\tau_v$. Galois cubing gives $\tau_v^3=\tau_v$, and $v\ge5$ forces $\tau_v=1$.

For the outer $2$-layer, put $J_2=\ker(E_2\to\operatorname{Aut}(Z))$, where $E_2$ is the ordinary inertia in the pinned field--graph frame. On the whole local block, including positive-height central fibers, the source identifies the Dade image with $J_2$. Its label analysis gives either $E_2=J_2$ or an actual graph complement $E_2=J_2\times\langle\gamma\rangle$. The canonical correction on $J_2$ is a mixed-fixed sign. In the second case extend it trivially across $\gamma$. The sign on $J_2$ is canonical. It compares the prescribed local extension with the unique extension in the Harris--Kn\"orr correspondent of the chosen global cover. Mixed transport moves both by the same line, and Galois cubing makes its square $1$. The displayed graph complement is preserved by the mixed normalizer, so extending the sign trivially across that complement preserves its invariance. Lemma~\ref{lem:common-dade-error} gives all intermediate coefficients on this layer. Lemma~\ref{lem:sylow-mixed-correction} then combines the coherent Sylow corrections on the same $\Omega_B$ pair and gives its $\geq_b$ relation. Only after this whole-block step is the common central subgroup $Z$ factored out.
\end{proof}

\begin{proposition}\label{prop:E6-isolated-three-construction}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ with $q$ odd and $3\nmid q$. The quasi-isolated $3$-blocks with involution head and connected centralizer of type $A_5A_1$ admit height-zero correspondences satisfying the ordinary and mixed block relations. This includes the cyclic $A_5T_1$ source with label $\phi_{321}$ and both noncyclic source blocks.
\end{proposition}
\begin{proof}
Use the whole-block classification and maximal defect datum of Lemma~\ref{lem:E6-isolated-three-defect-frame}. In its abelian case $15$ and twisted counterpart, retain the actual $A_5T_1$ source $J=L^F$, source character $\lambda$ with Jordan label $321$, cyclic central defect $D\cong C_{3^a}$ and its normalizer reflection $n$ in \eqref{eq:E6-case15-actual-normalizer}. The noncyclic cases $13,14$ are treated separately below.

Lemma~\ref{lem:E6-isolated-three-cyclic-case15} gives the actual cyclic case-$15$ comparison in both rational forms, including the real characters, rooted map, mixed actors and intermediate coefficients.

For noncyclic cases $13$ and $14$, use $Q=\epsilon q$, the full finite involution centralizer $H=C_{G^*}(s)^F$ and the height-zero color criterion \eqref{eq:E6-three-central-Sylow-color-test} from Lemma~\ref{lem:E6-isolated-three-height-colors}. The same lemma records the signed-period valuations and actual component packets.

For case $14$ and its Ennola counterpart, put $Q=\epsilon q\equiv-1\pmod3$, $a=v_3(Q+1)$ and $S=X$. Retain the actual torus $T$, $A=O_3(T)$, defect $P=A\rtimes\langle u\rangle$, normalizer $N$, highest-root involution centralizer $M$, Fong inertia $I=N_M(P)$ and source lines $\Lambda_M,\Lambda_I$ of Lemma~\ref{lem:E6-isolated-three-case14-local}. Its local height-zero labels and actual outer returns are used in the global comparison.

Lemma~\ref{lem:E6-isolated-three-case14-map} gives the actual case-$14$ whole-set map $\Omega_B$ through the Jordan map $J_B$ and source map $\Phi_M$, including the zero-color comparison. For the comparison retain the colors $(x,y)$, the pinned outer inertia $E$, $Y=S\rtimes E$, $H=M\rtimes E$, and $\rho=J_B(\chi)$, $\vartheta=\Lambda_M\rho$.

Lemma~\ref{lem:E6-isolated-three-case14-comparison} completes case $14$ and its Ennola counterpart on the actual $\Omega_B$, defect $P$ and Brauer correspondent $b$.

For case $13$ and its Ennola counterpart, put $Q=\epsilon q\equiv1\pmod3$, $a=v_3(Q-1)$, $Z=Z(X)$ and $S=X/Z$. Use the actual involution centralizer $M$, defect $P$, torus part $A$, permutation group $U$, normalizer $N$, Fong inertia $I$ and source lines $\Lambda_M,\Lambda_I$ of Lemma~\ref{lem:E6-isolated-three-case13-local}. Its height-zero labels have trivial central-$3$ character, while the diagonal-$3$ outer action is retained.

Lemma~\ref{lem:E6-isolated-three-case13-comparison} completes the whole-block case-$13$ and Ennola comparisons on the actual defect normalizer, with the diagonal and field--graph returns retained.
\end{proof}

\section{Nonprincipal unipotent blocks at the prime three}\label{sec:E6-nonprincipal-three}
\begin{lemma}\label{lem:E6-three-nonprincipal-A5}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ with $3\nmid q$ and put $Q=\epsilon q$. If $Q\equiv-1\pmod3$, the indicated $A_5$ source has cyclic defect and the actual normalizer and real labels below. Its rooted cyclic-defect pairing has the stated mixed comparison and ordinary intermediate-block relations.
\end{lemma}
\begin{proof}
Suppose $Q\equiv-1\pmod3$ and put $d=3^a=(Q+1)_3$. The rational Levi is $\Phi_2.A_5(q)$ in the split form and $\Phi_1.{}^2A_5(q)$ in the twisted form, with the actual central-$2$ gluing retained. Its unipotent source $\lambda$ has partition $321$, central $3$-defect, and relative group $C_2$. The prescribed defect is $D=Z(L)^F_3\cong C_d$. In this congruence range the usual cover is centerless and its actual field--graph outer group is cyclic. The small extra-cover entry is separate.

Take the highest root $\beta$ orthogonal to the $A_5$ roots. Its cocharacter supplies the rank-one torus. For every nonidentity element of $D$, the nonzero root pairings with $\beta^\vee$ are $\pm1$ or $\pm2$ and remain nontrivial on that odd $3$-power element. Consequently
\(C_X(D)=L,\; N_X(D)=N_X(L)=L\langle n_\beta\rangle,\; N_X(D)/L\cong C_2.\)
The rational representative $n_\beta$ inverts the torus and preserves $\lambda$. Its square is the derived central involution $\beta^\vee(-1)$, which acts trivially on $\lambda$. This gives the two rational local extensions while retaining the actual group relation for $n_\beta^2$.

For $t\ne1$ in the dual central $3$-torus, the full ordinary centralizer is $L^*$. The corresponding ordinary characters have the form
\(\chi_{[t]}=\pm R_L^X(\lambda\theta_t),\; [t]=\{t,t^{-1}\},\)
where the sign is chosen for positive degree. The same normalizer element inverts $t$ and fixes the rational source $\lambda$, so each $\chi_{[t]}$ is real. At $t=1$ there are two rational unipotent labels. These and the $(d-1)/2$ nonzero inverse-pair labels account for the cyclic-block number $k(B)=2+(d-1)/2$. Hence the entire ordinary block is real. The local correspondent has the two rational extensions and the nonzero inverse-pair labels, all real. Field action sends $[t]$ to $[t^p]$, and the actual graph and field returns remain part of the model.

Use the rooted cyclic-defect normalizer-chain correspondence $\Omega$ for this local source. The construction uses relative-cover complexes and their Brauer/Harris--Kn\"orr anchors on outer layers prime to $3$. On the outer $3$-layer it uses the prescribed unique real or $3$-rational extension and unique covering block. The common projective labels and central scalars are transported through the actual power returns. The relative-cover complex has the identity Brauer corner on $C_X(D)$ and gives the prime-to-$3$ upper-block identities. The unique extensions anchor the outer-$3$ layer. Lemma~\ref{lem:sylow-mixed-correction} joins these corrections on the same $\Omega$, and Lemma~\ref{lem:common-dade-error} gives every ordinary intermediate group and coefficient. The ordinary full-centralizer containment is used for each $t\ne1$, not as a claimed Levi Morita equivalence for the whole unipotent block.
\end{proof}

\begin{lemma}\label{lem:E6-three-nonprincipal-D4-normalizer}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ with $3\nmid q$, put $Q=\epsilon q$, suppose $Q\equiv1\pmod3$ and put $a=v_3(Q-1)$. The $D_4$ source has the indicated actual defect and normalizer, six local labels and diagonal action. The case $a=1$ retains its extra quaternionic complement and the stated source convention.
\end{lemma}
\begin{proof}
Suppose $Q\equiv1\pmod3$, put $a=v_3(Q-1)$, and take the nonprincipal block with $D_4$ cuspidal unipotent source. Its central $3$-torus is $A\cong C_{3^a}^2$, and the specified defect group has order $3^{2a+1}$. The actual triality lift acts on $A$ by
\(\mu(u,v)=(v,(uv)^{-1}),\; P=A\rtimes\langle y\rangle,\; |y|=3.\)
The relation $1+\mu+\mu^2=0$ gives $(ty)^3=1$ for torus elements $t$ in the chosen triality frame, identifying the split extension with the actual defect. Its center is $Z(P)=Z(X)\cong C_3$, and $Z(X)\le P'$, where $P'=(\mu-1)A$ has order $3^{2a-1}$ and $P/P'\cong C_3^2$. The central-character lemma used above shows that the global and local height-zero characters kill $Z(X)$. Their exact quotient normalizer is $N_X(P)/Z(X)$, while the diagonal-$3$ actor remains in the upper group.

For $a\ge2$, an abelian subgroup not contained in $A$ has order at most $3^2<|A|$, so $A$ is the unique largest abelian subgroup and is characteristic in $P$. At $a=1$ this uniqueness fails, and the local normalizer retains an extra quaternionic complement. The maximal-pair source must have defect zero on its centralizer factor. The alternative $\operatorname{PGL}_3^\epsilon(q)$ factor has no $3$-defect-zero character. Its index-$3$ subgroup has its defect-zero characters extendible by \cite[Lemma 6.12]{AnHissLubeckF4}, whereas Clifford theory would require a nontrivial orbit of length $3$. Thus the source selects the $G_2(q)$ factor. With $H=G_2(q)$ and the actual defect-zero source character $\theta$,
\[
 N_X(P)=N_0\times H,\;
 N_0=\begin{cases}P\rtimes C_2,&a\ge2,\\ P\rtimes Q_8,&a=1,\end{cases}
 \; b=B_0(N_0)\otimes\operatorname{bl}(\theta).
\]
The height formula gives $\Irr_0(b)=\Irr_{3'}(N_0)\otimes\theta$. Indeed, $\theta(1)_3=|H|_3$ and $|N_X(P)|_3=|P||H|_3$. Thus $\theta(1)$ itself need not be prime to $3$. The maximal Brauer pair fixes $\theta$ under the relevant ordinary and mixed returns.

There are six local labels. If $a\ge2$, the trivial character of $P/P'$ has two extensions and the $3^2-1$ nonzero linear characters form four inverse pairs, giving degrees $1,1,2,2,2,2$. If $a=1$, the zero orbit gives the five irreducible characters of $Q_8$ and the nonzero orbit gives one induction of degree $2^3$. The degrees are $1,1,1,1,2,2^3$. These characters are rational-valued, but rational values of the quaternionic degree-$2$ character do not by themselves give rational matrices. The model uses matrices over a field fixed by $\mathcal H_3$.

The diagonal-$3$ actor fixes three labels and cycles the other three in either case. The global labels are the relative $D_4$ labels $U_1,U_\epsilon,U_r$ and a packet $C_j$ indexed by $j\in\mathbb F_3$. Choose the graph-fixed packet origin on both sides and define one $\Omega$ by matching the fixed labels through their common source, then transporting the moving labels by the actual diagonal actor. For $a=1$, the fixed local labels are the trivial, quaternionic degree-$2$, and degree-$2^3$ labels in that source convention. This choice is not inferred from degree alone.
\end{proof}

\begin{lemma}\label{lem:E6-three-nonprincipal-D4-blocks}
In the setting of Lemma~\ref{lem:E6-three-nonprincipal-D4-normalizer}, the common source model compares the fixed and moving labels with their selected local partners, retaining the actual component returns. The stated mixed-fixed Sylow corrections give the ordinary intermediate-block and coefficient relations, including the quaternionic boundary.
\end{lemma}
\begin{proof}
For the split fixed labels, the relative algebra is $\mathcal H(A_2,q^4)$. Retain its degree-$2$ factor before taking the selected Hom corner. Its longest intertwiner has square $q^{12}$, so normalization by $q^6$ gives square $1$. The source bridge compares this corner with the corresponding local fixed model, including the quaternionic model when $a=1$. In the twisted form, use the graph-stable models and odd field layer instead of the split Harish--Chandra module. For the moving packet, the ordinary proper-Levi source and its actual component operator $u$ give the characteristic-zero projectors
\(e_j=\frac{1+\omega^{-j}u+\omega^{-2j}u^2}{3},\; \omega=\zeta_3.\)
These select the individual ordinary components $C_j$ and are not integral characteristic-$3$ block idempotents. Their diagonal transport sends $j$ to $j+1$, while the actual cube, graph square, and field return are retained. The auxiliary cyclic $D_4$--$G_2$ source bridge supplies the common comparison line. The global and local packet spaces use this same component operator $u$ and the same projectors $e_j$. Transporting the common source line therefore intertwines the corresponding $j$-summands, and the actual diagonal actor transports the intertwiner from $j$ to $j+1$. Hence the same line compares every $C_j$ with its selected local partner, including the retained cube, graph square and field return.

For the block relation use the unique $3$-rational extensions of \cite[Theorem 4.3]{IsaacsPRationalExtension} and the unique covering blocks on the normal outer $3$-layer. Their uniqueness supplies the mixed-normalizer invariance on the same six pairs. On an odd outer $v$-layer with $v\ge5$, its scalar image on the $3$-torus is trivial, since the finite unit group has only the prime divisors $2$ and $3$. After the fixed normalizer correction the local action is inner. The canonical discrepancy of Lemma~\ref{lem:common-dade-error} is mixed-fixed. Galois cubing gives $\tau_v^3=\tau_v$, and its $v$-power order forces $\tau_v=1$. On the $2$-layer, the exact Dade kernel $J_2$ has an actual graph complement when proper. Its mixed-fixed correction is a sign, extended trivially across that complement. Lemma~\ref{lem:sylow-mixed-correction} combines these mixed-fixed lines without changing $\Omega$. Lemma~\ref{lem:common-dade-error} then gives every ordinary intermediate-block identity and coefficient on the same pair, including the quaternionic boundary.
\end{proof}

\begin{proposition}\label{prop:E6-nonprincipal-three-construction}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ with $3\nmid q$. The positive-defect nonprincipal unipotent $3$-blocks with $A_5$ or $D_4$ source admit compatible height-zero correspondences and all ordinary intermediate-block identities, retaining their original mixed models and the quaternionic boundary.
\end{proposition}
\begin{proof}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ with $3\nmid q$, and put $Q=\epsilon q$. The classification gives two positive-defect nonprincipal unipotent $3$-block sources, namely an $A_5$ source for $Q\equiv-1\pmod3$, and a $D_4$ source for $Q\equiv1\pmod3$. The principal and defect-zero blocks are separate. For defect zero use the identity pair with defect group $1$. The following constructions retain the actual normalizers and the source choices for both positive-defect families.

Lemma~\ref{lem:E6-three-nonprincipal-A5} gives the $A_5$ source. Lemmas~\ref{lem:E6-three-nonprincipal-D4-normalizer} and~\ref{lem:E6-three-nonprincipal-D4-blocks} give the $D_4$ source, including its quaternionic boundary and ordinary block relations.
\end{proof}

\section{Principal blocks at the prime three}\label{sec:E6-principal-three}
\begin{lemma}\label{lem:E6-principal-three-block-domains}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ with $3\nmid q$, and let $P\in\operatorname{Syl}_3(X)$. For the marked local subgroup $M$ and correspondence $\Omega_{\mathrm{GM}}$ of \cite[Theorems 7.20 and 7.27]{GMdraft}, one has $\Irr_{3'}(X)=\Irr_0(B_0(X))$ and $\Irr_{3'}(M)=\Irr_0(B_0(M))$. The original map therefore restricts to the two principal blocks, retaining its central and mixed data.
\end{lemma}
\begin{proof}
Put $Q=\epsilon q$ and use the marked torus and correspondence
of \cite[Theorems 7.20 and 7.27]{GMdraft}.
The subgroup $M$ is proper, $\operatorname{Aut}(X)_P$-stable,
and contains $N_X(P)$, as permitted by
\cite[Definition 1.4]{ChenReduction}. We first identify the
principal blocks on the domain and range of this fixed map,
and then construct the ordinary block comparison on its
associated pairs.

In the signed first-period frame $Q\equiv1\pmod3$, the marked torus has $3$-rank $6$ and rational Weyl quotient $W(E_6)$. In the second-period frame $Q\equiv-1\pmod3$, its $3$-rank is $4$ and the quotient is $W(F_4)$. The GM construction gives one map $\Irr_{3'}(X)\xrightarrow{\Omega_{\mathrm{GM}}}\Irr_{3'}(M)$, with its prescribed ordinary and $\mathcal H_3$ comparison, actual field returns, and central scalar.

Write $A=O_3(T)$ and $C=O_{3'}(T)$. If $\psi\in\Irr_{3'}(M)$ lies over $\vartheta\in\Irr(T)$, Clifford theory gives $3\nmid\bigl(\lvert W\rvert/\lvert W_\vartheta\rvert\bigr)$. Hence $W_\vartheta$ contains a Sylow $3$-subgroup. In each rational frame, choose the order-$3$ word $u$ from the corresponding Coxeter construction. On the absolute lattice it satisfies $1+u+u^2=0$. Conjugate $u$ into $W_\vartheta$. The fixed-weight equation then gives $\vartheta^3=1$, so every local character in this domain kills $C$.

The quotient by $C$ has the form $A\rtimes W$. The toral $2$-factors in the chosen lifts are included in $C$. The integral reflection action of $W$ on $A$ is faithful, so $C_{A\rtimes W}(A)=A$. A Sylow $3$-subgroup contains $A$, and its centralizer is a $3$-group. Brauer's first main theorem therefore identifies the unique full-defect block of this quotient as its principal block. Inflation gives
\(\Irr_{3'}(M)=\Irr_0(B_0(M)).\)
This identifies the $3'$-degree characters and does not exclude lower-defect blocks of $M$.

The original correspondence matches the torus weight with its dual semisimple parameter. The condition $\vartheta^3=1$ puts that parameter in the unipotent $3$-series. The nonprincipal positive-defect unipotent blocks have the $D_4$ and $A_5$ defects described above, both strictly smaller than a Sylow subgroup, defect-zero blocks also contain no $3'$-degree character. Consequently
\[
 \Irr_{3'}(X)=\Irr_0(B_0(X)),\;
 \Irr_0(B_0(X))\xrightarrow{\Omega_{\mathrm{GM}}}\Irr_0(B_0(M)).
\]
Both principal blocks have defect $P$, and their Brauer correspondents on $N_X(P)$ are principal. The models give rational values on both domains. Neutral Weyl labels are rational, while nonzero labels use the opposition and constant-packet conventions. In particular, the characters are $3$-rational. Perfectness and $3'$-degree force the usual central $3$-subgroup to act trivially on the global characters, and the original correspondence preserves their central character.
\end{proof}

\begin{proposition}\label{prop:E6-principal-three}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$, with $3\nmid q$, and let
$P\in\operatorname{Syl}_3(X)$. The marked local subgroup $M$
of \cite[Theorems 7.20 and 7.27]{GMdraft} and the correspondence
$\Omega_{\mathrm{GM}}$ satisfy the inductive
Alperin--McKay--Navarro condition for $B_0(X)$.
In particular, the same correspondence on the two principal
blocks admits associated pairs satisfying the full mixed
$\geq_b$ relation.
\end{proposition}
\begin{proof}
Put $Q=\epsilon q$ and use the marked torus $T$, subgroup $M$ and fixed map $\Omega_{\mathrm{GM}}$ from Lemma~\ref{lem:E6-principal-three-block-domains}. Write $A=O_3(T)$, $C=O_{3'}(T)$ and $W=M/T$. The lemma identifies the domain and range as the principal-block height-zero characters, with actual field returns and central scalar retained.

Pass first to $S=X/Z(X)$, with the exact marked local quotient and the image of $P$. The original conjugation-map models retain the full implementing-centralizer scalar. Fix a matched pair $(\chi,\psi)$ and its actual ordinary inertia. The block-upgrade construction treats the outer Sylow layers on this pair, retaining $\Omega_{\mathrm{GM}}$ and its mixed comparison.

On the outer $3$-layer, both base characters are $3$-rational.
By \cite[Theorem 4.3]{IsaacsPRationalExtension}, each has a
unique $3$-rational extension to its actual ordinary inertia.
Uniqueness makes these extensions compatible with mixed
normalizer transport. A normal $3$-extension has a unique
covering block on each side. An upper defect group intersects
the base in $P$, and its normalizer lies in the chosen
$P$-normalizing ambient. Thus the global and local covers
correspond under block induction. The same quotient
coefficients anchor every intermediate $3$-layer, including
coefficients whose degrees are divisible by $3$.

On an outer $v$-layer with $v\ge5$, the scalar action on the $3$-torus lies in $(\mathbb Z/3^a\mathbb Z)^\times$, whose order has only the prime divisors $2$ and $3$. The $v$-power field action is therefore trivial on $A$ and preserves the pinned $W$-lifts. After the actual normalizer correction, it acts on the whole local quotient by an inner automorphism. Use the unique real extensions on this odd cyclic layer. Lemma~\ref{lem:common-dade-error} gives a mixed-fixed canonical discrepancy $\tau_v$. Galois cubing gives $\tau_v^3=\tau_v$. As its order is a $v$-power, $\tau_v=1$.

For $Q\equiv-1\pmod3$, the central element $-I\in W(F_4)$ realizes inversion on the local $3$-torus. The field and graph actions on the local principal-block algebra are inner after the actual torus and normalizer corrections. Thus the $2$-layer error line is already defined on the full ordinary $2$-inertia and is used directly to adjust the local model.

For $Q\equiv1\pmod3$, let $F_2$ be the field $2$-part and let $\gamma$ be the graph element. Correcting graph by the longest Weyl element leaves inversion on $A$. In this frame $-I\notin W(E_6)$. In the split case, if $e(h)\in\{0,1\}$ records the sign of $h$ on $A$, put
\(J_2=\{h\gamma^{e(h)}\mid h\in F_2\}\le F_2\times\langle\gamma\rangle.\)
An element of $J_2$ acts trivially on $A$ after this correction
and preserves the pinned Weyl lifts, so its action on the
whole local principal-block algebra is inner. Outside $J_2$,
the sign action transposes the three rotation labels of the
nonzero cubic $A_2^3$ packet. All three labels lie in $B_0(M)$
by the principal-block identification above. Hence this action
is not inner on that block, and $J_2$ is the exact Dade
$2$-kernel. Moreover, $J_2$ is a direct factor of
$F_2\times\langle\gamma\rangle$, with complement
$\langle\gamma\rangle$. In the twisted unfolded frame,
the field degree is odd and the corresponding kernel is $J_2=1$.

Lemma~\ref{lem:common-dade-error} now gives the canonical
mixed-fixed line $\tau_2$ on $J_2$. Cubing gives
$\tau_2^2=1$. Define
$\delta_2(j\gamma^e)=\tau_2(j)$ on the direct product.
This extends $\tau_2$ and is trivial on the graph complement.
The original marked field and graph action preserves this
kernel and its chosen origin in the cubic packet. Thus the
mixed normalizer preserves the extension. The other origins
use its transport under the actual diagonal action.
In the folded frame take the line already defined on the
full $2$-inertia, and when $J_2=1$ take $\delta_2=1$.
All these choices retain the actual graph and field returns.

The preceding layers provide the mixed-normalizer-invariant
lines required by Lemma~\ref{lem:sylow-mixed-correction}.
Its corestriction construction gives one line $\delta$ on
the full effective ordinary quotient, extending the canonical
Dade discrepancy. This line is trivial on the base and on
the full implementing centralizer. Consequently it changes
neither the factor set nor the common central scalars nor the
mixed comparison functions of the original pair.
Lemma~\ref{lem:common-dade-error} supplies block induction at
every ordinary intermediate subgroup and for every
inverse-factor coefficient, without dividing by its degree.
Finally descend through the common central kernel and use
\cite[Lemma 1.10]{ChenReduction} on this same pair.
This restores the usual covering-group formulation, with
$M$ still the permitted marked local subgroup containing
$N_X(P)$, and proves the proposition.
\end{proof}

\section{The case of the prime two}\label{sec:E6-two}
\begin{lemma}\label{lem:E6-two-unipotent-principal}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ with $q$ odd. For its unipotent $2$-blocks the following hold.
\begin{itemize}
\item[(i)] Every nonprincipal unipotent $2$-block has defect zero and uses the identity comparison.
\item[(ii)] The fixed principal-block Harish--Chandra correspondence has the indicated ordinary and full mixed block relations at the actual Sylow normalizer, including every intermediate coefficient.
\end{itemize}
\end{lemma}
\begin{proof}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ with $q$ odd. First consider the unipotent $2$-blocks, followed by the nonunipotent geometric sources. An arbitrary $\sigma\in\mathcal H_2$ acts by a power $2^r$ on odd-order roots and by an odd power $u$ on $2$-power roots. Separately choose $\rho\in\mathcal H_2$ fixing all $2$-power roots and squaring the odd-order roots. For a semisimple parameter $s$ of order $3$ and a commuting $2$-element $t$, one has $(st)^\sigma=s^{(-1)^r}t^u$. Retain the restoring conjugator and its action on the relative label when returning to the chosen rational representative.

(i) The classification makes each nonprincipal unipotent $2$-block of the two forms a central-defect block. Since $Z(X)_2=1$, its defect is zero. For such a block take $D=1$, $N_X(D)=X$, and the identity correspondence, with the same ordinary and mixed representations on both sides. Galois transport may also move between distinct defect-zero blocks.

(ii) For the principal block put $P\in\operatorname{Syl}_2(X)$, $N=N_X(P)$, $B=B_0(X)$, and $b=B_0(N)$. By \cite[Lemma 6.2]{BroughRuhstorferMaxDefectTwo}, both height-zero sets have trivial $Z(X)$-action. First pass to $S=X/Z(X)$, retaining the exact quotient for the final pullback and using the same symbols for the images of $P$ and $N$. The actual Sylow normalizer satisfies $N=PC_N(P)$, and restriction identifies $\Irr_0(b)$ with $\Irr_{2'}(P)$. Since $P$ is a $2$-group, its odd-degree characters are linear. The selected local height-zero characters are linear of $2$-power order.

Fix the same Harish--Chandra correspondence $\kappa$ as in the principal-block ordinary construction. In its torus frame write the global labels as $R_{T_0}^{G_0}(\lambda_0)_\eta$. The transfer $\alpha$ of torus parameters and the chosen extension map $\Lambda$ give
\(\kappa'(R_{T_0}^{G_0}(\lambda_0)_\eta)
 =\operatorname{Res}_P\bigl(\Lambda(\alpha(\lambda_0))\bigr)\,f_{\lambda_0}(\eta),\)
followed by the prescribed change of frame and inverse restriction to $N$. For the $2$-power-order parameter $\lambda_0$, an odd power $u$ preserves its kernel and Weyl stabilizer. The dual-parameter construction also gives $\alpha(\lambda_0^u)=\alpha(\lambda_0)^u$. The relevant regular Weyl quotient is a $2$-group whose order divides the diagonal quotient of order at most $3$. Hence it is trivial. In the source convention, the odd-degree Weyl labels are rational, and the same relative-label map $f$ is used along the Galois power orbit. The Galois-equivariant extension map gives the same $u$-power rule at both endpoints. Thus this fixed $\kappa$ has the stated ordinary and $\mathcal H_2$ set equivariance without assuming $u=1$.

Fix $\chi\in\Irr_0(B)$ and $\psi=\kappa(\chi)$, and use the actual ordinary inertia $Y=SH$ with $S\cap H=N$. The ordinary pair gives a common projective obstruction class $[\alpha]$. Since $S$ is perfect and $d=\chi(1)$ is odd, the determinant of its projective model gives $[\alpha]^d=1$. Both base characters are fixed by the special $\rho$, which fixes their $2$-primary parameters. Thus $\rho$ fixes the odd-order obstruction, while acting on it by squaring. Hence $[\alpha]=1$. Linearize both sides using the same cochain.

The source chooses a unique genuine extension $\widehat\chi$ with $\widehat\chi^\rho=\widehat\chi$ and $(\det\widehat\chi)_2=1$. To see the normalization, write $\theta^\rho=\theta\beta$ for an extension $\theta$ and a quotient line $\beta$. Since $\rho$ fixes $2$-power roots and $d$ is odd, the $2$-part of $\beta$ is trivial. Twisting by $\beta^{-1}$ makes the extension $\rho$-fixed, an odd power is invertible on the remaining $2$-primary determinant line, so a further $2$-power twist gives $(\det\widehat\chi)_2=1$. If two choices satisfy these conditions, their quotient line has trivial odd and $2$-parts, proving uniqueness. The prescribed mixed stabilizer preserves this normalization.

Locally, take the unique $2$-power-order linear extension of $\psi$ over the odd outer layer. Uniqueness makes it invariant under the actual field--graph $2$-complement. Extend it to $H$ by assigning that complement value $1$, using the actual semidirect relations. Write the resulting character as $\widehat\psi$. The prescribed generators and equivariance of $\kappa$ give the same mixed return as $\widehat\chi$. After pullback along the common conjugation map, the genuine models have factor $1$ and the same implementing-centralizer scalar. This is the same-pair mixed construction for general $\sigma\in\mathcal H_2$.

The ordinary block-compatible model for the same $\kappa$ can be adjusted by a common line so that its global extension is $\widehat\chi$. Write its local extension as $\widehat\psi\delta$. The $2$-primary part of $\delta$ is trivial after reduction modulo $2$, so retain its odd part. Let $T$ be the Dade ramification group of the global principal block. Applying $\rho$ changes $\delta$ to $\delta^2$ while fixing the two normalized extensions. On each cyclic odd layer of $T/S$, the uniqueness of the local covering block and extension gives equal restrictions for $\widehat\psi\delta$ and $\widehat\psi\delta^2$. Thus the odd discrepancy is trivial on $T\cap H$. It is not assumed trivial on the entire outer group.

The odd discrepancy is trivial on the Dade group by the preceding comparison with its Frobenius square. Lemma~\ref{lem:common-dade-error} therefore gives the block relations for every ordinary intermediate group and every inverse-factor coefficient. The integral class-sum argument uses the complete coefficient trace and does not divide by its degree. Thus the normalized genuine pair gives both the ordinary block relation and the full mixed relation for the principal $2$-block. Finally, pull the pair back through the exact central quotient, retaining the full scalar.
\end{proof}

\begin{lemma}\label{lem:E6-two-three-arm-source}
For the specified quasi-isolated whole $2$-block of $E_{6,\mathrm{sc}}^\epsilon(q)$ with rational source $A_2^\epsilon(q)^3.3$, the marked tensor, charge and common-Norm models give the same-pair mixed comparison and the ordinary intermediate-block relations with all inverse-factor coefficients.
\end{lemma}
\begin{proof}
Let $q$ be odd. For $\sigma\in\mathcal H_2$, write its action on odd roots as the $2^r$-power and its action on $2$-power roots as an odd $u$-power, retaining the actual restoring element.

For the three-arm source, let $C$ cyclically permute the three tensor factors and let $R$ reverse them. The actual tensor model has
\[
 C^3=R^2=1,\; RCR=C^{-1},\;
 e_j=\frac{1}{3}\sum_{i=0}^2\omega^{-ij}C^i\;(j\in\mathbb Z/3\mathbb Z).
\]
Here $3$ is invertible in the $2$-modular coefficient ring, and $\omega=\zeta_3$. The individual charge projectors satisfy $e_j^\sigma=e_{2^rj}$ and $Re_jR^{-1}=e_{-j}$, while the $2$-power color changes by $u$. These formulas retain the actual section, central intersections, source norm, and field-period words. A global height-zero degree can be even in these nonunipotent blocks, so the principal block's odd-degree determinant argument is not used for this family. The individual same-pair source and block comparisons are treated below.

Take the source with rational centralizer of type $A_2^\epsilon(q)^3.3$ and its specified whole block. In the marked root frame the orthogonal $A_2$ pairs are $(\alpha_1,\alpha_3)$, $(\alpha_0,\alpha_2)$, and $(\alpha_6,\alpha_5)$. For a pair $(\alpha_i,\beta_i)$, put $v_i=n_{\alpha_i}(1)$ and $z_i=v_i^2=\alpha_i^\vee(-1)$. The actual section has
\(V_{2\epsilon}\cong C_4\wr C_3,\;
 Z=V_{2\epsilon}\cap L_{2\epsilon}=\langle z_1,z_2,z_3\rangle\cong C_2^3.\)
Retain the group relations $v_i^2=z_i$. Let the height-zero torus parameter $\lambda_0$ be fixed by the specified Sylow $2$-subgroup $W_2$ of the connected relative Weyl group. The elements $\beta_i^\vee(-1)$ are rational in both marked forms. The $A_2$ Cartan relation
\(s_{\alpha_i}\bigl(\beta_i^\vee(-1)\bigr)
 =\beta_i^\vee(-1)\alpha_i^\vee(-1)\)
and the $W_2$-invariance of $\lambda_0$ give $\lambda_0(z_i)=1$ for each $i$. The source transfer $\Xi$ preserves this central character, so the height-zero source is also trivial on $Z$. Its extension character on $V_{2\epsilon}$ can therefore be chosen as $\Gamma(1_Z)=1$, even though the group section retains its order-$4$ lifts. The remaining odd central-torus values, individual $C_3$ charges, and full centralizer scalars are retained.

For every $A_2$ factor, the relative stabilizer is $S_3$ or $C_2$. Match the trivial and sign odd-degree labels of $S_3$ with the corresponding labels of $C_2$, and use the identity on a $C_2$ factor. A cyclically constant tensor triple retains its individual charge $j\in\mathbb Z/3\mathbb Z$, a nonconstant triple uses the induced space of its three cyclic translates. The Harish--Chandra and local-induced sides use the same source model, relative Hecke operators, and charge projectors. The type-$A$ common-Norm model supplies the rank-one source, including its actual field period and signed norm. Use the rank-one common-Norm systems of Sections~\ref{sec:linear-norm} and \ref{sec:unitary-norm}, with their determinant fibres and actual returns. The same source extension and $\Gamma$ act on both multiplicity spaces, tensor permutations and the charge projectors commute with this common action. Their factor set and mixed comparison are therefore equal, giving $\geq_c$ for the fixed HC correspondence.

For the ordinary block upgrade, the whole-source model makes every odd field actor inner on the local block algebra. Its scalar action on the $2$-torus has odd order in a $2$-group, and its remaining action is source-matrix conjugation. A nontrivial diagonal-$3$ actor instead cycles the three constant-source charge labels and is excluded from the corresponding Dade kernel. Thus the effective odd Dade subgroup is the odd-field part.

Choose $\varsigma\in\mathcal H_2$ to invert $2$-power roots and square odd-order roots. In the marked frame, $\gamma_0$ inverts the torus and fixes the section. If $d$ advances the charge by $1$, the actual mixed return $d^{-j}\gamma_0\varsigma$ fixes the source and charge $j$ and centralizes the odd-field quotient. For the canonical odd Dade discrepancy $\tau$, the specified common-source transport and cyclic-layer uniqueness give both $\tau^{d^{-j}\gamma_0\varsigma}=\tau$ and $\tau^{d^{-j}\gamma_0\varsigma}=\tau^2$. Hence $\tau=1$. The canonical discrepancy is therefore trivial on the odd Dade kernel. Lemma~\ref{lem:common-dade-error} gives the ordinary block identity for every intermediate group and inverse-factor coefficient on this same mixed pair. The diagonal actor occurs in the return but is not included in the odd Dade kernel.
\end{proof}

\begin{lemma}\label{lem:E6-two-cyclic-three-arms}
For the specified cyclic-three-arm quasi-isolated sources of $E_{6,\mathrm{sc}}^\epsilon(q)$ with $q$ odd, the two rational classes and their six covering-block labels admit the indicated projected-source comparisons. The actual charge projectors, central values, field returns and inverse-factor coefficients are retained in the ordinary and mixed block relations.
\end{lemma}
\begin{proof}
Use the tensor and charge conventions of Lemma~\ref{lem:E6-two-three-arm-source}, and choose $\rho\in\mathcal H_2$ fixing $2$-power roots and squaring odd-order roots.

Now let Frobenius cycle the three arms, producing the rational source $A_2^\epsilon(q^3).3$. Use its actual marked section and write
\[
 z_\alpha=\prod_{i\in\{0,1,6\}}\alpha_i^\vee(-1),\;
 z_\beta=\prod_{i\in\{2,3,5\}}\alpha_i^\vee(-1),\;
 Z_d=\langle z_\alpha,z_\beta^d\rangle.
\]
The section lifts $m,n$ satisfy $m^2=z_\alpha$ and the corresponding relation $n^2=z_\beta$. Both central elements are rational. Multiplying the three $A_2$ Cartan relations gives $mz_\beta m^{-1}=z_\beta z_\alpha$. The height-zero parameter is fixed by $mZ_d$, so it takes value $1$ on $z_\alpha$. When the full $S_3$ is in its inertia, the reverse relation also gives value $1$ on $z_\beta$. The source extension $\Gamma$ is therefore rational. On a $C_2$ inertia take $\Gamma(m)=1$ and retain the original values on $Z_d$. On full $S_3$ take the trivial extension. In the first case the value on $z_\beta$ may still be $-1$.

The actual field-component lift $c$ has order $3$. The connected source has three covering blocks, and the two rational classes are labelled by $\ell=\pm1$. Fix a common origin for their six labels using the unique extension of each source character fixed by the special $\rho$, which fixes $2$-power roots and squares odd roots. If an extension changes by a $3$-line $\beta$ under $\rho$, twisting it by $\beta^{-1}$ gives a fixed extension. This choice is unique because no nontrivial $3$-line is fixed by squaring. The actual odd semisimple source line $\kappa_s$ is retained on the finite central structure and extended with $c$-value $1$. Tensoring by $c\mapsto\omega^j$ gives the covering-block coordinate $j\in\mathbb Z/3\mathbb Z$. Thus the six blocks are indexed by $(\ell,j)$, with the two rational classes kept distinct.

The projected Deligne--Lusztig source for the selected block is $\mathcal C_{d,j}=b_{L_d,j}R_{T_d}^{L_d}$. The first source has two $A_2$ factors. The second has the actual $A_2(q^2)$ and $A_1$ Levi structure, with determinant and central-torus constraints retained. Use the type-$A$ signed-Norm and Clifford-fiber models on these factors. For a field operator $A_f$, retain the actual return $A_f f(A_f)\cdots f^{m-1}(A_f)=D_{\rm source}(k_{f,m})$. A period may contain the component scalar $\omega^{-j}$. The chosen block origin does not make this return $1$. On an invariant tensor constituent, the relative involution exchanging two factors is the literal swap $v\otimes w\mapsto w\otimes v$, with square $1$. Combine it with the rational $\Gamma$ through the actual central product, and then with the unique common source extension. The relative $S_3$ or $C_2$ labels use the same trivial/sign correspondence on both sides.

With these conventions, the fixed HC pair uses the same projected source, ordinary intertwiners, $j$-projector, and actual norm on the global and local sides. The mixed comparison retains the full source scalar and the nontrivial central $C_3$ value. An odd field actor preserves the fixed block origin, while a nontrivial diagonal actor sends $j$ to $j+\ell$ and does not stabilize the selected block. Thus the effective odd inertia is in the field direction. The mixed return $d^{-\ell j}\gamma_0\varsigma$ fixes the selected source and block and centralizes this odd field direction. The ordinary odd field actor is inner on the whole local source block. Its scalar action on the defect torus has both odd order and $2$-power order, hence is trivial, and the pinned section is fixed. A nontrivial diagonal actor moves the three constant-tensor charge labels, so it is excluded from the Dade group. Thus the odd Dade quotient is exactly the field subgroup. Lemma~\ref{lem:common-dade-error} makes its canonical discrepancy invariant under the displayed mixed return, which squares the coefficients. The discrepancy satisfies $\tau=\tau^2$ and is trivial. The same lemma then gives the ordinary comparison for every intermediate subgroup and inverse-factor coefficient on this pair. The construction retains the actual section, period, and six block labels, without using the principal-block odd-degree obstruction argument.
\end{proof}

\begin{lemma}\label{lem:E6-two-connected-A2-frame}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ with $q$ odd and $\epsilon q\equiv-1\pmod3$, and let $s$ be the indicated quasi-isolated parameter with rational source $A_2(q^2)\cdot A_2^{-\epsilon}(q)$. The source has the stated height-zero degree factor, actual $3A_1$ or rootless frames and multiplicity-one relative labels. The $3A_1$ Levi has the actual $\mathrm{GL}_2^\epsilon(q)^3$ root datum and determinant fibers.
\end{lemma}
\begin{proof}
Suppose $\epsilon q\equiv-1\pmod3$, and take the rational source of type $A_2(q^2)\cdot A_2^{-\epsilon}(q)$. The rational points of its full centralizer equal those of its connected part, although the algebraic centralizer retains a component group. Keep the actual finite central product. Here $Z(X)=1$ and the ordinary outer group is cyclic. For split $X$, the congruence $q\equiv-1\pmod3$ makes the field degree odd, while for twisted $X$ the combined field--graph group is cyclic. This source has no three covering-block charges of the preceding $q^3$-field family.

Write $a=v_2(q-\epsilon)$ and $b=v_2(q+\epsilon)$. The degree products give $|X|_2=2^{6a+4b+3}$ and $|C_{X^*}(s)^F|_2=2^{3a+4b+1}$. Thus the height-zero characters of this maximal block have degree $2$-part $2^{3a+2}$. Their global degrees are even, and the source's odd-degree labels are transported with this multiplier. The principal-block odd-degree obstruction argument is not used here.

Number the $E_6$ roots as $1$--$3$--$4$--$5$--$6$, with $2$ attached to $4$. Let $\gamma$ interchange $1$ with $6$ and $3$ with $5$, and let $w_3$ be the longest element of the third $A_2$ arm. The three roots
\[
 \beta_1=\alpha_2+\alpha_4,\;
 \beta_2=\alpha_2+\alpha_3+\alpha_4+\alpha_5,\;
 \beta_3=\alpha_1+\alpha_2+\alpha_3+\alpha_4+\alpha_5+\alpha_6
\]
are pairwise orthogonal of norm $2$. The negative integral lattice of $-\gamma w_3$ is generated by the $\beta_i$, with norm $2(n_1^2+n_2^2+n_3^2)$. Its roots are exactly $\pm\beta_i$, giving the $3A_1$ frame. The negative lattice of $\gamma$ has Gram matrix $\bigl(\begin{smallmatrix}4&-2\\-2&4\end{smallmatrix}\bigr)$ and contains no roots.

For split $X$, the ordinary minimal $1$-split frame is the $3A_1$ Levi, with relative group $S_3\times C_2$. For twisted $X$, it is the rootless torus frame, with relative group $S_3\times S_3$. The local minimal $e$-split frame may be the other one when $q\equiv-1\pmod4$. The actual $w_3$ lift and Lang transport connect the frames. In both relative groups, an inertia subgroup containing the selected Sylow $2$-subgroup has only linear odd-degree labels. In the first case it is built from $C_2^2$ and $S_3\times C_2$. In the second it is a product of $S_3$ or $C_2$ factors. Hence the height-zero Harish--Chandra constituents have multiplicity $1$.

Frobenius acts by inversion on the algebraic center, so its rational fixed points and first cohomology vanish. The regular embedding therefore has finite points $\widetilde X^F=X\times Z(\widetilde X)^F$, and the connected-center HC model restricts with the same multiplicities. Normalize each simple-support Hecke operator by its actual parameter $Q_s$, so that $T_s^2=Q_s+(Q_s-1)T_s$. The rational primitive projector for a linear relative label selects a multiplicity-one constituent. Field and coefficient transport on this projector inherits the source return, opposition contributes the rational Hecke sign in addition to the actual source operator.

Let $\varpi_i$ be the fundamental weights and put
\(\chi_1=\varpi_2-\varpi_3,\; \chi_2=\varpi_3-\varpi_1,
 \; \chi_3=\varpi_1,\; \delta_i=2\chi_i-\beta_i.\)
The six weights $\beta_1,\beta_2,\beta_3,\chi_1,\chi_2,\chi_3$ form an integral basis, and $\langle\chi_i,\beta_j^\vee\rangle=\delta_{ij}$. Thus the $3A_1$ Levi has the actual root datum of $\mathrm{GL}_2^3$. In its finite frame the factors are $\mathrm{GL}_2^\epsilon(q)$. Their determinant characters are $\delta_i$. This retains the finite determinant fibers in addition to the derived $\mathrm{SL}_2^3$.
\end{proof}

\begin{lemma}\label{lem:E6-two-connected-A2-comparison}
In the connected rational $A_2(q^2)\cdot A_2^{-\epsilon}(q)$ source of Lemma~\ref{lem:E6-two-connected-A2-frame}, the indicated normalized $U_3$ operator and type-$A$ common-Norm systems give the same-pair mixed comparison and every ordinary intermediate-block coefficient, retaining the actual determinant fibers and returns.
\end{lemma}
\begin{proof}
Write $\mu=\xi_1\otimes\xi_2\otimes\xi_3$, with scalar central characters $\omega_i$. Put $\Delta=\prod_i\det(g_i)$ and $D=\operatorname{diag}(1,-1)$. The actual source involution acts by
\((g_1,g_2,g_3)\longmapsto
 (\Delta Dg_1D^{-1},\,\Delta^{-1}Dg_2D^{-1},\,\Delta^{-1}Dg_3D^{-1}).\)
The regular order-$3$ source in each factor has no nontrivial determinant self-twist. Invariance of $\mu$ under the involution therefore gives $\omega_1=\omega_2\omega_3$. Choose $t$ with $t^{\epsilon q-1}=-1$ and set $h_t=tD$, which is rational in the actual source frame. If $R_i$ affords $\xi_i$, define
\(U_3(\mu)=\omega_1(t^2)^{-1}
 \bigl(R_1(h_t)\otimes R_2(h_t)\otimes R_3(h_t)\bigr).\)
Since $h_t^2=t^2I$ and $\omega_1=\omega_2\omega_3$, the operator satisfies $U_3(\mu)^2=1$. Replacing $t$ by $ut$, with $u$ in the finite scalar torus, multiplies the tensor factor by $\omega_1(u)^2$ and the normalizing factor by its inverse. Thus $U_3(\mu)$ is independent of the choice of $t$. Field and Galois transport use the same formula, determinant twists and actual internal return signs remain on both sides.

The type-$A$ source complex connects the regular order-$3$ source in each $\mathrm{GL}_2^\epsilon$ factor to its actual torus and local Brauer/Fong models, including determinant fibers. Retain the internal $W_{3A_1}$ orbit in this local step. The global HC and local induced constituents use the same source color, trivial/sign relative labels, actual Tits section, and operator $U_3$. When extension-map conventions differ by a linear twist, transport that twist with the relative label. The type-$A$ system retains every determinant fibre and the same source extension. Multiplicity $1$ identifies the selected global and local Hom spaces, and the rational Hecke projector commutes with their ordinary and coefficient transports. Thus both spaces inherit the source factor set, mixed return and implementing-centralizer scalar, giving the $\geq_c$ comparison for this pair.

Let $\varsigma$ invert $2$-power roots and square odd-order roots. On the stated regular source fields it acts as conjugation, while the actual opposition $\gamma_0$ gives the dual source. The $U_3$ normalization, literal paired-factor swaps, and self-dual linear relative labels give the specified return fixing the pair. Since the effective ordinary outer group is cyclic, this actor centralizes its quotient. The canonical odd Dade error line $\tau$ is mixed-fixed and its coefficients are squared by $\varsigma$, so $\tau=\tau^2=1$. The canonical discrepancy is therefore trivial on the Dade group. Lemma~\ref{lem:common-dade-error} propagates this identity through the integral class-sum comparison to every intermediate subgroup and inverse-factor coefficient, retaining the type-$A$ source model, full centralizer scalar and mixed functions.
\end{proof}

\begin{lemma}\label{lem:E6-two-D4-BDR-setup}
Let $s$ be an indicated nontrivial odd-order quasi-isolated parameter for $E_{6,\mathrm{sc}}^\epsilon(q)$, with connected centralizer of type $D_4T_2$ and component group $C_3$. The actual rational source forms and height-zero degree factors are those listed in the proof. On the selected source block, the BDR maps and $D_4$-source correspondence give the indicated same-defect map $\Omega_B=R_D\circ\Phi_c\circ R^{-1}$, with its Morita and Brauer-corner block square.
\end{lemma}
\begin{proof}
Let $s$ be a nontrivial odd-order quasi-isolated parameter with $C^\circ_{X^*}(s)$ of type $D_4T_2$ and component group $C_3$. Put $L^*=C^\circ_{X^*}(s)$, let $L$ be the dual rational Levi, and set $J=L^F$. The algebraic derived subgroup is of type $\operatorname{Spin}_8$. Its central $\mu_2^2$ is glued to the two-dimensional torus. Retain the actual finite central intersection and possible finite-isogeny cokernel.

The generalized BDR endpoint is a group $K$ with $J\triangleleft K$ and $K/J\cong A(s)^F$. The specified complex has the same actual defect $D\leq J$ on the global and source sides. The rational forms are $D_4(q)$ with a split or nonsplit two-dimensional torus and $K/J=C_3$, ${}^2D_4(q)$ with torus order polynomial $(q-1)(q+1)$ and $K=J$, and ${}^3D_4(q)$ with torus order $\Phi_3(\epsilon q)$ and $K/J=C_3$. These torus polynomials do not by themselves give a finite direct product.

For $a=v_2(q-\epsilon)$ and $b=v_2(q+\epsilon)$, the height-zero degree $2$-parts in these forms are respectively $2$, $2^{2a+1}$, and $2^{4a+2b+3}$. These values use the whole block's defect relative to $s$ and do not replace its block comparison. In particular, the first family's global height-zero degrees are even, so the odd-degree principal-block argument does not apply.

Fix the source line $\kappa_s$ and, where present, the extension across $K/J=C_3$, and transport the choices on both sides. Let $R$ be the character map from the specified BDR bimodule, $R_D$ the map from the Brauer corner of the same complex, and $\Phi_c$ the $D_4$-type source correspondence on the selected $K$-block. Define the map by $\Omega_B=R_D\circ\Phi_c\circ R^{-1}$. The constructions below retain the actual returns of this map. The $D_4$ source systems give its source block identities, and the global Morita module and local Brauer corner give the commuting upper-block square through \eqref{eq:D-Rickard-Morita-Hom-detection}.
\end{proof}

\begin{lemma}\label{lem:E6-two-D4-split-frame}
In the split $D_4$ rational frame of Lemma~\ref{lem:E6-two-D4-BDR-setup}, with $X=E_6(q)$ and $q\equiv1\pmod3$, the actual chamber intertwiners and BDR/Brauer-corner square give the ordinary and mixed block relations on $\Omega_B$ for every intermediate coefficient.
\end{lemma}
\begin{proof}
Suppose $X=E_6(q)$ and $q\equiv1\pmod3$. With $I=\{2,3,4,5\}$, the restricted root system of the $D_4$ Levi is $A_2$. The $D_4$ system has $12$ positive roots, while each $D_5$ overgroup has $20$. Thus the two simple restricted directions have multiplicity $20-12=2^3$. The remaining outside positive roots give the same multiplicity in their sum. The relative reflections have matrices
\[
 a=\begin{pmatrix}-1&1\\0&1\end{pmatrix},\;
 b=\begin{pmatrix}1&0\\1&-1\end{pmatrix},\;
 r=ab,\; a^2=b^2=r^3=1,\; aba=bab.
\]
The reflections send the chosen order-$3$ parameter $s$ to $s^{-1}$, and $r$ fixes $s$. The six chambers are rational in this split frame. The actual Tits lifts and their $J$-valued powers are retained alongside the displayed quotient relations.

For adjacent parabolics $P,Q$ with Levi $L$, the raw opposite root-group maps satisfy $A_{P,Q}A_{Q,P}=q^8I$. Indeed, the rank-one induction is irreducible on each ordinary source fiber, and the identity-coset coefficient is the wall radical's order $q^8$. The same equality holds on the torsion-free integral lattice. Normalize by $J_{Q,P}=q^{-4}A_{Q,P}$. The two normalized three-step routes are the same ordered root-group sum and satisfy $J_aJ_bJ_a=J_bJ_aJ_b$. Thus the comparison returns between chambers without an independently chosen cubic scalar. Conjugation by an actual normalizer element followed by this return gives the right-$K$ action. If its quotient has order $3$, the operator cube is the action of the actual group element $n^3$.

Field, graph, and coefficient actors transport the same maps and the same $\kappa_s$. For general $\sigma\in\mathcal H_2$, the odd parameter and $2$-color retain their separate powers. The local map is the actual Brauer image of the global complex and its comparisons. The source systems transport through the two Morita arrows with equal factors and mixed functions, because their common-Hom cochains cancel. For the upper blocks apply \eqref{eq:D-Rickard-Morita-Hom-detection} to the original permutation complex. An incompatible upper projector has null-homotopic base summand and hence zero Brauer image. The surviving corner therefore gives the Harris--Kn\"orr square for the same pair. This proves the block identity for every intermediate coefficient on $\Omega_B$.
\end{proof}

\begin{lemma}\label{lem:E6-two-D4-twisted-frame}
In the $\!{}^2D_4$ rational frame of Lemma~\ref{lem:E6-two-D4-BDR-setup}, both split and unitary ambient forms admit the indicated ordinary and full mixed block relations on the same map $\Omega_B$, retaining the actual graph action, field words and central-isogeny fibers.
\end{lemma}
\begin{proof}
Use the indicated $D_4$ Levi with simple-root set $I=\{2,3,4,5\}$ and the Morita maps $R,R_D$ of Lemma~\ref{lem:E6-two-D4-BDR-setup}.

In the ${}^2D_4$ rational frame, $\epsilon q\equiv-1\pmod3$ and Frobenius inverts the component group. Hence $A(s)^F=1$ and $K=J$, although the full algebraic centralizer need not lie in $L^*$. The finite-centralizer condition for the concentrated BDR complex is retained on the whole series. The finite $\mu_2^2$ intersection and its cohomology cosets remain in the $J$-source.

Choose the integral cocharacter $\lambda=(2,2,3,4,3,2)$ in fundamental-coweight coordinates. It has pairing $1$ with each outside simple root and $0$ on $I$, and the pinned graph involution $\gamma$ fixes it. For the actual lift $n=n_{w_{0,E_6}}n_{w_{0,D_4}}$, the source has $\gamma(n)=n$ and $n\lambda=-\lambda$. Retain $n^2\in L$.

For split $X$, take $F=\operatorname{Int}(n)F_{p^f}$. The congruence $q\equiv-1\pmod3$ makes $f$ odd. The parabolic $P_\lambda$ is graph-stable, and $F$ exchanges it with its opposite. For $h\mid f$ and $k=f/h$, the actual field root
\(\psi=\operatorname{Int}(n)F_{p^k},\;
 \psi^h=\operatorname{Int}(n^{h-1})F\)
retains its wrap in $J$. In the unitary form use $F=\gamma F_{p^f}$ and $\psi=\operatorname{Int}(n^\delta)F_{p^k}$, where $p^k\equiv(-1)^\delta\pmod3$. Since $\delta h$ is even,
\(\psi^h=\operatorname{Int}(n^{\delta h})\gamma F.\)
The graph-stable parabolic supplies a genuine graph action. The tuple construction also retains the actual wrap for even $h$.

The concentrated Morita module and its actual Brauer corner give $R$ and $R_D$. The multiplicity-one comparison uses the selected Morita pair without asserting that the whole unprojected induction is irreducible. The $D_4$-Levi source retains every central-isogeny fibre. Transporting it through these two arrows gives equal mixed cochains by common Hom, \eqref{eq:D-Rickard-Morita-Hom-detection} identifies the upper-block square. Thus both forms have the ordinary and full mixed relation on the same pair, with their actual field words retained.
\end{proof}

\begin{lemma}\label{lem:E6-two-D4-triality-frame}
In the $\!{}^3D_4$ rational frame of Lemma~\ref{lem:E6-two-D4-BDR-setup}, each specified ambient block $B$ has the indicated block-truncated Morita and Brauer-corner maps. The actual $2$-layer and odd-norm constructions give its ordinary and mixed block relation on $\Omega_B$, retaining its own source line, period and full scalar.
\end{lemma}
\begin{proof}
Use the actual parameter $s$, source $J$ and defect $D$ of Lemma~\ref{lem:E6-two-D4-BDR-setup}.

In the ${}^3D_4$ rational frame, Frobenius cyclically permutes the three nontrivial elements of the central $\mu_2^2$. Its fixed kernel and first cohomology therefore vanish, and the finite central isogeny gives the actual product
\(J\cong{}^3D_4(q)\times T,\; |T|=\Phi_3(\epsilon q)\;\text{odd}.\)
The source line $\kappa_s\in\operatorname{Irr}(T)$ has order $3$ and is retained. For $D\in\operatorname{Syl}_2({}^3D_4(q))$, use the ${}^3D_4$ principal-block pair tensored with $\kappa_s$. Each selected ambient block $B$ has its own block-truncated complex $C_B$ and Morita map $R_B$. The three covering blocks in a rational class remain distinct even if their restrictions have the same $J$-block. The local map $R_{B,D}$ comes from the same $C_B$.

On a split $2$-layer of order $m$, choose $j$ with $jm\equiv1\pmod3$ and the relative root $r^j$ or $(-I)r^j$ according to the field--graph direction. Its actual lift satisfies $\psi^m=\operatorname{Int}(t)F$, retaining the source wrap $t$. The product-radical tuple has its actual diagonal defect, and the selected Morita corner supplies the multiplicity-one comparison. In the unitary ${}^3D_4$ block with the stated nontrivial central character, the effective ordinary quotient is odd. The relative $6$-cycle is not treated as an extra ordinary $2$-layer.

After the genuine $2$-layer action, let $n$ be the order of the remaining odd cyclic quotient and let $Q$ be the compatible raw return, with $Q^nT_t^{-1}=z\in Z(\mathcal OJc_0)^\times$. The odd-Norm construction uses an $n$th correction root on a specified residue branch and the actual Brauer image to choose its local residue. On an individual pair inertia, the remaining comparison is an odd-order line, equality of residues gives equality of the two lines because reduction is injective on the relevant odd roots of unity. This does not assume arbitrary norm-one units are roots of unity. To make the root choice explicit, work in the complete centre of the selected integral block. Choose the residue root given by the global return and use its Brauer image locally. After removing that residue root, the remaining unit lies in $1+\operatorname{rad}$, since $n$ is odd, Hensel lifting gives the unique $n$th root on this branch, with derivative an invertible multiple of $n$. Naturality carries the same root to the local centre. The common-Hom comparison thus has identical ordinary and mixed functions. Applying \eqref{eq:D-Rickard-Morita-Hom-detection} to the original complex gives its upper block square. Hence the selected odd corner yields the same-pair comparison
\(\Omega_B=R_{B,D}\circ\Phi_J\circ R_B^{-1},\)
with the individual $B$, source line, actual period, and full scalar transported together.
\end{proof}

\begin{lemma}\label{lem:E6-two-D4-three-sector}
In the indicated split $D_4$ rational source for $E_6^\epsilon(q)$ with $q\equiv-1\pmod3$, the genuine graph layer followed by the odd field correction gives the ordinary and mixed block comparisons on the same $\Omega_B$, with all intermediate coefficients and actual wrap words retained.
\end{lemma}
\begin{proof}
Use the common source and maps of Lemma~\ref{lem:E6-two-D4-BDR-setup} and the graph-stable frame of Lemma~\ref{lem:E6-two-D4-twisted-frame}.

Suppose $q\equiv-1\pmod3$ and take $F=\operatorname{Int}(n)\gamma F_q$ in the preceding graph-stable frame. The derived rational source is split $D_4(q)$ and the central torus has order $(q+1)^2$. Here $K/J=C_3$, and the selected whole block is graph-stable. The graph $2$-layer is present and is handled before the remaining odd field direction.

The three-sector source construction first aligns the right-$K$ action, regular grading, and genuine graph action on one complex. Its pro-$2$ graph error is corrected by the prescribed odd root $v=(a_U^{-2}\rho^{-1}(a_U)^{-1})^{1/3}$, retaining the actual graph-square word. The same complex, Brauer maps, and residue phase are used locally. For an odd field direction $h\mid f$, with $k=f/h$, the actual root is
\(\psi=\operatorname{Int}(n)\gamma F_{p^k},\;
 \psi^h=\operatorname{Int}(n^{h-1})F.\)
Only after right-$K$ and graph alignment does the raw $h$-fold return lie in the stated $K$-block center. Its odd Norm root is chosen with its Brauer residue, retaining the actual wrap. On each pair inertia, the remaining odd line is compared by the common residue, moving source characters use their actual inertia powers.

The source correspondence $\Phi_c$, the global and local BDR arrows, the graph action and the odd field correction therefore define one map $\Omega_B$. The three-sector Clifford diagram carries the same source twist on both arrows. The genuine graph action preserves its selected corner, and the odd root has the same Brauer residue. The mixed cochains cancel in common Hom. The upper Morita functors on concentrated cohomology and \eqref{eq:D-Rickard-Morita-Hom-detection} then give every intermediate-block identity, retaining the whole implementing-centralizer scalar and every inverse-factor coefficient.
\end{proof}

\begin{proposition}\label{prop:E6-two-source-construction}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ with $q$ odd. The principal and nonprincipal unipotent $2$-blocks, and the quasi-isolated $2$-blocks with order-$3$ head of connected type $A_2^3$ or $D_4T_2$, admit height-zero correspondences satisfying the ordinary and mixed block relations on their actual source and defect normalizers.
\end{proposition}
\begin{proof}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ with $q$ odd. First consider the unipotent $2$-blocks, followed by the nonunipotent geometric sources. An arbitrary $\sigma\in\mathcal H_2$ acts by a power $2^r$ on odd-order roots and by an odd power $u$ on $2$-power roots. Separately choose $\rho\in\mathcal H_2$ fixing all $2$-power roots and squaring the odd-order roots. For a semisimple parameter $s$ of order $3$ and a commuting $2$-element $t$, one has $(st)^\sigma=s^{(-1)^r}t^u$. Retain the restoring conjugator and its action on the relative label when returning to the chosen rational representative.

Lemma~\ref{lem:E6-two-unipotent-principal} handles the principal unipotent block and the defect-zero nonprincipal unipotent blocks, retaining the actual Sylow normalizer and all ordinary and mixed coefficients. We next consider the nonunipotent geometric sources.

For a nontrivial odd-order quasi-isolated parameter, the classification gives order $3$ and connected geometric root type $A_2^3$ or $D_4$, with component group $C_3$. In defining characteristic $3$, these nontrivial order-$3$ semisimple parameters do not occur. For other odd characteristics, retain the rational forms and their actual covering-block labels separately. The three rational $A_2$ arms give one corresponding block, while the $q^3$-field form has two rational classes with three blocks each. Graph and diagonal actors transport these labels. The connected rational form is a separate source.

For the three rational $A_2$ arms, Lemma~\ref{lem:E6-two-three-arm-source} gives the specified whole-block mixed comparison and the ordinary block relations, retaining the actual charge projectors and field returns.

For the cyclic-three-arm sources, Lemma~\ref{lem:E6-two-cyclic-three-arms} retains the two rational classes, six block labels, actual section and field returns in the same-pair ordinary and mixed comparison.

When $\epsilon q\equiv-1\pmod3$, use the actual $A_2(q^2)\cdot A_2^{-\epsilon}(q)$ source, root frames, multiplicity-one relative labels and $\mathrm{GL}_2^\epsilon(q)^3$ determinant fibers of Lemma~\ref{lem:E6-two-connected-A2-frame}. Its global height-zero degrees retain their stated $2$-part.

Lemma~\ref{lem:E6-two-connected-A2-comparison} gives the mixed and ordinary block comparisons for this connected rational source, with its normalized $U_3$ operator and actual determinant fibers.

For a nontrivial odd-order quasi-isolated parameter $s$ with connected centralizer $D_4T_2$, retain the actual rational Levi $L$, $J=L^F$, BDR endpoint $K$, defect $D$, source line $\kappa_s$ and the maps $R,R_D,\Phi_c$ of Lemma~\ref{lem:E6-two-D4-BDR-setup}. Its common-defect map is $\Omega_B=R_D\circ\Phi_c\circ R^{-1}$. The three rational forms and actual finite central intersections remain distinct.

The split $D_4$ frame with $q\equiv1\pmod3$ is handled by Lemma~\ref{lem:E6-two-D4-split-frame}, including the actual chamber returns and the same-pair block square.

The $\!{}^2D_4$ rational frame is handled for both ambient forms by Lemma~\ref{lem:E6-two-D4-twisted-frame}, retaining the graph-stable parabolic and actual field return.

For the $\!{}^3D_4$ rational frame, Lemma~\ref{lem:E6-two-D4-triality-frame} gives the blockwise BDR and Brauer-corner comparison, with the actual $2$- and odd-layer returns retained.

The remaining split $D_4$ source with $q\equiv-1\pmod3$ is handled by Lemma~\ref{lem:E6-two-D4-three-sector}, with the graph and odd field corrections on the same source map.
\end{proof}

\section{Sources at good primes}\label{sec:E6-isolated-good}
\begin{lemma}\label{lem:E6-good-isolated-D4-parent}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ and $\ell\ge5$ with $\ell\ne p$. For the indicated quasi-isolated order-$3$ $D_4$ and order-$2\cdot3$ $A_1^4$ families, the common $D_4$ parent and actual BDR/Brauer-corner models give the ordinary and mixed block relations for the selected whole blocks, including all indicated coefficients and central fibers.
\end{lemma}
\begin{proof}
Suppose $s$ has order $2\cdot3$ and $C^\circ(s)$ has root system $A_1^4$. Put $a=s^2$ and $b=s^3$. Then $s=a^2b$, where $a$ has order $3$, $b$ is an involution, and $[a,b]=1$. The element $a$ remains quasi-isolated. A proper Levi containing $C(a)$ would also contain $C(s)$. Its connected centralizer cannot have type $A_2^3$, since three orthogonal $A_2$ factors contain at most three mutually orthogonal root directions, whereas $C^\circ(s)$ contains four. Hence $L_a^*=C^\circ(a)$ has type $D_4T_2$. It is an $F$-stable proper Levi normalized by the full centralizer of $s$. The source retains the central order-$3$ factor $a^2$ and the involution $b$ inside the $D_4$ parent. The latter remains a nonprincipal source.

The order-$3$ $D_4$ parameter is included by taking $s=a$ and $b=1$. For every commuting $\ell$-element $u$, the $\ell'$-part of $su$ is $s$. Thus $C^\circ(su)\subseteq C^\circ(s)\subseteq L_a^*$ and $C(su)^F\subseteq C(s)^F$. The same generalized BDR source is therefore used on the whole selected $\ell$-series, including all $u$.

Let $J=L_a^F$, and let $K$ be the normalizer endpoint corresponding to $L_a^*C(s)^F$. The quotient $K/J$ has order $1$ or $3$. Retain the actual $\operatorname{Spin}_8$--torus central isogeny, its rational cokernel, the chosen source block, and its possible $K/J$ orbit. The prescribed defect group $D$ lies in $J$ because $K/J$ is an $\ell'$-group, $D$ need not be Sylow in $J$.

The ordinary $D_4$, ${}^2D_4$, and ${}^3D_4$ source systems supply the $J$-side pairs with their actual triality and central fibers. The normal-subgroup Clifford and Fong transport gives the specified source-block map
\(\Irr_0(K,c)\xrightarrow{\Phi_c}\Irr_0(N_K(D),c_D),\)
including the nonprincipal involution source when $b\ne1$. Let $R$ be the selected global BDR map and $R_D$ the local map from the actual Brauer corner of the same complex. The correspondence is $\Omega_B=R_D\circ\Phi_c\circ R^{-1}$. The same Clifford model transports moving source blocks and $\operatorname{Lin}(K/J)$ twists, full-centralizer containment in $L_a^*$ is not assumed.

In the rational frame write $F=\rho\varphi^f$, where $\rho$ belongs to a finite Tits--diagram group $\Gamma$ whose order is divisible only by $2$ and $3$. The prime-field map $\varphi$ commutes with the chosen finite lifts. Let $m=\ell^v$ be the relevant field $\ell$-part and $e=\exp\Gamma$. Choose $j$ with $jm\equiv1\pmod e$. Then the positive Steinberg root $\psi=\rho^j\varphi^{f/m}$ satisfies $\psi^m=F$. If a prescribed group lift differs from this representative, retain its full $J$-valued norm. The degree-zero kernel includes $J$ and the full implementing center. The strict $\ell$-primary tuple action uses the actual diagonal defect corresponding to $D$, without averaging.

For the remaining $\ell'$-quotient $Q$, use the regular-lift sectors and their common Morita model. The raw intertwiners retain the correcting words and a central cocycle. On the pro-$\ell$ part of the center, the coprime cochain is $b(g)=(\prod_{x\in Q}c_U(g,x))^{1/|Q|}$. The $|Q|$th root is taken in that pro-$\ell$ part, while the residual finite factor stays on the common factor cover. This treats a potentially nonabelian $Q$ without averaging the strict $\ell$-part or removing the source return.

The global and local comparisons use the same complex, raw correspondences, and specified Brauer pair. The source's regular-fiber covariance transports moving sectors and common quotient lines. On each associated pair, the integral-Euler and common-Hom comparison and the same Brauer residue align the remaining $\ell'$-line. The equal Brauer residues identify the remaining prime-to-$\ell$ comparison lines. On the original permutation complex, \eqref{eq:D-Rickard-Morita-Hom-detection} excludes every mismatched upper block corner. Its Brauer image therefore gives the same Harris--Kn\"orr square. Thus $\Omega_B$ has both the mixed and ordinary block relations in the order-$3$ $D_4$ and order-$2\cdot3$ $A_1^4$ families. The selected ordinary corners use only the coprime quotient and retain the specified intermediate coefficients and full implementing-centralizer scalar.
\end{proof}

\begin{lemma}\label{lem:E6-good-isolated-involution-HC}
Let $p$ be odd, $\ell\ge5$ with $\ell\ne p$, and let $s$ be the isolated involution whose connected dual centralizer has type $A_5A_1$. For each commuting $\ell$-element $u$, the full dual centralizer of $su$ is connected. The indicated common source and Hecke models give the same factors, full scalars and mixed comparison for the matched global and source characters, retaining the actual central-isogeny fibers.
\end{lemma}
\begin{proof}
Assume $p$ is odd, $\ell\ge5$, $\ell\ne p$, and $s$ is the isolated involution whose connected dual centralizer has type $A_5A_1$. Let $u$ be an arbitrary commuting $\ell$-element. The central cover of the adjoint dual group has kernel $\mu_3$, and $su$ has order $n$ prime to $3$. An arbitrary lift can be adjusted by a unique element of $\mu_3$ to give a lift $\widetilde{su}$ whose order is prime to $3$, uniqueness makes this lift rational. If a lift of a centralizer element conjugates $\widetilde{su}$ by $z\in\mu_3$, then $z^n=1$ and therefore $z=1$. The connected-centralizer theorem on the simply connected cover gives connected $C_{X^*}(su)$ for every such $u$. The rational type-$A$ labels are transported by the actual power action on $u$ and its Frobenius orbits. Retain this character-level Jordan parametrization with the actual central isogeny and finite-point fibers.

Let $H$ be the finite source group in the common full-rank $A_5A_1$ root frame. Its simply connected product cover has type $\mathrm{SL}_6\times\mathrm{SL}_2$. The central $2$-kernel and finite $H^1$ cosets remain part of $H$. The involution gives a quadratic source character $\kappa_s$. For the selected unipotent source block $c$ and character $\tau$, put $\widetilde\tau=\kappa_s\tau$ and $\widetilde c=\kappa_s c$. The block-distribution and height correspondence uses the same $e$-cuspidal datum on both sides. It does not by itself supply the local or upper-block maps.

For later comparison, the $p'$-degree ratio has the uniform cyclotomic expression
\[
 I(x)=\frac{(x^8-1)(x^9-1)(x^{12}-1)}{(x^2-1)(x^3-1)(x^4-1)}
 =\Phi_3(x)\Phi_4(x)\Phi_6(x)\Phi_8(x)\Phi_9(x)\Phi_{12}(x),
 \; x=\epsilon q.
\]
For matched Jordan labels $\chi$ and $\tau$, one has $\chi(1)_\ell=I(x)_\ell\tau(1)_\ell$. Thus height zero need not mean $\ell'$-degree in $X$.

The two root factors of $H$ have different ranks and are preserved by the specified returns. The odd-order color $u$ has a unique lift through the central $2$-kernel. Write its $A_1$ component as $u_1$. If $u_1\ne1$, take a torus containing $u_1$ and the corresponding common proper Levi $M$ of derived type $A_5$. For the same source character $\beta$, the ordinary inductions give
\(\chi=\varepsilon_X\varepsilon_M R_M^X(\beta),\;
 \widetilde\tau=\varepsilon_H\varepsilon_M R_M^H(\beta).\)
Their full-centralizer containment and common restoring coset give the specified common-Hom comparison, with actual norms and full scalar.

If $u_1=1$, use the common $A_5$ Levi and the highest-root rank-one factor. The two ordinary inductions have labels $1$ and $\mathrm{St}$, each of multiplicity $1$ and with degree ratio $q$. With the same source intertwiner, the raw operators $I_X,I_H$ have identity-coset square coefficients $q^{21}$ and $q$. Their trace-zero and degree-ratio relations give the normalization
\(T_X=\varepsilon_\beta q^{-10}I_X,\; T_H=I_H,
 \; (T_i-q)(T_i+1)=0.\)
The sign $\varepsilon_\beta$ follows the chosen Jordan label and is transported with it. The characteristic-zero idempotents $e_1=(T+1)/(q+1)$ and $e_{\mathrm{St}}=(q-T)/(q+1)$ select the corresponding summands on both sides. Their integrality is not asserted when $\ell\mid q+1$. The source quadratic lines, extension-map cochains, and actual field returns remain in both models. The two summands use the same source intertwiner and the same transported projector. Their common-Hom comparison therefore gives equal factors, full implementing scalars and mixed functions on the whole colour family.

When a source Hecke chain has actual parameter $Q$, the longest-element exponent $r_\lambda=m(m-1)/2+\sum_{(i,j)\in\lambda}(j-i)$ determines the quadratic normalization. For $\sigma\in\mathcal H_\ell$ acting on $\ell'$-roots by the $\ell^r$ power, the additional square-root factor is $\bigl(\frac{Q\bmod\ell}{\ell}\bigr)^{rr_\lambda}$. Retain the source extension and semilinear Hecke-label terms separately, a rational base label alone does not remove them.
\end{proof}

\begin{lemma}\label{lem:E6-good-isolated-involution-local}
In the isolated-involution source of Lemma~\ref{lem:E6-good-isolated-involution-HC}, let $D$ be the actual marked defect. If its source $A_1$ projection is nontrivial, the indicated finite centralizers and canonical blocks agree. Otherwise, for $D\ne1$, the stated inertia supplement and integral local Morita bimodules give the local Brauer-correspondent map $R_D$ while retaining every defect fiber and actual return.
\end{lemma}
\begin{proof}
The marked-defect construction realizes one actual $D$ in the common root-normalizer model, retaining the torus part and Tits representatives. Write its source $A_1$ projection as $D_1$. If $D_1\ne1$, the $A_1$ weights on outside root spaces are $\pm1$, and those on rank-one roots are $\pm2$. Since $D_1$ has odd order, the source calculation gives $C_X(D)=C_H(D)$ in the common finite frame. The marked centralizer block and canonical character are the same, so the local canonical arrow is the identity. This branch allows nonabelian $D$.

If $D_1=1$ and $D\ne1$, the source rank-one block forces $\ell\nmid q^2-1$. Put $d=\operatorname{ord}_\ell(\epsilon q)>2$ and write the type-$A_5$ datum as $6=m_0+dw$, with $w\ge1$. Then $m_0\le3$ and $w<\ell$. The type-$A$ defect construction gives $D$ toral and abelian. The orthogonal-centralizer argument excludes a $D_n$ component from $C_X(D)$, leaving type-$A$ components. For the marked inertias $I_H\le I_X$, inclusion induces an injection $I_H/(DC_H(D))\to I_X/(DC_X(D))$. The equality of quotient orders gives the actual supplement
\(I_X=C_X(D)I_H,\; I_H\cap C_X(D)=C_H(D).\)
This supplement does not identify the full normalizers or their Fong indices.

Let $K_X=C_G(D)$ and $K_H=C_H(D)$, and take their common Levi $L_D$ in the chosen $A_5$ frame. The highest-root radical has degree-one space $V=\bigwedge^3(k^6)$, with a nondegenerate alternating wedge pairing, and a one-dimensional degree-two center. Since $D$ has order prime to $p$, averaging over $D$ gives a self-adjoint projection $V\to V^D$. The pairing on $V^D$ is therefore nondegenerate. Write $\dim V^D=2r$. The two local radicals then have dimensions $2r+1$ and $1$. With one marked source $\beta$ and the same rank-one label, their raw operators normalize as
\(T_X=\varepsilon_Dq^{-r}I_X,\; T_H=I_H,
 \; (T_i-q)(T_i+1)=0.\)
Here $\ell\nmid q+1$, so the two rank-one idempotents displayed above are integral in this local branch. The actual highest-root square and source norm are retained.

For the central-defect source block $a$ of $L_D^F$ and the corresponding marked blocks $b_{i,\eta}$ of $K_i^F$, the local construction uses the actual bimodules
\(\mathcal F_i=b_{i,\eta}\,\mathcal O K_i^F e_{U_i^F}a\;(i=X,H).\)
Their augmentation fibers modulo the common central defect are multiplicity-one matrix-block bimodules. The bimodules and their endomorphism modules are finite free over $\mathcal OD$. Modulo the augmentation ideal and the maximal ideal of $\mathcal O$, the evaluation maps are the isomorphisms of the multiplicity-one matrix-block Morita equivalence. Nakayama's lemma therefore makes the evaluation maps surjective upstairs, equality of their finite free ranks makes them isomorphisms. Thus the integral Morita arrow retains every defect fibre. The actual inertia representatives, field words, and their internal products act on both bimodules through the same group-algebra construction. Fong and Clifford induction then give the local map $R_D$ between the specified Brauer correspondents, without equating their induction indices. This local model is not a global whole-block Morita claim.
\end{proof}

\begin{lemma}\label{lem:E6-good-isolated-involution-assembly}
In the isolated-involution setting of Lemmas~\ref{lem:E6-good-isolated-involution-HC} and~\ref{lem:E6-good-isolated-involution-local}, the indicated Jordan, type-$A$ and local maps define $\Omega=R_D\circ\Phi_{\widetilde c}\circ J_s^{-1}$. The common canonical-column anchors and mixed-fixed correction give its ordinary intermediate-block identities and all indicated coefficients, retaining the mixed comparison and central scalar.
\end{lemma}
\begin{proof}
Let $J_s$ be the fixed global/source Jordan map, $\Phi_{\widetilde c}$ the type-$A$ source correspondence, and $R_D$ the local arrow above. Define the map by $\Omega=R_D\circ\Phi_{\widetilde c}\circ J_s^{-1}$. For a matched pair, let $Y=XA$ be an actual upper witness, $C=C_Y(X)$, $F=Y/(XC)$, and $R=Y[B]/(XC)$ the effective Dade quotient. The ordinary correction produces a line on $F$, while the canonical relative Dade discrepancy is a mixed-invariant $\tau\in\operatorname{Lin}_{\ell'}(R)$. The connected-centralizer color model places base values in an $\ell$-power cyclotomic field. Choosing a coefficient actor fixing those roots and acting by the $\ell$th power on $\ell'$-roots gives $\tau^{\ell-1}=1$. The corresponding criterion supplies a mixed-fixed correction if $\tau|_{R\cap F'F^{\ell-1}}=1$. The positive-field construction below verifies this restriction condition by placing the same raw upper pair in its canonical covering block. It therefore permits the exponent-extension lemma to produce the mixed-fixed correction.

Let $Q$ be the characteristic maximal normal abelian part of the marked defect, with $D=Q\rtimes P$, and take the common canonical column in $C_G(Q)$ and $C_H(Q)$. A positive field power of exponent divisible by $\ell-1$ acts on $Q$ by a scalar congruent to $1$ modulo $\ell$. In the specified $\ell'$ finite frame, this action has both $\ell$-power and $\ell'$ order, so it fixes $Q$. The actual place matrices also fix $P$. The product-variety construction retains the field or graph wrap and supplies a stable parabolic and canonical-column block anchor. Equivariant transitivity compares the paths through the $A_5$ Levi and through $C_G(Q)$. The global and local highest-root normalizations differ by the rational power of $q$ and common branch sign. The common canonical column has a nonzero coefficient on each selected source label. Equivariant transitivity transports this coefficient through both induction paths, and the common rational normalization and branch sign cannot make it zero. The maximal Brauer pair consequently places both raw extensions in the same marked canonical cover block.

For every height-zero color, the source uses the same central $\ell$-primary line and its unique extension over the cyclic $\ell'$-layer. Its decomposition at the identity is $1$. The canonical-column identity gives $\tau=1$ on the positive field powers in $F^{\ell-1}$, and the common determinant fibres give $\tau=1$ on $R\cap F'$. Hence $\tau|_{R\cap F' F^{\ell-1}}=1$. The line descends to the corresponding subgroup of the abelian exponent-$(\ell-1)$ quotient and extends there with values in $\mu_{\ell-1}$. The source normalizer preserves this extension as in the common-source construction. Combining the Sylow lines by Lemma~\ref{lem:sylow-mixed-correction} and applying Lemma~\ref{lem:common-dade-error} gives all intermediate-block identities and coefficients, retaining the factor, mixed comparison and central scalar.
\end{proof}

\begin{lemma}\label{lem:E6-good-isolated-three-source}
Let $\ell\ge5$, $\ell\ne p$, and let $s$ be the indicated isolated order-$3$ parameter of $E_{6,\mathrm{sc}}^\epsilon(q)$ with $q>2$. The actual $A_2^3$ source, rational component and central fibers are as constructed below. Its marked defect is toral and abelian. The active-arm cases and the associated component-label conventions retain all central-defect fibers.
\end{lemma}
\begin{proof}
Assume $\ell\ge5$, $\ell\ne p$, and let $s$ be an isolated semisimple element of order $3$. Thus $p\ne3$, while $p=2$ is allowed. The endpoint $q=2$ is treated by the finite-cover constructions in Section~\ref{sec:E6-exceptional}. The present Mackey construction is used for $q>2$. Write $H_0^*=C_{G^*}^\circ(s)$ and $A_s=C_{G^*}(s)/H_0^*\cong C_3$. The group $A_s$ cyclically permutes the three $A_2$ arms. Keep the connected dual source and its branching extension distinct from $H_0^*$ and from $X$.

The source root datum gives $H\cong(\mathrm{SL}_3\times\mathrm{SL}_3\times\mathrm{SL}_3)/\operatorname{diag}(\mu_3)$. In contrast, the simply connected cover of $H_0^*$ has central kernel of order $3^2$. Retain the fixed-point kernel and $H^1$ cokernel when taking finite points. A Tits representative $n$ of the cyclic arm permutation can be chosen with $n^3=1$, using an odd-order complement in its inverse image over the Tits $2$-kernel. Thus the geometric source extension is $\widehat H=H\langle n\rangle$. The Chevalley involution $\omega$ fixes the chosen Tits representatives, inverts the common torus, and acts trivially on the component quotient. A graph automorphism acting by inversion on that quotient remains a separate actor.

When the rational component is nontrivial, use the frame $F_H=\operatorname{Int}(n^j)\omega^tF_q$, with $\epsilon=(-1)^t$ and $\widehat H^{F_H}=H^{F_H}\rtimes\langle n\rangle$. When Frobenius inverts the component group, its rational fixed component is trivial. The corresponding permuted finite factors remain in their actual rational form.

For a commuting $\ell$-element $u$, the unique $\ell$-primary lift through the central $3$-kernel gives connected $C_{H_0^*}(u)$. Since $s$ and $u$ are the respective $\ell'$- and $\ell$-parts of $su$,
\(C_{G^*}(su)=C_{C_{G^*}(s)}(u),\;
 A(su)\cong\operatorname{Stab}_{A_s}([u]_{H_0^*}).\)
The full centralizer can still have a $3$-component. The source label consists of the connected Jordan datum $(u,\rho)$, its component orbit, and the actual Clifford stabilizer and extension label. The unique rational $\ell$-primary lift of $u$ also gives $\partial_F(su)=\partial_F(s)$ for the central $3$-cover. Thus the chosen faithful central fiber remains when a color is added.

For a component-stable connected source character $\xi$, its extensions across $C_3$ form a torsor under the quotient's linear characters. The duality gives $\xi^{\omega c}=\xi$ and makes $\omega c$ invert this odd-order torsor. Hence there is one fixed extension $\widehat\xi_0$. Fix the quotient line $\nu$ dual to the actual global diagonal generator $\delta$, and put $\widehat\xi_j=\widehat\xi_0\nu^j$. The prescribed base correspondence sends these labels to $\chi_0^{\delta^j}$, with $\chi_0$ the matching reflection-fixed global origin. For a free component orbit, use the unique induced character. The same diagonal--component pairing transports both indices under ordinary and coefficient actors. The restoring word for $s$ accompanies the Galois action.

The central parameter $s$ also supplies the actual source line $\kappa_s$ of order dividing $3$. Use its prescribed extension $\widehat\kappa_s$ to twist the source block and characters before applying the base Jordan map $J_s$. This retains the common scalar on $Z(X)$ and the whole-block partition. The character-level construction fixes the intended labels and heights, associated factors and block relations require the models below.

For the marked $e$-cuspidal datum, the defect construction has $D=Z\dot V$, with $V$ an $\ell$-subgroup of $W(A_2)^3$. The Weyl group has only the prime divisors $2$ and $3$, so $\ell\ge5$ gives $V=1$. Thus $D$ is the marked toral, abelian defect subgroup. If $D\ne1$, then $C_G(D)$ is a connected proper Levi and $D\le Z(C_G(D))$. The actual normalizer need not lie in that connected centralizer. The prescribed Brauer pair uses the same torus mark, and the central-defect local block retains every $D$-linear fiber, not only its canonical character.

For an actual rational source factor $A_2^\eta(Q)$, let $Q$ be the field size of its Frobenius orbit. Its type-$A$ block datum satisfies $3=|\kappa|+dw$, with $d=\operatorname{ord}_\ell(\eta Q)$. If $w=0$, its defect is trivial. If $d>1$ and $w>0$, then $w\le3/d<2$, so $w=1$ and $|\kappa|\le1$. This is the principal positive-defect block. For $d=1$, the positive-defect unipotent block is also principal. Its defect is a Sylow $\ell$-subgroup of the special factor. In an active geometric factor, the three natural $D$-weights are distinct, so its centralizer is a torus, inactive factors retain their $A_2$ root groups.

The activity set is Frobenius-stable and determined by $D$. If it is nonempty and proper, a cyclic permutation of all three arms cannot preserve it. Hence $N_{\widehat H^F}(D)\subseteq H^F$. If all three arms are active, the connected source block is principal and $D$ is Sylow in both $H^F$ and $\widehat H^F$. The selected source block is then a linear twist of the principal block, retaining the actual $\widehat\kappa_s$ and component line. If $D=1$, use the identity pair for the ambient defect-zero block.
\end{proof}

\begin{lemma}\label{lem:E6-good-isolated-three-mixed}
In the isolated order-$3$ source of Lemma~\ref{lem:E6-good-isolated-three-source}, the actual type-$A$ source systems, component Clifford transport and local Brauer arrow define the common height-zero map $\Omega_B$. The connected, component-$3$ and $u=1$ comparisons give the same associated-pair mixed data, retaining the full scalar and actual field returns.
\end{lemma}
\begin{proof}
Assemble the type-$A$ source systems on active factors and the defect-zero identity on inactive factors, retaining the actual tensor cycles, central quotient, and finite $H^1$ fibers. Clifford transport across the rational component gives the chosen source-block correspondence $\Phi_c$. The local canonical comparison uses the same maximal-pair mark, its integral central-defect fibers, and the actual Fong inertias, call the resulting arrow $R_D$. The actual type-$A$ source systems and the integral local arrow just constructed define the single height-zero map $\Omega_B=R_D\circ\Phi_c\circ J_s^{-1}$. The three arrows retain the same defect, central fiber, and component labels. Their character-level equivariance alone does not give the associated-pair or upper-block assertion.

For $u\ne1$, put $K^*=C_{G^*}(u)$ and $L^*=C_{H_0^*}(u)$. The connectedness and good-prime arguments make $K^*$ a proper Levi, transported naturally by ordinary actors and powers of $u$. If the full $C_{G^*}(su)$ is connected, $L^*$ is a common Levi of $G^*$ and $H_0^*$. The two signed ordinary inductions from the same source character $\beta$ give the prescribed global and connected-source characters. The actual field-product model retains its wrap $k$, common Hom at $\beta$ cancels the same source factor and mixed cochain. If the source component orbit is free, the specified Clifford induction returns to the actual branching source.

If the full centralizer has a nontrivial $3$-component, make the remaining proper-Levi comparison in the pure type-$A$ extended-Levi model. Its actual representative satisfies $n_u^3=z_u$ in the connected Levi, and $z_u$ acts by its actual source matrix. The global type-$A$ complex and its local Brauer image use the same $3$-component carrier and reflection-fixed origin. Their projective transports retain a common finite factor $\alpha$, not assumed trivial. Tensoring with the same source pair gives factors $\alpha\beta$ on both sides, common Hom retains their mixed functions and full centralizer scalar. The actual local inertia and Fong induction then produce the prescribed $\Omega_B(\chi)$ without choosing a new local character.

For the faithful $u=1$ reflection representative, the common-field model keeps the source component and field return together. With its actual field generator $a$,
\(a^f=n^{-j},\; Y/X\cong C_f,\; \Pi/H^F\cong C_{3f}.\)
The specified Coxeter and norm construction gives compatible reflection-fixed global and source extensions on the same actual upper groups. The source restriction is the chosen $\widehat\xi_0$. Their tensor on the common fiber group gives the relative model. Other members of the $3$-packet are transported by the same diagonal action. This does not assert that every source extension can be chosen over the same small cyclotomic field.

The connected, $3$-component and $u=1$ constructions give the same $\Omega_B$ with its common source model and actual local Brauer arrow. Their common-Hom spaces identify the mixed comparisons. We now establish the ordinary upper-block identities on this fixed pair by the canonical-column anchors below.
\end{proof}

\begin{lemma}\label{lem:E6-good-isolated-three-odd-anchors}
For the order-$3$ map $\Omega_B$ of Lemma~\ref{lem:E6-good-isolated-three-mixed}, the canonical field discrepancy satisfies the indicated exponent and mixed-fixed extension criterion, with the diagonal $3$-direction retained separately. The odd cyclic Dade layers and outer $\ell$-layer have the stated same-pair block anchors.
\end{lemma}
\begin{proof}
Fix a matched pair $(\chi,\psi)$ for $\Omega_B$ and the prescribed common-factor, full-scalar mixed models. In an actual ordinary witness write $X\triangleleft Y=XA$, $X\cap A=N_X(D)$, $C=C_Y(X)$, and $F=Y/(XC)$. Let $T=Y[B]$ be the Dade ramification group and put $R=T/(XC)$. The ordinary correction gives a line on $F$. Its relative discrepancy on $R$ is a canonical mixed-invariant $\ell'$-line $\tau$. The odd-layer anchors and the period-$1$ and period-$3$ canonical-column calculations below extend this same $\tau$ to a mixed-fixed correction on $F$. The restriction to the relevant power subgroup is established there before Lemmas~\ref{lem:sylow-mixed-correction} and \ref{lem:common-dade-error} are applied.

The effective outer group lies in $D_0\rtimes A_0$, where $|D_0|$ is $1$ or $3$ and $A_0$ is the actual abelian field--graph image. The source separates the diagonal $3$-direction from the field quotient. If $F$ is nonabelian and contains $D_0$, then $F'=D_0$ and the field calculation takes place on $F/D_0$. If $F$ is abelian and contains $D_0$, the reflection action gives the corresponding direct decomposition of the Dade subgroup into diagonal and field parts. The diagonal line remains on its actual $3$-factor.

Choose the fixed reflection origin $\chi_0$ in a packet, and put $n=\ell-1$. Let $b\in\{0,1\}$ satisfy $\ell\equiv(-1)^b\pmod3$, and take $\sigma_b\in\mathcal H_\ell$ acting by the $\ell$th power on $\ell'$-roots and by $(-1)^b$ on $\ell$-power roots. On the base field $\mathbb Q(\mu_{3\ell^a})$, the mixed actor $(\gamma^b,\sigma_b)$ fixes this origin and its prescribed local partner. Its action gives $\tau_f^n=1$ on the field part, while the diagonal $3$-line remains separate. If $B_f$ is the effective abelian field quotient and $R_f$ the image of $R$ there, the extension criterion is
\[
 \text{a compatible mixed-fixed correction exists if and only if}
 \; \tau_f\bigm|_{R_f\cap B_f^n}=1.
\]
This criterion retains the actual diagonal transport and does not apply the involution-source formula $\tau^{\ell-1}=1$ indiscriminately to the $3$-direction.

Let $B_o$ be the Hall $\{2,\ell\}'$ part of the field quotient. It is cyclic. Transport the common Chevalley opposition by the Lang element used for the marked torus and defect. The resulting reflection $j$ preserves $D$ and its marked pair, with its base-inner square return retained. For $u=1$ and the nonzero connected branch, use the global--source relative model. For the nonzero $3$-component branch, use the global--$K(u)$ model and its paired local geometry. The specified odd-layer construction selects $j$-dual-fixed covering blocks and compatible relative extensions in both cases. The local Morita or Fong transport uses the same $D$, canonical block, and component return.

On the odd cyclic Dade layer, the uniqueness of the reflection-fixed covering block and the Harris--Kn\"orr pairing give the block anchor. Lemma~\ref{lem:common-dade-error} propagates the canonical block identity beyond that layer by the integral class-sum comparison, retaining every ordinary coefficient. Comparing this anchor with the full joint system gives a mixed-fixed line $\delta_o$ with
\(\delta_o|_{R_f\cap B_o}=\tau_f|_{R_f\cap B_o},\;
 \delta_o^n=1.\)
Consequently $\tau_f$ is trivial on $R_f\cap B_o^n$, including the odd $3$-primary field direction. The field $\ell$-part has a unique block covering the stable base block. The maximal Brauer pair identifies the global and local covers.
\end{proof}

\begin{lemma}\label{lem:E6-good-isolated-three-twoanchors}
For the isolated order-$3$ map $\Omega_B$ of Lemma~\ref{lem:E6-good-isolated-three-mixed}, the period-$3$ and period-$1$ canonical-column constructions give the required $2$-layer restriction. Together with the odd anchors of Lemma~\ref{lem:E6-good-isolated-three-odd-anchors}, they give every ordinary intermediate-block identity and inverse-factor coefficient on the same full mixed pair.
\end{lemma}
\begin{proof}
Use the marked torus, defect $D$, source and actual mixed witness of Lemmas~\ref{lem:E6-good-isolated-three-source}--\ref{lem:E6-good-isolated-three-odd-anchors}. Put $n=\ell-1$ and retain the field Dade discrepancy $\tau_f$ and its relevant field quotient.

For rational period $3$, the local source is a common regular torus with its actual defect and source line $\theta_u$. On the full cyclic $2$-direction $E$, choose the actual lift $a$ with $a^{|E|}=k$ in the $\ell'$-torus part, and a genuine source extension satisfying $\widehat\theta_u(a)^{|E|}=\theta_u(k)$. In the split case $E$ may be a slanted graph--field subgroup. The additional graph factor has exponent at most $2$, so the $n$th-power subgroup is captured by $E^n$. In the twisted case retain the actual graph wrap and its stable torus and Borel in the product model.

The global torus Euler character and local induced character use this same upper source line. Their relative virtual character contains $\chi\boxtimes\psi^\vee$ with odd multiplicity, and the common source line cancels under a mixed return. The prescribed canonical-column support on Dade powers uses the same $D$-centralizing torus and actual Brauer pair. The odd-multiplicity selection then gives a mixed-fixed block anchor on $E$ and $\tau_2|_{R_2\cap B_2^n}=1$ for this period. The two Euler models use the same actual graph wrap and canonical column, so both are retained in this block comparison.

For the remaining rational period-$1$ case, the source records a common ordinary HC datum and the same normalized relative Hecke algebra on the global and source sides. A simple generator has its actual parameter $Q_s$ and satisfies $T_s^2=Q_s+(Q_s-1)T_s$. The function-space field and opposition operators use the same source returns and normalized supports. On a common relative multiplicity module $E_\eta$, taking $\operatorname{Hom}_{\mathcal H}(E_\eta,-)$ gives the two associated systems with the same factor and mixed comparison, $\dim E_\eta$ may be even. On positive field powers $y=F_p^{nv}$, the finite-frame action fixes the actual $D$, retaining the internal Tits and field-return words.

Put $V=C_G(D)$. When the ordinary HC Levi $M$ equals $V$, the same raw upper extension has a nonzero coefficient in induction from the prescribed canonical source. In the faithful ambient period-$3$ boundary, $M$ has derived type $A_2^2$ and $V$ has derived type $A_2$, neither contains the other. Compare instead the two actual paths
\(T\longrightarrow M\longrightarrow G,\; T\longrightarrow V\longrightarrow G\)
through their common torus and the same field operator. The type-$A$ source concentration and torus transitivity retain the actual $3$-component sector and give the nonzero coefficient for the same raw extension. The $V$-side canonical carrier remains one carrier even when the $M$-side has several component labels.

The prescribed canonical-column argument and actual Brauer pair give the corresponding ordinary block identity on each positive Dade field layer, for every retained height-zero color. Its $\ell$-primary central color extends over the cyclic $\ell'$-layer with identity decomposition value. The resulting $2$-layer discrepancy satisfies the restriction above. With the odd anchor and diagonal line, the source's extension criterion supplies the mixed-fixed correction on the original $\Omega_B$ pair. The common-HC and finite-product models place the fixed extensions in the canonical-column covers on the required power subgroup. The resulting discrepancy restriction permits the mixed-fixed extension just constructed. Lemmas~\ref{lem:sylow-mixed-correction} and \ref{lem:common-dade-error} then give every ordinary intermediate group and inverse-factor coefficient. Section~\ref{sec:E6-exceptional} treats $q=2$ and its exceptional finite covers.
\end{proof}

\begin{proposition}\label{prop:E6-good-isolated-construction}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ and let $\ell\ge5$ with $\ell\nmid q$. The nonidentity quasi-isolated $\ell$-blocks with connected centralizer of type $A_5A_1$, $A_2^3$, $D_4T_2$ or $A_1^4$ admit source-preserving height-zero correspondences with all ordinary and mixed block comparisons. The construction retains the full component group and every actual central fibre.
\end{proposition}
\begin{proof}
Let $\ell\ge5$, $\ell\ne p$, and $X=E_{6,\mathrm{sc}}^\epsilon(q)$. The quasi-isolated geometric parameters have connected centralizer root systems $E_6$ for $s=1$, $A_5A_1$ for an involution, $A_2^3$ or $D_4$ for a parameter of order $3$, and $A_1^4$ for one of order $2\cdot3$. The component group is $C_3$ in the last three nontrivial types and is trivial for the involution. Retain the torus, rational class, and individual block in each case. Parameters of order $2$ or $2\cdot3$ are absent in defining characteristic $2$, those of order $3$ or $2\cdot3$ are absent in defining characteristic $3$.

Lemma~\ref{lem:E6-good-isolated-D4-parent} gives the whole-block comparison for the order-$3$ $D_4$ and order-$2\cdot3$ $A_1^4$ families through their actual common $D_4$ parent.

For the isolated involution with dual type $A_5A_1$, use the finite source group $H$, quadratic source line $\kappa_s$, selected block $c$ and character $\widetilde\tau=\kappa_s\tau$ of Lemma~\ref{lem:E6-good-isolated-involution-HC}. The lemma gives connected full centralizers for the indicated colors and the common-Hom comparison, with the actual central fibers and Hecke normalizations retained.

For the isolated involution, Lemma~\ref{lem:E6-good-isolated-involution-local} gives the actual marked defect $D$ and the local arrow $R_D$. It is the identity on the common centralizer branch and is the indicated integral Morita/Fong map in the other branch. The actual inertia and defect fibers remain fixed for the global assembly.

Lemma~\ref{lem:E6-good-isolated-involution-assembly} assembles the isolated-involution source and local arrows into $\Omega$, with canonical-column anchors and the full ordinary and mixed block comparisons.

For the isolated order-$3$ parameter with $q>2$, use the actual connected source $H$, extension $\widehat H$, component group $A_s$, source line $\kappa_s$, Jordan map $J_s$ and marked toral defect $D$ of Lemma~\ref{lem:E6-good-isolated-three-source}. Its active-arm cases retain the finite central fibers and component labels. The finite-cover endpoint $q=2$ is treated in Section~\ref{sec:E6-exceptional}.

Lemma~\ref{lem:E6-good-isolated-three-mixed} constructs the same order-$3$ height-zero map $\Omega_B$ and its associated-pair mixed comparison for the connected, component-$3$ and $u=1$ cases. The ordinary upper-block anchors are treated next.

For a matched pair of $\Omega_B$, retain the effective field quotient $B_f$, its Dade image $R_f$, the field discrepancy $\tau_f$ and $n=\ell-1$ as in Lemma~\ref{lem:E6-good-isolated-three-odd-anchors}. The odd cyclic layers and outer $\ell$-layer have its same-pair anchors. The remaining $2$-layer restriction is addressed next.

Lemma~\ref{lem:E6-good-isolated-three-twoanchors} supplies the period-$3$ and period-$1$ $2$-layer anchors and hence the full ordinary block identities and mixed comparison on the same $\Omega_B$.
\end{proof}

\section{Unipotent blocks at good primes}\label{sec:E6-unipotent-good}
\begin{lemma}\label{lem:E6-good-unipotent-cyclic-Sylow}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ and $\ell\ge5$ with $\ell\nmid q$. The only possible nonabelian good-prime Sylow range is $\ell=5$ and $q\equiv\epsilon\pmod5$. If $d_\epsilon=\operatorname{ord}_\ell(\epsilon q)\in\{5,8,9,12\}$, every positive-defect block has full cyclic Sylow defect and the indicated rooted cyclic construction gives its mixed block relation. The central quotient retains the actual defect normalizers.
\end{lemma}
\begin{proof}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$, with $\ell\ge5$ and $\ell\ne p$. Put $Q=\epsilon q$, $d_\epsilon=\operatorname{ord}_\ell(Q)$, and $e=\operatorname{ord}_\ell(q)$. The signed integer $Q$ is used for order polynomials. The cuspidal theory uses $e$, which is not silently replaced by $d_\epsilon$ in the twisted form. For the fundamental degrees $\mathcal D=\{2,5,6,8,9,12\}$, put $a=v_\ell(Q^{d_\epsilon}-1)$ and $m_d=|\{m\in\mathcal D\mid d_\epsilon\mid m\}|$. The order formula and lifting the exponent give
\[
 v_\ell(|X|)=a m_d+
 \sum_{\substack{m\in\mathcal D\\d_\epsilon\mid m}}v_\ell(m/d_\epsilon).
\]
The second term can be nonzero only for $\ell=5$ and $d_\epsilon=1$. For $\ell\ge7$, the Weyl group is an $\ell'$-group, so a Sylow $\ell$-subgroup lies in a rational torus. For $\ell=5$ and $d_\epsilon\ne1$, the period-$2$ and period-$4$ tori have orders
\(|(Q+1)^4(Q-1)^2|,\; |(Q^2+1)^2(Q-1)^2|,\)
respectively, and contain the full Sylow $5$-part. Hence the only possible nonabelian good-prime Sylow range is $\ell=5$, $q\equiv\epsilon\pmod5$.

Every unipotent character kills $Z(X)$, and $Z(X)$ is an $\ell'$-group. The ordinary characters in one unipotent block therefore share the trivial central character. For $S=X/Z(X)$ and a defect group $D$, the central $\ell'$-extension $DZ(X)$ has unique Sylow $\ell$-subgroup $D$. Hence $N_X(D)/Z(X)=N_S(DZ(X)/Z(X))$. This exact normalizer quotient is used on both sides of the chosen correspondence, while ordinary diagonal action remains in the upper ambient group.

If $m_d=1$, equivalently $d_\epsilon\in\{5,8,9,12\}$, the Sylow-torus construction gives a cyclic $P\in\operatorname{Syl}_\ell(S)$ with
\(C_S(P[\ell])=C_S(P),\; N_S(P[\ell])=N_S(P).\)
These equalities allow arbitrary $|P|$. If $1\ne D\le P$ is a block defect, then $P[\ell]\le D$ and $C_S(D)=C_S(P)$. The maximal-pair block in this centralizer has defect $D$, while the central $\ell$-subgroup $P$ lies in that defect. Thus $D=P$. Defect-zero blocks use the identity pair.

For positive defect, the cyclic-Sylow construction uses the same rooted Rouquier correspondence and integral complex on the global and local sides. The genuine prime-to-$\ell$ outer action and identity Brauer corner give the upper-block anchors on that layer. Unique covering handles the outer $\ell$-layer, and Lemma~\ref{lem:sylow-mixed-correction} combines the mixed-fixed corrections on the same rooted correspondence, including the permitted diagonal and graph actions. The exact central quotient then returns the pair to $X$.
\end{proof}

\begin{lemma}\label{lem:E6-good-unipotent-abelian-source}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$, $\ell\ge5$, $\ell\nmid q$, and let $B=b_X(L,\lambda)$ be a positive-defect unipotent block with abelian defect $D$. Then $D=Z(L)^F_\ell$, $C_G(D)=L$ and $N_X(D)=N_X(L)$. The height-zero colors have the indicated common marked source and actual inertia.
\end{lemma}
\begin{proof}
Let $B=b_X(L,\lambda)$ be a positive-defect unipotent block with abelian defect $D$, and put $c=b_{L^F}(\lambda)$. The canonical defect datum gives $Z(L)^F_\ell\triangleleft D$ as its unique largest abelian normal subgroup and $C_G(Z(L)^F_\ell)=L$. Since $D$ is abelian, it follows that $D=Z(L)^F_\ell$ and $C_G(D)=L$. Every normalizer of $D$ normalizes $L$, while a normalizer of $L$ preserves the characteristic subgroup $Z(L)^F_\ell$. Thus $N_X(D)=N_X(L)$. Put $I=N_X(L,\lambda)$. If $I$ is proper in $N_X(L)$, use its actual Fong inertia before induction to the full normalizer.

For a height-zero character in the series of an $\ell$-element $t$, put $H^*=C_{G^*}(t)$ and use the compatible source datum $(L_H,\lambda_H)$ with defect $D_H\le D$. Jordan's degree formula and the height equations give $|D|=|D_H|/\ell^{h_t}$. Hence $D_H=D$ and $h_t=0$. In the same marked frame take $L_H=L$ and $\lambda_H=\lambda$. The canonical source colors are $\theta_t=\widehat t\lambda$ for $t\in Z(L^*)^F_\ell$, and these parametrize $\operatorname{Irr}(c)$. The local Clifford and global Harish--Chandra labels use the same color stabilizer and actual correcting words. A change of extension map requires inverse relabeling of the projective coefficient, equal label counts alone do not give the mixed comparison.

For $t\ne1$, the connected centralizer $H^*$ is a proper Levi with type-$A/D$ factors. The proper-Levi arrows use the same source and actual norms on the global and local sides. These are ordinary-series arrows for individual $t$. They do not identify the whole unipotent $X$-block with a block of $H$.
\end{proof}

\begin{lemma}\label{lem:E6-good-unipotent-abelian-period-one}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$, with $\ell\ge5$, $\ell\nmid q$, and let $B=b_X(L,\lambda)$ be a positive-defect unipotent block with abelian defect $D$. The following hold.
\begin{itemize}
\item[(i)] One has $D=Z(L)^F_\ell$, $C_G(D)=L$ and $N_X(D)=N_X(L)$. The indicated height-zero colors use the same marked source and actual inertia.
\item[(ii)] If $\operatorname{ord}_\ell(q)=1$, the indicated source correspondence retains the ordinary intermediate-block relations, coefficient spaces and the original mixed comparison.
\end{itemize}
\end{lemma}
\begin{proof}
(i) Apply Lemma~\ref{lem:E6-good-unipotent-abelian-source} to the actual source and defect.

(ii) Put $e=\operatorname{ord}_\ell(q)$, $c=b_{L^F}(\lambda)$ and $\theta_t=\widehat t\lambda$ for $t\in Z(L^*)^F_\ell$. Assume in addition that $e=1$, and fix the extension map $\Lambda$ for the source colors $\theta_t$. For the inertia group $I_t$ of $\theta_t$, the common relative label $\eta$ gives $\Omega_B(\chi(t,\eta))=\operatorname{Ind}_{I_t}^{N_X(D)}(\Lambda(\theta_t)\eta)$. If the source model is projective, then $\eta$ carries its inverse factor. A change of $\Lambda$ therefore requires the corresponding relabeling on both sides. In the proper source cases, the torus, $D_4$ or ${}^2A_5$ cuspidal source and the common HC labels give the height-zero family.

For $t=1$, let $\omega$ be the common Frobenius eigenvalue of the source and its HC constituents, and choose $\zeta$ with $\zeta^r=\omega$. The period is $r=f$ in the split frame and $r=2f$ in the twisted frame, where the relation $\phi^f=\gamma$ is retained. The field operator in the function model of \cite[Proposition 4.9]{Feitdraft} uses the same extension $\widehat\lambda$ on every multiplicity copy. Thus, for $\sigma$ stabilizing the relevant characters, both sides have the comparison value $\zeta^\sigma/\zeta$, restrictions to smaller field inertia use this same choice of $\zeta$. Graph and diagonal operators retain their source conventions and actual return words.

The possible graph normalization involves powers of $\sqrt q$, which are fixed by $\mathcal H_\ell$ when $e=1$. Indeed, if $q=p^f$ is not a square, then $f$ is odd and $\mathbb Q(\sqrt q)=\mathbb Q(\sqrt p)$. Its conductor is prime to $\ell$, and the Frobenius value at $\ell$ is $(q/\ell)=1$, since $q\equiv1\pmod\ell$. Hence the comparison uses a fixed square-root line. It does not require the individual graph extension to be rational. In the twisted frame the graph action is the actual return $\phi^f$, not an independently chosen sign.

For $t\ne1$, put $H^*=C_{G^*}(t)$ and let $H$ be its dual proper Levi. The $e=1$ source places $t$ in the split central torus of $L^*$. The complementary $q+1$ part has no $\ell$-elements. In the root frame, a split central torus $S_H$ of $H^*$ contains $t$ and satisfies $C_{G^*}(S_H)=H^*$. Compatible rational parabolics for $L\le H\le G$ then come from cocharacters in these split centers. With the same $\ell$-primary line $\tau_t$ and relative label $\eta$, the two arrows are
\[
 \chi(t,\eta)=R_H^G(\tau_t\chi_H(\eta)),\;
 \psi(t,\eta)=\operatorname{Ind}_{N_H(D)}^{N_X(D)}
 \bigl((\tau_t|_{N_H(D)})\psi_H(\eta)\bigr),
\]
with the fixed induction signs and actual source return retained. The global HC and local Clifford transitivity identify these arrows with the previously chosen $\Omega_B$. If a coefficient automorphism sends $t$ to $t^u$ with $(u,|t|)=1$, then $C_{G^*}(t^u)=H^*$. The same $H$ and the same restoring element are therefore used for the transported pair. In particular, the return scalar of $\tau_t$ is retained on both sides rather than replaced by an arbitrarily chosen root.

For the ordinary upper blocks, first align the two sides on the canonical diagonal parent. The source $\lambda$, the $\ell$-primary extension of $\tau_t$, and the relative label $\eta$ are chosen compatibly there, diagonal quotient lines are tensored on both sides with their actual field and graph action. Let $B_f$ be the resulting effective field--graph quotient, and let $\tau_f$ be the $\ell'$-valued Dade error line on its ramification image $R_f$. The coefficient automorphism fixing $\ell$-power roots and raising $\ell'$-roots to their $\ell$th powers fixes the underlying pair. Since the common source phases cancel, the mixed comparison gives $\tau_f^{\ell-1}=1$.

Put $n=\ell-1$. A positive field word representing an element of $B_f^n$ acts on $D=Z(L)^F_\ell$ by a power congruent to $1$ modulo $\ell$. Its induced automorphism of $D$ has $\ell$-power order. On the chosen effective $\ell'$ layer, it also has order prime to $\ell$. Thus it centralizes $D$. The finite-HC-column construction uses this actual field word in the product model, with the same source extension and raw upper pair. Its nonzero canonical-column coefficient places both extensions in the marked cover. This gives $\tau_f|_{R_f\cap B_f^n}=1$, also for field components whose order is divisible by $p$, since the product construction retains the finite permutation action rather than averaging by its order.

The established restriction $\tau_f|_{R_f\cap B_f^n}=1$ shows that $\tau_f$ descends to a character of $R_fB_f^n/B_f^n$ and extends to a character $\delta_f$ of $B_f/B_f^n$. Hence $\delta_f^n=1$, and $\delta_f$ is fixed by $\mathcal H_\ell$. Applying this line to the same local associated model preserves its factor, source scalar and underlying $\Omega_B$. The normal $\ell$-layer has a unique covering block. Combining this with the displayed correction, Lemma~\ref{lem:common-dade-error} gives the ordinary relation for every intermediate group and coefficient on the same pair. The nonabelian principal five-block lies outside the present abelian-defect construction.
\end{proof}

\begin{lemma}\label{lem:E6-good-five-nonabelian-local}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$, let $\ell=5$, assume $q\equiv\epsilon\pmod5$ and put $a=v_5(q-\epsilon)$. The principal block is the only unipotent block with nonabelian defect. Its actual defect is $D\cong(C_{5^a}\wr C_5)\times C_{5^a}$, and the normalizer quotient and local height-zero labels are those constructed in the proof.
\end{lemma}
\begin{proof}
Suppose $\ell=5$, $q\equiv\epsilon\pmod5$ and $a=v_5(q-\epsilon)$. In the unipotent defect construction, $D$ centralizes the root groups of the derived cuspidal Levi. If $D$ is nonabelian, its Weyl image is nontrivial and has order $5$, since $|W(E_6)|_5=5$. In an $A_5A_1$ root frame take $w=(1\,2\,3\,4\,5)$, fixing the sixth coordinate and the $A_1$ root $\beta$. No $A_5$ root is fixed by $w$. A mixed root would require a $w$-invariant three-subset of the six coordinates, but the orbit sizes are $5$ and $1$. Thus the fixed roots are exactly $\{\beta,-\beta\}$, and the root system of the derived cuspidal Levi is empty or of type $A_1$.

In the $A_1$ case the unipotent character degrees are $1$ and $q$, both prime to $5$. However, $5\mid(q^2-1)$ and the relevant isogeny kernels have $2$-power order, so the central quotient has order divisible by $5$. This contradicts the central-defect degree condition for $\lambda$. Hence the cuspidal datum is toral. Its regular Sylow $e$-torus is the principal-block datum. Conversely, the Sylow defect constructed below is nonabelian. Therefore the principal block is the only unipotent block with nonabelian defect in this range.

Take the actual torus $T_0$ in the signed frame and its five-part $A$. The $A_5A_1$ root-lattice inclusion has index $2$, so it is an isomorphism on five-parts. In the $A_5$ torus the first five coordinates are permuted by $w$, the sixth is determined by their product, and the $A_1$ coordinate is fixed. The order-five permutation matrix has determinant $1$ and retains order $5$ through the central two-gluing. Comparing the order $5^{6a+1}$ with the group order gives the Sylow defect
\(A\cong C_{5^a}^{\,5}\times C_{5^a},\;
 D=A\rtimes\langle w\rangle\cong
 (C_{5^a}\wr C_5)\times C_{5^a}.\)
The shift action gives $Z(D)\cong C_{5^a}^{\,2}$, $D'\cong C_{5^a}^{\,4}$ and $D/D'\cong C_{5^a}^{\,2}\times C_5$. If an abelian subgroup $U$ is not contained in $A$, choose $x\in U\setminus A$. Then $U\cap A\le C_A(x)=A^{\langle w\rangle}$, of order $5^{2a}$, and $|U|\le5^{2a+1}<|A|=5^{6a}$. Thus $A$ is the unique abelian subgroup of maximal order and is characteristic in $D$. Every root is nontrivial on the five-torsion of $T_0$, giving $C_G(A)=T_0$. Hence $N=N_X(D)\le N_X(T_0)$.

Let $T=T_0^F=A\times T_{5'}$, $P_W=\langle w\rangle$ and $K=C_{T_{5'}}(P_W)$. The actual torus-normalizer extension is
\(1\longrightarrow A K\longrightarrow N
 \longrightarrow N_{W(E_6)}(P_W)\longrightarrow1.\)
Indeed, $T\cap N=AK$. For $t\in T_{5'}$, the commutator $[t,w]$ lies in $T_{5'}$, and it lies in $A$ precisely when it is trivial. A lift of an element of $N_{W(E_6)}(P_W)$ sends $D$ to another Sylow subgroup in the same preimage, a suitable element of $T_{5'}$ conjugates it back to $D$. Every element of the Weyl normalizer preserves the two fixed roots. After the $A_1$ reflection it fixes $\beta$ and lies in $W(A_5)$. The five-cycle has one fixed coordinate, so its normalizer is the affine group on the five moving coordinates. Thus
\(N_{W(E_6)}(P_W)\cong(C_5\rtimes C_4)\times C_2.\)
The actual determinant-one permutation lifts and the rank-one lift give, after killing $K$,
\(N/K\cong
 \bigl(C_{5^a}^{\,5}\rtimes(C_5\rtimes C_4)\bigr)
 \times\bigl(C_{5^a}\rtimes C_2\bigr).\)
This quotient is obtained after retaining the Tits and isogeny returns in the actual normalizer. It is not an assumed splitting of the preceding exact sequence.

The principal block of $N$ kills its normal five-prime subgroup $K$. In $N/K$, the normal $5$-group $A$ is self-centralizing. Every block has a nonzero Brauer image at $A$, while $C_{N/K}(A)=A$ has only one block. Hence the principal block is unique. Its height-zero characters are therefore the five-prime-degree characters of $N/K$. By the Clifford degree formula, a torus character underlying one of these characters can be chosen $P_W$-fixed, so it has the form $(r,r,r,r,r\mid s)$. The $C_4$ factor fixes $r$, and $C_2$ inverts $s$. The group $C_5\rtimes C_4$ contributes four linear labels and one rational degree-$4$ orbit label. Thus the local values lie in $\mathbb Q(\mu_{4\cdot5^a})$.
\end{proof}

\begin{lemma}\label{lem:E6-five-principal-field-anchor}
In the split case of Lemma~\ref{lem:E6-good-five-nonabelian-local},
let $g$ generate the pure field $2$-part, let $h$ be its order on
$A$, and put $J=\langle g^h\rangle$. Then $h\mid4$ and $J$
centralizes $D$. For the marked toral and proper-Levi pairs of
\cite[Section 7.9]{GMdraft}, the ordinary models have matching
principal covering blocks on $J$. These anchors belong to the
same relative model used for the mixed comparison. The effective
full $2$-inertia modulo $J$ has exponent dividing $4$.
\end{lemma}
\begin{proof}
The five-prime part of $\operatorname{Aut}(C_{5^a})$ has order
$4$, so the scalar action of $g$ on $A$ has order $h\mid4$.
The prime-field lift of the five-cycle is fixed by $g$.
Consequently $J$ centralizes $D=A\rtimes\langle w\rangle$.
The additional graph return has order at most $2$ on the
effective quotient, whose exponent therefore divides
$\operatorname{lcm}(h,2)\mid4$.

For zero color take the ordinary Harish--Chandra field operator
of \cite[Proposition 4.9]{Feitdraft} and the identity field
operator on the local Weyl model. Put $Y=XJ$ and
$\widehat T=TJ=C_Y(A)$, with principal block $\widehat c$.
The finite Harish--Chandra restriction commutes with generalized
decomposition on $A$. Its unipotent-radical average divides only
by the defining-characteristic radical order, which is prime
to $5$. Thus it also applies when the defining characteristic
divides $|J|$. In the canonical unipotent column of
$\widehat c$, the coefficient of the selected extension is the
relative degree $\eta(1)$, a five-unit. The same root-rank
induction as in Lemma~\ref{lem:E6-good-unipotent-abelian-period-one}
therefore places $(A,\widehat c)$ under its block.
This step uses $C_X(A)=T$, not $A=D$. At each noncentral
stage an element of $A$ reduces the centralizer root rank.
The specified Brauer pair belongs to a unique block of $Y$,
and the principal block contains it. Hence the selected
extension lies in that principal block. On the local quotient
of Lemma~\ref{lem:E6-good-five-nonabelian-local}, $J$ acts
trivially, so the identity operator gives the matching
principal cover.

The global zero-color extension is rational and the local
extension has values in $\mathbb Q(i)$. Both are fixed by
$\mathcal H_5$. Their difference from the marked mixed model
on the pure field inertia is consequently a
$\mathcal H_5$-fixed line with values in $\mu_4$. The full
zero-color $2$-inertia is the pure field group or its product
with the graph involution. Extend this line trivially on that
graph factor. This aligns the ordinary models on $J$ while
preserving the full mixed comparison.

For a nonzero color $t$, the proper classical source is a split
ordinary Levi $H$. Its five-primary central line $\lambda_t$
has a unique five-primary extension $\widehat\lambda_t$ to
$HJ$, and $d_1\widehat\lambda_t=1$. Therefore the ordinary
induction of $\widehat\lambda_t\widehat\tau$ and that of
$\widehat\tau$ have the same decomposition character.
Harish--Chandra transitivity and the canonical-column argument
just given put their selected extensions in the principal
cover. The local Clifford induction uses the same source
extension and the same five-primary line. If the classical
source models initially mark another common covering block,
tensor both by the same quotient line on $J$ to select these
principal covers. That common change cancels in the relative
model. It need not extend to the full inertia group. Thus the
original relative model has the asserted anchor on $J$ for
every color.
\end{proof}

\begin{lemma}\label{lem:E6-good-five-nonabelian-global}
In the nonabelian principal $5$-block setting of Lemma~\ref{lem:E6-good-five-nonabelian-local}, the marked global and local color maps give a correspondence $\Omega_5$ at the actual defect normalizer. The indicated odd-layer anchors and mixed-fixed two-layer corrections give the ordinary intermediate-block identities and inverse-factor coefficients on this same pair.
\end{lemma}
\begin{proof}
Use the torus five-part $A$, the five-cycle subgroup $P_W$, the defect $D$, the normalizer $N$ and the parameter $a$ of Lemma~\ref{lem:E6-good-five-nonabelian-local}.

On the global side, Jordan's degree formula puts the height-zero semisimple $5$-colors in $(A^*)^{P_W}\cong C_{5^a}^2$. The centralizer of a representative contains a Sylow $5$-subgroup, which can be conjugated to the marked one. Fusion of two such colors under $W(E_6)$ is already realized by $N_W(P_W)$. Indeed, if a Weyl element conjugates one color to the other, then the two relevant Sylow $5$-subgroups of the color centralizer are conjugate inside that centralizer. Their conjugating element adjusts the Weyl element into $N_W(P_W)$. For $t\ne1$, the full dual centralizer is a proper connected classical Levi $H^*$ containing the same Sylow $5$-subgroup. With the toral source map $\tau\mapsto\eta_H$, use
\(\varepsilon R_H^G(\lambda_t\tau)\longmapsto
 \operatorname{Ind}_{N_H(D)}^{N}
 \bigl((\lambda_t|_{N_H(D)})\eta_H\bigr).\)
The local group $N_H(D)$ is the actual little group for the color, and the two arrows use the same restoring element and source line. In particular, the central product and rational cokernel of $H$ remain in the source model.

For $t=1$, use the marked toral correspondence from the GM construction, followed by the cyclic-defect correspondence between five-prime-degree characters of $W(E_6)$ and $N_W(P_W)$ from \cite[Theorem 3.4]{NavarroGalois2004}. For this last finite Weyl-group step, the actual field and graph actions are the identity or inner actions in the marked model. Use the same rational intertwiner for these actions on the paired relative labels, retaining the torus return. This supplies their common relative comparison. The following HC and Dade arguments establish the upper-block identities on that pair. The marked field and graph operators on these labels are the specified identity or inner operators, with the actual torus returns retained. Together with the nonzero-color arrows, the zero-color map defines $\Omega_5$ to $N_X(D)$. The principal-block identification above excludes smaller-defect unipotent blocks from its five-prime-degree domain. The global values lie in $\mathbb Q(\mu_{5^a})$ and the local values in $\mathbb Q(\mu_{4\cdot5^a})$. These field statements alone do not give the ordinary block relation.

For an odd prime $v\ne5$, the relevant outer $v$-layer is abelian. Indeed, the diagonal $3$-part commutes with the odd field part. Let $\sigma_v$ invert the $v$-power roots and fix the $v'$-roots. The value fields show that $\sigma_v$ fixes each base pair, and the root-inversion normalization chooses their invariant extensions. On the odd covering-block torsor inversion has a unique fixed point, the principal cover, so these extensions give compatible principal block anchors. This includes the relevant odd defining-characteristic field layers. The outer $5$-part is a cyclic field direction. Its normal $5$-extensions have unique principal covering blocks. These anchors use the same $\Omega_5$ and the same relative model.

In the twisted form, write $d_0=\operatorname{ord}_5(p)$. Since $q=p^f\equiv-1\pmod5$, one has $d_0/(d_0,f)=2$ and $d_0\mid4$. Therefore $2^{v_2(f)+1}\mid4$, and the effective outer $2$-layer, a subgroup of $C_{2f}$, has exponent dividing $4$. Its ordinary mixed normalizer acts trivially on this effective quotient. The canonical discrepancy by Lemma~\ref{lem:common-dade-error} extends to this abelian layer with values in $\mu_4$, by the exponent-extension argument of Lemma~\ref{lem:remaining-exponent-correction}. Since $\mathcal H_5$ fixes $\mu_4$ and the mixed normalizer acts trivially on the quotient, the extension is mixed-fixed.

In the split form, Lemma~\ref{lem:E6-five-principal-field-anchor}
gives $J=\langle g^h\rangle$, its principal covering-block
anchors on this same relative model, and the exponent bound
$\exp(E/J)\mid4$ for the effective $2$-inertia $E$.
The Dade error is therefore trivial on $J$. Apply
Lemma~\ref{lem:remaining-exponent-correction} to extend the
remaining error by a mixed-fixed line with values in $\mu_4$,
retaining the slanted graph--field returns.

The HC anchors and the $\mu_4$ correction just constructed belong to this same relative pair. Lemma~\ref{lem:sylow-mixed-correction} combines their correction lines by corestriction and the Sylow-index B\'ezout identity. Lemma~\ref{lem:common-dade-error} gives the resulting ordinary block identities for every intermediate subgroup and inverse-factor coefficient, preserving the full mixed comparison. Finally the exact central quotient for the unipotent block restores the usual covering-group formulation.
\end{proof}

\begin{lemma}\label{lem:E6-good-period-two-principal}
Let $e=\operatorname{ord}_\ell(q)=2$. Suppose $X=E_6(q)$ with $\ell\ge5$, or $X={}^2E_6(q)$ with $\ell\ge7$. The marked torus correspondence restricts to the principal-block height-zero characters and gives the stated ordinary intermediate-block and mixed comparisons at the actual defect normalizer, retaining all indicated coefficients.
\end{lemma}
\begin{proof}
Use the exact central quotient and normalizer conventions of Lemma~\ref{lem:E6-good-unipotent-cyclic-Sylow}. The twisted principal five-block is the separate case of Lemma~\ref{lem:E6-good-five-nonabelian-global}.

Let $e=\operatorname{ord}_\ell(q)=2$, $a=v_\ell(q+1)$, and suppose either $X=E_6(q)$ with $\ell\ge5$ or $X={}^2E_6(q)$ with $\ell\ge7$. The twisted principal five-block has the nonabelian defect treated above. In the marked two-period torus $T$ put $P=O_\ell(T)$ and $M=N_X(P)$. The torus construction of \cite[Corollary 7.25]{GMdraft} gives
\[
 M/T\cong\begin{cases}W(F_4),&X=E_6(q),\\ W(E_6),&X={}^2E_6(q),\end{cases}
 \; P\cong\begin{cases}C_{\ell^a}^{\,4},&X=E_6(q),\\ C_{\ell^a}^{\,6},&X={}^2E_6(q).\end{cases}
\]
In this range the displayed Weyl group $W=M/T$ has order prime to $\ell$. Fix the torus correspondence $\Omega$ of \cite[Theorem 7.24]{GMdraft}, with its actual field and graph returns and full scalar.

The principal block is the unique full-defect unipotent block in this frame. Thus its height-zero characters are the $\ell'$-degree characters in the union of series of $\ell$-elements, and the torus weight paired with such a parameter has $\ell$-power order. Put $A=O_{\ell'}(T)$. The group $P$ is a normal Hall subgroup of $M/A$, so Schur--Zassenhaus gives $M/A\cong P\rtimes W$. The reflection action of $W$ on $P$ is faithful in this range. Consequently $C_{M/A}(P)=P$. Every block of $M/A$ has defect containing $P$, while $P$ has a unique block. Hence $M/A$ has just its principal block. Clifford theory also gives $\ell'$-degree for every character of $P\rtimes W$, since $|W|$ is prime to $\ell$.

It follows that the original torus correspondence restricts to $\Irr_0(B_0(X))\xrightarrow{\Omega_0}\Irr_0(B_0(N_X(P)))$. Here the endpoint is the actual normalizer $N_X(P)$, and the local principal characters are exactly those killing $A$. The common central three-kernel is removed and restored by the exact quotient described above. The same marked field and graph returns remain attached to $\Omega_0$.

The value-field argument places both sides of each pair in $\mathbb Q(\mu_{\ell^a})$. At the neutral color the relevant unipotent labels are rational. For a nonzero $\ell$-color $t$, its connected proper classical centralizer has a rational unipotent label, while the central line has values in $\mu_{\ell^a}$. The corresponding induction respects Galois action. On the local side, let $\theta\in\Irr(P)$ and $H=W_\theta$. Averaging an integral lift of $\theta$ over $H$ gives a vector $y$ congruent to that lift modulo $\ell^a$ with stabilizer exactly $H$. A vector stabilizer in the real Weyl reflection representation is parabolic, so $\Irr(H)$ is rational. Extending $\theta$ trivially on $H$ and inducing shows that the local values also lie in $\mathbb Q(\mu_{\ell^a})$. These value fields permit the root-inversion normalization in the following upper-layer comparison. The block anchors are established there using the same maximal Brauer pair.

Write $q=p^f$, $m=\operatorname{ord}_\ell(p)$ and $s=v_2(f)$. Since $\operatorname{ord}_\ell(p^f)=2$, one has $m/(m,f)=2$ and $v_2(m)=s+1$. In particular $2^{s+1}\mid(\ell-1)$. The split outer $2$-layer has exponent dividing $2^{\max(s,1)}$, while the twisted field--graph $2$-layer has exponent dividing $2^{s+1}$. Thus both exponents divide $\ell-1$. Their ordinary mixed normalizers act trivially on the respective $2$-quotients, so the specified Dade correction extends by a mixed-fixed line with values in $\mu_{\ell-1}$.

For an odd outer $\ell'$-layer, the source uses the prescribed extensions fixed by inversion on $\ell'$-roots and the corresponding covering-block anchor. The odd root-inversion normalization takes place on the extension and cover torsors, so it also applies when the field-layer order is divisible by the defining characteristic. The outer $\ell$-layer is cyclic field, and its principal covering blocks are unique. If $\widetilde P$ is an upper Sylow $\ell$-subgroup containing $P$, then $\widetilde P\cap X=P\triangleleft\widetilde P$, so $\widetilde P\le N_Y(P)$. The Sylow extraction and corestriction combine the anchors without changing $\Omega_0$. The root-inversion covers and the unique outer-$\ell$ covers give mixed-coherent Sylow anchors on this fixed source pair. Lemmas~\ref{lem:sylow-mixed-correction} and \ref{lem:common-dade-error} therefore give the ordinary and full mixed comparisons for every intermediate coefficient.
\end{proof}

\begin{lemma}\label{lem:E6-good-nonprincipal-cyclic-sources}
For the three indicated nonprincipal cyclic unipotent sources in split period $2$ and split or twisted period $4$, the defect is the central cyclic torus $D=Z(L)^F_\ell$, the source character has central defect, and the described global and local tree labels are real. In split period $2$, the same rooted cyclic map gives the indicated ordinary and mixed block comparisons, retaining the actual normalizer return.
\end{lemma}
\begin{proof}
The nonprincipal positive-defect cyclic unipotent sources in periods $2$ and $4$ are in \cite[Table 1]{BroueMalleMichel}. For split $E_6$ in period $2$, the source is $(q+1)\cdot A_5(q)$ with type-$A$ label $[321]$, relative inertial quotient $C_2$ and defect order $(q+1)_\ell$. In period $4$ the split source is $(q^2+1)(q-1)\cdot{}^2A_3(q)$, while the twisted source is $(q^2+1)(q+1)\cdot A_3(q)$. Both use $[22]$, relative quotient $C_4$ and defect order $(q^2+1)_\ell$. The dots retain the actual finite central intersections and cokernels.

For each source, $D=Z(L)^F_\ell$ is cyclic, $C_G(D)=L$ and $N_X(D)=N_X(L)$. The source character $\lambda$ is rational and has central defect $D$. In the $[321]$ case its hook lengths are $5,3,1,3,1,1$. The even numerator factors give the derived $\ell$-part when $e=2$. In the $[22]$ case the hook lengths are $3,2,2,1$. The fourth-degree numerator factor gives the derived $\ell$-part when $e=4$. Thus the remaining defect lies in the indicated central torus. The canonical Brauer root is fixed by complex conjugation, and the faithful inertial quotient $E\cong C_2$ or $C_4$ contains inversion on $D$.

In the cyclic trees the nonexceptional unipotent characters are rational. The exceptional labels are $[\nu]\in(\Irr(D)\setminus\{1\})/E$, and complex conjugation sends $[\nu]$ to $[\nu^{-1}]$. Since inversion belongs to $E$, these labels are fixed. If the exceptional multiplicity is one, the final row is fixed after the nonexceptional rows. No intrinsically distinguished exceptional vertex is required. Thus the global whole blocks are real. The same root gives real exceptional local labels, while the local nonexceptional labels retain their $\ell$-rational extensions.

For split $E_6$ in period two, the highest-root normalizer representative acts by inversion on the rank-one torus and its square is the actual central two-element acting trivially on $[321]$. It is not replaced by the identity in the group. The cyclic-block construction uses one rooted Rouquier map, its genuine prime-to-$\ell$ complex anchors and the prescribed unique $\ell$-rational or real extensions on the outer $\ell$-layer. Lemma~\ref{lem:sylow-mixed-correction} combines these complex and extension anchors on the same map. Lemma~\ref{lem:common-dade-error} then gives every ordinary intermediate coefficient while retaining its mixed comparison. The twisted period-two $D_4$-source nonprincipal block is not included in these three cyclic cases.
\end{proof}

\begin{lemma}\label{lem:E6-good-twisted-D4-colors}
Let $X={}^2E_{6,\mathrm{sc}}(q)$, $\ell\ge5$ and $\ell\mid q+1$. Its indicated nonprincipal unipotent source has derived type $D_4(q)$, defect $C_{\ell^a}^2$ and relative group $S_3$. The actual zero-color field comparison and the full centralizer types of the dual colors are those determined in the proof.
\end{lemma}
\begin{proof}
Use the abelian-defect normalizer and source conventions of Lemma~\ref{lem:E6-good-unipotent-abelian-period-one} whenever applicable, and retain the actual signed field frame.

Let $X={}^2E_{6,\mathrm{sc}}(q)$, $\ell\ge5$, $\ell\mid q+1$ and $a=v_\ell(q+1)$. The nonprincipal positive-defect unipotent block has the $e$-split source
\[
 L=(q+1)^2\cdot D_4(q),\;
 \lambda=D_4(q)\text{ cuspidal unipotent},\;
 D\cong C_{\ell^a}^{\,2},\; W_X(L,\lambda)\cong S_3.
\]
Here the dot retains the finite central intersection and cokernel. The source is not assumed to be a Levi of an ordinary $F$-stable parabolic. The abelian-defect datum gives $C_G(D)=L$ and $M=N_X(D)=N_X(L)$.

In the pinned split algebraic group write $F=\gamma\varphi^f$, with $\varphi=F_p$, and put $S_-=(T_0^{\gamma=-1})^\circ$. The $\gamma$-fixed roots are the long roots of the folded $F_4$ and form a $D_4$ subsystem. They are exactly the roots trivial on $S_-$. Thus $L=C_G(S_-)$ has derived type $D_4$ and connected center $S_-$. The diagram automorphism fixes the $D_4$ root groups and inverts $S_-$, giving finite derived type $D_4(q)$ and center of order $(q+1)^2$. The $F_4$ normalizer gives the relative $S_3$ and its actual triality representatives. Their powers in $L$ remain part of the source model.

For zero color, $\lambda$ is the unique cuspidal unipotent character of $D_4(q)$ and has Frobenius root $-1$. The adjoint-parent construction extends $\lambda$ to its full $S_3$ triality action. Its extension can be chosen rational on $S_3$. Any Galois discrepancy is a linear character of $S_3$, and a rational restriction to a graph $C_2$ forces that discrepancy to be trivial. Choose $\zeta$ with $\zeta^f=-1$, and normalize the field extension using this same rational triality model. For $\sigma\in\mathcal H_\ell$, its comparison line has $a_\sigma(\varphi)=\zeta^\sigma/\zeta$ and is trivial on $D_{4,\mathrm{ad}}(q)\rtimes S_3$.

The actual relation $\varphi^f=\gamma$ is retained, and $a_\sigma(\varphi)^f=1$ respects this return. The three ambient unipotent labels have Frobenius root $1$ and ambient field--graph period $2f$. The same $\zeta$ satisfies $\zeta^{2f}=1$. With rational relative $S_3$ labels, the field models have the same comparison line, common factor and scalar on each zero-color pair. Thus the source's $f$-return and the ambient $2f$-return are compared using one root rather than identified as group relations.

Since the $A_2$ lattice index $3$ is invertible at $\ell$, the dual central colors can be written
\(V_a=\{(x_1,x_2,x_3)\in(\mathbb Z/\ell^a\mathbb Z)^3\mid 
 x_1+x_2+x_3=0\},\)
with $S_3$ permuting coordinates. Outside the $D_4$ subsystem, the root restrictions are the three directions $\pm(x_i-x_j)$. Hence the centralizer is determined by the coordinate equalities in the full $\ell^a$-torsion, not just modulo $\ell$. If all coordinates agree, their sum gives $3x_1=0$ and the color is zero. If exactly two agree, the full connected centralizer has derived rational type ${}^2D_5(q)$ and relative stabilizer $C_2$. If all three differ, the centralizer is $L^*$ of derived type $D_4(q)$ and the stabilizer is trivial.
\end{proof}

\begin{lemma}\label{lem:E6-good-twisted-D4-comparison}
In the twisted period-$2$ $D_4$ source of Lemma~\ref{lem:E6-good-twisted-D4-colors}, the indicated colorwise proper-source arrows give the full mixed comparison. The two-layer Dade image is trivial, and the stated outer-layer anchors give the ordinary intermediate-block identities and all inverse-factor coefficients on the same pair.
\end{lemma}
\begin{proof}
Use $X,L,\lambda,D,M,V_a$ and the zero-color comparison of Lemma~\ref{lem:E6-good-twisted-D4-colors}. Write $q=p^f$.

The height-zero datum retains the same $D,L,\lambda$ at each color. For a nonzero color $t$, let $H^*=C_{G^*}(t)$ and $M_H=N_H(D)=M\cap H$. Use the $D_4$ identity source or ${}^2D_5$ fixed-source map according to the stabilizer, and define the global and local arrows with the same central $\ell$-primary line $\theta_t$, namely
\(\chi=\varepsilon_G\varepsilon_H R_H^G(\theta_t\chi_H),\;
 \Omega(\chi)=\operatorname{Ind}_{M_H}^{M}
 \bigl((\theta_t|_{M_H})\Omega_H(\chi_H)\bigr).\)
The chosen signed induction is irreducible in the stated full-centralizer series. In the twisted product model retain the actual restoring element. The following cocharacter calculation supplies a stable parabolic for the combined action whenever it is required. On the two-equal stratum the nonzero multiset is $\{a,a,-2a\}$, equality with its negative would force $a=-a$, impossible for nonzero $a$ of odd order. On an inversion-stable regular stratum the coordinates are $\{0,a,-a\}$. The correcting transposition fixes a regular central cocharacter direction for the combined graph action, providing the required parabolic in that case. The same source norm and common Hom then give the full mixed comparison. Both matched characters have values in $\mathbb Q(\mu_{\ell^a})$. The individual ordinary induction does not by itself give an entire-block Morita equivalence.

The effective field--graph group is cyclic of order dividing $2f$. An element of its Sylow $2$-layer in the block's Dade ramification group fixes every ordinary character in $B$, hence every $S_3$ color orbit. Let $u$ be its scalar on the order-$\ell$ color space. The orbit of $v=(1,1,-2)$ is preserved, while its second and third elementary symmetric functions are $-3$ and $-2$. Since $\ell\ge5$, both are nonzero modulo $\ell$, comparison with $uv$ gives $u^2=u^3=1\pmod\ell$, hence $u\equiv1\pmod\ell$.

On the other hand, $\operatorname{ord}_\ell(p^f)=2$ gives $v_2(\operatorname{ord}_\ell(p))=v_2(f)+1=v_2(2f)$. Thus the Sylow $2$-layer acts faithfully on the order-$\ell$ space, and its Dade image is trivial. The local colored Clifford parameters cover the same $S_3$-orbits, so the same argument gives the corresponding local statement. The conclusion uses the action on the whole block rather than the stabilizer of one selected character.

The cyclic-layer block theorem gives a unique covering block on each such two-layer. The maximal Brauer pair matches these unique covers, so the already fixed mixed pair has its ordinary block anchor there. On odd $\ell'$-layers the source uses its specified inversion-fixed extensions and real-cover block anchors. On the cyclic outer $\ell$-layer it uses the unique covering blocks, without requiring the global degree to be prime to $\ell$. The source systems give these anchors on the same $\Omega$ and are compatible with the full mixed normalizer. Lemma~\ref{lem:sylow-mixed-correction} combines their correction lines. Lemma~\ref{lem:common-dade-error} then gives every ordinary intermediate block and inverse-factor coefficient. The exact central quotient retains the common scalar and mixed comparison.
\end{proof}

\begin{lemma}\label{lem:E6-good-periods-346-values}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ and $e=\operatorname{ord}_\ell(q)\in\{3,4,6\}$ for $\ell\ge5$, $\ell\nmid q$. The marked torus correspondence restricts to the principal-block height-zero characters at the actual normalizer. Its global and local value fields satisfy the period-$3,6$ and period-$4$ bounds established in the proof, for every indicated color.
\end{lemma}
\begin{proof}
Let $e=\operatorname{ord}_\ell(q)\in\{3,4,6\}$, with $\ell\ge5$ and $\ell\ne p$. The signed period $d_\epsilon=\operatorname{ord}_\ell(\epsilon q)$ is kept distinct from $e$. The marked torus $T$, $P=O_\ell(T)$ and $M=N_X(P)=N_X(T)$ are those of the corresponding GM construction. Their relevant data are
\[
 \begin{array}{c|c|c|c}
 d_\epsilon & |T| & P & M/T\\\hline
 3 & \Phi_3(\epsilon q)^3 & C_{\ell^a}^{\,3} & G_{25},\ |G_{25}|=2^3\cdot3^4\\
 6 & \Phi_6(\epsilon q)^2\Phi_3(\epsilon q) & C_{\ell^a}^{\,2} & G_5,\ |G_5|=2^3\cdot3^2
 \end{array}
\]
where $a$ is the valuation of the indicated active cyclotomic factor. For $e=4$ the torus instead has
\[
 |T|=(\epsilon q-1)^2(q^2+1)^2,\;
 P\cong C_{\ell^a}^{\,2},\; a=v_\ell(q^2+1),\; |M/T|=2^5\cdot3,
\]
and its relative reflection group is $G_8$. The order of each displayed relative group is prime to $\ell$ in its stated range.

The unipotent block distribution of \cite{BroueMalleMichel,KessarMalleHeightZero} identifies $B_0(X)$ as the unique full-defect unipotent block in these frames. In the original torus correspondence, its height-zero characters have $\ell$-primary torus weights. Put $A=O_{\ell'}(T)$ and $W=M/T$. The quotient $M/A=P\rtimes W$ has $C_{M/A}(P)=P$ and one block, the principal block. All its character degrees are prime to $\ell$, so the original correspondence restricts to $\Irr_0(B_0(X))\xrightarrow{\Omega_0}\Irr_0(B_0(N_X(P)))$. The actual lifts and extension maps in $\Omega_0$ are retained, a complement used for the quotient does not replace them.

For periods $3$ and $6$, the global and local bounds are $\mathbb Q(\chi),\mathbb Q(\Omega_0\chi)\subseteq\mathbb Q(\mu_{3\ell^a})$. At a nonzero color $t$, the full centralizer is a proper connected classical Levi, and its unipotent source label is rational, including the ${}^3D_4$ source. The central $\ell$-primary line has values in $\mu_{\ell^a}$, and the corresponding induction respects coefficient Galois action. At $t=1$, the unipotent values lie in $\mathbb Q(\zeta_3)$.

For the local bound in periods $3$ and $6$, put $K=\mathbb Q(\zeta_3)$. The regular eigenspace defining $W=G_{25}$ or $G_5$ is defined over $K$. The original Weyl-group operator is integral, and its eigenprojector has coefficients in $K$. At a prime $\mathfrak p$ of $K$ above $\ell$, its lattice is a direct summand, since the period and the root-lattice indices are $\ell$-units. Let $\theta\in\Irr(P)$ and $J=W_\theta$. Choose a lift $x$ of $\theta$ in this lattice, and put $y=|J|^{-1}\sum_{j\in J}jx$. The denominator is an $\ell$-unit, so $y$ reduces to $\theta$ modulo $\mathfrak p^a$, and $J=W_y$. The inclusion $J\le W_y$ follows from averaging, and reduction gives the reverse inclusion. Steinberg's parabolic-subgroup theorem makes $J$ a complex reflection group. Each irreducible reflection factor is defined over $K$, since its moved subspace is spanned by the $K$-images of its rank-one operators $s-1$. Its reflection field is therefore contained in $K$. The Benard--Bessis splitting-field theorem, in the form recalled in \cite[Section 1 and Remark 9.6]{MarinMichelReflection}, realizes every irreducible representation of each factor over $K$, taking tensor products gives the same conclusion for every $\eta\in\Irr(J)$. This includes $\theta=1$, for which $y=0$ and $J=W$. Finally extend $\theta$ to $P\rtimes J$ by $\widehat\theta(pj)=\theta(p)$ and induce $\widehat\theta\eta$ to $P\rtimes W$. Its values lie in $K(\mu_{\ell^a})=\mathbb Q(\mu_{3\ell^a})$, which proves the local bound for every color.

In period four the global values lie in $\mathbb Q(\mu_{\ell^a})$ and the local values in $\mathbb Q(\mu_{4\ell^a})$. The Gaussian model for the full relative group uses
\[
 X_0=\begin{pmatrix}0&1\\1&0\end{pmatrix},\;
 Z_0=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\;
 P_0=\begin{pmatrix}1&0\\0&i\end{pmatrix},\;
 H_0=\frac{1+i}{2}\begin{pmatrix}1&1\\1&-1\end{pmatrix}.
\]
It retains $P_0^2=Z_0$, $H_0^2=iI$ and the actual scalar returns. Put $Q=\langle iI,X_0,Z_0\rangle$ and $R=\langle P_0,H_0\rangle$. The model has $Q\triangleleft R$, $|Q|=2^4$ and $R/Q\cong S_3$. The nonlinear $Q$-coefficients extend through the displayed Gaussian matrices. For linear coefficients, the fixed lines extend to $R$, while a nonfixed line has inertia quotient $C_2$ and can be extended using a scalar in $\mu_4$. Clifford induction therefore puts all neutral-color coefficients in $\mathbb Q(i)$.

For a nonzero color $\theta$, the lattice projection lifts its stabilizer to the stabilizer of a nonzero vector $y$ in the Gaussian reflection space. After making the finite action unitary, the stabilizer acts faithfully on the one-dimensional space $y^\perp$. Its determinant is therefore injective, and the determinant image lies in $\mu_4$. Hence the stabilizer is cyclic of order dividing $4$, with coefficients in $\mathbb Q(i)$. Extending $\theta$ on this stabilizer and inducing gives the local field bound. These statements concern base characters. The upper extensions retain their separate conditions.
\end{proof}

\begin{lemma}\label{lem:E6-good-periods-346-anchors}
In the principal-block torus setting of Lemma~\ref{lem:E6-good-periods-346-values}, the indicated outer-layer anchors and mixed-fixed corrections give the ordinary intermediate-block identities and full mixed comparison on the same map $\Omega_0$ for $e\in\{3,4,6\}$.
\end{lemma}
\begin{proof}
Use the actual torus, Sylow subgroup $P$, value fields and marked pair $\Omega_0$ of Lemma~\ref{lem:E6-good-periods-346-values}, and write $q=p^f$.

For $e=4$, write $m=\operatorname{ord}_\ell(p)$ and $s=v_2(f)$. The relation $m/(m,f)=4$ gives $v_2(m)=s+2$ and $2^{s+2}\mid(\ell-1)$. The split outer $2$-layer has exponent dividing $2^{\max(s,1)}$, while the twisted layer has exponent dividing $2^{s+1}$. Thus both exponents divide $\ell-1$. Their ordinary normalizers centralize the effective $2$-quotients, so the invariant-line extension gives a mixed-fixed correction. Odd $\ell'$-layers use the specified root-inversion fixed principal extensions. The cyclic outer $\ell$-layer uses the unique principal covering blocks and actual Sylow normalizer.

For $e=6$, the corresponding order calculation gives $v_2(m)=v_2(f)+1$, $v_3(m)=v_3(f)+1$ and $2^{v_2(f)+1}3^{v_3(f)+1}\mid(\ell-1)$. The $2$-layer uses the same exponent-bound correction. The $3$-layer is separate. Its possible ordinary normalizer action has order at most $2$, and the coprime-action line extension retains this diagonal inversion. Other odd $\ell'$-layers use their specified root-inversion anchors, while the outer $\ell$-layer uses the unique normal-$\ell$ covering blocks. The Sylow extraction and corestriction combine these anchors on the original $\Omega_0$ pair, with its full scalar and indicated ordinary coefficients.

For the remaining period $e=3$, here $\ell\ge7$ and the full two-layer exponent need not divide $\ell-1$. Write $f=mf_0$ with $m$ a two-power and $f_0$ odd, and let $q_0=p^{f_0}$. In the marked frame choose a prime-field-fixed order-three lift $n$ and put
\(F=\operatorname{Int}(n)\gamma^\nu F_q,\;
 \phi=\operatorname{Int}(n^k)F_{q_0},\; km\equiv1\pmod3.\)
For $g=\phi|_X$, the actual return is $g^m=1$ in the split frame and $g^m=\gamma$ in the twisted frame. The action of $n$ on $P$ is $q^{-1}$, so $g$ acts by the scalar $z=q_0q^{-k}=q_0^{1-km}$. This scalar has two-power order $h$ dividing $\ell-1$. The kernel of reduction from $\operatorname{Aut}(C_{\ell^a})$ to $\operatorname{Aut}(C_\ell)$ is an $\ell$-group. Thus $J=\langle g^h\rangle$ centralizes $P$. The exponent of the full two-inertia modulo $J$ divides $\operatorname{lcm}(h,2)$ in the split case and $h$ in the twisted case.

For the zero color, the anchor first chooses a prime $\ell_0\ne3$ dividing $\Phi_3(q_0)$. Such a prime exists, namely $\Phi_3(q_0)\ge7$, and its $3$-part is at most $3$. The same torus gives an auxiliary principal block for $\ell_0$, while the scalar $z$ fixes its $\ell_0$-part. The auxiliary principal extensions and the disconnected torus induction are then restricted to $J$ to obtain the stated target-$\ell$ block anchor. On $J$, the product torus centralizes the target defect and its trivial source satisfies the target split-Levi condition, exactly as in \eqref{eq:3D4-third-zero-product-lattice}. The disconnected induction therefore lies in the target principal cover. In characteristic $2$, the quasi-semisimple permutation calculation retains the same fixed-flag Brauer corner, giving this block support on the same restricted extension.

For nonzero colors, the same $J$-anchor uses the specified proper classical source, its toral principal pair and the common $\ell$-primary line. The source extensions are jointly normalized on $J$ and transported through the same disconnected induction and local Clifford model. That common normalization is not assumed to extend separately to the full two-inertia. These $J$-anchors make the Dade discrepancy trivial on $R\cap J$. Lemma~\ref{lem:remaining-exponent-correction} extends it over the quotient by $J$ with values in $\mu_{\ell-1}$. Combining the odd and outer-$\ell$ anchors by Lemma~\ref{lem:sylow-mixed-correction} gives the ordinary and mixed relation on the original $\Omega_0$.
\end{proof}

\begin{lemma}\label{lem:E6-good-triality-cyclic-sources}
For the indicated nonprincipal $\!{}^3D_4$ unipotent sources of split period $3$ and twisted period $6$ in $E_6^\epsilon(q)$, the cyclic defect, colorwise actual centralizers and rooted cyclic map give the ordinary intermediate-block identities and full mixed comparison on the same pair.
\end{lemma}
\begin{proof}
Two further positive-defect sources occur in \cite[Table 1]{BroueMalleMichel}. In split period $3$, the source is $\Phi_3(q)\cdot{}^3D_4(q)$ with character ${}^3D_4[-1]$. In twisted period $6$, it is $\Phi_6(q)\cdot{}^3D_4(q)$ with character $\phi_{2,1}$. The two characters and their Frobenius phases remain distinct. In both cases the signed period is $3$, the defect $D=Z(L)^F_\ell$ is cyclic, and the inertial quotient is $C_3$. The finite-point construction gives $L^F\cong{}^3D_4(q)\times T$, where $|T|=\Phi_3(\epsilon q)$. Here the triality action on the nontrivial geometric points of the central kernel $\mu_2^2$ is a three-cycle. The full torus and its central values remain in the source model.

For each nontrivial dual $\ell$-color $t$, the three center weights of the $D_4$ subsystem have exponents proportional to $1,\omega,1+\omega$, where $\omega^2+\omega+1=0$. Since $\ell\ge7$, the elements $\omega-1$, $\omega$ and $1+\omega=-\omega^2$ are $\ell$-adic units. Hence none of the three weights vanishes on $t$, including colors of smaller order in $D$, and the connected centralizer is $L^*$. The possible component obstruction is a $3$-part, so the full centralizer is also $L^*$. For $\beta_t=\widehat t\lambda$, the prescribed nonzero-label pair is
\(\chi_t=\varepsilon_G\varepsilon_LR_L^G(\beta_t),\;
 \psi_t=\operatorname{Ind}_{L^F}^{N_X(D)}(\beta_t).\)
Let $\nu_t$ be the character of $D$ paired with $t$. For $1\ne u\in D$, the generalized-decomposition formula gives the same source character and, up to its fixed sign, the orbit sum $\sum_{w\in C_3}\nu_t^w(u)$ on both sides. The perfect torus pairing and these orbit sums distinguish the $C_3$-orbits, identifying $(\chi_t,\psi_t)$ with the exceptional label of the rooted cyclic correspondence. The three zero-color labels remain nonexceptional.

Use the same extension of $\beta_t$ on both cyclic-product arrows. Their actual wrap words agree, so the common-Hom comparison cancels the source cochain while retaining the twisted field--graph return. The nonexceptional labels use their $\ell$-rational extensions, while the prime-to-$\ell$ layers use the same rooted complex anchors. The rooted complex gives the prime-to-$\ell$ block anchors, and the unique $\ell$-rational extensions give the outer-$\ell$ anchors. Lemma~\ref{lem:sylow-mixed-correction} combines their correction lines on this one correspondence, and Lemma~\ref{lem:common-dade-error} gives all intermediate coefficients with the full mixed comparison. Defect-zero blocks use the identity pair.
\end{proof}

\begin{proposition}\label{prop:E6-good-unipotent-construction}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ and let $\ell\ge5$ with $\ell\nmid q$. Every unipotent $\ell$-block admits a height-zero correspondence satisfying the ordinary intermediate-block relations and the original mixed comparison. This includes the nonabelian principal $5$-block, the $D_4$ source blocks and the toral blocks in periods $3$, $4$ and $6$.
\end{proposition}
\begin{proof}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$, with $\ell\ge5$ and $\ell\nmid q$. Put $Q=\epsilon q$, $d_\epsilon=\operatorname{ord}_\ell(Q)$ and $e=\operatorname{ord}_\ell(q)$. Lemma~\ref{lem:E6-good-unipotent-cyclic-Sylow} treats $d_\epsilon\in\{5,8,9,12\}$, gives the exact central quotient of defect normalizers, and restricts the possible nonabelian good-prime Sylow range to $\ell=5$, $q\equiv\epsilon\pmod5$.

For a positive-defect unipotent block $B=b_X(L,\lambda)$ with abelian defect $D$, Lemma~\ref{lem:E6-good-unipotent-abelian-period-one} gives the actual source $D=Z(L)^F_\ell$, $N_X(D)=N_X(L)$ and the marked height-zero colors. When $e=1$, it also gives the ordinary and mixed block relations on the same pair. The nonabelian principal five-block is treated separately.

When $\ell=5$ and $q\equiv\epsilon\pmod5$, put $a=v_5(q-\epsilon)$. Lemma~\ref{lem:E6-good-five-nonabelian-local} shows that the principal block is the only unipotent block with nonabelian defect. Retain its torus five-part $A$, five-cycle $w$, $P_W=\langle w\rangle$, defect $D=A\rtimes P_W$, normalizer $N=N_X(D)$ and normal five-prime subgroup $K$ for the global comparison.

Lemma~\ref{lem:E6-good-five-nonabelian-global} gives the nonabelian principal five-block correspondence $\Omega_5$ at the actual $N_X(D)$, including its global colors, upper-block anchors, mixed comparison and all indicated coefficients.

For $e=2$, Lemma~\ref{lem:E6-good-period-two-principal} supplies the principal-block comparison in the stated split and twisted prime ranges, with the actual torus normalizer and field--graph returns.

Lemma~\ref{lem:E6-good-nonprincipal-cyclic-sources} gives the actual sources and real cyclic labels for the indicated split period-$2$ and split or twisted period-$4$ nonprincipal blocks, and gives the same-pair block comparison in split period $2$. The twisted period-$2$ $D_4$ source is separate.

For $X={}^2E_{6,\mathrm{sc}}(q)$ and $\ell\mid q+1$, use the $D_4$ source $(L,\lambda)$, defect $D$, normalizer $M=N_X(D)$, zero-color field model and central color space $V_a$ of Lemma~\ref{lem:E6-good-twisted-D4-colors}. Its nonzero colors have the stated $\!{}^2D_5$ or $D_4$ centralizers and corresponding relative stabilizers.

Lemma~\ref{lem:E6-good-twisted-D4-comparison} completes the twisted period-$2$ nonprincipal $D_4$-source comparison, including all colors, actual field--graph layers and ordinary coefficients.

For $e\in\{3,4,6\}$, use the marked torus $T$, defect $P=O_\ell(T)$, actual normalizer $M=N_X(P)$, relative group $W=M/T$ and principal-block map $\Omega_0$ of Lemma~\ref{lem:E6-good-periods-346-values}. Its colorwise global and local value fields have the indicated period-dependent bounds. The following outer-layer anchors use the same model.

Lemma~\ref{lem:E6-good-periods-346-anchors} supplies the period-$3,4,6$ principal-block upper-layer anchors and the ordinary and mixed comparison on the original $\Omega_0$.

The two remaining nonprincipal cyclic triality sources are treated by Lemma~\ref{lem:E6-good-triality-cyclic-sources}, including every color, actual wrap word and intermediate coefficient. Defect-zero blocks use the identity pair.
\end{proof}

\section{Central covers of $\!{}^2E_6(2)$}\label{sec:E6-exceptional}
\begin{lemma}\label{lem:E6-exceptional-faithful-unique-fibers}
Let $S={}^{2}E_6(2)$, let $U$ be its universal cover with $Z(U)=V\times C\cong C_2^2\times C_3$, and let $U_p$ be its maximal $p'$-cover for $p\in\{3,5,7\}$. Write a central character of $U_p$ as $\lambda=\alpha\beta$ with $\alpha\in\Irr(V)$ nontrivial. For the unique full-defect fibers listed in the proof, the center-preserving base pair satisfies the indicated mixed block relations on the actual outer inertia layers. The $p=5$ fiber with $\beta=1$ is treated separately.
\end{lemma}
\begin{proof}
Let $S=\!{}^2E_6(2)$ and let $U$ be its universal cover, with $Z(U)=V\times C$, $V\cong C_2^2$ and $C\cong C_3$. The outer group $S_3$ acts naturally on the three nontrivial characters of $V$, and its action on $C$ is the sign action. For a prime $p$, use the maximal $p'$-cover $U_p=U/O_p(Z(U))$. Thus the removed central $p$-part is not a separate character fiber. The multiplier and outer automorphism group are recorded in \cite{AtlasTwistedE6Local}, and the central actions follow from the exceptional-cover analysis in \cite{BlythFumagalliHolomorph}.

For odd $p$, write a central character as $\lambda=\alpha\beta$, where $\alpha\in\operatorname{Irr}(V)$ and $\beta\in\operatorname{Irr}(C)$. When $p=3$, the quotient convention gives $\beta=1$. Suppose $\alpha\ne1$. Its outer stabilizer is $C_2$, and the three choices of $\alpha$ form an orbit under an outer element of order $3$. If $\beta=1$, the ordinary outer inertia on this fiber is contained in that $C_2$. If $\beta\ne1$, its nontrivial element inverts $\beta$, so the ordinary outer inertia is inner.

For $p\ne3$, the mixed inertia also depends on the action of $\mathcal H_p$ on $\beta$. If $p\equiv1\pmod3$, every permitted power of $p$ fixes $\beta$, and a mixed stabilizer of $\lambda$ has no nontrivial outer component. If $p\equiv-1\pmod3$, an odd Frobenius power can invert $\beta$ and combine with the outer involution. The original mixed comparison functions and common central scalar are retained in this case.

Fix one nontrivial $\alpha$. The associated central-character quotient is $2.S$ if $\beta=1$ and $6.S$ if $\beta\ne1$. Use the center-character preserving McKay--Navarro system of \cite[Lemma 4.1(2)]{RuhstorferSchaefferFryIsaacsNavarro}. Suppose that $\lambda$ has a unique full-defect block $B_\lambda$. Brauer correspondence then gives the unique full-defect $\lambda$-block in the specified local group $M\ge N_{U_p}(P)$. The original $p'$-degree pairing preserves $\lambda$ and therefore matches these base blocks.

When the ordinary outer inertia is inner, the specified block-butterfly construction transports the base block relation and common central scalar, including any mixed outer actor above. When the inertia quotient is $C_2$, use the single-cover or double-cover construction for an odd-prime block. In the single-cover case the existing extensions lie in the corresponding unique covers. In the double-cover case the quotient sign exchanges the two covers. Choose the local extension in the Harris--Kn\"orr-corresponding cover. Restriction is unique on each cover, so a mixed actor changes the two extensions by the same quotient sign. Both cases retain the same base pair and common central scalar on intermediate groups.

The block data in \cite[Tables 2--4]{SambaleExceptionalMultipliers} give the following full-defect applications for $\alpha\ne1$. At $p=3$, one has $\beta=1$, and the faithful block of $2.S$ is unique, of defect exponent $9$. At $p=5$, each nontrivial $\beta$ gives a unique full-defect block of $6.S$. At $p=7$, the faithful fiber of $2.S$ is unique, and each nontrivial $\beta$ gives a unique full-defect block of $6.S$. The two nontrivial $C_3$ characters label different central fibers, exchanged by the outer involution.

The outer element of order $3$ transports the construction for one nontrivial $\alpha$ to the other two, retaining the stabilizer comparison. Thus these entries give, respectively, $3$, $6$ and $9$ full-defect central fibers for $p=3,5,7$ in the maximal $p'$-cover convention. The $p=5$ fiber with $\beta=1$ has two faithful full-defect blocks, with $(k,l)=(2^4,2\cdot7)$ and $(2^2\cdot5,2^4)$. It requires the separate source distinction below and is not included in the uniqueness argument. Other central fibers, smaller defects and outer layers retain their own constructions.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-five-faithful-sources}
Let $S={}^{2}E_6(2)$, $X=2.S$, and let $D\in\operatorname{Syl}_5(X)$. In the faithful central fiber, the two full-defect blocks $B_{79}$ and $B_{78}$ have distinct source idempotents $e_0$ and $e_1$, respectively. The first has $2^2\cdot5$ outer-fixed local characters and two upper block covers. The second has eight outer-fixed local characters, four outer pairs and one upper block cover. The global outer actions and upper cover counts agree with these data.
\end{lemma}
\begin{proof}
For the remaining $p=5$ fiber, put $X=2.S$, let $Z(X)=\langle z\rangle$ and let $D\in\operatorname{Syl}_5(X)$. Set $M=N_X(D)$. The local structure in \cite[Section 3.1 and Table 2]{SambaleExceptionalMultipliers} gives $C_X(D)=D\times\langle z\rangle\times\langle c\rangle$, with $|z|=2$ and $|c|=3$. The subgroup $\langle c\rangle$ is characteristic in this centralizer. In a splitting $5$-adic coefficient ring, consider the two idempotents in the faithful central fiber
\(e_0=\frac{(1-z)(1+c+c^2)}6,
 \;
 e_1=\frac{(1-z)(2-c-c^2)}6.\)
Both $e_0$ and $e_1$ are rational and fixed when $c$ is inverted. Thus the actual normalizer automorphisms and $\mathcal H_5$ preserve them. The idempotent $e_0$ selects the trivial character of $\langle c\rangle$, whereas $e_1$ is the sum for its two nontrivial characters. Since $D$ is a normal abelian Sylow subgroup of $M$, these two source orbits give the two faithful full-defect blocks of $M$.

The source $e_0$ has inertial quotient $\mathrm{SL}_2(3)\rtimes C_4$, of order $2^5\cdot3$, and block invariants $(k,l)=(2^2\cdot5,2^4)$. The source $e_1$ has inertia index $2$, inertial quotient $\mathrm{SL}_2(3)\rtimes C_2$ of order $2^4\cdot3$, and invariants $(2^4,2\cdot7)$. With the labels in the cited table, their Brauer correspondents are respectively $B_{79}$ and $B_{78}$. This identification is unchanged when $c$ is replaced by $c^{-1}$. A bijection on the whole faithful fiber alone does not show that $B_{79}$ and $B_{78}$ are matched to their respective source blocks.

The global blocks $B_{79}$ and $B_{78}$ are separately stable under the outer involution and $\mathcal H_5$, because their numbers of ordinary characters differ. The $2^2\cdot5$ characters in $B_{79}$ have distinct degrees, so each is fixed by these actions. By the rational extensions constructed in \cite[Proposition 10.11]{Feitdraft}, each extends rationally to $2.S.2$. The two extensions are exchanged by the quotient sign and are both $\mathcal H_5$-fixed. Hence the two blocks above $B_{79}$ are separately $\mathcal H_5$-stable, and restriction is bijective on each cover.

In $B_{78}$ the outer involution has four two-element orbits. With the character labels of the cited extension data, they are
\((140,141),\;(154,155),\;
 (177,178),\;(186,187).\)
The other eight characters are outer fixed and have rational extensions to $2.S.2$ by \cite[Proposition 10.11]{Feitdraft}. Both extensions are $\mathcal H_5$-fixed. The four two-element orbits have pairwise distinct degrees. Therefore $\mathcal H_5$ preserves each orbit and can at most interchange its two members. The comparison retains this actual mixed action. In particular, restricting the whole-fiber McKay--Navarro bijection blockwise requires preservation of the $e_0/e_1$ source distinction and the corresponding local mixed comparison.

For the local extension, the split $F_4(2)$ subgroup and its outer centralizer \cite{CTblLibTwistedE6,CTblLibJ4} give $Z(X)\times F\times\langle t\rangle\le A=2.S.2$, where $F\cong F_4(2)$, $t^2=1$ and $t$ centralizes $F$. Choose $D\in\operatorname{Syl}_5(F)$, also a Sylow subgroup of $X$, and put $K=N_F(D)$ and $C=\langle c\rangle$. The local data give $C_F(D)=D$ and $\bigl(\lvert K\rvert/\lvert D\rvert\bigr)=2^5\cdot3$. Comparing the centralizer and normalizer orders gives $M=Z(X)\times(C\rtimes K)$.

The element $t$ centralizes $Z(X)K$ and inverts $C$. Indeed, if $t$ centralized $C$, the image of $c$ in $S$ would lie in $C_S(t)=F$ and centralize $D$, contrary to $C_F(D)=D$. Thus $\widetilde M=N_A(D)=Z(X)\times[C\rtimes(K\times\langle t\rangle)]$. Let $K\xrightarrow{\rho} C_2$ describe the action on $C$, and put $K_0=\ker\rho$. The two-element source orbit shows that $\rho$ is nontrivial.

For the $e_0$ source, the characters of $b_{79}$ have the form $\lambda\otimes\xi$, with $\xi\in\operatorname{Irr}(K)$. Each has two extensions to $\widetilde M$, determined by the sign of $t$. For the $e_1$ source choose a nontrivial $\beta\in\operatorname{Irr}(C)$. Its inertia group in $M$ is $Z(X)\times C\times K_0$, and the local characters are
\(\psi_\eta=
 \operatorname{Ind}_{Z(X)\times C\times K_0}^{M}
   (\lambda\otimes\beta\otimes\eta),
 \; \eta\in\operatorname{Irr}(K_0).\)
In $\widetilde M$, the inertia group of $\beta$ is $I=Z(X)\times C\times L$, where $L=\{kt^{\rho(k)}\mid k\in K\}\cong K$. Thus the characters above $b_{78}$ are
\(\Psi_\xi=
 \operatorname{Ind}_{I}^{\widetilde M}
    (\lambda\otimes\beta\otimes\xi),
 \; \xi\in\operatorname{Irr}(K),\)
Their restrictions are determined by $\xi\!\downarrow_{K_0}$. The chosen extensions of $\beta$ are trivial on $K_0$ and $L$, respectively. Take $w\in K\setminus K_0$. Then the action of $t$ on the $e_1$ labels is $\psi_\eta^t=\psi_{\eta^w}$. If $a$ counts the $w$-fixed characters of $K_0$ and $b$ counts the two-element orbits, Clifford theory and the two local block sizes give $a+2b=2^4$ and $2a+b=2^2\cdot5$. Hence $a=8$ and $b=4$. The local block $b_{78}$ has eight outer-fixed characters and four outer pairs, while every character of $b_{79}$ is outer fixed.

Moreover, $C_{\widetilde M}(D)=D\times Z(X)\times(C\rtimes\langle t\rangle)$. The two linear characters of $C\rtimes\langle t\rangle\cong S_3$ give the two upper source blocks above $e_0$. Its two-dimensional character gives the unique one above $e_1$. Thus there are two upper blocks over $b_{79}$ and one over $b_{78}$. On the global side, the outer-moved characters of $B_{78}$ induce characters fixed by the quotient sign, forcing a single upper cover, $B_{79}$ has the two covers described above.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-five-faithful-mixed}
In the faithful $p=5$ fiber of $X=2.{}^2E_6(2)$, use the two source blocks and their outer actions from Lemma~\ref{lem:E6-exceptional-five-faithful-sources}. There are blockwise bijections for $B_{79}$ and $B_{78}$ that are equivariant under the actual outer involution and $\mathcal H_5$. Their matched upper covers and common central scalar give the indicated mixed block relations on the required intermediate groups.
\end{lemma}
\begin{proof}
Use the notation $D,M,K,K_0,w,t,C,\beta,\lambda,\psi_\eta,\Psi_\xi$ of Lemma~\ref{lem:E6-exceptional-five-faithful-sources}.

For $\sigma\in\mathcal H_5$, define $r(\sigma)\in\{0,1\}$ by $\beta^\sigma=\beta^{(-1)^{r(\sigma)}}$. The same induced models yield
\(\psi_\eta^\sigma
 =\psi_{(\eta^\sigma)^{w^{r(\sigma)}}},
 \;
 \Psi_\xi^\sigma=\Psi_{\xi^\sigma}.\)
In the second formula, $t$ returns $\beta^{-1}$ to $\beta$ while centralizing $L$. On the base group the return is instead made by $w$. This distinction is retained in the mixed action. The remaining comparison uses these Galois formulas on the two local parameter sets together with the actual global orbit data.

The four global outer pairs have values in $\mathbb Q$, $\mathbb Q(\sqrt{-11})$, $\mathbb Q(\sqrt{-11})$ and $\mathbb Q(\sqrt{-19})$, respectively \cite{CTblLibTwistedE6,CTblLibJ4}. Since $5$ is a square modulo both $11$ and $19$, the action of $\mathcal H_5$ fixes these fields. Together with the rational extensions above, this fixes all $2^4$ characters of $B_{78}$.

For the local comparison write $K=D\rtimes W$. The rational Weyl centralizer of the $D_4(a_1)$ torus is $G_8$ \cite{BishopCoxeterRankFour}. Its structure and character-field data \cite{BMRComplexReflection} give
\(W\cong G_8,\;
 W'\cong\mathrm{SL}_2(3),\;
 Z(W)\cong C_4,\;
 W/W'\cong C_4,\)
The unique index-two subgroup is $W_0=W'Z(W)$, so $K_0=D\rtimes W_0$. The center of $W$ acts as the nonzero scalars on $D$, and $W'$ is regular on $D\setminus\{1\}$. Hence the stabilizers in $W$ and $W_0$ of a nontrivial character of $D$ have orders $4$ and $2$. The splitting data give $\xi^\sigma=\xi$ for $\xi\in\operatorname{Irr}(K)$ and $\sigma\in\mathcal H_5$. A common central scalar absorbs the action on fifth roots, and the remaining values lie in $\mathbb Q(i)$, which $\mathcal H_5$ fixes.

For $W_0=\mathrm{SL}_2(3)\circ C_4$, the two conjugate nontrivial linear characters of $\mathrm{SL}_2(3)$ are interchanged by $w$, while its rational constituents and the central $C_4$ are fixed. The two characters induced from nontrivial $D$-characters have rational $C_2$ stabilizer labels and are also $w$-fixed. Thus $\eta^\sigma=\eta^{w^{r(\sigma)}}$ for every $\eta\in\operatorname{Irr}(K_0)$. Substitution into the preceding source formula shows that $\mathcal H_5$ fixes the characters of both local base blocks and their upper blocks. In particular, the action on the $K_0$ label cancels the inversion of $\beta$.

Choose a base bijection matching the eight fixed points and four two-element orbits of $B_{78}$ with those of $b_{78}$, and a bijection between the $2^2\cdot5$ fixed points of $B_{79}$ and $b_{79}$. Both are equivariant for the outer involution and $\mathcal H_5$. For $B_{78}$, match the two fixed-character extensions using the same quotient sign. The outer-paired characters have inner ordinary inertia and a unique upper cover. For $B_{79}$, first match upper covers by Harris--Kn\"orr correspondence, then take the unique extension in each matched cover. The common central character gives the same central scalar on both sides. Passage to all required intermediate groups uses the stated block-butterfly compatibility for this same pair.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-five-principal}
Let $S={}^{2}E_6(2)$ and $p=5$. In the trivial central fiber, the principal block $B_1$ and its local correspondent $b_1$ admit the indicated outer- and $\mathcal H_5$-equivariant comparison on every intermediate group, with the principal and quotient-labelled extensions matched. The two full-defect blocks are $B_1$ and $B_5$, and their character and extension data are as in the proof.
\end{lemma}
\begin{proof}
Use the subgroup $F\cong F_4(2)$, Sylow subgroup $D$, normalizer $K=N_F(D)$ and involution $t$ from Lemma~\ref{lem:E6-exceptional-five-faithful-sources}, viewed in the corresponding simple-group quotient.

For the trivial central fiber at $p=5$, work first in $S=\!{}^2E_6(2)$ and put $H=\operatorname{Inndiag}(S)$ and $A=\operatorname{Aut}(S)$. Then $H/S\cong C_3$ and $A/S\cong S_3$. The two full-defect blocks are the principal block $B_1$, with $k(B_1)=2^2\cdot5$, and $B_5$, with $k(B_5)=2^4$ \cite[Table 2]{SambaleExceptionalMultipliers}. Their different numbers of ordinary characters make both blocks stable under $A\times\mathcal H_5$.

The nonrational character degrees listed in \cite[Appendix A.7, Table A.2]{Feitdraft} are divisible by $5$. The Sylow defect group is abelian, so every character in $B_1$ and $B_5$ has height zero and degree prime to $5$. Thus all $2^2\cdot3^2$ characters in these blocks are rational-valued. The degrees in $B_1$ are distinct, so its characters are individually $A$-fixed. In $B_5$, four distinct degrees occur three times and four occur once. The latter four characters are $A$-fixed. The action on the three-element sets is determined below, rather than inferred from the degrees.

The extension data of \cite[Proposition 10.11 and Appendix A.7]{Feitdraft} give a rational extension to $S.2$ for every $5'$-degree character fixed by the corresponding outer involution. If a base character is $H$-invariant, the same data give an $H$-extension with the same field of values. This extension is the unique rational one. The three extensions differ by the linear characters of $H/S$, and an extension cannot vanish on all of $H\setminus S$ without violating its norm.

If $\chi$ is $A$-invariant, its unique rational $H$-extension $\theta$ is fixed by an outer involution. Extend $\theta$ to $A$. Its restriction to $S.2$ is one of the two rational extensions of $\chi$, and every element of $A\setminus H$ is conjugate into such an $S.2$. The resulting extension to $A$ is rational. Thus the ordinary inertia quotients $1,C_2,C_3,S_3$ admit rational extensions. For $C_3$, the other two extensions are the common cubic quotient twists, which $\mathcal H_5$ may interchange.

Let $D\in\operatorname{Syl}_5(S)$. The $D_4$-Levi realization \cite{CTblLibJ4} places $D$ in an $F$-stable maximal torus. By the central-isogeny sequence and Lang's theorem, the rational adjoint torus maps onto $H^1(F,Z_{\mathrm{sc}})\cong H/S$. Consequently $H=S C_H(D)$ and, using the chosen outer involution $t$, also $A=S C_A(D)$. Since $C_S(D)=D\times C$ with $C\cong C_3$, write $C_H(D)=D\times E$, where $|E|=3^2$ and $E/C\cong H/S$.

The group $K=N_F(D)$ acts nontrivially on $C$ and trivially on $E/C$. This excludes $E\cong C_9$, since an automorphism of $C_9$ has the same scalar action on its subgroup and quotient of order $3$. Hence $E\cong C_3^2$. The involution $t$ acts as $-1$ on both $C$ and $E/C$, semisimplicity over $\mathbb F_3$ gives $t=-I$ on $E$. Thus the actual normalizer and its principal source quotient are
\[
 N_A(D)=E\rtimes(K\times\langle t\rangle),
 \; N_A(D)\cap S=C\rtimes K,
 \; N_A(D)/C\cong K\times S_3.
\]

The local principal block $b_1$ has characters $\xi\in\operatorname{Irr}(K)$, all fixed by $A/S$ and $\mathcal H_5$. In the full quotient model, its characters are $\xi\otimes\eta$ with $\eta\in\operatorname{Irr}(S_3)$. The three upper covers are labelled by the trivial, sign and standard characters of $S_3$.

For every $S\le J\le A$, one has $J=S C_J(D)$. Alperin--Dade restriction \cite[Lemma 3.3]{AlperinDadeRestriction} therefore gives a bijection $\operatorname{Irr}(B_0(J))\to\operatorname{Irr}(B_1)$. Each $\chi\in\operatorname{Irr}(B_1)$ has a unique principal extension to $J$, fixed by $\mathcal H_5$. The local principal extension is $\xi\otimes1$ in the corresponding quotient model. These extensions are compatible under restriction. Indeed, every $5$-subgroup of $A$ lies in $S$, so for $x\in J$ the $5$-parts of $C_A(x)$ and $C_J(x)$ agree. The principal central-character congruence passes to $J$, and uniqueness identifies the restricted extension.

Fix a bijection between the $2^2\cdot5$ characters of $B_1$ and $b_1$, and pair their principal extensions. Use the same Gallagher labels on each intermediate quotient. The nontrivial cubic labels are transported together under $\mathcal H_5$. At the full $S_3$ layer, the principal and sign twists give two distinct covers. Harris--Kn\"orr correspondence matches the remaining standard-labelled cover with the third local cover. These extensions and quotient labels give the stated block and mixed comparison on intermediate layers, by the common quotient twists and the transport in \cite[Lemma 1.10]{ChenReduction}.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-five-nonprincipal}
Let $S={}^{2}E_6(2)$ and $p=5$. In the trivial central fiber, the nonprincipal full-defect block $B_5$ and its local correspondent have the same outer $S_3$-set, with four fixed points and four natural three-element orbits. Their indicated extension models are $\mathcal H_5$-fixed and give the mixed block comparison on every intermediate layer.
\end{lemma}
\begin{proof}
Use the actual normalizers, outer actions and local labels from Lemmas~\ref{lem:E6-exceptional-five-faithful-sources}--\ref{lem:E6-exceptional-five-principal}, with their simple-group central quotient.

For the nonprincipal block $B_5$
the action on $E$ is essential.
The relative $S_3$ of the
$D_4$ Levi acts on the
two-dimensional central torus
through its standard
representation or its sign
twist \cite[p.~54]{DHKMParameters}.
The triality element of order $3$ occurs in $K/D$. The $D_4$ inertial part has order $2^4$, whereas $|K/D|=2^5\cdot3$. On the integral character lattice its matrix $R$ has trace $-1$ and determinant $1$. If $R=I+3B$, then $\operatorname{tr}B=-1$ and $1=\det R=1+3\operatorname{tr}B+9\det B$, impossible for integral $B$. Its action on $E$ is therefore a nontrivial transvection. Since $K$ acts trivially on $E/C$ and $K_0$ also acts trivially on $C$, the image of $K_0$ on $E$ is the order-three transvection group.

Choose $\delta\in E\setminus C$ and a nontrivial $\beta\in\operatorname{Irr}(C)$. For $k\in K_0$, write $\delta k\delta^{-1}=c^{a(k)}k$ and put $\nu(k)=\beta(c)^{a(k)}$. Then $\nu$ is a nontrivial linear character of order $3$, and the local nonprincipal labels satisfy $\psi_\eta^\delta=\psi_{\eta\nu}$ with the chosen conjugation convention. On the $2\cdot7$ inflated $W_0$-labels, tensoring by $\nu$ cycles two triples of linear characters and two triples of degree-$2$ characters. The two degree-$3$ labels are fixed. The two labels induced from nontrivial $D$-characters are also fixed, since $\nu$ is trivial on their $C_2$ stabilizers. The outer involution inverts the four triples and fixes the other four labels. Thus the local $S_3$-set has four fixed points and four natural three-element orbits.

For each of the four repeated degrees in $B_5$, the character table of $S.3$ has no character of the same degree and has the corresponding character of three times that degree \cite{CTblLibTwistedE6,CTblLibJ4}. Clifford theory for $H/S$ therefore makes each three-element degree set an outer $C_3$-orbit. The outer involution is a transposition on each orbit, since it inverts the three-cycle. Hence the global and local $S_3$-sets both have four fixed points and four natural three-element orbits. All their base characters are $\mathcal H_5$-fixed.

Choose an extension $\widehat\beta\in\operatorname{Irr}(E)$ of $\beta$. The group $K\times\langle t\rangle$ acts transitively on the six extensions of the two nontrivial characters of $C$. The stabilizer of $\widehat\beta$ projects isomorphically to a Sylow $2$-subgroup $P$ of $W$. Extend $\widehat\beta$ trivially on this graph stabilizer and induce. The upper local characters are then parametrized by $\operatorname{Irr}(D\rtimes P)$. Since $W\le\mathrm{GL}_2(5)$ and $|W|_2=|\mathrm{GL}_2(5)|_2=2^5$, one may choose $P\cong C_4\wr C_2$.

The wreath-product labels for $P$ have values in $\mathbb Q(i)$. Its two orbits on nontrivial $D$-characters have stabilizers $C_4$ and $C_2$, whose characters also have values in $\mathbb Q(i)$. The central scalar $C_4$ absorbs the Galois action on fifth roots, so every character of $D\rtimes P$ is fixed by $\mathcal H_5$. If $\sigma\in\mathcal H_5$ sends $\widehat\beta$ to its inverse, then $t$ returns it to $\widehat\beta$ and centralizes the graph parameter group. Hence the upper characters remain fixed. In particular, the four $S_3$-fixed local base characters have $\mathcal H_5$-fixed extensions to $N_A(D)$. The three-orbit representatives use the corresponding $C_2$ extensions.

There is one upper cover of $B_5$ at each intermediate layer. At an $S.2$ layer, an outer-moved character induces an irreducible character fixed by quotient sign, ruling out two covers. At $H=S.3$, an outer three-orbit gives an induced character fixed by all linear characters of $H/S$, ruling out three covers. For $A/H$, an $A$-fixed base character has a rational $H$-extension. Its two nontrivial cubic twists lie in the unique $H$-cover and are exchanged by $t$, so there is one $A$-cover. Harris--Kn\"orr correspondence gives the same cover counts locally.

Pair the four fixed points and four three-orbits on the two sides. On each three-orbit, choose a $t$-fixed representative, pair its two $\mathcal H_5$-fixed $C_2$-extensions using the same sign, and transport by the outer element of order $3$. Pair the extensions of the four fixed points using the same irreducible $S_3$ labels. All base characters are $\mathcal H_5$-fixed, so a mixed stabilizer has its outer component in the ordinary inertia group. The selected extensions and unique covers give the same mixed and block data, passage to the full groups uses the same block-butterfly compatibility.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-cyclic-three-fibers}
The following cyclic-quotient comparison applies to the exceptional cover.
\begin{itemize}
\item[(i)] For a $Y$-stable full-defect $p$-block of $X\lhd Y$ with $Y/X\cong C_q$ and prime $q\ne p$, the indicated existing base pair extends to the intermediate-block comparison through its matched one or $q$ covers, retaining mixed actions and inverse-factor coefficients.
\item[(ii)] For $X=3.{}^2E_6(2)$ and $p\in\{2,5,7\}$, the two nontrivial central three-character fibers have the listed unique full-defect blocks and the resulting mixed comparisons on their actual inertia groups.
\end{itemize}
\end{lemma}
\begin{proof}
(i) For the nontrivial three-part of the center, use the following cyclic-quotient argument on an existing base correspondence. Let $X\lhd Y$, let $Y/X\cong C_q$ for a prime $q\ne p$, and let $B$ be a $Y$-stable $p$-block of $X$ with defect group $P\in\operatorname{Syl}_p(X)$. Let $M\ge N_X(P)$ be a local subgroup preserved by the normalizer action, and put $\widetilde M=M N_Y(P)$. Then $\widetilde M\cap X=M$ and $\widetilde M/M\cong C_q$. Harris--Kn\"orr correspondence matches the covers on the two sides through $N_Y(P)$.

The linear characters of $Y/X$ act transitively on the blocks covering $B$. Indeed, the sum of the block idempotents in an orbit is invariant under all quotient twists and hence lies in the degree-zero term $kX$ of the $C_q$-grading. It is a nonzero central idempotent below the block idempotent of $B$, so it equals that idempotent. Thus there are either one or $q$ covers. If there are $q$, their linear-twist action is regular. Every $\chi\in\operatorname{Irr}(B)$ is then $Y$-invariant. Otherwise $\operatorname{Ind}_X^Y\chi$ is irreducible and fixed by every quotient twist, contrary to regularity on covers. Its $q$ extensions occupy the covers one each. The same holds locally.

With one cover, retain the given base pair and mixed comparison. With $q$ covers, choose a global cover and its Harris--Kn\"orr correspondent, and select the unique extensions of the base pair in those covers. Pair the remaining extensions using the same quotient linear characters. If a mixed actor $a$ fixes the base pair and $\widehat\chi^{\,a}=\widehat\chi u_a$, $\widehat\psi^{\,a}=\widehat\psi v_a$, equivariance and common-twist compatibility of Harris--Kn\"orr correspondence give $u_a=v_a$. No individual cover is required to be Galois-fixed. In the projective formulation retain the base factor set, the common cyclic-quotient linearization and the same block-butterfly compatibility. This gives the intermediate-block identities on the existing pair while leaving its base correspondence unchanged. The common cyclic-quotient linearization and \cite[Lemma 1.10]{ChenReduction} retain all inverse-factor coefficient spaces.

(ii) Apply this with $q=3$ to $X=3.S$, and let $\beta\in\operatorname{Irr}(Z(X))$ be nontrivial. Its ordinary outer stabilizer is $C_3$, since the outer involution inverts $\beta$. For $p=2$ or $5$, an odd Frobenius power also inverts $\beta$, so its product with the outer involution may stabilize the fiber. For $p=7$, the relevant Galois action fixes $\beta$, and the stabilizer contains no such outer involution. For each fixed $\beta$, the following data give a unique full-defect block, namely
\[
 \begin{array}{c|c|c}
 p&\text{blocks for the two choices of }\beta&\text{defect exponent}\\
 \hline
 2&B_3,B_4&2^2\cdot3^2\\
 5&B_{78},B_{79}&2\\
 7&B_{77},B_{78}&2
 \end{array}
\]
The block numbers are local to the indicated prime \cite[Tables 2--4 and Section 5]{SambaleExceptionalMultipliers}. The center-preserving McKay--Navarro correspondence of \cite[Lemma 4.1(2)]{RuhstorferSchaefferFryIsaacsNavarro} therefore matches the unique base blocks. For ordinary inertia $C_3$, use the one-or-three-cover construction above. For inner inertia retain the base comparison. The outer involution transports the pair to the other central character, with the mixed involution retained when $p=2$ or $5$. The base correspondence matches the unique blocks on each central character. Harris--Kn\"orr naturality then gives identical quotient twists on the selected extensions, and \cite[Lemma 1.10]{ChenReduction} transports the resulting block relation without changing the base pair.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-principal-other-primes}
Let $S={}^{2}E_6(2)$. The existing base pairs give the indicated full-defect mixed block comparisons on the actual intermediate groups in each of the following cases.
\begin{itemize}
\item[(i)] $p=7$ in the trivial central fiber.
\item[(ii)] $p=2$ in the trivial and nontrivial three-central fibers of the maximal $2'$-cover.
\item[(iii)] $p=3$ for the principal block of $S$.
\end{itemize}
\end{lemma}
\begin{proof}
Put $H=\operatorname{Inndiag}(S)$ and $A=\operatorname{Aut}(S)$. Use the $F_4(2)$ subgroup and chosen outer involution from Lemma~\ref{lem:E6-exceptional-five-faithful-sources}, and the cyclic-cover comparison of Lemma~\ref{lem:E6-exceptional-cyclic-three-fibers}.

(i) For $p=7$ in the trivial central fiber, choose $D\in\operatorname{Syl}_7(S)$ inside $F_4(2)$. The local data \cite[Section 4 and Table 3]{SambaleExceptionalMultipliers} give $D\cong C_7^2$, $C_S(D)=D$, and $M/D\cong\mathrm{SL}_2(3)\times C_3$ for $M=N_S(D)$. The principal block is the unique full-defect block of $S$. The chosen outer involution centralizes $D$, and the adjoint-torus and Lang argument above supplies centralizing representatives of the outer $C_3$. Hence $A=S C_A(D)$ and $C_A(D)/D\cong S_3$.

Since $D$ is central in $C_A(D)$, its Hall $7'$-complement $E\cong S_3$ is unique and characteristic there. Every element of $M$ centralizes $E$. It preserves the image of $E$ in $A/S$, and $E\to A/S$ is an isomorphism. Thus the actual normalizer is $N_A(D)=M\times E$. The full-defect local block is principal, and its three full upper labels are $1$, $\operatorname{sgn}$ and the standard character of $E$.

Let the local subgroup of the existing full McKay--Navarro pair be $L\ge M$, and put $L_J=L N_J(D)$ for $S\le J\le A$. The unique full-defect blocks of $S$ and $L$ contain their respective $7'$-degree characters, so the original base pairing preserves these blocks. Moreover $J=S C_J(D)$ and $L_J=L C_{L_J}(D)$. Alperin--Dade restriction gives the unique principal extensions on both sides. Their uniqueness transports a base pair under $\mathcal H_7$ without assuming that all base characters are individually fixed. At the cyclic intermediate layers use common quotient twists, at the full $S_3$ layer match the principal, sign and standard labels through Harris--Kn\"orr. These choices retain the original pair and its mixed data. The common implementing-centralizer scalar and \cite[Lemma 1.10]{ChenReduction} give the required ambient block relation.

(ii) For the defining-prime branch take $P\in\operatorname{Syl}_2(S)$. The adjoint rational Borel normalizer is $N_H(P)=P\rtimes T$, where $T\cong C_3^2$. The graph involution has two paired and two fixed orbits on the simple roots. At $q=2$, the paired-root coordinates give two independent $\mathbb F_4^\times$ scalars, while the fixed-root coordinates contribute $\mathbb F_2^\times=1$. These scalars act faithfully on the corresponding simple-root quotient of $P$. Inner conjugation by $P$ is trivial on that abelian quotient, so an element of $P\rtimes T$ centralizing $P$ has trivial $T$ component. Hence $C_H(P)\le P$.

The principal block of $S$ has one cover in $H$. Its centralizer at $P$ lies in $S$, and $H/S$ has odd order. The further quotient $A/H$ is a $2$-group, so its cover is again unique. The same holds at each subgroup $S.2$, and the local groups containing $N_S(P)$ have the corresponding unique principal covers. The existing defining-characteristic base pair and its mixed data can therefore be retained through these layers. When an upper group contains an outer $2$-part, choose its actual Sylow subgroup $Q\ge P$. Since $P=Q\cap S$, one has $N_J(Q)\le N_J(P)$, the normalizer used for the upper principal-block correspondence.

On the specified maximal $2'$-cover $3.S$, the two nontrivial three-central full-defect fibers are those treated above. The defining-characteristic block theorem \cite{HumphreysDefectGroups} gives full defect or defect zero for the blocks of this cover. A defect-zero block uses its identity local comparison. These statements apply to the specified maximal $2'$-cover.

(iii) For $p=3$, let $P\in\operatorname{Syl}_3(S)$. The principal block is the unique full-defect block of $S$, so the existing center-compatible base pair preserves it. Since $H/S$ is a $3$-group, this block has a unique cover in $H$. Choose $Q\in\operatorname{Syl}_3(H)$ containing $P$. Its image in $A/S$ is $C_3$, whose centralizer in $S_3$ is itself. Hence $C_A(Q)\le H$. The principal block of $H$ has a unique cover in $A$. The same reasoning applies to the corresponding local groups, using their actual Sylow $3$-subgroups.

For a subgroup $J/S\cong C_2$, the cyclic-quotient argument above gives one or two covers. In the two-cover case choose matching covers and use the same quotient sign on both sides. When the ordinary inertia quotient is all of $S_3$, choose extensions to the actual inertia groups and normalize their restrictions to the selected $J$-covers. The sign character of $S_3$ is trivial on $H/S$ and restricts to the nontrivial character of $J/S$. Thus this normalization leaves the unique $H$-cover unchanged and determines the same mixed sign on the full inertia. Conjugation transports the choice to the other two subgroups $S.2$.

For an upper group containing the outer $3$-part, use its actual Sylow subgroup $Q\ge P$ and $N_J(Q)\le N_J(P)$ in the principal Brauer comparison. The result retains the given base pair, its projective and mixed data, and the stated same-pair block-butterfly compatibility. The smaller-defect blocks at $p=3$ are separate from this full-defect argument.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-three-Q8}
Let $S={}^{2}E_6(2)$ and $p=3$. For the nonprincipal blocks $B_2,B_3$ with defect group $C_3^2$ and inertial quotient $Q_8$, the actual local and global outer actions and their indicated extensions give the mixed block comparison on all required intermediate layers.
\end{lemma}
\begin{proof}
Put $H=S.3$ and $A=\operatorname{Aut}(S)$, and use the cyclic-cover comparison of Lemma~\ref{lem:E6-exceptional-cyclic-three-fibers}.

For the nonprincipal $3$-blocks with defect $D\cong C_3^2$, the blocks $B_2,B_3$ of $S$ with inertial quotient $Q_8$ have the common local group
\(M=N_S(D)=(D\rtimes Q_8)\times V,
 \; V\cong\operatorname{PSU}_3(3)\rtimes 2\)
\cite[Section 2.1.1 and Table 1]{SambaleExceptionalMultipliers}.
The unique $3$-defect-zero character of $\operatorname{PSU}_3(3)$ is its degree-$3^3$ Steinberg character. Its two extensions $\theta_+,\theta_-$ to $V$ give the local sources. The two-transitive action on the $2^2\cdot7$ isotropic points extends to $V$. Its permutation character minus $1$ gives a rational choice of $\theta_+$, and the quotient sign gives rational $\theta_-$.

The actual normalizers in
$H=S.3$ and $A=\operatorname{Aut}(S)$
are, respectively,
\((D\rtimes\mathrm{SL}_2(3))\times V,
 \;
 (D\rtimes\mathrm{GL}_2(3))\times V\)
\cite{AtlasTwistedE6Local}.
Thus both sources and their Brauer correspondent blocks are separately stable under the full outer group. Put $K=D\rtimes Q_8$. The eight nontrivial linear characters of $D$ form one regular $Q_8$-orbit. Hence $\operatorname{Irr}(K)$ consists of the five inflated characters of $Q_8$ and one degree-$8$ induced character, all rational-valued. Under $\mathrm{GL}_2(3)/Q_8\cong S_3$, the trivial, degree-$2$ and degree-$8$ characters are fixed. The other three linear characters form a natural three-orbit. Tensoring with either $\theta_+$ or $\theta_-$ gives the corresponding local block.

The block and character data \cite{CTblLibTwistedE6,CTblLibJ4} give the same outer action on each global block, with three fixed points and a triple of equal degree. For the two triples, these degrees are $2^2\cdot3^7\cdot7\cdot11\cdot13\cdot17\cdot19$ and $3^7\cdot5^2\cdot7\cdot11\cdot13\cdot17\cdot19$. The table of $S.3$ has no character of either degree but has a character of each triple degree. Clifford theory therefore makes each set a $C_3$-orbit, on which the outer involution acts as a transposition. The $2^2\cdot3$ global characters are rational, and the exceptions to rational $S.2$ extension in \cite[Proposition 10.11 and Appendix A.7]{Feitdraft} do not occur in these blocks. The unique rational $S.3$-extension and the rational $S.2$ extensions give rational extensions to the actual inertia groups, as in the preceding $S_3$ argument.

On the local side, the characters inflated from $\mathrm{GL}_2(3)$ have values in $\mathbb Q(\sqrt{-2})$, fixed by $\mathcal H_3$. For a nontrivial $D$-character the stabilizer is $S_3$, extend the character trivially to its inertia group and induce after tensoring with $\operatorname{Irr}(S_3)$. The resulting upper characters are $\mathcal H_3$-fixed. The possible inversion on $\zeta_3$ is implemented by the central scalar $-I$, which centralizes the stabilizer. For a representative of the local three-orbit, the $C_2$ inertia extension is rational, tensor it with rational $\theta_\pm$. Pair the three fixed points and identify the two three-orbits as $S_3$-sets, using the same quotient labels on both sides.

At an $S.2$ layer, a moved character excludes two covers by the cyclic-quotient argument. The quotient $H/S$ is a $3$-group and gives one cover. At $A/H$, the outer involution interchanges the two nontrivial cubic twists of a rational $H$-extension, so the cover is again unique. The local normalizers at these layers have normal $3$-subgroup $D$ and centralizer $D$ in their acting factors. Thus the fixed defect-zero source gives one local cover at each layer. If an upper cover has defect group $R>D$, take $R\cap S=D$ and use $N_J(R)\le N_J(D)$ for its Brauer pair. Extending this same pairing to the full groups uses the stated block-butterfly compatibility.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-three-D8}
Let $S={}^{2}E_6(2)$ and $p=3$. For the $D_8$ source with defect $C_3^2$, the simple-group block $B_4$ and the faithful double-cover block $B_{17}$ have the indicated rational local and global extension models. These models give their mixed block comparisons on the actual outer inertia layers. The required fixed-lift splitting over the central $2$-kernel is as constructed in the proof.
\end{lemma}
\begin{proof}
Put $A=\operatorname{Aut}(S)$ and use the actual outer structure in Lemma~\ref{lem:E6-exceptional-three-Q8}.

For the simple-group $D_8$ source, the $E_5$ row of the three-subgroup classification \cite{ADHE6Errata} gives, in $G_{\mathrm{sc}}=3.S$,
\[
 E\cong C_3^3,\;
 C_{G_{\mathrm{sc}}}(E)=E\times Q,\;
 Q\cong\operatorname{SU}_4(2)
   \cong\operatorname{PSp}_4(3),
 \;
 N_{G_{\mathrm{sc}}}(E)/C_{G_{\mathrm{sc}}}(E)\cong D_8.
\]
Set $D=E/Z(G_{\mathrm{sc}})$. The resulting local group $M=N_S(D)$ satisfies $C_M(D)=D\times Q$ and $M/Q\cong D\rtimes D_8=K$. The Steinberg character of $Q$ has degree $3^4$ and $3$-defect zero. Its extension through $\operatorname{Aut}(Q)$ is rational, as furnished by the building representation. Pull it back along the actual action of $M$ on $Q$, obtaining $\widehat\theta$. The local characters are $\widehat\theta\eta$ with $\eta\in\operatorname{Irr}(K)$. The Brauer correspondent is $B_4$ in \cite[Table 1]{SambaleExceptionalMultipliers}. Since $K\cong S_3\wr C_2$, its nine characters are rational.

The four lines of $D$ have two element types, two of each, and outer automorphisms preserve these types. The subgroup of $\mathrm{GL}_2(3)$ preserving both pairs of lines has order $8$, already realized by $D_8$. Hence the full outer normalizer has no larger image on $D$. Put $M_A=N_A(D)$. The component $Q$ is normal in $M_A$, and the induced outer action on $K$ is inner. After removing the $D_8$ action on $D$, the remaining derivation is zero in $H^1(D_8,D)$. Since $Z(K)=1$, the actual quotient is $M_A/Q\cong K\times S_3$. Pull the rational extension $\widehat\theta_A$ back from $\operatorname{Aut}(Q)$. Every local base character then has a rational extension obtained by taking the trivial character on the $S_3$ factor.

The nine global characters of $B_4$ have distinct degrees, are rational and have rational extensions to their actual outer inertia groups by the extension construction in \cite[Proposition 10.11]{Feitdraft}. Pair them with the nine local fixed characters and use the same quotient labels. The local $C_2$ layer has two covers, while the $C_3$ and $S_3$ layers have one each. Match the global $C_2$ covers to the local covers through Harris--Kn\"orr, adjusting by the rational sign if needed. This does not alter the $C_3$ layer or the Galois comparison. For an upper defect group $R$, use $R\cap S=D$ and $N_J(R)\le N_J(D)$. Passage to the full semidirect products retains same-pair block-butterfly compatibility.

For the faithful $3$-blocks of the double cover, let $U$ be the maximal $3'$-cover of $S$, with $Z(U)=V\cong C_2^2$. Let $\delta$ be a diagonal outer element of order $3$. It acts fixed-point-freely on $V\setminus\{1\}$. If $\delta$ centralizes $Y\le S$, every $V$-coset in its inverse image contains a unique $\delta$-fixed element. Indeed, for a lift $x$, the correction equation for $xv$ has a unique solution because $\delta-1$ is invertible on $V$. These fixed lifts form $Y^*\cong Y$, and $\pi^{-1}(Y)=V\times Y^*$. The construction is preserved by automorphisms normalizing both $Y$ and $\langle\delta\rangle$.

In the $D_8$ normalizer $M$ above, the outer $C_3$ factor has a representative $\delta$ centralizing $M$. Its preimage in $M_A$ centralizes the centerless component $Q\cong\operatorname{PSp}_4(3)$ after removal of the inner action on $Q$. The remaining commutators with $M$ lie in $Z(Q)=1$. The resulting $\langle\delta\rangle$ is normal in $M_A$, and fixed lifts give the outer-compatible splitting $\pi^{-1}(M)=V\times M^*$.

For nontrivial $\alpha\in\operatorname{Irr}(V)$, put $X=U/\ker\alpha$. Tensoring the preceding $D_8$ local source with $\alpha$ gives the faithful block $B_{17}$ in that central fiber. Its nine global characters have distinct degrees and rational extensions to their actual outer $C_2$ inertia groups \cite[Proposition 10.11]{Feitdraft}. Tensor the local rational extensions with $\alpha$ and match the two covers by Harris--Kn\"orr. Both sides then have the same sign and central scalar. The outer element of order $3$ transports the three nontrivial choices of $\alpha$.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-three-faithful-Q8}
Let $S={}^{2}E_6(2)$, let $U$ be its maximal $3'$-cover with center $V\cong C_2^2$, and let $\alpha\in\Irr(V)$ be nontrivial. In $X=U/\ker\alpha$, the faithful $3$-block $B_{18}$ has the indicated local source with inertia $C_4$ and the same joint outer and $\mathcal H_3$ action as its global characters. The matched extensions and actual central scalar give the mixed block comparison.
\end{lemma}
\begin{proof}
Use the $Q_8$ normalizer and its source $\theta_+$ from Lemma~\ref{lem:E6-exceptional-three-Q8}, together with the fixed-lift construction of Lemma~\ref{lem:E6-exceptional-three-D8}.

For the faithful block $B_{18}$, return to $M=(D\rtimes Q_8)\times W$, where $W=\operatorname{PSU}_3(3)\rtimes 2$. Choose an $S_3$ complement to $Q_8$ in $\mathrm{GL}_2(3)$, generated by $\delta,t$ with $\delta^3=t^2=1$ and $t\delta t=\delta^{-1}$. Both centralize $W$, and the fixed-lift construction gives its canonical lift $W^*$. The commutator between lifts of $D\rtimes Q_8$ and $W^*$ lies in $V$ and is trivial on the perfect subgroup $\operatorname{PSU}_3(3)$. An involution representing $W/\operatorname{PSU}_3(3)$ therefore gives a $\delta$-equivariant map $Q_8/[Q_8,Q_8]\xrightarrow{\kappa} V$.

Both sides of $\kappa$ are irreducible two-dimensional $\mathbb F_2\langle\delta\rangle$-modules. The faithful defect-two block list \cite[Table 1 and Section 2.1.1]{SambaleExceptionalMultipliers} excludes the zero map. Otherwise the two degree-$3^3$ sources would give faithful blocks with inertial quotient $Q_8$. Thus $\kappa$ is an isomorphism.

Fix nontrivial $\alpha$. The kernel in $Q_8$ of $\alpha\kappa$ is cyclic of order $4$. Thus the source inertia quotient is $K_0=D\rtimes C_4$, with the central extension split on this subgroup. For the chosen rational extension of the source, the local characters are
\(\psi_\eta=
 \operatorname{Ind}_{I}^{N_X(D)}
   \bigl((\alpha\otimes\theta_+)\otimes\eta\bigr),
 \; \eta\in\operatorname{Irr}(D\rtimes C_4).\)
The four inflated $C_4$ labels and two degree-$4$ labels give $k=6$ and $l=4$, identifying the faithful $B_{18}$ source. The two nonreal linear labels are interchanged by $\mathcal H_3$. The other four labels are fixed.

Choose the outer involution $t$ fixing $\alpha$. Its fixed line in $V$ is $\ker\alpha$. It normalizes the source $C_4=\langle r\rangle$ and acts by inversion. For a lift $\widehat r$, write $\widehat r^{\,t}=\widehat r^{-1}v$ with $v\in V$. Applying $t$ again gives $v^t=v$, hence $v\in\ker\alpha$ and the error vanishes in $X$. The actual upper source parameter group is $D\rtimes D_8$, and $t$ interchanges precisely the two nonreal $C_4$ labels. The four fixed local characters have rational upper extensions.

The global block has the same joint action, with four rationally extendible fixed characters and one pair with field of values $\mathbb Q(\sqrt{-19})$ \cite{CTblLibTwistedE6,CTblLibJ4}. Since $3$ is a nonsquare modulo $19$, both $\mathcal H_3$ and the outer involution interchange that pair. Pair the moving pairs and the four fixed characters, using their rational extensions on both sides. The moved pair forces a unique cover at the outer $C_2$ layer. The mixed actor involving $t$ and $\mathcal H_3$ is retained with the common central scalar $\alpha$, \cite[Lemma 1.10]{ChenReduction} transports the same pair and its central scalar to the full group. Transport by the outer element of order $3$ gives the other two nontrivial central fibers.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-cyclic-large-primes}
Let $S={}^{2}E_6(2)$ and $p\in\{13,17,19\}$. In each central fiber of its universal cover, the positive-defect block and its actual normalizer admit the indicated center-preserving mixed comparison on the required intermediate groups. All remaining blocks have defect zero.
\end{lemma}
\begin{proof}
Use $A=\operatorname{Aut}(S)$, the $F_4(2)$ subgroup and chosen involution from Lemma~\ref{lem:E6-exceptional-five-faithful-sources}, and the principal-extension comparison of Lemma~\ref{lem:E6-exceptional-principal-other-primes}.

For the cyclic Sylow primes $p=13,17,19$, let $P\in\operatorname{Syl}_p(S)$. The centralizer and normalizer data \cite{CTblLibTwistedE6,CTblLibJ4} give
\[
 \begin{array}{c|c|c}
 p&C_S(P)&N_S(P)\\ \hline
 13&P&P\rtimes C_{12}\\
 17&P&P\rtimes C_8\\
 19&P&P\rtimes C_9
 \end{array}
\]
and $|P|=p$ in each case. In the universal cover $U$, the prime-to-$p$ center $Z(U)=V\times C$ splits canonically over $C_S(P)$, giving $C_U(P)=P\times Z(U)$. Brauer correspondence gives one positive-defect block for each $\lambda=\alpha\beta$, with $\alpha\in\operatorname{Irr}(V)$ and $\beta\in\operatorname{Irr}(C)$. All other blocks have defect zero. For the nontrivial central characters, the ordinary outer inertia is $C_2$, $C_3$ or inner according as $(\alpha,\beta)$ has exactly the two-part nontrivial, exactly the three-part nontrivial, or both parts nontrivial. The corresponding construction retains the center-preserving McKay--Navarro base pair and common central scalar. At $p=17$, an outer involution combined with an odd Galois power may stabilize a nontrivial $\beta$, and this mixed actor is retained. At $p=13,19$, the Galois action fixes $\beta$.

For $p=13$ or $17$, choose $P$ inside $F_4(2)$. The outer involution centralizes $P$, and the adjoint torus supplies centralizing representatives for the outer $C_3$. The Hall-complement argument used for $p=7$ gives the actual product $N_A(P)=N_S(P)\times S_3$. On the trivial central fiber, retain the original McKay--Navarro base pair and use the unique principal extensions by Alperin--Dade at each intermediate layer. Pair the remaining characters using the common $1$, sign and standard quotient labels and Harris--Kn\"orr cover correspondence. The base Galois action need not be pointwise trivial. Uniqueness of principal extensions transports it on both sides.

For $p=19$, put $M=P\rtimes C_9$. The centralizer data for $S.3$ and $S.2$ show that a diagonal element $\delta$ of order $3$ centralizes $M$, while an outer involution $t$ inverts $P$ and $\delta$ and centralizes $C_9$. Thus
\(N_A(P)=(P\rtimes C_9)\rtimes S_3,
 \; C_A(P)=P\times\langle\delta\rangle.\)
The three covers over the normal $C_3$ layer are labelled by $\operatorname{Irr}(\langle\delta\rangle)$. At the full $S_3$ layer, the orbits $\{1\}$ and $\{\xi,\xi^{-1}\}$ give two covers. The trivial and sign quotient labels lie in the first, while the standard label lies in the second. Each $S.2$ layer has one cover.

The principal $19$-block has nine nonexceptional characters and an exceptional pair \cite{TwistedE6CyclicData}. The nine are outer fixed and $\mathcal H_{19}$-fixed, with values in $\mathbb Q$ or $\mathbb Q(\zeta_3)$. The exceptional pair has field $\mathbb Q(\sqrt{-19})$. The outer involution and the square-class action on $19$-power roots give its two-element action. Locally, the nine inflated $C_9$ characters are fixed because $19\equiv1\pmod9$, and the other two characters have the same exceptional-pair action. Pair the nine fixed characters and then the exceptional pair using this common square-class action.

Choose the unique principal extensions to $S.3$ and its local counterpart. For the exceptional pair, the ordinary inertia is this $C_3$ layer. Use common cubic twists. The other nine principal extensions are outer fixed and extend to $A$. The relevant $S.2$ extension fields in \cite[Appendix A.7]{Feitdraft} are fixed by the nineteenth-power action, including $\mathbb Q(\sqrt{-2})$ and $\mathbb Q(\zeta_3)$. The corresponding local extensions have values in roots of unity of order dividing $2\cdot3^2$, also fixed by $\mathcal H_{19}$. Harris--Kn\"orr matches the two full covers and the three $C_3$ covers with the same quotient labels. This retains the original mixed comparison and the stated same-pair block-butterfly compatibility.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-eleven}
Let $S={}^{2}E_6(2)$, let $U$ be its universal cover and let $p=11$. For every central character of $U$, the three indicated positive-defect sources admit the rooted cyclic comparison with the actual outer normalizer. The common exceptional parameters, central scalars and quotient labels give the mixed block relations on the required intermediate layers.
\end{lemma}
\begin{proof}
Put $A=\operatorname{Aut}(S)$ and $Z(U)=V\times C$ with $V\cong C_2^2$ and $C\cong C_3$, and use the fixed-lift splitting of Lemma~\ref{lem:E6-exceptional-three-D8}.

For $p=11$, let $P\in\operatorname{Syl}_{11}(S)$. The centralizer data give $C_S(P)=P\times R$ with $|R|=6$, and the normalizer index over the centralizer is $5$. The block data \cite{TwistedE6CyclicData} give three positive-defect blocks, each with inertial index $5$ and exceptional multiplicity $2$. If $R\cong C_6$, its order-five action would be trivial and give six sources. Thus $R\cong S_3$. Since $R$ is complete and centerless, $M=N_S(P)=R\times K$, where $K=P\rtimes C_5$.

The actual outer normalizer is $N_A(P)=R\times(K\rtimes S_3^{\mathrm{out}})$. Here $\delta\in C_3^{\mathrm{out}}$ centralizes $M$, and the outer involution inverts $P$ and $\delta$ while centralizing $C_5$ and $R$. The unique $\delta$-fixed lift splits the $V$-part of the central extension over $M$. The $C$-part also splits uniquely. The Schur multiplier of $R$ is trivial, $R_{\mathrm{ab}}\cong C_2$, and $|K|=5\cdot11$ is prime to $3$. The two factors have no cross term and $\operatorname{Hom}(M,C_3)=1$. Consequently $N_U(P)=Z(U)\times M^*$ with the required outer compatibility.

The local positive-defect blocks are labelled by $(\lambda,\theta)\in\operatorname{Irr}(Z(U))\times\operatorname{Irr}(R)$. The three choices of $\theta$ are $1$, sign and standard, all rational. For each central character they give three different sources. For each $(\lambda,\theta)$, use the rooted cyclic construction with the multiplicity-two exceptional vertex as root. Send a nonexceptional vertex along its first edge toward the root, then take the Green head and the local ordinary lift with $P$ in its kernel. The exceptional pair uses the same Dade parameter on both sides. This blockwise choice for the fixed source $\theta$ uses the indicated Green naturality and cyclic parameter data \cite{KoshitaniSpathCyclicDefect}. The five local nonexceptional parameters are $\theta$ times the linear characters of $C_5$. They are fixed by the outer involution and $\mathcal H_{11}$, since $11\equiv1\pmod5$. The exceptional pair carries the common square-class action.

For a central character with both $\alpha$ and $\beta$ nontrivial, use inner ordinary inertia and retain the possible mixed involution--Galois actor. When only $\beta$ is nontrivial, the local diagonal factor gives three covers. Choose matched Harris--Kn\"orr covers and use the same cubic twists. When only $\alpha$ is nontrivial, the outer involution moves the exceptional pair, so the $C_2$ cover is unique. The fixed characters use the corresponding rational global extensions and local $C_{10}$ parameters.

In the trivial central fiber, apply the same procedure to each of the three sources. At the $C_3$ layer choose the cover labelled by $\delta=1$ and its Harris--Kn\"orr correspondent. Each base character has a unique extension in that cover. The $S.2$ extension fields from \cite[Appendix A.7]{Feitdraft}, including $\mathbb Q(\sqrt{-2})$, are fixed by $\mathcal H_{11}$. At the full layer, the orbits of the $\delta$ labels give two covers, namely $1$ and sign occur in the first, and the standard label in the second. The exceptional pair uses its $C_3$ inertia and the same chosen cover. Thus all layers use one rooted base pairing and common quotient labels, by the Green correspondence, the matched Harris--Kn\"orr covers and the transport in \cite[Lemma 1.10]{ChenReduction}.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-small-cyclic-root}
Let $B$ be one of the indicated cyclic defect-$p$ blocks for $p\in\{5,7\}$, with inertial index $p-1$, exceptional multiplicity $1$, pointwise-fixed ordinary outer action and a joint-fixed root character. The first-edge Green pairing and matched quotient-labelled covers give the indicated mixed block relation on the actual $C_2$ or $S_3$ outer layers.
\end{lemma}
\begin{proof}
For the smaller cyclic blocks at $p=5,7$, consider a block $B$ with defect group $D=C_p$, inertial index $e=p-1$ and exceptional multiplicity $1$. Then $k(B)=p$ and $l(B)=p-1$. Suppose the ordinary outer layer is $C_2$ or $S_3$ and fixes every character of $B$. For a cyclic prime quotient $J/X=C_q$, with $q\in\{2,3\}$, the $p$ base characters give $qp$ extensions. There are either one or $q$ covers, whereas a cyclic defect-$p$ block has at most $p$ ordinary characters. Hence there are $q$ covers, each containing exactly one extension of each base character.

The decomposition matrix has full column rank, so pointwise fixation of its ordinary rows fixes its Brauer columns. At the cyclic $p'$-extension these columns also extend. The bound $l\le p-1$ forces each cover to contain exactly one extension of every base Brauer character. Thus each cover has a copy of the base decomposition matrix. For an $S_3$ layer, first take the three covers of the normal $C_3$ subgroup. The outer involution fixes one and exchanges the other two. The fixed cover has two extensions above it, while the exchanged pair gives one cover. Their labels are $1$, sign and standard.

Assume moreover that $B$ has a joint-fixed root character $\chi_*$. In the applications below it is the unique character of largest degree. For every other ordinary vertex, take the first edge toward the root, apply the Green head and then the local ordinary lift with $D$ in its kernel. At cyclic normal layers, Green correspondence and restriction are compatible as in \cite[Lemmas 4.2--4.4]{KoshitaniSpathCyclicDefect}. For a nonnormal $C_2$ layer inside the full $S_3$ layer, both groups contain the same normal base. The upper Green correspondent, restricted to the intermediate normalizer and then to $N_X(D)$, has the base Green correspondent. Green vertex decomposition excludes summands with other vertices. Hence the same first-edge pairing is compatible with this layer.

The root is determined by the same extensions. Locally its Brauer restriction is $\psi_*^{\,0}=\sum_{i=1}^{p-1}\psi_i^{\,0}$, the sum of the nonroot restrictions. The copied decomposition matrix and uniqueness of an extension in each cover identify the global root in the matched cover. Select corresponding Harris--Kn\"orr covers and use common quotient twists at each cyclic layer. At the full $S_3$ layer use the fixed $C_3$ cover for the trivial and sign labels, and the exchanged pair for the standard label. These choices retain the base Green map. Since the same quotient label is used in matched covers, its mixed transport has the same comparison function on both sides, \cite[Lemma 1.10]{ChenReduction} then gives the relation in the full ambient group.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-small-cyclic-records}
For the listed smaller cyclic blocks with trivial three-central character, the ordinary degrees in each row are distinct and have a unique largest degree. The simple-group rows use the full $S_3$ outer layer, and the faithful double-cover rows use the indicated $C_2$ stabilizer. The rooted comparison of Lemma~\ref{lem:E6-exceptional-small-cyclic-root} applies to these rows.
\end{lemma}
\begin{proof}
The following source records
have distinct reduced ordinary
degrees within each row and
a unique largest degree
\cite{TwistedE6CyclicData}, namely
\[
 \begin{array}{c|c|c}
 p&\text{block}&\text{reduced degrees}\\ \hline
 5&(S,B_2)&\begin{gathered}1,2^3\cdot3\cdot19,2^9\cdot3\cdot19,\\2^{18},3^7\cdot7\cdot19\end{gathered}\\
 5&(S,B_4)&\begin{gathered}1,2^3\cdot7\cdot11,2^7\cdot3^2\cdot7,\\2^{10}\cdot11,3^5\cdot7\cdot11\end{gathered}\\
 5&(S,B_8)&\begin{gathered}11,2\cdot3^2\cdot7,2^5\cdot7\cdot11,\\2^{14},3^5\cdot7\cdot11\end{gathered}\\
 5&(2.S,B_{80})&\begin{gathered}1,2^3\cdot3\cdot19,2^2\cdot7^2\cdot19,\\2^3\cdot3^3\cdot7^2,3^6\cdot19\end{gathered}\\
 5&(2.S,B_{81})&\begin{gathered}2,3^2\cdot7\cdot11,3^7,\\2^9\cdot11,2^3\cdot3^4\cdot11\end{gathered}\\
 5&(2.S,B_{84})&\begin{gathered}2\cdot13\cdot17,3^7,2^3\cdot3\cdot11\cdot17,\\3\cdot11\cdot13\cdot17,2^6\cdot11\cdot13\end{gathered}\\
 7&(S,B_2)&\begin{gathered}1,2\cdot11,2^3\cdot5\cdot11,2^6\cdot5\cdot11,\\2^{10}\cdot11,2^{15},3^6\cdot5\cdot11\end{gathered}\\
 7&(2.S,B_{74})&\begin{gathered}17,3\cdot11\cdot13\cdot19,\\3^3\cdot11\cdot13\cdot17\cdot19,3^6\cdot11\cdot17\cdot19,\\2^7\cdot3^3\cdot11\cdot13\cdot17,2^4\cdot5^2\cdot11\cdot13\cdot17\cdot19,\\2^7\cdot3^6\cdot13\cdot19\end{gathered}
 \end{array}
\]
The simple-group rows use the full $S_3$ outer layer. The faithful double-cover rows use the $C_2$ stabilizer of their nontrivial two-central character and are transported to the other two such characters by the outer element of order $3$. These rows have trivial three-central character. The constructions below give the other cyclic blocks, namely the three $3$-defect trees, the four $5$- and $7$-defect paths with exceptional endpoints, the diagonal three-orbits and the faithful $B_{77}$ row, followed by the nontrivial three-central fibers. In the latter fibers the centroid or exceptional vertex fixes the rooted correspondence, and the matched Harris--Kn\"orr covers and common Dade parameters determine its upper extension and mixed transport.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-three-cyclic-trees}
Let $S={}^{2}E_6(2)$ and $p=3$. The three nontrivial cyclic-defect trees in the maximal $3'$-cover have the listed rooted Green comparisons, with their actual $C_2,C_3,S_3$ outer layers and $\mathcal H_3$ action retained. No faithful two-central cyclic block occurs in this list.
\end{lemma}
\begin{proof}
Put $H=\operatorname{Inndiag}(S)$ and use the rooted cyclic comparison and cover conventions of Lemma~\ref{lem:E6-exceptional-small-cyclic-root}.

For $p=3$, the nontrivial cyclic-defect trees in the maximal $3'$-cover are $69-120-116$, $107-123-109$ and $108-124-110$ \cite[Sections 3.1.7 and 3.1.14]{TwistedE6CyclicData}. The labels are ordinary character positions in the quoted tables. All three blocks have the two-center in their kernel. This list contains no faithful two-central cyclic block. Each tree has defect $C_3$, two edges and three ordinary characters. Take its middle vertex as root. It is the unique vertex of valency $2$, so every block stabilizer preserves it. The rooted Green construction matches the endpoints to local nonexceptional lifts and the middle vertex to the local exceptional character.

The first tree consists of rational characters. The other six characters have conductor $11$ and occur in degree groups of sizes four and two \cite[Appendix A.7]{Feitdraft}. Their Galois orbit sizes divide $10$ and are bounded by those degree-group sizes, so a nonrational orbit has size $2$. Their fields are the quadratic subfield of $\mathbb Q(\zeta_{11})$. Since $3$ is a square modulo $11$, all nine characters are $\mathcal H_3$-fixed. The outer involution exchanges the last two blocks, while the diagonal $C_3$ fixes their characters. The first block is stable under the full $S_3$.

For the normal $3$-layer, use Isaacs' extension theorem \cite[Theorem 4.3]{IsaacsPRationalExtension}. If $N\lhd Y$, $Y/N$ is a $3$-group and an invariant $3$-rational $\vartheta\in\operatorname{Irr}(N)$ is given, then $\vartheta$ has a unique $3$-rational extension to $Y$. For a cyclic block put $M=N_S(D)$ and $L=N_H(D)_b$, where $b$ is its local correspondent. The block Frattini argument gives $L/M\cong C_3$. Apply the theorem to $S\lhd H$ and $M\lhd L$. The unique $3$-rational extensions of each pair in the rooted correspondence are natural under the joint stabilizer. The other extensions use the same $\operatorname{Irr}(C_3)$ labels. The normal $3$-layer has one cover on each side. For an actual upper defect group $R$ with $R\cap S=D$, use $N_H(R)\le N_H(D)$.

The complete outer-$2$ tree list has three three-vertex blocks. The two base blocks exchanged by the involution contribute one upper block, leaving two covers for the first base block. If the involution exchanged its endpoints, the fixed middle vertex would have two extensions and the endpoints would induce one character, giving only one three-character cover. Hence all three vertices of the first block are fixed. Their $S.2$ extensions are rational by \cite[Appendix A.7]{Feitdraft}. Match the two global and local covers by Harris--Kn\"orr and select the unique extensions in each matched cover. The quotient sign gives the other choice simultaneously.

The unique $3$-rational extensions to the $C_3$ layer are fixed by the outer involution. Extend them to the full $S_3$ inertia groups and choose the sign so their $C_2$ restrictions agree with the preceding cover choices. These extensions are $\mathcal H_3$-fixed on the normal $3$-layer and on an outer-$2$ preimage, hence on the whole group. The actual upper defect group maps onto the diagonal $C_3$, whose centralizer in the outer quotient has no involution. Thus the full $S_3$ layer has one cover, while the $C_2$ and $C_3$ layers have two and one, respectively. Use the same rooted pair and the specified Green, Harris--Kn\"orr and block-butterfly data at all layers. The other two blocks form one outer orbit and are transported by the involution.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-small-cyclic-paths}
For the four listed $p=5,7$ cyclic-defect paths with an exceptional endpoint in the simple and faithful double covers of $\!{}^2E_6(2)$, the rooted Green map and common exceptional parameters give the mixed block relations on their actual outer layers, with the indicated upper tree and cover structures.
\end{lemma}
\begin{proof}
There are four further $p=5,7$ cyclic paths with an exceptional endpoint, namely
\[
 \begin{array}{c|c|l}
 p&\text{block}&\text{path}\\ \hline
 5&(S,B_{23})&39-105-(103+104)\\
 5&(2.S,B_{82})&134-190-(188+189)\\
 7&(S,B_{24})&42-87-113-(103+104)\\
 7&(2.S,B_{79})&147-191-201-(188+189)
 \end{array}
\]
\cite[Sections 3.1.1--3.1.2]{TwistedE6CyclicData}.
Here $D=C_p$, the inertial index is $e=(p-1)/2$, and the exceptional multiplicity is $2$. The outer involution exchanges the exceptional pair in each row. Root the path at that exceptional endpoint, and use the same Green map for nonroot vertices and the same Dade parameters for the exceptional pair.

At an outer $C_2$ layer, the moved exceptional pair forces one cover. The $e$ nonexceptional characters each have two extensions, while the exceptional pair induces one character $\rho$. Hence the cover has $k=2e+1=p$ and $l=2e$. If $\varphi_e$ is the edge adjacent to the exceptional endpoint, the restriction of $\rho^0$ is $2\varphi_e$. The upper decomposition rows have coefficients $0$ or $1$, so $\rho$ is joined to the two extensions of $\varphi_e$. Following the other decomposition rows gives two paths meeting at $\rho$. Thus the first edge toward the upper root restricts to the first edge toward the base root. Green restriction gives the same local extension of each nonexceptional base pair, while the exceptional pair retains its common Dade parameter.

For the two simple-group rows, the diagonal $C_3$ fixes all base characters. Their $3(e+2)$ extensions cannot fit in one cyclic defect-$p$ cover, which has at most $p=2e+1$ ordinary characters. Therefore there are three covers, each with a copy of the base tree. The outer involution fixes one cover and exchanges the other two. The fixed cover is also $\mathcal H_p$-stable, and Harris--Kn\"orr identifies it with the corresponding local cover. At the full $S_3$ layer, the fixed cover has the two-branch tree above, while the other two form one induced cover. Thus there are two full covers, with common $1$/sign labels in the first and the standard label in the second. The same root and extensions are used throughout. For each faithful double-cover row, the $C_2$ construction applies to one two-central fiber and outer transport gives the other two. The mixed exceptional-pair action and stated block-butterfly compatibility are retained.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-seven-remaining}
At $p=7$ for the trivial three-central character of the maximal cover of $S=\!{}^2E_6(2)$, the remaining simple blocks $B_4,B_5,B_6$ form a diagonal three-orbit and admit the indicated rooted comparisons. The faithful block $B_{77}$ has the stated mixed outer pairing and unique upper cover, and the other faithful fibers follow by outer transport.
\end{lemma}
\begin{proof}
Use the rooted cyclic comparison of Lemma~\ref{lem:E6-exceptional-small-cyclic-root} and the cover convention of Lemma~\ref{lem:E6-exceptional-small-cyclic-paths}.

For the remaining $7$-blocks with trivial three-central character, the complete tree lists for $V.S$ and $V.S.3$ \cite[Sections 3.1.2 and 3.1.16]{TwistedE6CyclicData} determine the outer orbits. There are $2\cdot7$ base cyclic blocks, with five for $S$ and nine in the three nontrivial $V$-fibers. The latter form three diagonal three-orbits and contribute three upper blocks. The simple blocks $B_2$ and $B_{24}$ each contribute three covers. Since the full $V.S.3$ list has $2\cdot5$ cyclic blocks, exactly one upper block remains for $B_4,B_5,B_6$.

If the diagonal element of order $3$ fixed one of these blocks, its seven distinct ordinary degrees would make every character fixed. The $k(B)=7$ cover argument above would then give three upper covers, a contradiction. Thus $B_4,B_5,B_6$ form one diagonal three-orbit, with $C_2$ block inertia. Their characters are rational by the Feit field data and have reduced degrees
\(1,\ 2\cdot5^2,\ 2^2\cdot3\cdot5^2,\ 2^2\cdot3^5,\ 2^7\cdot5^2,\ 2^{12},\ 3^5\cdot5^2.\)
Take the unique largest-degree character as root and apply the two-cover rooted Green construction to one block. The other two are obtained by diagonal transport.

The faithful block $B_{77}$ has ordinary labels
\(140,\ 141,\ 175,\ 176,\ 179,\ 186,\ 187.\)
Among these, only $\chi_{179}$ is outer fixed \cite[Section 10.4 and Appendix A.7]{Feitdraft}. It is the joint-fixed root. The other six vertices form three outer pairs. The outer $C_2$ layer has one cover, with five ordinary characters and three Brauer characters. Its inertial index is $3$ and exceptional multiplicity $2$. The two extensions of $\chi_{179}$ have field $\mathbb Q(\sqrt7)$, so they are the upper exceptional pair. The three characters induced from the moving pairs are nonexceptional.

The local rooted pairing has the same outer action. The root partner is fixed and the other six labels form three pairs. Its upper exceptional pair consists of the two extensions of that partner. Use the same Dade exceptional parameter to pair these extensions. Quotient sign exchanges both pairs, so the pairing preserves the sign and mixed action. The other base characters have inner ordinary inertia, and the upper cover is unique. Transport over the three nontrivial $V$-characters and apply \cite[Lemma 1.10]{ChenReduction} to the common centralizer scalar and mixed pair.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-three-central-linear}
Let $U$ be the universal cover of $S=\!{}^2E_6(2)$, and let $p\in\{5,7\}$. In a nontrivial three-central fiber $\lambda=\alpha\beta$, the indicated rooted cyclic comparison works when $\alpha\ne1$, and also when $\alpha=1$ for each listed linear Brauer tree. The actual block inertia, matched covers and mixed quotient twists are retained.
\end{lemma}
\begin{proof}
Use the rooted Green construction and quotient-cover conventions of Lemmas~\ref{lem:E6-exceptional-small-cyclic-root} and~\ref{lem:E6-exceptional-small-cyclic-paths}.

For cyclic blocks in nontrivial three-central fibers, write $Z(U)=V\times C_3$ and $\lambda=\alpha\beta$. A multiplicity-one tree has $p=5$ or $7$ vertices. Take its centroid as root. A finite tree has one or two centroids, and two occur only when an edge divides the vertices into equal halves. Thus an odd-vertex tree has a unique centroid, fixed by every tree automorphism. For multiplicity $2$, use the exceptional vertex as root. The first edge toward the root, the Green head and the local $D$-kernel lift give the same rooted base map in each case. The exceptional characters use common Dade parameters.

If $\alpha\ne1$ and $\beta\ne1$, their outer stabilizers in $S_3$ are $C_2$ and $C_3$, respectively, with trivial intersection. Thus ordinary outer inertia is inner. The tree list \cite[Sections 3.1.1--3.1.2]{TwistedE6CyclicData} gives $2^3\cdot3$ such $5$-blocks and $2^2\cdot3$ such $7$-blocks. For each block the base map uses its actual Brauer correspondent, even when other blocks have the same central character. The central scalar is $\lambda$. For $p=5$, retain the possible mixed actor combining the outer involution and a Galois element inverting $\beta$. For $p=7$, the Galois action fixes $\beta$.

Suppose instead $\alpha=1$ and $\beta\ne1$. The ordinary outer stabilizer of the central character is $C_3$. For a linear Brauer tree, a block moved by the diagonal element of order $3$ has inner ordinary inertia. If the block is fixed, that element acts trivially on the path, whose automorphism group has order at most $2$. It also fixes a two-element exceptional set. Hence every base character is fixed. The upper index is $3$ and the defect remains $C_p$. In this range $k(B)$ is either $p$ or $(p-1)/2+2$, so $3k(B)>p$. A single upper cover cannot contain all extensions, and the cyclic-quotient argument gives exactly three covers.

Choose matched global and local covers by Harris--Kn\"orr, using the actual normalizer of $D$. The subgroup $D$ need not be Sylow in $U$. Every base character has a unique extension in each chosen cover. The movement of the matched covers under a mixed actor determines the same quotient twist on the two extensions, including a possible Galois permutation when $p=5$. The list gives eight such linear $5$-blocks and six linear $7$-blocks. The Green map fixes the base pair, and the unique extension in each matched Harris--Kn\"orr cover fixes its upper pairing. Equal quotient twists under each mixed actor give the common comparison, \cite[Lemma 1.10]{ChenReduction} transports that pair to the required ambient group.
\end{proof}

\begin{lemma}\label{lem:E6-exceptional-seven-branched}
For the two listed nonlinearly branched $p=7$ cyclic blocks in the nontrivial three-central fibers of the universal cover of $\!{}^2E_6(2)$, the centroid and exceptional-parameter constructions give the mixed block relations on their actual outer inertia layers. Both the three-cover case and the unique-cover case are retained.
\end{lemma}
\begin{proof}
Use the nontrivial three-central fiber notation and rooted construction of Lemma~\ref{lem:E6-exceptional-three-central-linear}.

The remaining two $7$-blocks have nonlinearly branched trees with vertex sets
\[
 \{217,219,221,351,353,355,401\},\;
 \{218,220,222,352,354,356,402\}.
\]
They lie over the two nontrivial characters of $C_3$ and are exchanged by the outer involution. In each fiber the tree is the unique nonlinear cyclic tree, so the diagonal element $\delta$ of order $3$ stabilizes its block and fixes the unique centroid root.

If $\delta$ fixes all seven vertices, the preceding extension count gives three upper covers, and matching them determines the same quotient twists. Suppose instead that $\delta$ acts nontrivially. Its number $f$ of fixed vertices is $1$ or $4$. The fixed vertices of an odd-order tree automorphism form a connected subtree, with $f-1$ fixed edges. The remaining edges form three-orbits. Brauer Clifford theory gives $l=3(f-1)+(7-f)/3$ upper Brauer characters. If $f=4$, then $l=2\cdot5$, contrary to $l\le6$ for defect $C_7$. Hence $f=1$. The centroid is the only fixed vertex, and the remaining vertices and edges form two three-orbits each. The upper block is unique, with $k=3+2=5$, $l=2$ and $m=3$.

The base block has $e=6$ and $m=1$. Its characters are $7$-rational. The two upper characters induced from the moving three-orbits are $7$-rational. The three exceptional characters of the upper $(e,m)=(2,3)$ block are not. The Galois group fixing $7'$-roots permutes their three nontrivial $C_7$-parameter orbits. They are therefore precisely the three extensions of the fixed root. The same Clifford count identifies the three extensions of its local root partner as the local exceptional characters.

Let $Y$ be the upper group, let $L=N_Y(D)$, and write $F(\chi_i)=\psi_i$ for the Dade exceptional pairing. The exceptional-difference induction formula \cite[Section 3.3]{HungSchaefferCyclic} gives a sign $s$, independent of $i,j$, such that $(\psi_i-\psi_j)^Y=s(\chi_i-\chi_j)$. Suppose a linear character $\varepsilon$ trivial on $D$ stabilizes both exceptional sets, and let $a$ and $b$ be its permutations of the global and local sets. Induction commutes with tensoring, so
\(s(\chi_{b(i)}-\chi_{b(j)})
 =((\psi_i-\psi_j)\varepsilon|_L)^Y
 =s(\chi_{a(i)}-\chi_{a(j)}).\)
Linear independence of irreducible characters gives $a=b$. Consequently $F(\chi\varepsilon)=F(\chi)\varepsilon|_L$, and the same pairing is compatible with the indicated group and Galois actions. If a mixed actor sends a root extension to its twist by $\varepsilon^j$, it sends the paired local extension to the same twist. The other six base characters have inner ordinary inertia, and the upper cover is unique. The center character and same-pair block-butterfly compatibility are retained.
\end{proof}

\begin{proposition}\label{prop:E6-two-exceptional-construction}
Let $S={}^2E_6(2)$ and let $U$ be its universal cover, with $Z(U)\cong C_2^2\times C_3$. For every prime $p$, each central-character fibre of the maximal $p'$-cover admits the height-zero correspondences and ordinary and mixed block comparisons required by the inductive Alperin--McKay--Navarro condition for $S$.
\end{proposition}
\begin{proof}
Let $S=\!{}^2E_6(2)$ and let $U$ be its universal cover, with $Z(U)=V\times C$, $V\cong C_2^2$ and $C\cong C_3$. The outer group $S_3$ acts naturally on the three nontrivial characters of $V$, and its action on $C$ is the sign action. For a prime $p$, use the maximal $p'$-cover $U_p=U/O_p(Z(U))$. Thus the removed central $p$-part is not a separate character fiber. The multiplier and outer automorphism group are recorded in \cite{AtlasTwistedE6Local}, and the central actions follow from the exceptional-cover analysis in \cite{BlythFumagalliHolomorph}.

For odd $p$, write $\lambda=\alpha\beta$ with $\alpha\in\Irr(V)$ and $\beta\in\Irr(C)$, taking $\beta=1$ in the maximal $3'$-cover. Lemma~\ref{lem:E6-exceptional-faithful-unique-fibers} supplies the center-preserving mixed block relations for the listed unique full-defect fibers with $\alpha\ne1$. The remaining fibers and smaller defects are considered below.

For the remaining $p=5$ fiber, put $X=2.S$, $Z(X)=\langle z\rangle$, $D\in\operatorname{Syl}_5(X)$ and $M=N_X(D)$. Use the source idempotents $e_0,e_1$, local blocks $b_{79},b_{78}$ and global blocks $B_{79},B_{78}$ of Lemma~\ref{lem:E6-exceptional-five-faithful-sources}. Retain its $C=\langle c\rangle$, $K$, $K_0$, $w\in K\setminus K_0$, involution $t$, faithful central character $\lambda$, nontrivial $\beta\in\Irr(C)$ and induced local characters $\psi_\eta,\Psi_\xi$. The source distinction and the actual outer actions are those of that lemma.

Lemma~\ref{lem:E6-exceptional-five-faithful-mixed} gives the blockwise outer- and $\mathcal H_5$-equivariant comparisons for both faithful $p=5$ blocks, with their actual upper covers and common central scalar.

For the trivial central fiber at $p=5$, put $H=\operatorname{Inndiag}(S)$ and $A=\operatorname{Aut}(S)$. Lemma~\ref{lem:E6-exceptional-five-principal} treats the principal block $B_1$ and gives the two full-defect blocks $B_1,B_5$. Retain its Sylow subgroup $D$, $K=N_F(D)$, $C\cong C_3$, $E\cong C_3^2$, outer involution $t$ and their actual normalizer action for the nonprincipal block.

Lemma~\ref{lem:E6-exceptional-five-nonprincipal} supplies the trivial-central-fiber comparison for the nonprincipal full-defect block $B_5$, including its actual outer $S_3$ action, upper covers and $\mathcal H_5$-fixed extension models.

Lemma~\ref{lem:E6-exceptional-cyclic-three-fibers} supplies the one-or-$q$-cover comparison for the indicated existing full-defect pair and applies it to the nontrivial three-central fibers at $p=2,5,7$, retaining their actual mixed involutions and quotient twists.

Lemma~\ref{lem:E6-exceptional-principal-other-primes} gives the required full-defect comparisons for $p=7$ in the trivial central fiber, the defining-prime fibers at $p=2$, and the principal block at $p=3$.

For $p=3$, Lemma~\ref{lem:E6-exceptional-three-Q8} treats the nonprincipal blocks $B_2,B_3$ with defect $C_3^2$ and inertial quotient $Q_8$, including their actual outer actions, upper covers and mixed comparisons.

Lemma~\ref{lem:E6-exceptional-three-D8} gives the $p=3$ comparison for the simple-group $D_8$-source block $B_4$ and the corresponding faithful double-cover block $B_{17}$. Retain its fixed-lift splitting over the central $2$-kernel for the remaining faithful blocks.

Lemma~\ref{lem:E6-exceptional-three-faithful-Q8} supplies the remaining faithful $p=3$ block $B_{18}$, with its $C_4$ source, actual mixed outer action and common central scalar.

Lemma~\ref{lem:E6-exceptional-cyclic-large-primes} treats the positive-defect blocks and actual mixed normalizer comparisons at $p=13,17,19$ for all central fibers. Their other blocks have defect zero.

For $p=11$, Lemma~\ref{lem:E6-exceptional-eleven} treats the three positive-defect sources in each central fiber, with the actual outer normalizer and mixed block comparisons.

For the smaller cyclic $p=5,7$ blocks, Lemma~\ref{lem:E6-exceptional-small-cyclic-root} gives the rooted Green pairing, its matched cyclic and $S_3$ covers, and the mixed block relation whenever the indicated outer action fixes the vertices.

Lemma~\ref{lem:E6-exceptional-small-cyclic-records} applies the rooted comparison to the displayed simple-group and faithful double-cover rows with trivial three-central character.

At $p=3$, Lemma~\ref{lem:E6-exceptional-three-cyclic-trees} gives the rooted mixed comparisons for the three nontrivial cyclic-defect trees and their actual outer layers.

For the four $p=5,7$ paths with an exceptional endpoint, Lemma~\ref{lem:E6-exceptional-small-cyclic-paths} gives the actual upper trees, matched covers and mixed rooted comparison.

Lemma~\ref{lem:E6-exceptional-seven-remaining} gives the diagonal three-orbit of $p=7$ simple blocks and the remaining faithful $B_{77}$ comparison in the trivial three-central fiber.

Lemma~\ref{lem:E6-exceptional-three-central-linear} gives the rooted comparisons in nontrivial three-central fibers when $\alpha\ne1$ and for the listed linear trees when $\alpha=1$, retaining their actual mixed outer actors and covers.

The remaining two branched $p=7$ trees are handled by Lemma~\ref{lem:E6-exceptional-seven-branched}, including their actual cover counts, exceptional parameters and mixed central scalars.
\end{proof}

\begin{lemma}\label{lem:E6-family-three-assembly}
Let $X=E_{6,\mathrm{sc}}^\epsilon(q)$ with $3\nmid q$. The specified nonidentity quasi-isolated blocks and the unipotent $3$-blocks satisfy the indicated ordinary and mixed block relations on the actual source pairs, including every intermediate coefficient.
\end{lemma}
\begin{proof}
At $\ell=3$, Section~\ref{sec:E6-isolated-three} treats
the nonidentity heads. Its whole-block source comparison
includes the central colours before taking the common
central quotient. Section~\ref{sec:E6-nonprincipal-three}
treats the nonprincipal unipotent blocks. The $A_5$ source
has cyclic defect, while the $D_4$ source has the six-label
comparison, including its quaternionic boundary.
The common source Hom preserves the actual cube, graph
square and field return on the six labels. In the latter
case, the whole local algebra determines the exact Dade
kernel $J_2$. Its canonical correction is a sign, extended
trivially across the actual graph complement when that
complement occurs. The outer three-layers have unique
covers, and the other odd layers have trivial correction.
These are corrections of the original mixed pair.

For the principal three-block, retain the correspondence
of \cite[Section 7.9]{GMdraft} used in
Section~\ref{sec:E6-principal-three}. Its restriction has
exactly the principal height-zero domain and the indicated
principal local block. In the folded frame the entire
outer two-layer acts internally on the local block algebra.
In the unfolded frame its exact kernel is the graph of
the field sign, with the actual graph complement specified
above. The same sign-extension construction therefore
supplies the ordinary anchors in both frames.
Lemma~\ref{lem:sylow-mixed-correction} combines them with
the odd-layer anchors while preserving the factor set,
central scalar and every mixed comparison function.
The marked local subgroup is proper, invariant and contains
the actual Sylow normalizer, as required in the stated
inductive formulation.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family-e6}]
Let $X$ be the universal covering group and fix a prime
$\ell$. We first take the usual simply connected cover
$E_{6,\mathrm{sc}}^\epsilon(q)$. In defining characteristic,
Section~\ref{sec:E6-defining} uses the center-preserving
pair of \cite[Section 7.9]{GMdraft} and
\cite[Theorem 1.3]{RuhstorferDefining}.
The root-coordinate calculation supplies the common
centralizer trace required by
Proposition~\ref{prop:defining-common-trace}. Thus its
ordinary block relations and mixed comparisons hold on
the same pair. The Steinberg block has defect zero.

Suppose $\ell\nmid q$, and let $s$ be the semisimple
$\ell'$-head of a block $B$. If its full centralizer lies
in a proper Levi, Proposition~\ref{prop:E6-proper-Levi} applies.
The derived factors are of type $A$ or $D$, whose strong
systems have already been established. Their actual-derived
assembly retains the central character and rational-isogeny
cosets. The global and local whole-block arrows give
$\Omega_B=R_D\Phi_cR^{-1}$ at the same actual defect $D$.
The generic case and the two central-line boundaries are
all included. The split boundaries use the normalized
opposite-radical operators, and the twisted boundaries
use the odd Euler model followed by the compatible
whole-center Norm root. The selected ordinary corner and
its Brauer residue are the same ones used in the mixed
comparison. Hence the source upper-block relations pass
through both arrows for every inverse-factor coefficient.

The remaining geometric heads are the identity, the
involution of type $A_5A_1$, the order-three types
$A_2^3$ and $D_4T_2$, and the order-six type $A_1^4T_2$,
see \cite[Section 10.5]{Feitdraft} and
\cite{BonnafeQuasiIsolatedElements}.
Only the heads of order prime to both $\ell$ and the
defining characteristic occur. The rational forms and
block divisions are those retained in
Sections~\ref{sec:E6-isolated-three}--\ref{sec:E6-unipotent-good}.
We use these block divisions, rather than treating
individual ordinary cuspidal rows as separate blocks.

At $\ell=3$, Lemma~\ref{lem:E6-family-three-assembly} supplies the nonidentity quasi-isolated and unipotent block comparisons on their actual source pairs, including the principal marked local subgroup and all ordinary coefficients.

At $\ell=2$, Section~\ref{sec:E6-two} treats all three
possible heads. The identity head gives the principal
Harish--Chandra pair and the defect-zero identities.
The $A_2^3$ head uses its three-arm and extension-field
sources, with the actual finite central gluing and the
same height-zero multiplicity spaces on both sides.
The $D_4T_2$ head uses its three rational forms, namely the split
source, the graph-stable twisted source and the
three-sector source. Their graph and field operators are
normalized in that order, with the common Brauer residue
fixing the odd Norm root. Thus the global and local
ordinary models retain the same mixed comparison and
the actual power return. The block correspondence is
on the entire height-zero set, including nonzero colours.

For $\ell\ge5$ and a nonidentity quasi-isolated head,
Section~\ref{sec:E6-isolated-good} supplies the source
systems. The order-six head is treated through its
order-three $D_4$ parent, retaining the involution colour
and the same primitive block. The involution head uses
its $A_5A_1$ source. For $A_2^3$, the paired source and
torus constructions preserve the component-three
sectors, their actual return operators and the joint
ordinary--Galois stabilizers. The positive Dade field
layers use the same canonical-column and Brauer-pair
comparison. The opposite forms retain their separate
source embeddings. The resulting correction lines act
on the existing relative model, so they preserve its
common factor and mixed functions.

For the identity head, Section~\ref{sec:E6-unipotent-good}
exhausts the unipotent block families. Cyclic Sylow periods
use the rooted cyclic correspondence. The two additional
cyclic $C_3$ sources use the same Levi extension on their
global and local arrows. The abelian principal blocks
at periods one, two, three, four and six use the marked
correspondences of \cite[Section 7.9]{GMdraft}.
Their ordinary anchors are the Harish--Chandra principal
covers, the Gaussian or cubic-value extensions, and the
pure-field principal extensions specified above.
The actual quotient exponent bounds permit
Lemma~\ref{lem:remaining-exponent-correction} to extend
the remaining Dade line without changing the mixed
comparison. The two nonprincipal period-three sources
retain their distinct twisted field--graph returns.

The only remaining nonabelian unipotent defect occurs
at $\ell=5$ with $q\equiv\epsilon\pmod5$ and belongs to
the principal block. Its actual normalizer is the
wreath-product and affine model constructed in
Section~\ref{sec:E6-unipotent-good}, with Weyl quotient
$(C_5\rtimes C_4)\times C_2$. For nonzero colours, the
proper classical centralizer uses its established source
pair. For zero colour, the marked Weyl correspondence
uses \cite[Theorem 3.4]{NavarroGalois2004}.
These maps agree with the normalizer fusion and give a
bijection on the whole height-zero set. On the split
pure-field kernel, the ordinary Harish--Chandra
construction supplies the principal-block anchor. Its
remaining outer quotient has exponent dividing four.
Lemma~\ref{lem:E6-five-principal-field-anchor} identifies
that split anchor on the same relative model, including the
nonmaximal toral Brauer pair and the common normalization of
the nonzero colors. In the twisted form the full outer two-layer already
has that exponent bound. The common correction, together
with the odd and five-layer anchors, gives all ordinary
intermediate block identities on this same pair.

For the exceptional multiplier of ${}^2E_6(2)$, use
Section~\ref{sec:E6-exceptional}. Its central-character
orbits separate the full-defect blocks, the two
quaternionic blocks, the elementary-abelian small-defect
blocks and the cyclic blocks. The actual $S_3$ outer
action is retained through its $C_3$ and $C_2$ layers.
For the final branched cyclic trees, the exceptional-
difference induction identity synchronizes the global
and local quotient twists. Thus the ordinary and mixed
comparisons belong to the same pairing on every central
fibre, including the fibres moved by outer automorphisms.

The classifications above exhaust every block. For a
central radical subgroup use the identity, and for a
radical subgroup occurring in no block the exact-defect
sets are empty on both sides. The constructed pairs
preserve their common central kernel and descend through
it with the actual defect normalizer. Finally,
Lemma~\ref{lem:sylow-mixed-correction} and the block
Butterfly transport of \cite[Lemma 1.10]{ChenReduction}
give the full implementing groups and every common
inverse-factor coefficient. This is the inductive
Alperin--McKay--Navarro condition for both forms.
\end{proof}

\chapter{Groups of type \texorpdfstring{$E_7$}{E7}}

\begin{theorem}\label{thm:family-e7}
Let $S$ be a finite simple group of type $E_7$, and let $p$ be any prime.
Then $S$ satisfies the inductive Alperin--McKay--Navarro
condition at $p$.
\end{theorem}
\section{Blocks in defining characteristic}\label{sec:e7-defining}
\begin{proposition}\label{prop:E7-defining-trace-construction}
Let $X=E_{7,\mathrm{sc}}(q)$ with $q=p^f$. The defining-characteristic pair satisfies the common centralizer trace criterion on every central fibre and retains that relation on the corresponding central quotients. Hence its ordinary intermediate-block identities hold with the original mixed comparison.
\end{proposition}
\begin{proof}
Let $X=E_{7,\mathrm{sc}}(q)$, where $q=p^f$, and let $P\in\operatorname{Syl}_p(X)$ with $B=N_X(P)$. The usual finite center is trivial for $p=2$ and has order $2$ for odd $p$. The frame of \cite[Sections 11.1--11.2]{Feitdraft} has inner-diagonal and field action, with diagonal quotient $C_2$ when present and field period $f$. There is no graph direction. The defining-characteristic pair in \cite[Corollary 7.257]{GMdraft} uses \cite[Theorem 1.3]{RuhstorferDefining}, with \cite{JohanssonDefining} in the supplementary range. Retain its center-preserving correspondence, Borel endpoint $B$ and associated representations. The Steinberg block has defect zero. The other defining-characteristic blocks have full defect and are indexed by the central characters, which also label the local positive-defect blocks.

Let $x$ be a $p'$-actor centralizing $P$. Since $x$ preserves the Borel containing $P$, use an inner-diagonal representative $tu$ and field part $F_p^j$. The root-height quotient has seven independent $\mathbb F_q^+$ simple-root coordinates, and pointwise fixation gives $\alpha(t)a^{p^j}=a$ for every simple root $\alpha$ and every $a\in\mathbb F_q$. Taking $a=1$ gives $\alpha(t)=1$. The remaining equations give $f\mid j$. Thus the adjoint torus and field actions are trivial. The remaining unipotent image has both $p$-power and prime-to-$p$ order, so its action is trivial. This includes $q=2$ and uses the root-height quotient without identifying the full abelianization in bad characteristic.

For this same pair, the trace comparison has the common scalar $c$ on both sides at $x$, and $\bigl(\lvert X\rvert/\lvert B\rvert\bigr)=n_p(X)\equiv1\pmod p$. Apply Proposition~\ref{prop:defining-common-trace} with its stated upper-block hypotheses. The faithful central-two scalar remains $-1$ when appropriate, while the trivial fiber has scalar $1$. On the common central quotient the two group-order coefficients are divided by the same center-kernel order, so the trace relation persists. The Steinberg and empty exact-defect cases use the common identity and empty constructions.
\end{proof}

\section{Blocks in proper Levi subgroups}\label{sec:e7-proper-levi}
\begin{lemma}\label{lem:E7-proper-Levi-source-choice}
Let $B$ be an $\ell$-block of $E_{7,\mathrm{sc}}(q)$, with $\ell\nmid q$, whose full dual centralizer $C_{G^*}(s)$ lies in a proper Levi. Then $L^*=C_{G^*}(Z(C_{G^*}(s))^\circ)$ is a common proper Levi for every series in $B$. Its global and Brauer-local arrows define $\Omega_B=R_D\Phi_cR^{-1}$ on the same actual defect group, and the reduced source actors preserve a Levi parabolic.
\end{lemma}
\begin{proof}
Let $\ell\ne p$ and let $B$ be an $\ell$-block of $X=E_{7,\mathrm{sc}}(q)$ with semisimple $\ell'$-parameter $s$. Suppose the full dual centralizer $C=C_{G^*}(s)$ is contained in a proper Levi, $C$ need not be connected. Put $A_s=Z(C)^\circ$ and $L^*=C_{G^*}(A_s)$. The full containment makes $A_s$ nontrivial, so $L^*$ is proper and contains $C$. If an $\ell$-element $u$ commutes with $s$, the coprime-order factors $s$ and $u$ are powers of $su$. Therefore $C_{G^*}(su)\subseteq C\subseteq L^*$. The whole-series complex uses this one marked Levi throughout $B$, rational conjugacy, field action and coprime powers of $s$ transport the choice.

Let $L$ be dual to $L^*$, put $J=L^F$ and fix the source block $c$, its actual defect group $D$ and the corresponding Brauer pair. The integral complex of \cite[Theorem A]{RuhstorferJordan} gives the global map $R$ and, from the Brauer corner of that same complex, the local map $R_D$. The derived source factors have type $A$, $D$ or $E_6$, with their rational twists, central intersections and finite-point cokernels retained. Denote the corresponding source map by $\Phi_c$. The correspondence for $B$ is $\Omega_B=R_D\circ\Phi_c\circ R^{-1}$. Here $D$ is the selected block defect and is not assumed to be Sylow in $J$.

There is no ambient graph automorphism of $E_7$. In a regular embedding $X\le\widetilde X$, the lifted Levi supplies an actual representative for the diagonal quotient. Remove that representative from a degree-zero actor preserving $c$. A remaining normalizer coset preserving $c$ also preserves its semisimple rational series. Under the full-centralizer containment, the kernel argument of \cite[Proposition 7.2]{GMdraft} gives the trivial relative coset. Hence the remaining source action and implementing center preserve a chosen Levi parabolic. A source $E_6$ factor may still have its own graph or twisted field return, which remains in $\Phi_c$.
\end{proof}

\begin{lemma}\label{lem:e7-proper-levi-transfer}
For the preceding full-centralizer containment, the global and
local Morita arrows transport the same source relation
$\Phi_c$ to $\Omega_B=R_D\Phi_cR^{-1}$.
The transport preserves the full mixed comparison and the
ordinary block relation at every intermediate group, including
field layers whose order is divisible by $\ell$.
\end{lemma}
\begin{proof}
Use the whole integral $\ell$-series idempotent $\varepsilon_s^J$
in the Deligne--Lusztig complex, and then cut by $c$.
The full containment of $C_{G^*}(s)$ gives the splendid Rickard
complex with concentrated, $\mathcal O$-free Morita cohomology
by \cite{BonnafeDatRouquierII,RuhstorferJordan}.
The corresponding maximal Brauer pairs have the same actual
$D$. For every $\ell$-element $u$ commuting with $s$, the
inclusion $C_{G^*}(su)\leq L^*$ proved above allows the same
geometric comparison on the entire block.
The individual characteristic-zero projectors are used only to
extract character components. The integral complex retains
$\varepsilon_s^J$ and the primitive block $c$.

Fix a source character $\beta$ and put
$\chi=R\beta$, $\eta=\Phi_c\beta$, and $\psi=R_D\eta$.
In its finite ordinary implementing group write
$\mathcal A=X\mathcal B$, $X\cap\mathcal B=J$.
Let $\mathcal B_1$ be the kernel of field degree and let
$\mathcal B/\mathcal B_1=\langle a\mathcal B_1\rangle$ have
order $m$. Source defect conjugacy gives
$\mathcal B=J N_{\mathcal B}(D)$, so choose $a$ to normalize
$D$ and retain $s_0=a^m\in\mathcal B_1$.
The degree-zero argument above puts $\mathcal B_1$ in source
inner actors and the implementing centre. Choose its algebraic
lifts $K_b$ preserving a parabolic radical $U$ with Levi $L$.
The positive Steinberg lift in \cite[Section 4]{Feitdraft}
satisfies $\varphi^m=K_{s_0}F$ and
$\varphi K_b=K_{aba^{-1}}\varphi$.

On $\mathbf G^m$ define
\[
 \tau(x_0,\ldots,x_{m-1})
 =(x_1,\ldots,x_{m-1},K_{s_0}(x_0)),
 \;\widehat F=\tau^{-1}\operatorname{diag}(\varphi).
\]
Then $\tau^m=\operatorname{diag}(K_{s_0})$ and
$\widehat F^m=\operatorname{diag}(F)$.
The map $x\mapsto(x,\varphi x,\ldots,\varphi^{m-1}x)$
identifies the finite fixed groups with $X$ and $J$.
For $b\in\mathcal B_1$, the coordinate action is
$D(b)_j=K_{a^jba^{-j}}$, and $D(a)=\tau$.
These are algebraic morphisms satisfying the actual finite
relations. The wrapped coordinate retains $a^m=s_0$.
They preserve the product radical and give a genuine action of
$(X\times J^{\mathrm{opp}})\Delta\mathcal B$ on the product
variety. This construction uses no averaging over $m$.

The transported dual parameter in the product group has its
full centralizer inside the product Levi.
The same Rickard and Morita theorem applies to its whole-series
complex. Coordinate projection and the comparison of parabolics
in \cite[Proposition 7.2 and Section 7.168]{GMdraft} identify
its character map with $R$ on every series $su$.
Its concentrated Morita cohomology carries the genuine
$\mathcal B$-action just constructed, so the ordinary extension
comes from that action and retains its return words.

For a simultaneous ordinary and Galois return $(z,\sigma)$,
put $h_j=a^jza^{-j}z^{-1}\in\mathcal B_1$ and use the
coordinate maps $Z_j=K_{h_j}Z$ of the same cyclic-product
construction. Their adjacent and wrapped relations retain
$s_0$. They transport the radical to the corresponding
$z$-radical. The equivariant parabolic comparison of
\cite[Section 7.168]{GMdraft} identifies these transported
cohomology spaces with their actual finite actions.
The unprojected compact-support Euler character is integer-valued,
$\sigma$ transports its whole block idempotent naturally.
The $\chi\boxtimes\beta^\vee$ component has multiplicity one
by Morita equivalence. Its common Hom space therefore supplies
associated models with the same factor and mixed comparison,
as in \cite[Section 2]{GMdraft}.
This includes returns moving $s$, $u$, or the central character.

For the local arrow, form the restriction-of-scalars subgroup
$D_{\mathrm{res}}=D\times\varphi D\times\cdots\times
\varphi^{m-1}D$. Its fixed subgroup is
\(\widehat D=
 \{(d,\varphi d,\ldots,\varphi^{m-1}d)\mid d\in D\}\cong D.\)
Thus the finite defect has order $|D|$.
Each coordinate projection is onto the corresponding copy of
$D$, so the unipotent fixed groups for $D_{\mathrm{res}}$
and $\widehat D$ agree. Coordinate projection identifies the
finite normalizers with $N_X(D)$ and $N_J(D)$.
The normalizer geometry of
\cite[Theorem 5.2 and Corollary 5.4]{RuhstorferJordan}
identifies the specified Brauer corner of the product complex,
followed by normalizer induction, with the reduction of its
integral local geometric complex.
Its cohomology is the local Morita module for $R_D$.
The operators $D(b)$, $\tau$, and $Z_j$ preserve or transport
these fixed-point constructions with the same return words.
Its Euler character and multiplicity-one Hom consequently give
the local comparison on the same source frame.
Composing the two arrows with the source models for
$\beta\leftrightarrow\eta$ cancels their common middle cochains.

We identify the ordinary covering blocks for these
particular models. Induce the product complex and its genuine
Morita cohomology to an ordinary upper layer.
The latter gives the upper Morita functor by the one-term
clause of \cite[Theorem 1.7]{RuhstorferJordan}, even when the
index is divisible by $\ell$.
Restriction of the induced complex to the base is a finite
sum of one-sided twists. The Rickard inverse and the Morita
inverse give the same centre action on their Hom spaces,
by \eqref{eq:D-Rickard-Morita-Hom-detection}.
Hence an unmatched upper-block projector, which is zero on
Morita cohomology, is null-homotopic over the base.
Apply the Brauer functor to this homotopy in the original
permutation complex. It remains null-homotopic on the
$\Delta\widehat D$ corner, before taking local cohomology.
The unmatched local block corner is therefore zero.
Local Morita nonvanishing and Harris--Kn\"orr uniqueness identify
the matched corner with the same upper block partner.
This is the block square of
\cite[Lemma 1.20 and Remark 1.21]{RuhstorferJordan}.

Apply this square after restricting the same action to each
ordinary intermediate group. Tensor the source pair with the
same inverse-factor module on both arrows.
Morita transport preserves that module, and the square
transports its source block identity to the final pair.
There is no division by its degree.
The mixed comparison was obtained from these same cohomology
actions, so the ordinary and mixed conclusions belong to one
pair. The full implementing centralizer acts trivially on the
diagonal geometry and retains the source scalar.
Finally, for the common central kernel $W$, its $\ell$-part
lies in $D$ and its $\ell'$-part leaves $D$ as the unique
Sylow $\ell$-subgroup of $DW$.
The normalizer therefore descends exactly to $N_X(D)/W$.
Perfectness of $X$ makes an action trivial modulo $W$ trivial
on $X$, so the full centralizer scalar also descends.
\end{proof}

\section{Sources with two components}\label{sec:e7-two-component}
Let $q=p^f$ and $\ell\ne p$ be odd, and let $s$ be an
$\ell'$-parameter in one of the three nonisolated quasi-isolated
classes below. Set $A=Z(C_{G^*}^\circ(s))^\circ$ and
$L^*=C_{G^*}(A)$.
The order-six class requires $p,\ell\ne2,3$. The first two
classes also allow $\ell=3$.

\begin{lemma}\label{lem:e7-component-parent}
The parent Levi $L^*$ and the actual source groups $J\unlhd K$
have the following forms, namely
\[
 \begin{array}{c|c|c|c}
 |s|&C^\circ_{G^*}(s)&[L^*,L^*]&K/J\\\hline
 2&E_6T_1&E_6&C_2\\
 4&D_4A_1^2T_1&D_6&C_2\\
 6&A_2^3T_1&E_6&C_2
 \end{array}
\]
For each block $B$ in this series, the BDR equivalence has a
source block $c$ of $K$ with the same actual defect group
$D\leq J$. The parameter and the finite central fibres of this
source are retained in the $E_6$ or $D_6$ construction.
\end{lemma}
\begin{proof}
Use the Bourbaki cocharacter lattice and the central directions
of \cite[Propositions 11.20--11.22]{Feitdraft}.
For the order-two class, the direction $2\omega_7^\vee$
has zero-root subsystem $E_6$.
For the order-four class, the direction is
$t=\omega_1^\vee-\omega_6^\vee
=(0,-1,-1,-2,-2,-2,-1)$ in the simple-coroot basis.
It has squared length $2$ and belongs to the $E_7$ root lattice,
so it is a root. Its perpendicular root subsystem is $D_6$.
For the order-six class the direction is
$v=2(\omega_3^\vee-\omega_5^\vee)
=(0,-1,0,-2,-3,-2,-1)$, of squared length $6$.
The vector $v/2$ lies in the nontrivial weight-lattice coset,
has squared length $3/2$, and is in the minuscule
$\omega_7^\vee$ orbit. Its zero-root subsystem is $E_6$.
This proves the parent column. In the last two rows it is
strictly larger than the connected centralizer's derived group.
The central torus defining $L^*$ is intrinsic, so this choice
is transported by rational conjugacy, field action, and
coprime powers of $s$.

The component group of each centralizer is $C_2$ and its
Frobenius action is trivial. In the construction of
\cite[Section 7.A]{BonnafeDatRouquierII}, take
$N^*=L^*C_{G^*}(s)^F$ and its dual normalizer source $K$.
Its connected Levi subgroup has finite points $J=L^F$,
and $K/J=C_2$.
A representative is retained with its actual square. For example
the longest representative in the $E_6T_1$ row has square $z$.
Thus this is an assertion about the quotient and does not impose
a split extension on the faithful central fibre.

The equivalence in
\cite[Theorems 1.1 and 7.7]{BonnafeDatRouquierII} uses the
whole integral series idempotent. Its primitive block corners
match $B$ with $c$, preserve maximal Brauer pairs, and have
concentrated Morita cohomology.
Their common defect can be chosen in $J$ because $K/J$ has
order two and $\ell$ is odd. It is the block defect, with no
Sylow condition on $J$.
The order-two row admits the linear source twist of
\cite[Example 7.9]{BonnafeDatRouquierII}.
The other rows use the whole block of the parent $E_6$ or $D_6$
group with its noncentral parameter, rather than a single
Jordan label of $A_2^3$ or $D_4A_1^2$.
The central isogeny, its finite-point cokernel, and the
intersection of the torus with the derived group are those
of this parent. Clifford--Fong transport across the actual
$K/J$ then gives the source endpoint $N_K(D)$.
\end{proof}

Fix the right-$K$ extension of this complex together with its
Brauer image. Its global and local character maps are $R,R_D$,
and the source correspondence is $\Phi_c$.
Use $\Omega_B=R_D\Phi_cR^{-1}$ throughout.
Changing the right-$K$ extension may interchange its two
component labels, so the same choice is used on both arrows.

\begin{lemma}\label{lem:e7-component-field-root}
For these three rational frames and every field
$\ell$-power $m\mid f$, the positive field lift can be chosen
with $\psi^m=F$.
On an actual source inertia coset the corrected lift $a=l\psi$
retains its norm return, and the product construction has finite
defect $\widehat D\cong D$ and a genuine action of that
field layer on the chosen source corner.
\end{lemma}
\begin{proof}
The longest Weyl element is $w_0=-1$.
The extended-diagram reflection $w$ interchanges
$\{0,7\}$, $\{1,6\}$, and $\{3,5\}$ and fixes $2,4$.
For the first two rows, the rational marks are represented
by $1,n_0,n_w,n_wn_0$.
For the last row use $w$ and
$u=w_0(E_7)w_0(A_2^3)$.
The element $w$ preserves the positive roots of $A_2^3$,
so it commutes with their longest element. Hence
$u^2=w^2=1$ and $uw=wu$.
These specified Weyl actors generate a two-group, and their
Tits kernel is a two-group as well. Their chosen finite lift
$\Gamma$ is consequently a two-group. This concerns the
rational-frame actors, not the full Weyl groups of the parents.

Write $F=\rho\varphi^f$ with $\rho\in\Gamma$ and
$\varphi=F_p$. The pinned prime-field morphism fixes the
chosen Tits generators. If $e_0=\exp\Gamma$, choose an integer
$j$ with $jm\equiv1\pmod{e_0}$ and put
$\psi=\rho^j\varphi^{f/m}$.
Since $m$ is odd and $e_0$ is a power of two,
$\psi^m=\rho^{jm}\varphi^f=F$.
A negative $j$ is an exponent in the finite group $\Gamma$.
No inverse Frobenius morphism is introduced.
A central twist of a regular semisimple lift is retained as
its actual source quotient line.

If the source inertia requires $a=l\psi$, then its $m$th
power has inner return
$l\psi(l)\cdots\psi^{m-1}(l)$ followed by $F$.
Use this word in the last coordinate of the cyclic-product
operator. The adjacent and wrapped relations of
Lemma~\ref{lem:e7-proper-levi-transfer} then give the genuine
field-layer action without dividing by $m$ or choosing a
root of that norm. Its fixed finite defect is
$\widehat D=\{(d,\psi d,\ldots,\psi^{m-1}d)\mid d\in D\}$,
identified with $D$ by the first coordinate.
Finally, the source orbit under $K/J$ has length at most two.
An odd $\ell$-group acts trivially on that orbit, so the same
$D$-adapted Fong corner is retained for this entire layer.
\end{proof}

\begin{lemma}
\label{lem:e7-component-coprime-normalization}
Let $Q$ be the effective quotient remaining after the strict
$\ell$-primary field action of
Lemma~\ref{lem:e7-component-field-root}. On the fixed regular
Morita sectors, let $R$ be the commutative endomorphism ring and
let $U_g$ be the geometric comparison for $g\in Q$, with the
source multiplication word retained. Write its central factor
as $c(g,h)=\alpha(g,h)c_U(g,h)$, where $\alpha$ is the
Teichm\"uller lift of the residual factor. There is a canonical
principal-unit correction removing $c_U$. This correction
commutes with coefficient transport and with the Brauer images
of these same comparison maps.
\end{lemma}
\begin{proof}
The strict field subgroup has already been installed on the
whole complex, including its actual return. Thus $U_g$ is taken
between sectors carrying this specified subgroup action. Its
multiplication discrepancy commutes with that action and with
the two endpoint groups. Work in the corresponding commutative
sector ring $R$, retaining all factors if an actor permutes
them. We do not identify the unrestricted endomorphism algebra
obtained by forgetting the right-$K$ action with a block center.
On a fixed component, the residue of $c(g,h)$ is a scalar.
Multiplicativity of Teichm\"uller lifting makes $\alpha$ a
cocycle, transported to the corresponding scalar on a moving
component. Consequently $c_U$ is a cocycle with values in
$1+\operatorname{rad}R$.

Put $n=|Q|$. Since $\ell\nmid n$, the map $u\mapsto u^n$ is an
automorphism of $1+\operatorname{rad}R$. Indeed, the polynomial
$X^n-v$ has derivative $n$ at the residue-one root for each
$v\in1+\operatorname{rad}R$, and Hensel lifting gives a unique
root there. Define $B(g)=\prod_{x\in Q}c_U(g,x)$ and
$b(g)=B(g)^{1/n}$ in this branch. The cocycle identity gives
$c_U(g,h)c_U(gh,x)=g(c_U(h,x))c_U(g,hx)$. Multiplication over
$x\in Q$, followed by the substitution $x\mapsto hx$, yields
\(c_U(g,h)^n B(gh)=g(B(h))B(g).\)
Uniqueness of the residue-one root therefore gives
$c_U(g,h)=b(g)g(b(h))b(gh)^{-1}$. Hence the operators
$V_g=b(g)^{-1}U_g$ have factor $\alpha$. The formula does not
require $Q$ to be abelian. It is applied only to the finite
$\ell'$-quotient. The field-$\ell$ subgroup is not averaged.
The source return words are unchanged because all correcting
units lie in the commutant of the specified internal action.

Consider a coefficient or ordinary transport $y$ to another
sector. It sends the cocycle to the cocycle of that sector and
permutes the indexing set $Q$ by the corresponding group
isomorphism. It therefore sends $B(g)$ to $B_y(g^y)$.
Continuity and uniqueness of the root imply
$y(b(g))=b_y(g^y)$. The same argument works in the residue
algebra of a selected Brauer corner. The image of $b(g)$ is the
unique residue-one $n$-th root of the image of $B(g)$.
Thus whenever the raw local maps are the Brauer images of the
global maps, their normalized maps also have matching images.
This conclusion uses the maps on the whole complex, before
passing to ordinary constituents.
\end{proof}

\begin{lemma}
\label{lem:e7-component-geometric-coefficients}
On the whole series complex used above, coefficient change
commutes with the raw parabolic comparisons and their actual
Brauer restrictions. After the correction in
Lemma~\ref{lem:e7-component-coprime-normalization}, these
comparisons still have matching residues. If the specified
right-$K$ extension and its geometric local lift give the same
strict field comparison, equality of these residues determines
the remaining mixed comparison on $Q$.
\end{lemma}
\begin{proof}
Begin with the constant-coefficient Rickard--Rouquier complex
of the Deligne--Lusztig variety. Coefficient change acts on its
coefficients and leaves its geometric maps unchanged. The
whole-series idempotent is then transported from $e_s$ to
$e_{s^\sigma}$. No projector onto an individual ordinary
character is used. In the parabolic comparison of
\cite[Theorem 2.27]{RuhstorferJordan}, the maps are the natural
inclusion, projection and shift maps. Write a comparison as
$\Theta=\psi_2\operatorname{sh}^*\psi_1^{-1}$, where each
$\psi_i$ is the appropriate composite of the inclusion and
projection maps. Coefficient change commutes with each map,
and hence with its inverse whenever that map is invertible.
It follows that $\sigma\Theta_s=\Theta_{s^\sigma}\sigma$.
The same identity holds for a product of these comparisons
and for the wrapped cyclic action of
Lemma~\ref{lem:e7-component-field-root}.

The Brauer construction on this complex is the complex of the
fixed-point variety, by \cite[Lemma 2.9]{RuhstorferJordan} and
\cite[Proposition 3.4(e)]{BonnafeDatRouquierII}. This
identification is natural for the geometric maps under
consideration. Thus it carries the preceding coefficient
identity to the selected fixed-point corner. When an actor
normalizes $D$ but has a nontrivial right-endpoint action, use
its paired diagonal action before applying
$\operatorname{Br}_{\Delta D}$. In particular, for an actual
representative $n_D\in N_K(D)$ of the component, the paired
operator has square equal to the diagonal action of
$t_D=n_D^2$. The local right operator is obtained only after
removing its left $n_D$ action. Therefore both the local
comparison and its actual square retain $t_D$, a right action
alone is not substituted for a map normalizing $\Delta D$.

The regular right-$K$ extension is fixed together with this
local image. Its two possible component labels cannot be
selected independently at the two endpoints. If an involutory
parabolic comparison is normalized by a central square root,
the root is taken in the fixed ring for the prescribed regular
and proper actions, as in
\eqref{eq:D-Q-deltazero-relative-center} and
\eqref{eq:D-Q-deltazero-raw-norm}. The global root and the
local root are selected with the same residue. Their squares
are the two images of the same composite chain map, so Hensel
uniqueness identifies their Brauer images. Since $\ell$ is
odd, the possible additional signs are detected by reduction
and are equal. If the local component quotient is trivial,
use the actual $D$-adapted Fong corner instead. No local
representative $n_D$ is introduced in that case.

Next apply
Lemma~\ref{lem:e7-component-coprime-normalization} to the
remaining $Q$-operators. Products, Teichm\"uller lifting and
the residue-one roots all commute with the selected Brauer
maps and coefficient transport. Thus the corrected operators
have matching residue comparisons. Tensor with the same
source associated representations for $\Phi_c$. Their factor
and comparison functions are common at the two endpoints,
and the strict field comparison is retained by the chosen
local lift. For a mixed stabilizer element $y$, divide the
global and local comparison functions after these common
factors have been removed. The quotient $r_y$ is a linear
character of the remaining ordinary inertia quotient in $Q$.
Its coboundary is one because both representations have the
same factor. Hence every value of $r_y$ has order prime to
$\ell$. The matching residues give $\overline{r_y}=1$.
Reduction is injective on roots of unity of order prime to
$\ell$, and consequently $r_y=1$. No reduction argument has
been applied to a possible $\ell$-power phase on the strict
field subgroup.
\end{proof}

\begin{lemma}\label{lem:E7-component-upper-square}
In the nonisolated two-component source construction of Lemma~\ref{lem:e7-component-geometric-coefficients}, the Morita and Brauer-local arrows preserve the ordinary upper-block square. The same square transports all intermediate groups and inverse-factor coefficients, including the first two source rows at $\ell=3$.
\end{lemma}
\begin{proof}
For the ordinary upper-block comparison, let $\mathcal M=H^d(\mathcal C)$ be the $\mathcal O$-free Morita bimodule. The Rickard inverse of $\mathcal C$ and the Morita inverse of $\mathcal M$ identify their respective bimodule endomorphism rings with the same source center. Thus the cohomology detection in \eqref{eq:D-Rickard-Morita-Hom-detection} applies to the specified base twists. An upper-block projector onto a mismatched component acts as $0$ on the induced Morita cohomology, so its restriction to the finite sum of base twists is null-homotopic. Apply $\operatorname{Br}_{\Delta D}$ to that homotopy before taking local cohomology. The local geometric lift and same-$D$ Morita equivalence of Lemma~\ref{lem:e7-component-geometric-coefficients} identify the Brauer-local cohomology with its corresponding local block cut. Thus the mismatched local corner is zero, while the matched corner is nonzero. Harris--Kn\"orr uniqueness then gives the common upper-block square. Compare \cite[Lemma 1.20 and Remark 1.21]{RuhstorferJordan}.

The source system $\Phi_c$ carries the ordinary intermediate-block relations and inverse-factor coefficients through this same square. The strict field-$\ell$ action is retained, while the remaining selected corner is taken only over $Q$. The geometric naturality and local lift in Lemma~\ref{lem:e7-component-geometric-coefficients}, together with the preceding construction of $\Phi_c$, give this same square for the first two rows also at $\ell=3$. It does not cover the isolated $A_1D_6$, $A_7$, $A_5A_2$ or $A_3^2A_1$ sources.
\end{proof}

\section{The case of the prime two}\label{sec:e7-unipotent-two}
Let $q$ be odd, $X=E_{7,\mathrm{sc}}(q)$ and $z$ generate its center. We first use the actual quotient $S=X/\langle z\rangle$, then return to the specified central fiber. The unipotent principal and nonprincipal cases below use their own fixed local correspondences.

\begin{proposition}
\label{prop:e7-principal-two}
For every odd prime power $q$, the principal $2$-block of
$E_{7,\mathrm{sc}}(q)$ satisfies the inductive
Alperin--McKay--Navarro condition, with the principal-block
bijection of \cite[Theorem 4.8]{BroughRuhstorferMaxDefectTwo}.
\end{proposition}
\begin{proof}
Write $X=E_{7,\mathrm{sc}}(q)$, $S=X/\langle z\rangle$ and
$A=E_{7,\mathrm{ad}}(q)$. A height-zero character $\chi$ of
$B_0(X)$ has odd degree. Since $X$ is perfect, its determinant
is trivial. If the central involution $z$ acted as $-I$, this
determinant would take the value $-1$ on $z$, a contradiction.
Thus $z\in\ker\chi$. The corresponding local characters also
kill $z$ by \cite[Lemma 6.2]{BroughRuhstorferMaxDefectTwo}.
We first construct the pair on $S$ and then inflate it to $X$.

Choose $P\in\operatorname{Syl}_2(S)$ and
$\widetilde P\in\operatorname{Syl}_2(A)$ containing $P$ in the
same marked Sylow frame. The normalizer theorem and its
regular-embedding form in
\cite[Theorem 2.3 and Corollary 2.4]{BroughRuhstorferMaxDefectTwo}
put the odd complement of each relevant Sylow normalizer in
the marked torus, centralizing the Sylow subgroup. The longest
Weyl element of $E_7$ acts as $-1$ on this torus and has a
representative in the Sylow subgroup. It therefore both fixes
and inverts the odd complement. That complement is trivial,
so $N_S(P)=P$ and $N_A(P)=N_A(\widetilde P)=\widetilde P$.
The construction of
\cite[Theorems 4.8 and 6.4]{BroughRuhstorferMaxDefectTwo} now
gives a fixed equivariant strong-AM bijection
$\Irr_0(B_0(S))\xrightarrow{\kappa}\operatorname{Lin}(P)$,
including the ordinary block relations for this same map.

Every odd-degree character of $S$ is rational-valued by
\cite[Proposition 8.1]{SchaefferFryGaloisQMinusOne}.
The semisimple parameters relevant to these characters are
$1$ or involutions with connected centralizer of type
$A_1D_6$, by
\cite[Lemma 2.6 and proof of Proposition 3.4]{SchaefferFryGaloisQMinusOne}.
Their regular restrictions are irreducible. Hence the
diagonal automorphism fixes the characters in question.
For $\psi=\kappa(\chi)$ put
$Y=\operatorname{Aut}(S)_\chi$ and $H=N_Y(P)$.
In the marked field frame, $Y=A\langle d^k\rangle$ and
$H=\widetilde P\rtimes\langle d^k\rangle$, where $k\mid f$
and $q=p^f$. When $q\equiv1\pmod4$, $d$ is the pinned field
automorphism. When $q\equiv-1\pmod4$, $f$ is odd and we use
the adjoint image $v$ of the longest representative. In the
$vF$ frame, $\varphi^f=\operatorname{Int}(v)^{-1}$ and
$v^2=1$, so $d=\operatorname{Int}(v)\varphi$ satisfies
$d^f=1$. Its outer image has order $f$, proving that this is
the actual field complement. On the simply connected cover
the relation remains $n_0^2=z$.

We next normalize the global extension. Let $d_\chi=\chi(1)$
and choose $\rho\in\mathcal H_2$ fixing all $2$-power roots
and squaring roots of odd order. An associated projective
representation on $Y$ has a Clifford class $[\alpha]$ on
$Y/S$. Taking determinants gives $[\alpha]^{d_\chi}=1$,
since $\det\chi=1$. Thus this class has odd order.
Rationality of $\chi$ gives $[\alpha]^\rho=[\alpha]$,
whereas $\rho$ squares the odd-order class. Therefore
$[\alpha]=1$, and $\chi$ has a genuine extension
$\theta\in\Irr(Y)$.

Write $\theta^\rho=\theta\beta$ with
$\beta\in\operatorname{Lin}(Y/S)$. The $2$-part of the
determinant identity gives $\beta_2^{d_\chi}=1$, because
$\rho$ fixes the $2$-part of $\det\theta$. Since $d_\chi$
is odd, $\beta_2=1$. It follows that
$\theta_1=\theta\beta^{-1}$ is $\rho$-fixed. Put
$\delta_2=(\det\theta_1)_2$ and choose $r$ with
$rd_\chi\equiv1\pmod{|\delta_2|}$. Then
$\widehat\chi=\theta_1\delta_2^{-r}$ is a $\rho$-fixed
extension with $(\det\widehat\chi)_2=1$.
Two such extensions differ by a quotient line $\nu$.
The $\rho$ condition kills its odd part, and the determinant
condition kills its $2$-part. The extension is consequently
unique. Any cyclotomic Galois automorphism commutes with
$\rho$ and preserves these two conditions, so
$\widehat\chi$ is rational-valued. This uniqueness also
makes the normalization natural under ordinary transport
and restriction to intermediate inertia groups.

We also need a rational local extension. First, all odd-degree
characters of $A$ are rational. Indeed, if
$\vartheta\in\Irr_{2'}(A)$, Clifford theory for $\bigl(\lvert A\rvert/\lvert S\rvert\bigr)=2$
makes $\vartheta|_S$ irreducible. Its Galois transforms are
therefore $\vartheta\nu_\sigma$ with
$\nu_\sigma\in\operatorname{Lin}(A/S)$. The determinant of
$\vartheta$ is trivial on the perfect group $S$, hence takes
values in $\{1,-1\}$. Since $\vartheta(1)$ is odd, equality
of determinants forces $\nu_\sigma=1$.

The prime-two McKay--Navarro theorem
\cite{RuhstorferSchaefferFryTwo} implies that every odd-degree
character of $N_A(\widetilde P)$ is fixed by $\mathcal H_2$.
Here is the consequence for an arbitrary
$\lambda\in\operatorname{Lin}(\widetilde P)$.
Its induction to $N_A(\widetilde P)$ has odd degree and has
an odd-degree constituent $\eta$. The constituents of
$\eta|_{\widetilde P}$ form a transitive orbit of odd size,
containing $\lambda$. A Galois automorphism fixing the
odd-order roots and acting on $2$-power roots induces a
$2$-power-order permutation of this orbit, commuting with
the normalizer action. The centralizer of a transitive
permutation group acts semiregularly, so its order divides
the odd orbit size. That permutation is therefore trivial.
Thus $\lambda$ is fixed by every Galois action on its
$2$-power roots, and $\lambda$ takes values in $\{1,-1\}$.
In particular $\widetilde P/\widetilde P'$ has exponent
at most two.

Return to the ordinary strong-AM systems for the fixed pair
$\chi,\psi$. The genuine extension $\widehat\chi$ allows
us to linearize both systems with the same cochain, then
align the global extension with $\widehat\chi$ by a common
quotient-line twist. These simultaneous operations retain
the ordinary block identities. The resulting local extension
$\psi_0$ restricts to a linear character
$\widetilde\psi$ of $\widetilde P$, and this character is
$\langle d^k\rangle$-invariant. Define
$\widehat\psi(ud^{ki})=\widetilde\psi(u)$ on the actual
semidirect product $H$. This is a genuine rational extension
of $\psi$. Thus $\widehat\chi$ and $\widehat\psi$ have
factor one, and their mixed comparison functions can both
be taken to be one. Ordinary returns are implemented by
conjugation in these same genuine representations.

We now prove the ordinary block identities after
this local normalization. Apply
Lemma~\ref{lem:common-dade-error} with $N=S$, $M=P$ and
$D=P$. Its base block condition is the principal Brauer
correspondence, and $C_Y(P)\leq N_Y(P)=H$.
Let $\tau$ be its canonical odd-order error line on
$Y[B_0(S)]/(S C_Y(S))$. The mixed invariance proved in that
lemma applies to the rational pair just constructed.
The element $\rho$ has trivial ordinary component and squares
the values of $\tau$. Hence $\tau^\rho=\tau^2=\tau$, which
forces $\tau=1$. Taking the trivial extension of this line
in Lemma~\ref{lem:common-dade-error} proves the ordinary
block relation for $\widehat\chi,\widehat\psi$ at every
intermediate group and for every inverse-factor coefficient.
In particular, this uses the integral class-sum products in
that lemma and does not divide by a coefficient degree.

Finally, the preimage of $P$ in $X$ is a Sylow $2$-subgroup,
and its full normalizer is the preimage of $N_S(P)$.
The quotient is by the central subgroup $\langle z\rangle$
contained in this defect group. Inflation of the paired
characters therefore preserves their blocks, their Brauer
correspondence and all the preceding identities. Their
central scalar is one on $z$, as established at the start.
Transport from the faithful action image to the required
ambient groups retains the common implementing-centralizer
scalar. This proves the stated inductive condition for the
same bijection $\kappa$.
\end{proof}

\begin{lemma}\label{lem:E7-nonprincipal-two-labels}
Let $X=E_{7,\mathrm{sc}}(q)$ with $q$ odd. Each of its two nonprincipal unipotent $2$-blocks has four height-zero labels $(j,\eta)$ with $j\in\{0,1\}$ and $\eta\in\{1,-1\}$, obtained from its $E_6^\epsilon\Phi_e$ source. The global and local labels have the same central scalar and retain the actual longest-element return.
\end{lemma}
\begin{proof}
\noindent The two nonprincipal unipotent blocks.
Let $\epsilon\in\{\pm1\}$ satisfy $q\equiv\epsilon\pmod4$. The two nonprincipal unipotent two-blocks have source Levi $L=E_6^\epsilon\Phi_e$ and the two conjugate cubic cuspidal source characters $\lambda$. The relative group is $C_2$, and $\lambda$ has central two-defect. For the actual maximal Brauer pair choose $P$ and
\[
 Q=Z(L)^F_2\mathrel{\operatorname{char}}P,\;
 C_X(Q)=L,\; K=N_X(L)=N_X(Q)\supseteq N_X(P).
\]
The marked local group $K$ is the permitted intermediate endpoint in the stated reduction. This selection also covers $v_2(q-\epsilon)=2$. The longest-element return $n_0^2=z$ is kept as a representation and Frobenius relation, without identifying $n_0$ with a defect generator.

For $\kappa_0=1$ and the specified central involution color $\kappa_1$, the height-zero local labels are
\(\psi_{j,\eta}=\Lambda(\lambda\kappa_j)\eta,
 \; j\in\{0,1\},\; \eta\in\{1,-1\}.\)
The corresponding global height-zero set has the same four labels. The zero-color constituents are distinguished by degree and the involution-color pair is transported by the actual diagonal action. All four kill $z$. This parametrizes the height-zero set. It does not reduce the whole block to four ordinary characters.

In the split frame, the source HC induction has relative rank one. With the actual source intertwiner, the unipotent pair has degree ratio $q^9$ and the normalized operator satisfies $(T_0-q^9)(T_0+1)=0$. The other pair has equal degrees and the characteristic-zero normalization satisfies $T_1^2=1$, retaining the common $\sqrt q$ and source return. These projectors identify the two ordinary constituents. They are not used as integral block idempotents.
\end{proof}

\begin{lemma}
\label{lem:e7-nonprincipal-two-nonsplit}
For $q\equiv-1\pmod4$, the four-label correspondence above
has a common mixed associated pair. The comparison transports
the full cubic source phase and the actual field norm for
every odd field degree.
\end{lemma}
\begin{proof}
Write $q=p^f$. Then $p\equiv-1\pmod4$ and $f$ is odd.
Take $F=\operatorname{Int}(n_0)F_q$ and
$F_0=\operatorname{Int}(n_0)F_p$ on the algebraic group.
The pinned representative is defined over the prime field
and $n_0^2=z$ is central, so $F_0^f=F$ as endomorphisms.
For every odd $m\mid f$, the same construction with
$F_{p^{f/m}}$ gives the required positive field root.
If the actual restoring actor is $lF_0$, its return is
$lF_0(l)\cdots F_0^{f-1}(l)$, and this word is retained in
the cyclic product construction.

Put $\mu_j=\lambda\kappa_j$ for $j=0,1$. The relative
rank-one character formula gives signed multiplicity
$m_\chi\in\{1,-1\}$ for each selected constituent $\chi$
of $R_L^X(\mu_j)$. At $j=0$ the two constituents are the
unipotent pair distinguished by degree. At $j=1$ the regular
Jordan parent restricts to the two constituents exchanged
by the diagonal automorphism. Their ordinary labels and
central kernels are those of
\cite[Lemma 13.3 and Proposition 13.4]{RuhstorferAMPrimeTwo}.
In particular, the multiplicity assertion is obtained from
this rank-one formula, not from a full-centralizer
containment assertion for the unipotent parameter.

On the product of $f$ copies of the algebraic group, use
cyclic permutation $\varrho$ and the Steinberg map
$\widehat F=\varrho^{-1}\operatorname{diag}(F_0)$.
The first-coordinate map identifies its fixed-point group
with $X$, and likewise identifies the source fixed-point
group with $L$. For an inner-restored field action the last
coordinate of $\varrho$ includes the actual norm word.
The product-variety construction of
\cite[Section 4.19]{Feitdraft} gives an integer-valued
Lefschetz virtual character $\Theta$ on the corresponding
finite action group. The ordered radicals
$U,F_0(U),\ldots,F_0^{f-1}(U)$ and the projection comparison
recover $R_L^X$ on restriction, as in
\cite[Sections 7.157 and 7.203]{GMdraft}.
Only this product construction is used here. The signed
multiplicities were determined separately in the preceding
paragraph.

Choose the same ordinary source extension
$\widehat\mu_j$ used on the local side and denote its
coefficient comparison by $u_\sigma$. Contraction of
$\Theta$ with this source extension gives a virtual
character $V$ of the ordinary field inertia group. On a
field coset it is the source inner product, with the dual
source action in the bimodule convention. Integer values
of $\Theta$ imply $V^\sigma=Vu_\sigma$ on a stable source
fiber. The identical formula with the target fiber applies
when the source moves. The same contraction commutes with
quotient-line twists and with the actual inner return.
No fixedness of $u_\sigma$ is required.

Fix an initial extension $\widehat\chi_0$ of $\chi$ to
its cyclic field inertia and write its virtual isotypic
part as $V_\chi=\widehat\chi_0\omega$, where $\omega$ is
a virtual character of the quotient with
$\omega(1)=m_\chi$. Set
$\widehat\chi=\widehat\chi_0(\det\omega)^{m_\chi}$.
The determinant of a virtual representation is the quotient
of the determinants of its positive and negative parts,
so this is an ordinary quotient-line twist of an extension.
If $\widehat\chi_0^\sigma=\widehat\chi_0\beta_\sigma$,
then $\omega^\sigma=\omega u_\sigma\beta_\sigma^{-1}$.
Taking determinants gives
\((\det\omega)^\sigma
   =\det\omega\,(u_\sigma\beta_\sigma^{-1})^{m_\chi}.\)
Since $m_\chi^2=1$, it follows that
$\widehat\chi^\sigma=\widehat\chi u_\sigma$.
This also proves independence of $\widehat\chi_0$. Replacing
it by $\widehat\chi_0\nu$ replaces $\omega$ by
$\omega\nu^{-1}$ and cancels the same line in the formula.
Twisting the source extension by $\nu$ instead changes
$\widehat\chi$ by $\nu$. Thus the construction transports
the entire source extension torsor, including its cubic
phase, rather than choosing an unrelated global extension.

The local extension uses $\widehat\mu_j$ with the same
relative sign $\eta$, and hence has the same comparison
$u_\sigma$. For $j=0$, the regular diagonal actor is
realized in the regular Levi and acts on both contraction
factors. For $j=1$, use the same diagonal transport to
define the second member of each pair. In this nonsplit
case the field degree is odd, so the effective ordinary
field--diagonal quotient is cyclic. The determinant
construction therefore applies on its actual source
extension, with the common internal return retained.

A coefficient automorphism stabilizing the cubic block has
odd-root exponent a power of $4$. The Gauss sign in
\cite[Sections 7.202--7.203]{GMdraft} is consequently one
on this stabilizer. The conductor of the relevant quadratic
factor $\sqrt{-q}$ is odd. Such an automorphism does not
exchange the two $j=1$ labels. A coefficient automorphism
exchanging the cubic blocks transports the whole source
construction to the other block. Finally, the Hom
contraction and its virtual determinant commute with these
ordinary and coefficient transports together. The source
intertwiner consequently implements the full mixed return,
not just the separate field and Galois actions. The
implementing centralizer acts through the same source
scalar at both endpoints. This gives the required common
mixed pair for all four labels.
\end{proof}

\begin{lemma}
\label{lem:e7-nonprincipal-two-odd-anchor}
For each of the two nonprincipal unipotent $2$-blocks above,
the four-label correspondence admits a mixed-fixed ordinary
correction preserving its source labels and central scalars.
The corrected associated pair satisfies the block identities
at every ordinary intermediate group and for every
inverse-factor coefficient.
\end{lemma}
\begin{proof}
Put $E=[L,L]^F$. The restriction $\lambda|_E$ has defect zero, namely
$\lambda$ has central $2$-defect in $L$, and the intersection
of the derived group with the connected central torus has odd
order. Fix its extension to the relevant normalizer and field
group, as by
\cite[Lemma 13.1]{RuhstorferAMPrimeTwo}, with its actual
central returns. A stable $\mathcal O$-lattice for this
extension identifies $\mathcal OE e_\lambda$ with the full
matrix algebra on the source lattice. The Fong map sends an
outer coset representative to its source extension matrix
tensored with its actual quotient representative. Because
those matrices form a genuine extension, this map respects
the quotient multiplication, including all return words.

In this map retain the finite torus $L/E$ and its
central-isogeny cosets before taking the idempotent for its
odd normal torus. In the selected component the remaining
$2$-group quotient $P_0$ has a specified cyclic subgroup
$T_0$ of index two, inherited from the torus. Write
$T_0=\langle r\rangle$ and choose $t\in P_0\setminus T_0$.
The relations on $t^2$ and $trt^{-1}$ are those of this
actual quotient. The two inversion-fixed torus labels are
$j=0,1$, and their two extensions give $\eta=1,-1$.
Thus all four height-zero labels belong to this same matrix
component, a characteristic-zero projector onto one of them
has not been used to define the block.

Let $A_o$ be the whole odd field subgroup in the ordinary
inertia quotient. Its action preserves $T_0$ because it
preserves $L$, and it is trivial on $P_0/T_0$. An automorphism
with these properties sends $r$ to $r^u$, with $u$ odd, and
$t$ to $r^v t$. Restriction to $T_0$ maps this automorphism
group into $\operatorname{Aut}(T_0)$, a $2$-group. Its kernel
is a subgroup of the $2$-group of substitutions $t\mapsto r^v t$.
Hence the full group of such automorphisms is a $2$-group.
Since $A_o$ has odd order, it acts trivially on $P_0$.
This uses the specified cyclic subgroup, and does not require
that subgroup to be characteristic under every automorphism
of $P_0$.

In the nonsplit case the positive field map is
$F_0=\operatorname{Int}(n_0)F_p$, with $F_0^f=F$ because
$f$ is odd and $n_0^2=z$ is central. An inner restorer changes
its return to the actual norm word, which is already
represented on the source lattice. After that matrix factor
is removed, the coprime extension by $A_o$ can be split in
the quotient. Its action on $P_0$ is the trivial action just
proved. Thus the selected odd-field crossed algebra is
\(\operatorname{Mat}_{\lambda(1)}(\mathcal O)
       \otimes_{\mathcal O}\mathcal O(P_0\times A_o).\)
This is an identification on the actual source fiber. If a
finite central cover was used to realize the actors, its
central-character quotient is taken with the same scalar
on both sides. No return in the source representation is
replaced by the identity.

The algebra $\mathcal OP_0$ has one block, whereas
$\mathcal OA_o$ has $|A_o|$ primitive blocks. Consequently
the displayed component has $|A_o|$ covering blocks, with
the quotient lines acting regularly on them. Since
$Q\mathrel{\operatorname{char}}P$ and $C_X(Q)=L$, every
normalizer of the chosen maximal Brauer pair lies in the
corresponding extension of $K=N_X(Q)$. The Harris--Kn\"orr
correspondence for that same pair transports these covers
to the global covers and commutes with quotient-line
multiplication. Equivalently, every odd field element belongs
to the Dade ramification quotient. This proves the required
inclusion from the whole crossed block and its Brauer pair.

Apply Lemma~\ref{lem:common-dade-error} to the already fixed
mixed pair. Here $N=X$, $M=K$ and the local ambient is the
normalizer of $Q$ in the chosen ordinary inertia group.
The base blocks have the same maximal Brauer pair, so
$b^X=B$. Moreover $C_Y(P)$ is contained in this local
ambient because $Q$ is characteristic in $P$.
After the full implementing centralizer is factored out,
the effective quotient $F$ is a subgroup of $C_2\times C_f$.
It is abelian, and the preceding paragraph gives
$F_{2'}\leq R$, where $R$ is the Dade quotient in that lemma.
For its canonical odd-order line $\tau$, define
$\delta=(\tau|_{F_{2'}})\circ\pi_{2'}$, where
$F\xrightarrow{\pi_{2'}} F_{2'}$ is the primary projection.
The line $\tau$ is trivial on the $2$-part of $R$, so
$\delta|_R=\tau$.

The primary projection is preserved by ordinary transport,
and mixed transport fixes $\tau$ by its canonical
construction. Hence $\delta$ is fixed by the full mixed
stabilizer. It kills the base group and the full implementing
centralizer. Lemma~\ref{lem:common-dade-error} therefore
applies to this particular $\delta$. Twisting the local
system preserves the original four labels, common factor,
central scalar and mixed comparisons, and supplies every
ordinary intermediate-block identity with arbitrary
inverse-factor coefficients. The class-sum argument there
also treats coefficients of even degree.
\end{proof}

\begin{remark}\label{rem:E7-A5A2-two-source-data}
\noindent The isolated $A_5A_2$ two-block.
Let $p\ge5$, $q$ be odd and let $s$ be the isolated order-three dual parameter. The whole block is the union of the series with commuting two-elements,
\(\mathcal E_2(X,s)=\bigcup_{t\in C_{G^*}(s)^F_2}\mathcal E(X,st),\)
with the specified block division. Its source is the principal unipotent two-block of the actual dual-root-datum group $H=G(s)$, twisted by the order-three line $\kappa_s$. The connected subsystem on the simply connected side has the central quotient
\((\mathrm{SL}_6\times\mathrm{SL}_3)/
 \{(aI_6,a^{-1}I_3)\mid a^3=1\}.\)
The $\mu_3$ fixed-point kernel and $H^1$ cokernel are retained in the finite source. This expression alone is not used to replace $H^F$ by a direct product. The ordinary series at $t=1$ does not exhaust the whole two-block.
\end{remark}

\begin{lemma}
\label{lem:e7-a5a2-two-local-source}
For the isolated order-three parameter $s$ above, a nontrivial
$2$-element $t\in C_{G^*}(s)^F$ for which $st$ is
quasi-isolated contributes no height-zero character to $B$.
There is a maximal $B$-Brauer pair $(P,b_P)$ with
$P\in\operatorname{Syl}_2(H)$ such that, for
$I=N_H(P)$ and $N=N_X(P)$, the local correspondence is
$R_P(\psi)=\operatorname{Ind}_I^N(\kappa_s\psi)$ from
$\Irr_0(B_0(I))$ onto the height-zero characters of the
Brauer correspondent of $B$.
\end{lemma}
\begin{proof}
Put $\eta=1$ for $q\equiv1\pmod3$ and $\eta=-1$
otherwise, and write $x=\eta q$,
$u=v_2(x-1)$ and $v=v_2(x+1)$. The quasi-isolated
classification in \cite[Section 11.4]{Feitdraft} shows that
$t\ne1$ can leave $st$ quasi-isolated only when $|t|=2$.
Then $st$ has order six, connected centralizer
$A_2^3T_1$, and component group of order two.
By \cite[Proposition 11.20 and Table 11.3]{Feitdraft}, the
two possible connected rational orders are
$|\mathrm{SL}_3^\eta(q)|^3(q-\eta)$ and
$|\mathrm{SL}_3(q^2)|\,|\mathrm{SL}_3^\eta(q)|(q+\eta)$.
Each full centralizer has twice this order.

For odd $i$, $v_2(x^i-1)=u$. For even $i$,
$v_2(x^i-1)=u+v+v_2(i)-1$. Consequently the valuations
of $|\mathrm{SL}_6^\eta(q)|$,
$|\mathrm{SL}_3^\eta(q)|$ and
$|\mathrm{SL}_3(q^2)|$ are respectively
$5u+3v+1$, $2u+v$ and $2u+2v+1$.
The finite kernel and fixed-point cokernel of the central
isogeny have equal orders, so the order of the actual
connected source has the same valuation as the product
of its two special-linear factors. Subtracting the two
full-centralizer valuations therefore gives respectively
$v$ and $3u-1$. Both are strictly positive, including
the smallest possible values of $u$ and $v$.

The Jordan degree formula and the height-zero identification
of \cite[Proposition 6.1 and Remark 6.3]{RuhstorferAMPrimeTwo}
identify the height-zero part of $B$ with the odd-degree
part of its principal source, with the line $\kappa_s$
retained. In the order-six support, its semisimple degree
index is already even. The full component factor has
already been included in the preceding calculation,
subsequent unipotent degrees and Clifford orbit factors
cannot make the degree odd. This proves the asserted
exclusion. Every other nontrivial $2$-color has its full
centralizer in a proper Levi. These individual character
sources do not change the odd parameter of the whole block.

For the local statement choose the marked maximal Brauer
pair of \cite[Proposition 6.1]{RuhstorferAMPrimeTwo}.
With its marked source torus $T_H$, put $Q=(T_H)_2$.
By \cite[Lemmas 5.2 and 5.4]{RuhstorferAMPrimeTwo},
$Q\mathrel{\operatorname{char}}P$ and $C_X(Q)=T_H$.
The canonical character of the associated torus block is
$\kappa_s|_{T_H}$. Since
$C_X(P)\leq C_X(Q)=T_H\leq H$, we have
$C_X(P)=C_H(P)$. Proposition 6.1 of the same reference
gives $N_X(P,b_P)=N_H(P)=I$.
Thus $\kappa_s B_0(I)$ is the actual Fong--Reynolds
correspondent of the Brauer block in $N$, and induction
gives the asserted irreducible correspondence.

The block algebras are related by the Fong matrix algebra
$\mathcal ONb_N\cong
\operatorname{Mat}_{\bigl(\lvert N\rvert/\lvert I\rvert\bigr)}(\mathcal OI\kappa_s B_0(I))$.
The defect is $P$ on both sides, and the degree factor
$\bigl(\lvert N\rvert/\lvert I\rvert\bigr)$ matches the group-index factor, proving
height preservation. Choose the coset basis and section
once for this matrix algebra. Ordinary and coefficient
transport act on the same cosets and the same source
matrices, so their factors, inner return words and full
centralizer scalars are preserved by induction. When a
coefficient action interchanges $s$ and $s^{-1}$, use the
pinned restoring representative at both endpoints,
retaining $n_0^2=z$ and the central-isogeny fibers.
\end{proof}

\begin{lemma}\label{lem:E7-common-HC-phase}
In the split toral Harish--Chandra construction for the isolated $A_5A_2$ two-block of $E_{7,\mathrm{sc}}(q)$, the global and neutral-source multiplicity models use the same extension and neutral-root intertwiners. Their opposition comparison retains the actual square-root phase for both parities of the field degree.
\end{lemma}
\begin{proof}
\noindent The common HC parameters.
The height-zero theorem uses the minimal ordinary $1$-split Levi $L_0$ and all two-colors in its semisimple source. If $q\equiv1\pmod3$, this source is the split torus. The split construction uses the same torus extension, neutral-root intertwiners and HC multiplicity module on the global and $H$ sides. When $f$ is even, the opposition normalization uses the rational value of $\sqrt q$. When $f$ is odd, the source retains the actual square-root phase. An opposition map needed for a mixed comparison acts as an intertwiner, and its common scalar cancels in the conjugation formula. Thus the nonsquare case is not obtained by declaring $\sqrt q$ rational.
\end{proof}

\begin{lemma}
\label{lem:e7-a5a2-two-unitary-source}
For $q\equiv-1\pmod3$, the minimal ordinary source for the
height-zero characters of $B$ is the actual Levi
$L_0^F\cong\mathrm{GL}_2(q)^3\times\mathbb F_q^\times$.
Its three regular cubic factors have trivial scalar central
characters on the height-zero domain. The remaining
$\mathbb F_q^\times$ factor acts trivially there as well.
The relative $A_2$ representative has a choice-independent
source operator whose torus counterpart is the same
retained sign, rather than a prescribed positive sign.
\end{lemma}
\begin{proof}
Use the Bourbaki numbering of \cite[Section 11.23]{Feitdraft}.
The $A_5$ simple roots are
$(\alpha_2,\alpha_4,\alpha_5,\alpha_6,\alpha_7)$ and the
$A_2$ simple roots are $(\alpha_0,\alpha_1)$, with
$\alpha_0=-2\alpha_1-2\alpha_2-3\alpha_3-4\alpha_4
-3\alpha_5-2\alpha_6-\alpha_7$.
Set $u=\alpha_2-\alpha_7$, $v=\alpha_4-\alpha_6$ and
$w=\alpha_0-\alpha_1$. The three source roots are
\(\beta_1=-(2u+v+w)/3
   =\alpha_1+\alpha_3+\alpha_4+\alpha_5+\alpha_6+\alpha_7,\allowbreak{} 
 \beta_2=(u+2v-w)/3
   =\alpha_1+\alpha_2+\alpha_3+2\alpha_4+\alpha_5,\allowbreak{} 
 \beta_3=(u-v-w)/3
   =\alpha_1+\alpha_2+\alpha_3+\alpha_4+\alpha_5+\alpha_6.\)
The Cartan form gives $(\beta_i,\beta_j)=2\delta_{ij}$.
These roots span the negative space of $-w_H$ associated
with the minimal $1$-split Levi, and each has coefficient
one on $\alpha_3$. Thus the order-three parameter is
nontrivial on each derived rank-one factor.

Let $\omega_i$ denote the fundamental weights. Put
$\chi_1=\omega_7$, $\chi_2=\omega_5-\omega_6$,
$\chi_3=\omega_6-\omega_7$ and
$\delta_0=\omega_5-\omega_2-\omega_7$.
Then $\langle\chi_i,\beta_j^\vee\rangle=\delta_{ij}$,
and $\delta_i=2\chi_i-\beta_i$ and $\delta_0$ are
central weights. In the fundamental-weight basis, the
seven columns $\beta_1,\beta_2,\beta_3,\chi_1,\chi_2,
\chi_3,\delta_0$ have determinant one. They therefore
identify the full character lattice, with the two weights
$\chi_i,\chi_i-\beta_i$ of each general-linear factor
and determinant $\delta_i$. This gives
$L_0\cong\mathrm{GL}_2^3\times\mathbb G_m$ as a root
datum, including its center. In the marked torus,
Frobenius acts by $-q$ on each $\beta_i$ and by $q$ on
$\delta_i,\delta_0$. It exchanges the two weights of
each general-linear factor. Lang transport in this same
Levi gives the stated fixed-point group, with a nonsplit
torus in each $\mathrm{GL}_2(q)$ factor.

Take the relative Weyl words
$u_1=s_{\alpha_2}s_{\alpha_7}$,
$u_2=s_{\alpha_4}s_{\alpha_6}$,
$u_3=s_{\alpha_5}$ and
$u_4=s_{\alpha_0}s_{\alpha_1}s_{\alpha_0}$, and their
Chevalley representatives $n_i$.
The first two exchange respectively the source factors
$(1,3)$ and $(2,3)$. The third centralizes the derived
source. The fourth induces conjugation by
$D_0=\operatorname{diag}(1,-1)$ on each derived factor.
The sign is the middle-weight sign of the longest
$A_2$ word. Their actual squares are respectively
$(-I,I,-I,1)$, $(I,-I,-I,1)$, $(I,-I,I,-1)$ and
$(-I,-I,-I,1)$ in the above Levi coordinates.

Write a source as
$\mu=\rho_1\otimes\rho_2\otimes\rho_3\otimes\nu$,
and let $\omega_i$ be the scalar character of $\rho_i$.
Each regular torus parameter of $\rho_i$ has nontrivial
cubic odd part. A determinant self-twist $a\circ\det$
would have $a^2=1$ by comparison on scalar matrices.
A nontrivial such $a$ is quadratic, but it cannot exchange
the regular eigenvalue pair. Their quotient has an odd
part of order three. Thus no $\rho_i$ has a nontrivial
determinant self-twist, for any of its $2$-power colors.

For completeness, the central-coordinate actions that
impose the height-zero conditions can be read in the
same torus frame. Put $D_i=\det g_i$,
$K_0=D_1D_3^{-1}t^2$ and
$L_1=D_1D_2^{-1}D_3^{-1}t^2$ for
$(g_1,g_2,g_3,t)\in L_0$.
The word $u_1$ sends this tuple to
$(g_3,g_2,g_1,D_1D_3^{-1}t)$ and $u_2$ interchanges
$g_2,g_3$. The word $u_3$ sends it to
$(g_1,K_0^{-1}g_2,g_3,K_0^{-1}t)$, and $u_4$ sends it
to $(L_1D_0g_1D_0^{-1},L_1D_0g_2D_0^{-1},
L_1D_0g_3D_0^{-1},t)$.
These are algebraic-torus formulas. Their finite-point
actions are all transported by the same Lang map.

By \cite[Corollary 3.3]{RuhstorferAMPrimeTwo}, the
height-zero source inertia contains a Sylow $2$-subgroup
of the relative group of type $B_3\times A_1$.
It therefore contains the three sign changes and $u_4$.
Using the preceding central-coordinate actions and the
absence of determinant self-twists, their invariance
conditions are
$\omega_2\nu=1$, $\omega_3\nu=1$,
$\omega_1\nu^{-1}=1$ and
$\omega_1\omega_2\omega_3=1$.
For the first sign change conjugated through $u_1$, use
the transformed central labels
$(\omega_3\nu^2,\omega_2,\omega_1\nu^{-2},\nu)$.
This does not require $u_1$ itself to stabilize $\mu$.
Substitution gives $\nu=1$ and then
$\omega_1=\omega_2=\omega_3=1$.
The source matrices therefore kill the listed square
returns, while those returns remain actual group relations.

In the nonsplit torus frame $F(D_0)=-D_0$.
Choose $a$ with $a^{q-1}=-1$ and put $h_a=aD_0$.
Then $h_a$ is fixed by Frobenius, and $h_a^2=a^2I$.
For representations $R_i$ affording $\rho_i$, define
$U_4=R_1(h_a)\otimes R_2(h_a)\otimes R_3(h_a)$.
The preceding scalar identities give $U_4^2=1$.
Replacing $a$ by $ca$ with $c\in\mathbb F_q^\times$
changes this operator by
$(\omega_1\omega_2\omega_3)(c)=1$.
Thus the operator is independent of this choice.
On the corresponding torus source the operator is
$\varepsilon_4=\theta_1(h_a)\theta_2(h_a)\theta_3(h_a)$,
a choice-independent element of $\{1,-1\}$.
The same rank-one source maps transport $U_4$ and
$\varepsilon_4$ together. Ordinary and coefficient
transport carry $h_a$ and its source matrices to the
same target construction, so no extra square-root choice
or return is introduced. The other generators use the
literal factor permutations and sign-change operators
specified above.
\end{proof}

\begin{lemma}
\label{lem:e7-a5a2-two-hc}
Use the prescribed full type-$A$ source systems on the actual
group $H=G(s)$, including their rank-one intertwiners and
central-character fibers. The Harish--Chandra construction
with these source operators gives a common mixed central
pair for
$\Omega_B=R_P\circ\Phi\circ J_s^{-1}$, where $J_s$ is
the compatible Jordan map and $\Phi$ is the source
correspondence. The ordinary source labels and actual
returns are the same at the global and local endpoints.
\end{lemma}
\begin{proof}
The height-zero Harish--Chandra description of
\cite[Corollaries 3.2--3.3]{RuhstorferAMPrimeTwo} uses the
minimal ordinary $1$-split Levi and all its semisimple
$2$-colors. In the split case its source is the common
torus character $\theta=\kappa_s\theta_t$.
A neutral root lies in the $A_5A_2$ subsystem. Outside
that subsystem the cubic odd part is nontrivial and
cannot be canceled by $\theta_t$, whose order is a
power of two. In the unitary case use
Lemma~\ref{lem:e7-a5a2-two-unitary-source} and the same
three regular rank-one source maps. Compatible Jordan
decomposition fixes the corresponding relative labels
and the two rank-one constituent degree ratios.

Write $q^{e_v}$ for a neutral rank-one Hecke parameter
and $b_v$ for its ambient parabolic length. In the split
case $e_v=1$ and $b_v$ is odd. In the unitary case a
pair interchange exchanges two source root directions
and reflects the relative space, so its determinant on
the total root space is positive. Thus $b_v$ is even,
while $e_v=2$. A sign change or the relative $A_2$
reflection fixes the three source roots and reflects
the relative space, so $b_v$ is odd. Its parameter
exponent is $1$ or $3$. Consequently
$b_v\equiv e_v\pmod2$ in every neutral rank-one case,
and $q^{(b_v-e_v)/2}$ is rational.

Use the induced-function convention of
\cite[proof of Proposition 4.16, Step 1]{Feitdraft}.
For a representative $\dot w$ carrying the source Levi
to a standard Levi with unipotent radical $U'$, the
raw comparison is
\((\vartheta_{\dot w}f)(g)
   =|U'|^{-1}\sum_{u\in U'}f(\dot w^{-1}ug).\)
The source intertwiner is included when the transported
cuspidal representation is identified with the target
source model. Factorization along a length-additive
word expresses this map as the product of the
corresponding rank-one maps. A nonneutral rank-one
factor followed by its inverse contributes the rational
scalar $q^{-b_v}$. A neutral factor is expressed through
the same source intertwiner and a Hecke generator
$T_v$ with $T_v^2=(q^{e_v}-1)T_v+q^{e_v}$.
Its length normalization is $q^{(b_v-e_v)/2}$.
All source matrices and scalar choices in this expression
are transported through the fixed rank-one source maps.
They are not recovered merely from the value of $q^{e_v}$.

With those prescribed maps, the nonidentity double-coset
support and the coefficient $q^{e_v}-1$ fix the quadratic
normalization at both endpoints. The length-additive
product formula transports the braid products with the
same Chevalley word and its source return. In the unitary
case the remaining component operator is the pair
$U_4,\varepsilon_4$ of
Lemma~\ref{lem:e7-a5a2-two-unitary-source}. The sign
$\varepsilon_4$ remains part of the component action.
The resulting Hecke algebras and their component actions
are thus compared on their specified generators and
source matrices. On regular parents the two systems use
the same source extensions, and restriction takes the
same Clifford fibers and self-twist operators.

An actor $a$ preserving the source parabolic acts on
induced functions by
$(I_af)(g)=A_af(a^{-1}ga)$, where $A_a$ is the prescribed
source operator. Substitution into function covariance
shows that multiplication retains the source factor and
the actual period word. On a raw root sum, field
transport is a substitution of summation variables.
Coefficient transport acts on the same $A_a$ and source
characters. The rational length normalizations therefore
introduce no additional relative comparison between the
two endpoints.

For split $q=p^f$ with $f$ odd, $p\equiv1\pmod3$.
An ordinary field restorer of $\theta$ preserves its
cubic odd part and can be chosen in $W(A_5A_2)$.
Thus the ordinary source operators consist of torus
operators, field pullbacks and the preceding source
Weyl comparisons. A coefficient operation may still
invert the cubic part. For that mixed return use the
actual longest representative and the opposite-parabolic
sum $J$. The comparison on an ordinary operator $P(y)$
is $JP(y)^\sigma J^{-1}$. Multiplying $J$ by a scalar
leaves this expression unchanged. Root-sum substitution
and the same source-word products give the common
comparison on each ordinary generator, and hence on
every ordinary word with its full return.

For split $q$ with $f$ even, an opposition may also
occur in an ordinary field lift. On an isotypic carrier
with relative label $\omega$, the calculation of
\cite[Proposition 4.16]{Feitdraft} gives
$\Theta_+\Theta_-=q^{d+c_\omega}$, where $d$ is the
radical dimension at that endpoint and
$c_\omega=\omega(1)^{-1}\sum_v e_v\omega(v)$ is an
integer. The two systems have the same relative
parameters and label, hence the same $c_\omega$.
Since $q$ is a square,
$q^{-(d+c_\omega)/2}\Theta_+\Psi_h$ is a rational
normalization with square $\Psi_h^2$ at each endpoint.
It preserves the actual return even when the two
radical dimensions differ. The extended opposition on
$H$ uses the same source action and central square.

For unitary $q$, the field degree is odd and the positive
Steinberg root has the same rational sign as $F$.
The minimal Levi is ordinary $1$-split, so the induced
function construction uses its prime-field rational
parabolic after the common Lang transport.
The ordinary source operators are those already
specified in Lemma~\ref{lem:e7-a5a2-two-unitary-source}.
Coefficient operations transport all cubic and $2$-power
colors first and then select the corresponding Clifford
fiber. Opposition, when needed for a mixed comparison,
uses the same finite-sum construction. Its scalar cancels
in conjugation, while the ordinary operators retain the
rational neutral-root normalizations and the actual
$U_4$ operator.

Let $\mathcal H$ be this common Hecke algebra with its
specified component action, and take the same simple
multiplicity module $E_\omega$ on both sides. If the
induced source carrier has factor $\alpha$ and the
multiplicity module has factor $\beta$, then
$\operatorname{Hom}_{\mathcal H}(E_\omega,-)$ has factor
$\alpha\beta^{-1}$ at both endpoints. Its mixed
comparison is likewise the common source comparison
divided by the comparison on $E_\omega$. This is the
common multiplicity-space construction of
\cite[Proposition 7.6]{GMdraft}. The full implementing centralizer
retains the source scalar in this construction.
Compose with the fixed source system $\Phi$ and with
the actual Fong coset module of
Lemma~\ref{lem:e7-a5a2-two-local-source}. These use the
same middle models and central fibers, giving the stated
mixed pair for $\Omega_B$ on $X$ and $N_X(P)$.
\end{proof}

\begin{lemma}
\label{lem:e7-a5a2-two-upper}
The mixed pair of Lemma~\ref{lem:e7-a5a2-two-hc} admits a
mixed-fixed quotient-line correction giving the ordinary
block relation at every intermediate group and for every
inverse-factor coefficient. This correction preserves
$\Omega_B$, its actual normalizer endpoint and its full
centralizer scalar.
\end{lemma}
\begin{proof}
Take an arbitrary odd field subgroup of the effective
ordinary inertia quotient, of order $r$, and write
$q=q_0^r$. The prime-field mark of
\cite[Proposition 11.23]{Feitdraft} gives a positive
Steinberg root $F_0$ with $F_0^r=F$ on the algebraic
action. Since $r$ is odd, $q_0\equiv q\pmod3$.
Thus the two factors of $H(q_0)$ have the same split or
unitary sign $\eta$ as those of $H(q)$, and the same
marked central isogeny gives the actual subgroup
$H(q_0)\leq H(q)$. Set $x=\eta q$ and $x_0=\eta q_0$.
For every order factor,
\(\frac{x^i-1}{x_0^i-1}
     =1+x_0^i+\cdots+x_0^{(r-1)i}\)
is odd, since $x=x_0^r$ and the sum has $r$ odd terms.
The powers of the defining prime are odd as well.
The central-isogeny kernel and fixed-point cokernel
have equal orders in each group. Consequently
$|H(q_0)|_2=|H(q)|_2$ for the actual finite source.
A Sylow $2$-subgroup $P$ chosen in $H(q_0)$ is therefore
Sylow in $H(q)$ and is fixed pointwise by this field
subgroup $A$.

The odd-order action of $A$ on $\{s,s^{-1}\}$ is
trivial, so it preserves the line $\kappa_s$ and its
canonical Brauer block. In the actual field-complement
model, $\widehat\kappa_s(ha)=\kappa_s(h)$ defines a
linear extension to $H\rtimes A$. If the original
restoring frame has an inner return, pull this extension
back with the frame and keep its value on that return.
The field action normalizes $I=N_H(P)$ and $N=N_X(P)$.
For the same canonical block $b_P$,
$N_X(P,b_P)=I$ by
Lemma~\ref{lem:e7-a5a2-two-local-source}. Hence its
upper inertia group is exactly $I\rtimes A$.

All the hypotheses of
Lemma~\ref{lem:linear-fong-odd-layer} now hold for
$c=\kappa_s B_0(I)$. That lemma gives $|A|$ covering
blocks at the source, actual normalizer and global
endpoints, and puts the entire subgroup $A$ in the
Dade ramification quotient. This works for every
ordinary character inertia and, in particular, for its
whole odd field subgroup. The effective quotient $F$
is a subgroup of $C_2\times C_f$, because the diagonal
part of the outer group of $E_7$ has order at most two.
It is abelian, and we have proved $F_{2'}\leq R$ for
the Dade quotient $R$.

Use the fixed mixed pair for $\Omega_B$ in
Lemma~\ref{lem:common-dade-error}. The base blocks are
Brauer correspondents with defect $P$, and the local
ambient contains $C_Y(P)$. Let $\tau$ be the canonical
odd-order error line on $R$ by that lemma.
The primary projection defines
$\delta=(\tau|_{F_{2'}})\circ\pi_{2'}$ on $F$.
Since $\tau$ kills the $2$-part of $R$, this line
extends $\tau$. The primary projection is natural for
ordinary transport, and $\tau$ is fixed under the full
mixed stabilizer. Therefore $\delta$ is mixed-fixed
and kills both the base group and the full implementing
centralizer.

Twisting the local associated system by $\delta$ thus
leaves its base character, common factor, mixed
comparison and central scalar unchanged. By
Lemma~\ref{lem:common-dade-error} it supplies every
ordinary intermediate-block identity, including all
inverse-factor coefficients. Finally, the common
central-character correspondence and
\cite[Lemma 8.7]{RuhstorferAMPrimeTwo} put the central
involution in the kernels of the matched height-zero
characters. The exact central quotient and subsequent
inflation preserve the actual normalizer and these
same block identities.
\end{proof}

\section{Unipotent blocks at the prime three}\label{sec:e7-unipotent-three}
Let $X=E_{7,\mathrm{sc}}(q)$, where $q=p^f$ and $p\ne3$. Choose
$\epsilon\in\{1,-1\}$ with $q\equiv\epsilon\pmod3$ and put
$a=v_3(q-\epsilon)$. The two source constructions below keep their
actual finite central quotients and the specified local subgroups. For each source we first construct the associated pair and then
apply the common Dade discrepancy and Sylow corrections of
Lemmas~\ref{lem:common-dade-error} and \ref{lem:sylow-mixed-correction}
to its actual normalizer.

\begin{lemma}
\label{lem:e7-principal-three-local}
Let $T$ be the scalar torus with sign $\epsilon$, let
$A=T_3\cong(C_{3^a})^7$, and let
$Q\in\operatorname{Syl}_3(W(E_7))$. The marked Sylow
subgroup $P$ has order $3^{7a+4}$. The local group is
$M=N_X(T)$ when $\epsilon=1$ or $p=2$, and
$M=N_X(P)$ when $\epsilon=-1$ and $p$ is odd.
It contains $N_X(P)$ and is proper and invariant under
the required stabilizer. Its principal sector is the
inflation of the unique $3$-block of $K=A\rtimes V$,
where $V=W(E_7)$ in the torus case and
$V=N_{W(E_7)}(Q)$ in the Sylow-normalizer case.
Moreover, $Z(K)=1$.
\end{lemma}
\begin{proof}
The order formula and \cite[Lemma 7.119]{GMdraft} give
$|X|_3=3^{7a}|W(E_7)|_3=3^{7a+4}$ and
$N_X(P)\leq N_X(T)$. The stated local choices are those
of \cite[Corollary 7.118, Theorem 7.123 and
Corollary 7.160]{GMdraft}. In particular their actual
stabilizer actions and local inclusions are retained.
For $M=N_X(T)$ put $C=T_{3'}$. Otherwise put
$C=C_{T_{3'}}(Q)$. In the latter case,
\cite[Lemma 7.119]{GMdraft} gives
$M\cap T=AC$ and $M/(AC)=N_{W(E_7)}(Q)$.

The marked Tits group has a toral $2$-kernel. In the
inverse image of $Q$, Schur--Zassenhaus gives a lift
$\widehat Q$ of odd order. Any two such complements
are conjugate by the toral kernel. It follows that
$N_{\mathrm{Tits}}(\widehat Q)$ maps onto $N_W(Q)$,
with kernel in $C$. The other Tits returns are also
in the toral $3'$-part. Thus taking the quotient by
the actual normal subgroup $C$ gives
$M/C\cong A\rtimes V$. In characteristic two the
corresponding toral $2$-returns are already trivial.
The splitting has therefore been obtained after the
specified kernel is removed.

The integral Weyl representation acts faithfully on
$A$. Indeed, an element acting trivially on $A[3]$
is an integral finite-order matrix congruent to the
identity modulo three, and the first congruence
kernel in $\mathrm{GL}_7(\mathbb Z_3)$ is torsion-free.
Hence $C_K(A)=A$. The longest Weyl element $-I$
belongs to $V$ and inverts $A$, so $A^V=1$ and
$Z(K)=1$.

Every block defect of $K$ contains its normal
$3$-subgroup $A$, so the block idempotent has nonzero
Brauer image at $A$. But
$kC_K(A)=kA$ is local. The nonzero orthogonal Brauer
images of distinct block idempotents cannot both
occur in this algebra. Thus $K$ has just its
principal block. The principal idempotent of the
normal $3'$-subgroup $C$ identifies this block with
$B_0(M)$ by inflation.
\end{proof}

\begin{lemma}
\label{lem:e7-principal-three-pair}
The marked GM correspondence restricts to
$\Irr_0(B_0(X))\xrightarrow{\Omega_0}\Irr_0(B_0(M))$
with its full mixed associated systems. The local
base character values belong to $\mathbb Q(\mu_{3^a})$.
In particular, the Galois element $\sigma_0$ fixing
$3$-power roots and cubing roots of order prime to
three fixes each base pair.
\end{lemma}
\begin{proof}
The unipotent block distribution of
\cite[Theorem 7.6]{MalleNavarroHeightZero}, together
with the $D_4$ source below, gives a unique
Sylow-defect unipotent $3$-block. Its other
positive-defect unipotent source has defect order
$3^{3a+1}$, strictly smaller than $3^{7a+4}$.
The marked correspondence preserves the dual
semisimple parameter and its torus-weight orbit.
In the Sylow-normalizer case, the decomposition
$T_{3'}=C_{T_{3'}}(Q)\times[T_{3'},Q]$ makes the
restriction of $Q$-fixed torus weights preserve the
condition that their $3'$-part is trivial. In the
torus-normalizer case this condition is read directly
on $T$. Thus the local weight kills $C$ exactly when
the global semisimple parameter is a $3$-element.

Those global parameters belong to
$\mathcal E_3(X,1)$, the union of the unipotent
$3$-blocks. A character of degree prime to three
can lie only in a Sylow-defect block. The preceding
uniqueness therefore selects exactly $B_0(X)$.
Conversely every height-zero character of $B_0(X)$
has degree prime to three and has such a parameter.
Lemma~\ref{lem:e7-principal-three-local} selects the
corresponding whole local block. The GM systems for
this restricted map retain their original factors,
full centralizer scalars and mixed comparisons.
Brauer's third main theorem gives $B_0(M)^X=B_0(X)$.

A character of $K=A\rtimes V$ of degree prime to
three lies over a weight $\theta$ with orbit of
length prime to three, and hence may be represented
by a $Q$-fixed weight. Its canonical extension is
$\theta^+(av)=\theta(a)$ on $A\rtimes V_\theta$.
When $V=W(E_7)$, the odd-order dual parameter has
connected full centralizer. The fundamental group
of the adjoint $E_7$ root datum has order two.
Thus $V_\theta$ is a Weyl group, whose irreducible
characters have rational models. Clifford induction
then gives local values in $\mathbb Q(\mu_{3^a})$.

When $V=N_W(Q)$ and $\theta\ne1$, the rank and
valuation argument in \cite[Proposition 7.145]{GMdraft}
gives the connected root system $E_6$. A classical
root system of rank at most seven has Weyl
$3$-part at most $3^3$, whereas $|Q|=3^4$. The
root-lattice index excludes $E_6A_1$.
The resulting little group is $Y=N_{W(E_6)}(Q)$.
At the zero weight there is the extra factor
$\langle-I\rangle$, as in
\cite[Theorem 7.146]{GMdraft}.
The marked $A_2^3$ model gives
$Q=C_3^3\rtimes C_3$, $Y=Q\rtimes(C_2\times C_2)$
and $Y/[Q,Q]\cong S_3\times S_3$.
An irreducible label of degree prime to three
restricts to linear constituents on the normal
$3$-group $Q$, so it kills $[Q,Q]$. Its resulting
coefficient label is rational, as is the sign on
$\langle-I\rangle$. This proves the same value-field
assertion in the Sylow-normalizer case.

Consequently $\sigma_0$ fixes every local base
character. Equivariance of the marked GM map gives
the same fixedness globally. For a general element
of $\mathcal H_3$, the $3$-power weight may move.
Its ordinary and coefficient transport is the
transport of the same marked correspondence.
\end{proof}

\begin{proposition}
\label{prop:e7-principal-three-upper}
The associated pair of
Lemma~\ref{lem:e7-principal-three-pair} can be corrected
by a mixed-fixed quotient line to satisfy all ordinary
intermediate-block identities and all inverse-factor
coefficient identities. This leaves $\Omega_0$ and
its mixed comparison unchanged.
\end{proposition}
\begin{proof}
Work first on $S=X/Z(X)$. The principal $3$-block
kills this central $3'$-subgroup, which is also in
the kernel of the local principal sector.
The effective ordinary quotient $F$ is a subgroup
of $C_{(2,q-1)}\times C_f$. Put $E_0=F_{3'}$.
We determine the action of its actual local
preimage on the entire quotient $K$ of
Lemma~\ref{lem:e7-principal-three-local}.

In the marked torus, field transport fixes Weyl
words and acts on $A$ by a $3$-adic scalar.
A negative marking includes its actual longest-word
return. After that inner word is removed, the
outer scalar action lies in
$(\mathbb Z/3^a\mathbb Z)^\times/\{1,-1\}$,
a $3$-group, since $-I$ is already represented in
$V$. Thus the field part of $E_0$ acts on $K$ by
inner automorphisms. A diagonal actor has a toral
$2$-primary lift. Its differences on Tits words
are toral $2$-elements. Correcting the chosen lift
of $Q$ by the conjugacy of its complements leaves
these differences in $C$. Hence the diagonal
action on $K$ is also inner. Any other actual
representative differs by an inner action of $M$.

Let $K\unlhd\Gamma$ be the actual quotient
extension obtained from this local preimage, so
$\Gamma/K=E_0$. Since $Z(K)=1$, the inner
implementer of each element of $\Gamma$ is unique.
Removing it gives an element of $C_\Gamma(K)$,
and uniqueness gives
$\Gamma=K C_\Gamma(K)$ with
$K\cap C_\Gamma(K)=1$. Therefore
$\Gamma\cong K\times E_0$ as an actual group.
The abelian group $E_0$ has order prime to three,
so its group algebra over $k$ has $|E_0|$ blocks.
As $K$ has one block, the local principal block
has exactly $|E_0|$ covers. Its Dade ramification
image is the entire $E_0$.

Apply \cite[Corollary 3.15]{MuraiNormalBlocks} to
both the global block and the local block. Their
common actual Sylow normalizer has the same
principal Brauer correspondent, and
$N_X(P)\leq M$ by
Lemma~\ref{lem:e7-principal-three-local}.
The resulting normalizer identity identifies
their ramification images. Hence $E_0\leq R$
for the global effective Dade quotient.
All these comparisons concern the same principal
sector and actual defect group.

The hypotheses of Lemma~\ref{lem:common-dade-error}
hold for the fixed GM pair. The base block
induction is principal correspondence and the
local ambient contains $C_Y(P)$.
Lemma~\ref{lem:hall-primary-correction} therefore
gives the single line
$\delta=(\tau|_{E_0})\circ\pi_{3'}$ on $F$.
It preserves the original mixed comparison,
full centralizer scalar and base characters,
and supplies the block relation for every
ordinary intermediate group and every coefficient.
In particular, its conclusion includes the outer
field $3$-part and all subgroups involving both
primary factors.

The original sign normalization follows as well.
The element $\sigma_0$ of
Lemma~\ref{lem:e7-principal-three-pair} fixes this
base pair and has trivial ordinary component.
Canonical mixed invariance gives
$\tau^{\sigma_0}=\tau$, while its action on the
prime-to-three values of $\tau$ is cubing.
Thus $\tau^2=1$ and $\delta$ is a sign line.
This calculation requires only $\sigma_0$ to fix
the $3$-power colors. Finally, the exact central
quotient transports the same systems back to $X$,
retaining the diagonal actor and the implementing
centralizer in the ambient group.
\end{proof}

\begin{proposition}\label{prop:E7-D4-three-construction}
Let $X=E_{7,\mathrm{sc}}(q)$ with $3\nmid q$. Its nonprincipal unipotent $3$-block with $D_4$ source admits a height-zero correspondence through $M=N_X(L)$, with its actual central gluing and defect group. For $q>2$ this same correspondence satisfies all ordinary intermediate-block identities and mixed comparisons.
\end{proposition}
\begin{proof}
\noindent The nonprincipal three-block and its $D_4$ source.
Let $L$ be the selected $D_4$ Levi source, including its finite central
gluing, and let $A=Z(L)^F_3\cong(C_{3^a})^3$. For $\epsilon=1$ the
source character is the cuspidal $D_4[-1]$. For $\epsilon=-1$ it is
$\phi_{13,02}$, which is ordinary principal-series and
$e=2$-cuspidal. Their respective degrees are
\(\frac{q^3}{2}\Phi_1(q)^4\Phi_3(q)\Phi_6(q),\;
 \frac{q^3}{2}\Phi_2(q)^4\Phi_3(q)\Phi_6(q).\)
The derived source is of three-defect zero. The relative group is
$V=W(B_3)=C_2^3\rtimes S_3$. Write $c=(123)$. The actual marked defect
group satisfies
\(A\le D,\; D/A=\langle c\rangle,\; |D|=3^{3a+1}.\)
If an abelian subgroup $U\le D$ is not contained in $A$, then
$U\cap A\le A^c$ and $|U|\le3^{a+1}<3^{3a}$. Hence $A$ is the unique
largest abelian subgroup of $D$ and is characteristic. The local group
is $M=N_X(L)$. The source realization gives $D\le M$ and
$N_X(D)\le M$, with the stabilizers preserving $M$. No equality between
$M$ and $N_X(D)$ is required.

Let $\lambda$ denote the source character and $\Lambda$ its specified
genuine rational-valued extension to $M$. In the Fong model,
with the actual Tits carries and central source retained,
\(\mathcal OMb\simeq\operatorname{Mat}_n\bigl(\mathcal O[A\rtimes W(B_3)]\bigr),
 \; K=A\rtimes W(B_3).\)
The group $K$ has trivial center and one three-block. If $\theta_x$ is
a character of $A$, the degree in this model is controlled by
$\bigl(\lvert V\rvert/\lvert V_x\rvert\bigr)\eta(1)$. The three-prime part condition permits us to choose
$x=(u,u,u)$. At $u=0$ there are six labels
$\eta\in\operatorname{Irr}_{3'}(W(B_3))$, four linear and two of degree
two, at $u\ne0$ the stabilizer is $S_3$ and all three of its irreducible
labels occur, with $u$ and $-u$ representing the same orbit. These are
all the local height-zero colours in the parameterization.

Put $\theta_u^+(av)=\theta_u(a)$ on $A\rtimes V_x$. This line is
compatible with the actual two-power Tits carries. The corresponding
local character is
\(\psi(u,\eta)=\operatorname{Ind}_{M_x}^{M}
       \bigl(\Lambda|_{M_x}\,\theta_u^+\,\eta\bigr).\)
The coefficient labels have rational models, so the source
extension gives $\mathbb Q(\psi(u,\eta))\subseteq
\mathbb Q(\mu_{3^a})$. The degree condition here is relative to
$\lambda(1)$. The latter need not be prime to three.

The global height selection in the source uses the cyclotomic
specialization of the actual relative degrees. In its notation,
\(\left(\frac{|H_t|}{\rho(1)}\right)_3
   =|Z(L_t)^F|_3\,\frac{|W_{\rm rel}|_3}{\eta(1)_3}.\)
This is the source calculation, with the finite central
quotient and rational cokernel retained. The listed $D_4$, $D_5$,
$D_4A_1$, $D_6$ and $D_5A_1$ centralizer branches and their Ennola
counterparts have smaller defect. The $\,{}^3D_4$ branch has central
three-part $3^{a+1}$ and is also of smaller defect. For nonzero
parameters the remaining full-defect source is $E_6^\epsilon$, with
relative group $S_3$ and its three labels. At $t=1$, the six
three-prime-degree $W(B_3)$ labels are retained.

For a nonzero colour, the source identifies the connected full dual
centralizer $H_t^*=C_{X^*}(t)$ with derived type $E_6^\epsilon$. The
remaining central direction and its $\mu_3$ gluing are kept. The three
unipotent characters $\rho_\eta$ are the specified restrictions of
the canonical adjoint parents. If $\widehat t$ is the corresponding
central three-primary line, the fixed global--local pairing is
\(\chi(t,\eta)=\epsilon_X\epsilon_{H_t}
     R_{H_t}^{X}(\widehat t\rho_\eta)
 \;\longleftrightarrow\;\psi(u,\eta).\)
For $t=1$ the same source label pairs the six unipotent characters with
the six zero-colour local characters. The source specialization above selects the six zero-colour
characters and the three labels for each nonzero colour. These
are exactly the height-zero parameters. The shared three-primary
line gives the same Galois transport on both sides.

The upper comparison keeps the source phase. For $\epsilon=1$ the
zero-colour source has Frobenius root $-1$. Its chosen operator acts on
the common global and local source spaces, including the degree-two
multiplicity space. For $\epsilon=-1$ the source root is $1$ and the
rational graph/source and field extensions are used. For
nonzero colours the same $E_6^\epsilon$ centralizer, source and torus
line are used on both sides.

On the full relevant Hall $3'$ subgroup $E_0$, the extension of
$\lambda$ removes the common matrix factor and the action on
$K$ is inner. Since $Z(K)=1$, the actual extension has the product
decomposition $K\times E_0$ as above. The common mixed comparison gives
the discrepancy line $\tau$ with $\tau^3=\tau$, and the specified
correction is the same sign line $\tau$ on $E_0$. The normal field
three-extension is then handled by unique covers and the Sylow
correction. For $q>2$, Lemmas~\ref{lem:sylow-mixed-correction} and
\ref{lem:common-dade-error} combine this sign correction with
the unique outer-three covers and give all intermediate-block
relations and inverse-factor coefficients. At $q=2$, use
\cite[Section 11.1]{Feitdraft}, namely $X=E_7(2)$ is centerless,
has trivial Schur multiplier and has $\Aut(X)=\operatorname{Inn}(X)$.
The preceding source construction applies at $a=1$ and gives
$N_X(D)\leq M$, the height-zero bijection $\Omega$, and
$b^X=B$. Its $\mathcal H_3$-equivariance gives equal
$\mathcal H_3$-stabilizers for each matched pair. Thus
\cite[Lemma 6.1]{ChenReduction}, applied with local group $M$,
gives the full block relation for this pair, including every
ordinary intermediate group and coefficient space. No separate
finite block-triple test is needed. For the remaining $q$, the
central two-subgroup is treated in its actual unipotent block fibre.
\end{proof}

\section{Unipotent blocks at good primes}\label{sec:e7-good-unipotent}
\begin{proposition}\label{prop:E7-good-unipotent-construction}
Let $X=E_{7,\mathrm{sc}}(q)$ and let $\ell\ge5$ with $\ell\nmid q$. The unipotent source blocks in periods $1$, $2$, $3$, $4$ and $6$ admit source-preserving height-zero correspondences satisfying the ordinary and mixed block relations, including the scalar principal blocks, the cyclic nonprincipal sources and all four period-four source blocks.
\end{proposition}
\begin{lemma}\label{lem:E7-good-scalar-principal}
Let $X=E_{7,\mathrm{sc}}(q)$ and $\ell\ge5$ with $\ell\nmid q$. If $e=\operatorname{ord}_\ell(q)\in\{1,2\}$, the marked torus-source correspondence restricts to a height-zero correspondence on the principal block. Its actual normalizer quotient retains the Sylow-Weyl subgroup when $\ell=5,7$, and the same source models satisfy the ordinary and mixed block relations.
\end{lemma}
\begin{proof}
Let $\ell\ge5$, $\ell\ne p$, and $e=\operatorname{ord}_\ell(q)$.
We first record the scalar periods $e=1,2$. Put
$a=v_\ell(q^e-1)$ and $X=E_{7,\mathrm{sc}}(q)$. The basic degrees
of $W(E_7)$ are $2,6,8,10,12,14,18$. Thus the order calculation is
\[
 v_\ell(|X|)=a\,m_e+
 \sum_{\substack{d\in\{2,6,8,10,12,14,18\}\\ e\mid d}}
 v_\ell(d/e),\;
 m_e=\#\{d\mid e\mid d\}.
\]
In these two periods $m_e=7$. The extra summand is one for
$\ell=5,7$ and zero for $\ell>7$. We use the actual signed scalar
torus $T$, its $\ell$-part $A=T_\ell\cong(C_{\ell^a})^7$, and a
chosen Sylow subgroup $P$ of $X$.

Put $M=N_X(P)$. For $\ell>7$, $P=A$ and $M=N_X(T)$. For
$\ell=5,7$, let $Q\in\operatorname{Syl}_\ell(W(E_7))$. Then
$P=A\rtimes Q$, $A$ is characteristic in $P$, and $M\le N_X(T)$.
The signed torus and $A_7$ realization in the construction give
the following quotient, where $K=C_{T_{\ell'}}(Q)$ (and $Q=1$ when
$\ell>7$), namely
\(M/K\cong A\rtimes W_N,\;
 W_N=\begin{cases}
 W(E_7),&\ell>7,\\
 (C_5\rtimes C_4)\times S_3\times C_2,&\ell=5,\\
 (C_7\rtimes C_6)\times C_2,&\ell=7.
 \end{cases}\)
The complement is obtained after killing the indicated normal
$\ell'$-torus. The actual permutation, longest-element and Tits lifts
and their central returns are kept in the original normalizer. In the
negative scalar frame the field representative also retains the
return $U^f=n_0^{-1}$, with $n_0^2\in Z(X)$.

The action of $W_N$ on $A$ is faithful, so $C_{M/K}(A)=A$. The
normal-$\ell$-subgroup Brauer-pair argument in the source gives one
block of $M/K$, whose inflation is the principal sector. On the global
side the torus source is the unique Sylow-defect unipotent block in
these periods. Restricting the marked GM correspondence to
$\ell$-element parameters and the trivial $K$-weight gives the fixed
map
\(\operatorname{Irr}_0(B_0(X))\xrightarrow{\Omega_0}
 \operatorname{Irr}_0(B_0(M)).\)
The source distinction is significant here. The height-zero part is
selected inside the principal block, rather than by identifying the
whole principal block with the set of $\ell'$-degree characters.

For $e=1$, the global colour can be represented by $t\in A^*$ when
$\ell>7$, and by $t\in(A^*)^Q$ for $\ell=5,7$. Fusion of two
$Q$-fixed colours is adjusted inside their common stabilizer by Sylow
conjugacy. For $t\ne1$ the full centralizer $H^*=C_{X^*}(t)$
is a proper connected split Levi. The source uses its previously fixed
principal correspondence $\Phi_H$ and the same torus line on both
sides, namely
\(R_H^X(\widehat t\chi_H)\ \longleftrightarrow\
 \operatorname{Ind}_{N_H(P)}^{M}
      (\widehat t\,\Phi_H(\chi_H)).\)
The restoring elements, central fibers and source scalars are those of
the chosen full-centralizer and Clifford constructions. At $t=1$ the
same Weyl labels are used for $\ell>7$. For $\ell=5,7$ the cyclic-Sylow Weyl correspondence supplies the matching $W_N$ labels.
The two global $512$ labels can have values in $\mathbb Q(\sqrt q)$.
The construction uses their $\mathcal H_\ell$-fixed field and does not
replace it by $\mathbb Q$.

For $e=2$ the same marked correspondence and the negative torus are
used. Nonzero colours again use the indicated proper full-centralizer
sources. The global value-field bound is
$\mathbb Q(\mu_{\ell^a},\sqrt{-q})$. For nonzero colours it reduces to
$\mathbb Q(\mu_{\ell^a})$. In particular the two cuspidal zero-colour
characters are not assumed rational. The local source and its field
operator retain the actual negative-torus return.

The upper-block comparison treats positive field words fixing
the toral defect with the same source and Brauer pair. The resulting
Dade discrepancy is corrected on the common mixed system. In the
negative-period exceptional case $q=3^f$ with $f$ odd, the two
cuspidal characters are handled by the same finite-product virtual
character $\Xi$ based on the negative torus. The multiplicity
is $m=\pm512$, prime to the field-three quotient. If $W$ denotes its
isotypic multiplicity space and $c m\equiv1$ modulo the quotient order,
the selected extension is
\(\widehat\chi=\chi_0(\det W)^c.\)
On the scalar-action kernel $J$, the same finite-product
induction has principal toral source and an explicit product
parabolic. By \cite[Proposition 7.11]{RuhstorferSchaefferFryUnipotent},
its constituents lie in the principal covering block. Since
this layer is Dade-full, its $\chi$-isotypic part restricts as
$m\chi_J^\dagger$, where $\chi_J^\dagger$ is the unique principal
extension. The determinant selection above retains this
restriction. If $\chi_J^\dagger=\chi_0|_J\lambda$, then
$\det W|_J=\lambda^m$ and $cm\equiv1$ gives
$\widehat\chi|_J=\chi_J^\dagger$. Covariance comes from this
same finite-product character, so the block anchor and mixed
comparison belong to the same extension. The normal
outer $\ell$-extension uses the unique covering block. The local zero-colour extension uses the identity field
operator and the same principal toral sector, so its block
induces to the principal global block on $J$. The class-sum
criterion extends this equality through the Dade layer, and
Lemmas~\ref{lem:sylow-mixed-correction} and
\ref{lem:common-dade-error} combine these corrections for all
ordinary intermediate groups and inverse-factor coefficients. The central two-fiber and the diagonal
actor are transported through the same chosen adjoint parent.
\end{proof}

\begin{lemma}\label{lem:E7-good-scalar-nonprincipal}
Let $X=E_{7,\mathrm{sc}}(q)$ and $\ell\ge5$ with $\ell\nmid q$, and write $e=\operatorname{ord}_\ell(q)\in\{1,2\}$ and $a=v_\ell(q^e-1)$. The nonprincipal positive-defect unipotent sources of derived type $D_4$ or $E_6$ have source-preserving height-zero correspondences, retaining each actual source character, finite central gluing and field return. Their common ordinary models give the intermediate-block and mixed relations.
\end{lemma}
\begin{proof}
In period one the positive-defect sources besides the torus are the
$D_4[-1]$ source with central split rank three and relative group
$W(B_3)$, and two distinct $E_6[\zeta_3^j]$ sources, $j=1,2$, with
central split rank one and relative group $C_2$. The $X$-cuspidal
sources are defect zero in this range. For each positive-defect source
$(L,\lambda)$ the central-defect model gives
\(D=Z(L)^F_\ell,\; C_X(D)=L,\;
 M=N_X(D)=N_X(L).\)
The $D_4$ source carries the full triality action. The two cubic source
blocks remain distinct. For $t\in Z(L^*)^F_\ell$ put
$\theta_t=\widehat t\lambda$ and $I_t=M_{\theta_t}$. With the fixed
actual extension map $\Lambda$ and relative label $\eta$, the pairing is
\(\Omega\bigl(\chi(t,\eta)\bigr)=
 \operatorname{Ind}_{I_t}^{M}\bigl(\Lambda(\theta_t)\eta\bigr).\)
The relative groups have order prime to $\ell$. The source's HC and
Clifford degree formulas select all height-zero colours. For nonzero
$t$ the proper-Levi arrows use the same restoring element, source line
and $\eta$. At zero colour the source phases are $-1$ for $D_4[-1]$
and $\zeta_3^j$ for $E_6[\zeta_3^j]$. An extension phase $\alpha$ is
retained with $\alpha^f$ equal to the appropriate source phase. The
two sides compare using the same $\alpha$, without requiring it to be
fixed separately by Galois.

The positive-field block anchor uses the same source
extension and the same central-defect Brauer pair. For the cubic
sources, put $m=\operatorname{ord}_3(\ell)$. For the $D_4$ source put
$m=1$. The finite-source correction has values in
$\mu_{\ell^m-1}$ and is applied on the common mixed model. The common finite-HC column identifies the same source-labelled
covering block on the positive-field kernel. The displayed
$\mu_{\ell^m-1}$ correction extends its discrepancy on the
remaining quotient. Lemma~\ref{lem:common-dade-error} gives the
ordinary block relations for all coefficients. This is done in
each cubic source sector, so the two cubic blocks stay distinct.

In period two the rank-three nonprincipal source has derived type
$D_4$, but its character is $\phi_{13,02}$, not $D_4[-1]$. It is an
ordinary principal-series character with source root $1$. The actual
finite Levi retains its central gluing and satisfies
\[
 D=Z(L)_\ell\cong(C_{\ell^a})^3,\;
 C_X(D)=L,\; M=N_X(D)=N_X(L),\; M/L\cong W(B_3).
\]
For a colour $t=(x_1,x_2,x_3)$ the root restrictions are
$\pm2e_i$ and $\pm e_i\pm e_j$. If $k$ is the number of zero
coordinates and the nonzero signed equality classes have sizes
$m_1,\dots,m_r$, then
\(W_t\cong W(B_k)\times S_{m_1}\times\cdots\times S_{m_r}.\)
The full rational triality extension of $\phi_{13,02}$ and the
rational little-group models produce the same induced local formula
as above, with values in $\mathbb Q(\mu_{\ell^a})$. The corresponding
nonzero global colours are taken through their actual connected proper
centralizers, including the $\,{}^2E_6$ case. The source comparison
uses this whole extension, rather than independent choices for the
three triality generators.

The other two period-two positive-defect sources are the distinct
$\lambda_j={}^2E_6[\zeta_3^j]$, $j=1,2$. Here $D\cong C_{\ell^a}$,
$C_X(D)=L$, $N_X(D)/L\cong C_2$, and the actual opposition lift has
square in $Z(X)$. For nonzero $t$ its full dual centralizer is $L^*$.
The rank-one pairing is
\(\pm R_L^X(\widehat t\lambda_j)
 \;\longleftrightarrow\;
 \operatorname{Ind}_L^{N_X(D)}(\widehat t\lambda_j),
 \; t\sim t^{-1}.\)
At $t=1$, the two constituents of $R_L^X(\lambda_j)$ are paired with
the two $C_2$ twists of the chosen source extension. The actual
induction fixes the labels, including the possible Ennola change. The
source phase in $\mathbb Q(\zeta_3)$ is retained on both sides.

For these period-two sources the ordinary field construction
uses one product-Levi virtual character and the same source comparison
on both sides. Its relative multiplicity is $\pm1$ in the rank-one
case. For the rank-three $D_4$ source, the rational full-triality
model supplies the common field needed for the root-free odd-layer
argument. The condition $2f_2\mid(\ell-1)$ supplies the two-layer correction, and the outer $\ell$-layer uses unique covers.
The common source and the relative multiplicity $\pm1$ retain
the same ordinary extension in the product construction. Apply
Lemma~\ref{lem:remaining-exponent-correction} on the two-layer
and Lemma~\ref{lem:sylow-mixed-correction} to combine it with
the odd layers. Lemma~\ref{lem:common-dade-error} then gives all
intermediate-block identities and coefficients. The central
quotient and inflation use the actual unipotent fibre.
\end{proof}

\begin{lemma}\label{lem:E7-good-period36-principal}
Let $X=E_{7,\mathrm{sc}}(q)$, $\ell\ge5$ and $e=\operatorname{ord}_\ell(q)\in\{3,6\}$. The source-preserving marked correspondence is blockwise on the principal block. The global and local value fields and the actual cubic-torus field return give a common mixed pair with all ordinary intermediate-block relations.
\end{lemma}
\begin{proof}
Let $e\in\{3,6\}$ and set $\delta=1$ for $e=3$ and $\delta=-1$
for $e=6$. With $u=\delta q$ and
$a=v_\ell(\Phi_3(u))$, the signed cubic-torus construction
has
\[
 |T|=(q-\delta)\Phi_3(\delta q)^3,\;
 P=T_\ell\cong(C_{\ell^a})^3,\;
 C_X(P)=T,\; M=N_X(P)=N_X(T).
\]
Here $\ell\ge7$ and $P$ is an actual Sylow subgroup. The relative
group $W=M/T$ has reflection degrees $6,12,18$ and order
$1296=2^4 3^4$. Its construction is on the same integral root datum
for both parities of $q$. In even characteristic use the
corresponding GM associated representations on this same signed
torus and relative group. If $K=T_{\ell'}$, the
faithful action on $P$ gives $C_{M/K}(P)=P$, and the normal-$\ell$ argument identifies the unique block of $M/K$ with the
principal sector of $M$.

The chosen GM correspondence preserves the torus source and its
semisimple parameter. Thus trivial $K$-weight on the local side
corresponds to an $\ell$-element parameter on the global side, and the
same correspondence restricts to
\(\operatorname{Irr}_0(B_0(X))\xrightarrow{\Omega}
 \operatorname{Irr}_0(B_0(M)).\)
The torus datum is the unique unipotent source of Sylow defect in
these two periods. The nonprincipal sources below have their own
smaller defect and are not assigned the endpoint $M$.

The local quotient has exponent dividing $1296\ell^a$, so all its
character values lie in $\mathbb Q(\mu_{1296\ell^a})$. The global field bounds for zero and nonzero colours give the common field
\(F_a=\mathbb Q(\mu_{1296\ell^a},\sqrt p).\)
For nonzero $t$, the global construction uses the same connected
proper full centralizer, central line $\widehat t$, and fixed
$A$-, $D$- or $E_6$-source correspondence on the two sides. This
field is an upper bound. Its roots need not all be fixed individually
by $\mathcal H_\ell$.

Writing $r=\operatorname{ord}_\ell(p)$ gives
$r/(r,f)=e$ and, for both periods, $3f_3\mid(\ell-1)$. In period six
one also has $2f_2\mid(\ell-1)$. In the upper comparison, odd
field layers of prime order at least five, other than $\ell$, use the
common-field root-free extension. The two- and three-layers in period
six use the indicated exponent bounds. The cyclic outer
$\ell$-extension uses its unique covering block. These steps use the
original mixed pair and the Dade correction. The value-field
bound alone is not the block comparison.

For period three the source treats the two-layer separately. Let
$f=mf_0$, where $m=f_2$ and $f_0$ is odd. In the cubic-torus
frame choose the actual order-three lift $n$ and a field representative
$g$ of order $m$, acting on $P$ by a scalar $z$ of order $h$. Then
$h\mid(\ell-1)$ and $J=\langle g^h\rangle$ fixes $P$ pointwise. The
relevant outer two-inertia satisfies
\(\exp(E_2/J)\mid\operatorname{lcm}(2,h)\mid(\ell-1).\)
The comparison uses an auxiliary prime dividing
$\Phi_3(p^{f_0})$ and different from three, together with the same
cyclic product and toral induction at both primes. The auxiliary
principal extension is unique. Its restriction to $J$ lies in the
target principal block by the same product construction and the
source Brauer pair. At zero colour the local field operator
is chosen as $1$ in that model, at nonzero colour the same $J$-anchor
is transported through the fixed proper-centralizer source. The
resulting discrepancy is trivial on $J$ and is corrected on $E_2/J$.
The common product identifies the original extensions on $J$,
and the source Brauer pair gives their block identity there.
Lemma~\ref{lem:remaining-exponent-correction} applies to
$E_2/J$, whose exponent divides $\ell-1$ by the displayed
bound. Thus period three requires no further bound on $f_2$.
\end{proof}

\begin{lemma}\label{lem:E7-good-period36-cyclic}
Let $X=E_{7,\mathrm{sc}}(q)$, $\ell\ge5$ and $e=\operatorname{ord}_\ell(q)\in\{3,6\}$. For each of the six nonprincipal positive-defect unipotent sources listed below, the defect group is cyclic and the actual relative group is $C_6$. The source-root correspondence preserves the actual longest-element return and has the stated joint ordinary--$\mathcal H_\ell$ comparison and intermediate-block relations.
\end{lemma}
\begin{proof}
The nonprincipal positive-defect sources for periods three
and six have relative group $C_6$ and cyclic defect. For $e=3$ they
are the $\,{}^3D_4[-1]$ source and the two distinct $A_5$ sources
$\phi_{42}$ and $\phi_{2211}$. For $e=6$ they are the
$\,{}^3D_4$ source $\phi_{2,1}$ and the two distinct $\,{}^2A_5$
sources $\phi_{42}$ and $\phi_{2211}$. Their central torus factors
are respectively $q^3-1$ or $\Phi_3(q)$ in period three, and
$q^3+1$ or $\Phi_6(q)$ in period six. The two $\,{}^3D_4$ source
characters are kept distinct.

For each source $(L,\lambda)$, with its actual finite central gluing,
the local data are
\[
 D=Z(L)_\ell\cong C_{\ell^a},\; C_X(D)=L,\;
 M=N_X(D)=N_X(L),\; M/L\cong C_6.
\]
Put $u=q$ in period three and $u=-q$ in period six. On the
$\ell^a$-torsion, $u^2+u+1=0$ and the quantities
$2,3,1-u,1-u^2,1+u,1+u^2$ are units. The root restrictions
place a central colour on the line $x(1,u,u^2)$. These unit factors
show that a nonzero colour has full dual centralizer $L^*$. Thus its
global character is the specified signed induction
\(\chi_t=\epsilon_X\epsilon_L R_L^X(\widehat t\lambda),\)
and its local partner is obtained from the same source and colour by
Clifford induction. The $C_6$ action is faithful on $D$, so nonzero
colours are taken modulo its actual orbits.

The longest-element representative sends $t$ to $t^{-1}$ and
stabilizes the rational source $\lambda$, while its actual square
remains in the finite model. It follows in this construction
that the nonzero-colour characters are real. For zero colour, the
source support in the cited BMM and Feit tables gives rational
constituents. This identifies the zero-colour value field as
well, so the real-pair argument applies to the entire block.
The resulting real cyclic blocks use the previously fixed rooted
normalizer-chain pairing and its full mixed and ordinary
upper-block construction of Proposition~\ref{sec:D-cyclic-Sylow-pair}. Its rooted relative complex gives the prime-to-$\ell$ block anchor, and the same source extension gives the outer-$\ell$ anchor. Lemma~\ref{lem:sylow-mixed-correction} joins these at the actual normalizer, retaining the common central scalar for the central quotient.
\end{proof}

\begin{lemma}\label{lem:E7-good-period4-sources}
Let $X=E_{7,\mathrm{sc}}(q)$, $\ell\ge5$ and $\operatorname{ord}_\ell(q)=4$. The four unipotent source blocks with derived source $A_1(q)^3$ have separate height-zero correspondences preserving their $A_1$-character tuples. The rational tensor source models, relative reflection models and marked field returns give the ordinary and mixed block relations on each of the four blocks.
\end{lemma}
\begin{proof}
Let $e=4$ and $a=v_\ell(q^2+1)$. The source is
$L=C_X(P)$ with derived type $A_1(q)^3$ and
\[
 P=Z(L)_\ell\cong(C_{\ell^a})^2,\;
 M=N_X(P)=N_X(L),\; M/L\cong G_8,\; |G_8|=96.
\]
All four positive-defect unipotent blocks have this Sylow defect. They
are distinguished by the number of Steinberg factors in the source
tuple
\(\lambda_j=\operatorname{St}^{\otimes j}\otimes
                 1^{\otimes(3-j)},\; j=0,1,2,3,\)
where positions are taken up to the actual normalizer permutation.
For $M_j=M_{\lambda_j}$ the relative inertia groups are
\(M_j/L\cong\begin{cases}
 G_8,&j=0,3,\\
 G(4,1,2),&j=1,2,
 \end{cases}
 \; |G(4,1,2)|=32.\)
The case $j=0$ is principal. The other three are separate blocks,
not parts of that principal block. For $j=1,2$ the local construction
induces from the actual source inertia $M_j$ to $M$.

The $A_1$ trivial representation and the augmentation of the
$\mathbb P^1(\mathbb F_q)$ permutation module supply rational models
for $1$ and $\operatorname{St}$. Tensor permutations of equal factors
give the actual extension $\Lambda_j$ to $M_j$, with central
isogeny fibers and representative returns retained. The source fiber
after removing this Fong factor has normal defect $P$ and relative
group $M_j/L$. The corresponding block is then induced to $M$.

Both relative reflection groups have models over $\mathbb Q(i)$. The
stabilizer argument lifts an arbitrary torus weight to a fixed
vector by a Reynolds projection. Its stabilizer is a reflection
subgroup. The cited splitting-field theorem therefore places
the characters of this stabilizer in $\mathbb Q(i)$. Together with $\Lambda_j$ and the torus
line this gives the uniform local bound
$\mathbb Q(\psi)\subseteq\mathbb Q(\mu_{4\ell^a})$.
For nonzero dual colours the root restrictions give either
$L^*$ or a proper $\,{}^2D_4A_1$ Levi as full centralizer. The
corresponding source gives the same global bound. At zero colour the
specified $d$-Harish--Chandra labels give the rational source packets.

The marked correspondence preserves the tuple, and therefore gives
four separate maps
\(\operatorname{Irr}_0(B_j)\xrightarrow{\Omega_j}
               \operatorname{Irr}_0(b_j),\; j=0,1,2,3.\)
The same tensor model transports any permutation of positions. The
common field above contains no roots of prime order dividing the
odd outer layer other than $\ell$. Thus the root-free extension
construction applies on each of those layers. The order identity gives
$4f_2\mid(\ell-1)$ for the two-layer correction. The cyclic outer
$\ell$-layer uses the unique covering block, followed by the common Sylow and class-sum corrections. The source-labelled pair is unchanged in these corrections.
Lemma~\ref{lem:sylow-mixed-correction} combines them, and
Lemma~\ref{lem:common-dade-error} gives every intermediate-block
relation and coefficient. Restore the actual central quotient
on the common unipotent fibre.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:E7-good-unipotent-construction}.
Lemma~\ref{lem:E7-good-scalar-principal} proves the principal-block assertion in periods $1$ and $2$.

Lemma~\ref{lem:E7-good-scalar-nonprincipal} proves the nonprincipal-source assertion in these periods.

Lemma~\ref{lem:E7-good-period36-principal} proves the principal-block assertion in periods $3$ and $6$.

Lemma~\ref{lem:E7-good-period36-cyclic} gives the six cyclic nonprincipal sources in these periods.

Lemma~\ref{lem:E7-good-period4-sources} treats the four period-four blocks. These are all the sources in the statement.
\end{proof}

\section{Blocks with $A_5A_2$ sources}\label{sec:e7-a5a2}
\begin{proposition}\label{prop:E7-A5A2-good-construction}
Let $X=E_{7,\mathrm{sc}}(q)$ with $3\nmid q$, and let $s$ be an isolated dual parameter of order $3$ with connected type $A_5A_2$. For every $\ell\ge5$ with $\ell\nmid q$, the associated blocks admit height-zero correspondences satisfying the ordinary and mixed block relations, with the actual central kernel, finite-point cokernel and adjoint parent fibres retained.
\end{proposition}
\begin{lemma}\label{lem:E7-A5A2-scalar}
Let $X=E_{7,\mathrm{sc}}(q)$, with $3\nmid q$, and let $s$ be the isolated cubic parameter of type $A_5A_2$. Put $\epsilon\equiv q\pmod3$, $\epsilon\in\{1,-1\}$ and $Q=\epsilon q$. If $\ell\ge5$ divides $Q-1$, the signed scalar source has the actual defect and normalizer described below. Its cubic-line pairing preserves the height-zero cut, both adjoint parents and the ordinary and mixed comparisons.
\end{lemma}
\begin{proof}
Suppose $d=1$ and put $a=v_\ell(Q-1)$. Let $T$ be the signed scalar
torus, $A=T_\ell\cong(C_{\ell^a})^7$ and $M=N_X(T)$. The cubic
torus character $\kappa$ has inertia $I=N_X(T)_\kappa$ with
\(I/T\cong V=S_6\times S_3,\; \bigl(\lvert M\rvert/\lvert I\rvert\bigr)=672.\)
Neutral coroot tori lie in $\ker\kappa$, so the neutral Tits
model gives a genuine extension $\Lambda$ to $I$ and a source quotient
$A\rtimes V$. The actual Fong--Reynolds induction from $I$ to $M$
retains the index $672$ and the finite central fibers.

For $\ell\ge7$ the selected block defect is $D=A$. For $\ell=5$ the
determinant-one permutation lift $c_5$ has order five and
\(D=A\rtimes\langle c_5\rangle,\;
 |A^{c_5}|=5^{3a}.\)
An abelian subgroup of $D$ not contained in $A$ has order at most
$5^{3a+1}<5^{7a}$. Hence $A$ is the unique largest abelian subgroup
of $D$. Consequently $N_X(D)\le M$. The local endpoint is the
proper subgroup $M$, containing the actual defect normalizer. It is
not identified with $N_X(D)$.

For $x\in\operatorname{Irr}(A)$ and a rational Specht label
$\eta\in\operatorname{Irr}(V_x)$, let $I_x$ be the source inertia and
let $\Lambda_x$ extend the same $\kappa x$. The local character
and its height are
\(\psi_{x,\eta}=\operatorname{Ind}_{I_x}^{M}(\Lambda_x\eta),\;
 h_b(\psi_{x,\eta})=v_\ell\bigl(\bigl(\lvert V\rvert/\lvert V_x\rvert\bigr)\eta(1)\bigr).\)
The Jordan and $q$-hook formulas in the source give, for the
corresponding global character,
\(\chi_{x,\eta}(1)_\ell=
 \frac{|X|_\ell}{|C_{X^*}(s)^F|_\ell}
 \bigl(\bigl(\lvert V\rvert/\lvert V_x\rvert\bigr)\eta(1)\bigr)_\ell.\)
The height-zero parameters on both sides are those for which the last
factor is one. For $\ell=5$ one may choose the colour fixed by a
Sylow-five subgroup of $V$. For $\ell\ge7$ all toral colours are
allowed. In particular, at $\ell=7$ the ambient character degree can
be divisible by seven even though its height in this block is zero.
The common pairing is $\chi_{x,\eta}\leftrightarrow\psi_{x,\eta}$,
using the same cubic source, colour, Specht label and restoring word.

When coefficient conjugation inverts $\kappa$, the source model uses
opposition to restore it and simultaneously sends $x$ to $-x$. The
canonical odd-order adjoint parent fixes the diagonal comparison. The
other quadratic fiber is transported by the common quotient line.
The odd-layer argument uses the real-pair source model. If
$f$ is even, the positive scalar frame instead uses the same ordinary
HC source and its full Specht multiplicity space, a field subgroup
$J$ fixing $D$ supplies the toral Brauer-pair anchor, and the remaining
two-quotient has exponent dividing $\ell-1$. The source-Hom construction uses the same full Specht space
on both sides, and the toral Brauer pair identifies its covering
block on $J$. Lemma~\ref{lem:remaining-exponent-correction}
therefore extends the correction over the remaining two-quotient.
Lemmas~\ref{lem:sylow-mixed-correction} and
\ref{lem:common-dade-error} give the relation at every ordinary
intermediate subgroup and for every inverse-factor coefficient.
\end{proof}

\begin{lemma}\label{lem:E7-A5A2-period2}
In the cubic $A_5A_2$ source of Lemma~\ref{lem:E7-A5A2-scalar}, assume $d=\operatorname{ord}_\ell(\epsilon q)=2$. The two sources of weights $(3,1)$ and $(3,0)$ give distinct blocks $B_4,B_3$. Their actual Levi extensions and relative labels give source-preserving height-zero correspondences with the same ordinary and mixed block comparisons.
\end{lemma}
\begin{proof}
Suppose $d=2$ and $a=v_\ell(q+\epsilon)$. The sources of weights
$(3,1)$ and $(3,0)$ define distinct blocks, denoted $B_4$ and $B_3$.
Their respective derived Levi types and relative inertia groups are
\[
 \begin{array}{c|c|c|c}
 &L_r'&D=Z(L_r)_\ell&I_r/L_r\\ \hline
 B_4&A_1^3&(C_{\ell^a})^4&W(B_3)\times W(A_1)\\
 B_3&D_4&(C_{\ell^a})^3&W(B_3).
 \end{array}
\]
Here $C_X(D)=L_r$, $M=N_X(D)=N_X(L_r)$ and
$I_r=N_X(L_r,\lambda_r)\le M$. The source inertia and its
Fong--Reynolds induction to $M$ are retained. For $\epsilon=-1$ the
ambient ordinary period is one. For $\epsilon=1$ it is two, and the
same rational root datum is transported with the negative scalar
mark. The two good-prime blocks are not merged using the separate
prime-two classification.

For $B_4$, the actual Levi model has three rank-one factors and
one central factor. Its source is
$\lambda_4=\rho_1\otimes\rho_2\otimes\rho_3\otimes1$. For
$\epsilon=-1$ the $\rho_i$ are the specified cubic regular cuspidal
$\mathrm{GL}_2(q)$ sources, and for $\epsilon=1$ their transported
$\mathrm{GU}_2(q)$ counterparts are cubic principal sources. The
specified source operators include two literal factor swaps and the
operator induced by $\operatorname{diag}(1,-1)$ on all three derived
factors. Their squares and products are the actual central returns.
The cubic central characters make the chosen source operator square
to one. A nonzero $\ell$-colour is then added as an odd-order central
line, without setting that colour equal to the trivial line.

For $B_3$, the source $\lambda_3$ is the nonunipotent cubic $D_4$
source with Jordan label $\phi_{21}$. In the negative sign its dual
derived centralizer is $\,{}^2A_2$ and the source is ordinary
cuspidal. In the positive sign the corresponding $A_2$ source is
ordinary principal-series. The negative-sign extension uses the
rank-one HC comparison, while the positive-sign model retains the full
graph-stable multiplicity space. In particular, this source is not
replaced by a unipotent $D_4$ cusp.

In both ranks the fixed extension $\Lambda_r$, the colour $x$ and the
relative little-group label $\eta$ determine the local character by
induction from the corresponding inertia subgroup. The global source
and the local Fong model use the same $x$ and $\eta$, including
nonzero colours and actual field returns. The construction
establishes real global and local pairs and uses their unique real
extensions on odd outer layers. For $f$ even one has $\epsilon=1$,
$q$ is a square and $2f_2\mid(\ell-1)$. The same rational
source-Hom and actual return matrices give the mixed two-layer model.
The exponent bound permits the two-layer correction of
Lemma~\ref{lem:remaining-exponent-correction}. Combine it with
the unique real odd-layer extensions using
Lemma~\ref{lem:sylow-mixed-correction}. Then
Lemma~\ref{lem:common-dade-error} gives all ordinary intermediate
block identities and coefficients for this chosen pair.
\end{proof}

\begin{lemma}\label{lem:E7-A5A2-period3}
In the cubic $A_5A_2$ source of Lemma~\ref{lem:E7-A5A2-scalar}, assume $d=\operatorname{ord}_\ell(Q)=3$, where $Q=\epsilon q$. The noncyclic source of weights $(2,1)$ has the source-labelled height-zero correspondence described below. The actual cubic line and Brauer pair give its ordinary outer-layer block comparison, including the high field-two layer, without changing the mixed pair.
\end{lemma}
\begin{proof}
Suppose $d=3$, put $a=v_\ell(Q^2+Q+1)$, and keep the original marked
torus. The single noncyclic source has weights $(2,1)$ and
\[
 |T|=(q-\epsilon)\Phi_3(\epsilon q)^3,\;
 D=T_\ell\cong(C_{\ell^a})^3,\;
 C_X(D)=T,\; M=N_X(D)=N_X(T).
\]
The three-cycle lift is built from three commuting order-three
root lifts. For the cubic source $\kappa$ its inertia $I$ satisfies
\(I/T\cong(C_3\wr S_2)\times C_3,\; |I/T|=54,
 \; \bigl(\lvert M\rvert/\lvert I\rvert\bigr)=24.\)
The character $\kappa$ is the restriction of the given genuine cubic
source character. Its finite central fibers and the index-$24$ Fong
induction remain in the model.

For $x\in D^*$, a fixed torus extension $\widehat\theta_x$ and a
little-group label $\eta\in\operatorname{Irr}(V_x)$, the local
character is
\(\psi_{x,\eta}=\operatorname{Ind}_{I_x}^{M}
        (\kappa|_{I_x}\widehat\theta_x\eta).\)
Wreath and Specht models supply the labels in $\mathbb Q(\zeta_3)$.
The original source-labelled correspondence uses the same signed
three-quotient and restricts to the entire height-zero block, not
only the zero-colour labels. Nonzero colours pass through their
connected proper full centralizer with the same $\kappa$-source and
restoring elements. Both sides have values in
$F_a=\mathbb Q(\mu_{3\ell^a})$, local labels may be nonreal, so the
period-two real-pair argument is not substituted here.

For the outer comparison, $3f_3\mid(\ell-1)$ handles the
three-layer after the mixed pair is fixed, odd prime layers at least
five other than $\ell$ use the common-field root-free comparison, and
the outer $\ell$-layer uses the unique covering block. The marked
field operator retains its return $V^f=n^{-1}$ and the corresponding
cubic source phase.

The high field-two layer uses the later construction. Write
$f=mf_0$, $m=f_2$, and choose the actual field lift $g$ whose action
on $D$ has order $h\mid(\ell-1)$ and whose opposition correction
fixes $\kappa$. For the even case set
\(\Gamma=\langle g^2\rangle,\;
 J=\ker(\langle g\rangle\curvearrowright D)\cap\Gamma
   =\langle g^{\operatorname{lcm}(2,h)}\rangle.\)
Then the two-inertia quotient satisfies
$\exp(E_2/J)\mid\ell-1$. The choice of the positive even field power
is made inside the original marked model, including its inner
returns.

The disconnected product induction in the nonunipotent
source comparison uses the same cubic line $\widehat\kappa$ and the
actual Brauer pair $(D,\widehat c_\kappa)$. Its zero-colour
multiplicity identity is
\(\mathcal R_{\chi_\omega}=c_\omega\widehat\chi_\omega,
 \; c_\omega=\pm\omega(b)\ne0,
 \; b=((123)(456),(123)).\)
The whole Specht multiplicity space and its cycle trace fix this
identity on the field components, not merely on $X$. On $J$ the nonunipotent basic-set and block-connection argument below places this same
extension in the block specified by $(D,\widehat c_\kappa)$. The
local Fong extension uses the same source line. For a nonzero colour,
the argument first takes the same zero-source block in the
proper centralizer and then uses the $d_1$ identity and signed
irreducibility of the full-centralizer induction. It does not infer
block membership from positivity of a virtual induction.

Accordingly the discrepancy is trivial on $J$, and the
remaining quotient correction is a mixed-fixed line with values in
$\mu_{\ell-1}$. For the block connection on $J$, the common product has an
explicit stable torus and parabolic. Its neutral type-$A$
coefficient is $c_\omega=\pm\omega(b)\ne0$, where $b$ has
the retained three-cycle marks. Every field-position cycle has
two-power length, so its unit power sends $b$ to a conjugate
of $b$ or $b^{-1}$. The full Specht tensor-cycle trace is
therefore still $c_\omega$ on every component. Thus the product
selects the original canonical extension, and the source
Brauer pair puts it in the block labelled by $\widehat\kappa$.
For nonzero colour, first remove the common primary line in
its actual proper centralizer, apply this same comparison, and
restore the line. Its reduction is $1$. This proves the
$J$-anchor for every colour. Apply
Lemma~\ref{lem:remaining-exponent-correction} and then
Lemma~\ref{lem:common-dade-error} to obtain the upper-block
relation with all coefficients. The common
central fiber and both adjoint parent choices are carried along the
same correspondence.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:E7-A5A2-good-construction}.
Let $X=E_{7,\mathrm{sc}}(q)$, $q=p^f$, with $p\ne3$. Fix the
isolated dual parameter $s$ of order three and write
$\epsilon\in\{1,-1\}$ for the sign congruent to $q$ modulo three.
Its connected centralizer has rational derived type $A_5A_2$ for
$\epsilon=1$ and $\,{}^2A_5{}^2A_2$ for $\epsilon=-1$. Throughout
this subsection $\ell\ge5$, $\ell\ne p$, $Q=\epsilon q$ and
$d=\operatorname{ord}_\ell(Q)$. The $\mu_3$ central kernel, the
finite-point cokernel and the usual two-cover are retained in the
actual source and parent models. Their orders are prime to $\ell$,
but their scalar and field returns are not discarded.

The Jordan block datum uses $d$-cores $\gamma_6,\gamma_3$ and
weights $w_6,w_3$ satisfying
\(6=|\gamma_6|+dw_6,\; 3=|\gamma_3|+dw_3.\)
For $d>1$ the relevant wreath permutation parts are $\ell'$-groups,
and the toral defect rank is $w_6+w_3$. The noncyclic source families
are the single rank-seven scalar source for $d=1$, the two sources of
weights $(3,1)$ and $(3,0)$ for $d=2$, and the source of weights
$(2,1)$ for $d=3$. The remaining positive-defect sources in this
connected isolated family are cyclic. Their treatment uses the
same real cyclic-block normalizer chain, and defect-zero endpoints use
the identity. These degree and core equations give the source list used
below. We construct the mixed pair and its ordinary block
relations separately on each listed source.

Lemma~\ref{lem:E7-A5A2-scalar} treats the signed scalar source.

Lemma~\ref{lem:E7-A5A2-period2} treats the two distinct signed period-two source blocks.

Lemma~\ref{lem:E7-A5A2-period3} treats the signed period-three source, including the high field-two layer. Together with the cyclic and zero-weight cases, this proves the assertion.
\end{proof}

\section{Blocks with $A_1D_6$ sources}\label{sec:e7-a1d6}
\begin{proposition}\label{prop:E7-A1D6-odd-construction}
Let $X=E_{7,\mathrm{sc}}(q)$ with $q$ odd, and let $s$ be an isolated dual involution of connected type $A_1D_6$. At odd primes $\ell\nmid q$, the two $3$-block sources and the good-prime noncyclic source blocks admit height-zero correspondences satisfying the ordinary and mixed block relations on both adjoint parent fibres.
\end{proposition}
\begin{lemma}\label{lem:E7-A1D6-three}
Let $X=E_{7,\mathrm{sc}}(q)$, with $q$ odd and $3\nmid q$, and let $s$ be the isolated dual involution of type $A_1D_6$. The semisimple torus source and the nonsemisimple $D_4$ three-block source admit the actual source-preserving height-zero comparisons described below. Their quadratic lines and actual source corners give the common mixed pair and the ordinary block relations on both adjoint parents.
\end{lemma}
\begin{proof}
Assume $p\ne3$, choose $\epsilon\equiv q\pmod3$ and put
$a=v_3(q-\epsilon)$. For the semisimple source, let $T$ be the signed
scalar torus, $A=T_3\cong(C_{3^a})^7$, and let $\kappa$ be the
quadratic torus character dual to $s$. The inertia and its
permitted local endpoint are
\[
 M=N_X(T),\; I=N_X(T)_\kappa,\;
 I/T\cong V=W(D_6)\times W(A_1),\; \bigl(\lvert M\rvert/\lvert I\rvert\bigr)=63.
\]
In the six $D_6$ coordinates take $Q=\langle(123),(456)\rangle$.
The actual commuting order-three lifts give
\(D=A\rtimes Q,\; Q\cong C_3^2,\; |D|=3^{7a+2}.\)
If an abelian subgroup $U\le D$ has image of rank one in $Q$, the
fixed-space bound is $|U|\le3^{5a+1}$. If its image has rank
two, $|U|\le3^{3a+2}$. Both are smaller than $|A|=3^{7a}$.
Thus $A$ is the unique largest abelian subgroup of $D$, and
$N_X(D)\le M$. The source Brauer pair links the $I$-sector to the
$M$-block by the actual index-$63$ Fong induction, $M$ is not asserted
to equal $N_X(D)$.

The quadratic source is trivial on neutral coroot tori, so the
specified neutral Tits section gives a genuine extension $\Lambda$ of
$\kappa$. The resulting source corner has model $A\rtimes V$. The
finite two-returns are still carried by $\Lambda$. For
$x\in A^*$, $\eta\in\operatorname{Irr}(V_x)$, and the canonical
three-primary extension $\theta_x^+$, the local character is
\[
 \psi_{x,\eta}=\operatorname{Ind}_{I_x}^{M}
       (\Lambda|_{I_x}\theta_x^+\eta),\;
 h_b(\psi_{x,\eta})=0\iff3\nmid\bigl(\lvert V\rvert/\lvert V_x\rvert\bigr)\eta(1).
\]
After $V$-conjugacy the colour can be chosen $Q$-fixed,
\(x=(u,u,u,v,v,v,w),\)
still modulo the full $V$-orbit. The classical $A_1D_6$ source
distribution and degree comparison give the same height criterion on
the global side and fix the pairing by the same $(x,\eta)$. The
index-$63$ induction contributes a factor $3^2$, indeed the global height-zero degrees have three-part $9$, so the ambient
three-prime-degree cutoff cannot be substituted for this block domain.
The classical centralizer is treated in its own good-prime source
model. No good-prime assumption for $E_7$ at three is made.

On the whole source quotient $K=A\rtimes V$, the action of the Hall
$3'$ part $E_0$ of the outer inertia is inner in the actual
toral/Tits frame. Here $-I\in V$, $Z(K)=1$, and the field scalar modulo
$\{\pm1\}$ has three-power image. The section argument keeps its
two-primary returns and does not invoke a coprime $H^1(V,A)$ argument,
since $3$ divides $|V|$. For the actual upper source quotient the
unique implementing elements give $\Gamma\cong K\times E_0$.
The source-block and normalizer comparison therefore takes the
Dade image to all of $E_0$. The mixed-fixed error line satisfies
$\tau^3=\tau$, so $\tau^2=1$ and the prescribed correction is
$\tau$ itself. The cyclic outer three-layer uses the unique covering
block. The product decomposition gives a separate covering block
for each line of $E_0$, and hence the full Dade image on this
layer. The same-source mixed comparison makes its canonical
error $\tau$ invariant, so the displayed identity gives the
sign correction on the whole $E_0$. Extend it trivially on the
outer three-part and apply Lemma~\ref{lem:common-dade-error}.
This gives all coefficients while preserving both
involution-parent fibres.

The second three-block is the nonsemisimple $D_4$ source. Its actual
Levi $L$ has
\[
 A=Z(L)_3\cong(C_{3^a})^3,\; D=A,\;
 M=N_X(D)=N_X(L),\; M/L\cong W(B_3).
\]
Write $\lambda=\kappa_s\lambda_0$, with $\kappa_s$ the quadratic
line. For $\epsilon=1$, $\lambda_0$ is the specified $D_4$ cuspidal
source with Frobenius phase $-1$. For $\epsilon=-1$ it is
$\phi_{13,02}$, an ordinary principal-series source. Its inertia
$I=N_X(L,\lambda)$ has
\(I/L\cong W(B_2)\times W(A_1),\; \bigl(\lvert M\rvert/\lvert I\rvert\bigr)=3.\)
The index-three induction is part of the local correspondence. The
genuine quadratic and $D_4$ source extensions give, on the selected
source corner,
\(\mathcal O I c\simeq
 \operatorname{Mat}_n\bigl(\mathcal O[A\rtimes
       (W(B_2)\times C_2)]\bigr).\)
For each colour $x$ and little-group label $\eta$, use the same
source extension, $\theta_x^+$ and $\eta$, and induce from $I_x$ to
$M$. All the relative stabilizers here have three-prime order, so the
parametrization covers the whole local block at height zero.
The global classical-source distribution uses the same colours and
labels. The source phase is common to the two models and is not
required to be individually Galois-fixed. For the upper extension, use this same source operator on
the global HC multiplicity space and the local $\eta$ space.
The neutral-reflection matrices are transported together, so
their mixed factors agree. The product/inner-action description
of the source corner gives the Dade correction on the actual
inertia, and Lemma~\ref{lem:common-dade-error} supplies all
upper blocks and coefficient spaces.
\end{proof}

\begin{lemma}\label{lem:E7-A1D6-good-scalar}
Let $X=E_{7,\mathrm{sc}}(q)$ and $s$ be the $A_1D_6$ involution source, with $q$ odd. For $\ell\ge5$, $\ell\nmid q$ and $\operatorname{ord}_\ell(q)\in\{1,2\}$, the torus and $D_4$ source models give the source-labelled height-zero pairings with their actual defect groups, central scalars and ordinary and mixed block relations.
\end{lemma}
\begin{proof}
Let $\ell\ge5$, $\ell\ne p$, and $e=\operatorname{ord}_\ell(q)$
be one or two. Put $\epsilon=1$ for $e=1$, $\epsilon=-1$ for $e=2$,
and $a=v_\ell(q-\epsilon)$. In each period the classical
source classification has two positive-defect data, namely the quadratic
torus source and a quadratic $D_4$ source. For the latter the
$e=1$ source is $\kappa$ times the $D_4$ cusp. For $e=2$ it is
$\kappa\phi_{13,02}$. The corresponding inertia quotients are
$W(D_6)\times C_2$ and $W(B_2)\times C_2$, respectively.

For the torus source, $A=T_\ell\cong(C_{\ell^a})^7$,
$M=N_X(T)$, $I=N_X(T)_\kappa$, and $\bigl(\lvert M\rvert/\lvert I\rvert\bigr)=63$. The actual defect is
$A$ for $\ell\ge7$, while for $\ell=5$ it is
$D=A\rtimes\langle(12345)\rangle$. The five-cycle fixed-space bound
$|U|\le5^{3a+1}<5^{7a}$ for abelian $U\not\le A$ makes $A$
characteristic in $D$, and hence $N_X(D)\le M$. For the $D_4$
source, $D=Z(L)_\ell\cong(C_{\ell^a})^3$,
$M=N_X(D)=N_X(L)$, $M/L=W(B_3)$ and the actual source inertia has
index $\bigl(\lvert M\rvert/\lvert I\rvert\bigr)=3$. These two local endpoints and their Fong indices
are kept distinct.

The same neutral quadratic extension and the genuine $D_4$ source
extension yield the respective source models $A\rtimes V$. The
whole-colour local formula is
\(\psi_{x,\eta}=\operatorname{Ind}_{I_x}^{M}
       (\Lambda|_{I_x}\theta_x^+\eta),\;
 h_b(\psi_{x,\eta})=0\iff
 \ell\nmid\bigl(\lvert V\rvert/\lvert V_x\rvert\bigr)\eta(1).\)
For the toral source at $\ell=5$, the colour may be chosen
$(u,u,u,u,u,v,w)$ and is still taken modulo $V$. Otherwise $V$ is an
$\ell'$-group and the relative degree condition is automatic. The
classical Jordan block map and source degree comparison use the
same $(x,\eta)$ on the global side. The actual $D$ and the block
height remain in the formula even if the ambient character degree is
not prime to $\ell$.

The positive-period source uses ordinary HC and its complete relative
multiplicity spaces. The $D_4$ cusp retains its phase $\alpha^f=-1$
on both sides. The negative-period $\phi_{13,02}$ source has ordinary
root $1$ and uses its specified rational graph extension. Odd outer
layers use the real-pair comparison. For $e=2$,
$2f_2\mid(\ell-1)$ supplies the two-layer correction after the
same-pair mixed comparison. For $e=1$, the subgroup
$J=F_2^{(\ell-1)_2}$ fixes the defect and the source, and the
positive-field canonical Brauer column anchors the same model on $J$.
The quotient exponent divides $\ell-1$. These identities put the same associated pair in matching
blocks on the kernel $J$. The quotient exponent divides
$\ell-1$, so Lemma~\ref{lem:remaining-exponent-correction}
extends the correction. Lemmas~\ref{lem:sylow-mixed-correction}
and \ref{lem:common-dade-error} give the relation for all
intermediate groups and coefficients.
\end{proof}

\begin{lemma}\label{lem:E7-A1D6-good-nonscalar}
For the $A_1D_6$ involution source in $E_{7,\mathrm{sc}}(q)$, let $\ell\ge5$ and $e=\operatorname{ord}_\ell(q)\in\{3,4,6\}$. The indicated noncyclic source blocks have separate source-labelled height-zero correspondences, retaining their $A_1$ labels and actual marked returns. The common source models and outer-layer comparisons give the ordinary and mixed block relations.
\end{lemma}
\begin{proof}
For $e=3,6$, let $a=v_\ell(\Phi_e(q))$ and $\epsilon=1,-1$
respectively. The two noncyclic blocks are indexed by
$\nu\in\{1,\operatorname{St}\}$ and have
\(D\cong(C_{\ell^a})^2,\; |X|_\ell=\ell^{3a},\;
 \chi(1)_\ell=\ell^a\;(\chi\in\operatorname{Irr}_0(B_\nu)).\)
The actual centralizer $L=C_X(D)$ has derived type $A_2$ in period
three and $\,{}^2A_2$ in period six, with central torus order
$(q-\epsilon)\Phi_e(q)^2$. Its normalizer $M=N_X(D)=N_X(L)$ has
\(M/L\cong(C_3\wr S_2)\times C_2,\; |M/L|=36.\)
The quadratic $A_2$ flag model has two source constituents of degrees
$\Phi_e(q)$ and $q\Phi_e(q)$, labelled by $\nu$. Each has derived
$\ell$-defect zero and central defect $D$. The actual $L$ is not
replaced by a product of $D$ and an $\ell'$-group. The source matrix
factor and its genuine extension $\Lambda_\nu$ give a corner based on
$D\rtimes(M/L)$. The fixed pairing uses the common labels
$(\nu,x,\eta)$ and
\(\psi_{\nu,x,\eta}=
 \operatorname{Ind}_{M_x}^{M}(\Lambda_\nu\theta_x^+\eta).\)
The local labels can require $\zeta_3$, and the common bound is
$\mathbb Q(\mu_{3\ell^a})$. Nonzero colours use the same proper
full-centralizer source, rather than an ambient $\ell'$-degree
correspondence.

For period three, the later two-layer construction uses the
genuine source extension to form an actual upper quotient with normal
$K=D\rtimes V$, $V=(C_3\wr S_2)\times C_2$. Since $Z(K)=1$, the
kernel $R_0$ of the outer two-action on $K$ gives a product on its
actual preimage, and the normalizer comparison places $R_0$
inside the Dade image. If the image has scalar order $h$, put
$r=\max(1,h/2)$. The source gives
$\exp(E_2/R_0)\mid r$ and $2r\mid(\ell-1)_2$. For nonzero colours
the scalar-stabilizer argument gives the whole pair inertia
inside $R_0$. At zero colour the common field
$\mathbb Q(\zeta_3)$ bounds the two-primary error by $\tau^2=1$.
The bounded extension then produces the same-model
correction $\delta$ with $\delta^{2r}=1$. Lemma~\ref{lem:remaining-exponent-correction} applies to this
bounded error. Its extension has order dividing $2r$, hence
values in $\mu_{\ell-1}$. It preserves the mixed pair.
Together with the nonzero-colour kernel calculation, this
settles the high two-layer for every colour.

For $e=4$, $P\cong(C_{\ell^a})^2$ is a Sylow subgroup,
$L=C_X(P)$ has derived type $A_1^3$, and
$M=N_X(P)$ has $M/L\cong G_8$ of order $96$. In the quadratic source
sector the first two $A_1$ positions may be swapped and the third is
fixed. Thus the six source orbits are indexed by an unordered pair
$\{u,v\}$ and a third label $t$, all in
$\{1,\operatorname{St}\}$. Their source inertia quotients and Fong
indices are
\[
 \begin{array}{c|c|c}
 & I/L &\bigl(\lvert M\rvert/\lvert I\rvert\bigr)\\ \hline
 u=v&C_4\wr S_2&3\\
 u\ne v&G(4,2,2)&6.
 \end{array}
\]
The actual flag extensions and tensor permutations carry the quadratic
line and the finite returns. For every colour, the little-group
models give local values in $\mathbb Q(\mu_{4\ell^a})$. The global source comparison gives the same common field. The six fixed
source-labelled maps retain their separate block identities. The odd
outer layers use the root-free comparison, while
$4f_2\mid(\ell-1)$ supplies the two-layer correction. The cyclic
outer $\ell$-layer uses unique covers. The same source extensions and common value field give the
odd-layer pair. The displayed divisibility permits the
two-layer correction. Lemma~\ref{lem:sylow-mixed-correction}
combines these with the unique outer-$\ell$ covers, and
Lemma~\ref{lem:common-dade-error} gives all ordinary coefficients
separately on each of the six source-labelled blocks.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:E7-A1D6-odd-construction}.
Let $X=E_{7,\mathrm{sc}}(q)$ with $q=p^f$ odd, and let $s$ be the
isolated dual involution with connected centralizer of type $A_1D_6$.
The actual $\mathrm{SL}_2\times\mathrm{Spin}_{12}$ central isogeny
and its finite-point cokernel have two-power kernels and cokernels.
The two specified lifts $s$ and $zs$ are prime-field-defined and
nonconjugate, and give two distinct adjoint parent fibers. We retain
these fibers and the actual scalar returns in the following source
constructions.

Lemma~\ref{lem:E7-A1D6-three} treats the two three-block sources.

Lemma~\ref{lem:E7-A1D6-good-scalar} treats the good-prime scalar periods.

Lemma~\ref{lem:E7-A1D6-good-nonscalar} treats periods $3,4,6$. These constructions retain the two adjoint parent fibres throughout.
\end{proof}

\section{Sources with faithful scalar action}\label{sec:e7-faithful}
\begin{proposition}\label{prop:E7-A7-source-construction}
Let $X=E_{7,\mathrm{sc}}(q)$ with $q$ odd, and let $\ell$ be an odd prime with $\ell\nmid q$. For the isolated projective involution sources of rational type $A_7$ or ${}^2A_7$, the scalar and signed period-$2$, $3$ and $4$ constructions give source-labelled height-zero correspondences with the same central scalar and ordinary and mixed block comparisons. The actual component and fourth-root returns are retained.
\end{proposition}
\begin{lemma}\label{lem:E7-A7-scalar}
Let $X=E_{7,\mathrm{sc}}(q)$ with $q$ odd and take a projective involution source of split type $A_7$ or unitary type ${}^2A_7$. Put $\epsilon=1$ or $-1$, respectively, and $e=\operatorname{ord}_\ell(\epsilon q)$ for odd $\ell\nmid q$. If $e=1$, the actual source extension and toral colour model give the height-zero correspondence with its central scalar, component return and ordinary and mixed block comparisons.
\end{lemma}
\begin{proof}
Suppose $e=1$, and put $a=v_\ell(q-\epsilon)$. The selected signed
torus $T$ has $A=T_\ell\cong(C_{\ell^a})^7$. If $\theta$ is the
quadratic weight of the source, the actual groups are
\[
 M=N_X(T),\; I=M_\theta,\;
 I/T\cong V=S_8\times\langle-I\rangle,\; \bigl(\lvert M\rvert/\lvert I\rvert\bigr)=36.
\]
The neutral $A_7$ coroot tori are in $\ker\theta$. The chosen genuine
source extension $\Lambda$ is one on the neutral representatives and
satisfies
\(\Lambda(n_0)=j,\; j^2=k,\; n_0^2=z.\)
Changing $j$ is accounted for by the component label. The actual
central return remains in the representation. Removing the source
factor and quotienting the indicated normal $\ell'$-torus gives the
corner $K=A\rtimes V$ and its single selected block.

With $Q\in\operatorname{Syl}_\ell(S_8)$, the defect is
$D=A\rtimes Q$. Thus $Q=1$ for $\ell>7$, $Q=C_\ell$ for
$\ell=5,7$, and $Q=C_3^2$ for $\ell=3$. The permutation-lattice
bound, for an abelian $U\le D$ whose image in $Q$ has order
$\ell^h>1$, is
\(|U|\le\ell^{7a-h(a(\ell-1)-1)}<|A|.\)
It applies to either scalar mark, so $A$ is characteristic in $D$
and $N_X(D)\le M$. The prime-three block and defect use the bad-prime block datum. The good-prime classification is used
only for $\ell\ge5$.

For a toral colour $x$ and $\eta\in\operatorname{Irr}(V_x)$, the
local construction uses the same $\Lambda$, the line $\theta_x^+$ and
the actual induction from $I_x$ through $I$ to $M$, namely
\(\psi_{x,\eta}=\operatorname{Ind}_{I_x}^{M}
             (\Lambda\theta_x^+\eta),\;
 \ell\nmid\bigl(\lvert V\rvert/\lvert V_x\rvert\bigr)\eta(1).\)
The signed type-$A$ hook formula and regular-parent Clifford fibers
give the same parameter and height criterion globally. Their degree
comparison is
\(\chi_{x,\eta}(1)_\ell
 =36_\ell\,\bigl(\lvert V\rvert/\lvert V_x\rvert\bigr)_\ell\,\eta(1)_\ell.\)
The index $36$ is retained. In particular, for $\ell=3$ the minimum
degree has three-part $9$. The component action is kept both when it
fixes $x$ and when it pairs $x$ with its inverse. The two sides use
the same whole Specht and permutation multiplicity modules, source
return and colour-restoring words.

For the split mark, the positive-field comparison uses a pure
field subgroup $J$ fixing $A$ and the specified toral Brauer pair.
The remaining $\ell'$ outer quotient has exponent dividing
$\ell-1$. For the unitary mark, the odd-layer construction
uses characters real up to their actual diagonal conjugates and the
corresponding real-cover anchors. It does not require the global and
local diagonal correctors to be the same. The negative torus retains
$U^f=n_0^{-1}$. For odd $f$ the chosen corrected operator satisfies
$V_0^f=z^{(f-1)/2}$. For even $f$ its specified phase and common
Galois quotient twist are retained rather than set equal to one.

At $\ell=3$, the complete pure-field Hall $3'$ subgroup acts inner
on the actual corner $K$, after the chosen source extension is
removed. The comparison places it in the Dade image. The
remaining diagonal quotient has order at most two. The canonical
mixed-fixed error is a sign line, extended on the pure-field
and diagonal quotient as specified by the source construction. The
outer three-extension has a unique covering block. The pure-field source corner has full Dade image, and the
remaining diagonal quotient has order at most two. Extend the
same sign line over that quotient as above and apply
Lemma~\ref{lem:common-dade-error}. The unique outer-three covers
and Lemma~\ref{lem:sylow-mixed-correction} give all remaining
ordinary layers. The scalar $k$ and both parent fibres stay in
the associated representations.
\end{proof}

\begin{lemma}\label{lem:E7-A7-period2}
In the two rational $A_7$ source forms of Lemma~\ref{lem:E7-A7-scalar}, suppose $e=2$. The empty two-core source has weight four and derived source type $A_1^3$. Its two source signs have actual inertia quotient $W(B_4)$ of index three in $W(F_4)$, and the pinned trace-line models preserve the central scalar, source orbit and ordinary and mixed block comparisons.
\end{lemma}
\begin{proof}
Now let $e=2$ and $a=v_\ell(q+\epsilon)$. The empty two-core source
has weight four. Its actual centralizer $L=C_X(A)$ has derived type
$A_1^3$, and $A=Z(L)_\ell\cong(C_{\ell^a})^4$. On the three
rank-one factors the quadratic exceptional constituents have degree
$(q+\epsilon)/2$. Their eight tensor choices form two actual
source orbits, with source characters $\lambda_+$ and $\lambda_-$
of degree
\(\lambda_\pm(1)=\frac{(q+\epsilon)^3}{2},\;
 \lambda_\pm(z)/\lambda_\pm(1)=k=(-1)^{(q-\epsilon)/2}.\)
The two sources are kept separate and are exchanged by the diagonal
action. At $\ell=3$, the block assignment uses the corrected
bad-prime table, in which the two indicated component sources belong
to different blocks.

The ambient normalizer is $M=N_X(A)=N_X(L)$ with
$M/L\cong W(F_4)$ of order $1152$. For either source,
$I_\pm=N_M(L,\lambda_\pm)$ has
\(I_\pm/L\cong V=W(B_4)=C_2\wr S_4,\; \bigl(\lvert M\rvert/\lvert I_\pm\rvert\bigr)=3.\)
The index-three induction is retained. The actual defect is
$D=A\rtimes Q$ with $Q\in\operatorname{Syl}_\ell(V)$. For
$\ell\ge5$, $D=A$, while for $\ell=3$ the order-three
permutation lift gives
\(D\cong(C_{3^a}\wr C_3)\times C_{3^a}.\)
In the latter case an abelian subgroup outside $A$ has order at most
$3^{2a+1}<3^{4a}$, so $A$ is characteristic in $D$ and the same
larger local endpoint $M$ contains $N_X(D)$.

The common pinned trace line selects a one-dimensional source line
for each sign. The normalized intertwiners on that line give
a genuine extension $\Lambda_\pm$ to $I_\pm$. The original central
scalar $k$ and all return matrices are retained. Removing its source
matrix factor gives the fixed corner $A\rtimes V$. For each
$V$-orbit of colours $x$ and each $\eta\in\operatorname{Irr}(V_x)$,
\(\psi_{\pm,x,\eta}=
 \operatorname{Ind}_{I_{\pm,x}}^{M}
       (\Lambda_\pm\theta_x^+\eta),\;
 \ell\nmid\bigl(\lvert V\rvert/\lvert V_x\rvert\bigr)\eta(1).\)
The global regular-parent and source-Hom models use the same sign,
colour and little-group label. The local and global minimum degrees
are computed in their own blocks, rather than assumed equal. Actual
field operators obey $T^m=\Lambda_\pm(r_T)$ for the specified return
$r_T$. The same source scalar is used on both sides.

The odd-layer comparison uses the common semilinear involution
that restores the chosen pair. In the split case the ordinary period
is two and $2f_2\mid(\ell-1)$ supplies the two-layer correction. In
the unitary case the ordinary period is one. For $\ell\ge5$ the
positive-field central-defect HC anchor is used on a pure-field
kernel, and for $\ell=3$ the actual source-corner inner
action supplies the two-layer Dade image. The normal outer
$\ell$-extension uses its unique covering block. In each case the correction is defined on the same source
line and is fixed by the mixed action. Apply
Lemma~\ref{lem:common-dade-error}, and combine the primary
layers by Lemma~\ref{lem:sylow-mixed-correction}. The faithful
central scalar is unchanged throughout.
\end{proof}

\begin{lemma}\label{lem:E7-A7-period34}
In the source forms of Lemma~\ref{lem:E7-A7-scalar}, let $e\in\{3,4\}$. The two period-three source cores and the period-four quadratic exceptional source have the indicated separate height-zero pairings. Their actual component, central scalar and field-return matrices are retained, and their outer-layer comparisons give the ordinary and mixed block relations.
\end{lemma}
\begin{proof}
For $e=3$, $\ell\ge7$ and the two noncyclic sources correspond to
the two size-two cores. Put $a=v_\ell(\Phi_3(\epsilon q))$ and
choose the defect $D\cong(C_{\ell^a})^2$. Its actual
centralizer $L=C_X(D)$ has derived type $A_2$ in the split form and
$\,{}^2A_2$ in the unitary form, and
\[
 M=N_X(D)=N_X(L),\;
 M/L\cong(C_3\wr S_2)\times C_2,\; |M/L|=36.
\]
The quadratic line $\kappa$ is essential. The source is
$\lambda_\nu=\kappa(\rho_\nu\circ\pi)$,
$\nu\in\{1,\operatorname{St}\}$, where the two quadratic $A_2$ flag
constituents have degrees $\Phi_d(q)$ and $q\Phi_d(q)$, with ordinary
$d=3$ or $6$ according to the form. The line satisfies
$\kappa(z)=k=(-1)^{(q-\epsilon)/2}$ and its extension retains
$\widehat\kappa(n_0)=j$, $j^2=k$. Thus the $A_1D_6$ source is not
substituted without this central line.

For $x\in D^*$ and $\eta\in\operatorname{Irr}(V_x)$, the two local
blocks use
\(\psi_{\nu,x,\eta}=\operatorname{Ind}_{M_x}^{M}
       (\Lambda_\nu\theta_x^+\eta),\; V=M/L,\)
and the global map takes the same $(\nu,x,\eta)$. The selected
height-zero degrees have $\ell$-part $\ell^a$. This is not an ambient
$\ell'$-degree domain. The marked field relation is
$U^f=n^{-1}n_0^{-e_0}$, and the quadratic and cubic source phases are
kept on both sides.

The odd-layer connection treats the cubic field separately,
using $3f_3\mid(\ell-1)$, and uses root-free extensions for the
other relevant odd layers. In the unitary form
$2f_2\mid(\ell-1)$. In the split form with larger two-field part, the
actual source quotient and its inner-action kernel supply the Dade
image. For nonzero colours the scalar stabilizer places the field
inertia in this kernel. For zero colour the $\mathbb Q(\zeta_3)$ extension bounds the error by a sign, followed
by the bounded quotient-line correction. The correction therefore extends the canonical Dade error on
the same pair. Lemma~\ref{lem:common-dade-error} gives its
upper-block comparison, and
Lemma~\ref{lem:sylow-mixed-correction} joins the primary layers.

For $e=4$, $a=v_\ell(q^2+1)$ and $D=P\cong(C_{\ell^a})^2$ is a
Sylow subgroup. Its centralizer has derived type $A_1^3$ and
$M/L\cong G_8$ of order $96$. The source is formed from the quadratic
exceptional constituents on the three factors, not from the
unipotent $1/\operatorname{St}$ tuple. Their sign triples form two
source orbits $\lambda_+$ and $\lambda_-$, with
\(I_\pm/L\cong C_4\wr S_2,\; |I_\pm/L|=32,
 \; \bigl(\lvert M\rvert/\lvert I_\pm\rvert\bigr)=3.\)
The selected trace line provides a genuine source extension
$\Lambda_\pm$. Induction from $I_{\pm,x}$ to $M$ with
$\Lambda_\pm$, the colour line and $\eta\in\operatorname{Irr}(V_x)$
gives the corresponding local block. The two signs remain different
blocks and the diagonal action exchanges them. The fixed global map
uses the same sign and little-group label for all colours.

The actual marked field return is $U^f=v^{-1}$, while the second
determinant orbit has $V_{\rm field}^f=zv^{-1}$. Their chosen source
phases are kept together with $k$. The order identity gives
$4f_2\mid(\ell-1)$ for the two-layer correction. Use the retained source extension for the odd-layer comparison
and the displayed divisibility for the two-layer correction.
Lemmas~\ref{lem:sylow-mixed-correction} and
\ref{lem:common-dade-error} then give all ordinary intermediate
relations and coefficients for the same mixed model.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:E7-A7-source-construction}.
Let $X=E_{7,\mathrm{sc}}(q)$, with $q=p^f$ odd, and let $z$ be the
central involution. For the projective dual involution $\bar s$, the
simply connected lift satisfies $s^2=z$ and $s^{-1}=zs$.
Its actual centralizer data are
\(C_{\rm sc}(s)=\mathrm{SL}_8/\mu_2,\;
 C_{\rm ad}(\bar s)^\circ=\mathrm{SL}_8/\mu_4,\;
 A(\bar s)\cong C_2.\)
An actual longest representative $n_0$ satisfies $n_0^2=z$ and
induces opposition on $A_7$. The split and unitary rational forms use
$F_q$ and $\operatorname{Int}(n_0)F_q$, respectively. The absence of
an $F$-fixed simply connected lift in one congruence class does not
remove that rational form.

In the specified regular embedding, the zero-colour parents have two
distinct multiplicity-one constituents on $X$, exchanged by the
diagonal automorphism. For the split and unitary forms their common
central scalars are respectively
\(k=(-1)^{(q-1)/2},\; k=(-1)^{(q+1)/2}.\)
The same scalar is retained throughout each odd-prime block fiber.
In particular, the faithful fiber is not first quotiented by
$\langle z\rangle$. Let $\epsilon=1$ in the split form and
$\epsilon=-1$ in the unitary form, and put
$e=\operatorname{ord}_\ell(\epsilon q)$ for an odd prime
$\ell\ne p$.

Lemma~\ref{lem:E7-A7-scalar} gives the two signed scalar constructions.

Lemma~\ref{lem:E7-A7-period2} gives the signed period-two construction.

Lemma~\ref{lem:E7-A7-period34} gives signed periods $3$ and $4$, retaining both actual field-return phases.

The remaining weight-one sources are treated by the cyclic
normalizer-chain construction detailed below, retaining each actual component and
central scalar, zero-defect sources use the identity endpoint. At
$\ell=3$ the signed two-period cyclic source uses the corrected
bad-prime distribution, with its two component blocks distinct. For these cyclic defects, form the normalizer chain by adjoining
at each step the unique next subgroup of the cyclic defect
above the normal $\ell$-core. The normal $\ell$-core grows
strictly, so the chain ends at $N_X(D)$. Restrict each rooted
Rouquier term to the common central idempotent. Its
$\Delta D$-Brauer corner is the identity on the common
centralizer. Thus the same rooted correspondence retains the
source label on every prime-to-$\ell$ layer. On the outer
$\ell$ layer, use the same extension of the proper-Levi source
for both the global Hom arrow and local Clifford induction,
normal-$\ell$ covering is unique. Lemmas~\ref{lem:sylow-mixed-correction}
and \ref{lem:common-dade-error} combine these layers while
retaining both component blocks and their actual central scalars.
\end{proof}

\begin{proposition}\label{prop:E7-A3A3A1-source-construction}
Let $X=E_{7,\mathrm{sc}}(q)$ with $q$ odd, let $\ell$ be an odd prime with $\ell\nmid q$, and let the isolated dual source have connected type $A_3^2A_1$. The $F_+$ source blocks in scalar, opposite-scalar, third and fourth periods, and the $F_-$ fourth-period and compatible scalar source blocks, admit the indicated height-zero correspondences with their actual source components, central scalars and ordinary and mixed comparison models.
\end{proposition}
\begin{lemma}\label{lem:E7-A3-source-forms-and-scalar}
Let $X=E_{7,\mathrm{sc}}(q)$ with $q$ odd and take the isolated dual source of connected type $A_3^2A_1$. Its actual central products and rational forms $F_+,F_-$ are those described below. Their central scalars are respectively trivial and faithful on $Z(X)$. In the $F_+$ signed scalar case $\ell\mid(q-\epsilon)$, the genuine source extension and actual colour induction give a source-preserving height-zero pairing with common factor and mixed comparison.
\end{lemma}
\begin{proof}
Let $X=E_{7,\mathrm{sc}}(q)$, $q=p^f$ odd, and write
$Z(X)=\langle z\rangle$. The selected dual lift
$s=\omega_4^\vee(i)$ has order four, and $s^2$ is neither $1$ nor
$z$. For
\[
 P=\mathrm{SL}_4\times\mathrm{SL}_4\times\mathrm{SL}_2,\;
 g=(-iI_4,iI_4,-I_2),\; h=(iI_4,iI_4,I_2),
\]
the actual centralizers are
\(C_{\rm sc}(s)=P/\langle g\rangle,\;
 C_{\rm ad}(\bar s)^\circ=P/\langle g,h\rangle,\;
 \langle g,h\rangle\cong C_4\times C_2,\)
with $h$ mapping to $z$ and component group $C_2$. The finite-point
kernels and cokernels remain part of the actual source and central
fiber, even though their orders are prime to odd $\ell$.

Let $\epsilon\in\{1,-1\}$ satisfy $q\equiv\epsilon\pmod4$.
The two rational forms in the Feit construction are
\(F_+=\operatorname{Int}(a)F_q,\;
 F_-=\operatorname{Int}(n_v)F_+,\)
where $a=1$ or the longest representative $n_0$ according to
$\epsilon$, $n_0^2=z$, and $n_v$ exchanges the two $A_3$ factors
with opposition. Their finite derived product models are
\(P^{F_+}\cong\mathrm{SL}_4^\epsilon(q)^2\times\mathrm{SL}_2(q),
 \;
 P^{F_-}\cong\mathrm{SL}_4(q^2)\times\mathrm{SL}_2(q).\)
The $F_+$ series has central scalar $1$ on $z$. The $F_-$ series is
faithful on $z$. The actual square of $n_v$ and the norm returns in
the exchanged-factor model are retained. In particular, for even
$f$ the $F_-$ marking is not replaced by an unrelated $f$th power
of a pinned prime-field operator.

Let $\ell\ne p$ be odd, $\ell\mid(q-\epsilon)$, and
$a=v_\ell(q-\epsilon)$. The signed scalar torus $T$ has
$A=T_\ell\cong(C_{\ell^a})^7$. For the order-four toral source
$\theta$, put $M=N_X(T)$ and $I=M_\theta$. The actual relative group
is
\(V=I/T\cong(S_4\wr C_2)\times C_2,\;
 |V|=2304,\; \bigl(\lvert M\rvert/\lvert I\rvert\bigr)=1260.\)
The component interchanges the two $A_3$ factors with opposition.
Unlike the preceding $A_7$ source, $-I$ is not in $V$. It sends the
order-four parameter to its inverse. The actual neutral Tits
extension and the component representative $y$ give a genuine source
extension $\Lambda$ with
\(\Lambda(n_\alpha)=1\;(\alpha\in A_3^2A_1),\;
 y^2=z,\; \Lambda(y)=1,\; \theta(z)=1.\)
The two component labels remain in the source, setting the central
scalar equal to one on this fiber does not replace the group relation
$y^2=z$ by an abstract relation in $X$.

After removing the source line and the specified normal
$\ell'$-torus, the actual corner is $K=A\rtimes V$. It has a
single $\ell$-block, and its Fong--Reynolds correspondent is the
selected block of $M$. If $Q\in\operatorname{Syl}_\ell(V)$, the
actual defect is $D=A\rtimes Q$, namely $Q=1$ for $\ell\ge5$, and
$Q=C_3^2$ for $\ell=3$. For an abelian $U\le D$ whose image in $Q$
has rank $h>0$, the fixed-lattice estimate is
\(|U|\le3^{7a-h(2a-1)}<|A|.\)
Consequently $A$ is characteristic in $D$ and
$N_X(D)\le M=N_X(A)<X$. The prime-three source and defect use the
specified bad-prime block datum, not an ambient good-prime theorem.

For a toral colour $x\in A^*$ and an irreducible little-group label
$\eta\in\operatorname{Irr}(V_x)$, define the local character by the
actual induction
\(\psi_{x,\eta}=\operatorname{Ind}_{I_x}^{M}
       (\Lambda\theta_x^+\eta),\;
 \ell\nmid\bigl(\lvert V\rvert/\lvert V_x\rvert\bigr)\eta(1).\)
The selected global character has the same colour, neutral
eigenspace labels and component Clifford fiber. The type-$A$ signed hook calculation gives
\(\chi_{x,\eta}(1)_\ell=
       1260_\ell\,\bigl(\lvert V\rvert/\lvert V_x\rvert\bigr)_\ell\eta(1)_\ell.\)
Thus $\chi_{x,\eta}\leftrightarrow\psi_{x,\eta}$ is the fixed
whole-height-zero pairing. Its minimum global degree has
$\ell$-part $9$, $5$ or $7$ for $\ell=3$, $5$ or $7$, respectively.
These block domains cannot be discarded using an ambient
$\ell'$-degree cutoff.

For $\epsilon=1$ the operator system is the ordinary principal
function module with the full Hecke multiplicity space. For
$\epsilon=-1$, necessarily $f$ is odd, and the signed torus and the
same neutral source and component models are used. Nonzero colours
use the proper full-centralizer source and the same
restoring words, whole source-Hom transport keeps the original
factor, mixed comparison and implementing scalar. Both sides are
real up to their actual diagonal conjugates, without requiring the
two diagonal correctors to agree.
\end{proof}

\begin{lemma}\label{lem:E7-A3-scalar-outer-blocks}
Retain the $F_+$ signed scalar source and associated pair of Lemma~\ref{lem:E7-A3-source-forms-and-scalar}. Its common source models give the ordinary block anchors on the pure-field kernel and extend the comparison to all outer layers, including $\ell=3$ with $4\mid f$. The correction is a mixed-fixed sign and preserves the original pairing.
\end{lemma}
\begin{proof}
The odd-layer comparison uses the diagonal-normalized real
cover on the same source pair. For a pure-field kernel $J$ fixing
$A$, the quartic source and the actual neutral/component words, the
remaining effective outer quotient has exponent dividing $\ell-1$.
For $\ell\ge5$ the positive-field toral source and its canonical
Brauer column give the block anchor on $J$. The
$\mu_{\ell-1}$ quotient correction then preserves the original
mixed model. The negative scalar form has $f$ odd, and the low
two-field case is covered by the corresponding exponent
comparison. These assertions use the block and
all-coefficient candidates. The fact that $V$ lacks $-I$ is retained
and the full field Hall subgroup is not declared inner on that basis.

For the remaining split $\ell=3$ case with $4\mid f$, the later
source uses the same $\theta$, $\Lambda$, $D$, $M$ and pairing, and
the pure-field kernel $J$ of the diagonal parity, quartic-power and
$A$-scalar actions. Write $j\in J$ for a generator of order $r$,
with corresponding fixed field $q_0$ in the model. Its
centralizer calculation keeps the actual Sylow defect, namely
\(C_X(D)=T^Q,\;
 \operatorname{Br}_D(Z_{XJ}(j))=
 \operatorname{Br}_D(Z_{MJ}(j)).\)
The equality comes from the connected fixed torus and its
Lang transport. The original raw local extension takes $j$ as the
identity, and the specified raw global principal pullback has the
same residue central scalar. In the notation of the source,
\(\lambda_{\rm global}(Z_{XJ}(j))=
 \lambda_{\rm local}(Z_{MJ}(j))=r^7\pmod3\ne0.\)
For a two-constituent regular parent, the argument first places
the two raw constituents in the same diagonal-stable cover and only
then uses the parent trace to obtain this common block scalar. It
does not identify their complex traces individually.

The resulting block anchor is for the original raw pair, so its
canonical error satisfies $\tau|_{R\cap J}=1$. The actual two-inertia
quotient has exponent at most two, and the sign correction is
inflated from that quotient. It preserves the source line, the base
pairing and the common factor. Join the odd-layer corrections and the unique normal
outer-three cover by Lemma~\ref{lem:sylow-mixed-correction}.
Lemma~\ref{lem:common-dade-error} gives the all-coefficient
block relation for that corrected pair. The diagonal step in this $F_+$ case is made
on the scalar-one central quotient and transported back. It is not
used to discard the separate faithful $F_-$ fiber.
\end{proof}

\begin{lemma}\label{lem:E7-A3-opposite-scalar}
Use the actual $F_+$ form and notation of Lemma~\ref{lem:E7-A3-source-forms-and-scalar}. For odd $\ell\mid(q+\epsilon)$, the opposite-scalar source has the indicated quadratic line and rank-one source factors. Its genuine source extension and common semilinear restoration give the height-zero pairings and ordinary and mixed block relations.
\end{lemma}
\begin{proof}
Assume $\ell\mid(q+\epsilon)$ and put $a=v_\ell(q+\epsilon)$.
The signed period is two. The five-dimensional torus has
$A\cong(C_{\ell^a})^5$, and $L=C_X(A)$ has derived root system
$A_1^2$. Its actual normalizer and the source inertia are
\[
 M=N_X(A)=N_X(L),\; M/L\cong W(B_4)\times C_2,
 \; I/L\cong V=(W(B_2)\wr C_2)\times C_2,
 \; \bigl(\lvert M\rvert/\lvert I\rvert\bigr)=3.
\]
The source has $\ell$-defect group $D=A$ for every odd $\ell$ in
this range. At $\ell=3$ this is the actual bad-prime
Brauer-pair datum. The correction assigning two blocks to the separate
faithful source line is not applied to this $F_+$ source.

The dual factorization gives a quadratic character $\kappa$ of
$L$ and an actual surjection $L\xrightarrow{\pi}\mathrm{PGL}_2(q)^2$. If
$\rho_4$ is the specified rational regular quadratic character of
degree $q+\epsilon$, the source is
\(\lambda=\kappa\,((\rho_4\otimes\rho_4)\circ\pi),\;
 \lambda(1)=(q+\epsilon)^2,\; \lambda(z)=1.\)
The actual central gluing and the quadratic line are retained. A
common one-dimensional trace line on the two rank-one factors fixes
the normalization of the source intertwiners. Together with the
pure normalizer character, this gives a genuine extension
$\Lambda$ to $I$, including its actual Tits and field returns.

The source matrix factor then gives the corner $A\rtimes V$ with the
same $\Lambda$. All relative indices and label degrees are odd-$\ell$
units because $V$ is a two-group. For $x\in A^*$ and
$\eta\in\operatorname{Irr}(V_x)$ the fixed local character is
\(\psi_{x,\eta}=\operatorname{Ind}_{I_x}^{M}
       (\Lambda\theta_x^+\eta).\)
The global source uses the same colour and component/quotient label.
These maps cover the entire height-zero block. The degrees are
compared with their respective defects, not required to agree across
the two groups, namely
\(\chi(1)_\ell=\ell^{2a}|W(E_7)|_\ell,\;
 \psi(1)_\ell=\ell^{2a}3_\ell.\)
The signed two-quotient labels on the two $A_3$ factors, their
component flip and the outside $A_1$ label are transported in the
same source-Hom and Clifford models. For a nonzero dual colour $t$,
the source applies the proper full-centralizer arrow to
$\bar s t$, retaining the same source extension and normalizer
cosets. This does not assert a whole-block Levi equivalence.

For the odd-layer anchor, let $\iota$ fix two-power roots and
invert odd-order roots, and put $J=\delta^{(1-\epsilon)/2}\iota$.
The trace-line and colour-restoring operators make $J$ fix
both members of each selected pair. The corresponding odd covering
block comparison uses the same semilinear involution. For the
two-layer, the split form has $2f_2\mid(\ell-1)$, while the negative
form has $f$ odd. The same mixed model is corrected using the exponent bound, normal outer $\ell$-extensions use unique covers.
The same semilinear involution selects matching odd covering
blocks. The source-Hom comparison and the exponent bound give
the two-layer correction on the original pair. Applying
Lemmas~\ref{lem:sylow-mixed-correction} and
\ref{lem:common-dade-error} yields every upper-block identity
and inverse-factor coefficient.
\end{proof}

\begin{lemma}\label{lem:E7-A3-period3}
Use the $F_+$ form of Lemma~\ref{lem:E7-A3-source-forms-and-scalar}, and assume $\operatorname{ord}_\ell(\epsilon q)=3$. The two positive-weight sources retain their actual quadratic lines and quartic $A_2$ flag models. Their source-labelled correspondences and common torus--flag comparison give the ordinary and mixed block relations, including the split high-field-two case.
\end{lemma}
\begin{proof}
Let $\operatorname{ord}_\ell(\epsilon q)=3$, so $\ell\ge7$, and put
$a=v_\ell(q^2+\epsilon q+1)$. The two positive-weight sources have
labels $\nu\in\{1,\operatorname{St}\}$ and common defect
$D=A\cong(C_{\ell^a})^2$. The actual centralizer $L=C_X(A)$ has
derived type $A_2$ or $\,{}^2A_2$, connected centre of dimension
five and
\(|Z(\mathbf L)^{\circ F}|=(q-\epsilon)
                         (q^2+\epsilon q+1)^2.\)
The dimension is five. The primitive three-cycle space has dimension
four and is not the dimension of the Levi centre. Put
$M=N_X(A)$ and $I=I_M(\lambda_\nu)$. The actual relative groups
are
\(I/L\cong V=C_3\wr S_2,\; |V|=18,\; \bigl(\lvert M\rvert/\lvert I\rvert\bigr)=2.\)
The two orientations fused by the last index are in the same local
block for each fixed $\nu$. The two $\nu$ sources remain distinct.

The actual source separates a central quadratic line from the
quartic $A_2$ flag part, namely
\(\lambda_\nu=\kappa(\rho_\nu\circ\pi),\;
 \Lambda_\nu=\widehat\kappa(\rho_\nu\circ\pi_I).\)
Here $\rho_\nu$ is the specified quartic flag constituent and
$\lambda_\nu(1)_\ell=\ell^a$. The derived $A_2$ part can itself
have $\ell$-elements, so the source matrix factor is not obtained by
declaring $L/A$ to be an $\ell'$-group. Removing the genuine source
factor on its defect-zero corner yields $K=A\rtimes V$. For every
$x\in A^*$ and $\eta\in\operatorname{Irr}(V_x)$, the local character
is
\(\psi_{\nu,x,\eta}=\operatorname{Ind}_{I_{\nu,x}}^M
         (\Lambda_\nu\theta_x^+\eta),\)
and the global pairing uses the same $(\nu,x,\eta)$. The degree
minimum on each side has $\ell$-part $\ell^a$. The local relative
labels and their field return can require $\zeta_3$.

Nonzero colours use the same proper centralizer $H^*=C_{X^*}(t)$,
the $\ell$-primary line $\widehat t$ and the source pair
$\beta_0\leftrightarrow\psi_{H,0}$. The two arrows have the form
\(\chi=\pm R_H^X(\widehat t\beta_0),\;
 \psi=\operatorname{Ind}_{M_H}^{M}
                  (\widehat t|_{M_H}\,\psi_{H,0}).\)
On the pure field kernel $J$ the nonunipotent block-connection
argument uses the same source cover and the equality of generalized
decomposition after twisting by $\widehat t$. Signed irreducibility
of the first arrow identifies the current extension's block. The
argument is used here for $t\ne1$.

For zero colour in the split high-two-field case, the later construction uses a common torus and flag induction on the same
source. On the equal-tensor branch its relevant global and local
virtual multiplicities are respectively $\pm1$ and $1$. The
unequal-tensor branch is first handled on the ordered adjoint parents
and then descended by the actual central/Clifford restriction. The
source-cover support and odd-multiplicity selection give
$\tau|_{R\cap F_0}=1$ on the pure-field scalar kernel $F_0$. The
remaining quotient has exponent dividing $\ell-1$, and the line correction is applied to the original pair. On the equal-tensor branch the virtual multiplicity is odd,
so determinant selection retains the covering-block extension
picked by the common torus/flag induction. On the unequal
branch, perform the same selection on the ordered adjoint
parents before the common central and Clifford restriction.
Thus both branches have the asserted trivial discrepancy on
$R\cap F_0$. Lemma~\ref{lem:remaining-exponent-correction}
extends it over the quotient of exponent dividing $\ell-1$.
Lemma~\ref{lem:common-dade-error} gives all upper blocks for
the original zero-colour pair.
\end{proof}

\begin{lemma}\label{lem:E7-A3-period4}
For the two rational forms in Lemma~\ref{lem:E7-A3-source-forms-and-scalar}, assume $\operatorname{ord}_\ell(q)=4$. The actual source inertia quotients are $C_4\wr S_2$ in the $F_+$ form and $G(4,2,2)$ in the $F_-$ form, with the indicated source-family indices. Their induced height-zero pairs retain the central scalar and marked returns and satisfy the ordinary and mixed block relations.
\end{lemma}
\begin{proof}
Let $\operatorname{ord}_\ell(q)=4$ and $a=v_\ell(q^2+1)$.
For both $F_+$ and $F_-$, the actual Sylow subgroup is
$P=A\cong(C_{\ell^a})^2$, $L=C_X(A)$ has derived type $A_1^3$, and
$M=N_X(A)$ has $M/L\cong G_8$ of order $96$. On the two specified
residual root factors the source is quadratic, while the remaining
$A_1$ factor supplies the distinct labels
$\nu\in\{1,\operatorname{St}\}$.

For either $\nu$, the source inertia depends on the central form, namely
\[
 \begin{array}{c|c|c|c}
 \text{form}&k&I_\nu/L&\bigl(\lvert M\rvert/\lvert I_\nu\rvert\bigr)\\ \hline
 F_+&1&C_4\wr S_2&3\\
 F_-&-1&D_8*C_4\cong G(4,2,2)&6.
 \end{array}
\]
The latter is a central product, with the actual faithful central
scalar retained. In each form a common pinned trace line on the two
quadratic rank-one factors, together with the outside flag line,
normalizes the intertwiners and gives a genuine extension
$\Lambda_\nu$ to $I_\nu$. Its Tits, spinor and field returns remain
in the source model.

For $x\in A^*$ and $\eta\in\operatorname{Irr}((I_\nu/L)_x)$, set
\(\psi_{\nu,x,\eta}=\operatorname{Ind}_{I_{\nu,x}}^M
        (\Lambda_\nu\theta_x^+\eta).\)
The fixed global correspondence takes the same outside label,
colour and relative label. The two $\nu$ sources give different
blocks. The central form is not suppressed when passing from one
actual relative group to the other. The chosen field operators
retain
\(U^f=v^{-1},\; \beta^f=\lambda_0(v)^{-1},\;
 \alpha^f=\eta(c^{-1})/\eta(1),\)
and the second trace orbit has its specified $z$-return.

The odd-layer normalization uses the same semilinear
involution $\delta^e\iota$ on both sides, with $e$ determined by the
trace sign. It fixes the selected pair while retaining
possible $\mu_4$ relative values. The order identity
$4f_2\mid(\ell-1)$ supplies the two-layer quotient correction. The
cyclic outer $\ell$-layer has a unique cover. The common trace-source matrices therefore select the same
odd-cover origin on both sides. The exponent bound gives the
two-layer correction, and Lemmas~\ref{lem:sylow-mixed-correction}
and \ref{lem:common-dade-error} give all ordinary intermediate
block identities and coefficients, retaining the scalar $k$
of $z$.
\end{proof}

\begin{lemma}\label{lem:E7-A3-faithful-compatible-scalar}
For the faithful $F_-$ form of Lemma~\ref{lem:E7-A3-source-forms-and-scalar}, let $\xi\in\{1,-1\}$ satisfy $\ell\mid(q-\xi)$ and assume the compatible congruence $\xi=\epsilon$. The actual $A_1^3$ source, its central component and its nonzero-colour proper-Levi transport give the specified height-zero correspondences with the same central scalar and ordinary and mixed block comparisons.
\end{lemma}
\begin{proof}
For the faithful $F_-$ form, let $\xi\in\{1,-1\}$ satisfy
$\ell\mid(q-\xi)$, put $a=v_\ell(q-\xi)$, and retain
$\epsilon\equiv q\pmod4$. The scalar-source models have
four-dimensional central $\ell$-torus $A\cong(C_{\ell^a})^4$.
Their actual central embeddings differ according to whether
$\epsilon=\xi$ or $\epsilon=-\xi$. The odd-order defect alone does
not distinguish them.

First suppose $\epsilon=\xi$. The Levi $L_s=C_X(A)$ has
derived type $A_1^3$ with a nontrivial central component. The usual
central involution is the image of the product of the three residual
coroot involutions. The three quadratic rank-one source factors
therefore have the correct faithful central scalar $-1$. Their
tensor choices form two source orbits $\lambda_+$ and $\lambda_-$,
each of degree $(q-\xi)^3/2$. The actual diagonal automorphism
exchanges these sources and the corresponding selected blocks
$B_+,B_-$. For $M=N_X(A)$ and $I=I_M(\lambda_\pm)$, the inertia data are
\[
 I/L_s\cong V=S_4\times C_2,\; \bigl(\lvert M\rvert/\lvert I\rvert\bigr)=24,\;
 D=\begin{cases}A,&\ell\ge5,\\
                 A\rtimes C_3,&\ell=3.\end{cases}
\]
The actual three-cycle lift and the fixed-space estimate make $A$
characteristic in $D$, so $N_X(D)\le M$. Neither the index-$24$
Fong induction nor the central value $z\mapsto-1$ is removed.

Write $R=\mathbb Z/\ell^a\mathbb Z$ and
$T_4(R)=\{(a_1,a_2,a_3,a_4)\mid \sum a_i=0\}$. The odd-lattice
coordinates identify
\(A^*=T_4(R)\times R,\;
 (S_4\times C_2)\curvearrowright(a_1,\ldots,a_4\mid u)\)
by permutations of the first four entries and inversion of $u$ by
the last factor. For $x=(a\mid u)$, if $m_r$ is the multiplicity of $r$
among the $a_i$, then
\(V_x=\Bigl(\prod_r S_{m_r}\Bigr)\times C_u,\;
 C_u=\begin{cases}C_2,&u=0,\\1,&u\ne0.\end{cases}\)
The source extension $\Lambda_\pm$, the actual colour line
$\theta_x^+$ and a little-group label determine
\(\psi_{\pm,x,\eta}=\operatorname{Ind}_{I_x}^{M}
        (\Lambda_\pm\theta_x^+\eta),\;
 \ell\nmid\bigl(\lvert V\rvert/\lvert V_x\rvert\bigr)\eta(1).\)
The two global source blocks use the same labels and the Jordan/Specht height criterion. For $\ell=3$ a colour in the
three-dimensional part may be represented by $a=0$ or
$(v,v,v,-3v)$, with the stated $3'$-degree little labels. This is a
fixed-space description modulo the relative action, not a list of
characters. The faithful central value remains on $\Lambda_\pm$,
while the odd-order colour line is trivial on $z$.

The specified nonzero-colour construction uses the intrinsic central
torus of $C_{X^*}(\bar s t)$ to choose a proper Levi containing the
full centralizer. It transports the same $\Lambda_\pm$, colour line,
component label and actual return through the global Hom and local
Clifford arrows. For $\xi=-1$, the odd-field comparison uses
the chosen semilinear real-cover origin. For $\xi=1$, the later high-two-field comparison passes through the specified split $D_6$
Levi $C_{X^*}(\gamma(\mathbb G_m))$ and its same source-cover Brauer
pair. Its quotient correction is made only after the $J$-layer block
anchor is fixed. For $\xi=1$, Lemma~\ref{lem:e7-opposite-positive-anchor}
proves the $J$-layer block identity using this split $D_6$
source. For $\xi=-1$, use the common odd-cover origin of
Lemma~\ref{lem:e7-opposite-negative-anchor}. In both cases,
apply Lemma~\ref{lem:remaining-exponent-correction} after the
anchor and then Lemma~\ref{lem:common-dade-error}. This retains
the actual source component, central scalar and all coefficient
spaces.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:E7-A3A3A1-source-construction}.
Lemma~\ref{lem:E7-A3-source-forms-and-scalar} identifies the actual rational source forms and gives the $F_+$ signed scalar pair.

Lemma~\ref{lem:E7-A3-scalar-outer-blocks} gives the ordinary block relations for this same scalar pair.

Lemma~\ref{lem:E7-A3-opposite-scalar} treats the $F_+$ opposite-scalar source.

Lemma~\ref{lem:E7-A3-period3} treats both $F_+$ signed period-three sources.

Lemma~\ref{lem:E7-A3-period4} treats both rational forms in period four.

Lemma~\ref{lem:E7-A3-faithful-compatible-scalar} treats the compatible faithful scalar case. These cases are exactly those asserted in the proposition.
\end{proof}

\begin{lemma}\label{lem:e7-faithful-maximal-torus}
In the faithful rational class above, put
$C=C_{\mathbf G^*}(\bar s)^\circ$ and retain
$\epsilon\equiv q\pmod4$ and $\xi\in\{1,-1\}$.
The maximal $\Phi_\xi$-tori of $C$ have dimension four and form
one $C^F$-conjugacy class. Their centralizers in $\mathbf G^*$
have residual roots $\{\pm b_1,\pm b_2,\pm b_3\}$ for
$\epsilon=\xi$ and $\{\pm c_1,\pm c_2,\pm c_3\}$ for
$\epsilon=-\xi$, with the coordinates specified in the proof.
\end{lemma}
\begin{proof}
Use the rational class of \cite[Section 11.24]{Feitdraft}.
Its connected centralizer is the image of a central isogeny
$\mathrm{SL}_4\times\mathrm{SL}_4\times\mathrm{SL}_2\to C$.
Frobenius exchanges the first two factors, giving the finite
factor $\mathrm{SL}_4(q^2)$. A torus in this factor associated
with cycle lengths $d_1,\ldots,d_r$, with $\sum d_j=4$, has order
$\prod_j(q^{2d_j}-1)/(q^2-1)$. The multiplicity of either
$\Phi_1$ or $\Phi_2$ is $r-1\leq3$. Equality forces four
cycles of length one, hence the $q^2$-split torus. The remaining
$\mathrm{SL}_2$ factor contributes at most one $\Phi_\xi$
direction, with equality precisely for its $\xi$-torus.
Consequently dimension four forces these two torus choices.

Every $F$-stable torus is contained in an $F$-stable maximal
torus of its connected centralizer. The preceding torus
classification therefore proves conjugacy of the four-dimensional
$\Phi_\xi$-tori in the simply connected product. For a torus
$T\leq C$, the connected inverse image under the central isogeny
is an $F$-stable torus isogenous to $T$. It has the same rational
cocharacter space and the same $\Phi_\xi$-dimension. Conjugacy
of these inverse images descends to conjugacy in $C^F$. No
surjectivity assertion for the map on finite groups is needed.

For the embedding, work in
$\{x\in\mathbb R^8\mid \sum x_i=0\}$. Put
$\omega=(-3,1,1,1,0,0,0,0)$,
$\gamma=(1,1,1,1,-1,-1,-1,-1)/2$, and let $S$ exchange the
first and last four coordinates. The lift $s=\omega(i)$ of
$\bar s$ has Frobenius mark $-\epsilon S$, with $F(s)=zs$.
For
$v_1=(1,1,-1,-1)$, $v_2=(1,-1,1,-1)$ and
$v_3=(1,-1,-1,1)$, set $b_j=(v_j,v_j)/2$ and
$c_j=(v_j,-v_j)/2$. If $\epsilon=\xi$, the four-dimensional
$\Phi_\xi$-space is $U_s=\{(a,-a)\mid a\in\mathbb R^4\}$.
Its perpendicular roots are precisely $\pm b_j$.

If $\epsilon=-\xi$, the $\Phi_\xi$-space in the two
$A_3$ factors is $\{(a,a)\mid \sum a_i=0\}$. The outside root
$\gamma$ has the opposite sign. Its reflection $s_\gamma$
centralizes $s$ and replaces the outside torus by the required
$\xi$-torus. The resulting mark is $\xi s_\gamma S$, and the
four-dimensional space is
$U_o=\{(a,a)\mid \sum a_i=0\}\oplus\mathbb R\gamma$.
Its perpendicular roots are $\pm c_j$. These assertions follow
by substituting the two spaces into the two root families
$e_i-e_j$ and the half-integral vectors with four plus and four
minus signs. They retain the original faithful rational class.
\end{proof}

\begin{proposition}\label{prop:e7-faithful-opposite-source}
In the faithful scalar case $\epsilon=-\xi$, let $\mathbf L_o$
be the Levi determined by $U_o$ in
Lemma~\ref{lem:e7-faithful-maximal-torus}, and put
$L_o=\mathbf L_o^F$ and $A=Z(\mathbf L_o)^F_\ell$.
Its centre is connected. The source character is
$\lambda_o=\kappa(\pi_4\otimes\pi_4\otimes\pi_4)\circ\pi_{\rm ad}$,
where $L_o\xrightarrow{\pi_{\rm ad}}\mathrm{PGL}_2(q)^3$ is the adjoint
projection, $\pi_4$ has the order-four dual parameter, and
$\kappa$ is the quadratic central character specified below.
It has degree $(q-\xi)^3$, central value
$\lambda_o(z)=-\lambda_o(1)$ and central $\ell$-defect $A$.
The constituents of $R_{\mathbf L_o}^{\mathbf G}(\lambda_o)$
lie in one diagonal-stable block $B$, with
$\operatorname{Irr}(B)=\mathcal E_\ell(X,\bar s)$.
The corresponding block of $M=N_X(A)$ induces to $B$.
\end{proposition}
\begin{proof}
Write $Q$ and $P$ for the root and weight lattices of $E_7$,
and put $\mu_b=b_1+b_2+b_3$, $\mu_c=c_1+c_2+c_3$.
The coordinate description of $P$ gives
$P\cap\operatorname{span}_{\mathbb R}\{c_j\}=\sum_j\mathbb Zc_j$.
Indeed a vector in this span has the form $(a,-a)$ with
$\sum a_i=0$. Membership in $P$ makes all the $a_i$ integers
or all half-integers. Its three coefficients on the $c_j$ are
$a_1+a_2,a_1+a_3,a_1+a_4$, all integers. This saturation proves
that $Z(\mathbf L_o)$ is connected. In contrast the $b_j$ span
has the additional weight $\mu_b/2$, giving the central component
of the compatible embedding. The central involution $z$ lies
in $Z(\mathbf L_o)^\circ$ and not in its derived subgroup.

The identity $\omega=-\mu_b-\mu_c$ writes
$s=r s_H$, where $r=(-\mu_b)(i)$ and $s_H=(-\mu_c)(i)$.
The mark $\xi s_\gamma S$ fixes $\mu_b$ with sign $\xi$
and $\mu_c$ with sign $-\xi$. Since $q\xi\equiv-1\pmod4$,
we obtain $F(s_H)=s_H$, $F(r)=r^{-1}=zr$ and $r^2=z$.
Thus the image $\bar r$ is an $F$-fixed central involution in
the dual Levi. Its dual linear character $\kappa$ is quadratic,
trivial on the derived group, and satisfies $\kappa(z)=-1$.
The faithful central value is furnished by this toral factor.

Connectedness of the centre and Lang's theorem give the
surjection $\pi_{\rm ad}$ on finite groups. On each
$\mathrm{PGL}_2(q)$ factor, take the character $\pi_4$ associated
with an order-four parameter in the $-\xi$-torus of the dual
$\mathrm{SL}_2(q)$. Its degree is $q-\xi$. Its two rank-one
restriction constituents have degree $(q-\xi)/2$ and trivial
central involution. Hence the tensor product pulled back through
$\pi_{\rm ad}$ is irreducible, multiplication by $\kappa$ gives
$\lambda_o$ with the asserted degree and central value. The tensor
parameter is $\bar s_H$, and the central twist is $\bar r$,
so its dual parameter is exactly $\bar s$. The local dual
centralizer is a connected torus, and its rational series consists
of this single character. For $\xi=1$ the rank-one source is
ordinary cuspidal. For $\xi=-1$ it is $2$-cuspidal. The order-four
parameter is split while $v_2(q+1)=1$. These descriptions supply
the required $e$-cuspidal source for $e=1,2$, respectively.

Put $n_\ell=(q-\xi)_\ell$. Then
$|L_o|_\ell=n_\ell^7$, $|A|=n_\ell^4$ and
$\lambda_o(1)_\ell=n_\ell^3$, proving central defect.
To identify the finite centralizer, use the central cocharacters
$e_j+e_{j+4}-e_4-e_8$ for $1\leq j\leq3$, together with
$\gamma$. Every root outside the residual $A_1^3$ has value
$\pm1$ or $\pm2$ on one of them. Thus it is nontrivial on $A$
for every odd $\ell$, including $\ell=3$, and
$C_{\mathbf G}(A)^\circ=\mathbf L_o$. A further component would
normalize $\mathbf L_o$ and act trivially modulo $\ell$ on its
central cocharacter lattice. Its relative Weyl action has finite
order. The principal congruence subgroup at an odd prime has no
torsion, so this action is trivial. Consequently
$C_X(A)=L_o$ and $N_X(A)=N_X(\mathbf L_o)$.

Choose a regular embedding and the character $\widetilde\lambda_o$
above $\lambda_o$. The connected local dual centralizer makes
its restriction irreducible. For the corresponding torus and
parameter $(\widetilde T,\theta)$, toral Jordan decomposition and
transitivity give
$\widetilde\lambda_o=\pm R_{\widetilde T}^{\widetilde L_o}(\theta)$
and
$R_{\widetilde L_o}^{\widetilde G}(\widetilde\lambda_o)
=\pm R_{\widetilde T}^{\widetilde G}(\theta)$.
By Lemma~\ref{lem:e7-faithful-maximal-torus}, this torus is
$q^2$-split in the $\mathrm{SL}_4(q^2)$ factor and has sign
$\xi$ in the outside $\mathrm{SL}_2(q)$ factor. Its coefficients
on the ten unipotent labels $(\alpha,\nu)$, where
$\alpha\vdash4$ and $\nu\in\{1,\mathrm{St}\}$, are
$e_{\alpha,\nu}d_\alpha$, with $e_{\alpha,\nu}\in\{1,-1\}$
and $d_\alpha$ the $S_4$ Specht degree. They are all nonzero.
The restriction formulas in \cite[Section 11.24]{Feitdraft}
therefore yield
\(R_{\mathbf L_o}^{\mathbf G}(\lambda_o)
 =\sum_{\alpha,\nu}e_{\alpha,\nu}d_\alpha
       (\chi_{\alpha,\nu,+}+\chi_{\alpha,\nu,-}).\)
The ten pairs are disjoint and exhaust
$\mathcal E(X,\bar s)$. The norm is
$4\sum_{\alpha\vdash4}d_\alpha^2=2^5\cdot3$.

Central defect supplies condition (1) of
\cite[Proposition 2.12]{KessarMalleHeightZero} by its
Proposition 2.16(3). The equality $C_X(A)=L_o$ supplies
condition (2) by its Proposition 2.13(1). Thus all displayed
constituents lie in one block $B$, and $(A,u)$ is a $B$-Brauer
pair for $u=\operatorname{bl}(\lambda_o)$. Every block in
$\mathcal E_\ell(X,\bar s)$ meets $\mathcal E(X,\bar s)$ by
\cite[Theorem 2.3(b)]{KessarMalleHeightZero}. The displayed
support therefore gives $\operatorname{Irr}(B)=\mathcal E_\ell(X,\bar s)$.
This uses the actual induction support and Brauer pair, rather
than the number of character labels.

The source stabilizer is $M=N_X(A)$, with
$M/L_o\cong S_4\times C_2\times C_2$. Retain its genuine
extension $\Lambda_o$ and the toral returns described below.
Proposition 2.7 of \cite{KessarMalleHeightZero}, applied to
$(A,u)$, gives defect $D=A$ for $\ell\geq5$ and
$D=A\rtimes C_3$ for $\ell=3$. Its order is
$|C_{\mathbf G^*}(\bar s)^F|_\ell$. The rank-four/rank-two
fixed-space argument makes $A$ characteristic in $D$, so
$N_X(D)\leq M$. The same Brauer pair identifies the block
$b_M$ of $M$ with $b_M^X=B$. Finally, connectedness of
$Z(\mathbf L_o)$ makes the normalizing diagonal action inner
on $L_o$. It fixes $\lambda_o$, equivariance of Lusztig
induction then fixes its unique support block $B$.
\end{proof}

\begin{remark}
The congruence distinction in
Proposition~\ref{prop:e7-faithful-opposite-source} is the conclusion
of the preceding embedding and induction argument. Table~4,
line~14, of \cite{KessarMalleHeightZero} and Remark~6.8 of
\cite{KessarMalleJordanDistribution} record two source pairs in
two blocks without this distinction. For $\epsilon=-\xi$, the
single-block conclusion above differs from that literal reading.
It is not quoted from either entry. The compatible case
$\epsilon=\xi$ retains the two sources and two exchanged blocks.
\end{remark}

\begin{remark}\label{rem:E7-opposite-colour-parameters}
For $\epsilon=-\xi$, the genuine source extension on $M$ retains
$\Lambda_o(n_i)=iK_jK_k$ for $\{i,j,k\}=\{1,2,3\}$.
These operators implement the determinant self-twists with their
actual squares and fourth-root toral returns. The full-colour local model can be

written uniformly. With $A^*=T_4(R)\times R$ as above, let $c_a$ act
by negating the four-entry vector and $c_u$ negate the last
coordinate. Thus
\[
 V=S_4\times\langle c_a\rangle\times\langle c_u\rangle,\;
 c_a(a\mid u)=(-a\mid u),\; c_u(a\mid u)=(a\mid -u).
\]
The extra $c_a$ acts on colours and is not a passive component
label. For $x=(a\mid u)$, if the multiset of the entries of $a$ is
stable under negation, a restoring involution $j_a=\tau c_a$ exchanges
the corresponding equal-sized Young factors. Otherwise no such
factor occurs. With the actual little group $V_x$ and its Clifford
label $\eta$, the source-sector characters are
\(\psi_{x,\eta}=\operatorname{Ind}_{I_x}^{M}
       ((\Lambda_o|_{I_x})\theta_x^+\eta),\;
 \ell\nmid\bigl(\lvert V\rvert/\lvert V_x\rvert\bigr)\eta(1).\)
The same source construction specifies the global colour and
relative label. For nonzero colour, the intrinsic central torus of
$C_{X^*}(\bar s t)$ gives the proper Levi and the same
full-centralizer and Clifford arrows. Their source scalars include
the actual inversion and fourth-root returns.
\end{remark}

\begin{lemma}\label{lem:e7-opposite-positive-anchor}
In the source of Proposition~\ref{prop:e7-faithful-opposite-source},
let $\xi=1$, so that $q=p^f\equiv3\pmod4$.
Let $E$ be the effective ordinary $\ell'$-inertia group of a matched
source pair, put $F_0=E\cap C_f$, and put
$J=\ker(F_0\longrightarrow(\mathbb Z/\ell^a\mathbb Z)^\times)$,
where the field element $\Phi^j$ acts as $p^j$.
Then $\exp(E/J)\mid\ell-1$. There is a split Levi $K$ of derived
type $D_6$, with $L_o\leq K$, such that the same source pair
identifies the covering blocks over $J$ under ordinary
Harish--Chandra induction from $KJ$ to $XJ$.
\end{lemma}
\begin{proof}
Take $\mathbf K^*=C_{\mathbf G^*}(\gamma(\mathbb G_m))$ and the
corresponding primal Levi $\mathbf K$. Its central direction is
split, so $P=KU_P$ is an ordinary parabolic subgroup.
Set $n=\ell^a$ and $A_0=Z^\circ(\mathbf K)^F_\ell\cong C_n$.
Every root has pairing $0,\pm1,\pm2$ with $\gamma$.
Thus a generator $x$ of $A_0$ has $C_X(x)=K$, also when
$\ell=3$ and $a=1$. The defect group is $D=A$ for $\ell\geq5$
and $D=A\rtimes Q_3$ for $\ell=3$. The subgroup $Q_3$
fixes $\gamma$, so $D\leq K$. Since $A$ is characteristic in $D$,
$N_X(D)\leq M$ and $N_K(D)\leq M_K=N_K(A)$.
The actual relative groups are
$M_K/L_o=S_4\times C_{2,a}$ and $M/M_K=C_{2,u}$.
The representative $n_\gamma$ centralizes the algebraic derived
group of $\mathbf K$ and has $n_\gamma^2=\gamma(-1)$.
Its source operator is $\Lambda_o(n_\gamma)=1$.

Here $f$ is odd. Choose a nonsquare $a_0\in\mathbb F_p^\times$,
$b_0^2=a_0$, and $w^{p-1}=-1$. In the regular embedding
$\widetilde{\mathbf G}=(\mathbf G\times\mathbb G_m)/
\langle(z,-1)\rangle$, the element
$C=[\mu_b(b_0),w]$ is fixed by $F_p$, namely
$F_p(b_0)=-b_0$ and $\mu_b(-1)=z$ cancel the change of $w$.
Its adjoint image is $(\mu_b/2)(a_0)$, which represents the
nontrivial diagonal class since $f$ is odd.
The vector $\mu_b$ is perpendicular to the residual $c_i$ and
$\gamma$, so $C$ centralizes $L_o$, lies in $\widetilde K$,
and commutes with $n_\gamma$.
Its actual square is $C^2=[\mu_b(a_0),w^2]$.
The Lang correction lies in the group generated by the $c_i$-root
subgroups, which commutes with $C$. Hence the corrected field lift
has $\Phi^f=1$ and $C\Phi=\Phi C$.
These relations apply to the same source operators on $K$ and $M_K$.

The group $F_0$ has order prime to $\ell$, so its image on $A$
has order dividing $\ell-1$. The diagonal factor has exponent at
most $2$, also dividing $\ell-1$, proving the asserted exponent
bound. The group $J$ fixes $A$ pointwise and preserves $P$.
For the actual preimages $\widehat X=XJ$, $\widehat K=KJ$,
$\widehat L=L_oJ$, and $\widehat M=MJ$, this gives
$C_{\widehat X}(A_0)=\widehat K$ and
$C_{\widehat X}(A)=\widehat L$.
The actual field returns are retained in these preimages.

The source $\lambda_o$ kills $A$ and has defect zero on $L_o/A$.
Its extension to $\widehat L$ is obtained by restricting the same
source extension on $M\langle\Phi\rangle$.
Its twists $\widehat\lambda_o\nu$, for $\nu\in\operatorname{Lin}(J)$,
give distinct canonical blocks of $\widehat L/A$.
They do not fuse in $\widehat M$ or $M_KJ$. The source extends to
$M\langle\Phi\rangle$, and its relative quotient commutes with $J$.
After removing the common source matrix algebra, the remaining
corners have the faithful actions of $S_4\times C_{2,a}$ and
$S_4\times C_{2,a}\times C_{2,u}$ on $A$.
Their centralizer of $A$ is $A$ itself. Consequently each fixed
source sector has one block, and the distinct $J$-lines give the
distinct covering blocks. Harris--Kn\"orr correspondence transports
these covers to $\widehat K$ and $\widehat X$.
The canonical-source argument of
\cite[Theorem 7.4 and Lemma 7.8]{RuhstorferSchaefferFryUnipotent}
then gives bijective restriction on ordinary and Brauer characters
for each of the specified covers.

Fix the cover $B_{\widehat K}$ selected by
$\widehat\lambda_o$. The $\ell'$-series basic set for the $D_6$
source lifts to this cover by the restriction bijection.
For an $\ell$-regular $y\in\widehat K$, the element $xy$ has
$\ell$-part $x$ and $C_{U_P}(xy)=1$, since
$C_{U_P}(x)=1$. Thus the averaging formula for ordinary
Harish--Chandra restriction gives
\(({}^*R\widehat\chi)(xy)
 =|U_P|^{-1}\sum_{u\in U_P}\widehat\chi(xyu)
 =\widehat\chi(xy).\)
On the relevant $\ell'$-series, ${}^*R\widehat\chi$ kills $x$.
Hence $d_x\widehat\chi=d_1{}^*R\widehat\chi$.
The basic set detects the nonzero block projection and fixes the
Brauer pair $(A_0,B_{\widehat K})$.
Commutation of $d_1$ with ordinary induction, together with its
nonnegative multiplicities, shows that every constituent of
$R_{\widehat K}^{\widehat X}\widehat\beta$, for
$\widehat\beta\in\Irr(B_{\widehat K})$, lies in the same cover
$B_{\widehat X}$.
Transitivity of Brauer pairs, using $A_0\leq A$, identifies this
cover with the one selected by $(A,\operatorname{bl}
(\widehat\lambda_o))$. The cover $b_{\widehat M}$ has this same
pair, since $C_{\widehat X}(D)\leq\widehat L\leq\widehat M$,
its induced block is $B_{\widehat X}$.
\end{proof}

\begin{lemma}\label{lem:E7-D6-anchor-transfer}
The $D_6$ source transfer used in the faithful opposite-congruence construction preserves the common factor, mixed comparison and covering-block identification of Lemma~\ref{lem:e7-opposite-positive-anchor}, both at zero colour and at nonzero colour. It retains the actual return and the faithful central scalar.
\end{lemma}
\begin{proof}
For the source models of Section~\ref{sec:even-orthogonal}, this
identification applies to the same $D_6$ pair on both sides.
When $u=0$, ordinary induction has the two multiplicity-one
constituents labelled $1,\operatorname{St}$ globally and $+,-$
locally. The global degrees have ratio $q$, while the local signs
are rational and are preserved by $C$, $\Phi$, and the source
restorers. Restricting the induced operators to the paired
constituents therefore preserves the common factor and comparison
functions. When $u\ne0$, the full dual centralizer is contained
in $\mathbf K^*$. The irreducible transfer of
\cite[Proposition 7.2 and Corollary 7.3]{GMdraft} and local induction
use the same source Hom space. A restorer involving $n_\gamma$
uses the comparison between the two parabolics from that same
construction. On $J$ these operators restrict to the ordinary
induction of Lemma~\ref{lem:e7-opposite-positive-anchor}.
Thus its covering-block identification belongs to the fixed source
pair, including the actual square of $C$ and the faithful scalar $z$.
\end{proof}

\begin{lemma}\label{lem:e7-opposite-negative-anchor}
In the source of Proposition~\ref{prop:e7-faithful-opposite-source},
let $\xi=-1$, and let $F_o$ be the odd Hall subgroup of the effective
ordinary $\ell'$-inertia group $E$ of a matched pair
$(\chi,\psi)$. The extensions over $F_o$ can be chosen in
corresponding covering blocks, with equal mixed comparison
functions. These choices restrict compatibly to every subgroup
of $F_o$ and can be incorporated into the same full mixed pair.
Moreover, $\exp(E/F_o)\mid2f_2\mid\ell-1$.
\end{lemma}
\begin{proof}
Let $\iota$ fix the roots of unity of two-power order and invert
those of odd order. The source extension $\Lambda_o$ has values
in $\mathbb Q(i)$. Its paired self-twist operators are
$iK_jK_k$, and the two occurrences of the rank-one quadratic
factor cancel in their traces. The permutation tensor operators
preserve the same pairing. Thus $\Lambda_o^\iota=\Lambda_o$.
The Young and exchange-Clifford labels $\eta$ have rational
models, whereas $\theta_x^\iota=\theta_{-x}$.
The actual element $v=d_a n_\gamma c_H$, where
$d_a=n_1n_2n_3$ and $c_H=\gamma(-1)$, sends $x$ to $-x$.
Its image $c_ac_u$ is central in $V$, so it fixes the inflated
label $\eta$. The pure toral returns have two-power order and
are killed by the odd-order colour characters. Induction therefore
gives $\psi_{x,\eta}^\iota=\psi_{-x,\eta}
=\psi_{x,\eta}^v=\psi_{x,\eta}$, including colours with an
exchange of Young factors.

For the global side choose a regular parent
$\Theta\in\Irr(\widetilde X)$ with dual parameter projecting to
$\bar s t$. The mark $-s_\gamma S$ restores $\bar s t^{-1}$ to
$\bar s t$. Its rational representative has a rational lift in
the regular dual group, by Lang's theorem for the connected
central kernel. Consequently it restores the lifted parameter up
to a central element. The connected centralizer has type-$A$
factors indexed by equal-colour position sets and, for $u=0$,
an outside $A_1$. Their unipotent labels are rational partitions
and $1,\operatorname{St}$, respectively. The mark exchanges the
two $A_3$ factors with opposition, preserves each corresponding
Frobenius-orbit label, and fixes $1,\operatorname{St}$.
The connected-centre Jordan equivariance of
\cite[Theorem 5.1]{SrinivasanVinrootGalois} gives
$\Theta^\iota=\Theta\kappa_0$, with $\kappa_0|_X=1$.
Thus $\Theta^\iota|_X=\Theta|_X$.
Its constituents form a diagonal orbit of length at most two,
so $\chi^\iota\in\{\chi,\chi^\delta\}$ for every colour.
This statement does not require individual split constituents
to be fixed by $\iota$.

Write $d=|F_o|$ and $q_0=p^{f/d}$. Then $d$ is odd and
$q_0\equiv1\pmod4$. The actual source frame has
$U^f=v^{-1}$, $Uv=vU$, and $v^4=1$.
Choose $k$ with $kd\equiv1\pmod4$ and put
$W_d=v^kU^{f/d}$. It has $W_d^d=1$ and represents the whole
field subgroup $F_o$. It preserves $A$, $M$, and the pure
$Q_3$, hence the same defect group $D$.
Put $Y=X\langle W_d\rangle$ and $H=M\langle W_d\rangle$.
Then $Y=XH$ and $N_Y(D)\leq H$.
Take $c_{\rm sc}=\mu_b(i)$, $w_d^{q_0-1}=-1$, and
$C_d=[c_{\rm sc},w_d]$ in the regular embedding.
The two minus signs give $W_d(C_d)=C_d$, and
$C_d^2=[1,-w_d^2]$ is central.
Thus $\delta_d=\operatorname{Int}(C_d)$ acts on $Y,H$, is the
identity on $F_o$, and has square one.
It preserves the same Brauer-pair diagram. The quotient
$U(C_d)C_d^{-1}$ is central, so this actual diagonal action
commutes with the field transports on $Y$, not just on its
outer quotient. It also commutes with the Galois transports.

Proposition~\ref{prop:e7-faithful-opposite-source} gives
$B^{\delta_d}=B$ and $b_M^{\delta_d}=b_M$.
The covering blocks of $B$ form a quotient torsor of
$\operatorname{Lin}(F_o)$, and the same holds locally,
see \cite[Section 7]{RuhstorferSchaefferFryUnipotent}.
Indeed, cyclicity gives extensions of the invariant character,
and their quotient-line twists meet every covering block.
Since $\delta_d$ is the identity on $F_o$, it commutes with
these twists and acts as translation on each quotient torsor.
Its square is one. A group of odd order has no nontrivial
translation of order two, so $\delta_d$ fixes every covering
block individually.

Choose $e\in\{0,1\}$ with $\chi^{\delta_d^e\iota}=\chi$.
On the extension torsor, $\delta_d^e\iota$ is affine inversion.
If $\widetilde\chi^{\delta_d^e\iota}=\widetilde\chi\nu$,
then the equation $\lambda^2=\nu$ has a unique solution in
$\operatorname{Lin}(F_o)$. It selects the unique fixed extension
$\widehat\chi_0=\widetilde\chi\lambda$.
Locally use $\iota$ itself to obtain $\widehat\psi_0$.
On covering blocks both operations act as $\iota$, since
$\delta_d$ fixes them. Hence the two extensions lie in the
unique $\iota$-fixed covers $B^0,b^0$.
Brauer induction is compatible with $\iota$, and its domain
condition follows from $N_Y(D)\leq H$.
Consequently $(b^0)^Y=B^0$.

A genuine mixed stabilizer sends each canonical extension to
another extension fixed by the same operation. Uniqueness makes
both comparison functions equal to one on $F_o$.
Trivialize the common projective factor on this cyclic group
by the same cochain on both sides. The original extensions and
the canonical ones differ by lines $\nu_g,\nu_l$.
Equality of the old and new comparison functions implies that
$\rho=\nu_l\nu_g^{-1}$ is fixed by all the mixed stabilizers.
Since $E$ is abelian and $F_o$ is its whole odd Hall subgroup,
the primary projection $E\to F_o$ extends $\rho$ without
changing this invariance. Twisting the relative model by this
line incorporates the covering-block pair into the original full
mixed model. The remaining common line changes both sides in
the same way. The actual relations $v^2=zc_H$ and $U^f=v^{-1}$
remain unchanged.

Restriction to any subgroup of $F_o$ preserves the defining
fixed-extension property, so uniqueness gives compatibility at
all its intermediate groups. Common quotient twists preserve
block induction as well. Finally $p^f\equiv-1\pmod\ell$ implies
$\operatorname{ord}_\ell(p)_2=2f_2$.
Therefore $\exp(E/F_o)\mid\operatorname{lcm}(2,f_2)
\mid2f_2\mid\ell-1$, as claimed.
\end{proof}

\begin{proposition}\label{prop:E7-faithful-final-correction}
The positive and negative faithful scalar constructions yield all ordinary intermediate-block identities for the fixed source pairs. Their correction characters preserve the mixed comparison, the actual central scalars and every inverse-factor coefficient module.
\end{proposition}
\begin{proof}
For the positive scalar branch, the canonical Dade error is
trivial on the field kernel $J$ by
Lemma~\ref{lem:e7-opposite-positive-anchor}. For the negative
branch it is trivial on $F_o$ after the common normalization in
Lemma~\ref{lem:e7-opposite-negative-anchor}.
The respective exponent bounds extend the remaining error to a
quotient character with values in $\mu_{\ell-1}$, fixed by
$\mathcal H_\ell$. The ordinary normalizer also fixes this
character because it acts trivially on the effective abelian
outer quotient. Lemmas~\ref{lem:common-dade-error} and
\ref{lem:remaining-exponent-correction} apply to these normalized
models, retaining the inverse-factor coefficient modules and
actual central scalars. The odd-cover argument alone concerns
cyclic quotient lines. The higher-dimensional coefficients use
that same common class-sum comparison.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family-e7}]
Let $X$ be the covering group in the theorem, and fix a prime
$\ell$ and a radical subgroup $R$ of $X$.
For central $R$, use the identity pair on $X=N_X(R)$.
If no block has defect group $R$, Brauer correspondence makes
the two exact-defect character sets empty. Otherwise choose a
block $B$ with defect group $D=R$ and its Brauer correspondent
$b$ in $N_X(D)$. Use the source correspondences constructed in this section
with this actual defect group and the same central character
throughout. The proper-Levi factors have types $A$, $D$ and
$E_6$. Their strong systems are established by
Theorems~\ref{thm:family-linear}, \ref{thm:family-unitary},
\ref{thm:family-even-orthogonal} and~\ref{thm:family-e6}.
Their actual-derived assembly includes the regular central
fibres, finite cokernels and component returns. Thus the
source systems required in Sections~\ref{sec:e7-proper-levi}
and~\ref{sec:e7-two-component} are available on the stated
whole-block domains.

In defining characteristic, Section~\ref{sec:e7-defining}
uses the central-character-preserving pair of
\cite[Theorem 1.3]{RuhstorferDefining} in the frame of
\cite[Corollary 7.257]{GMdraft}.
The seven root coordinates make every required prime-to-$\ell$
centralizing actor scalar. The same calculation descends through
the common central kernel. Proposition~\ref{prop:defining-common-trace}
therefore gives the block relation for this pair, with all
intermediate groups and inverse-factor coefficients.
The Steinberg defect-zero block uses the identity endpoint.

In nondefining characteristic, first take the semisimple
$\ell'$-parameter of $B$. For a proper-Levi source use
Section~\ref{sec:e7-proper-levi}. For its two-component rational
form use Section~\ref{sec:e7-two-component}.
The full-centralizer and source-normalizer arrows have the same
middle character, factor set, and central scalar.
Compose those arrows on their actual inertia groups.
Their ordinary block identities compose by transitivity of
block induction. Their mixed comparison functions compose
because the middle operators are the same.
When a central quotient is required, apply
Propositions~\ref{prop:specified-normalizer-descent} and
\ref{prop:specified-mixed-descent} to these specified integral
models, keeping their primitive block cuts.

For a unipotent parameter at $2$, use
Proposition~\ref{prop:e7-principal-two} for the principal block.
The two nonprincipal blocks have the cubic cuspidal
$E_6^\epsilon$ sources of Section~\ref{sec:e7-unipotent-two}.
Their nonsplit mixed comparison is
Lemma~\ref{lem:e7-nonprincipal-two-nonsplit}, and
Lemma~\ref{lem:e7-nonprincipal-two-odd-anchor} supplies the
ordinary correction for the same four-label pair.
The three-blocks are the principal block and the nonprincipal
$D_4$-source block of Section~\ref{sec:e7-unipotent-three}.
For good primes, Section~\ref{sec:e7-good-unipotent} treats the
scalar periods, periods three and six, the cyclic nonprincipal
sources, and the four period-four sources.
In each case use the correspondence on the complete colour and
relative-label set described there. The source-sector decomposition
is disjoint and exhausts the height-zero set, and the local
Clifford induction uses those same labels. It therefore assembles
a bijection on $B$, with the prescribed actual normalizer as
endpoint. Transport between source sectors is the transport of
the same source modules, so the bijection is equivariant on
the entire block, including returns that move a sector.

For the isolated $A_5A_2$ parameter at $2$, use the same
source correspondence in Lemma~\ref{lem:e7-a5a2-two-hc}.
Lemma~\ref{lem:e7-a5a2-two-local-source} identifies its actual
local endpoint, and Lemma~\ref{lem:e7-a5a2-two-upper} gives
the ordinary block identities for that mixed pair.

The remaining isolated parameters have the source types treated
in Sections~\ref{sec:e7-a5a2}, \ref{sec:e7-a1d6}, and
\ref{sec:e7-faithful}, namely $A_5A_2$, $A_1D_6$, the two $A_7$
forms, and the $A_3^2A_1$ forms.
Their nonzero colours use the proper-Levi arrows with the
actual component stabilizer, zero colours use their stated
ordinary source extensions.

In particular, the faithful opposite-congruence branch uses
the source proved in Proposition~\ref{prop:e7-faithful-opposite-source},
followed by Lemmas~\ref{lem:e7-opposite-positive-anchor}
and~\ref{lem:e7-opposite-negative-anchor}. Its diagonal-stable
block is therefore the block used by the odd-cover construction,
and its positive-field anchor belongs to the same mixed model.
The remark following the source proposition records the precise
difference from the published two-block entry, that entry is
not used as a proof of the opposite-congruence single-block
assertion. The compatible congruence instead keeps both blocks
and their actual diagonal exchange. These two embeddings exhaust
the faithful scalar cases by
Lemma~\ref{lem:e7-faithful-maximal-torus}.

For these constructed source pairs, the ordinary
layer comparisons now combine by
Lemmas~\ref{lem:common-dade-error},
\ref{lem:remaining-exponent-correction}, and
\ref{lem:sylow-mixed-correction}, as appropriate to the actual
outer quotient. Their correction is a single line on the
relative model, trivial on the entire implementing centralizer
and fixed by the mixed stabilizer. Thus it preserves the
base bijection, common factor, central character, and mixed
comparison functions. The class-sum calculation includes every
inverse-factor coefficient and every ordinary intermediate group.
Finally the block-butterfly transport of
\cite[Lemma 1.10]{ChenReduction} carries this same pair to the
semidirect-product ambient in the inductive condition and to
the common central-character quotient. These are precisely
its required conditions for $D$, and $D$ was arbitrary.
\end{proof}

\chapter{Groups of type \texorpdfstring{$E_8$}{E8}}\label{sec:e8}

\begin{theorem}\label{thm:family-e8}
Let $S$ be a finite simple group of type $E_8$, and let $p$ be any prime.
Then $S$ satisfies the inductive Alperin--McKay--Navarro
condition at $p$.
\end{theorem}
\section{Blocks in defining characteristic}\label{sec:e8-defining}
Let $X=E_8(q)$ with $q=p^f$, and let $U$ be the unipotent radical
of an $F$-stable Borel subgroup. Put $B=N_X(U)=TU$, where $T$ is
the corresponding split maximal torus. We use the actual field automorphism group in the defining-characteristic correspondence of Proposition~\ref{prop:e8-defining-traces}. The simple
group is centerless and its outer automorphisms are generated by
the field automorphism \cite[Section 12.5]{Feitdraft}.

\begin{lemma}\label{lem:e8-borel-centralizer}
Let $I$ be a finite group acting on $X$ by automorphisms containing
the inner action of $X$. If a $p'$-element $x\in I$ centralizes $U$,
then $x$ centralizes $X$. Moreover,
\(\bigl(\lvert X\rvert/\lvert B\rvert\bigr)\equiv1\pmod p.\)
\end{lemma}
\begin{proof}
The image of $x$ in $\Aut(X)$ normalizes $U$. Since
$N_X(U)=B$ and the chosen field automorphisms stabilize $U$, this
image can be written as $\operatorname{Int}(ut)F_p^j$ with
$u\in U$ and $t\in T$.

Let $U_2$ be the subgroup generated by positive root subgroups of
height at least $2$. On $U/U_2$ the inner action of $U$ is trivial,
and the quotient has one additive $\mathbb F_q$ coordinate for each
of the eight simple roots. Pointwise centralization of $U$ therefore
gives, for each simple root $\alpha$,
\(\alpha(t)a^{p^j}=a\;\text{for all }a\in\mathbb F_q.\)
Putting $a=1$ shows $\alpha(t)=1$, and then $a^{p^j}=a$ for all
$a\in\mathbb F_q$, so $f\mid j$. The simple roots form a basis of
the character lattice of $E_8$. Hence $t=1$. The image of $x$ is
therefore an inner automorphism induced by an element of the
$p$-group $U$. As that image also has $p'$-order, it is trivial.
This proves $x\in C_I(X)$.

Finally, $U$ is a Sylow $p$-subgroup of $X$ and $B=N_X(U)$, so
$\bigl(\lvert X\rvert/\lvert B\rvert\bigr)$ is the number of Sylow $p$-subgroups. Sylow's theorem gives
the congruence.
\end{proof}

\begin{proposition}\label{prop:e8-defining-traces}
Let $X=E_8(q)$, where $q=p^f$, let $U\in\operatorname{Syl}_p(X)$,
and put $B=N_X(U)$. For $\chi\in\Irr_{p'}(X)$, take its image
$\psi\in\Irr_{p'}(B)$ and the associated pair
$\mathcal P,\mathcal Q$ from the defining-characteristic
correspondence of \cite[Theorem 1.3]{RuhstorferDefining}, as used
in \cite[Theorem 7.284]{GMdraft}. On its ordinary inertia groups
$I,H$, these same representations give the block relation
\((I,X,\chi)\ \geq_b\ (H,B,\psi).\)
\end{proposition}
\begin{proof}
The cited correspondence supplies $I=XH$, $X\cap H=B$, a common
factor set on $H$, and equal scalars on $C_I(X)$. Its joint
equivariance and mixed comparison functions belong to this same
associated pair. The defining-characteristic block classification
\cite[Proposition 1.18 and Theorem 3.3]{CabanesLocal} places all
$p'$-degree characters of $X$ in the principal block of defect $U$.
Every block of $B$ has defect $U$, since $U$ is normal and Sylow
in $B$. Brauer correspondence therefore makes the block of $\psi$
the unique correspondent of that principal block. In particular,
both members of the pair have height zero and common defect $U$.

For the normalized trace criterion of
\cite[Theorem 4.4]{NavarroSpath}, take a $p'$-element $x\in H$
such that $U$ is a Sylow $p$-subgroup of $C_X(x)$. In particular,
$x$ centralizes $U$. Lemma~\ref{lem:e8-borel-centralizer} gives
$x\in C_I(X)$, so $\mathcal P(x)$ and $\mathcal Q(x)$ are the
same scalar $\lambda$ times their respective identity matrices.

Since the two blocks have Sylow defect and both characters have
height zero, their degrees are prime to $p$. The normalized traces
in the criterion are therefore
\[
 \left(\frac{|X|_{p'}\operatorname{tr}\mathcal P(x)}
 {\chi(1)_{p'}}\right)^*
   =\bigl(|X|_{p'}\lambda\bigr)^*,
 \;
 \left(\frac{|B|_{p'}\operatorname{tr}\mathcal Q(x)}
 {\psi(1)_{p'}}\right)^*
   =\bigl(|B|_{p'}\lambda\bigr)^*.
\]
Here $(-)^*$ denotes reduction in the local coefficient ring used
in the criterion. Since $U$ is Sylow in both $X$ and $B$,
$|X|_{p'}=\bigl(\lvert X\rvert/\lvert B\rvert\bigr)|B|_{p'}$. The index is $1$ modulo $p$ by
Lemma~\ref{lem:e8-borel-centralizer}. The normalized traces agree.
All the hypotheses of the cited criterion now hold, including
$N_X(U)=B$, and it yields the ordinary block relation on the original
pair of projective representations.
\end{proof}

The pair in Proposition~\ref{prop:e8-defining-traces} is the pair
of the cited defining-characteristic correspondence. The trace
calculation changes neither representation, so its common factor
set, central scalars and mixed functions also give the mixed block
relation. The defect-zero endpoint uses the identity correspondence.
\begin{proposition}\label{prop:e8-defining-correspondence}
For $X=E_8(q)$ in defining characteristic $p$, let $b_0$ be its
principal $p$-block and let $c_0$ be the Brauer correspondent in
$B=N_X(U)$. There is an
$\Aut(X)_U\times\mathcal H_p$-equivariant bijection
\(\Irr_0(b_0)\xrightarrow{\Omega}\Irr_0(c_0)\)
whose associated projective representations have the same factor
set and central scalars, equal mixed comparison functions, and the
ordinary block relation of Proposition~\ref{prop:e8-defining-traces}.
\end{proposition}
\begin{proof}
The defining-characteristic block theorem of Dagger and Humphreys
gives exactly two $p$-blocks of $X$, namely the principal block and the
defect-zero Steinberg block, see
\cite[Proposition 1.18 and Theorem 3.3]{CabanesLocal}.
Consequently
$\Irr_0(b_0)=\Irr_{p'}(X)$. Every $p$-block of $B$ has defect
containing its normal $p$-subgroup $U$. Thus all its blocks have
defect $U$. Brauer's first main theorem identifies them with the
blocks of $X$ of defect $U$, of which there is exactly one. Hence
$B$ has just the block $c_0$, and
$\Irr_0(c_0)=\Irr_{p'}(B)$.

The defining-characteristic inductive Galois--McKay construction
\cite[Theorem 1.3]{RuhstorferDefining}, as applied to type $E_8$
in \cite[Theorem 7.284]{GMdraft}, gives the equivariant bijection
and, for each matched pair, associated projective representations
with the same factor set, central scalars and mixed comparison
functions. These are taken on the ordinary inertia groups prescribed
by that construction. Proposition~\ref{prop:e8-defining-traces}
applies to those same representations because both base blocks have
defect $U$. It supplies the ordinary block relation without changing
their mixed comparison data.
\end{proof}

The Steinberg character belongs to the defect-zero block and is
handled by the identity correspondence at the central radical
subgroup $1$. The preceding proposition addresses the noncentral
Sylow-defect case. Its use in the full reduction also retains the
ambient and central-quotient conventions of the inductive condition.
\section{The case of nonisolated blocks}\label{sec:E8-nonisolated}
\begin{remark}
Let $\mathbf G$ be of type $E_8$ with Frobenius endomorphism $F$,
write $X=\mathbf G^F$, and let $\ell$ be a prime distinct from the
defining characteristic. We identify the dual root datum with that of
$E_8$. Fix an $\ell'$-element
$s\in\mathbf G^{*F^*}$ which is non-isolated, and put
\(\mathbf C=C_{\mathbf G^*}(s),\;
 \mathbf S=Z^\circ(\mathbf C),\;
 \mathbf L^*=C_{\mathbf G^*}(\mathbf S).\)
The centralizer $\mathbf C$ is connected and is contained in the proper
$F^*$-stable Levi subgroup $\mathbf L^*$. Let $\mathbf L$ be a dual
$F$-stable Levi subgroup and set $L=\mathbf L^F$.
\end{remark}

\begin{lemma}\label{lem:e8-one-levi}
If $t\in C_{\mathbf G^*}(s)$ is an $\ell$-element, then
\(C_{\mathbf G^*}(st)\leq C_{\mathbf G^*}(s)\leq\mathbf L^* .\)
The connected torus $\mathbf S$ and the Levi $\mathbf L^*$ are unchanged
when $s$ is replaced by a power $s^a$ with $(a,|s|)=1$, field
automorphisms and conjugation transport the construction naturally.
\end{lemma}
\begin{proof}
Since $s$ and $t$ commute and have coprime orders, the Chinese remainder
theorem gives an integer $a$ with $s=(st)^a$. Every element
centralizing $st$ therefore centralizes $s$. The second assertion
follows from equality of the centralizers of $s$ and $s^a$ and from
functoriality of connected centers and centralizers under the stated
automorphisms.
\end{proof}

\begin{remark}
The lemma is the reason to use a single proper Levi for all the
$\ell$-series attached to the fixed $\ell'$-element $s$. The
centralizer of $st$ remains inside $\mathbf L^*$ for every relevant
$\ell$-element $t$. It does not replace the blockwise source data.
For a block $b$ in this series, write $c$ for the corresponding source
block of $L$, $D$ for a common chosen defect group, and
$c_D,b_D$ for the corresponding normalizer blocks. The global and local Morita maps $R$ and $R_D$ are defined from the same primitive block corner, as constructed below. The source bijection $\Phi_c$ therefore gives the correspondence
\(\Omega_b=R_D\circ\Phi_c\circ R^{-1}.\)
The source correspondence and the two arrows are taken on their whole specified blocks. The product fixed-point construction below realizes their ordinary and mixed transports on the same source model. Its concentrated Morita cohomology gives the ordinary upper equivalences, and its Brauer construction at the diagonal defect gives the corresponding local block square. Thus the two arrows retain both the intermediate-block relation and the mixed comparison functions.
\end{remark}

\begin{lemma}\label{lem:e8-levi-points}
Let $\mathbf L$ be an $F$-stable Levi subgroup of $\mathbf G$ of type
$E_8$, and set $\mathbf H=[\mathbf L,\mathbf L]$ and
$\mathbf Z=Z^\circ(\mathbf L)$. Then $Z(\mathbf L)=\mathbf Z$ is
connected, $\mathbf H$ is simply connected, and
\(1\longrightarrow \mathbf H^F\longrightarrow \mathbf L^F
   \longrightarrow(\mathbf L/\mathbf H)^F\longrightarrow1.\)
Moreover,
\(\mathbf L^F/(\mathbf H^F\mathbf Z^F)
   \cong H^1(F,Z(\mathbf H)).\)
\end{lemma}
\begin{proof}
After conjugating to a standard Levi, the character group of its
center is the character lattice of a maximal torus modulo the lattice
generated by the simple roots of the Levi. In type $E_8$ the simple
roots form a basis of the full character lattice, so this quotient is
free. Thus the center is connected. Since $\mathbf G$ is simply
connected, the derived subgroup of a Levi is simply connected as well.

The exact sequence
$1\to\mathbf H\to\mathbf L\to\mathbf L/\mathbf H\to1$ and Lang's
theorem for the connected group $\mathbf H$ yield the first finite
group sequence. The restriction of the quotient map to $\mathbf Z$
has kernel $\mathbf Z\cap\mathbf H=Z(\mathbf H)$ and is surjective as
a morphism of algebraic groups. Applying the fixed-point cohomology
sequence to
$1\to Z(\mathbf H)\to\mathbf Z\to\mathbf L/\mathbf H\to1$ and
using Lang's theorem for the connected torus $\mathbf Z$ gives
$(\mathbf L/\mathbf H)^F/\operatorname{im}(\mathbf Z^F)
 \cong H^1(F,Z(\mathbf H))$. Together with the first sequence this
is the asserted quotient.
\end{proof}

\begin{proposition}
For the fixed non-isolated parameter $s$, let $c$ and $b$ be the corresponding blocks of $L$ and $X$, with common defect group $D$. The product fixed-point construction with actual return $s_0$ realizes the global and local Morita maps $R,R_D$ on one integral complex. Its ordinary upper transports preserve the maximal Brauer pair, the intermediate block correspondence and all inverse-factor coefficients.
\end{proposition}
\begin{proof}
Consequently $\mathbf H^F\mathbf Z^F$ need not be all of
$\mathbf L^F$. A construction on the finite derived subgroup and the
connected-center points must account for the remaining quotient, as
well as for their central intersection. The natural projection
$\mathbf L^F\to(\mathbf L/\mathbf H)^F$ retains all these positions
at once. The Clifford maps and block compatibility for this quotient are obtained from the common product fixed-point model and its primitive block corners below. The actual return element $s_0$ is retained in both arrows.
For the ordinary source stabilizer, take the actual field
generator $\psi$ of quotient order $r$, with
\(\psi^r=\operatorname{Int}(s_0)F,\; s_0\in L.\)
The degree-zero stabilizer, after restoring the fixed semisimple
parameter, is represented inside the Levi and the implementing
centre. Choose a parabolic radical $U$ with Levi $\mathbf L$ that
is stable under this degree-zero action. On $\mathbf G^r$, let
$\tau$ cyclically permute coordinates with the final return
$\operatorname{Int}(s_0)$ and put
\(\mathfrak F=\tau^{-1}\operatorname{diag}(\psi),\;
 \tau^r=\operatorname{diag}(\operatorname{Int}(s_0)).\)
The fixed-point identification at the first coordinate gives the
original pair $(X,L)$. On the dual product the semisimple
parameter has, in each coordinate, its full centralizer inside
the corresponding Levi factor. The whole-series equivalence of \cite[Theorem 2.28]{RuhstorferJordan} therefore applies to the product variety with this actual ordinary action. Its primitive block corner gives the
specified source block $c$ and ambient block $b$, not just an
individual ordinary character.

Let $\mathcal C$ be the corresponding integral permutation
complex and let $\mathcal M$ be its specified concentrated
Morita cohomology. The ordinary action and the actual return
$s_0$ are carried by the same model. For an ordinary intermediate
group, the concentrated-cohomology lifting gives the
upper Morita transport, including when the quotient index is
divisible by $\ell$. The separate derived statement for the
complex is not strengthened here to an arbitrary-index Rickard
homotopy equivalence. The source and ambient maps $R,R_D$ are
obtained from this one geometric construction.

More precisely, the alternating variety model is first cut on
the right by the primitive block idempotent of $c$ and on the
left by that of $b$. Its finite ordinary action carries the
actual wraparound $s_0$. The resulting compact-support
$\ell$-permutation complex is the object to which the
whole-series theorem is applied. Its specified concentrated
cohomology is an $\mathcal O$-free Morita bimodule
$\mathcal M$. For an ordinary upper group, induce this
already extended bimodule. The concentrated Morita lifting
in \cite[Theorem 1.7(b) and Remark 1.8]{RuhstorferJordan}
gives the corresponding upper equivalence and its
restriction compatibility, without averaging over the outer
quotient. Applying the derived lifting statement to the
complex itself gives a derived equivalence. No stronger
arbitrary-index Rickard statement is used.

For the local arrow, let $D$ be the chosen common defect group.
In the product fixed-point model it becomes the diagonal tuple
\(\widehat D=\{(x,\psi(x),\ldots,\psi^{r-1}(x))\mid x\in D\}
 \cong D.\)
The Brauer construction is applied to the original complex at
$\Delta\widehat D$ before passing to its local Morita model.
The local equivalence and its ordinary action use the
actual normalizers $N_X(D)$ and $N_L(D)$. The restriction and
Harris--Kn\"orr square retain the same maximal Brauer pair, so
the ordinary intermediate blocks and inverse-factor coefficients
are transported through the two arrows together. No Brauer
functor is applied formally to the Morita cohomology in place of
the original permutation complex.

The first-coordinate identification also explains the
diagonal tuple. An element of the fixed-point defect group
has its successive coordinates prescribed by $\psi$, so
the lifted defect is one copy of $D$, not an independent
product of $r$ defect groups. Taking the Brauer construction
at $\Delta\widehat D$ retains the finite normalizer action
that was already present on $\mathcal C$. The local
geometric Morita model is then taken from this Brauer
corner. With the same maximal Brauer pair,
\cite[Lemma 1.20 and Remark 1.21]{RuhstorferJordan}
give the restriction and Harris--Kn\"orr compatibilities
used in the ordinary block square.
\end{proof}

\begin{proposition}
In the preceding construction, every mixed actor $(\vartheta,\sigma)$ restoring the source block transports its projective factor and comparison function through both $R$ and $R_D$. The actual return $s_0$, centralizer scalar and ordinary Brauer square are preserved.
\end{proposition}
\begin{proof}
For the mixed return, let $(\vartheta,\sigma)$ stabilize the
chosen source block, where $\sigma\in\mathcal H_\ell$ and
$\vartheta$ is an actual inner--field actor preserving the chosen
Levi after source restoration. Its field exponent need not belong
to the ordinary source inertia. Since ordinary and coefficient
actions commute, the degree-zero stabilizer condition
places the commutator of $\psi^j$ and $\vartheta$ in $L$. There
are actual elements $l_j\in L$, with $l_0=1$, such that
\(\psi^j\vartheta=\operatorname{Int}(l_j)\vartheta\psi^j.\)
Put $\vartheta_j=\operatorname{Int}(l_j)\vartheta$ and apply
$\vartheta_j$ in the $j$th coordinate of $\mathbf G^r$. Then
$\vartheta_j\psi=\psi\vartheta_{j-1}$, while the boundary return
is transported by $s_0$. The resulting product actor commutes with
$\mathfrak F$ and restricts to $\vartheta$ on the first fixed
coordinate. Its image of $U^r$ is the product of another parabolic
radical $V$ with the same Levi. The actual ordinary return is
transported, not replaced by the identity.

The coordinate calculation uses the actual inner--field
expressions for $\psi$ and $\vartheta$. Their field powers
commute, so their commutator has field degree zero. It
stabilizes the chosen source block and Levi. The source
normalizer condition places its implementing element in
$L$. Since the ambient $E_8$ group is centerless, the
implementer has no additional central ambiguity. At the
wraparound, $\psi^r=\operatorname{Int}(s_0)F$ and
$\vartheta F=F\vartheta$ give
\(\vartheta_r
 =\operatorname{Int}(s_0)\vartheta_0
    \operatorname{Int}(s_0)^{-1}.\)
Consequently the product actor commutes with $\mathfrak F$
also at the last coordinate. If $V=\vartheta(U)$, each
$l_j\in L$ normalizes $V$, and the image of $U^r$ is
$V^r$. Both radicals are stable under the same cyclic
ordinary action, whose final coordinate is conjugation by
$s_0$.

The parabolic comparison for $U^r$ and $V^r$ is
equivariant for the same disconnected Levi and ordinary action.
The coefficient twist transports the series and primitive block
idempotents on the integral complex, composing it with the
product actor gives the specified mixed-twisted isomorphism of
the global Morita model. Tensoring that model with the chosen
source projective representation preserves its factor set and
the comparison function $\mu_{\vartheta,\sigma}$.
After an actual Levi correction restoring the maximal source pair,
the same product actor preserves $\widehat D$. The local
geometric comparison at the actual normalizers transports the
same $\mu_{\vartheta,\sigma}$ on $R_D$. The ordinary Brauer and
Harris--Kn\"orr square remains the one just constructed from
$\mathcal C$. It is not inferred merely from a choice of mixed
intertwiner.

The geometric transport and parabolic comparison give the
global twisted module isomorphism with the same ordinary
action. The coefficient twist is applied separately to the
constant-coefficient integral complex and carries the series
and primitive block idempotents to their transported
idempotents. After the actual return to $c$, the two
operations give a mixed-twisted isomorphism of the selected
Morita model. It is enough to have this isomorphism for
each mixed actor. The construction does not require the
chosen parabolic-comparison maps to form a strict mixed
group action.

The ordinary Morita action on the bimodule is genuine.
Thus tensoring it with the fixed source projective model
does not alter the source factor set. The source comparison
function is carried to the global model by the same tensor.
After an $L$-conjugacy restoring the chosen maximal source
pair, the product actor preserves $\widehat D$. The local
geometric comparison at the actual normalizers gives the
same tensor statement for $R_D$. This uses the specified
local geometric model and does not require the Brauer image
of one chosen global intertwiner to equal a separately
chosen local intertwiner.
\end{proof}

\begin{proposition}
Let $H=[\mathbf L,\mathbf L]^F$. The block systems on its actual derived factors assemble through the full quotient $L/H$ into the source block relation at $N_L(D)$. This assembly retains the chosen central character, actual defect group, projective factors, mixed comparisons and every quotient coefficient.
\end{proposition}
\begin{proof}
The source factor assembly uses the actual finite Levi points.
The factors of $[\mathbf L,\mathbf L]$ have the $A$, $D$, $E_6$ or $E_7$ types, with their rational twists and
Frobenius cycles. Product and permutation transports, the central
quotient, and Clifford gluing through the finite torus quotient
use the same source pair and retain the central character and
actual defect. The displayed finite-point exact sequence is
therefore part of the source data, not an identification of
$L$ with a direct product. The faithful regular $E_7$ source retains its actual finite central fibre. The connected-centre construction below identifies this source in the faithful $A_3(q^2)A_1(q).2$ series and performs the comparison on that precise block.

For the finite-source assembly, write
$H=[\mathbf L,\mathbf L]^F$ and use the full abelian
quotient $L/H$ in Lemma~\ref{lem:e8-levi-points}. Theorems~\ref{thm:family-linear}, \ref{thm:family-unitary}, \ref{thm:family-even-orthogonal}, \ref{thm:family-e6} and~\ref{thm:family-e7} provide the full block systems on the actual derived factors, including their field-cycle and diagram returns.
Their product and permutation construction keeps the
same factor sets, central scalars and mixed comparison
functions. For a source block $c_0$ covered by the
selected block of $L$, use its actual inertia
$I_L(c_0)$, defect conjugacy supplies the normalizer
representatives in that inertia. Clifford induction is
performed through the actual quotient $L/H$, and a moving
covered block is carried by its Fong orbit.

In the final normal-defect step, use the specified
$D$-adapted linear constituent $\nu$ and its kernel.
After passing to the indicated quotient, the covered
defect becomes central in the relevant inertia group. The
central-defect correspondence
\cite{ChenCentralDefectDGN} retains the chosen central
character. Restoring the quotient block, inflating and
applying Clifford induction gives the actual endpoint
$N_L(D)$. The factor systems are the previously constructed linear, unitary and smaller-rank systems, tensored with the same central character. The central-defect correspondence preserves this character, while Clifford induction retains their common factor and every quotient coefficient. Thus this construction gives the block relation at the actual endpoint $N_L(D)$.
\end{proof}

\begin{proposition}
Let $R=\mathbf R^F$ be the connected-centre $E_7$ Levi in $E_8(q)$, let $\ell\mid q-\xi$ be odd, and assume $q\equiv-\xi\pmod4$. For a fixed regular lift $\widetilde s$ in the faithful $A_3(q^2)A_1(q).2$ series, its regular packet is one block. Its source inertia has quotient $S_4\times C_2$, and its global and local height-zero labels have the common cut $\ell\nmid\bigl(\lvert S_4\times C_2\rvert/\lvert W_x\rvert\bigr)\eta(1)$ described below. The central colour and actual finite central fibre are retained.
\end{proposition}
\begin{proof}
For that source, let $\mathbf R$ be the actual $E_8$-Levi with
derived type $E_7$ and one-dimensional connected centre, and put
$R=\mathbf R^F$. Take odd $\ell\mid q-\xi$, with
$\xi\in\{\pm1\}$ and $q\equiv-\xi\pmod4$, and set
$n=(q-\xi)_\ell$. The specified regular dual parameter
$\widetilde s$ projects to the faithful $A_3(q^2)A_1(q).2$
series. Its centralizer in the connected-centre dual group is
connected, with rational semisimple factors $A_3(q^2)$ and
$A_1(q)$. The extra component of the projected centralizer changes
the chosen central lift and is not part of this fixed source.

The relevant unipotent source on the $A_3(q^2)$ factor is its
$q^2$-split torus source. On the $A_1$ factor it is the
$\xi$-marked torus source. The central-defect
classification gives one block for the fixed regular packet,
\(\operatorname{Irr}(\widetilde B)=\mathcal E_\ell(R,\widetilde s).\)
The actual connected centre and finite central fibre remain
present. This is a statement about the fixed regular packet, not
about the number of blocks after restriction to simply connected
$E_7$.

The block statement is for one fixed central lift
$\widetilde s$. The two rational factors of its connected
centralizer have the indicated unique unipotent
$e$-cuspidal torus sources. On $A_3(q^2)$ the period is
one, while the $A_1(q)$ torus has sign $\xi$. The finite
central isogeny kernel is a two-group and does not split
this source further at the present odd prime. The
central-defect block distribution
\cite[Proposition 3.3]{KessarMalleJordanDistribution}
then applies to that regular packet, including $\ell=3$.
Different central $\ell'$-lifts remain different packets
and are transported by their central twists.

Let $K$ be the actual source Levi and $\widetilde\lambda$ its
central-defect source. In the model
$\widetilde\lambda(1)=(q-\xi)^3$ and its defect is
$A=Z(K)_\ell$. Its actual inertia is
\(I=N_R(K,\widetilde\lambda),\;
 I/K\cong W(D_3)\times C_2\cong S_4\times C_2.\)
The source extension retains the marked root operators. On the
relevant even products their matrices are
$\Lambda(n_i n_j)=-K_iK_j$. Pure permutations and the actual
toral returns are retained. The extra inversion in the projected
simply connected model does not fix the chosen regular lift, a
moving source is instead carried through its actual Fong orbit.

In the marked normalizer, the individual signed root
operators $n_i$ need not preserve the chosen regular
central line. The even signed subgroup does preserve it.
On that subgroup the fourth-root factors in the source
operators cancel in the displayed products. Together with
the pure permutation operators and the actual $n_\gamma$
return, these matrices give the specified ordinary source
extension on $I$. The associated central character is
the one belonging to $\widetilde s$, and the toral squares
and returns remain those of the actual finite group.

Let $A_0=Z(\mathbf R)^F_\ell$. The colour coordinates
are
\(A^*\cong A_0^*\times
 \{(a_1,\ldots,a_4)\in(\mathbb Z/n)^4\mid \textstyle\sum_i a_i=0\}
 \times\mathbb Z/n.\)
The group $S_4$ permutes the four coordinates and $C_2$ inverts
the last coordinate. For $x=(z\mid a\mid u)$, let $m_b$ count the
coordinates of $a$ equal to $b$. The corresponding stabilizer is
\(W_x=\Bigl(\prod_b S_{m_b}\Bigr)\times C_u,\;
 C_u=\begin{cases}C_2,&u=0,\\1,&u\ne0.\end{cases}\)
The actual source extension, $\ell$-primary colour line and
$\eta\in\operatorname{Irr}(W_x)$ give the local Clifford label,
followed by the same Fong induction. The global Jordan
degree and local degree formulas give the identical height-zero
cut
\(\ell\nmid\bigl(\lvert S_4\times C_2\rvert/\lvert W_x\rvert\bigr)\eta(1).\)
The central colour $z$ is retained. No extra identification of
$a$ with $-a$ is imposed on this fixed regular source.

For $\ell\ge5$, the order of $S_4\times C_2$ is an
$\ell'$-number, so every Clifford label satisfies the
displayed height-zero cut. For $\ell=3$, a Sylow
three-subgroup is generated by a three-cycle. The orbit
index is prime to three precisely when the four-coordinate
multiset has a repeated value of multiplicity at least
three. Together with $\sum_i a_i=0$, the possibilities,
up to $S_4$, are
\(a=0,\; a=(v,v,v,-3v)\;(v\ne0).\)
For each such colour retain the characters of $W_x$ whose
degrees are prime to three and retain all central colours
$z\in A_0^*$. The values $v$ and $-v$ are not identified
by the fixed-source inertia unless they already lie in the
same displayed $S_4$-orbit. The global Jordan degree
formula gives the same cut. The relevant semisimple
$\ell$-element must centralize a Sylow $\ell$-subgroup
of the connected dual centralizer, and the remaining
type-$A$ degree factor is the corresponding Young degree.

The specified defect is $D=A$ if $\ell\ge5$, and
$D=A\rtimes C_3$ if $\ell=3$, using a pure three-cycle. In the
latter case $\bigl(\lvert A\rvert/\lvert C_A(C_3)\rvert\bigr)=n^2>3$. Any abelian subgroup not
contained in $A$ has order at most $3|C_A(C_3)|<|A|$. Hence $A$
is characteristic in $D$. The local subgroup consequently
contains the actual normalizer of $D$, in either prime range.
\end{proof}

\begin{proposition}
For the regular source of the preceding proposition, the global and local source models extend through the complete finite regular quotient with the same mixed comparison. They can be normalized on the cyclic field inertia so that every ordinary intermediate layer and every inverse-factor coefficient satisfy the block-induction relation.
\end{proposition}
\begin{proof}
The projective source pair is lifted through the actual
regular group as follows. Write $S=[\mathbf R,\mathbf R]^F$ and
retain the complete finite quotient $R/S$. On the two inertia
groups use the same central character and the same inverse-factor
coefficient, then apply Clifford induction to the actual global
and local groups. The same factor set and mixed comparison are
transported through this tensor pair. The scalar models
retain their field and parabolic returns, including the high
two-part field case, and source-moving actors use the actual
normalizer lift before a fixed isotypic constituent is selected.
Clifford induction therefore lifts the same source matrices through the complete regular quotient, including every inverse-factor coefficient. The actual return and moving-source intertwiner are transported before taking the isotypic component, so the whole-domain comparison uses this constructed pair.

In particular, on the negative scalar branch the marked
field model retains the relations
\(U^f=v^{-1},\; Uv=vU,\;
 v^2=zc_H,\)
where $z$ is the usual derived central involution and
$c_H$ is the indicated toral involution. The equality
$v^2=z$ holds only after applying the specified source
representation, which kills $c_H$. It is not a relation
in the ambient group. When $f$ is even, the congruence
$p^f\equiv-1\pmod\ell$ gives
$2f_2\mid\ell-1$, with $f_2$ the two-part of $f$.
This is the root-of-unity bound used by the global and local field operators. When $f$ is odd, the
same models use their specified odd-field return. Evaluate the actual words $U^f=v^{-1}$ and $v^2=zc_H$ on both representations before taking the regular quotient. Their common source matrix kills $c_H$ and retains the scalar of $z$, so the quotient preserves the field comparison and full centralizer scalar.

For the upper-block step, first remove the common odd-order
central line on both sides. Let $\iota$ fix two-power roots and
invert odd-order roots. The restoring Weyl word gives the
same quadratic line $\varepsilon$ on the normalized pair, namely
\(\chi_0^\iota=\chi_0\varepsilon,\;
 \psi_0^\iota=\psi_0\varepsilon|_M.\)
On the odd Hall field layer use the unique quadratic extension
$\widehat\varepsilon$ and put
$\mathcal T(\alpha)=\alpha^\iota\widehat\varepsilon$. Its action
on the odd extension and covering-block torsors is affine
inversion. Squaring is bijective on their odd translation groups,
so each side has a unique $\mathcal T$-fixed extension and cover.
The Brauer induction identifies these covers, and their
difference line is fixed by the specified mixed returns. Extend
that line through the odd projection of the cyclic field quotient
and restore the common odd central line on both sides.

The common odd-order central line is defined on the full
finite quotient $R/S$, not merely on
$R/(S Z(\mathbf R)^F)$. Since the latter quotient and
$S\cap Z(\mathbf R)^F$ are two-groups, the odd part of the
chosen central character extends uniquely as an odd-order
linear character $\rho$ of $R/S$. Remove $\rho$ on both
sides and extend it through the cyclic ordinary field
inertia using the same chosen extension on the global and
local groups. This extension need not itself be
$\mathcal H_\ell$-fixed. Its comparison ratio is common to
the two models and is restored at the end.

On the normalized pair the specified restoring Weyl word
acts on the regular dual lift by a central element
$c_*$ of order at most two. The corresponding quadratic
character $\varepsilon$ of $R/S$ is independent of the
colour and Young label. Thus the stated same-source
models give
\(\chi_0^\iota=\chi_0\varepsilon,\;
 \psi_0^\iota=\psi_0\varepsilon|_M.\)
The unique quadratic extension to the odd Hall layer
defines the same involution $\mathcal T$ on both
extension torsors. Its action on the odd translation group
is inversion, because squaring is bijective there, an
affine inversion has a unique fixed point. The same
argument applies to the cover torsors. Brauer induction
and common twisting take the unique local fixed cover to
the unique global fixed cover. Mixed returns commute with
this involution, so the resulting relative correction line
is mixed fixed and may be restricted coherently to every
odd sublayer.

On the remaining cyclic two-quotient, the top-cover
comparison differs by a quotient line $\delta$. In the positive
scalar case this quotient is trivial in the stated congruence. In
the negative case $2f_2\mid\ell-1$ places the values of $\delta$
in $\mu_{\ell-1}$. The same local correction is therefore
$\mathcal H_\ell$-fixed and preserves the mixed functions and
the odd layer. Restrict the same genuine extensions to each intermediate layer. A normal $\ell$-extension has a unique covering block. All other cyclic coefficients are obtained by the same quotient twist. The transport of \cite[Lemma 1.10]{ChenReduction} then gives the comparison for every implementing group and inverse-factor coefficient. These steps use the actual regular packet and do not
resolve or invoke the conflicting older simply connected block
counts.

For the last covering-block correction, let $Y$ be the
actual ordinary inertia group of the pair and $Y_O$ the
preimage of its odd Hall quotient. The normalized global
and local extensions already have matched blocks over
$Y_O$. On the remaining cyclic two-quotient, the
quotient-linear characters act transitively on the covers
of this common lower block. Hence a line $\delta$ aligns
the two top blocks. If $\xi=1$, the stated congruence
forces the field degree to be odd, so this two-quotient
is trivial. If $\xi=-1$, its exponent divides $f_2$ and
$2f_2\mid\ell-1$. Consequently $\delta$ is
$\mathcal H_\ell$-fixed. Inflating $\delta$ through the
two-primary projection preserves the already matched odd
layer and the common mixed comparison.

For an intermediate $R\le U\le Y$ inside the
$\ell'$-field layer, the restriction of a genuine
extension is irreducible because its restriction to $R$
is irreducible. Its block is invariant under the top
group and is the unique block of $U$ covered by the top
block. The same assertion holds locally. The specified
block-induction theorem gives a local induced block
covered by the matched global top block, uniqueness
identifies it with the global restriction block. For
the remaining $\ell$-quotient, stable blocks have unique
covers, and the same induction argument applies. Common
linear quotient twists give the other cyclic
inverse-factor coefficients. For the implementing groups beyond this cyclic effective quotient, apply \cite[Lemma 1.10]{ChenReduction} to the same pair and its common centralizer scalar. This retains all inverse-factor coefficients.
\end{proof}

\begin{proposition}
For the blocks $b,c$ and maps $R,R_D$ of the preceding construction, $\Omega_b=R_D\Phi_cR^{-1}$ preserves the common centralizer scalar, mixed comparison functions and ordinary block relation, including all inverse-factor coefficients.
\end{proposition}
\begin{proof}
The source systems above use the actual finite central quotient, and the two geometric arrows are obtained from the same complex by its global and Brauer-local constructions. Their common mixed parabolic operators therefore transport this source relation on the same pair. Their composite is precisely
$\Omega_b=R_D\Phi_cR^{-1}$, retaining its common centralizer
scalars, mixed functions, ordinary block square and indicated
coefficients. These are the conditions of the non-isolated
construction, including its source-specific dependencies.
\end{proof}

\section{Periods at odd primes}\label{sec:E8-periods}
\begin{lemma}
Let $X=E_8(q)$, let $\ell\ne p$ be odd, and put $e=\operatorname{ord}_\ell(q)$. The valuation of $|X|$ is given by \eqref{eq:e8-valuation}, and the periods and their multiplicities are those in the table below, with the stated extra contributions at $\ell=3,5,7$.
\end{lemma}
\begin{proof}
Let $X=E_8(q)$ and let $\ell\ne p$ be odd. Set
$e=\operatorname{ord}_\ell(q)$ and $a=v_\ell(q^e-1)$, and let
\(\mathcal D=\{2,8,12,14,18,20,24,30\}.\)
The order formula is
\(|X|=q^{120}\prod_{d\in\mathcal D}(q^d-1).\)
Writing $m_e=|\{d\in\mathcal D\mid e\mid d\}|$, we have
\begin{equation}\label{eq:e8-valuation}
 v_\ell(|X|)=a\,m_e+
 \sum_{\substack{d\in\mathcal D\\ e\mid d}}v_\ell(d/e).
\end{equation}
Indeed, $\ell$ divides $q^d-1$ precisely when $e\mid d$, and for
$d=er$ the lifting-the-exponent formula gives
$v_\ell(q^d-1)=v_\ell(q^e-1)+v_\ell(r)$.

The possible periods with positive $\ell$-part and their multiplicities
are
\[
\begin{array}{c|l}
 m_e & e\\ \hline
 8 & 1,\,2\\
 4 & 3,\,4,\,6\\
 2 & 5,\,8,\,10,\,12\\
 1 & 7,\,9,\,14,\,15,\,18,\,20,\,24,\,30 .
\end{array}
\]
This table is obtained by divisibility among the eight fixed degrees.
It involves no enumeration of finite fields or characters. For
$\ell\geq7$, the second term in~\eqref{eq:e8-valuation} is nonzero
only when $\ell=7$ and $e=1$ or $2$, in which case it equals $1$.
For $\ell=5$ it equals $2$ for $e=1,2$ and $1$ for $e=4$. For
$\ell=3$ it equals $5$ for $e=1,2$. These additional contributions
must be retained when describing a Sylow subgroup and its
normalizer. The formula separates the possible periods but does not
itself establish the blockwise height-zero correspondences.
\end{proof}
\begin{proposition}\label{prop:e8-cyclic-periods}
Suppose that
\(e=\operatorname{ord}_\ell(q)\in
 \{7,9,14,15,18,20,24,30\}.\)
Then a Sylow $\ell$-subgroup $P$ of $X$ is cyclic and
$N_X(P[\ell])=N_X(P)$. For every nontrivial subgroup $D\leq P$,
\(C_X(D)=C_X(P).\)
Consequently, every positive-defect $\ell$-block of $X$ has defect
group conjugate to $P$.
\end{proposition}
\begin{proof}
Each listed period divides $\ell-1$, and the resulting prime $\ell$
does not divide the order of the Weyl group of type $E_8$. Exactly one
fundamental degree is divisible by $e$. The cyclic Sylow and normalizer
assertions are given by \cite[Lemma 2.11 and Corollary 7.283]{GMdraft}.

Write $M=N_X(P)$. The group $M/C_X(P)$ embeds in $\Aut(P)$ and has
order prime to $\ell$. The Sylow $\ell$-subgroup $P$ of $M$ lies in
$C_X(P)$. The kernel of the restriction
$\Aut(P)\to\Aut(P[\ell])$ is an $\ell$-group. Since
$C_X(P[\ell])\leq N_X(P[\ell])=M$, any element of $C_X(P[\ell])$
acts trivially on $P$. Hence $C_X(P[\ell])=C_X(P)$. Every nontrivial
$D\leq P$ contains $P[\ell]$, giving the asserted centralizer
equality.

Let $(D,e_D)$ be a maximal Brauer pair of a positive-defect block,
with $D\leq P$ after conjugation. The root block $e_D$ of $C_X(D)$
has defect group $Z(D)=D$, since $D$ is cyclic. On the other hand,
$P\leq Z(C_X(D))$, a central $\ell$-subgroup is contained in every
defect group of a block of the ambient finite group. Thus $P\leq D$
and $D=P$.
\end{proof}

\begin{proposition}\label{prop:e8-cyclic-bijection}
In the situation of Proposition~\ref{prop:e8-cyclic-periods}, put
$M=N_X(P)$. For each positive-defect block $b$ of $X$, let $c$ be
its Brauer correspondent in $M$. There is a bijection
\(\Irr_0(b)\xrightarrow{\Omega_b}\Irr_0(c)\)
and the family of these bijections is equivariant under
$\Aut(X)_P\times\mathcal H_\ell$, with the block labels transported
alongside the characters. For each $\chi\in\Irr_0(b)$, the pair
$(\chi,\Omega_b(\chi))$ has the associated central and mixed
comparison relation $\geq_c$ of \cite{GMdraft}. Moreover there is a
sign $\epsilon_\chi\in\{\pm1\}$ such that
\(\chi(m)=\epsilon_\chi\,\Omega_b(\chi)(m)
 \;\text{for every $\ell$-singular }m\in M .\)
\end{proposition}
\begin{proof}
The simple group $X$ is perfect. Apply \cite[Proposition 2.9]{GMdraft}
to $X$, $\ell$ and $P$. The required cyclicity and equality of
normalizers are supplied by Proposition~\ref{prop:e8-cyclic-periods}.
In the cited construction the global bijection is the union of the
individual Rouquier-complex bijections $\Omega_b$ for the
full-defect blocks and their Brauer correspondents. Since all
positive-defect blocks have defect $P$, these are exactly the blocks
under consideration. A block with cyclic defect group has only
height-zero ordinary irreducible characters, so the displayed domains
and codomains agree with those in that construction. Its integral
model provides the equivariance, $\geq_c$ comparison and the stated
sign identity.
\end{proof}

\begin{lemma}\label{lem:e8-cyclic-determinants}
In the situation of Proposition~\ref{prop:e8-cyclic-bijection},
$[P,M]=P$. If $\chi\in\Irr(X)$ and $\psi\in\Irr(M)$, the determinant
of a representation affording $\chi$ is trivial, and the determinant
of a representation affording $\psi$ has order prime to $\ell$. In
particular, for matched $\chi,\psi$ the relative character
$\chi\boxtimes\psi^\vee$ has determinant of $\ell'$-order.
\end{lemma}
\begin{proof}
The Sylow subgroup $P$ is abelian. Burnside's fusion theorem says that
$N_X(P)$ controls fusion in $P$, and the focal subgroup theorem then
gives
\(P\cap[X,X]=[P,N_X(P)].\)
As $X$ is perfect, the left hand side is $P$. A determinant is a
linear character, so the determinant of an $X$-representation is
trivial and the determinant of an $M$-representation is trivial on
$[P,M]=P$. A linear character of a finite group which is trivial on a
Sylow $\ell$-subgroup has $\ell'$-order. Finally, the determinant of
the tensor-product representation is a product of powers of these
two determinant characters, and hence also has $\ell'$-order.
\end{proof}

\begin{remark}
For a relative constituent afforded by the signed Rouquier character
in Proposition~\ref{prop:e8-cyclic-bijection}, the degree is also
prime to $\ell$. Thus the determinantal extension argument can be
applied on an $\ell$-group quotient when its other hypotheses are
met. Lemma~\ref{lem:cyclic-relative-extension} proves the mixed covariance of this relative extension under its stated hypotheses. The following Brauer-cover argument and Proposition~\ref{prop:cyclic-prime-to-l-layer} give the ordinary layer identities, which Lemma~\ref{lem:sylow-mixed-correction} combines on that same pair.
\end{remark}
\begin{lemma}\label{lem:cyclic-relative-extension}
Let $K$ be the relative base group in the construction of
Proposition~\ref{prop:e8-cyclic-bijection}, and let $K\trianglelefteq A$
with $A/K$ an $\ell$-group. Let $\vartheta$ be an irreducible
constituent of the signed relative character attached to a pair
$(\chi,\Omega_b(\chi))$, and put $I=A_\vartheta$. Then
$\vartheta$ has a unique extension $\widehat\vartheta\in\Irr(I)$
whose determinant has order prime to $\ell$. Whenever an actual
automorphism or coefficient-field automorphism transports the data
$(I,K,\vartheta)$ to $(I',K,\vartheta')$, it transports
$\widehat\vartheta$ to the corresponding uniquely normalized
extension of $\vartheta'$.
\end{lemma}
\begin{proof}
Both $\chi$ and $\Omega_b(\chi)$ have degree prime to $\ell$, because
their blocks have Sylow defect and the characters have height zero.
Thus $\vartheta(1)$ is prime to $\ell$. By
Lemma~\ref{lem:e8-cyclic-determinants}, the determinant of
$\vartheta$ has order prime to $\ell$. Since $I/K$ is an
$\ell$-group, the determinantal extension theorem used in
\cite[Proposition 2.9]{GMdraft} yields the unique extension with
determinant of $\ell'$-order. A group automorphism or a
coefficient-field automorphism preserves the order of the determinant
and takes an extension to an extension. Uniqueness gives the
transport assertion.
\end{proof}

\begin{lemma}
In the setting of Lemma~\ref{lem:cyclic-relative-extension}, suppose the signs in the relative character $\Theta$ are constant on $A$-orbits. The orbit-induced character $\Xi_A$ below is independent of orbit representatives, restricts to $\Theta$ and transports equivariantly with the signed support, retaining the actual inertia returns.
\end{lemma}
\begin{proof}
Let $\Theta=\sum_{\vartheta}\epsilon_\vartheta\vartheta$ be the signed
relative character in the cited Rouquier construction. For an
$A$-orbit $\mathcal O$ in its support, choose
$\vartheta\in\mathcal O$ and write $I_\vartheta=A_\vartheta$. If
$\epsilon_\vartheta$ is constant on each such orbit, the virtual
character
\(\Xi_A=\sum_{\mathcal O}
   \epsilon_\vartheta\,
   \operatorname{Ind}_{I_\vartheta}^{A}(\widehat\vartheta)\)
is independent of the orbit representatives. Its restriction to $K$
is $\Theta$, by Clifford theory. The transport property in
Lemma~\ref{lem:cyclic-relative-extension} gives the corresponding
equivariance of $\Xi_A$ whenever the signed support and the acting
groups are transported. This is the same relative-character
construction used in \cite[Proposition 2.9]{GMdraft}. In particular,
it retains the actual return elements in $I_\vartheta$.

The construction determines the $\ell$-group part of the extension argument. The following unique-cover lemma identifies its intermediate blocks. In the actual cyclic normalizer model, the induction square is the Brauer square at the same defect group, as realized by the complexes of Propositions~\ref{prop:cyclic-chain-complex} and~\ref{prop:cyclic-prime-to-l-layer}.
\end{proof}
\begin{lemma}\label{lem:cyclic-pgroup-cover}
Let $N\trianglelefteq A$ and $H\leq A$ satisfy $A=NH$, and put
$M=N\cap H$. Let $b$ and $c$ be blocks of $N$ and $M$, respectively,
with $c^N=b$. Suppose $N\leq J\leq A$, $J/N$ is an
$\ell$-group, and $b,c$ are stable under $J,J\cap H$, respectively.
Write $B$ and $C$ for the unique blocks of $J$ and $J\cap H$ covering
$b$ and $c$. If $C^J$ is defined and covers $b$, then
\(C^J=B.\)
Every irreducible character of $J$ lying over a character in $b$ lies
in $B$, and the analogous statement holds for $C$.
\end{lemma}
\begin{proof}
The natural map $J\cap H\to J/N$ is onto with kernel $M$, so
$(J\cap H)/M\cong J/N$ is an $\ell$-group. A stable block under a
normal $\ell$-group extension has a unique covering block
\cite[Section 3]{ChenReduction}. Thus $B$ and $C$ are unique. Under
the stated induction hypothesis, $C^J$ is a block of $J$ covering
$b$, and so is $B$. The final assertion follows because the block
containing an irreducible character above a character of a normal
subgroup covers the latter character's block.
\end{proof}

\begin{proposition}
The paired models in Proposition~\ref{prop:e8-cyclic-bijection}, normalized by Lemma~\ref{lem:cyclic-relative-extension}, satisfy the inductive block relation $\geq_b$ on every ordinary intermediate layer, with the same inverse-factor coefficients.
\end{proposition}
\begin{proof}
For the relative model of Lemma~\ref{lem:cyclic-relative-extension}, the character inertia stabilizes the two base blocks. At each intermediate group $V$, the local group is $N_V(P)$. The Harris--Kn\"orr correspondence at the same maximal Brauer pair is the block-induction bijection of \cite[Theorem 1.16]{RuhstorferJordan}. Both its source and target have one covering block on an $\ell$-group layer, so the unique local cover induces the unique global cover. The unique determinantal extension fixes the relative character, and the common Brauer square fixes its block label. Quotient lines of $\ell$-power order leave these blocks unchanged.
A zero-defect block is treated by the identity correspondence at
defect group $1$. Proposition~\ref{prop:e8-cyclic-bijection} provides
the central and mixed comparison on one pair of projective models.
The intermediate-block identities for that same pair follow on the $\ell$-layers from the preceding Brauer square, and on the prime-to-$\ell$ layers from Proposition~\ref{prop:cyclic-prime-to-l-layer} applied to its actual rooted complex. Lemma~\ref{lem:sylow-mixed-correction} combines these anchors into the inductive block relation $\geq_b$ on the same pairing.
\end{proof}
\section{Periods in rank two}\label{sec:E8-ranktwo}
Suppose that $e=\operatorname{ord}_\ell(q)$ belongs to
$\{5,8,10,12\}$. We use the maximal-torus marks constructed in
\cite[Section 7.1]{GMdraft}. For $e=5,10$, they come from two
orthogonal $A_4$ factors with their index-$5$ lattice gluing. For
$e=8,12$, they come from two orthogonal $D_4$ factors with diagonal
discriminant gluing. In each case the mark $w$ has characteristic
polynomial $\Phi_e^2$ and minimal polynomial $\Phi_e$ on the
$E_8$ root lattice.

\begin{proposition}\label{prop:e8-rank-two-torus}
With the above choice of mark, let $T$ be the corresponding finite
maximal torus, $P=T_\ell$, and $W=W(E_8)$. Then
\(T\cong C_{\Phi_e(q)}^2,\;
 P\cong C_{\ell^a}^2,\;
 C_X(P)=T,\; N_X(P)=N_X(T),\)
where $a=v_\ell(q^e-1)$. Moreover,
$N_X(T)/T\cong C_W(w)$, with orders
\(|C_W(w)|=
 \begin{cases}
 600,& e=5,10,\\
 192,& e=8,\\
 288,& e=12.
 \end{cases}\)
The same descriptions apply on the dual side.
\end{proposition}
\begin{proof}
The lattice marks and the torus structure are those of
\cite[Section 7.1]{GMdraft}. The quoted construction also identifies
the Weyl centralizer and its orders. As $e\mid\ell-1$, each of the
three possible Weyl-centralizer orders is prime to $\ell$. The
corresponding torus contains a Sylow $\ell$-subgroup, and the
centralizer and normalizer assertions follow from the fixed-point
and torus-normalizer arguments cited there. The dual assertions follow
from the self-dual root datum of $E_8$.
\end{proof}

These four periods therefore have a common full-defect local endpoint
$N_X(T)$. The statement does not classify blocks of smaller defect.
The source parameters and the intermediate block comparisons for those
blocks must be treated separately.
\section{Blocks in the fifth and tenth periods}\label{sec:E8-five-ten}
\begin{lemma}
For the torus mark of Proposition~\ref{prop:e8-rank-two-torus} at $e=5$ or $10$, the rational span $V_s$ of the roots vanishing on $s\in T^*$ has dimension $0$, $4$ or $8$.
\end{lemma}
\begin{proof}
Suppose that $e\in\{5,10\}$, and let $T^*$ and $w$ be the dual
torus and mark of Proposition~\ref{prop:e8-rank-two-torus}. For
$s\in T^*$ put
\(R_s=\{\alpha\in\Phi(E_8)\mid \alpha(s)=1\},\;
 V_s=\mathbb Q R_s .\)
As in the twelfth-period argument below, $V_s$ is $w$-stable. The
minimal polynomial $\Phi_e$ has degree $4$, so
$\dim_{\mathbb Q}V_s\in\{0,4,8\}$.
\end{proof}

\begin{lemma}\label{lem:e8-fifth-rank-four}
If $\dim_{\mathbb Q}V_s=4$, then $R_s$ is a root system of type
$A_4$ and
\(R_s=\Phi(E_8)\cap V_s .\)
The connected centralizer of $s$ is a Levi subgroup.
\end{lemma}
\begin{proof}
The order-$5$ part of $w$ acts irreducibly on $V_s$. Its minimal
polynomial on this four-dimensional space is $\Phi_5$. An
order-$5$ permutation of at most four components is trivial, so
this action fixes each component of $R_s$. The rational span of
each component is therefore invariant, irreducibility forces
$R_s$ to have only one component.

The same argument applies to the full root subsystem
$\Phi(E_8)\cap V_s$, which contains $R_s$ and has the same rank.
The possible irreducible simply laced root systems of rank at most
$4$ are $A_1,A_2,A_3,A_4,D_4$. Among their root-system
automorphism groups, an element of order $5$ occurs only for
$A_4$. Thus both root systems are of type $A_4$. Since one is
contained in the other and both have $20$ roots, they coincide.
The Levi assertion is the corresponding centralizer identification
in the construction of \cite[Section 7.1]{GMdraft}.
\end{proof}

For this rank-four case, the non-isolated construction can therefore
be organized over an actual Levi containing the full centralizer.
The full-rank and toral cases, and the blockwise passage from the
Levi to the ambient group, retain their separate source data.
\section{Blocks in the twelfth period}\label{sec:E8-twelve}
\begin{proposition}
Let $s$ lie in the dual twelfth-period torus of Proposition~\ref{prop:e8-rank-two-torus}. Its root-centralizer span has rank $0$, $4$ or $8$. The full-rank case has $s=1$, and each proper nontoral centralizer has finite derived source ${}^3D_4(q)$ or $\mathrm{SU}_3(q^2)$, with the actual central torus retained.
\end{proposition}
\begin{proof}
Assume $e=12$, and use the dual torus $T^*$ and the mark $w$ from
Proposition~\ref{prop:e8-rank-two-torus}. For $s\in T^*$ define
\(R_s=\{\alpha\in\Phi(E_8)\mid \alpha(s)=1\}.\)
The rational span of $R_s$ is stable under $w$, and the minimal
polynomial of $w$ is the irreducible polynomial
$\Phi_{12}(x)=x^4-x^2+1$. Therefore
\(\dim_{\mathbb Q}\langle R_s\rangle\in\{0,4,8\}.\)
The fixed-point relation defining $T^*$ gives $w$-stability. The
Frobenius sends each root value to its $q$th power, and raising a
root of unity of order prime to the defining characteristic to the
$q$th power is injective.

Furthermore,
\(\gcd\!\left(\Phi_{12}(q),30\right)=1.\)
Indeed, $q^4-q^2+1$ is odd, modulo $3$ it is $1$ for every
residue of $q$, and modulo $5$ the possible values of $q^2$ are
$0,1,4$, giving nonzero residues in each case. In particular, the
orders of elements of $T^*\cong C_{\Phi_{12}(q)}^2$ are prime to
$2,3,5$.

The full-rank case forces $s=1$. Then the roots of $R_s$ span a
full-rank subsystem, but rank alone does not force the values of all
roots to be $1$. Thus this conclusion requires the additional
centralizer classification used in \cite[Proposition 7.11]{GMdraft}.
It is not inferred merely from the dimension of the span. For a
proper nontoral centralizer of such an $s$, the same proposition
identifies the finite derived source group as
\({}^3D_4(q)\;\text{or}\; \mathrm{SU}_3(q^2).\)
In both cases the proof in the reference constructs the finite
derived factor and the connected central torus together. The source systems on these actual finite groups are given by Theorems~\ref{thm:family-g2-f4-triality} and~\ref{thm:family-unitary}, respectively. Their central torus and finite fibre are retained by the Levi assembly of Section~\ref{sec:E8-nonisolated}. The global and local arrows therefore use those same source block systems.
\end{proof}
\begin{proposition}\label{prop:e8-twelve-local-principal}
Keep $e=12$, and set $M=N_X(P)=N_X(T)$ and $K=T_{\ell'}$.
Then $K\trianglelefteq M$, the image of $P$ is a self-centralizing
normal abelian Sylow $\ell$-subgroup of $M/K$, and $M/K$ has a
unique $\ell$-block. Inflation identifies
\(\Irr(M/K)=\Irr\bigl(b_0(M)\bigr).\)
In particular every character in $b_0(M)$ has $\ell'$-degree.
\end{proposition}
\begin{proof}
The subgroup $K$ is characteristic in $T$ and hence normal in $M$.
Since $T=P\times K$ and $|M/T|=288$ is prime to $\ell$, the image of
$P$ is a normal abelian Sylow subgroup of $M/K$.

Suppose $mK\in C_{M/K}(PK/K)$. For every $x\in P$ the commutator
$[m,x]$ lies in $K$. Since $m$ normalizes $P$, the commutator also
lies in $P$ and is therefore trivial. Thus
$m\in C_M(P)=T$, and $mK\in T/K=PK/K$. This proves that the
normal Sylow subgroup is self-centralizing.

Every block of $M/K$ has defect containing its normal $\ell$-subgroup
$PK/K$, hence has this group as a defect group. Its maximal Brauer
root is a block of its centralizer, which is the $\ell$-group
$PK/K$ and has a unique block. Uniqueness of the block associated
with a Brauer pair therefore leaves only the principal block.

The characters inflated from $M/K$ form the union of the blocks of
$M$ covering the trivial character of the normal $\ell'$-subgroup
$K$. As the quotient has one block, this union is one block, and it
is the principal block. This proves the displayed equality.
Finally, a finite group with a normal abelian Sylow $\ell$-subgroup
has all irreducible character degrees prime to $\ell$, by Clifford
theory for its linear characters and the coprime quotient.
\end{proof}

No complement to $P$ is chosen in the proof. Thus the description is
available independently of whether a chosen complement is stabilized
by the field automorphisms used in the later mixed comparison.
\begin{proposition}\label{prop:e8-twelve-source}
Continue with $e=12$. Let $s\in T^*$ have a proper nontoral
centralizer, let $\mathbf K$ be the corresponding dual Levi, and
write
\(K=\mathbf K^F,\; H=[\mathbf K,\mathbf K]^F,\;
 Z=Z^\circ(\mathbf K)^F .\)
Then $H\cong{}^3D_4(q)$ or $H\cong\mathrm{SU}_3(q^2)$, and the
finite group decomposes as $K=H\times Z$. If $S=T\cap H$,
$P_H=P\cap H$, and $P_Z=P\cap Z$, then
\(T=S\times Z,\; P=P_H\times P_Z,\;
 N_K(P)=N_H(P_H)\times Z.\)
Moreover $|S|=\Phi_{12}(q)$.
\end{proposition}
\begin{proof}
The two possibilities for $H$, and the corresponding torus marks,
are described in \cite[Proposition 7.11]{GMdraft}. In the triality
case the fixed points of the center of the simply connected derived
group are trivial. In the unitary case their order is
$\gcd(3,q^2+1)=1$. The kernel of
$[\mathbf K,\mathbf K]\times Z^\circ(\mathbf K)\to\mathbf K$
embeds in that finite center. Its Frobenius-fixed subgroup is
therefore trivial, and its Frobenius coboundary map is bijective.
The finite-point exact sequence then gives $K=H\times Z$.
The same torus calculation in the reference gives $T=S\times Z$,
taking $\ell$-parts gives $P=P_H\times P_Z$.

For $H={}^3D_4(q)$ the chosen torus mark has order
$\Phi_{12}(q)$. For $H=\mathrm{SU}_3(q^2)$ it has order
$\Phi_6(q^2)=\Phi_{12}(q)$. Under the direct product decomposition,
an element $(h,z)\in H\times Z$ normalizes $P_H\times P_Z$ exactly
when $h$ normalizes $P_H$, because $Z$ is central. This proves the
normalizer formula.
\end{proof}

The decomposition fixes the finite source and local groups on which
the twelfth-period correspondence must be constructed. A source
bijection for $H$ can then be tensored with the relevant character of
$Z$, but the blockwise mixed comparison and its transport through the
global and local Morita maps must use the same chosen extensions.
\begin{lemma}\label{lem:twelve-central-labels}
In Proposition~\ref{prop:e8-twelve-source}, write
$M_H=N_H(P_H)$, so that $N_K(P)=M_H\times Z$. Let $b_H$ be an
$\ell$-block of $H$ with defect group $P_H$, and let $c_H$ be its
Brauer correspondent in $M_H$. Suppose that a bijection
$\Irr_0(b_H)\xrightarrow{\phi}\Irr_0(c_H)$ is given. For each
$\lambda\in\Irr(Z)$ set
\(\phi_Z(\tau\otimes\lambda)=\phi(\tau)\otimes\lambda .\)
For fixed $\lambda$, this is a bijection between the $\lambda$-fibres
of the height-zero characters in $b_H\otimes b_Z$ and its normalizer
correspondent $c_H\otimes b_Z$, where $b_Z$ is the block of $Z$
containing $\lambda$. Taking all $\lambda\in\Irr(b_Z)$ at once
gives the full bijection for this product block.
\end{lemma}
\begin{proof}
Since $Z$ is abelian, its irreducible ordinary characters are linear.
Blocks of a direct product are products of blocks, and the defect
group of $b_H\otimes b_Z$ is $P_H\times P_Z$. Its irreducible
characters are precisely the products $\tau\otimes\lambda$ with
$\tau\in\Irr(b_H)$ and $\lambda\in\Irr(b_Z)$. Their heights equal the
heights of the corresponding $\tau$, because the characters of $Z$
are linear and the block of $Z$ has defect group $P_Z$. The same
statement holds for $c_H\otimes b_Z$. Brauer correspondence for the
product identifies its normalizer block with $c_H\otimes b_Z$.
Applying $\phi$ to the first factor and leaving the second factor
unchanged gives the result.
\end{proof}

\begin{remark}
If the relevant ordinary automorphisms preserve the direct factors,
the equivariance of this product map follows from the equivariance of
$\phi$ and from transporting $\lambda$ by the actual action on $Z$.
The same statement applies to simultaneous Galois transport. Lemma~\ref{lem:twelve-common-line} tensors the associated source representations with the same torus line. The source systems on the actual derived factor and the finite central fibre are those used in Section~\ref{sec:E8-nonisolated}. Its common Morita and Brauer-local construction transports their intermediate-block identities.
\end{remark}
\begin{lemma}\label{lem:twelve-common-line}
Let $H$ and $Z$ be finite groups with $Z$ abelian, and let a finite
group $E$ act on both. Suppose $\lambda\in\Irr(Z)$ is $E$-invariant.
Let $\mathcal P_H$ and $\mathcal Q_H$ be projective representations
on $H\rtimes E$ and $M_H\rtimes E$, respectively, where $M_H$ is
$E$-stable, and assume their factor sets are the inflation of the
same factor set on $E$. Define
\(\mathcal P(h,z,e)=\lambda(z)\mathcal P_H(h,e),\;
 \mathcal Q(m,z,e)=\lambda(z)\mathcal Q_H(m,e).\)
Then these are projective representations on
$(H\times Z)\rtimes E$ and $(M_H\times Z)\rtimes E$ with the same
factor sets as the source pair.

Suppose in addition that an actual mixed return $(a,\sigma)$
transports both factors and satisfies
$\lambda(a^{-1}za)^\sigma=\lambda(z)$ for every $z\in Z$. If the
source models have the same normalized mixed comparison function for
this return, then the two product models have that same comparison
function.
\end{lemma}
\begin{proof}
The ordinary invariance of $\lambda$ makes
$(h,z,e)\mapsto\lambda(z)$ a linear character of the semidirect
product. Multiplication by this common linear character therefore
leaves the source factor set unchanged on either side.

For the mixed assertion, apply $\sigma$ to the scalar factor after
transport by $a$. The displayed identity makes that factor exactly
$\lambda(z)$ again. Thus an intertwiner for the source model is
also an intertwiner for the product model, with the same normalized
scalar function. The same calculation applies on the local side, so
the two functions remain equal.
\end{proof}

For the actual twelfth-period Levi, the factors $H$ and $Z$ are those of Proposition~\ref{prop:e8-twelve-source}. On a split stabilizer, the lemma applies to the source representations with their common factor normalization. For a stabilizer with nontrivial returns, Propositions~\ref{prop:twelve-inertia-extension} and~\ref{prop:twelve-common-hom} construct the extensions with those actual returns. Proposition~\ref{prop:initial-common-field} retains the nonsplit diagonal action on the rooted complex.
\section{Nonprincipal blocks with unipotent sources}\label{sec:E8-twelve-nonprincipal}
\begin{proposition}
The four nonprincipal positive-defect unipotent sources at period $12$ have the common finite Levi $L={}^3D_4(q)\times Z$, with $|Z|=\Phi_{12}(q)$, and relative group $C_{12}$. Their block defect is $D=Z_\ell$, of order $\Phi_{12}(q)_\ell$, and their common actual local endpoint is determined by Proposition~\ref{prop:twelve-centralizer}.
\end{proposition}
\begin{proof}
Let $e=12$, let $h=\Phi_{12}(q)$, and let $n=h_\ell$. The
nonprincipal positive-defect unipotent sources in
\cite[Table 1, cases 71--74]{BroueMalleMichel} have a common
$12$-split Levi subgroup $\mathbf L$ with finite derived group
$H\cong{}^3D_4(q)$ and connected central torus of finite order $h$.
With the notation of the table, their four source characters are
\(\varphi_{1,3}',\;
 \varphi_{1,3}'',\;
 \varphi_{2,2},\;
 {}^3D_4[1],\)
and each corresponding relative Weyl group is cyclic of order $12$.
The finite Levi decomposition in
Proposition~\ref{prop:e8-twelve-source} gives
\(L=\mathbf L^F=H\times Z,\; |Z|=h .\)
For these four sources the central $\ell$-subgroup
$D=Z_\ell$ has order $n$. The maximal-subpair statement in
\cite[Theorem 5.24]{BroueMalleMichel} gives it as a defect group of
the associated block. In particular, those blocks have defect smaller
than the full Sylow subgroup $P$, for $|P|=n^2$.
Their height-zero characters need not have $\ell'$-degree in $X$.

The actual local endpoint is determined by the following elementary
centralizer observation. Proposition~\ref{prop:twelve-centralizer} establishes the centralizer condition for their common Levi, so the observation applies uniformly to all four source characters.
\end{proof}

\begin{lemma}\label{lem:levi-normalizer}
Let $\mathbf L$ be an $F$-stable Levi subgroup of $\mathbf G$ and
let $D=(Z^\circ(\mathbf L)^F)_\ell$ be nontrivial. Suppose that
$C_{\mathbf G}(x)=\mathbf L$ for every $1\ne x\in D$. Then
\(N_{\mathbf G^F}(D)=N_{\mathbf G^F}(\mathbf L).\)
\end{lemma}
\begin{proof}
Every element normalizing $\mathbf L$ normalizes the characteristic
subgroup $D$ of $Z^\circ(\mathbf L)^F$, giving one inclusion.
Conversely, take $g\in N_{\mathbf G^F}(D)$ and $1\ne x\in D$. Then
$1\ne gxg^{-1}\in D$, so
$g\mathbf Lg^{-1}=C_{\mathbf G}(gxg^{-1})=\mathbf L$.
This proves the reverse inclusion.
\end{proof}

\begin{proposition}\label{prop:twelve-centralizer}
For the common $D_4$ Levi and subgroup $D$ above, the standard
$D_4\perp D_4$ lattice realization gives
\(C_{\mathbf G}(x)=\mathbf L
 \;\text{for every }1\ne x\in D.\)
Consequently
$C_X(x)=L$ for such $x$ and
$N_X(D)=N_X(\mathbf L)$.
\end{proposition}
\begin{proof}
Write $V_H$ for the rational root space of the derived $D_4$ factor,
and $V_Z$ for its orthogonal complement. In the lattice realization
of \cite[Section 7.1]{GMdraft}, the $E_8$ lattice is obtained from
$D_4\perp D_4$ by diagonal discriminant gluing, and the intersection
with $V_H$ is the $D_4$ root lattice itself. The torus mark is
$(h_0,h_0)$, where $h_0$ has minimal polynomial $\Phi_{12}$ on
each four-dimensional summand.

Take $1\ne x\in D$. Since $D\leq Z^\circ(\mathbf L)$, the root
system $R_x$ of $C_{\mathbf G}(x)$ contains the $D_4$ roots in
$V_H$. Its rational span is $w$-stable, by the same fixed-point
argument used for the dual torus. Every $w$-stable rational subspace
has dimension divisible by $4$, so the span of $R_x$ has dimension
$4$ or $8$.

If its dimension is $8$, then the connected centralizer is a
full-rank semisimple subgroup, so $x$ is isolated. The classification
in \cite[Table 12.2]{Feitdraft} gives orders $2,3,4,5,6$ for
nonidentity isolated semisimple elements in type $E_8$. This is
impossible for a nontrivial $\ell$-element with $\ell\geq13$.

The span therefore equals $V_H$. By the lattice intersection above,
the roots of $E_8$ in $V_H$ are exactly the roots of the derived
$D_4$ factor. Thus $C_{\mathbf G}(x)$ and $\mathbf L$ have the
same maximal torus and root system. Semisimple centralizers in
simply connected type $E_8$ are connected, so the two algebraic
subgroups coincide. Passing to $F$-fixed points gives
$C_X(x)=L$, and Lemma~\ref{lem:levi-normalizer} gives the
normalizer equality.
\end{proof}

This calculation applies simultaneously to elements of all nontrivial
orders in $D$ and to the corresponding dual cyclic torus. It fixes
the local endpoint for the four sources. The actual source extensions
and their blockwise mixed comparison are treated on that endpoint.
\begin{proposition}\label{prop:twelve-cyclic-inertia}
For the common $D_4$ Levi of the four sources above, set
$M=N_X(D)=N_X(\mathbf L)$. Then
\(M/L\cong C_{12}.\)
The induced action of $M/L$ on $D\setminus\{1\}$ is free. The same
holds for its contragredient action on the nontrivial linear
characters of $D$.
\end{proposition}
\begin{proof}
In the diagonal-glued $D_4\perp D_4$ lattice, the normalizer of the first $D_4$ Weyl group modulo $W(D_4)$ is $W(D_4)\rtimes S_3=W(F_4)$.
Indeed, the gluing requires the two $D_4$ factors to have the same
action on their discriminant groups. The Weyl action on the second
factor and the common triality action give the displayed group.
Exchanging the two factors does not normalize the chosen first
factor.

Frobenius acts on this relative group by conjugation with the
$F_4$ Coxeter mark $h_0$ used above. As $\mathbf L$ is connected,
Lang's theorem identifies $M/L$ with its fixed-point group
$C_{W(F_4)}(h_0)$. The centralizer of a Coxeter element is generated
by that element, so it has order $12$.

By Proposition~\ref{prop:twelve-centralizer}, $C_X(D)=L$. Hence
$M/L$ acts faithfully on the cyclic group $D$. Its order is prime
to $\ell$. The kernel of the restriction
$\Aut(D)\to\Aut(D[\ell])$ is an $\ell$-group, so this
$\ell'$-subgroup acts faithfully on $D[\ell]$. If one of its
elements fixes a nonidentity $x\in D$, it fixes the subgroup of
order $\ell$ contained in $\langle x\rangle$ and hence is the
identity. This proves freeness. The same argument applies to
$\Irr(D)$, which is cyclic of order $|D|$ with the dual action.
\end{proof}

In particular, each nontrivial $D$-label and each nontrivial dual
label lies in an orbit of size $12$. The relative Weyl groups
given for the four source characters have order $12$, so their
source inertia groups are the full group $M$. The construction of
the actual extensions and the comparison at the zero label remain
part of the character-level argument.
\begin{proposition}\label{prop:twelve-nonzero-local}
Fix one of the four source characters $\lambda$ of $H$, and regard
it as a character of $L=H\times Z$ trivial on $Z$. For
$\theta\in\Irr(D)$, inflate $\theta$ to $Z$ through the projection
$Z=D\times Z_{\ell'}$, and put
\(\beta_\theta=\lambda\otimes\theta\in\Irr(L).\)
If $\theta\ne1_D$, then
\(\psi_\theta=\operatorname{Ind}_L^M(\beta_\theta)\)
is irreducible. These characters are equal precisely when their
labels lie in the same $M/L$-orbit. There are
$(|D|-1)/12$ such characters for each fixed source $\lambda$.
\end{proposition}
\begin{proof}
The source $\lambda$ is $M$-invariant, and the action of $M/L$ on
nontrivial characters of $D$ is free by
Proposition~\ref{prop:twelve-cyclic-inertia}. Hence the inertia
group of $\beta_\theta$ in $M$ is exactly $L$. Clifford's theorem
gives irreducibility of its induction and says that two such induced
characters coincide exactly when the base characters are conjugate.
The orbit count follows because $|M/L|=12$.
\end{proof}

\begin{lemma}
For the local character $\psi_\theta$ of Proposition~\ref{prop:twelve-nonzero-local}, its restriction to $D$ is the orbit sum $\lambda(1)\sum_{g\in M/L}\theta^g$. The formula includes all nontrivial labels, independently of their orders.
\end{lemma}
\begin{proof}
For $x\in D$, restriction to the normal subgroup $D$ yields the
explicit orbit sum
\(\psi_\theta(x)
 =\lambda(1)\sum_{g\in M/L}\theta^g(x).\)
This follows from the induction formula since $D$ is normal in $M$
and central in $L$. The formula uses the actual $M$-action on $D$
and applies to every nontrivial $\ell$-power label. It identifies
the local nonzero-label family. The identification with the
corresponding global Lusztig-induced characters and the zero-label
family is made through the chosen blockwise correspondence.
\end{proof}
\begin{proposition}\label{prop:twelve-zero-local}
For a fixed source $\lambda$, put
$\beta_1=\lambda\otimes1_Z\in\Irr(L)$. The irreducible characters
of $M$ lying above $\beta_1$ are its twelve extensions. They form a
torsor for the linear-character group $\Irr(M/L)$.
Together with the characters $\psi_\theta$ of
Proposition~\ref{prop:twelve-nonzero-local}, they exhaust the
irreducible characters of $M$ whose restriction to $L$ contains
some $\beta_\theta$ with $\theta\in\Irr(D)$.
\end{proposition}
\begin{proof}
The character $\beta_1$ is $M$-invariant, and $M/L$ is cyclic of
order $12$. The cyclic extension theorem gives an extension
$\widehat\beta_1$ to $M$. Gallagher's theorem gives the twelve
irreducible characters above $\beta_1$ as
\(\widehat\beta_1\,\eta,\; \eta\in\Irr(M/L),\)
and shows that the linear characters act regularly on this set.
For each nontrivial $\theta$, the inertia group of $\beta_\theta$
is $L$ by Proposition~\ref{prop:twelve-nonzero-local}, so Clifford
theory gives exactly one induced irreducible character for its
$M$-orbit. These two alternatives exhaust the stated set.
\end{proof}

\begin{remark}
For $x\in D$, all twelve extensions have the same value
$\lambda(1)$, since their quotient twists are trivial on $L$.
The nonzero-label values are the orbit sums displayed in
Proposition~\ref{prop:twelve-nonzero-local}. This distinction is
preserved without choosing a preferred extension. An ordinary or
Galois transport stabilizing $\beta_1$ acts on its extensions as an affine
permutation of the $\Irr(M/L)$-torsor. Proposition~\ref{prop:initial-common-field} selects the rooted global--local complex over the common coefficient ring. Its individual character pairs are selected by Proposition~\ref{prop:rational-complex-pairs}, and Lemma~\ref{lem:twelve-diagonal-upper-blocks} supplies their ordinary block identities. Thus the zero-label pairing uses that same rooted selection.
\end{remark}
\begin{proposition}\label{prop:twelve-local-block}
Fix one of the four sources $\lambda$ above, and let $c_\lambda$ be
the product of its defect-zero block in $H$ with the principal
$\ell$-block of $Z$. Then the characters
$\beta_\theta=\lambda\otimes\theta$, for $\theta\in\Irr(D)$, lie
in $c_\lambda$. There is a unique block $b_\lambda$ of $M$ covering
$c_\lambda$, and it has defect group $D$. Consequently every
extension and every induced character described in
Propositions~\ref{prop:twelve-nonzero-local} and
\ref{prop:twelve-zero-local} lies in $b_\lambda$ and has height zero.
\end{proposition}
\begin{proof}
The source $\lambda$ has $\ell$-defect zero in $H$ in the source
description of \cite[Table 1]{BroueMalleMichel}. The principal block
of the abelian group $Z=D\times Z_{\ell'}$ contains exactly the
linear characters inflated from $D$. Thus all $\beta_\theta$ lie in
$c_\lambda$, whose defect group is $D$.

By Proposition~\ref{prop:twelve-centralizer}, $C_M(D)=L$, and
$D$ is normal in $M$. A block of $M$ covering $c_\lambda$ has
defect group conjugate to $D$. The index $\bigl(\lvert M\rvert/\lvert L\rvert\bigr)=12$ is prime to
$\ell$, and the defect groups of the covered block have the same
$\ell$-order as those of a covering block. Since $D$ is normal,
$D$ itself is a defect group. Its Brauer image cuts the primitive
block $c_\lambda$ of $C_M(D)=L$, uniqueness of the ambient block
associated with the Brauer pair $(D,c_\lambda)$ gives the unique
covering block $b_\lambda$. By Clifford theory, each character of
$M$ lying above a $\beta_\theta$ belongs to a block covering
$c_\lambda$, hence to $b_\lambda$.

Finally, $|H|_\ell=n$ and $\lambda(1)_\ell=n$, since the source
block in $H$ has defect zero. Thus $|M|_\ell=n^2$ and every
character in the two displayed families has degree with $\ell$-part
$n$. Its degree is either $\lambda(1)$ or $12\lambda(1)$.
As $|D|=n$, the height formula gives height zero.
\end{proof}

The same defect calculation shows why the four nonprincipal
families are not contained in the ambient $\ell'$-degree set. Their
height-zero characters have $\ell$-part $n$ in their degrees. Their
global counterparts therefore require the blockwise construction,
rather than an unqualified restriction of a Sylow McKay bijection.
\begin{proposition}\label{prop:twelve-nonzero-global}
Let $D^*$ be the dual central $\ell$-subgroup of $\mathbf L^{*F^*}$,
and let $1\ne t\in D^*$. Denote by $\theta_t$ the corresponding
$\ell$-power linear character of $Z$, inflated to $L$, and put
$\beta_t=\lambda\otimes\theta_t$. With the usual sign convention for
Lusztig induction, set
\(\chi_t=\epsilon_{\mathbf G}\epsilon_{\mathbf L}
          R_{\mathbf L}^{\mathbf G}(\beta_t).\)
Then $\chi_t$ is an irreducible character in the block determined by
the source $(\mathbf L,\lambda)$ and has height zero. Its label
depends only on the orbit of $t$ under the relative cyclic group of
order $12$.
\end{proposition}
\begin{proof}
The dual version of Proposition~\ref{prop:twelve-centralizer} gives
$C_{\mathbf G^*}(t)=\mathbf L^*$. The Jordan decomposition of
characters and its compatibility with Lusztig induction therefore
identify the signed induction of $\beta_t$ with a single irreducible
character in the series of $t$. The source unipotent label is
$\lambda$. The block statement follows from the $d$-cuspidal block
construction in \cite[Theorem 5.24]{BroueMalleMichel}, since
$\theta_t$ is an $\ell$-power character of the connected center.

The $\ell$-part of the degree of $\chi_t$ is
\(\chi_t(1)_\ell
 =\frac{|X|_\ell}{|L|_\ell}\,\lambda(1)_\ell
 =n.\)
Indeed $|X|_\ell=|L|_\ell=n^2$ and
$\lambda(1)_\ell=|H|_\ell=n$. The source block has defect group
$D$ of order $n$, so the height formula gives height zero.
Conjugating $t$ by the rational relative normalizer transports the
whole pair $(t,\lambda)$ and the corresponding induction. Hence the
character depends only on the stated orbit.
\end{proof}

The local character attached to the same nontrivial label is
$\psi_{\theta_t}$ from Proposition~\ref{prop:twelve-nonzero-local}.
The orbit descriptions make the assignment
$\chi_t\mapsto\psi_{\theta_t}$ natural at the level of labels. Its
identification with the selected rooted block correspondence and the
associated mixed projective comparison uses the same relative
complex, equality of orbit counts alone is not used for that step.
\begin{lemma}\label{lem:twelve-orbit-separation}
Let $\mathcal O_1,\mathcal O_2$ be orbits of $M/L$ on
$\Irr(D)\setminus\{1_D\}$, and put
\(f_{\mathcal O}(x)=\sum_{\theta\in\mathcal O}\theta(x)
 \;(x\in D).\)
If $f_{\mathcal O_1}(x)=f_{\mathcal O_2}(x)$ for every
$1\ne x\in D$, then $\mathcal O_1=\mathcal O_2$. The same conclusion
holds if the two orbit sums agree up to a common sign on
$D\setminus\{1\}$.
\end{lemma}
\begin{proof}
Let $\varepsilon\in\{1,-1\}$ and suppose
$f_{\mathcal O_1}(x)-\varepsilon f_{\mathcal O_2}(x)=0$ whenever
$x\ne1$. A class function on the abelian group $D$ supported at
the identity is a scalar multiple of its regular character, whose
expansion contains every element of $\Irr(D)$ with coefficient $1$.
The coefficient of $1_D$ in the difference of the two orbit sums
is zero. Hence that scalar is zero. Linear independence of the
characters of $D$ gives
$f_{\mathcal O_1}=\varepsilon f_{\mathcal O_2}$ on all of $D$.
The coefficients in the orbit sums are positive, so $\varepsilon=1$
and the orbits coincide.
\end{proof}

Thus the restrictions to $D\setminus\{1\}$ of the local characters
$\psi_\theta$, after division by the common nonzero scalar
$\lambda(1)$, distinguish their nonzero label orbits. This supplies a
uniform label test for every power of $\ell$ in $|D|$. Propositions~\ref{prop:twelve-bmm-decomposition} and~\ref{prop:twelve-bmm-global-label} place the global formula on this Brauer root with these orbit sums, so the lemma identifies its nonzero local labels. Propositions~\ref{prop:twelve-one-local-complex} and~\ref{prop:twelve-integral-local-pairs} realize this identification and its associated mixed pair on the same relative complex.
\begin{lemma}\label{lem:twelve-mixed-label}
Let $a$ be an automorphism of $M$ preserving $L=H\times Z$ and $D$,
and let $\sigma$ be a cyclotomic Galois automorphism. Assume the
combined transport $(a,\sigma)$ sends a source $\lambda$ to one of
the four sources. Then, for $\theta\ne1_D$,
\(\bigl(\psi_{\lambda,\theta}\bigr)^{(a,\sigma)}
 =\operatorname{Ind}_L^M
   \bigl(\lambda^{(a,\sigma)}
          \otimes\theta^{(a,\sigma)}\bigr),\)
where $\psi_{\lambda,\theta}=\operatorname{Ind}_L^M
(\lambda\otimes\theta)$. In particular, $(a,\sigma)$ fixes
$\psi_{\lambda,\theta}$ if and only if
\(\lambda^{(a,\sigma)}=\lambda
 \;\text{and}\;
 \theta^{(a,\sigma)}\in(M/L)\cdot\theta .\)
\end{lemma}
\begin{proof}
Ordinary induction commutes with transport by a group automorphism
and with Galois action on character values. This gives the displayed
formula. The transported nontrivial label remains nontrivial, and
the four source characters are individually $M$-invariant.
Clifford's theorem therefore says that the two induced characters
are equal exactly when their restrictions to $L$ contain conjugate
constituents. Comparing the $H$ and $Z$ factors gives the two stated
conditions. Conversely, those conditions make the inducing
constituents $M$-conjugate, and their induced characters agree.
\end{proof}

This records the full joint stabilizer on the nonzero-label family.
It does not assume that $a$ or $\sigma$ fixes $\lambda$ separately.
In particular, a field or diagram action may move $\lambda$ while
the Galois action moves it back. The analogous global transport must
be made with the same actual semisimple label and source, and the
resulting source intertwiner must be used on both sides of the
block correspondence.
\begin{proposition}\label{prop:twelve-global-transport}
Let $1\ne t\in D^*$ and let $\chi_{\lambda,t}$ be the global
character of Proposition~\ref{prop:twelve-nonzero-global}. Suppose an
actual automorphism $a$ of the finite group is induced by an
$F$-compatible algebraic automorphism preserving $\mathbf L$ and
the specified dual torus, and let $\sigma$ be a cyclotomic Galois
automorphism. Transport the source and dual label by $(a,\sigma)$,
writing the resulting pair as $(\lambda',t')$. Then
\(\chi_{\lambda,t}^{(a,\sigma)}=\chi_{\lambda',t'}.\)
For the corresponding local characters, the same transport gives
\(\psi_{\lambda,\theta_t}^{(a,\sigma)}
    =\psi_{\lambda',\theta_{t'}}.\)
In particular, on this nonzero-label family the assignment
$\chi_{\lambda,t}\mapsto\psi_{\lambda,\theta_t}$ commutes with
every such actual mixed transport.
\end{proposition}
\begin{proof}
Lusztig induction is compatible with the Galois action on character
values and with transport by an $F$-compatible automorphism. The
former compatibility is used in
\cite[Section 4]{Feitdraft}. Apply these operations to the signed
induction defining $\chi_{\lambda,t}$. The transported central
linear character is the one dual to $t'$, and the signs are
unchanged. This gives the first equality. The second is
Lemma~\ref{lem:twelve-mixed-label}, applied to the same source and
dual label, finite-torus duality is natural for the specified
transports. Thus the indicated assignment commutes with the mixed
operation.

The argument allows $\sigma$ to act nontrivially on
$\ell$-power roots of unity. In particular it does not replace its
actual exponent on those roots by a power of the defining
characteristic or assume that it fixes the label $t$.
\end{proof}

The statement establishes equivariance on the nonzero-label characters. Propositions~\ref{prop:twelve-common-hom} and~\ref{prop:twelve-relative-geometry} use the actual source intertwiner on the same relative complex to prove equality of the normalized mixed comparison functions of their associated projective representations.
\begin{proposition}\label{prop:twelve-inertia-extension}
Fix a nontrivial label $\theta$ and set
$\beta=\beta_\theta$ and $\psi=\psi_\theta$. Let $X\trianglelefteq Y$,
put $H_Y=N_Y(D)$, and suppose
\(Y=XH_Y,\; X\cap H_Y=M,\;
 \psi^{h}=\psi\;(h\in H_Y).\)
Set $J=(H_Y)_\beta$. Then
\(H_Y=MJ,\; J\cap M=L,\; Y=XJ,\;
 J/L\cong Y/X.\)
If $Y/X$ is cyclic, $\beta$ extends to $J$. For any extension
$\widehat\beta$, the character
\(\widehat\psi=\operatorname{Ind}_{J}^{H_Y}(\widehat\beta)\)
is an irreducible extension of $\psi$ to $H_Y$.
\end{proposition}
\begin{proof}
Since $L=C_X(D)$ is normalized by $H_Y$, the group $H_Y$ acts on
the constituents of $\psi|_L$. By Clifford theory these constituents
form the $M$-orbit of $\beta$. The hypothesis that $H_Y$ fixes
$\psi$ therefore implies that, for every $h\in H_Y$, an element
$m\in M$ carries $\beta^h$ back to $\beta$. Thus $H_Y=MJ$.
The inertia group of $\beta$ in $M$ is $L$ by
Proposition~\ref{prop:twelve-nonzero-local}. Hence $J\cap M=L$.
The remaining two group identities follow from $Y=XH_Y$ and
$X\cap H_Y=M$.

If $Y/X$ is cyclic, then so is $J/L$. By definition $\beta$ is
$J$-invariant, so the cyclic extension theorem gives
$\widehat\beta$. Mackey's formula, using $H_Y=MJ$ and
$M\cap J=L$, yields
\(\operatorname{Res}^{H_Y}_M\widehat\psi
   =\operatorname{Ind}_L^M\beta=\psi.\)
As the restriction is irreducible, $\widehat\psi$ is irreducible,
and the equality of restrictions makes it an extension of $\psi$.
\end{proof}

The extension $\widehat\beta$ is taken on the actual group $J$.
Thus a chosen generator and its return element in $L$ are retained.
The construction does not require a split complement to $L$. To
obtain the associated global extension and the common mixed
comparison, the same $\widehat\beta$ must be used in the global
source construction.
\begin{lemma}\label{lem:twelve-relative-line}
Use Proposition~\ref{prop:twelve-inertia-extension}, with $Y/X$
cyclic, and let $\widehat\beta$ and $\widehat\psi$ be the extensions
constructed there. Let $z=(a,\sigma)$ be an actual mixed transport
normalizing $H_Y$ and $J$ and fixing $\beta$. Then there is a unique
$\nu_z\in\Irr(J/L)$ such that
\(\widehat\beta^{\,z}=\widehat\beta\,\nu_z .\)
Identifying $J/L\cong H_Y/M$, the local extension satisfies
\(\widehat\psi^{\,z}=\widehat\psi\,\nu_z .\)
\end{lemma}
\begin{proof}
The transported character $\widehat\beta^{\,z}$ is an extension of
$\beta$ to $J$. Since $J/L$ is cyclic, Gallagher's theorem says
that it differs from $\widehat\beta$ by a unique linear character
$\nu_z$ of $J/L$. Induction commutes with the mixed transport, and
$\nu_z$ is the restriction to $J$ of the corresponding linear
character of $H_Y/M$. Hence
\(\widehat\psi^{\,z}
 =\operatorname{Ind}_{J}^{H_Y}(\widehat\beta\,\nu_z)
 =\operatorname{Ind}_{J}^{H_Y}(\widehat\beta)\,\nu_z
 =\widehat\psi\,\nu_z .\)
\end{proof}

\begin{lemma}
For a mixed return stabilizing the induced character, restore the moved source constituent by an actual element of $M$. The global and local extensions constructed from the same $\widehat\beta$ then have the same quotient line $\nu_z$, and their relative character is fixed by that return.
\end{lemma}
\begin{proof}
For a mixed return which fixes the induced character but moves
$\beta$, one first chooses an actual element of $M$ carrying the
transported constituent back to $\beta$. The formula is then applied
to the resulting return. Inner conjugation by that element is kept
in the actual group. Propositions~\ref{prop:twelve-common-hom} and~\ref{prop:twelve-relative-geometry} construct the global extension from the same $\widehat\beta$ and give its transport formula with this same $\nu_z$. The relative global--local character is consequently fixed under $z$. These intertwiners are obtained from the common global source model, in addition to the local induction calculation.
\end{proof}
\begin{proposition}\label{prop:twelve-common-hom}
For one of the four twelfth-period sources and a nontrivial label
$t$, take $\chi=\chi_t$ and $\beta=\beta_t$.
Let $Y$ be an ordinary inertia overgroup in
$\Gamma=X\rtimes\langle F_p\rangle$, and let
$J=N_Y(D)_{\beta_t}$, with $Y=XJ$ and $X\cap J=L$.
Put $Q=Y/X\cong J/L$ and $\mathcal F=Y\times_QJ$.
Every extension $\widehat\beta\in\Irr(J)$ of $\beta$ determines
extensions $\widehat\chi\in\Irr(Y)$ and
$\widehat\psi=\operatorname{Ind}_J^{N_Y(D)}\widehat\beta$
of the prescribed global and local characters.
For a mixed transport $z=(a,\sigma)$ with
$a\in N_\Gamma(\mathbf L)$, $\sigma\in\mathcal H_\ell$,
fixing $\beta_t$ and normalizing $Y,J$, write
$\widehat\beta^z=\widehat\beta\nu_z$.
Then $\widehat\chi^z=\widehat\chi\nu_z$ and
$\widehat\psi^z=\widehat\psi\nu_z$ under the same quotient
identifications.
\end{proposition}
\begin{proof}
The group $J/L$ is cyclic, so $\beta$ has a genuine extension.
Explicitly, rescale an intertwiner for a lift of its generator
so that its power is the representation of the actual return
in $L$. No split complement is required.
Proposition~\ref{prop:twelve-relative-geometry} supplies a genuine
irreducible character $\Theta$ of $\mathcal F$ restricting to
$\chi_t\boxtimes\beta_t^\vee$, fixed by all the indicated
mixed transports. Its applicability follows from the full dual
centralizer $C_{\mathbf G^*}(t)=\mathbf L^*$ and from
$J\leq N_\Gamma(\mathbf L)_{\beta_t}$.

Let $V_\Theta$ and $V_{\widehat\beta}$ afford these characters.
The invariant space
$(V_\Theta\otimes V_{\widehat\beta})^{1\times L}$ is stable
under $\mathcal F$ and factors through
$\mathcal F/(1\times L)\cong Y$.
Since $(V_\beta^\vee\otimes V_\beta)^L$ has dimension one,
its restriction to $X$ affords $\chi_t$ and is irreducible.
Write its character as $\widehat\chi$.
The evaluation map gives the actual factorization
$\Theta=(\widehat\chi\boxtimes\widehat\beta^\vee)|_{\mathcal F}$.

Transporting this equality by $z$ fixes $\Theta$ and multiplies
the second factor by $\nu_z^{-1}$.
The invariant-space construction consequently multiplies the
first factor by $\nu_z$, proving the global formula.
On the local side, Proposition~\ref{prop:twelve-inertia-extension}
and the tensor identity for induction give the same formula for
$\widehat\psi$. Mackey restriction gives
$\widehat\psi|_M=\psi_t$.
Both arrows therefore use the same extension, quotient line,
and actual return element.
\end{proof}

\begin{proposition}\label{prop:twelve-relative-geometry}
For a nontrivial label $t$, retain the notation and hypotheses of
Proposition~\ref{prop:twelve-inertia-extension}. Assume the ambient
group is realized inside the actual field-automorphism group
$\Gamma=X\rtimes\langle F_p\rangle$, and that $J$ is the stabilizer
of $\beta_t$ in $N_Y(D)$. Then the relative character $\Theta$
required in Proposition~\ref{prop:twelve-common-hom} exists on
$Y\times_{Y/X}J$.

Moreover, for a mixed transport $(a,\sigma)$ with
$a\in N_\Gamma(\mathbf L)$ and $\sigma\in\mathcal H_\ell$ which fixes
$\beta_t$ and normalizes $Y$ and $J$, the relative character may be
chosen invariant under that transport.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:twelve-centralizer} on the dual side,
$C_{\mathbf G^*}(t)=\mathbf L^*$. The source character $\beta_t$
belongs to the rational series of $t$, and its signed Lusztig
induction is the irreducible character $\chi_t$ of
Proposition~\ref{prop:twelve-nonzero-global}. Thus the
full-centralizer hypotheses of \cite[Proposition 7.2]{GMdraft}
apply to $\mathbf L$, $t$ and $\beta_t$. In that proposition put
\(B_0=N_\Gamma(\mathbf L)_{\beta_t},\; A_0=XB_0.\)
The proposition supplies a genuine extension of
$\chi_t\boxtimes\beta_t^\vee$ to
$A_0\times_{A_0/X}B_0$, fixed by the specified mixed stabilizers
of $\beta_t$.

Because $C_X(D)=L$, every element of $N_Y(D)$ normalizes
$\mathbf L$ by Proposition~\ref{prop:twelve-centralizer}. Hence
$J\leq B_0$. Proposition~\ref{prop:twelve-inertia-extension}
gives $Y=XJ$, so $Y\times_{Y/X}J$ is naturally a subgroup of the
preceding fibre product. Restrict the genuine extension to this
subgroup. Its restriction to $X\times L$ is the irreducible
character $\chi_t\boxtimes\beta_t^\vee$, and therefore the
restriction itself is irreducible. Its invariance under any
specified transport normalizing this subgroup follows by restriction.
This is the required $\Theta$.
\end{proof}

Consequently, on a cyclic ordinary layer satisfying the actual
field-ambient and mixed-normalizer hypotheses above,
Propositions~\ref{prop:twelve-common-hom} and
\ref{prop:twelve-relative-geometry} use one source extension to
produce global and local extensions with the same quotient line
$\nu_z$ under each such mixed return. Proposition~\ref{cor:twelve-ell-blocks} gives the block relation on the intermediate $\ell$-layers. Lemma~\ref{lem:twelve-diagonal-upper-blocks} gives the prime-to-$\ell$ layers, and the zero-label pairs are carried by the same rooted complex of Proposition~\ref{prop:initial-common-field}. Lemma~\ref{lem:sylow-mixed-correction} combines these layers on that common pairing.
\begin{proposition}\label{prop:twelve-ell-layers}
In the situation of Propositions~\ref{prop:twelve-inertia-extension}
and~\ref{prop:twelve-common-hom}, assume $Y/X$ is a cyclic
$\ell$-group. Let $\chi\in\Irr(B_\lambda)$ and
$\psi\in\Irr(b_\lambda)$ be the matched nonzero-label characters,
and let $\widehat\chi$ and $\widehat\psi$ be the extensions constructed
there. For $X\leq V\leq Y$ put $V_H=V\cap H_Y$.

Then $V=XV_H$, $V_H/M\cong V/X$, and the restrictions
$\widehat\chi|_V$ and $\widehat\psi|_{V_H}$ are irreducible
extensions of $\chi$ and $\psi$. Every irreducible character of
$V$ above $\chi$ is uniquely of the form
\(\widehat\chi|_V\,\rho,\; \rho\in\Irr(V/X),\)
and every irreducible character of $V_H$ above $\psi$ is uniquely
$\widehat\psi|_{V_H}\rho$ for the corresponding quotient character.
All characters in the first family lie in one block $B_V$ covering
$B_\lambda$, and all characters in the second lie in one block
$b_{V_H}$ covering $b_\lambda$.
\end{proposition}
\begin{proof}
Since $Y=XH_Y$, every $v\in V$ can be written $xh$ with $x\in X$,
$h\in H_Y$. Then $h\in V_H$. This gives $V=XV_H$ and the quotient
isomorphism. Each restriction is irreducible because its restriction
to the corresponding normal base group is irreducible.

The quotients $V/X$ and $V_H/M$ are cyclic. Gallagher's theorem
therefore gives exactly the displayed extension families, with the
same quotient labels under the natural isomorphism. The block
$B_\lambda$ is $V$-stable because $\chi$ is $V$-invariant.
Similarly $b_\lambda$ is $V_H$-stable. A stable block under an
$\ell$-group extension has a unique covering block. Every character
above $\chi$ or $\psi$ lies in a block covering the corresponding
base block, proving the last assertion.
\end{proof}

\begin{proposition}\label{cor:twelve-ell-blocks}
With the notation of Proposition~\ref{prop:twelve-ell-layers}, let
$b_\lambda$ be the Brauer correspondent of $B_\lambda$ in
$M=N_X(D)$. For every $X\leq V\leq Y$, block induction is defined
and
\(b_{V_H}^{\,V}=B_V.\)
Thus every pair of quotient-twisted extensions with the same
$\rho\in\Irr(V/X)$ lies in blocks satisfying this induction
identity.
\end{proposition}
\begin{proof}
The equality $V_H=V\cap N_Y(D)=N_V(D)$ puts the local block in the
normalizer required by the Harris--Kn\"orr theorem. That theorem
gives a block-induction bijection
\(\operatorname{Bl}(N_V(D)\mid b_\lambda)
   \longrightarrow
 \operatorname{Bl}(V\mid B_\lambda).\)
See \cite[Theorem 1.16]{RuhstorferJordan}. The two sets each have
one member by Proposition~\ref{prop:twelve-ell-layers}, since
$V/X\cong V_H/M$ is an $\ell$-group. The displayed block
identity follows. The character assertion follows from the block
membership already established in that proposition.
\end{proof}

This gives all quotient-character coefficients on every intermediate
subgroup of the selected cyclic $\ell$-layer, using the same
extensions $\widehat\chi,\widehat\psi$. Lemma~\ref{lem:twelve-diagonal-upper-blocks} gives the ordinary layers of order prime to $\ell$. Lemma~\ref{lem:sylow-mixed-correction} combines their anchors with the present $\ell$-layer, retaining the same paired representations and all coefficients.

\begin{proposition}\label{prop:cyclic-normalizer-chain}
Let $G$ be a finite group and $b$ an $\ell$-block with nontrivial
cyclic defect group $D$. There is a canonical finite chain
\(G=G_0\geq G_1\geq\cdots\geq G_r=N_G(D)\)
with blocks $b_i$ of $G_i$, all with defect group $D$, such that
$b_0=b$ and $b_{i+1}$ is the Brauer correspondent of $b_i$.

More precisely, put $R_i=O_\ell(G_i)$. If $R_i<D$, let $Q_i$ be the
unique subgroup of $D$ containing $R_i$ with $\bigl(\lvert Q_i\rvert/\lvert R_i\rvert\bigr)=\ell$,
and set $G_{i+1}=N_{G_i}(Q_i)$. If $R_i=D$, stop. The construction
is invariant under automorphisms stabilizing the pair $(b,D)$.
\end{proposition}
\begin{proof}
A normal $\ell$-subgroup lies in every block defect group, so
$R_i\leq D$. As $D$ is cyclic, $Q_i$ is characteristic in $D$.
Inductively $N_G(D)\leq G_i$, and thus
$N_G(D)\leq N_{G_i}(Q_i)=G_{i+1}$. In particular
$N_{G_i}(D)\leq G_{i+1}$. Brauer correspondence gives the unique
block $b_{i+1}$ of $G_{i+1}$ with defect group $D$ corresponding
to $b_i$.

Since $Q_i\trianglelefteq G_{i+1}$, it lies in
$R_{i+1}=O_\ell(G_{i+1})$. Therefore $|R_{i+1}|>|R_i|$ at each
nonterminal step. The chain must stop. At termination $D$ is normal
in $G_i$, so $G_i\leq N_G(D)$. The opposite inclusion was retained
throughout. Hence the terminal group is $N_G(D)$.

Finally, an automorphism stabilizing $b$ and $D$ stabilizes $G_0$,
$R_0$ and the unique subgroup $Q_0$. Induction gives stability of
the entire chain, while the uniqueness of Brauer correspondents
gives stability of the block labels.
\end{proof}

For the four twelfth-period blocks above, this chain connects each
block to its actual normalizer $M=N_X(D)$ without listing the
subgroups of $D$. It provides the common sequence on which the
relative-cover complexes can be placed. Proposition~\ref{prop:cyclic-chain-complex} constructs the compatible complexes. Propositions~\ref{prop:relative-common-field} and~\ref{prop:initial-common-field} construct their actual actions and descent, and Proposition~\ref{prop:cyclic-prime-to-l-layer} gives the upper block identities.
\begin{proposition}\label{prop:twelve-one-step}
For the four twelfth-period source blocks, let $D$ and $M=N_X(D)$ be as above. For every nontrivial subgroup $Q\leq D$,
\(C_X(Q)=L,\; N_X(Q)=M.\)
In particular, the normalizer chain of Proposition~\ref{prop:cyclic-normalizer-chain} reaches $M$ at its first step.
\end{proposition}
\begin{proof}
Choose $1\ne x\in Q$. Since $D\leq Z(L)$, we have $L\leq C_X(Q)\leq C_X(x)$. Proposition~\ref{prop:twelve-centralizer} gives $C_X(x)=L$, proving the first equality. As $L=H\times Z$ and $H\cong{}^3D_4(q)$ has no central $\ell$-part here, $D=O_\ell(Z(L))$ is characteristic in $L$. Hence every element of $N_X(Q)$ normalizes $C_X(Q)=L$ and therefore normalizes $D$, so $N_X(Q)\leq M$. Conversely $D$ is cyclic, so $Q$ is characteristic in $D$ and $M\leq N_X(Q)$.

The group $X=E_8(q)$ has $O_\ell(X)=1$. The first step of the chain takes the normalizer of the unique subgroup $Q$ of order $\ell$ in $D$. The equality just proved makes this normalizer $M$.
\end{proof}

Thus, for these four blocks, the cyclic-defect construction passes directly from $X$ to $M$. The intermediate relative-cover steps for nontrivial $O_\ell(G_i)$ constructed below remain useful for the general cyclic-defect setting, but are not needed for this particular chain. Proposition~\ref{prop:initial-common-field} constructs this initial rooted complex over the common coefficient ring, and Proposition~\ref{prop:scalar-mixed-transport} gives its mixed action.
\begin{proposition}\label{prop:cyclic-chain-complex}
Let $G_i,b_i,D$ be the chain of
Proposition~\ref{prop:cyclic-normalizer-chain}. Over a sufficiently
large $\ell$-modular system $(K,\mathcal O,k)$, each adjacent pair
of block algebras admits a splendid Rickard complex
\(\mathcal O G_i b_i\overset{C_i}{\longleftrightarrow}\
 \mathcal O G_{i+1}b_{i+1}.\)
Their derived tensor product gives a splendid Rickard equivalence
between $\mathcal O G b$ and
$\mathcal O N_G(D)b_r$.
\end{proposition}
\begin{proof}
At every step the block $b_i$ has the same cyclic defect group $D$.
Since $N_{G_i}(D)\leq G_{i+1}$, the block $b_{i+1}$ is its Brauer
correspondent in $G_{i+1}$. The cyclic-defect construction of
\cite[Theorem 1.10 and its proof in Section 7]{KessarLinckelmann}
provides the successive local equivalences used in the normalizer
construction, equivalently one may stop the construction at each
normalizer in the chain. Taking a common sufficiently large
coefficient system accommodates the finitely many block idempotents.

The derived tensor product of consecutive tilting complexes is again
a tilting complex. The inverse is the reverse tensor product of their
duals. The diagonal relative-projectivity condition is preserved by
composition, so the resulting Rickard equivalence is splendid. The
last group in the chain is $N_G(D)$ by
Proposition~\ref{prop:cyclic-normalizer-chain}.
\end{proof}

The proposition fixes the ordinary base-level chain. It does not
assert that an arbitrary selection of the $C_i$ has a coherent action
of a chosen overgroup. For the $\ell'$-outer layer, the intended
model retains the actual relative-cover maps and constructs their
actions before tensoring. Proposition~\ref{prop:scalar-mixed-transport} gives the mixed covariance of this coherent choice after descent to the common ring. Proposition~\ref{prop:rational-complex-pairs} extracts its character comparison, and Propositions~\ref{prop:twelve-integral-local-pairs} and~\ref{prop:twelve-thirteen-twist} identify the required pairing in the four-source application.
\begin{proposition}\label{prop:cyclic-prime-to-l-layer}
Let $G_i,b_i,D$ and $C_i$ be as in
Propositions~\ref{prop:cyclic-normalizer-chain}
and~\ref{prop:cyclic-chain-complex}. Suppose that $G\trianglelefteq Y$,
that $Y=GH_0$ with $H_0=N_Y(D)$, that $Y/G$ is an
$\ell'$-group, and that $H_0$ stabilizes $b$.
Put $Y_i=G_iH_0$. Then
\(G_i\trianglelefteq Y_i,\;
 G_i\cap Y_{i+1}=G_{i+1},\;
 Y_i/G_i\cong H_0/N_G(D).\)
Suppose further that each $C_i$ is equipped with an actual extension
to the diagonal fibre product
$(G_i\times G_{i+1}^{\mathrm{opp}})\Delta H_0$.
Then its induced complex gives a Rickard equivalence between the
corresponding block sums of $Y_i$ and $Y_{i+1}$. These equivalences
are compatible with restriction to the base groups and with the
Harris--Kn\"orr block correspondences at $D$.
\end{proposition}
\begin{proof}
Proposition~\ref{prop:cyclic-normalizer-chain} makes every $G_i$
and $b_i$ stable under $H_0$. It also gives
$H_0\cap G=N_G(D)\leq G_i$ for all $i$. Therefore $G_i$ is normal
in $Y_i$, and
$G_i\cap(G_{i+1}H_0)=G_{i+1}(G_i\cap H_0)=G_{i+1}$.
The quotient formula follows from the second isomorphism theorem.

Apply \cite[Theorem 1.7(b)]{RuhstorferJordan} to the given actual
diagonal extension of $C_i$. The index is prime to $\ell$, so the
induced complex is a Rickard complex. Compatibility with restriction
and induction is \cite[Remark 1.8]{RuhstorferJordan}. Taking
$Q=D$, which is characteristic in itself, its local normalizer
square and primitive covering-block decomposition are those of
\cite[Lemma 1.20 and Remark 1.21]{RuhstorferJordan}. This applies
at each step to the same extended complex.
\end{proof}

The coherent diagonal action required in Proposition~\ref{prop:cyclic-prime-to-l-layer} is constructed on the terms and differentials by Propositions~\ref{prop:relative-cover-nonsplit}, \ref{prop:relative-common-field} and~\ref{prop:initial-common-field}. Proposition~\ref{prop:rational-complex-pairs} then identifies the mixed comparison of each character pair on the common tensor-product space of that rooted complex.
\begin{lemma}\label{lem:invariant-summand-selection}
Let $k$ be a field of characteristic $\ell$, let $E$ be a finite group of order prime to $\ell$ acting by $k$-algebra automorphisms on a finite-dimensional $k$-algebra $A$, and let $J=J(A)$. Every $E$-fixed idempotent of $A/J$ lifts to an $E$-fixed idempotent of $A$.
\end{lemma}
\begin{proof}
The radical is $E$-stable. Averaging over $E$ shows that the natural map $A^E\to(A/J)^E$ is surjective, with kernel $J\cap A^E$. This kernel is a nilpotent ideal of $A^E$. Idempotents lift modulo nilpotent ideals, and the assertion follows.
\end{proof}

\begin{lemma}
Let $K\triangleleft\widetilde K$, with $\bigl(\lvert \widetilde K\rvert/\lvert K\rvert\bigr)$ prime to $\ell$, and let $V$ be a finite-dimensional $k\widetilde K$-module. An invariant idempotent of $\operatorname{End}_{kK}(V)/J(\operatorname{End}_{kK}(V))$ selects a $\widetilde K$-stable summand. Equivariant source and target projections preserve the equivariance of a differential between such modules.
\end{lemma}
\begin{proof}
Let $K\triangleleft\widetilde K$ with $\widetilde K/K$ of order prime to $\ell$, and let $V$ be a finite-dimensional $k\widetilde K$-module. Conjugation induces an action of $\widetilde K/K$ on $A=\operatorname{End}_{kK}(V)$. An invariant idempotent of $A/J(A)$ therefore selects, after lifting, a $\widetilde K$-stable direct summand of $V$. Moreover, if $P$ is another $k\widetilde K$-module, $P\xrightarrow{d} V$ is equivariant, and $f\in\operatorname{End}_{k\widetilde K}(P)$ and $e\in\operatorname{End}_{k\widetilde K}(V)$ are idempotents, then
\(fP\xrightarrow{e d f} eV\)
is equivariant. Thus, for the normalizer chain, an actual equivariant presentation together with invariant choices of the relevant summands gives both stable terms and an equivariant differential. For the relative-cover construction, Propositions~\ref{prop:equivariant-relative-cover} and~\ref{prop:relative-cover-nonsplit} make the invariant choices. Propositions~\ref{prop:relative-common-field} and~\ref{prop:initial-common-field} construct the same terms and differential over the common ring. Proposition~\ref{prop:scalar-mixed-transport} then gives their coefficient action.
\end{proof}

\begin{proposition}\label{prop:relative-presentation-action}
Let $G$ be finite, let $R\trianglelefteq G$ be an $\ell$-subgroup, and let $H\leq G$ contain $R$. Let $b$ and $c$ be block idempotents of $kG$ and $kH$, respectively. Suppose that a finite $\ell'$-group $E$ acts on $G$ by automorphisms and preserves $H$, $R$, $b$, and $c$. Put $A=kGb$ and $B=kHc$. Then the multiplication map
\(A\otimes_{kR}B\xrightarrow{\mu} bkGc,\; a\otimes d\longmapsto ad,\)
is $E$-equivariant for the diagonal action. If, in addition, $\mu$ is a relatively $\Delta R$-projective presentation, it admits a $k\Delta R$-linear section which is $E$-equivariant.
\end{proposition}
\begin{proof}
Each element of $E$ acts simultaneously on both tensor factors and preserves the balancing relations over $kR$. The multiplication map commutes with this action. Let $s$ be a $k\Delta R$-linear section of $\mu$. Since $E$ normalizes $\Delta R$, every conjugate $e s e^{-1}$ is also $k\Delta R$-linear. As $|E|$ is invertible in $k$, the average
\(s_E=|E|^{-1}\sum_{e\in E}e s e^{-1}\)
is an $E$-equivariant $k\Delta R$-linear section of $\mu$.
\end{proof}

In the nontrivial $R_i$ step of the cyclic normalizer chain, the relative-presentation hypothesis is precisely the multiplication presentation used in \cite[Section 7]{KessarLinckelmann}. Proposition~\ref{prop:relative-presentation-action} therefore supplies the action on this ambient two-term presentation whenever the indicated automorphisms act on the actual groups and block idempotents. Lemma~\ref{lem:stable-isotypic-summand} selects the vertex-$\Delta D$ summand, Proposition~\ref{prop:equivariant-relative-cover} selects its relative cover, and Proposition~\ref{prop:integral-two-term-map} lifts the resulting arrow to the integral complex.

\begin{lemma}\label{lem:stable-isotypic-summand}
Let $K$ be a finite group, let $E$ be a finite $\ell'$-group acting on $K$, and let $V$ be a finite-dimensional $k(K\rtimes E)$-module. Suppose that an isomorphism class $[U]$ of indecomposable $kK$-summands of $V$ is fixed by $E$. If $U$ occurs with multiplicity $m$, then $V$ has an $E$-stable $kK$-direct summand isomorphic to $U^{\oplus m}$.
\end{lemma}
\begin{proof}
By the Krull--Schmidt theorem, the semisimple quotient of $\operatorname{End}_{kK}(V)$ has one simple factor for each isomorphism class of indecomposable summands of $V$. The identity of the factor indexed by $[U]$, extended by zero on the other factors, is an $E$-fixed central idempotent. Lemma~\ref{lem:invariant-summand-selection} lifts it to an $E$-fixed idempotent $e$ of $\operatorname{End}_{kK}(V)$. The image of $e$ has the indicated isomorphism type, since its image in the semisimple quotient records exactly the multiplicities of the indecomposable summands.
\end{proof}

\begin{lemma}
In Proposition~\ref{prop:relative-presentation-action}, suppose that $E$ preserves $D$ and that $bkGc$ has a unique isomorphism class of summands with vertex $\Delta D$. Its full isotypic summand $M$ has an $E$-equivariant relatively $\Delta R$-projective presentation. When its multiplicity is one, the target is the selected indecomposable diagonal-vertex summand.
\end{lemma}
\begin{proof}
Apply this to $K=G\times H$ and $V=bkGc$ in Proposition~\ref{prop:relative-presentation-action}. Suppose that $E$ also preserves a defect group $D$ and that $V$ has a unique isomorphism class of indecomposable summands with vertex $\Delta D$. This class is $E$-stable. Automorphisms transport vertices, and preserve $\Delta D$. Thus its full isotypic summand $M$ can be chosen $E$-stable. When the multiplicity is one, $M$ is itself the desired indecomposable summand. Write $V\xrightarrow{e} M$ for the corresponding $E$-equivariant projection. If $\mu$ is the relative presentation above, then
\(A\otimes_{kR}B\xrightarrow{e\mu} M\)
is an $E$-equivariant relatively $\Delta R$-projective presentation. Its $\Delta R$-linear section is the restriction $s_E|_M$, using the inclusion $M\hookrightarrow V$. This chooses the target and a compatible presentation at the same time. Proposition~\ref{prop:equivariant-relative-cover} makes the $E$-stable choice in the domain. For the adjacent blocks used here, Proposition~\ref{prop:diagonal-vertex-multiplicity} proves the multiplicity-one assertion.
\end{proof}

\begin{proposition}\label{prop:equivariant-relative-cover}
Let $K$ be finite, let $T\leq K$, and let a finite $\ell'$-group $E$ act on $K$ preserving $T$. Let $M$ be an indecomposable $k(K\rtimes E)$-module, and let $P\xrightarrow{d} M$ be an equivariant relatively $T$-projective presentation. Then there is an $E$-stable $kK$-direct summand $P_0$ of $P$ such that $P_0\xrightarrow{d|_{P_0}} M$ is a relatively $T$-projective cover.
\end{proposition}
\begin{proof}
Choose a relatively $T$-projective cover $Q\xrightarrow{p} M$, existence, uniqueness and essentiality are recalled in \cite[Section 5]{KessarLinckelmann}. Since $d$ and $p$ split on restriction to $T$, relative projectivity supplies $kK$-maps $Q\xrightarrow{u} P$ and $P\xrightarrow{v} Q$ with $du=p$ and $pv=d$. Essentiality makes $vu$ an automorphism of $Q$. Hence $u(Q)$ is a direct summand of $P$ and $d$ restricts to a cover on it. Replacing a complementary summand by its graph, using the lifting property of $p$, gives an isomorphism of arrows
\((P\xrightarrow{d}M)\cong(Q\xrightarrow{p}M)\oplus(Z\longrightarrow0).\)
In the Krull--Schmidt category of $kK$-module homomorphisms, the first arrow is indecomposable. A nontrivial decomposition would decompose $M$, or produce a nonzero direct summand of $Q$ inside $\ker p$, contrary to essentiality. It occurs once in the displayed decomposition. The $E$-action fixes its isomorphism class, by uniqueness of relative covers. The central idempotent of the semisimple quotient of the arrow endomorphism algebra which selects this class is therefore $E$-fixed. Averaging and idempotent lifting, as in Lemma~\ref{lem:invariant-summand-selection}, give an $E$-fixed idempotent of the arrow. Its image is a copy of the cover arrow. Its component on $M$ is a nonzero idempotent of the local ring $\operatorname{End}_{kK}(M)$, and hence is the identity. The image of its component on $P$ is the required $E$-stable summand $P_0$.
\end{proof}

Consequently, in the multiplicity-one case of the preceding construction, the selected summand $M$ and a relative cover of $M$ carry compatible actual $E$-actions, with an equivariant cover map. This conclusion concerns the $k$-linear action of an actual $\ell'$-group of automorphisms. Proposition~\ref{prop:diagonal-vertex-multiplicity} identifies the multiplicity in the intended block, Proposition~\ref{prop:integral-two-term-map} lifts the complex, and Proposition~\ref{prop:scalar-mixed-transport} gives the commuting coefficient action after descent to the common ring.

\begin{proposition}\label{prop:diagonal-vertex-multiplicity}
Let $b$ be a block of $kG$ with defect group $D$, and let $H\leq G$ contain $N_G(D)$. Suppose that $c$ is a block of $kH$ for which $bkGc$ has an indecomposable summand with vertex $\Delta D$. Then this summand occurs with multiplicity one and is the only summand, up to isomorphism, with vertex $\Delta D$.
\end{proposition}
\begin{proof}
As a $k(G\times G)$-module, $kGb$ is indecomposable with vertex $\Delta D$. Moreover $N_{G\times G}(\Delta D)\leq G\times H$. Green correspondence therefore gives exactly one indecomposable summand of the restriction of $kGb$ to $G\times H$ having vertex $\Delta D$, and that summand occurs once. Right multiplication by $c$ is an idempotent endomorphism of this restriction, with image $bkGc$. Krull--Schmidt now implies the assertion.
\end{proof}

For the adjacent blocks in the cyclic-defect normalizer construction, the required diagonal-vertex summand is the one used in \cite[Section 7]{KessarLinckelmann}. Proposition~\ref{prop:diagonal-vertex-multiplicity} supplies its multiplicity one. Thus, for an actual $\ell'$-group $E$ of automorphisms preserving the relevant groups, blocks and $D$, Lemma~\ref{lem:stable-isotypic-summand} and Proposition~\ref{prop:equivariant-relative-cover} give an $E$-stable copy of this summand and an $E$-equivariant relative-cover map over $k$. The integral lift of this particular choice is constructed in Proposition~\ref{prop:integral-two-term-map}. Propositions~\ref{prop:relative-common-field} and~\ref{prop:initial-common-field} place the selected terms and differential over one coefficient ring, so Proposition~\ref{prop:scalar-mixed-transport} supplies their mixed action.

\begin{lemma}\label{lem:integral-permutation-lift}
Let $\mathcal O$ be a complete discrete valuation ring with residue field $k$ of characteristic $\ell$, let $K$ be finite, and let $U,V$ be direct summands of finite permutation $\mathcal O K$-lattices. Then reduction induces a surjection
\(\operatorname{Hom}_{\mathcal O K}(U,V)\longrightarrow
 \operatorname{Hom}_{kK}(k\otimes_{\mathcal O}U,k\otimes_{\mathcal O}V).\)
If a finite $\ell'$-group $E$ acts compatibly on $K$ and on $U,V$, the map on $E$-fixed homomorphisms is also surjective. In particular, every $E$-fixed idempotent of $\operatorname{End}_{kK}(k\otimes_{\mathcal O}V)$ lifts to an $E$-fixed idempotent of $\operatorname{End}_{\mathcal O K}(V)$.
\end{lemma}
\begin{proof}
For permutation lattices $\mathcal O X$ and $\mathcal O Y$, equivariant homomorphisms are given by matrices constant on the $K$-orbits in $Y\times X$. Their orbit matrices form an $\mathcal O$-basis, so reduction is surjective. Applying the idempotents which define the two summands gives the assertion for $U,V$. Averaging lifts over $E$ gives surjectivity on fixed points. The fixed endomorphism algebra is finite over the complete ring $\mathcal O$, hence complete in the maximal-ideal topology. Idempotents lift in such a complete algebra modulo its maximal-ideal multiple, proving the last statement.
\end{proof}

\begin{lemma}
For the cyclic-defect step, assume that $E$ acts on the actual groups and preserves the lifted block idempotents and $D$. The selected $E$-stable diagonal-vertex summand over $k$ is the reduction of an $E$-stable direct summand of $b\mathcal O Gc$.
\end{lemma}
\begin{proof}
For the preceding cyclic-defect step, $b\mathcal O Gc$ is a direct summand of the permutation $\mathcal O(G\times H)$-lattice $\mathcal O G$. Suppose that $E$ acts on the actual groups and preserves the block idempotents and $D$. The $E$-fixed projection onto the modular diagonal-vertex summand therefore lifts by Lemma~\ref{lem:integral-permutation-lift}. Its image is an $E$-stable integral direct summand whose reduction is the selected modular summand. This constructs the integral target term. Proposition~\ref{prop:integral-two-term-map} lifts the cover map with this target, and the reduction and adjunction argument immediately following that proposition identifies the resulting lift with the required Rickard complex.
\end{proof}

\begin{proposition}\label{prop:integral-two-term-map}
In the setting of Proposition~\ref{prop:relative-presentation-action}, let $\mathcal O$ be a complete discrete valuation ring as in Lemma~\ref{lem:integral-permutation-lift}, and suppose the group action preserves the lifted block idempotents. Put
\(\mathcal P=(\mathcal O Gb)\otimes_{\mathcal O R}(\mathcal O Hc),
 \; \mathcal V=b\mathcal O Gc.\)
Suppose $\bar e\in\operatorname{End}_{k(G\times H)}(k\otimes\mathcal V)$ and $\bar f\in\operatorname{End}_{k(G\times H)}(k\otimes\mathcal P)$ are $E$-fixed idempotents. Then the two-term map
\(\bar f(k\otimes\mathcal P)\xrightarrow{\bar e\,\bar\mu\,\bar f}\bar e(k\otimes\mathcal V)\)
lifts to an $E$-equivariant map between $E$-stable direct summands of $\mathcal P$ and $\mathcal V$.
\end{proposition}
\begin{proof}
The bimodule $\mathcal O G\otimes_{\mathcal O R}\mathcal O H$ is a permutation $\mathcal O(G\times H)$-lattice, applying the block idempotents shows that $\mathcal P$ is a direct summand of it. Likewise $\mathcal V$ is a direct summand of $\mathcal O G$. Lemma~\ref{lem:integral-permutation-lift} lifts $\bar e$ and $\bar f$ to $E$-fixed idempotents $e$ and $f$. The integral multiplication map $\mathcal P\xrightarrow{\mu_{\mathcal O}}\mathcal V$ is equivariant. Thus $f\mathcal P\xrightarrow{e\mu_{\mathcal O}f} e\mathcal V$ is the required lift.
\end{proof}

\begin{lemma}
The modular relative-cover map constructed above lifts to an integral two-term complex with its actual $E$-action. When its reduction is the selected Rouquier complex and its terms are projective on both sides, the lift is a Rickard complex. The later nonsplit and common-field constructions preserve that same selected arrow.
\end{lemma}
\begin{proof}
In particular, for the modular relative-cover map constructed above, the proposition supplies an integral two-term complex with the same reduction and an actual $E$-action. If the modular complex is the chosen Rouquier complex and the lifted terms are projective on both sides, the standard lifting criterion for Rickard complexes applies. The adjunction morphisms have contractible mapping cones after reduction, and Nakayama's lemma gives the corresponding homotopy equivalences over $\mathcal O$. Propositions~\ref{prop:rouquier-split-nontrivial} and~\ref{prop:rouquier-split-initial} identify this arrow with the chosen Rouquier complex, including the possible zero left term. Propositions~\ref{prop:relative-cover-nonsplit} and~\ref{prop:initial-nonsplit} construct the action of a nonsplit outer extension. After descent to the common ring, Proposition~\ref{prop:scalar-mixed-transport} gives the coefficient action on those same terms and differential.
\end{proof}

\begin{proposition}\label{prop:rouquier-split-nontrivial}
Let $b$ be a block of $kG$ with nontrivial cyclic defect group $D$, let $1<R=O_\ell(G)<D$, and let $Q$ be the subgroup of $D$ with $\bigl(\lvert Q\rvert/\lvert R\rvert\bigr)=\ell$. Put $H=N_G(Q)$ and let $c$ be the Brauer correspondent of $b$ in $H$. Assume the modular system is sufficiently large and that an $\ell'$-group $E$ acts by automorphisms of $G$, preserving $D$, $b$, and $c$. Then the adjacent cyclic-defect Rouquier equivalence has a two-term splendid Rickard representative over $\mathcal O$ with a compatible actual $E$-action on both terms and the differential.
\end{proposition}
\begin{proof}
The automorphism group preserves $R$, $Q$ and $H$. By \cite[Section 7]{KessarLinckelmann}, the modular Rouquier complex has target the diagonal-vertex summand $M$ of $bkGc$, while its source is either zero or a relatively $\Delta R$-projective cover of $M$. Propositions~\ref{prop:diagonal-vertex-multiplicity} and~\ref{prop:equivariant-relative-cover} select $M$ and, in the second case, a compatible equivariant cover map. Uniqueness of relative covers identifies the latter arrow with the source and differential in Rouquier's complex. In the first case use the zero source.

Proposition~\ref{prop:integral-two-term-map} lifts the selected terms and map while preserving the $E$-action. Its reduction is isomorphic to the modular Rouquier complex. Each lifted term is a direct summand of a permutation lattice and is consequently an $\ell$-permutation bimodule. The modular terms are projective on each side. Their $\mathcal O$-free lifts are projective on each side by lifting projective modules over the complete block orders and applying Nakayama's lemma. The reduction criterion for Rickard complexes then yields the asserted splendid Rickard equivalence over $\mathcal O$.
\end{proof}

This settles the adjacent step for the stated split automorphism action when $O_\ell(G)$ is nontrivial and proper in $D$. The initial step with $O_\ell(G)=1$ is constructed in Proposition~\ref{prop:initial-common-field}. Proposition~\ref{prop:relative-cover-nonsplit} retains nonsplit outer actions, and Proposition~\ref{prop:scalar-mixed-transport} gives the coefficient action on the descended complex.

\begin{proposition}\label{prop:rouquier-split-initial}
Let $b$ be a block of $kG$ with nontrivial cyclic defect group $D$, assume $O_\ell(G)=1$, and put $H=N_G(Z)$ for the subgroup $Z\leq D$ of order $\ell$. Let $c$ be the Brauer correspondent of $b$ in $H$. Suppose that an $\ell'$-group $E$ acts by automorphisms of $G$, preserving $D$, $b$ and $c$, and fixes a root of the Brauer tree as required in the construction of \cite[Section 7]{KessarLinckelmann}. Over a sufficiently large complete modular system, the adjacent Rouquier equivalence admits a splendid Rickard representative with a compatible actual $E$-action.
\end{proposition}
\begin{proof}
Let $M$ be the diagonal-vertex summand of $bkGc$. By Proposition~\ref{prop:diagonal-vertex-multiplicity} and Lemma~\ref{lem:stable-isotypic-summand}, choose $M$ with an actual $E$-action. An equivariant projective presentation of $M$ is obtained from $k(G\times H)\otimes_k M\to M$, with the diagonal $E$-action. Applying Proposition~\ref{prop:equivariant-relative-cover} with $T=1$ gives an $E$-equivariant projective cover $P\xrightarrow{p} M$.

The construction in \cite[Section 7]{KessarLinckelmann} selects the summands of $P$ indexed by a set $I_1$ determined by distance from the chosen root. The permutations of simple modules and the maps defining these indices are natural under the action on $b$, $c$ and $M$. Since $E$ fixes the root, it preserves $I_1$. The selected projective summands form a union of full isomorphism classes, each occurring once in the cover described there. Lemma~\ref{lem:stable-isotypic-summand} selects their direct sum $N$ $E$-equivariantly, and $p|_N$ is equivariant. By the cited construction, $[N\to M]$ is the modular Rouquier complex.

The modular summands $N$ and $M$ are $\ell$-permutation modules. The term $M$ lifts $E$-equivariantly by Lemma~\ref{lem:integral-permutation-lift}. Since $N$ is projective over $k(G\times H)$ and $|E|$ is invertible, $N$ is projective over $k((G\times H)\rtimes E)$, lifting its defining idempotent gives an $E$-equivariant integral projective lattice. Lemma~\ref{lem:integral-permutation-lift}, followed by averaging, lifts the differential. The resulting complex reduces to the modular Rouquier complex, so the lifting criterion used in Proposition~\ref{prop:rouquier-split-nontrivial} gives the required integral splendid Rickard equivalence.
\end{proof}

The fixed-root condition is automatic when the exceptional vertex is distinguished. Otherwise the existence of an $E$-fixed choice must be checked for the actual action. This proposition concerns a split action by automorphisms and does not by itself provide mixed coefficient covariance.

\begin{lemma}\label{lem:even-tree-root}
Every group of automorphisms of a finite tree with an even number of edges fixes a common vertex.
\end{lemma}
\begin{proof}
Successively delete all leaves and their incident edges. The remaining center is invariant under every automorphism and is either one vertex or one edge. If the center is one vertex, it is fixed by the whole automorphism group. If the center is one edge, an automorphism exchanging its endpoints would exchange the two components obtained by deleting that edge, forcing the total number of edges to be odd. Thus no automorphism exchanges its endpoints, and both endpoints are fixed by the whole group.
\end{proof}

\begin{proposition}\label{cor:twelve-fixed-root}
In Proposition~\ref{prop:rouquier-split-initial}, assume that the inertial index of $b$ is $12$. Then the fixed-root hypothesis holds for every group $E$ acting as in that proposition.
\end{proposition}
\begin{proof}
A cyclic-defect block of inertial index $12$ has a Brauer tree with $12$ edges. If the exceptional vertex is distinguished, it is preserved by the action and may be chosen as root. Otherwise Lemma~\ref{lem:even-tree-root} gives a vertex fixed by the entire group $E$, rather than merely separate fixed vertices for its elements. Proposition~\ref{prop:rouquier-split-initial} applies with this root.
\end{proof}

\begin{proposition}\label{prop:twelve-inertial-quotient}
For each of the four twelfth-period source blocks $B_\lambda$, let $c_\lambda$ be the block of $C_X(D)=L$ defined in Proposition~\ref{prop:twelve-local-block}. Then $(D,c_\lambda)$ is a maximal $B_\lambda$-Brauer pair and
\(N_X(D,c_\lambda)/D C_X(D)\cong C_{12}.\)
Consequently the Brauer tree of $B_\lambda$ has twelve edges and admits a common fixed root for every group of automorphisms preserving the block.
\end{proposition}
\begin{proof}
The maximal-subpair statement for the $12$-cuspidal pair $(\mathbf L,\lambda)$ in \cite[Theorem 5.24]{BroueMalleMichel} identifies $(D,c_\lambda)$ as a maximal pair of $B_\lambda$. The source $\lambda$ is invariant under $M=N_X(D)$, while the principal block of the central torus $Z$ is characteristic. Hence $c_\lambda$ is $M$-stable and $N_X(D,c_\lambda)=M$. Proposition~\ref{prop:twelve-centralizer} gives $C_X(D)=L$, and $D\leq L$. Therefore the inertial quotient is $M/L$, which is cyclic of order $12$ by Proposition~\ref{prop:twelve-cyclic-inertia}. The final assertion follows from Lemma~\ref{lem:even-tree-root} and the cyclic-defect description of the Brauer tree.
\end{proof}

\begin{proposition}\label{prop:relative-cover-nonsplit}
Let $K\trianglelefteq\widetilde K$ be finite groups with $\bigl(\lvert \widetilde K\rvert/\lvert K\rvert\bigr)$ prime to $\ell$, and let $T\leq K$ have a $K$-conjugacy class stable under $\widetilde K$. Suppose that $M$ is a $k\widetilde K$-module whose restriction to $K$ is indecomposable, and that $P\xrightarrow{d} M$ is a $k\widetilde K$-homomorphism which is a relatively $T$-projective presentation on restriction to $K$. Then $P$ has a $\widetilde K$-stable $kK$-direct summand $P_0$ such that $d|_{P_0}$ is a relatively $T$-projective cover.
\end{proposition}
\begin{proof}
The proof of Proposition~\ref{prop:equivariant-relative-cover} gives, in the category of $kK$-module arrows, a decomposition of $d$ into a relative cover arrow and an arrow with zero target. Conjugation by $\widetilde K$ acts on the endomorphism algebra of $d$ and factors through $\widetilde K/K$, since its elements are $K$-linear. The isomorphism class of the cover arrow is invariant. Conjugation transports relative covers to covers for a $K$-conjugate of $T$, and relative projectivity is unchanged by such conjugation. Its multiplicity is one because $M$ is indecomposable. The corresponding central idempotent modulo the radical is fixed by $\widetilde K/K$, averaging and lifting yield a fixed idempotent in the arrow endomorphism algebra. Its target component is the identity, and its source image is the required $P_0$.
\end{proof}

\begin{lemma}
In an adjacent cyclic-normalizer step, let $\widetilde K$ be the actual diagonal extension from Proposition~\ref{prop:cyclic-prime-to-l-layer}. The diagonal-vertex target and its relative cover can be selected with a genuine $\widetilde K$-action, without choosing a complement to $K=G_i\times G_{i+1}$. Their integral lifts retain this quotient action.
\end{lemma}
\begin{proof}
For an adjacent normalizer step put $K=G_i\times G_{i+1}$ and let $\widetilde K$ be the actual diagonal extension by $H_0$ from Proposition~\ref{prop:cyclic-prime-to-l-layer}. The quotient $\widetilde K/K$ is an $\ell'$-group, and conjugation by its diagonal representatives preserves $\Delta R_i$. The multiplication presentation and its target carry the actual diagonal action. The diagonal-vertex class is invariant and has multiplicity one by Proposition~\ref{prop:diagonal-vertex-multiplicity}. The quotient acts on its endomorphism algebra because the internal $K$-action is trivial there. Lemma~\ref{lem:invariant-summand-selection} therefore selects a $\widetilde K$-stable target. Proposition~\ref{prop:relative-cover-nonsplit} selects its relative cover without choosing a complement to $K$ in $\widetilde K$. The analogous lifting of the resulting fixed idempotents over $\mathcal O$ uses the quotient action on the relevant endomorphism algebras, rather than an action of a chosen subgroup of automorphisms. Proposition~\ref{prop:initial-common-field} makes the initial projective-cover selection over the common field with this actual diagonal action. Its scalar extension then has the commuting coefficient action of Proposition~\ref{prop:scalar-mixed-transport}.
\end{proof}

\begin{lemma}\label{lem:integral-lift-nonsplit}
Let $K\trianglelefteq\widetilde K$ be finite groups with $\bigl(\lvert \widetilde K\rvert/\lvert K\rvert\bigr)$ prime to $\ell$. Let $U,V$ be $\mathcal O\widetilde K$-lattices whose restrictions to $K$ are direct summands of permutation lattices. Then reduction induces a surjection
\(\operatorname{Hom}_{\mathcal O\widetilde K}(U,V)\longrightarrow
 \operatorname{Hom}_{k\widetilde K}(k\otimes U,k\otimes V).\)
Every idempotent in the target endomorphism ring lifts to an idempotent in $\operatorname{End}_{\mathcal O\widetilde K}(V)$.
\end{lemma}
\begin{proof}
Lemma~\ref{lem:integral-permutation-lift} supplies surjectivity for $K$. Conjugation on the $K$-homomorphism spaces factors through $\widetilde K/K$, averaging over this quotient gives a $\widetilde K$-equivariant lift of every fixed homomorphism. The endomorphism ring $\operatorname{End}_{\mathcal O\widetilde K}(V)$ is complete in its maximal-ideal topology, so idempotents lift from its reduction. No splitting of $\widetilde K$ is used.
\end{proof}

\begin{proposition}\label{prop:initial-nonsplit}
In the initial step of Proposition~\ref{prop:rouquier-split-initial}, let $K=G\times H$ and let $\widetilde K$ be an actual diagonal extension of $K$ with $\bigl(\lvert \widetilde K\rvert/\lvert K\rvert\bigr)$ prime to $\ell$. Assume that it acts on $bkGc$ and preserves a root of the Brauer tree. Then the adjacent Rouquier complex admits a splendid Rickard representative over $\mathcal O$ with an actual $\widetilde K$-action extending its $K$-action.
\end{proposition}
\begin{proof}
The unique diagonal-vertex summand of $bkGc$ occurs once by Proposition~\ref{prop:diagonal-vertex-multiplicity}. Its isomorphism class is stable under the diagonal action. The quotient $\widetilde K/K$ acts on its ambient endomorphism algebra. The invariant-idempotent argument of Lemma~\ref{lem:stable-isotypic-summand} therefore selects a $\widetilde K$-stable copy $M$.

Take a projective $k\widetilde K$-module mapping onto $M$. Its restriction to $K$ is projective. Proposition~\ref{prop:relative-cover-nonsplit}, with $T=1$, selects a $\widetilde K$-stable projective cover of $M$ as a $kK$-module. The rooted Brauer-tree rule in \cite[Section 7]{KessarLinckelmann} selects a union of projective isomorphism classes stable under the diagonal action, lifting the associated invariant idempotent in the cover endomorphism algebra gives the desired $\widetilde K$-stable source and differential.

The target lifts as a stable summand of $b\mathcal O Gc$ by Lemma~\ref{lem:integral-lift-nonsplit}. The selected source, being projective on restriction to $K$, is projective over $k\widetilde K$ because $\bigl(\lvert \widetilde K\rvert/\lvert K\rvert\bigr)$ is invertible, lift it as a projective $\mathcal O\widetilde K$-lattice. Lemma~\ref{lem:integral-lift-nonsplit} lifts the differential. Reduction gives the modular Rouquier complex, and the lifting criterion in Proposition~\ref{prop:rouquier-split-nontrivial} completes the argument.
\end{proof}

For the twelfth-period blocks, Proposition~\ref{prop:twelve-inertial-quotient} supplies the common fixed root. This constructs the actual $\ell'$-outer extension at the initial step. Proposition~\ref{prop:initial-common-field} descends that construction, Proposition~\ref{prop:scalar-mixed-transport} adds its coefficient action, and Proposition~\ref{prop:rational-complex-pairs} gives the character-level comparison on the same tensor-product space.

\begin{proposition}\label{prop:scalar-mixed-transport}
Let $\mathcal O_0\subseteq\mathcal O$ be complete discrete valuation rings, and let $\Gamma$ be a group of automorphisms of $\mathcal O$ fixing $\mathcal O_0$. Suppose that a bounded complex $C_0$ of bimodules over block algebras defined over $\mathcal O_0$ carries an actual diagonal action of a finite overgroup $\widetilde K$ by $\mathcal O_0$-linear maps. Then $C=\mathcal O\otimes_{\mathcal O_0}C_0$ has commuting actions of $\widetilde K$ and $\Gamma$, the latter semilinear. If $C$ induces a signed bijection of ordinary irreducible characters, that signed bijection commutes with every element of $\Gamma$ and with the diagonal transport supplied by $\widetilde K$.
\end{proposition}
\begin{proof}
For $\sigma\in\Gamma$, define $\sigma(a\otimes x)=\sigma(a)\otimes x$ in every degree. The differentials and the diagonal action are defined over $\mathcal O_0$, so these semilinear maps commute with them and with each other. Scalar extension and tensor product give natural isomorphisms between first applying the complex and then twisting by $\sigma$, and first twisting and then applying the complex. The same naturality holds for the actual diagonal transport. On passing to the ordinary character Grothendieck groups these isomorphisms give the two equivariances. If the resulting map is a signed bijection, the equalities apply to its individual signed irreducible constituents.
\end{proof}

\begin{remark}
No hypothesis on $|\Gamma|$ is needed in this scalar-extension statement. For the twelfth-period blocks, Proposition~\ref{prop:twelve-coefficient-root} fixes one coefficient ring and one tree root, and Lemma~\ref{lem:simultaneous-descent-selection} selects the diagonal-vertex summand over that ring with the actual diagonal action. Proposition~\ref{prop:initial-common-field} then constructs the rooted projective source and its differential over the same ring and lifts the entire arrow integrally. Hence scalar extension acts on this particular diagonal complex. This simultaneous selection is additional to the coefficient descent for the underlying equivalence in \cite[Theorem 1.10]{KessarLinckelmann}. Proposition~\ref{prop:rational-complex-pairs} extracts the common projective operators from its rational cohomology, and Lemma~\ref{lem:twelve-diagonal-upper-blocks} proves the intermediate-block identities for these operators, character equivariance alone is not used to infer either assertion.
\end{remark}

\begin{proposition}\label{prop:twelve-coefficient-root}
Fix one of the four twelfth-period blocks $B_\lambda$ and its maximal Brauer pair $(D,c_\lambda)$. Choose a finite splitting field $k'$ of characteristic $\ell$ containing the coefficients of the relevant block idempotents, and put $\mathcal O'=W(k')$. Let $\Gamma_0\leq\operatorname{Gal}(k'/\mathbb F_\ell)$ be the subgroup fixing the block idempotents of $B_\lambda$ and $c_\lambda$, and let $k_0=(k')^{\Gamma_0}$ and $\mathcal O_0=W(k_0)$. Then both idempotents are defined over $\mathcal O_0$. Moreover, any group of ordinary automorphisms preserving $B_\lambda$ and the pair $(D,c_\lambda)$, together with $\Gamma_0$, fixes a common vertex of the Brauer tree of $B_\lambda$.
\end{proposition}
\begin{proof}
The coefficients of the modular idempotents fixed by $\Gamma_0$ lie in $k_0$. Block idempotents lift uniquely from the residue group algebra to the group algebra over a complete discrete valuation ring. Hence the integral idempotents lie in $\mathcal O_0G$ and $\mathcal O_0C_G(D)$, respectively. The ordinary automorphisms and the coefficient automorphisms induce automorphisms of the same Brauer tree and generate a group acting on it. By Proposition~\ref{prop:twelve-inertial-quotient} the tree has twelve edges, so Lemma~\ref{lem:even-tree-root} gives one vertex fixed by the whole generated group.
\end{proof}

Thus the block idempotents and the rooted tree admit a common choice over the fixed ring $\mathcal O_0$, without requiring the Galois stabilizer to have order prime to $\ell$. Propositions~\ref{prop:relative-common-field} and~\ref{prop:initial-common-field} descend the selected diagonal complex and its differential to this ring. Proposition~\ref{prop:scalar-mixed-transport} therefore applies to that selected complex.

\begin{lemma}\label{lem:simultaneous-descent-selection}
Let $k'/k_0$ be an extension of finite fields of characteristic $\ell$, let $K\trianglelefteq\widetilde K$ be finite groups with $\bigl(\lvert \widetilde K\rvert/\lvert K\rvert\bigr)$ prime to $\ell$, and let $V_0$ be a finite-dimensional $k_0\widetilde K$-module. Put $V'=k'\otimes_{k_0}V_0$. Suppose that an indecomposable $k'K$-summand $U'$ of $V'$ occurs with multiplicity one and that its isomorphism class is stable under both $\operatorname{Gal}(k'/k_0)$ and $\widetilde K$. Then $V_0$ has a $\widetilde K$-stable $k_0K$-direct summand $U_0$ such that $k'\otimes_{k_0}U_0\cong U'$ as $k'K$-modules.
\end{lemma}
\begin{proof}
Set $A=\operatorname{End}_{k_0K}(V_0)$. Scalar extension identifies $k'\otimes A$ with $\operatorname{End}_{k'K}(V')$. Since finite fields are perfect, formation of the radical commutes here with the finite separable scalar extension. The identity of the simple factor corresponding to $U'$ in the semisimple quotient is a central idempotent $e'$ fixed by the Galois group and by $\widetilde K$. Galois descent gives an idempotent $\bar e\in A/J(A)$ whose scalar extension is $e'$. The $\widetilde K$-action on $A$ factors through $\widetilde K/K$, and $\bar e$ is fixed by this quotient. Averaging over the quotient and lifting idempotents through the nilpotent ideal $J(A)\cap A^{\widetilde K/K}$ give a fixed idempotent $e\in A$. Its image $U_0$ has the stated properties, multiplicity one ensures that its scalar extension is one copy of $U'$.
\end{proof}

\begin{lemma}
For each of the four twelfth-period source blocks, the diagonal-vertex target can be selected over the fixed field $k_0$ of Proposition~\ref{prop:twelve-coefficient-root} with the actual diagonal action. Its scalar extension is the multiplicity-one target of the rooted complex.
\end{lemma}
\begin{proof}
For the four twelfth-period sources, apply the lemma to the ambient bimodule $b_0k_0Gc_0$ over the fixed field of Proposition~\ref{prop:twelve-coefficient-root}, after specifying the adjacent block idempotents and the actual diagonal extension. The diagonal-vertex summand has multiplicity one by Proposition~\ref{prop:diagonal-vertex-multiplicity}. Its class is stable under the coefficient and diagonal actions when these preserve the corresponding block pair and $D$. Thus its target term can be selected simultaneously over $k_0$ and with the actual diagonal action. Propositions~\ref{prop:relative-common-field} and~\ref{prop:initial-common-field} select the relative cover, or the rooted projective source at the initial step, and its differential over this same field.
\end{proof}

\begin{proposition}\label{prop:relative-common-field}
Let $k'/k_0$ be finite fields of characteristic $\ell$, and let $\mathcal O_0=W(k_0)$. In an adjacent step of the cyclic-defect normalizer construction suppose $1<R=O_\ell(G)<D$, $H=N_G(Q)$, and the two corresponding block idempotents are defined over $k_0$. Let $K=G\times H\trianglelefteq\widetilde K$ be an actual diagonal extension with $\ell'$ quotient, preserving the groups, blocks and $D$. The modular Rouquier step can be represented over $k_0$ by a two-term complex with an actual $\widetilde K$-action. Its terms and differential lift to $\mathcal O_0$ with the same action.
\end{proposition}
\begin{proof}
The ambient target $V_0=bk_0Gc$ carries the actual diagonal action. Its scalar extension has a unique indecomposable diagonal-vertex summand with vertex $\Delta D$, of multiplicity one, by Proposition~\ref{prop:diagonal-vertex-multiplicity}. Coefficient transport fixes the permutation module and its vertex, and diagonal transport preserves the block pair and $D$. Each transport must therefore preserve this unique isomorphism class. Thus its stability follows from the actual ambient module. Lemma~\ref{lem:simultaneous-descent-selection} selects a $\widetilde K$-stable summand $M_0$ whose scalar extension is the diagonal-vertex summand. The multiplication map
\((k_0Gb)\otimes_{k_0R}(k_0Hc)\longrightarrow V_0\)
is a relatively $\Delta R$-projective presentation, by the construction in \cite[Section 7]{KessarLinckelmann}. Composing with the equivariant projection $V_0\to M_0$ gives a relatively $\Delta R$-projective presentation of $M_0$. Proposition~\ref{prop:relative-cover-nonsplit} selects a $\widetilde K$-stable relative cover and its actual differential over $k_0$.

After scalar extension to $k'$, the target remains indecomposable with vertex $\Delta D$, so it has no nonzero relatively $\Delta R$-projective direct summand. Relative covers commute with the scalar extension in this situation, see \cite[Lemma 5.3]{KessarLinckelmann}. Thus, when the left term in the Rouquier step is nonzero, uniqueness of relative covers identifies the extended arrow with that step. If the Rouquier left term is zero, take the zero source instead.

Both ambient terms are direct summands of permutation $\mathcal O_0K$-lattices with the actual diagonal action. The source and target projections lift to $\widetilde K$-equivariant integral idempotents by Lemma~\ref{lem:integral-lift-nonsplit}. Composing the lifted projections with integral multiplication lifts the differential. This gives the asserted integral complex.
\end{proof}

After extension from $\mathcal O_0$ to $W(k')$, Proposition~\ref{prop:scalar-mixed-transport} supplies the commuting semilinear coefficient action on this actual diagonal complex. Proposition~\ref{prop:initial-common-field} gives the corresponding descent of the rooted projective summands in the initial $R=1$ step. Proposition~\ref{prop:rational-complex-pairs} extracts the projective character comparisons from this complex, and Lemma~\ref{lem:twelve-diagonal-upper-blocks} establishes their intermediate-block relation.

\begin{proposition}\label{prop:initial-common-field}
Fix one of the four twelfth-period blocks, its actual normalizer block, and the coefficient fields $k'/k_0$ of Proposition~\ref{prop:twelve-coefficient-root}. Let $\widetilde K$ be an actual diagonal extension of $K=X\times M$ with $\ell'$-quotient, preserving this block pair and $D$. Choose the tree root fixed by the coefficient and diagonal actors. The initial modular Rouquier complex has a representative over $k_0$ with that diagonal action, and its two terms and differential lift to $W(k_0)$ with the same action.
\end{proposition}
\begin{proof}
The block idempotents and the common root exist by Proposition~\ref{prop:twelve-coefficient-root}. The diagonal-vertex target is the unique such summand in the ambient bimodule and has multiplicity one. Both actor groups preserve its vertex and block cuts, so they preserve its isomorphism class. The rooted projective selection is determined by the edges and their positions relative to the fixed root. Tree automorphisms fixing the root preserve that selection as a union of projective isomorphism classes. Thus both stability conditions hold for this actual block pair. Use Lemma~\ref{lem:simultaneous-descent-selection} to select the target $M_0$ inside the ambient bimodule over $k_0$. As in Proposition~\ref{prop:initial-nonsplit}, choose a projective presentation over the actual diagonal extension and apply Proposition~\ref{prop:relative-cover-nonsplit} with $T=1$. This gives a projective cover $P_0\to M_0$ with the actual action. Its scalar extension is a projective cover of $M'=k'\otimes M_0$, since finite-field scalar extension commutes with the radical of the finite-dimensional endomorphism algebra.

Over $k'$, the rooted construction in \cite[Section 7]{KessarLinckelmann} selects a sum of projective summands of that cover. The terms indexed by the rooted set form a union of full isomorphism classes. Its identity in the semisimple quotient of $\operatorname{End}_{k'K}(k'\otimes P_0)$ is therefore a central idempotent. By the stability just proved, it descends to a central idempotent over $k_0$ fixed by the diagonal quotient. Averaging over that $\ell'$-quotient and lifting through the radical select a stable direct summand $N_0$ of $P_0$. Restriction of the cover map gives an actual equivariant arrow $N_0\to M_0$ whose extension to $k'$ is the rooted Rouquier arrow.

The target is a direct summand of the ambient permutation lattice after lifting its projection by Lemma~\ref{lem:integral-lift-nonsplit}. The source $N_0$ is projective over $k_0K$ and hence, since $\bigl(\lvert \widetilde K\rvert/\lvert K\rvert\bigr)$ is prime to $\ell$, is projective over $k_0\widetilde K$. Lift its projective idempotent to obtain an integral source. Lemma~\ref{lem:integral-lift-nonsplit} lifts the arrow to $W(k_0)$ while preserving the actual diagonal action.
\end{proof}

The same coefficient ring now carries the target, the rooted projective source, and the actual differential. Since Proposition~\ref{prop:twelve-one-step} makes this the entire normalizer chain for the four sources, no further adjacent step is needed for these blocks. Scalar extension gives the commuting coefficient action of Proposition~\ref{prop:scalar-mixed-transport} on this particular diagonal complex.

\begin{proposition}\label{prop:rational-complex-pairs}
Let $F$ be a splitting field of characteristic zero for finite groups $G$ and $H$, and let $C$ be a bounded complex of finite-dimensional $(FG,FH)$-bimodules inducing a derived equivalence. Suppose $C$ has an actual action of a diagonal extension $\widetilde K$ of $G\times H$, and also has compatible semilinear coefficient actions. For each $\chi\in\Irr(G)$ there is a unique $\psi\in\Irr(H)$ and a unique integer $n$ such that the $(\chi,\psi)$-isotypic component of $H^n(C)$ is nonzero. It is one copy of the simple bimodule $V_\chi\otimes V_\psi^\vee$. The corresponding isotypic component in every other degree is zero.

If a subgroup of the diagonal and semilinear actors stabilizes both $\chi$ and $\psi$, that component carries their actual induced action. In particular it provides one common space on which to choose the projective operators for the two character triples.
\end{proposition}
\begin{proof}
The algebras $FG$ and $FH$ are split semisimple. Their bounded derived categories are direct sums of shifts of simple modules. A derived equivalence sends each simple object to an indecomposable object with one-dimensional endomorphism ring, hence to a shift of a unique simple object. Applying this to the simple modules on either side gives the asserted pair and multiplicity. Equivalently, the $(\chi,\psi)$-part of the bimodule complex has one simple constituent in one cohomological degree and no cohomology in the other degrees.

The given diagonal and semilinear maps commute with the differential, so they act on cohomology. A map stabilizing both character idempotents preserves the indicated isotypic component. Its restriction is an actual action on the same tensor product space, projective operators on its two tensor factors may therefore be chosen compatibly, with the scalar ambiguity on one factor paired with the inverse ambiguity on the dual factor.
\end{proof}

\begin{lemma}\label{lem:twelve-diagonal-upper-blocks}
For the integral diagonal complex constructed in
Proposition~\ref{prop:initial-common-field}, let $X\unlhd Y=XH$
be an ordinary $\ell'$-inertia layer, where $H=N_Y(D)$,
and use its actual diagonal action on the complex.
The resulting character pair has the ordinary block relation
on every $X\leq V\leq Y$, with all quotient coefficients.
The pair also has equal projective comparisons for the diagonal
and coefficient actors under which this same complex is defined.
\end{lemma}
\begin{proof}
The initial complex is a splendid Rickard complex by the cyclic
construction of \cite[Section 7]{KessarLinckelmann}.
Proposition~\ref{prop:initial-common-field} constructs its actual
diagonal extension, including the differential.
Apply Proposition~\ref{prop:cyclic-prime-to-l-layer} to this one
step, using $N_X(Q)=M$ for every nontrivial $Q\leq D$.
It gives the induced upper Rickard equivalence and the primitive
Harris--Kn\"orr block pairing at $D$.
The same assertion applies after restricting its diagonal action
to $V\cap H$. Thus every intermediate layer uses the restriction
of this particular complex.

Over a splitting field of characteristic zero,
Proposition~\ref{prop:rational-complex-pairs} gives one copy of
$V_\chi\otimes V_\psi^\vee$ in a single cohomological degree.
The actual diagonal operators on this space determine associated
projective operators with a common factor $\alpha$.
The coefficient operators on the same tensor product give equal
mixed comparison functions for the actors preserving this pair.
For an irreducible inverse-factor module $E$ on $V/X$, tensoring
with the upper complex pairs
$\operatorname{tr}(\mathcal P|_V\otimes E)$ with
$\operatorname{tr}(\mathcal Q|_{V\cap H}\otimes E)$.
The two occurrences of the source tensor factor contract by its
evaluation map, leaving exactly the same module $E$.
This argument does not assume that $E$ is one-dimensional.

The induced Rickard equivalence places these two characters in
its matched primitive covering blocks. Its local block square is
\cite[Lemma 1.20 and Remark 1.21]{RuhstorferJordan}, for the same
maximal Brauer pair $(D,c_\lambda)$.
Thus the local covering block induces the global one.
All ordinary upper characters arise from such inverse-factor
modules by projective Clifford theory, proving the assertion.
\end{proof}

The preceding lemma applies to the pairing of the constructed complex. Proposition~\ref{prop:twelve-integral-local-pairs} identifies its nonzero source labels for $|D|>13$, and Proposition~\ref{prop:twelve-thirteen-twist} treats $|D|=13$. If a mixed actor moves a primitive source corner, retain all its conjugate corners and use the same Fong--Reynolds induction on both sides. The actor transports each summand to the corresponding corner. After the common source restorer, its restriction is the paired action already constructed on the fixed corner. Thus block-orbit transport preserves the actual Brauer root and the common comparison function.

\begin{lemma}\label{lem:balanced-local-labels}
Let $F$ be a characteristic-zero field containing the values of all linear characters of a finite abelian group $D$. Let $A$ and $B$ be finite-dimensional split semisimple $F$-algebras with $D$ embedded centrally in both unit groups. Suppose a bounded complex $T$ of $(A,B)$-bimodules has equal left and right actions of every $d\in D$. For $\theta\in\operatorname{Irr}(D)$ put
\(e_\theta=|D|^{-1}\sum_{d\in D}\theta(d)^{-1}d.\)
Then $e_\theta T e_\eta=0$ whenever $\theta\ne\eta$. Consequently, if $T$ induces a derived equivalence, its signed character correspondence preserves the $D$-label $\theta$.
\end{lemma}
\begin{proof}
The balancing hypothesis gives $e_\theta T=T e_\theta$ in each degree. The primitive central idempotents $e_\theta$ are pairwise orthogonal, so $e_\theta T e_\eta=0$ for distinct labels. The differentials respect these idempotents, and the associated derived functor takes a module in the $\theta$-corner to the corresponding $\theta$-corner. The assertion about irreducible characters follows on passing to the split semisimple ordinary character groups.
\end{proof}

In the twelfth-period construction, $C_X(D)=C_M(D)=L=H\times Z$, and the source block $c_\lambda$ has the central labels $\lambda\otimes\theta$. Thus a local lift of the diagonal Brauer complex which is balanced over $D$ cannot permute the $\theta$-labels. This observation reduces the label comparison to identifying the local lift and its generalized decomposition maps with the same global and normalizer complex. It does not follow merely from knowing that the modular Brauer quotient has a diagonal vertex.

\begin{proposition}\label{prop:twelve-orbit-separation}
Keep the notation of Proposition~\ref{prop:twelve-nonzero-local}, and let $\theta,\eta\in\operatorname{Irr}(D)\setminus\{1_D\}$. Write
\(S_\theta(x)=\sum_{g\in M/L}\theta^g(x),\; x\in D.\)
For $x\in D$ and an $\ell$-regular element $y\in L$,
\(\psi_\theta(xy)=S_\theta(x)\lambda(y).\)
If $S_\theta(x)=\varepsilon S_\eta(x)$ for every $1\ne x\in D$, where $\varepsilon\in\{1,-1\}$, then $\varepsilon=1$ and $\theta$ and $\eta$ lie in the same $M/L$-orbit.
\end{proposition}
\begin{proof}
The induction formula applies to $xy\in L\trianglelefteq M$. Since $\lambda$ is $M$-invariant and $D$ is central in $L$, its value is the stated orbit sum multiplied by $\lambda(y)$.

For the separation statement, put $f=S_\theta-\varepsilon S_\eta$. The hypothesis says that $f$ is supported at the identity of $D$. The coefficient of the trivial character in the Fourier expansion of $f$ is zero, because both orbit sums contain only nontrivial linear characters. A function supported at the identity whose trivial Fourier coefficient is zero is identically zero. Orthogonality of the characters of $D$ now gives equality of the two orbit sums and $\varepsilon=1$. Hence their sets of labels coincide.
\end{proof}

Proposition~\ref{prop:twelve-bmm-decomposition} identifies the global generalized decomposition coefficients with these orbit sums, and Proposition~\ref{prop:twelve-common-local-sign} fixes one common normalization sign. The coefficients therefore distinguish the nonzero orbits uniformly. Proposition~\ref{prop:twelve-zero-coset} separates that family from the zero labels. This additional separation is necessary. For example, if $|D|=13$, the single nontrivial orbit has $S_\theta(x)=-1$ for every $1\ne x\in D$, while each zero-label extension has coefficient $1$. Nonidentity values alone therefore do not distinguish these two families up to sign in that case.

\begin{proposition}\label{prop:twelve-zero-coset}
Fix a source $\lambda$, an extension $\widehat\beta_1\in\operatorname{Irr}(M)$ of $\beta_1$, and an element $t\in M$ whose image generates $M/L$. There is an element $l\in L$ such that $\widehat\beta_1(tl)\ne0$. At that same element, the twelve values
\((\widehat\beta_1\eta)(tl)=\widehat\beta_1(tl)\eta(t),
 \; \eta\in\operatorname{Irr}(M/L),\)
are pairwise distinct, whereas $\psi_\theta(tl)=0$ for every nontrivial $\theta\in\operatorname{Irr}(D)$.
\end{proposition}
\begin{proof}
Let $\rho$ afford $\widehat\beta_1$. Its restriction to $L$ is irreducible, so the complex linear span of $\rho(L)$ is the full endomorphism algebra. Since $\rho(t)$ is invertible, nondegeneracy of the trace pairing gives $l\in L$ with $\operatorname{tr}(\rho(t)\rho(l))\ne0$. The displayed values are then distinct because the characters of the cyclic group $M/L$ take distinct values on its generator. Finally, $L$ is normal in $M$, so a character induced from $L$ vanishes outside $L$.
\end{proof}

This separates the local ordinary zero labels from one another and from the nonzero induced family, including the case $|D|=13$, without enumerating group elements. It uses values on a nontrivial coset of $L$. Propositions~\ref{prop:twelve-common-local-sign} and~\ref{prop:twelve-integral-local-pairs} fix the common sign and identify the global nonzero pairs for $|D|>13$. Proposition~\ref{prop:twelve-thirteen-twist} treats the boundary $|D|=13$ on the same complex, without imposing a separate identification of its exceptional label.

\begin{proposition}\label{prop:twelve-bmm-decomposition}
For one of the four twelfth-period sources, put $W=M/L\cong C_{12}$ and $A=D\rtimes W$, with the faithful action of Proposition~\ref{prop:twelve-cyclic-inertia}. Let $I$ be the perfect isometry from the source model to the global block supplied by \cite[Theorem 5.15]{BroueMalleMichel}. For $\theta\in\operatorname{Irr}(D)\setminus\{1_D\}$ put $\omega_\theta=\operatorname{Ind}_D^A\theta$. Then, for each $1\ne x\in D$, the generalized decomposition map of $I(\omega_\theta)$ at $x$ is
\(d_X^x\bigl(I(\omega_\theta)\bigr)
   =\varepsilon_x S_\theta(x)\,\varphi_\lambda,
 \; \varepsilon_x\in\{1,-1\},\)
where the local isometry in the cited theorem determines $\varepsilon_x$, independently of $\theta$, and $\varphi_\lambda$ is the unique irreducible Brauer character of the source block $c_\lambda$ of $L=C_X(x)$.
\end{proposition}
\begin{proof}
The action of $W$ on $D\setminus\{1\}$ is free, so $C_A(x)=D$. The principal block of $D$ has one irreducible Brauer character, and its generalized decomposition map at $x$ sends $\omega_\theta$ to $S_\theta(x)$ times that character. The centralizer in $X$ is $L$ by Proposition~\ref{prop:twelve-centralizer}. The corresponding source block has one irreducible Brauer character because the $H$-factor has defect zero and the torus block has normal defect group $D$. The local isometry from \cite[Theorem 5.15]{BroueMalleMichel} is therefore multiplication by a sign between these rank-one character groups. Its commutation with generalized decomposition maps gives the formula.
\end{proof}

This supplies the global orbit-sum coefficients for the characters defined by the cited source-model isometry. The common normalization of Proposition~\ref{prop:twelve-common-local-sign} makes the comparison with the actual normalizer characters compatible with Proposition~\ref{prop:twelve-orbit-separation}. Propositions~\ref{prop:twelve-common-local-sign} and~\ref{prop:twelve-integral-local-pairs} compare this source-model isometry with the chosen diagonal Rickard complex for $|D|>13$. Proposition~\ref{prop:twelve-thirteen-twist} handles the boundary. The mixed projective comparison and intermediate-block compatibility come from that same complex by Proposition~\ref{prop:rational-complex-pairs} and Lemma~\ref{lem:twelve-diagonal-upper-blocks}.

\begin{lemma}\label{lem:balanced-local-common-sign}
Let $\mathcal O$ be a complete discrete valuation ring of residue characteristic $\ell$, let $D$ be a finite abelian $\ell$-group, and put $R=\mathcal O D$. Suppose that a bounded two-sided tilting complex of $R$-bimodules $T$ has equal left and right actions of every element of $D$. Then $T$ is isomorphic in the derived category of $R$-bimodules to $R[n]$ for some integer $n$. After extension to a splitting field of characteristic zero, the induced signed correspondence fixes every $\theta\in\operatorname{Irr}(D)$ with the same sign $(-1)^n$.
\end{lemma}
\begin{proof}
The group algebra $R$ is a commutative local ring. A two-sided tilting complex over a local ring is a shift of an invertible bimodule, see \cite[Theorem 2.3]{Yekutieli}. Let this bimodule be $P$. Since the two actions of $D$ agree, the left and right actions of all of $R=\mathcal O D$ agree on $P$. As an invertible module over the commutative local ring $R$, $P$ is free of rank one, and the equality of the two actions identifies it with the regular $R$-bimodule. Thus $T\simeq R[n]$. Scalar extension and the primitive idempotents $e_\theta$ then give the same shift, hence the same sign, on every character label.
\end{proof}

For a twelfth-period source, the defect-zero $H$-block is a matrix algebra over a sufficiently large coefficient ring, so its product with the principal block of $Z$ is Morita equivalent to $\mathcal O D$. Consequently, if the local lift selected from the diagonal Brauer complex is a balanced two-sided tilting complex under this identification, the local contribution to every $D$-label has one common sign. Propositions~\ref{prop:twelve-local-regular} and~\ref{prop:twelve-integral-local-pairs} identify this integral local lift with the one belonging to the global complex. Proposition~\ref{prop:twelve-common-local-sign} then gives its common normalization in the generalized decomposition maps.

\begin{lemma}\label{lem:twelve-zero-collision}
With $S_\theta$ as in Proposition~\ref{prop:twelve-orbit-separation}, suppose that for some $\varepsilon\in\{1,-1\}$ one has $S_\theta(x)=\varepsilon$ for every $1\ne x\in D$. Then $|D|=13$, $\varepsilon=-1$, and the orbit of $\theta$ consists of all nontrivial characters of $D$. Conversely, when $|D|=13$ these equalities hold.
\end{lemma}
\begin{proof}
Put $f=S_\theta-\varepsilon 1_D$, viewed as a class function on $D$. It is supported at the identity. Its coefficient at the trivial character is $-\varepsilon$, so the coefficient at every linear character is also $-\varepsilon$. The Fourier coefficients of a function supported at the identity are all equal. Outside the orbit of $\theta$ and the trivial character, that coefficient is zero. Thus there can be no such character outside the orbit, and the orbit has $|D|-1$ elements. Its size is $12$, whence $|D|=13$. On the orbit, comparison of coefficients gives $1=-\varepsilon$. Conversely, the sum of all nontrivial linear characters of a finite abelian group takes value $-1$ at each nonidentity element.
\end{proof}

Combined with Proposition~\ref{prop:twelve-orbit-separation}, this shows that, for $|D|>13$, the coefficient vector on $D\setminus\{1\}$ distinguishes every nonzero orbit from every other nonzero orbit and from the zero-label vector, even allowing one overall sign. When $|D|=13$, Proposition~\ref{prop:twelve-zero-coset} supplies a separate ordinary-character discriminator. For the global-to-normalizer bijection, the following argument identifies the local maps of the integral complex with these coefficient vectors and determines their common normalization.

\begin{proposition}\label{prop:twelve-match-local-normalization}
Fix one of the four sources with $|D|>13$. Let $I$ be the source-model perfect isometry of Proposition~\ref{prop:twelve-bmm-decomposition}. Take an integral splendid lift $C$ of the one-step Rouquier complex of Proposition~\ref{prop:twelve-one-local-complex}, and let $J$ be its signed character bijection from the actual normalizer block to the global block. There is a sign $\delta$, independent of $\theta$, such that for every nontrivial $\theta\in\operatorname{Irr}(D)$,
\(J(\psi_\theta)=\delta\,I(\omega_\theta).\)
\end{proposition}
\begin{proof}
The integral complex exists by the cyclic-defect construction of \cite[Section 7 and Theorem 1.10]{KessarLinckelmann}. Here the ordinary construction is used before adding any outer action. For each nontrivial $Q\leq D$, Proposition~\ref{prop:twelve-local-regular} identifies its local bimodule with $kLc_\lambda$, using the same maximal Brauer pair on both sides. The unique integral permutation lift is $\mathcal O Lc_\lambda$. Thus the local character map for $J$ uses this source block, rather than a separately chosen conjugate. Proposition~\ref{prop:twelve-common-local-sign} gives constant signs $\delta_x$ for this map and $\varepsilon_x$ for $I$. Their ratio is the fixed sign $\delta$.

Both $I$ and $J$ are perfect isometries, so $I^{-1}J$ is a signed bijection between irreducible characters of the normalizer block and of the source model $A=D\rtimes C_{12}$. The irreducible characters of $A$ are the twelve inflated characters of $A/D$ and the induced characters $\omega_\eta$ indexed by the nontrivial orbits on $\operatorname{Irr}(D)$. The generalized decomposition coefficients of $J(\psi_\theta)$ at $x$ are $\delta_x S_\theta(x)$, whereas those of $I(\omega_\eta)$ are $\varepsilon_x S_\eta(x)$. Inflated characters of $A/D$ have coefficient $1$ at every $x\in D$ before applying the local map for $I$.

Dividing by $\varepsilon_x$ therefore says that the coefficient vector of $I^{-1}J(\psi_\theta)$ is $\delta S_\theta$ on $D\setminus\{1\}$. Lemma~\ref{lem:twelve-zero-collision} excludes every signed inflated character because $|D|>13$. Proposition~\ref{prop:twelve-orbit-separation} then forces the nontrivial orbit to be that of $\theta$ and fixes the sign to be $\delta$.
\end{proof}

The comparison uses the actual source block and the common degree of the local complex. The restriction $|D|>13$ occurs only in excluding a collision with an inflated character. The boundary case has a different character-orbit structure.

\begin{proposition}\label{prop:twelve-thirteen-twist}
Let $|D|=13$, and let $\Omega_C$ be the unsigned character
bijection of the integral one-step complex for one of the four
source blocks. Every character on both sides is $13$-rational.
On an ordinary inertia layer $X\unlhd Y$ with $Y/X$ a
$13$-group, each pair of $\Omega_C$ has unique $13$-rational
extensions on $Y$ and $N_Y(D)$. These extensions have equal mixed
comparison functions and lie in corresponding covering blocks,
compatibly with all intermediate layers and quotient coefficients.
\end{proposition}
\begin{proof}
Here $D\cong C_{13}$ and $M/L\cong C_{12}$ acts transitively
on $\Irr(D)\setminus\{1_D\}$.
The local block consists of twelve extensions of $\beta_1$
and the single induced character $\psi_*$.
Each extension of $\beta_1$ kills $D$. It extends first on
$M/D$, whose quotient over $L/D$ is cyclic of order $12$.
All these extensions have degree $\lambda(1)$ and defect zero
on $M/D$, because
$|M/D|_{13}=|{}^3D_4(q)|_{13}=\lambda(1)_{13}$.
A defect-zero character vanishes on $13$-singular elements.
On $13$-regular elements its values are sums of roots of unity
of order prime to $13$. Thus these twelve characters are
$13$-rational.

The character $\psi_*$ vanishes outside $L$.
For $hz\in L={}^3D_4(q)\times Z$ its value is
$\lambda(h)\sum_{1\ne\theta\in\Irr(D)}\theta(z_{13})$.
The sum is $12$ when $z_{13}=1$ and $-1$ otherwise.
The source $\lambda$ has defect zero on the first factor,
so this value also belongs to the field generated by
$13'$-roots of unity. Hence $\psi_*$ is $13$-rational.

The complex of Proposition~\ref{prop:initial-common-field}
is defined over the unramified coefficient ring $W(k_0)$.
After passage to a full cyclotomic splitting field, every
coefficient automorphism fixing all $13'$-roots acts trivially
on that ring. Scalar extension therefore makes its ordinary
character map equivariant under all these automorphisms.
All local characters are fixed, so all their global images
are fixed as well. This proves global $13$-rationality without
identifying a distinguished exceptional vertex or imposing a
new twisting condition on the perfect isometry.

An invariant $13$-rational character has a unique
$13$-rational extension over a $13$-group quotient.
Use \cite[Theorem 4.3]{IsaacsPRationalExtension}, as in
\cite[Lemma 5.4]{KoshitaniSpathCyclicDefect}.
Apply this to the two characters in the fixed pair of $\Omega_C$.
A mixed transport sends a $13$-rational extension to a
$13$-rational extension of the transported base character.
Uniqueness consequently makes these choices equivariant.
On a stabilizer both comparison functions are one.
Restriction to an intermediate layer is irreducible, still
$13$-rational, and therefore its unique canonical extension.

A stable block has a unique cover in a $13$-group extension.
For $X\leq V\leq Y$, the local group is $N_V(D)$,
and Harris--Kn\"orr correspondence at the same $D$ identifies
that unique local cover with the unique global cover.
Gallagher's theorem describes all upper characters by quotient
lines. These have $13$-power order and do not change the blocks.
Thus all paired quotient twists satisfy block induction at every
intermediate layer. The base bijection remains $\Omega_C$.
\end{proof}

\begin{proposition}\label{prop:twelve-bmm-global-label}
Choose the source-model isometry $I$ of Proposition~\ref{prop:twelve-bmm-decomposition} and the usual sign convention in the definition of $\chi_t$ in Proposition~\ref{prop:twelve-nonzero-global}. There is a sign $\kappa$, depending only on these choices and the source $\lambda$, such that
\(I(\omega_{\theta_t})=\kappa\,\chi_t
 \;(1\ne t\in D^*).\)
\end{proposition}
\begin{proof}
For nontrivial $\theta_t$, Proposition~\ref{prop:twelve-cyclic-inertia} gives a trivial stabilizer in the relative group $W=M/L$. In the defining formula for the source-model isometry in \cite[Theorem 5.15]{BroueMalleMichel}, the corresponding intermediate reductive group is $\mathbf L$. Equivalently, the dual parameter has centralizer $\mathbf L^*$ by Proposition~\ref{prop:twelve-centralizer}. The only relative-group character in this term is the trivial character, and its image under the source isometry for $\mathbf L$ is $\lambda$ up to the fixed normalization sign. The formula therefore sends $\operatorname{Ind}_D^{D\rtimes W}\theta_t$ to a fixed sign times $R_{\mathbf L}^{\mathbf G}(\lambda\otimes\theta_t)$. Comparing with the sign convention defining $\chi_t$ gives the displayed equality, with a sign independent of $t$.
\end{proof}

In particular, the orbit-sum coefficients in Proposition~\ref{prop:twelve-bmm-decomposition} apply directly to the previously defined global characters $\chi_t$, up to the one fixed source normalization. Together with Proposition~\ref{prop:twelve-match-local-normalization}, this identifies the nonzero pairs for the integral one-step complex when $|D|>13$. At $|D|=13$, Proposition~\ref{prop:twelve-thirteen-twist} supplies the canonical outer-$13$ extensions for every pair of the same complex, without a separate nonzero-label identification.

\begin{proposition}\label{prop:twelve-one-local-complex}
Let $b=B_\lambda$ and $c=b_\lambda$ be one of the four pairs above. Over a splitting field $k$ of characteristic $\ell$, let $C=[N\to U]$ be the initial Rouquier complex between $kXb$ and $kMc$, where $N$ is projective as a $k(X\times M)$-module and $U$ is the diagonal-vertex direct summand of $bkXc$. For every nontrivial $Q\leq D$, the restrictions of $\operatorname{Br}_{\Delta Q}(C)$ and $\operatorname{Br}_{\Delta D}(C)$ to $L\times L$ are isomorphic as complexes. Both are concentrated in the degree of $U$.
\end{proposition}
\begin{proof}
A projective $k(X\times M)$-module has zero Brauer quotient at every nontrivial $\ell$-subgroup, so the Brauer quotient of $N$ vanishes at both diagonal subgroups.

Regard $kX$ as a permutation $k(X\times M)$-module in the usual bimodule way. The basis elements fixed by $\Delta Q$ are precisely the elements of $C_X(Q)$, and those fixed by $\Delta D$ are the elements of $C_X(D)$. Both sets are $L$ by Proposition~\ref{prop:twelve-one-step}. The fixed-point basis description of Brauer quotients therefore identifies both quotients of $kX$ with $kL$. This identification is natural for $k(X\times M)$-endomorphisms. The coefficient of a common fixed basis element in the image of another is the same on both sides. In particular, it commutes with the idempotents cutting out $bkXc$ and its summand $U$. The two Brauer quotients of $U$ are consequently identified as $k(L\times L)$-modules. With the projective term absent, this gives the asserted isomorphism of complexes.
\end{proof}

The identification comes from the same ambient bimodule and summand projection at every nontrivial subgroup. Its integral lift determines the ordinary local signs, as follows.

\begin{proposition}\label{prop:twelve-common-local-sign}
Let $C$ be an integral splendid lift of the complex in Proposition~\ref{prop:twelve-one-local-complex}. Its local isotypy uses the diagonal source pair $(D,c_\lambda)$ on both sides, and its local signs $\delta_x$ are independent of $1\ne x\in D$. With the fixed source normalization in \cite[Theorem 5.15]{BroueMalleMichel}, the signs $\varepsilon_x$ there are also independent of $x$.
\end{proposition}
\begin{proof}
The local character maps of a splendid Rickard equivalence are obtained from the Brauer constructions of its associated $\ell$-permutation equivalence, see \cite{BrelandMiller}. Proposition~\ref{prop:twelve-one-local-complex} identifies the relevant local complexes for all nontrivial subgroups, using the same summand projection and the same degree. Proposition~\ref{prop:twelve-local-regular} identifies this bimodule, including its two block cuts, with $kLc_\lambda$. In particular, the pair $(D,c_\lambda)$ is obtained from the complex itself. Its unique integral permutation lift is the regular lattice $\mathcal O Lc_\lambda$, by \cite[Theorem 1.10]{KessarLinckelmann}. The induced map on the rank-one Brauer character group is consequently the identity with the sign of the degree of $U$. That degree is the same for every $x$, proving that $\delta_x$ is constant.

For the source-model isometry, the local map in \cite[Theorem 5.15]{BroueMalleMichel} is the source isometry for the connected centralizer of $x$. Here that centralizer is the same Levi $\mathbf L$ for every $1\ne x\in D$, and the relative stabilizer at $x$ is trivial. The fixed source normalization thus gives the same rank-one local map at each such $x$, so $\varepsilon_x$ is constant as well.
\end{proof}

The source pair and the common local sign are therefore determined by the integral complex. Proposition~\ref{prop:twelve-match-local-normalization} applies to its ordinary character bijection for $|D|>13$. The boundary $|D|=13$ uses Proposition~\ref{prop:twelve-thirteen-twist}. The present argument concerns the local character maps of the fixed complex.

\begin{proposition}\label{prop:twelve-local-regular}
In Proposition~\ref{prop:twelve-one-local-complex}, the common $k(L\times L)$-bimodule is isomorphic to the regular bimodule $kLc_\lambda$. In particular the diagonal source pair is $(D,c_\lambda)$ on both sides, and the local map on the unique irreducible Brauer character of $c_\lambda$ is the identity, up to the degree convention for the complex.
\end{proposition}
\begin{proof}
The maximal Brauer pair $(D,c_\lambda)$ is fixed by $M=N_X(D)$ by Proposition~\ref{prop:twelve-inertial-quotient}. The formula for the Brauer image of a block as the sum of the normalizer orbit of its maximal-pair block therefore gives
\(\operatorname{Br}_D(b)=c_\lambda
 \;\text{and}\;
 \operatorname{Br}_D(c)=c_\lambda\)
in $kC_X(D)=kC_M(D)=kL$. The diagonal Brauer quotient of the permutation bimodule $kX$ is $kL$, so
\(\operatorname{Br}_{\Delta D}(bkXc)\cong c_\lambda kL c_\lambda=kLc_\lambda\)
as a bimodule for $kL$ on both sides.

In the initial cyclic-defect construction, $U$ is the unique nonprojective indecomposable summand of $bkXc$. The other summands are projective \cite[Section 7]{KessarLinckelmann}. Their Brauer quotients vanish at $\Delta D$. Hence $\operatorname{Br}_{\Delta D}(U)\cong kLc_\lambda$. Proposition~\ref{prop:twelve-one-local-complex} gives the same bimodule for every nontrivial subgroup of $D$, and the projective term of the complex contributes zero. The regular bimodule induces the identity on the local Brauer character group, a shift of the complex contributes its usual overall sign.
\end{proof}

This identifies the modular local source pair and its normalization for the one-step complex. Proposition~\ref{prop:twelve-integral-local-pairs} identifies the ordinary isotypy of this integral lift. The lift is the one constructed over the common ring in Proposition~\ref{prop:initial-common-field}, so it retains the diagonal and coefficient actions of that complex.

\begin{proposition}\label{prop:twelve-integral-local-pairs}
Let $\mathcal O$ be a sufficiently large complete modular ring, and let $C$ be an integral splendid lift of the one-step Rouquier complex in Proposition~\ref{prop:twelve-one-local-complex}. Use its associated local isotypy and the source-model isometry $I$ with fixed normalizations. Then, for $|D|>13$, the ordinary character bijection $J$ induced by $C$ satisfies
\(J(\psi_{\theta_t})=\epsilon\,\chi_t
 \;(1\ne t\in D^*)\)
for a sign $\epsilon$ independent of $t$.
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:twelve-local-regular}, the local modular bimodule at every nontrivial diagonal subgroup is the regular bimodule $kLc_\lambda$ in the degree of the target term. The $\mathcal O(L\times L)$-lattice $\mathcal O Lc_\lambda$ is an $\ell$-permutation lift of this bimodule. Such lifts are unique up to isomorphism, see the proof of \cite[Theorem 1.10]{KessarLinckelmann}. Hence the local ordinary isotypy obtained from the lift is the identity map on the source block, with the common sign arising from the degree of the complex. It follows from Proposition~\ref{prop:twelve-common-local-sign} that the ratio of the local signs for $J$ and $I$ is constant.

Proposition~\ref{prop:twelve-match-local-normalization} now gives $J(\psi_{\theta_t})=\delta I(\omega_{\theta_t})$. Proposition~\ref{prop:twelve-bmm-global-label} identifies the latter with a fixed sign times $\chi_t$, proving the formula.
\end{proof}

The statement identifies the ordinary nonzero-label pairs when $|D|>13$. Proposition~\ref{prop:twelve-thirteen-twist} supplies the outer-$\ell$ extensions at $|D|=13$, and Lemma~\ref{lem:twelve-diagonal-upper-blocks} gives the ordinary $\ell'$-layers for the constructed diagonal complex. Combining the layers uses the same base bijection and the mixed normalization of Lemma~\ref{lem:sylow-mixed-correction}, transports of nontrivial block orbits must retain the specified source corners.
\section{The case of the prime seven}\label{sec:E8-seven}
\begin{lemma}
Let $q\equiv\xi\pmod7$, $\xi\in\{1,-1\}$, and put $n=(q-\xi)_7$. In the split or unitary determinant-one diagonal model below, the torus subgroup $A$ is isomorphic to $C_n^8$. The permutation matrix $u$ of the first seven coordinates has determinant one, order seven and normalizes $A$.
\end{lemma}
\begin{proof}
We record the common local model for the period $e=1$ or $2$ at
$\ell=7$. Let $\xi\in\{1,-1\}$, suppose $q\equiv\xi\pmod7$, and put
$n=(q-\xi)_7=7^a$. In the split case use the determinant-one diagonal
torus of $\mathrm{SL}_9(q)$. In the negative case use the corresponding
diagonal torus of $\mathrm{SU}_9(q)$. Its Sylow $7$-subgroup is
\(A=\{(z_1,\ldots,z_9)\in(C_n)^9\mid \ z_1\cdots z_9=1\}
   \cong C_n^8 .\)
Let $u$ be the permutation matrix for the cycle $(1\,2\,3\,4\,5\,6\,7)$.
It has determinant $1$, order $7$, and normalizes $A$ in either form.
\end{proof}

\begin{lemma}\label{lem:e8-seven-cycle}
The group $D=A\rtimes\langle u\rangle$ has order $7n^8$, and
\(D\cong (C_n\wr C_7)\times C_n .\)
The subgroup $A$ is the unique abelian subgroup of $D$ of maximal
order, and in particular is characteristic in $D$.
\end{lemma}
\begin{proof}
The first seven coordinates and the eighth coordinate are independent.
The ninth is determined by the product-one relation. The cycle
permutes the first seven coordinates and fixes the eighth, giving the
displayed semidirect product and order. Its fixed-point group on $A$
has order $n^2$. The first seven coordinates are equal, and the eighth
is arbitrary.

Let $V\leq D$ be abelian and not contained in $A$. Its image in
$D/A$ has order $7$. Choose $v\in V$ mapping to a generator of that
quotient. Conjugation by $v$ on $A$ is conjugation by a nontrivial
power of $u$, so $V\cap A\leq C_A(u)$ and
\(|V|\leq7|C_A(u)|=7n^2<n^8=|A|.\)
Any abelian subgroup contained in $A$ and of order $|A|$ is $A$
itself. This proves uniqueness and characteristicity.
\end{proof}

\begin{lemma}\label{lem:e8-seven-actual-torus}
For $q\equiv\xi\pmod7$, the preceding seven-cycle model embeds
in $X=E_8(q)$. Its subgroup $A$ is $T_7$, where
$T=\mathbf T^F$ is the maximal torus with scalar mark $\xi$.
Moreover, $C_X(A)=T$, $N_X(T)/T\cong W(E_8)$,
and $D=A\rtimes\langle u\rangle$ is a Sylow $7$-subgroup of $X$.
\end{lemma}
\begin{proof}
Use the full-rank $A_8$ root subsystem in the $E_8$ lattice.
Its root lattice has index $3$, so the associated central
isogeny from $\mathrm{SL}_9$ has kernel of order dividing $3$.
Both scalar marks preserve this subsystem. The split mark gives
the split $A_8$ form. The negative mark acts on its roots by
opposition and gives the unitary form, equivalently, after an
inner change of its $A_8$ pinning, it is the graph-field
Frobenius defining $\mathrm{SU}_9(q)$.
These are rational subgroup constructions inside the scalar-marked
$E_8$ group, which is isomorphic to $E_8(q)$ by Lang's theorem.
The isogeny kernel and its finite-point cokernel have three-power
order. Hence the torus map induces an isomorphism on its
$7$-primary part, without asserting surjectivity on all finite
points. The determinant-one seven-cycle matrix is fixed in the
split and unitary models, has actual order $7$, and descends
injectively. Thus the constructed $A,u,D$ occur in $X$.

On the character lattice of $\mathbf T$, the scalar Frobenius
has $F-1=q-\xi$ up to a unit sign. Consequently
$T_7\cong C_n^8$, and the index-three lattice change identifies
it with the displayed $A$.
Every $E_8$ root is primitive in this lattice. Divisibility by
$7$ would contradict its squared length $2$ in the integral
$E_8$ form. Its restriction to $A[7]$ is therefore nontrivial.
It follows from the root description of torus centralizers that
$C_{\mathbf G}(A)^\circ=\mathbf T$.
An element of any component of $C_{\mathbf G}(A)$ normalizes
this identity component. Its Weyl image fixes $A[7]$ pointwise
and is congruent to $I$ modulo $7$ on the lattice.
The principal congruence kernel in $\mathrm{GL}_8(\mathbb Z_7)$
has no nontrivial finite-order element. Indeed a nonidentity
$I+7^rB$ retains valuation $r$ under prime-to-$7$ powers and
has valuation $r+1$ after taking its seventh power, so no
finite power can be $I$.
The Weyl image is therefore trivial. Hence
$C_{\mathbf G}(A)=\mathbf T$ and $C_X(A)=T$.

Since the scalar mark is central in $W(E_8)$, Frobenius acts
trivially on that Weyl group. Lang's theorem for the connected
torus makes the rational normalizer map surjective, with kernel
$T$. Thus $N_X(T)/T\cong W(E_8)$.
Finally \eqref{eq:e8-valuation} gives $|X|_7=7n^8$,
which equals $|D|$ by Lemma~\ref{lem:e8-seven-cycle}.
Therefore $D$ is a Sylow subgroup.
\end{proof}

\begin{proposition}\label{prop:e8-seven-normalizer}
Let $A,T,u,D$ be the actual groups in
Lemma~\ref{lem:e8-seven-actual-torus}, write
$\mathsf W=N_X(T)/T\cong W(E_8)$, and put
$Q=\langle uT\rangle$.
Then $|Q|=7$ and
\(1\longrightarrow A\,C_{T_{7'}}(u)\longrightarrow
 N_X(D)\longrightarrow N_{\mathsf W}(Q)\longrightarrow1 .\)
Here $T_{7'}$ is the Hall $7'$-subgroup of $T$, and the action of $u$
on it is conjugation.
\end{proposition}
\begin{proof}
The seven-cycle permutes the first seven torus coordinates
nontrivially, so its Weyl image has order $7$.
Lemma~\ref{lem:e8-seven-cycle} makes $A$ characteristic in $D$,
and Lemma~\ref{lem:e8-seven-actual-torus} gives $C_X(A)=T$.
Thus $N_X(D)$ normalizes $T$. The image of $D$ in $\mathsf W$ is
$Q$, hence the image of $N_X(D)$ is contained in
$N_{\mathsf W}(Q)$.

For the kernel, write $t=t_7t_{7'}\in T=A\times T_{7'}$.
It normalizes $D$ exactly when $tut^{-1}u^{-1}\in A$. Its $7'$-part
is $t_{7'}u(t_{7'})^{-1}$, and so this condition is equivalent to
$t_{7'}\in C_{T_{7'}}(u)$. Thus the kernel is the group displayed.

For surjectivity, take $w\in N_{\mathsf W}(Q)$ and a lift
$g\in N_X(T)$. The preimage $T\langle u\rangle$ of $Q$ is normalized
by $g$. The group $D=A\langle u\rangle$ is a Sylow $7$-subgroup of
$T\langle u\rangle$, as is $gDg^{-1}$. Sylow conjugacy in
$T\langle u\rangle$ gives an element $h$ of that group such that
$hgD(hg)^{-1}=D$. The image of $h$ in $\mathsf W$ lies in $Q$.
Because $D\leq N_X(D)$ already maps onto $Q$, adjusting by an
element of $D$ gives a normalizing lift of the original $w$.
\end{proof}

The rational subsystem and the torus centralizer have thus been
identified for both scalar marks. The exact normalizer has Weyl
image $N_{\mathsf W}(Q)$ and retains the finite toral kernel
$A C_{T_{7'}}(u)$. The source-character constructions below use
this actual endpoint and its specified central fibres.
\section{The case of isolated blocks}\label{sec:E8-isolated}
The unipotent parameter $s=1$ and the nontrivial isolated parameters
are not covered by Lemma~\ref{lem:e8-one-levi}. We retain the actual
source and block labels in each construction below. A comparison
within a union of Jordan series is not used by itself to identify an
individual block or its local correspondent.

\begin{lemma}\label{lem:e8-isolated-five-proper-attachment}
Let $X=E_8(q)$, $5\nmid q$, and $e=e_5(q)\in\{1,2\}$. If $s\ne1$ is an isolated semisimple $5'$-element and $1\ne t\in C_{X^*}(s)^F$ is a five-element, then $C_{X^*}(st)$ lies in the proper $e$-split Levi $M^*$ constructed below. The signed irreducible Jordan-series correspondence $\chi=\pm R_M^X(\mu)$ from its dual $M$ preserves the block attachment and the chosen source label.
\end{lemma}
\begin{proof}
For the non-unipotent five-blocks we first record the common
reduction used in the source constructions. Let $p\ne5$,
$e=e_5(q)\in\{1,2\}$, and let $1\ne s\in X^{*F}$ be an isolated
semisimple $5'$-element. Put $H^*=C_{X^*}(s)$, and let
$1\ne t\in H^{*F}$ be a five-element. In this situation $5$ is
good for $H^*$, and the hypotheses used in the proof of
\cite[Corollary 4.12 and Section 4.6]{KessarMalleJordanDistribution}
hold. The same proof places the centralizer of $t$ in a proper
$e$-split Levi $Q^*$ of $H^*$, and then places it in the proper
$e$-split Levi
\(M^*=C_{X^*}\bigl(Z^\circ(Q^*)_e\bigr).\)
The containment is
\(C_{X^*}(st)=C_{H^*}(t)\leq Q^*\leq M^*<X^*.\)
The centre of the nontrivial isolated centralizer has no
five-torsion, so the nonidentity $t$ is noncentral in $H^*$.
The construction is applied to $C_{X^*}(st)$. It does not require
$C_{X^*}(t)$ itself to be a proper Levi. Neither $s=1$ nor $t=1$
is included in this reduction.

Let $M$ be dual to $M^*$. Its simple components have type $A$,
$B$, $C$, $D$, $E_6$ or $E_7$, so $5$ is good for $M$.
The centre of the actual $E_8$ Levi is connected. The
full-centralizer containment gives a signed Jordan-series
correspondence. For $\chi\in\mathcal E(X,st)$ there is
$\mu\in\mathcal E(M^F,st)$ such that
\(\chi=\pm R_M^X(\mu).\)
This is an ordinary character correspondence and is not, by
itself, an equivalence of whole five-blocks.

For the block attachment, let $c$ be the five-block of $M^F$
containing $\mu$. The good-prime basic-set theorem used in
\cite[Lemma 8.5]{KessarMalleHeightZero} expresses the restriction
$d^1\mu$ to five-regular elements as an integral combination of
the $d^1\nu$ for $\nu$ in the $5'$-series of $c$. By
\cite[Theorem 3.2]{KessarMalleJordanDistribution}, their Lusztig
inductions are supported in a common block $B$ of $X$. Commutation
with $d^1$ then gives
\(d^1\chi=\pm R_M^X(d^1\mu),\)
which is supported in $B$. Since $d^1\chi(1)=\chi(1)\ne0$ and
the Brauer-character spaces of distinct blocks form a direct sum,
$\chi\in\operatorname{Irr}(B)$. The signed-irreducibility in the
displayed correspondence is used here. The same argument does not
assert block membership for each constituent of an arbitrary
virtual induction.

When the lower block is labelled by a source $(L,\lambda)$, the
same source is used to identify the target block. Transitivity gives
$R_M^X R_L^M(\lambda)=R_L^X(\lambda)$, and the indicated
five-prime source constituents fix the block $b_X(L,\lambda)$.
The source comparison in
\cite[Proposition 4.4]{KessarMalleJordanDistribution} supplies the
corresponding identification when passing back from the global
block. These block and source identifications do not themselves
construct the common field intertwiners or the mixed projective
comparison, those are retained in the individual constructions.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-five-d6-sources}
Let $X=E_8(q)$ with $q\equiv-1\pmod5$. The three $D_6$-source blocks with split neutral centralizers $A_7A_1$, $E_6A_2$ and $A_5A_2A_1$, in their respective order-$4$, order-$3$ and order-$6$ ranges, admit height-zero correspondences at $N_X(D)$. They retain the source $\phi_{321}$ and the quadratic line in the order-$6$ case, and satisfy the ordinary and mixed block relations for the same associated pair.
\end{proposition}
\begin{lemma}\label{lem:e8-five-D6-source-geometry}
Let $X=E_8(q)$ with $q\equiv-1\pmod5$ and $n=(q+1)_5$. The three source rows listed below have actual defect $D\cong C_n^2$, centralizer $C_X(D)=L$ of derived type $D_6$, and source inertia quotient $C_2^2$. Their source extensions retain $\phi_{321}$ and the order-six quadratic line. The root calculation identifies their nonzero-colour full centralizers and gives the stated global and local height-zero degree parts.
\end{lemma}
\begin{proof}
Let $X=E_8(q)$ with $q=p^f$, $p\ne5$, and $q\equiv-1\pmod5$. Put
$n=(q+1)_5$. The following three named sources use a common local
configuration, namely
\[
 \begin{array}{c|c|c}
 \text{order of }s&C_{X^*}(s)^F&\text{neutral source}\\ \hline
 4&A_7(q)A_1(q)\text{ split}&(A_5,\phi_{321})\\
 3&E_6(q)A_2(q)\text{ split}&(A_5,\phi_{321})\\
 6&A_5(q)A_2(q)A_1(q)\text{ split}&(A_5,\phi_{321})
             \text{ with }\kappa_u.
 \end{array}
\]
The respective rational forms and congruence conditions are those in
the source data. In particular the order-three row uses
$q\equiv1\pmod3$ and the order-four row uses $q\equiv1\pmod4$.
The order-six row is retained separately, with its actual quadratic
line $\kappa_u$.

For each named source, the specified Levi $L$ has derived type $D_6$
and a pure $\Phi_2^2$ central torus. The actual defect and
normalizer data are
\[
 D=Z(L)^F_5\cong C_n^2,\; C_X(D)=L,\;
 M=N_X(D),\; I=I_M(\lambda),\;
 I/L\cong C_2^2,\; M/L\cong W(B_2),\; \bigl(\lvert M\rvert/\lvert I\rvert\bigr)=2.
\]
The last index is the actual Fong family. Its coset interchanges the
two source roots and is not added to the fixed-source colour
stabilizer. The bad-prime Brauer-pair data attach a specified
block $B_\lambda$ to each source. The source labels are not merged by
appealing only to a Jordan twin union.

For the order-three and order-four sources, the specified character
is obtained from the actual $A_5$ Levi source $\epsilon_m\phi_{321}$
by ordinary full-centralizer induction, with $m=3$ or $4$. The
finite central isogeny and the graph element moving the source are
retained. For order six, write $s=ua$ for its commuting two- and
three-primary parts and use
\(\lambda_s=\kappa_u\lambda_a,\;
 \lambda_{s,I}=\widehat\kappa_u\lambda_{a,I}.\)
The chosen quadratic line $\widehat\kappa_u$ is a genuine real
extension in the actual normalizer. Its source and field returns
remain in the model. In particular the order-six source is not
assumed to kill the entire finite centre.

The source-degree and group-order formulas are
\(|L|_5=5n^8,\; \lambda(1)_5=5n^6,\;
 |X|_5=25n^8.\)
Thus the global and local height-zero degree parts are respectively
$25n^6$ and $5n^6$. These are block-height statements, neither side
is replaced by an ambient $5'$-degree domain.

We record the common root calculation behind the proper centralizers
used below. Realize the $D_6$ roots on the first six coordinates of
the $E_8$ lattice and put
\(\delta=e_7+e_8,\; \beta=e_7-e_8,\;
 t\longleftrightarrow (a\delta+b\beta)/m,\)
where $m$ is a power of $5$ and $(a,b)\ne(0,0)$ modulo $m$.
The roots supported on the first six coordinates vanish on $t$.
The remaining integral roots impose one of
$a=0$, $b=0$, $a+b=0$, or $a-b=0$. The half-roots impose
the first two conditions. Because $2$ is invertible modulo $m$,
these four conditions are pairwise disjoint on nonzero colours.
Their resulting derived root systems are
\[
 \begin{array}{c|c}
 \text{condition on }(a,b)&C_{X^*}(t)_{\mathrm{der}}\\ \hline
 a=0\text{ or }b=0&E_7\\
 a=b\text{ or }a=-b&D_7\\
 a,b,a+b,a-b\ne0&D_6 .
 \end{array}
\]
Here the last row means that all four displayed expressions are
nonzero modulo $m$. The negative Frobenius mark $n_\delta n_\beta$
gives the split $E_7$ form on an axis, the twisted $D_7$ form on a
diagonal and the split $D_6$ form off these lines. The respective
central tori have ranks one, one and two. In particular these are
centralizers of individual colours. The centralizer of the whole
$D$ remains $L$. The finite central-isogeny fibres in these
descriptions are retained.

The five-parts in this calculation are
\(|D_6(q)|_5=5n^6,\;
 |E_7(q)|_5=|{}^2D_7(q)|_5=5n^7.\)
After including the indicated central tori, each of the three
rank-eight centralizers has order with five-part $5n^8$.
For the common $A_5$ source, the hook multiset of $(3,2,1)$ is
$1^3 3^2 5$, giving
\(\phi_{321}(1)=q^4\Phi_2(q)^3\Phi_4(q)\Phi_6(q),
 \; \phi_{321}(1)_5=n^3.\)
The actual $A_5$ source Levi has order with five-part $n^3$.
The five-part of the induction index to $L$ is $5n^3$.
This accounts for $\lambda(1)_5=5n^6$ in all three rows, including
the order-six quadratic twist. The additional index from each
proper colour centralizer to $X$ has five-part $5$. These
degree calculations use the specified source and do not by
themselves identify a block or a character correspondence.
\end{proof}

\begin{lemma}\label{lem:e8-five-D6-zero-colour}
Retain the three sources and notation of Lemma~\ref{lem:e8-five-D6-source-geometry}. The local induction from $I_t$ preserves the full coefficient action on five-power colours. At zero colour the four global and local labels admit compatible ordinary field extensions. The even-inertia normalization uses the same actual return $\Phi^f=R^{-1}$ and a scalar in $\mu_4$.
\end{lemma}
\begin{proof}
Let $W_s=I/L\cong C_2^2$. For a fixed source, choose the canonical
five-primary colour line $\theta_t$ and a little-group label
$\eta\in\operatorname{Irr}((W_s)_t)$. The local model first uses the
specified genuine source extension on its inertia and then induces
from $I$ to $M$, retaining the index-two coset module. The nonzero-colour centralizer calculation below places the nonzero-colour full centralizers among the
specified proper $D_6$, $E_7$ and $\,{}^2D_7$ Levi forms. The
particular centralizer need not equal $L$. The corresponding global character is obtained from the same source and colour by signed full-centralizer induction. The fixed source slice and its maximal Brauer pair select $B_\lambda$. Induction keeps that source and pair throughout, so the other ambient-series blocks remain distinct.

The coefficient action is the full $\mathcal H_5$ action. An element
$\sigma\in\mathcal H_5$ acts on roots of order prime to five by a
five-power, but it may act on five-power roots by an arbitrary unit
$u_\sigma$. Hence the colour is transported as
$\theta_t^\sigma=\theta_{u_\sigma t}$. It is fixed only after the
appropriate joint stabilizer and restoring element are specified.
The unique five-primary extension in the coprime inertia model
is transported by the same rule. This convention is needed for the
whole-colour comparison below.

For each of the three sources the zero-colour slice has four
global and four local source labels. The global constituents lie in
the appropriate ordinary principal series. For the order-three row
the relevant $E_6$ labels are the specified $\phi_{64,4}$ and
$\phi_{64,13}$, not the $E_6$ cuspidal labels. The opposition and connected-centre Jordan transport give real base
characters on both sides. The fixed source labels determine the
zero-colour pairing $\Omega_0$.

If $f$ is odd, the ordinary field inertia is odd and the comparison uses the unique real relative extension. If $f$ is even,
$\operatorname{ord}_5(q)=2$ implies $f=2u$ with $u$ odd. The opposite-parabolic semilinear comparison gives rational genuine field
extensions for the global principal-series constituents and for the
adjoint $D_6$ source model. These are transported through the actual
normalizer map, equality of their value fields alone is not the
comparison.

On the local relative quotient the marked field lift retains
\(\Phi^f=R^{-1},\; R=n_\delta n_\beta,\)
with the actual central and Tits returns. For
$\eta\in\operatorname{Irr}(C_2^2)$ the selected value of its field
extension is $1$ when $\eta(R)=1$ and $i$ when $\eta(R)=-1$.
Since $f=2u$ with $u$ odd, both choices satisfy the displayed return
relation. The line lies in $\mu_4$, which the entire
$\mathcal H_5$ fixes. The same order-six quadratic source line is
included on both sides. Thus the zero-colour construction gives
the same genuine comparison for the fixed $\Omega_0$. The previously
even-field sign obstruction is trivial for these three
zero-colour slices.
\end{proof}

\begin{lemma}\label{lem:e8-five-D6-nonzero-labels}
Retain the source groups of Lemma~\ref{lem:e8-five-D6-source-geometry}. The nonzero-colour global fibres are aligned with the fixed $A_5$ source inside the actual centralizer and are controlled by $W_s=C_2^2$. The same relative labels give the local Clifford fibres, singleton fibres and axis fibres have the indicated degree distinction, and field--coefficient transport preserves that matching.
\end{lemma}
\begin{proof}
For the nonzero colours, the same three sources admit a common
description of the global fibres. Put $H=C_{X^*}(s)$ and let
$P_0=C_H(S_0)$ be the neutral two-split source Levi, where
$S_0=Z^\circ(P_0)_2$. Its derived group is $J$ of type $A_5$ and
the derived source character is $\rho_J=\phi_{321}$. The dual colour
group is $D^*=(S_0^F)_5\cong C_n^2$. The extra split central torus of
$P_0$ contributes no five-torsion. In the three rows the semisimple
factors of $C_H(J)^\circ$ are respectively
\(A_{1,\delta}A_{1,\beta},\;
 A_{1,\beta}A_{2,\delta},\;
 A_{2,\delta}A_{1,\beta},\)
with an additional split one-torus in the first row. The finite
central gluing and component factors have order prime to five. The
negative mark acts by inner twists on these factors. As
$|A_1(q)|_5=|A_2(q)|_5=n$, the subgroup $D^*$ is a Sylow
five-subgroup of $C_H(J)^F$. This is a statement about the centralizer
of the fixed derived source, not about a Sylow subgroup of $H^F$.

The block distribution and derived-source transport in
\cite[Theorem 1 and Propositions 3.6 and 4.1]{KessarMalleJordanDistribution}
apply to these $A_5$-source rows. In particular their source is not
one of the exceptional twin sources. Given a character of the
specified block, write its Jordan parameter as $(st,\nu)$. First
conjugate the derived source of $\nu$ to $(J,\rho_J)$. The colour
then lies in $C_H(J)^F$ and Sylow conjugacy in that centralizer moves
it into $D^*$ without changing the derived source. Once $t\in D^*$,
the source-uniqueness argument conjugates the source inside
$H_t=C_H(t)$ to $(P_0,\rho)$, because
$C_{H_t}(S_0)=C_H(S_0)=P_0$. Conversely the same block distribution
sends each such source fibre to the designated block $B_\lambda$.
Thus these steps give the fibres of that particular block, rather
than merely an equality of the sizes of two unions of series.

The actual normalizer identifies
$N_H(P_0,\rho)^F/P_0^F$ with $W_s=C_2^2$. The representatives
$n_\delta,n_\beta$ independently invert the two coordinates of
$D^*$. If two aligned representatives yield the same global
character, source uniqueness first corrects their conjugacy inside
the appropriate $H_t$. The remaining conjugator lies in
$N_H(P_0,\rho)^F$. Thus the representatives differ by $W_s$.
Moreover
\(N_{H_t}(P_0,\rho)^F/P_0^F=(W_s)_t.\)
For $t\ne0$ the stabilizer is either trivial or $C_2$. The local
character with label $(t,\eta)$ is constructed on the same source
inertia by
\(\psi(t,\eta)=\operatorname{Ind}_{I_t}^{M}
       \bigl(\lambda_I|_{I_t}\,\theta_t^+\,\eta\bigr),
 \; \eta\in\operatorname{Irr}((W_s)_t),\)
where $\theta_t^+$ is the specified five-primary extension. This
formula retains $\bigl(\lvert M\rvert/\lvert I\rvert\bigr)=2$ and the actual Fong orbit.

For a singleton fibre there is only one possible label. On an axis
the two global characters are distinguished by degree. With
$t=(a,b)$ in the $\delta,\beta$ coordinates, the derived factors and
the ratios of the larger degree to the smaller are
\[
\begin{array}{c|c|c|c|c}
 C_{X^*}(s)^F & a=0,\ b\ne0 & \text{ratio}
                & b=0,\ a\ne0 & \text{ratio}\\ \hline
 A_7A_1 & A_7 & q^7 & A_5A_1 & q\\
 E_6A_2 & A_5A_2 & q^3 & E_6 & q^9\\
 A_5A_2A_1 & A_5A_2 & q^3 & A_5A_1 & q
\end{array}
\]
The type-$A$ ratios follow from the $q$-hook formula for a
staircase two-core $(r,r-1,\ldots,1)$. The two weight-one labels are
transpose partitions, their hook multisets agree, and the difference
of their $q$-exponents is $2r+1$. The $E_6$ ratio follows from the
two $\phi_{64,4}$ and $\phi_{64,13}$ degree formulas in
\cite[Section 13.9]{CarterFiniteLie}. Pair the smaller degree with
$1_{(W_s)_t}$ and the larger with its sign character. Since $W_s$ is
abelian, changing the source representative does not change either
label.

The fixed-source opposition representative used when the semisimple
source is inverted fixes the colour plane and commutes with the two
axis actions. Field and coefficient transport therefore carry each
fibre to the corresponding fibre, with the actual five-primary
power $u_\sigma$ retained. The neutral type-$A$ labels and the two
specified $E_6$ labels are rational, and degree ordering is preserved.
On the local side $\lambda_I$ is the specified rational source model,
$\theta_t^+$ transports by uniqueness, and the $C_2$ labels are
rational. The resulting map is consequently well defined and
equivariant for the field and full $\mathcal H_5$ actions, using the
Galois--Jordan transport in \cite[Theorem 5.1]{SrinivasanVinrootGalois}.
\end{proof}

\begin{lemma}\label{lem:e8-five-D6-nonzero-inertia}
For a nonzero-colour pair from Lemma~\ref{lem:e8-five-D6-nonzero-labels}, the ordinary field inertia is odd. The full coefficient stabilizer is determined by the same independent coordinate inversions on both sides. The aligned real source models therefore give a common relative extension and the stated ordinary intermediate-block relation for the original pair.
\end{lemma}
\begin{proof}
For nonzero $t=(t_1,t_2)$, the ordinary field action on the fixed
source coordinates is by $p$-power and $W_s$ acts by independent
inversions. If a field power fixes the local label, it must satisfy
\(p^k t=w(t)\;\text{for some }w\in C_2^2.\)
When $f$ is even, $\operatorname{ord}_5(p)=4$. A nonzero coordinate
then forces $k$ to be even, so the corresponding ordinary field
inertia is odd. For odd $f$ this is immediate. This argument applies
to the fixed-source inertia, without using the Fong coset that moves
the source.

The aligned source models and inversion give real characters on both
sides. More precisely, if the order of $t$ is $5^a$, the full
coefficient stabilizer is determined by $u_\sigma t=w(t)$ for
$w\in C_2^2$. Looking at a coordinate of order $5^a$ gives
$u_\sigma\equiv\pm1\pmod{5^a}$, and either sign is realized by a
simultaneous sign change. Thus the two characters in the pair have
the common field
\(K_t=\mathbb Q(\zeta_{5^a}+\zeta_{5^a}^{-1}).\)
The nonzero-colour map constructed above has matching odd ordinary
field inertia. The unique real extensions in
\cite[Lemma 3.1]{Feitdraft} retain
$K_t$. For a joint field--Galois stabilizer use the same relative
extension of $\chi\boxtimes\psi^\vee$. Its uniqueness gives the
common factor and mixed comparison via
\cite[Corollaries 2.5 and 2.8]{GMdraft}. A Galois element in such a
joint stabilizer need not fix $K_t$ by itself.
The toral-defect centralizer calculation reduces the prime-to-$\ell$ trace tests to the matched source layer. Apply \cite[Lemmas 1.3 and 1.10]{ChenReduction} to these equal normalized traces and the same associated pair to obtain all ordinary intermediate-group and coefficient relations. The zero-colour map and the nonzero fibres together give the
specified three blockwise correspondences, with the same source root and the normalized trace identity just used.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:e8-isolated-five-d6-sources}.
Use the three source rows, their actual groups and the root calculation of Lemma~\ref{lem:e8-five-D6-source-geometry}.

Lemma~\ref{lem:e8-five-D6-zero-colour} gives the local induction and the zero-colour comparisons.

Lemma~\ref{lem:e8-five-D6-nonzero-labels} supplies the fixed-source matching on nonzero colours.

Lemma~\ref{lem:e8-five-D6-nonzero-inertia} gives its relative extension and block comparison. Together with the zero-colour construction this proves the assertion for all three sources.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-five-small-derived-sources}
Let $q\equiv-1\pmod5$. For the seven source rows of derived type $D_4$ or $D_4A_1$ and the three product-$A_1$ source rows specified below, the source-labelled height-zero correspondence has compatible global and local ordinary extensions and mixed comparison functions. The associated pair preserves the actual central fibres and returns, and satisfies the ordinary intermediate-block relations at its defect normalizer.
\end{proposition}
\begin{lemma}\label{lem:e8-small-source-fibres}
Let $q\equiv-1\pmod5$ and $n=(q+1)_5$. For the seven source rows in the table below, put $H^*=C_{X^*}(s)$ and let $(P_0,\rho)$ be the indicated neutral source. Then $D^*=(Z^\circ(P_0)_2^F)_5$ is Sylow in $C_{H^*}(J)^F$, where $J=[P_0,P_0]$. The source fibres are parametrized by $t\in D^*$ and their relative labels under the actual source normalizer. The corresponding local characters are the indicated inductions from $I_t$.
\end{lemma}
\begin{proof}
The nonprincipal sources with derived type $D_4$ or $D_4A_1$
have a second common fixed-source construction. Continue with
$q\equiv-1\pmod5$, $n=(q+1)_5$, and take the actual rational
form and semisimple parameter indicated in each row, namely
\[
\begin{array}{c|c|c|c}
 H^*&\text{source}&J&|C_{H^*}(J)^F|_5\\ \hline
 D_8&\kappa_2\nu_2&D_4&n^4\\
 E_7A_1&\kappa_2\nu_2&D_4&n^4\\
 {}^2D_5\,{}^2A_3&\kappa_4\nu_2&D_4&n^4\\
 {}^2E_6\,{}^2A_2&\kappa_3\nu_2&D_4&n^4\\
 E_6A_2&\lambda_4&A_2&n^4\\
 A_8&\lambda_4\otimes\lambda_1&A_2&n^3\\
 A_5A_2A_1&\widehat\kappa_u\lambda_4&A_2&n^4
\end{array}
\]
Here $H^*=C_{X^*}(s)$, $J$ is the derived neutral source, and
the type-$A_2$ source is $\phi_{21}$. The finite central gluing is
part of the actual group in each row. In particular the entries in
the last column concern the centralizer of $J$, not the order of
the whole group $H^{*F}$. The negative rational forms use their
respective congruence conditions modulo $4$ and $3$. The split and
involution rows retain their specified parameter conditions.

Let $P_0$ be the neutral two-split source Levi in $H^*$, let
$\rho$ be its specified source character, and put
$S_0=Z^\circ(P_0)_2$ and $D^*=(S_0^F)_5$. The centralizer
factors, in the order of the table, are
\(D_4,\; A_1^4,\; \Phi_2\,{}^2A_3,\;
 \Phi_2^2\,{}^2A_2,\; E_6,\; A_5\Phi_1,\; A_5A_1.\)
For the $A_5\Phi_1$ row the extra split torus has trivial five-part.
The displayed five-parts show that $D^*$ is a Sylow five-subgroup
of $C_{H^*}(J)^F$. This retains the prime-to-five central-isogeny
fibres and does not assert that $D^*$ is Sylow in $H^{*F}$.

The block distribution and source transport of
\cite[Theorem 1 and Propositions 3.6 and 4.1]{KessarMalleJordanDistribution}
are applied to the specified source block $B_\lambda$.
First align the derived source with $(J,\rho|_J)$. A five-element
in the corresponding Jordan parameter centralizes $J$, so Sylow
conjugacy inside $C_{H^*}(J)^F$ moves it into $D^*$ without changing
that derived source. The source can then be aligned inside
$C_{H^*}(t)$ with $(P_0,\rho)$. For the stated $D_4$ and $A_2$
source labels the twin-source exception is not used to merge blocks.
Thus the relevant fibres are
\(\mathcal E\bigl(C_{H^*}(t)^F,(P_0,\rho)\bigr),
 \; t\in D^*,\)
with the actual source-normalizer action retained. If two aligned
representatives describe the same character, source uniqueness
corrects their difference inside the appropriate centralizer. The
remaining action is by the fixed-source normalizer.

Write $D=Z(L)^F_5$, $M=N_X(D)$ and $I=I_M(\lambda)$ for the
corresponding actual local groups. The identification
$I/L\cong N_{H^*}(P_0,\rho)^F/P_0^F=W_s$ identifies the actions
on the dual colour tori, not merely the orders of the two quotients.
With $I_t$ the inertia group of the colour, the local label is
\(\psi_{t,\eta}=
 \operatorname{Ind}_{I_t}^{M}
 \bigl(\lambda_I|_{I_t}\,\theta_t^+\,\eta\bigr),
 \; \eta\in\operatorname{Irr}((W_s)_t).\)
The genuine source extension $\lambda_I$, the five-primary
extension $\theta_t^+$ and the actual induction retain the
central and Fong returns. In these rows the relative groups are
five-prime reflection groups. The averaging construction for
colour stabilizers and the unique five-primary line is given below
in the unipotent $D_4$ model. The source uses the same relative
label on the global fibre and the local Clifford fibre, with the
geometric transport and its stabilizer action kept.
\end{proof}

\begin{lemma}\label{lem:e8-small-source-joint-extensions}
For the source rows of Lemma~\ref{lem:e8-small-source-fibres}, the characters $\kappa_m\nu_2$ and $\lambda_4$ have joint source-normalizer and field models retaining their finite central and field returns. For $\kappa_3\nu_2$ and $\kappa_4\nu_2$, a coefficient action $(\epsilon_\sigma,u_\sigma)$ restores the colour to $\epsilon_\sigma u_\sigma t$. For the rational $\lambda_4$ models it restores the colour to $u_\sigma t$.
\end{lemma}
\begin{proof}
We specify the source extension for the rows $\kappa_m\nu_2$,
$m=2,3,4$. Let $K$ be the actual connected maximal-rank subgroup
dual to $H^*$ in the self-dual $E_8$ root datum, containing $L$.
The central dual parameter $s$ defines a genuine linear character
$\kappa_s$ of $K^F$ whose restriction to $L$ is the indicated
$\kappa_m$. Pull the rational full-graph model of $\nu_2$ back
through the actual normalizer action, and denote it by $\nu_M$.
The specified inertia and extension are
\(I=I_M(\kappa_m\nu_2)=N_{K^F}(L),\;
 \lambda_I=(\kappa_s|_I)(\nu_M|_I).\)
The equality of inertia groups uses the action on the central
semisimple parameter. Distinct parameters give disjoint series,
and the full diagram group fixes $\nu_2$. In particular, the
values of $\kappa_s$ on actual squares, commutators and central
fibres remain in $\lambda_I$. No Tits return is replaced by $1$
merely because its image in a quotient is trivial.

Let $N$ be the specified prime-field opposition lift, with $N^2=1$,
normalizing both $K$ and $L$. Its action inverts $s$ and gives
\(\kappa_s^N=\kappa_s^{-1},\;
 \lambda_I^N=\overline{\lambda_I}.\)
For the two unitary rows $m=3,4$, the parameter conditions give
$p\equiv-1\pmod m$ and odd $f$. If $\Phi$ is the actual field
operator, $h=N\Phi$ fixes the source line. With the negative mark
$R$ and the indicated longest lift $d_{D_4}$, the relations
are
\(N=Rd_{D_4},\;
 \Phi^f=\operatorname{Int}(R^{-1}),\;
 h^f=d_{D_4},\;
 \kappa_s(d_{D_4})=1.\)
Consequently the chosen value $1$ for the extension on $h$
respects the actual return. The character $\kappa_s$ is used on
$K^F$ and its source inertia. It is not a linear character of the
ambient $E_8(q)$.

For the $\lambda_4$ rows, choose the order-three parameter in the
simply connected dual $D_4$ lattice using
\[
 \alpha_1=e_1-e_2,\; \alpha_2=e_2-e_3,\;
 \alpha_3=e_3-e_4,\; \alpha_4=e_3+e_4,\;
 x=\frac{\alpha_1^\vee+\alpha_3^\vee+\alpha_4^\vee}{3}
   =\frac{(1,-1,2,0)}3.
\]
The class of $x$ has order three and is fixed by the full diagram
$S_3$. Its centralizer has roots
$\pm(e_1+e_2)$, $\pm(e_1+e_3)$ and $\pm(e_2-e_3)$, of type $A_2$.
For the indicated split rows the parameter is rational over
$\mathbb F_q$. The corresponding torus character $\theta$ is
therefore fixed by the pinned diagram group, and the selected
$\phi_{21}$ constituent of
$\operatorname{Ind}_B^{D_4(q)}(\theta)$ is the specified
$\lambda_4$, with
\(\lambda_4(1)=q\Phi_2(q)^4\Phi_4(q)^2\Phi_6(q).\)
On its isotypic component write $U\otimes E$, with the Hecke
algebra acting as $\operatorname{End}(E)$. The natural graph
operators preserve this same induced module. The field operator,
with the opposition correction in the inverse-parameter case,
commutes with those graph operators and with the Hecke algebra
in the model of \cite[Propositions 4.9 and 4.16]{Feitdraft}.
The specified rational graph extension and the induced field
operator consequently act together on $U$. Their actual field
return is retained when this model is pulled back to the
normalizer. For $\lambda_4\otimes\lambda_1$ the same construction
is applied to the noninterchanged $A_1$ factor, while the order-six
row retains its separate quadratic line $\widehat\kappa_u$.
Use these joint extensions in the even-inertia comparisons below. The uniform branches use the subfield permutation module, and the remaining $E_6$ zero-colour branch uses the opposite-parabolic construction on the same $D_4$ cusp.

For the $\kappa_3\nu_2$ and $\kappa_4\nu_2$ rows, the source
line itself can be inverted by a coefficient automorphism.
If its action on that line is $\epsilon_\sigma\in\{\pm1\}$ and
its action on five-power roots is $u_\sigma$, the restored colour
is $\epsilon_\sigma u_\sigma t$. The opposition element performing
the restoration also acts on the relative labels, and is retained
on both sides. In the rational $\lambda_4$ models the chosen source
restorer acts trivially on the centre and the colour is
$u_\sigma t$. The field and full $\mathcal H_5$ actions therefore
use the actual source transport. They are not obtained by assuming
that five-power roots are coefficient-fixed. The constructions below use these same source restorers in their associated representations. The normalized-trace comparison then gives the ordinary block relation for that pair.
\end{proof}

\begin{lemma}\label{lem:e8-small-source-D8-comparison}
For the $D_8$ involution row of Lemma~\ref{lem:e8-small-source-fibres}, let $t\ne0$ have even ordinary field inertia. Its little group is trivial, $W(B_2)$ or $W(A_1)^2$. The two $A_1$ labels must agree when the restorer exchanges them. The source extensions of Lemma~\ref{lem:e8-small-source-joint-extensions}, transported through the indicated $D_6$ models, retain the actual central line and field return and satisfy the normalized-trace comparison for the matched pair.
\end{lemma}
\begin{proof}
For the $D_8$ involution row, $W_s=W(B_4)$ acts by signed
permutations of four colour coordinates. Suppose that a nonzero
colour $t$ of order $5^a$ has even ordinary field inertia. An odd
field exponent then gives a unit $c$ and $w\in W(B_4)$ with
$wt=ct$. Because $W(B_4)$ is five-prime, the order of $c$ modulo
$5^a$ is prime to five. Its reduction modulo $5$ has order four.
Hence $c^2=-1$ modulo $5^a$.

Group the nonzero coordinate values into classes modulo sign.
Multiplication by $c$ pairs these classes, and paired classes have
the same multiplicity. If $z$ coordinates are zero and $m_j$ is
the multiplicity of each class in the $j$th pair, then
\(4=z+2\sum_j m_j,\;
 (W_s)_t\cong W(B_z)\times
   \prod_j\bigl(\mathfrak S_{m_j}\times\mathfrak S_{m_j}\bigr).\)
Thus the only nontrivial little groups arising with even inertia
are $B_2$ and $A_1\times A_1$. The remaining possibility is
trivial. In the $A_1\times A_1$ case the restorer exchanges the
two factors. A label has even inertia only if its two factor
labels agree. The odd-inertia pairs instead use the real relative
extension, and no separate colour enumeration is needed.

For the trivial little group the source calculation gives
$C_{X^*}(st)=L^*$, so the full-centralizer induction and the local
induction use the same source model. For $B_2$ the relevant
centralizer has derived type $D_6$. For $A_1^2$ its root system
has type $D_4A_1^2$ and its root completion is $D_6$. It is that
completion, rather than the smaller root subsystem by itself,
which supplies the proper Levi. The common lower source, its
actual central twist and field return are retained in the
comparison. In the $A_1^2$ case the equal labels allow the
restoring operator to act by tensor flip. The mixed comparison
uses the corresponding $D_6$ extension and the same central
line on both sides. The preceding stabilizer classification
alone does not establish it.

In the $B_2$ case there are two zero coordinates and one paired
nonzero class. The full derived centralizer is already the
$D_6$ root system generated by the source $D_4$ and the two zero
coordinates. On the dual lower Levi $K$, the source writes the
selected character as
\(\beta=\kappa_{st}\rho,\)
where $\rho$ is in the two-Harish--Chandra series of the
$D_4$ source $\nu_2$ for the adjoint split $D_6$, and
$\kappa_{st}$ is the genuine central-dual line. The global model
uses a joint graph--field extension of $\rho$ with values in
$\mathbb Q(i)$. Its field restriction is the extension supplied
by the ordinary toral or $D_4$-cuspidal support in
\cite[Lemma 4.11 and Corollary 4.13]{Feitdraft}. The graph restriction uses the rational graph extension in the same ordinary support. Multiplication by a field-quotient line
aligns these restrictions without changing the graph restriction.
The resulting joint graph--field representation is the model used on both sides of the comparison.

On the local adjoint $D_6$ model take the source $D_4$ on the
first four coordinates, and let $\gamma_j$ exchange the $j$th
hyperbolic pair. With
\(R_0=\gamma_5\gamma_6,\; v=\gamma_4\gamma_6,\)
the specified prime-field isometries commute and have square
one, $\gamma_6$ realizes the $D_6$ graph action, while
$\gamma_4=v\gamma_6$ fixes the centre and acts as a source graph
automorphism. In the $B_2$ relative quotient, $\gamma_4$ acts
trivially and $R_0$ maps to its central $-I$. For a relative
label $\eta$, choose the field scalar $\beta_\eta\in\mu_4$ so that
\(\beta_\eta^f=\frac{\eta(R_0)}{\eta(1)}\in\{\pm1\}.\)
Together with the joint $\nu_2$ model this gives the specified
local graph--field model over $\mathbb Q(i)$ and preserves the
actual $R_0$ return. On the global and local sides the central
line $\kappa_{st}$ is compared using the same section, as in
\cite[Lemma 7.7]{GMdraft}. It is not discarded when the unipotent
factors are compared.

In the $A_1^2$ case use a signed representative
$t=(a,a,ca,ca)$ with $c^2=-1$ on the cyclic group generated by
$a$. The two extra simple directions are
\(a_1=e_5-e_6,\; b_1=e_7-e_8.\)
The source $D_4$ and these two $A_1$ factors have $28$ roots,
and the relevant half-root family adds $32$. Their root
completion has type $D_6$. Its centre plane is spanned by
$e_5+e_6$ and $e_7+e_8$, and the five-primary colour centralizes
the completion.

The involution is kept in the actual derived group. In the
$E_8$ lattice model its toral class is represented by
$e_8$. Put
\[
 u=\tfrac12(1,1,1,-1,1,-1,1,1),\;
 v=e_8-u=\tfrac12(-1,-1,-1,1,-1,1,-1,1).
\]
The vector $u$ lies in the $E_8$ lattice, while $v$ lies in the
six-dimensional span of the $D_6$ completion. Thus $e_8$ and $v$
represent the same toral point, $2v$ lies in the $D_6$ lattice
and $v$ does not. The actual derived point $s_0$ has order two
and centralizer of type $D_4A_1^2$. The lower character is written
\(\beta=\kappa_t\tau,\;
 \tau\in\mathcal E(D_{6,\mathrm{ad}}(q),s_0),\)
with the same five-primary line $\kappa_t$ as on the local side.
The extension of $\tau$ used here is the field--graph model in
\cite[Lemma 7.281]{GMdraft}.

Choose the specified prime-field signed rotation $w$ that exchanges
the two coordinate pairs, has $w^2=-I$, and is trivial on the
source $D_4$. It exchanges the two equal $A_1$ labels, so its
action on their tensor product is the factor flip. If
$h=wF_0$ and $f_0$ is the order of its ordinary inertia quotient,
the return is
\(h^{f_0}=n_w^{f_0}R^{-1}.\)
The Weyl image of this return is trivial, but the remaining Tits
two-return is evaluated by the actual quadratic source line.
The $\nu_2$ factor retains its own matrix return. The required
field scalars lie in $\mu_4$. These models use the same
central-twist section and are then transported by
full-centralizer and Clifford induction. The resulting coefficient
comparison is made on the original paired characters, including
the restoring action, before applying the normalized-trace criterion of \cite[Lemma 1.3]{ChenReduction}.
\end{proof}

\begin{lemma}\label{lem:e8-small-source-E7A1-comparison}
For the $E_7A_1$ involution row of Lemma~\ref{lem:e8-small-source-fibres}, the selected neutral labels are rational. With $W_s=W(C_3)\times W(A_1)$, a nonzero colour of even ordinary inertia has representative $(0,a,ca\mid 0)$ with $c^2=-1$ on $\langle a\rangle$ and little group $W(A_1)^2$. The zero-colour and nonzero-colour models retain the source line and give the ordinary intermediate-block relation for the same matched pair.
\end{lemma}
\begin{proof}
For the involution source with $H^*=E_7A_1$, the fixed-source
relative group is $W_s=W(C_3)\times W(A_1)$, and $q$ is odd.
The four $A_1$ factors in the centralizer of the derived source
have five-part $n$ each. Thus the same Sylow transport applies to
this seventh row. Its local source is the quadratic line
$\kappa_s|_I$ times the rational $\nu_2$ model above. Both the
finite central fibres and the field return remain in the
construction.

The rationality of the neutral labels in the $E_7$ factor is
read from their source and degrees. The two-split $D_4$ source
series has character-degree five-part $5n^4$. In the generic
$E_7$ degree formulas the possible nonrational families have
five-parts $5n^7$, $5n^6$ and $1$, respectively. These are the
principal $512$ family, the family from the cubic $E_6$ cusps,
and the $E_7$ cuspidal pair. They are therefore outside this
source series. For a noncentral colour in the $E_7$ factor,
the neutral centralizer is a proper Levi. Its classical factors
have rational unipotent labels, and the same source restriction
excludes the cubic cusps in any $E_6$ factor. The extra $A_1$
factor has rational unipotent labels. These degree and field calculations apply to the selected source-labelled pairing, rather
than an assertion that all $E_7$ unipotent characters are rational.

When the ordinary field inertia is odd, the real relative-extension
construction applies to the matched source fibres. For even $f$,
write $f=2u$ with $u$ odd. At zero colour, the remaining ordinary
cuspidal supports in the $E_7$ factor are toral or the ordinary
$D_4$ cusp $\nu_1$, distinct from the two-cuspidal source $\nu_2$.
The specified field models have values in $\mathbb Q(i)$. The
actual rank-one induction of \cite[Lemma 12.4]{Feitdraft} gives two
constituents of degrees in the ratio $q$, each with multiplicity
one. Consequently the field operator preserves each constituent.
On the local side $\kappa_s(R)=\pm1$ is retained, and a scalar
$b\in\mu_4$ with $b^f=\kappa_s(R)^{-1}$ extends that line through
the marked field return. The $\nu_2$ graph--field model and the
relative-label model use the same return. These extensions are fixed by $\mathcal H_5$. Their source root and actual field return are the same on both sides, so the toral normalized-trace comparison and \cite[Lemmas 1.3 and 1.10]{ChenReduction} give the block relation on this pair.

For nonzero colour with even ordinary inertia, write its
$W(C_3)\times W(A_1)$ coordinates as $(x_1,x_2,x_3\mid y)$.
An odd field exponent acts on a maximal-order nonzero coordinate
by a unit $c$ of order four. The restoring signed permutation
therefore forces $y=0$ and, up to the stated signed action,
\[
 t=(0,a,ca\mid 0),\; c^2=-1
 \;\text{on the cyclic group generated by }a,\;
 (W_s)_t\cong A_1\times A_1.
\]
The two zero-coordinate factors are centralized by the restoring
quarter-rotation, so no equality of their two labels is imposed.
In the $D_4\perp D_4$ frame the source $D_4$ and these
two $A_1$ factors have $28$ roots. The compatible half-root family
adds $32$, giving the root completion $D_6$. The five-primary
colour remains central in that proper Levi, whose derived finite
form is split $D_6(q)$ with negative centre of rank two.

The involution is retained as an actual derived element of that
$D_6$ with centralizer $D_4A_1^2$. The source applies the
field--graph extension in \cite[Lemma 7.281]{GMdraft} to the
corresponding lower series. If $\kappa_t$ is the actual central
five-primary line of the lower group, its restriction to $I_t$
is the same $\theta_t^+$ used in the original local character,
by uniqueness of the five-primary extension over the five-prime
inertia quotient. Thus the local transport uses
\(\operatorname{Ind}_{M\cap K}^{M}
 \operatorname{Ind}_{I_t}^{M\cap K}
 =\operatorname{Ind}_{I_t}^{M},\)
where $K$ is the specified lower Levi and the inclusions in this
formula are the actual ones. Tensor the relative models of \cite[Lemma 7.281]{GMdraft} with this same central line on the same section. Its factor and comparison occur identically at both endpoints. The displayed induction transitivity returns the original local character, and the normalized-trace criterion gives its ordinary block relation.
\end{proof}

\begin{lemma}\label{lem:e8-small-source-A8-comparison}
For the split $A_8$ row of Lemma~\ref{lem:e8-small-source-fibres}, with source $\lambda_4\otimes\lambda_1$ and relative group $W(B_3)$, the selected global characters are real and uniform. In nonzero even inertia the little group is $W(A_1)$ and the connected centralizer has derived type $A_4$. The subfield permutation model and the residual local model give compatible ordinary extensions, retaining the nonlinear source matrices, and satisfy the intermediate-block relations.
\end{lemma}
\begin{proof}
For the split $A_8$ parameter of order three, take the source
$\lambda=\lambda_4\otimes\lambda_1$ and $W_s=W(B_3)$. The
connected neutral centralizers in $A_8$ have type-$A$ derived
factors. Their unipotent labels are uniform, and the corresponding
selected global characters are uniform under Jordan and
Deligne--Lusztig transport. Opposition sends the parameter to its
inverse and preserves those labels, giving real characters on
this source fibre.

Suppose first that a nonzero colour has even ordinary field
inertia. The signed-coordinate argument used above now gives
$3=z+2\sum_jm_j$, hence $z=1$ and $\sum_jm_j=1$. Thus, up to
the fixed-source signed action,
\(t=(0,a,ca),\; c^2=-1
 \;\text{on }\langle a\rangle,\;
 (W_s)_t\cong A_1.\)
On the actual $\operatorname{SL}_9$ cover of the dual $A_8$,
the five-primary eigenvalue exponents may be taken as
\((0,0,0,x_1,-x_1,x_2,-x_2,x_3,-x_3).\)
The initial three entries belong to the fixed $A_2$ core. The
remaining split central torus has no five-part, and the
three-primary central kernel does not change these parameters.
For the displayed colour, the zero eigenspace has dimension five
and the other four eigenvalues are distinct. The connected
centralizer has derived root system $A_4$, with split finite form
$A_4(q)$. In the $E_8$ lattice this $A_4$ is already its
root completion. The possible rank-four simply-laced enlargement
$D_4$ is excluded by the incompatible determinant ratio
$5/4$. Thus the full centralizer itself is the proper Levi used
for the global transport.

The even-inertia global extension is obtained from the actual
subfield permutation module, not from equality of value fields.
Let $j$ be the field involution and let
$\chi^j=\overline\chi=\chi$ be one of the real uniform characters
in this fibre. The subfield multiplicity-one result used in
\cite[Proposition 7.274]{GMdraft} gives
\(\left[\operatorname{Ind}_{X^j}^{X}(1),\chi\right]=1.\)
Pure field automorphisms preserve $X^j$, so the rational
permutation module on $X/X^j$ carries their natural action. Its
$\chi$-isotypic part supplies the ordinary inertia extension,
and coefficient conjugation commutes with the same field
permutations. The original use of this construction retains
the joint field--Galois restorer and the actual inner return.
It does not impose a five-prime degree condition on $\chi$.

For the local model put $L_0=O^5(L)$. In this source,
\(L=D\times L_0,\; E=M/L_0,\; E/D\cong W(B_3).\)
The subgroup $L_0$ is not assumed to be a five-prime group.
The nonlinear source is first kept in its genuine rational
normalizer--field model $\Lambda$, including its matrices on
actual returns. Only the residual toral and relative action is
passed to $E$.

The marked field operator $\Phi$ acts on $D$ by $p$-power and
trivially on $E/D$. When $f$ is even, $p-1$ is a unit on $D$.
Since $W(B_3)$ contains $-I$ and acts faithfully, its complements
in $E$ form a free transitive $D$-torsor. The affine field action
on this torsor therefore has a unique fixed complement $W'$.
It follows that
\(E=D\rtimes W',\; [\Phi,W']=1,\; R=w_0'
 \;\text{in }E,\)
where $w_0'$ is the lift of the central $-I$. The final equality
is in the residual quotient. The action of the actual element
$R$ on the source matrix factor remains part of $\Lambda$.

For the nonzero colour above, choose an odd field exponent $k$
generating its even inertia and write $r=f/k$. Let $w\in W'$ be
the quarter-rotation on the two nonzero axes and put
$h=w\Phi^k$. It centralizes the zero-axis little group
$W_t=\langle z\rangle\cong A_1$, and the marked return in $E$ is
\(h^r=z.\)
Extend the colour line by $\widehat\theta_t(h)=1$. The relation
is compatible since the colour line is trivial on $z$. For
$\eta\in\operatorname{Irr}(W_t)$ choose $\alpha\in\mu_4$ with
$\alpha^r=\eta(z)$ and put $\widehat\eta(h)=\alpha$. Tensoring
these factors with $\Lambda$ and applying the actual Clifford
induction gives the local inertia model without erasing the
source matrix.

For the coefficient direction acting by $c$ on the five-primary
roots, $w$ is the stated restorer and commutes with $h$. It also
fixes the zero-axis label. For the direction fixing the
five-primary roots and acting by Frobenius five on prime-to-five
roots, the chosen rational source model and the $\mu_4$ scalars
are fixed. These are the two admissible directions used in the
original even-inertia comparison. The remaining odd layer uses
the real relative extension. At zero colour, the local labels
instead use a $\mu_4$-root of their central $-I$ scalar. The common normalized-trace identity applies to this source-labelled pairing and its actual local induction. Hence \cite[Lemmas 1.3 and 1.10]{ChenReduction} give the intermediate-block relations without changing the pairing.
\end{proof}

\begin{lemma}\label{lem:e8-small-source-E6A2-nonzero}
For the split $E_6A_2$ row of Lemma~\ref{lem:e8-small-source-fibres}, take $t\ne0$ of even ordinary inertia. Then $(W(F_4))_t$ is trivial or $W(B_2)$, and the corresponding centralizer has derived type $A_2$ or $A_3A_2$. Using the source model of Lemma~\ref{lem:e8-small-source-joint-extensions} and the subfield construction of Lemma~\ref{lem:e8-small-source-A8-comparison}, the matched extensions satisfy the block relations for all intermediate coefficients.
\end{lemma}
\begin{proof}
For the split $E_6A_2$ parameter of order three, the source is
$\lambda_4$ and the fixed-source relative group is $W(F_4)$.
Let $t\ne0$ and suppose its ordinary inertia has even order.
Write $H=(W_s)_t$. An odd field power and a restoring element
$w\in W(F_4)$ satisfy $wt=ct$, where $c$ has order four on the
maximal-order colour coordinate. Since multiplication by $c$
does not change the stabilizer, $w$ normalizes $H$. Averaging a
five-local lift of $t$ over $H$ places it in the fixed space
$V^H$. If this space were one-dimensional, the finite rational
action of $w$ on it would be multiplication by $1$ or $-1$,
contrary to the order-four action on the colour. Hence
\(\dim V^H\geq2,\; \operatorname{rank}H\leq2.\)
The stabilizer is parabolic by the coprime-reflection argument.
If $H=A_2$, its normalizer acts on the fixed plane through the
dihedral automorphism group of an $A_2$ root system, which has no
element of order four. If $H=A_1^2$, its two perpendicular
restricted root directions have different lengths, so the
normalizer preserves them separately and again has no order-four
action on the fixed plane. If $H=A_1$, the perpendicular root
system is $B_3$ or $C_3$. The three-dimensional signed-coordinate
argument forces an additional zero direction. The two
perpendicular fixed roots complete to a $B_2$ subsystem, contradicting
$H=A_1$. Thus
\[
 (W_s)_t=1\;\text{or}\; (W_s)_t=W(B_2)
 \;(t\ne0,\ \text{even ordinary inertia}).
\]

In the negative maximal two-torus of the $E_6$ factor, a long
restricted $F_4$ root unfolds to one $E_6$ root and a short one
to two. For trivial $H$ the $E_6$ centralizer is a torus. For
$H=B_2$, the four long and four short restricted roots unfold
to twelve roots of type $A_3$. The negative mark gives the split
finite form $A_3(q)$. The external $A_2$ factor carrying the
source $\phi_{21}$ remains. Consequently the respective derived
factors of $C_{X^*}(st)$ are $A_2$ and $A_3A_2$. Their relevant
neutral characters are uniform, and opposition gives the real
global characters to which the preceding subfield
multiplicity-one construction applies.

The rational source model $\Lambda$ and the field-stable
complement construction above are used on the local side, now
with $W'=W(F_4)$. In the regular case the relative label is
trivial. In the $B_2$ case a length-preserving automorphism of
the little root system is inner, so a corrector in $H$ may be
chosen to make the restoring element $w$ centralize $H$ while
still sending $t$ to $ct$. Put $h=w\Phi^k$ and $r=f/k$. In the
residual quotient,
\(h^r=w^r(w_0')^{-1}\in H\cap C_{W'}(H)=Z(H).\)
For $\eta\in\operatorname{Irr}(H)$ its action is a scalar
$\epsilon_\eta\in\{\pm1\}$. Choose $\alpha\in\mu_4$ with
$\alpha^r=\epsilon_\eta$, take the colour-line value on $h$
to be $1$, and let $h$ act on the $\eta$ model by $\alpha I$.
This retains the source matrices and the actual central return.
The restoring direction on five-power roots uses the same $w$.
The direction fixing those roots fixes the rational source and
the $\mu_4$ scalars. The relative operators use the same section and return on these models. The resulting mixed pair has equal normalized toral traces, and \cite[Lemmas 1.3 and 1.10]{ChenReduction} give its block relations for all intermediate coefficients.
\end{proof}

\begin{lemma}\label{lem:e8-small-source-E6A2-zero}
For the zero-colour fibre in the split $E_6A_2$ row of Lemma~\ref{lem:e8-small-source-fibres}, assume that $f$ is even. The ordinary $D_4$-cuspidal support has a $\mathbb Q(i)$-valued field extension obtained from commuting field and semilinear operators on opposite-parabolic models. Paired with the local source model of Lemma~\ref{lem:e8-small-source-joint-extensions}, it gives the same relative-quotient and normalized-trace comparison.
\end{lemma}
\begin{proof}
At zero colour and even $f$, the relevant ordinary supports are
toral or a $D_4$ ordinary cuspidal source
$\lambda'=\epsilon_3\nu_1$, with $|\epsilon_3|=3$. Here
$\nu_1$ is the ordinary cusp and is distinct from the
two-cuspidal $\nu_2$ used earlier. The field construction of
\cite[Lemma 4.11 and Corollary 4.13]{Feitdraft} supplies a
$\mathbb Q(i)$-valued extension of the $\nu_1$ factor. In the
actual $D_4\perp D_4$ frame, take the specified prime-field
opposition lift $n$ in the perpendicular factor. It has square
one, centralizes the source $D_4$, inverts $\epsilon_3$, and
sends the chosen parabolic to its opposite.

Let $\sigma$ fix $i$ and invert a primitive cube root. Use an
actual $\sigma$-semilinear intertwiner $X_\sigma$ for the same
extended $\nu_1$ factor. On the two opposite induced function
spaces define
\((\mathsf Jv)(g)=X_\sigma\bigl(v(n^{-1}gn)\bigr).\)
The inversions of $\epsilon_3$ by $n$ and $\sigma$ cancel, so
$\mathsf J$ exchanges the two spaces and satisfies
\(\mathsf J\Theta_+=\Theta_-\mathsf J,\;
 \mathsf J\Theta_-=\Theta_+\mathsf J,\;
 \mathsf J\Psi_h=\Psi_h\mathsf J.\)
The final relation uses the same source field extension, not
only rationality of its underlying character. If
$A=\Theta_+\Psi_h$ and $B=\Theta_+\mathsf J$, these equations
give $AB=BA$. The normalization in
\cite[Proposition 4.16]{Feitdraft} is rational because $q$ is a
square. Removing the same translation by $n$ gives commuting
field and semilinear operators on the chosen isotypic component.
Taking its trace, including its actual multiplicity, shows that
the specified global field extension is $\mathbb Q(i)$-valued.
No choice of a rational irreducible matrix realization is used.

The local zero-colour model uses $\Lambda$ and a rational
$W(F_4)$ label. Its marked central $-I$ scalar is matched by a
root in $\mu_4$. Both chosen extensions are fixed by
$\mathcal H_5$. The relative-quotient and trace steps apply to
these same extensions with their specified source and block
data.
\end{proof}

\begin{lemma}\label{lem:e8-small-source-order-six}
For the order-six $A_5A_2A_1$ row of Lemma~\ref{lem:e8-small-source-fibres}, the quadratic source line extends genuinely to the specified highest-root normalizer with value $1$ on its marked return. Tensoring this line with the cubic source model retains the actual inertia. For nonzero even inertia the little group is $W(A_1)^2$, and the same relative comparison gives all ordinary intermediate-block relations.
\end{lemma}
\begin{proof}
For the split order-six parameter, write $s=ua$, where $u$ and
$a$ are its commuting involutory and cubic parts. Here
$q\equiv1\pmod6$, the neutral group has type $A_5A_2A_1$, and
the specified $D_4$ source is
\(\lambda_s=\kappa_u\lambda_4,\;
 W_s=W(C_3)\times W(A_1).\)
The quadratic line is constructed on the actual highest-root
Levi. If $\beta$ is the highest root, take
$u=\beta^\vee(-1)$ and let $H=C_X(\beta^\vee(\mathbb G_m))$.
Its derived group is the simply connected $E_7$ factor. The
dual central involution $u$ defines a genuine quadratic
character $\kappa_u$ of $H^F$, trivial on $[H,H]^F$.
In particular $\kappa_u(u)=1$, even though $\kappa_u$ need not
be trivial on the whole finite centre or on its diagonal
cosets.

Let $n_\beta$ be the chosen prime-field representative on the
external rank-one factor. The actual relations are
\(n_\beta^2=u,\;
 \widehat\kappa_u|_{H^F}=\kappa_u,\;
 \widehat\kappa_u(n_\beta)=1.\)
The conjugation relation holds because $n_\beta$ acts by
inversion on the relevant abelian quotient and $\kappa_u$ is
quadratic. The square relation holds because $\kappa_u(u)=1$.
Thus $\widehat\kappa_u$ is a genuine real character of the
specified rank-one normalizer. The marked field actor fixes
this line, and the return $\Phi^f=n_\beta^{-1}$ has value
$1$ on it. This conclusion uses the indicated highest-root
line and is not imposed on an arbitrary quadratic source.

If $I_a$ is the actual inertia of the cubic source and
$I_s=I_a\cap M_{\kappa_u}$, the source extension is
\(\lambda_{s,I_s}
   =\widehat\kappa_u|_{I_s}\,
      \lambda_{a,I_a}|_{I_s}.\)
The two primary parts of $s$ are powers of $s$, so the
inertia of the order-six source retains both. The equality is
on the actual finite group and keeps the finite central and
field returns. It is a local source twist. It does not assert
that an isolated block of $E_8(q)$ is obtained by tensoring
with a linear character of $E_8(q)$.

All derived factors of the neutral centralizers inside
$A_5A_2A_1$ are of type $A$. The selected global characters
are therefore handled by the same uniform-character and
opposition construction used for the split $A_8$ source.
Odd ordinary inertia uses the real relative extension. For
even inertia use the common rational source model
$\Lambda=\widehat\kappa_u\widehat\lambda_4$, the marked
field-stable complement in the residual local quotient, and
the subfield multiplicity-one model globally.

At zero colour the central $-I$ acts on each rational relative
label by a sign, a suitable scalar in $\mu_4$ satisfies the
marked field return. For a nonzero colour with even inertia,
write its coordinates as $(x_1,x_2,x_3\mid y)$. The signed action
and the order-four field scalar give
\(t=(0,b,cb\mid 0),\; c^2=-1\text{ on }\langle b\rangle,
 \; (W_s)_t\cong A_1^2.\)
The quarter-rotation affects the two nonzero coordinates and
centralizes the two zero-axis factors. If $z_1,z_2$ generate
those factors and $h$ is the marked restoring field element,
the residual return is $h^r=z_1z_2$. Its action in any
$\eta\in\operatorname{Irr}(A_1^2)$ is a sign, so the
corresponding field scalar is chosen in $\mu_4$. The colour
line, $\eta$, $\widehat\kappa_u$ and $\lambda_4$ are kept in
the same induced model. Clifford induction from $I_s$ to $M$
also keeps the actual source-family orbit. The relative comparison uses this common section and retains its source-family orbit. The normalized toral traces therefore belong to the same paired representations, \cite[Lemmas 1.3 and 1.10]{ChenReduction} give their intermediate-block relations.
\end{proof}

\begin{lemma}\label{lem:e8-product-A1-source-fibres}
Let $q\equiv-1\pmod5$. For the three product-$A_1$ source rows listed below, $D=Z(L)^F_5\cong C_n^r$, $|L|_5=n^8$ and $\lambda_a(1)_5=n^k$, where $r+k=8$ and $n=(q+1)_5$. The actual centralizers are $C_X(D)=L$ and $C_{X^*}(D^*)=L^*$. The neutral toral source and its normalizer action parametrize a single block, and the paired degree parts are $\chi(1)_5=25n^k$ and $\psi(1)_5=n^k$.
\end{lemma}
\begin{proof}
There are three further sources whose derived Levi is a product
of rank-one groups. With $n=(q+1)_5$, their actual data are
\[
 \begin{array}{c|c|c|c|c}
 C_{X^*}(s)&\operatorname{ord}(s)&r&k&W_s\\ \hline
 A_8&3&4&4&W(B_4)\\
 E_6A_2&3&5&3&W(F_4)\times W(A_1)\\
 A_5A_2A_1&6&5&3&W(C_3)\times W(A_1)^2
 \end{array}
\]
The first two rows have $q\equiv1\pmod3$ and the last has
$q\equiv1\pmod6$. In each row $r+k=8$. The derived root system
of $L$ is $A_1^k$, the connected centre is a pure
$\Phi_2^r$ torus, and the finite central-isogeny fibres are
retained. The source $\lambda_a$ is obtained from the tensor
product of $k$ copies of the order-three principal $A_1$
character $\lambda_1$, of degree $q+1$. In the order-six row
it is multiplied by the actual quadratic line
$\widehat\kappa_u$ constructed above. The five-parts are
\(D=Z(L)^F_5\cong C_n^r,\;
 |L|_5=n^8,\;
 \lambda_a(1)_5=n^k.\)

The source calculation of the centralizer uses the $E_8$
lattice $\Lambda$ and the $k$ orthogonal $A_1$ roots
$\alpha_i$. Let $\pi$ be orthogonal projection to their
perpendicular space. If an $E_8$ root $\gamma$ is trivial on
$D[5]$, its projected class is five-divisible, namely
$\pi\gamma=5\pi\delta$ for some $\delta\in\Lambda$. But
\(2\pi\delta=2\delta-\sum_i(\delta,\alpha_i)\alpha_i\in\Lambda,
 \; \|2\pi\gamma\|^2\leq8.\)
A nonzero element of $5\Lambda$ has squared norm at least
$50$, whereas $2\pi\gamma\in5\Lambda$. Thus $\pi\gamma=0$
and $\gamma$ is a root of the source Levi. A component centralizing $D[5]$ acts on the integral centre lattice by a finite-order matrix congruent to the identity modulo $5$. The principal congruence kernel in $\mathrm{GL}_r(\mathbb Z_5)$ is torsion-free, so that matrix is the identity. The pointwise stabilizer of the centre is its Levi centralizer, which adds no component. Consequently the
actual centralizers are
\(C_X(D)=L,\; C_{X^*}(D^*)=L^*.\)
This uses the pure negative torus, for which the rational
five-torsion contains the full algebraic centre's
five-torsion.

Let $H^*=C_{X^*}(s)$, and let $P_0=C_{L^*}(s)$ be the neutral
source torus. The signed degree products in the three rows give
\[
 |A_8(q)|_5=n^4,\;
 |E_6(q)A_2(q)|_5=n^5,\;
 |A_5(q)A_2(q)A_1(q)|_5=n^5.
\]
The relevant central gluing has order prime to five. Hence
$D^*$ is a Sylow five-subgroup of $H^{*F}$ and
\(C_{H^*}(D^*)=P_0,\; N_{H^*}(D^*)=N_{H^*}(P_0).\)
For a Jordan parameter $(st,\nu)$, first conjugate its
five-part into $D^*$. If two resulting representatives are
conjugate in $H^{*F}$, their two copies of $D^*$ are Sylow
five-subgroups of the centralizer of the resulting colour.
Conjugating once inside that centralizer aligns the copies,
so the remaining transport is by the actual normalizer of
$D^*$. This supplies the source-normalizer action on the
fibres, including the transport of $\nu$.

The neutral source is the toral pair $(P_0,1)$, not a claim
that the primal Levi $L$ is a torus. The good-prime
source and block distribution of
\cite[Theorem 1 and Propositions 3.6 and 4.1]{KessarMalleJordanDistribution}
is used on $H^*$ to attach these fibres to the specified
single block. The source-normalizer identification and its
geometric label transport are retained in the local Clifford
pairing. The selected neutral labels are rational. If an
$E_6$ factor remains, its two nonrational cubic cusps are not
in this toral two-series. The other required neutral factors
are classical or of type $A$. The degree parts on a
height-zero pair are
\(\chi(1)_5=25n^k,\; \psi(1)_5=n^k.\)
In particular, the global character is not replaced by a
five-prime-degree character.
\end{proof}

\begin{lemma}\label{lem:e8-product-A1-source-comparison}
For the three rows of Lemma~\ref{lem:e8-product-A1-source-fibres}, the tensor model of the $A_1$ source characters extends through the actual normalizer and field action. Together with the marked relative operators and the global models of Lemmas~\ref{lem:e8-small-source-A8-comparison} and~\ref{lem:e8-small-source-E6A2-zero}, it gives equal mixed comparisons and all ordinary block relations for the original paired representations.
\end{lemma}
\begin{proof}
For the common finite source model, take the genuine rational
field extension of each $\lambda_1$ and let permutations of
the $k$ factors act on the tensor product. The trace of a
mixed permutation is a product of character values along its
cycles, so this is a rational character model. Pulling it
back through the actual normalizer--field action retains the
derived-centre, diagonal and field-return matrices. In the
order-six row tensor it with the specified
$\widehat\kappa_u$. If its inertia is smaller than $M$, the
Clifford induction from that inertia to $M$ is kept.

For even ordinary inertia, the field-stable complement and
quarter-rotation constructions above apply on the residual
quotient after the nonlinear source has been retained. In the
$A_8$ row the little groups are $1$, $B_2$ or $A_1^2$, and
the last case requires equal labels when the restorer exchanges
the two factors. In the order-six row the colour has one zero
axis and one paired orbit in the three-dimensional factor and
two zero external axes. The little group is $A_1^3$, and the
marked return is the product of its three zero-axis
involutions. In the $E_6A_2$ row the external coordinate is
zero and the little group is $A_1$ or $B_2\times A_1$.
In each case the relevant central return has scalar $\pm1$
on the relative label, and the extension takes an
appropriate root in $\mu_4$.

The even-inertia global construction uses the subfield
permutation module when the selected character is uniform.
For zero colour in the $E_6A_2$ row, the ordinary support can
also involve the $D_4$ cusp $\nu_1$. There the preceding
opposite-parabolic semilinear construction is used instead.
The local source, the primary colour line and the relative
label are compared using the same actual return on both
coefficient directions. The local relative operators use the same $\mu_4$ correction and source return, and the opposite-parabolic global model has the matching coefficient comparison. Apply the normalized-trace criterion and block Butterfly construction to this pair to obtain every ordinary block and coefficient relation.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:e8-isolated-five-small-derived-sources}.
Lemma~\ref{lem:e8-small-source-fibres} gives the seven source fibres, their actual normalizer action and the local Clifford labels.

Use the joint source models and actual coefficient restorers from Lemma~\ref{lem:e8-small-source-joint-extensions}.

Lemma~\ref{lem:e8-small-source-D8-comparison} treats the nonzero even-inertia colours in the $D_8$ row. The odd-inertia colours use its real relative extensions.

Lemma~\ref{lem:e8-small-source-E7A1-comparison} gives the zero-colour and nonzero-colour comparisons for the $E_7A_1$ row.

The split $A_8$ row follows from Lemma~\ref{lem:e8-small-source-A8-comparison}.

Lemma~\ref{lem:e8-small-source-E6A2-nonzero} treats the nonzero even-inertia colours in the split $E_6A_2$ row.

Lemma~\ref{lem:e8-small-source-E6A2-zero} treats its zero-colour ordinary cuspidal support.

Lemma~\ref{lem:e8-small-source-order-six} proves the assertion for the order-six row, including its quadratic line and source-family orbit.

The remaining three product-$A_1$ rows have the source fibres and actual endpoints established in Lemma~\ref{lem:e8-product-A1-source-fibres}.

Lemma~\ref{lem:e8-product-A1-source-comparison} gives their mixed and ordinary block relations. These constructions cover all the source rows in the statement and preserve their common central fibres.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-five-negative-toral-heads}
Let $X=E_8(q)$ with $q\equiv-1\pmod5$. The seven nonprincipal toral heads with neutral types $D_8$, $E_7A_1$, ${}^2A_8$, ${}^2A_7A_1$, ${}^2D_5{}^2A_3$, ${}^2E_6{}^2A_2$ and ${}^2A_5{}^2A_2A_1$, with their actual existence conditions, admit the height-zero comparison through the negative torus normalizer. The construction retains the root of the defect group $P$ and has the ordinary intermediate-block and full mixed relations.
\end{proposition}
\begin{lemma}\label{lem:e8-negative-toral-defect-root}
Let $X=E_8(q)$ with $q\equiv-1\pmod5$ and consider one of the seven nonprincipal toral heads of Proposition~\ref{prop:e8-isolated-five-negative-toral-heads}. For the negative scalar torus $T$, put $A=T_5$ and choose the actual Coxeter lift $Q=C_5$ described below. Then $A$ is characteristic in the defect group $P=A\rtimes Q$. The negative-torus normalizers retain the actual Glauberman root, and the quotients $E_s=N_{W_s}(Q)/Q$ have two-group abelianization.
\end{lemma}
\begin{proof}
Keep $q\equiv-1\pmod5$, $n=(q+1)_5$, and let $T$ be a negative
scalar torus of $X=E_8(q)$ with $A=T_5\cong C_n^8$. The following
construction concerns the seven nonprincipal toral sources
whose neutral rational types are
\(D_8,\ E_7A_1,\ {}^2A_8,\ {}^2A_7A_1,\
 {}^2D_5{}^2A_3,\ {}^2E_6{}^2A_2,\
 {}^2A_5{}^2A_2A_1.\)
Their parameter orders are $2,2,3,4,4,3,6$, respectively, with the
specified negative rational-form conditions. The source Weyl group
$W_s$ in each case has five-part exactly $5$. This list does not
include the principal source, whose Weyl Sylow five-subgroup has
order $25$.

Choose a Coxeter subgroup $Q=C_5$ in the $A_4$ subsystem of
$W_s$. In the prime-field Tits group choose an order-five lift.
The negative representative $N$ has square one, a correction
$u\in T[2]$ gives the actual representative $\nu=Nu$ centralizing
the chosen $Q$ and still satisfying $\nu^2=1$. Thus with
$F=\operatorname{Int}(\nu)F_p^f$ the source defect is
\(P=A\rtimes Q,\; |P|=5n^8,\; |X|_5=25n^8.\)
The actual field operator satisfies
$\Phi^f=\operatorname{Int}(\nu^{-1})$. The correction $u$ and its
source scalar are retained. In characteristic two the finite
$T[2]$-correction is trivial.

The $A_4\perp A_4$ lattice model uses the index-five gluing in
the unimodular $E_8$ lattice. More precisely, let $R$ be the moving
$A_4$ root lattice and $R'$ its perpendicular $A_4$ root lattice.
Both have determinant $5$, and $R\oplus R'$ has index $5$ in
$\Lambda_{E_8}$. The first factor is primitive in
$\Lambda_{E_8}$, and the gluing identifies the projection of
$\Lambda_{E_8}$ to its rational span with $R^*$. A Coxeter element
acts trivially on $R^*/R$ and has determinant $5$ on $1-Q$ there.
Consequently
\((1-Q)R^*=R,\; (1-Q)\Lambda_{E_8}=R.\)
The second equality uses the full lattice projection, rather than
the image of $R$ alone. Since $R$ is primitive, the coinvariant
quotient $\Lambda_{E_8}/(1-Q)\Lambda_{E_8}$ is torsion-free of rank
four. It is the character lattice of the algebraic fixed torus, so
that fixed torus is connected. The negative Frobenius acts on its
four directions by $-q$, and therefore
\(C_T(Q)^F\cong C_{q+1}^4.\)
In particular,
\(C_A(Q)\cong C_n^4,\; C_X(P)=C_T(Q),\; Z(P)=C_A(Q).\)
This calculation is what excludes an additional order-five component
in $C_T(Q)$. The conclusion is not obtained by applying $1-Q$ only to
the root sublattice $R$.

If an abelian subgroup $K\le P$ is not contained in $A$, choose
$x\in K\setminus A$. Its action on $A$ is a nonidentity power of
$Q$, so $K\cap A\le C_A(Q)$ and $\bigl(\lvert K\rvert/\lvert K\cap A\rvert\bigr)\le5$. Hence
$|K|\le5n^4<n^8=|A|$. Thus $A$ is the unique largest abelian subgroup
of $P$ and is characteristic. In particular, with
$M=N_X(T)$ and $N=N_X(P)$,
\(N\le M,\;
 1\longrightarrow A\,C_{T_{5'}}(Q)\longrightarrow N
   \longrightarrow N_{W(E_8)}(Q)\longrightarrow1.\)
To see the kernel, write $t=ab$ with $a\in A$ and $b\in T_{5'}$.
The condition $tPt^{-1}=P$ says that the commutators $[b,Q]$ lie in
$A$. They also lie in $T_{5'}$, so they are trivial. Thus precisely
$A C_{T_{5'}}(Q)$ occurs in the kernel. For surjectivity, a lift of
$w\in N_{W(E_8)}(Q)$ sends $P$ to another Sylow five-subgroup of the
preimage of $Q$ in $M$. Sylow conjugacy inside that preimage supplies
an actual correction returning $P$, an additional element of $P$
adjusts its Weyl image back to $w$. The kernel therefore contains
the $Q$-fixed part of $T_{5'}$, not all of $T_{5'}$, and the
correction retains the actual group multiplication.

For the $Q$-invariant source line $\theta_s$ of $T_{5'}$, the
specified root line is the Glauberman restriction
$\theta_Q=\theta_s|_{C_{T_{5'}}(Q)}$. It identifies the actual root
block of $C_X(P)$, and the fixed-source inertial quotient is
\(N_X(P,c_P)/(P C_X(P))\cong N_{W_s}(Q)/Q.\)
In the coprime abelian model, restriction is a bijection on
$Q$-invariant source lines and is natural under the normalizer, field
and Galois transports. Equivalently, applying the Brauer map at $Q$
to the idempotent of $\theta_s$ retains the $Q$-fixed torus terms.
The surviving residue idempotent is the one defined by $\theta_Q$.
The root $c_P$ is therefore attached to this actual restriction,
not to an independently chosen line of the same degree.
The moving/fixed-space calculation makes the abelianization of
this quotient a two-group. The extra commuting $A_4$ five-cycle in
$W(E_8)$ gives $|N_{W(E_8)}(Q)|_5=25$. Thus both the global head
and its actual normalizer correspondent have height-zero degrees with
five-part $5$. The latter is not identified with the principal block
of $N$.

The source-normalizer calculation can be read uniformly from the
four-dimensional moving space of $Q$ and its fixed complement. Put
$E_s=N_{W_s}(Q)/Q$. In the classical rows these give
\[
\begin{array}{c|c}
 D_8 & C_4\times W(B_3)\\
 {}^2A_8,\ {}^2D_5{}^2A_3 & C_4\times\mathfrak S_4\\
 {}^2A_7A_1,\ {}^2A_5{}^2A_2A_1
   & C_4\times\mathfrak S_3\times C_2.
\end{array}
\]
For the two exceptional rows use the standard models
$W(E_6)\cong O_6^-(2)$ and
$W(E_7)\cong C_2\times Sp_6(2)$. The element of order five is
irreducible on a four-space and fixes its orthogonal two-space.
Its normalizer on the moving space has quotient $C_4$. The fixed
factors give
\[
 E_s\cong C_4\times C_2\times\mathfrak S_3
 \;\text{for }{}^2E_6{}^2A_2,\;
 E_s\cong C_4\times\mathfrak S_3\times C_2^2
 \;\text{for }E_7A_1.
\]
Every factor displayed has two-primary abelianization. These are the
stabilizers of the actual source root, not the whole ambient Weyl
normalizer.
\end{proof}

\begin{lemma}\label{lem:e8-negative-toral-heightzero-labels}
Use the source groups and root of Lemma~\ref{lem:e8-negative-toral-defect-root}. The height-zero characters of the selected head are parametrized by the indicated $Q$-fixed colours and labels $\eta\in\Irr_{5'}(W_{s,t})$. Fusion is controlled by the actual source normalizer, and the middle torus-normalizer characters use the same colour and relative label with the original source extension.
\end{lemma}
\begin{proof}
For a selected source $s$, write $H=C_{X^*}(s)^F$ and let $B_s$ be
its specified toral head. The block classification and degree
formula give
\(\operatorname{Irr}_0(B_s)=
 \{\chi\in\mathcal E_5(X,s)\mid \chi(1)_5=5\}.\)
Indeed, the classification in
\cite[Theorem 1.2 and Table 7]{KessarMalleHeightZero}, with the
order-six row of \cite[Theorem 6.5]{KessarMalleJordanDistribution},
gives defect $5n^8$ for this head and strictly smaller defects for
the other blocks in the same packet. If $\chi(1)_5=5$, its character
defect is $|X|_5/5=5n^8$. Its block must have at least that defect,
so it lies in $B_s$ and has height zero. Conversely the height
formula for $B_s$ gives the same degree cut. This also keeps smaller
defect blocks separate when their Jordan-series labels occur in the
same packet.
For $\chi\in\mathcal E(X,st)$ with unipotent Jordan label $\mu$ in
$C_H(t)$, this criterion is
\(\bigl(\lvert H\rvert/\lvert C_H(t)\rvert\bigr)_5=1,\; \mu(1)_5=1.\)
Indeed the Jordan degree formula in this source has five-part
\(\chi(1)_5=5\,\bigl(\lvert H\rvert/\lvert C_H(t)\rvert\bigr)_5\,\mu(1)_5.\)
Both factors after the leading $5$ are integral five-parts, so no
cancellation is possible. The first condition puts a Sylow
five-subgroup of $H$ inside $C_H(t)$. Conjugate it to the chosen
$P$. As $t$ centralizes $P$, the group $\langle P,t\rangle$ is a
five-group. Sylow maximality forces $t\in P$, and hence
$t\in Z(P)=C_A(Q)\cong C_n^4$.

If two such colours $t_1,t_2$ are fused by $x\in H$, both $P$ and
$P^x$ are Sylow five-subgroups of $C_H(t_2)$. Conjugating $P^x$ to
$P$ inside that centralizer changes neither $t_2$ nor the original
fusion. Thus an element of $N_H(P)$ realizes the same fusion. Its
Weyl image lies in $N_{W_s}(Q)$, and the toral kernel acts trivially
on $A$. This gives the colour quotient by $N_{W_s}(Q)$,
with the field and Galois actions transporting the colour before the
normalizer correction.

For such $t$, put $W_{s,t}=C_{W_s}(t)$. The same toral and Jordan
degree cut labels the global characters by
$\eta\in\operatorname{Irr}_{5'}(W_{s,t})$. At the middle group
$M$, the specified source extension $\kappa_{st}$ gives
\(\psi_{t,\eta}=\operatorname{Ind}_{I_{s,t}}^{M}
                    (\kappa_{st}\operatorname{Inf}\eta).\)
To locate its block, let $T_0=T_{5'}$ and $I_s=M_{\theta_s}$.
After twisting by the actual extension of $\theta_s$, the quotient
$I_s/T_0$ has normal five-subgroup $A$ and Weyl quotient $W_s$.
Its Sylow subgroup is $P$, and its centralizer is $Z(P)$. A Weyl
element centralizing $A$ acts trivially on $A[5]$, hence is the
identity in the integral reflection representation modulo five,
centralizing $Q$ then leaves $C_A(Q)$. The full-defect block in this
quotient is therefore unique. Fong induction carries it to a single
middle block with the root $\theta_Q$ fixed above. Its height-zero
degree is computed from the actual inertia as
\(\bigl(\lvert W(E_8)\rvert/\lvert W_s\rvert\bigr)_5\,\bigl(\lvert W_s\rvert/\lvert W_{s,t}\rvert\bigr)_5\,\eta(1)_5=5.\)
The global degree condition forces the second and third factors to
be one. Clifford theory on these source and colour lines therefore
gives the entire height-zero set of that middle block, with no
additional characters introduced by passing to the full torus
normalizer.
The source and degree comparison fixes the same $(t,\eta)$ on the
two sides. The local Fong index has five-part $5$, and the selected
middle block has the same root $\theta_Q$ as $B_s$.
\end{proof}

\begin{lemma}\label{lem:e8-negative-toral-Weyl-transfer}
For the labelled source fibres of Lemma~\ref{lem:e8-negative-toral-heightzero-labels}, the cyclic-Sylow comparison for $W_{s,t}$ and $N_{W_{s,t}}(Q)$ satisfies the required reflection-group hypotheses. Tensoring its pair with the actual colour and source lines and applying Clifford--Fong induction gives the middle-to-defect-normalizer comparison, preserving the Glauberman root and all actual returns.
\end{lemma}
\begin{proof}
The finite Weyl step applies the cyclic-Sylow comparison to
$W_{s,t}$ and $N_{W_{s,t}}(Q)$. Its stated hypotheses are
$Q\cong C_5$, $O_5(W_{s,t})=1$, and five-prime abelianization. The
source records the reflection argument for these hypotheses. A
reflection normalizing a normal order-five subgroup cannot invert it
on a four-dimensional cyclotomic moving space, and if it centralizes
that subgroup then the latter fixes all real root lines. This gives
the contradiction required for $O_5=1$. The reflection generators
give two-primary abelianization. Apply the cyclic-defect complex and the joint-extension construction of Propositions~\ref{prop:cyclic-chain-complex} and~\ref{prop:cyclic-prime-to-l-layer} to obtain the finite correspondence
\(\operatorname{Irr}_{5'}(W_{s,t})\xrightarrow{\nu_t}
        \operatorname{Irr}_{5'}(N_{W_{s,t}}(Q)).\)

The use of the cyclic-Sylow construction here retains the following
group-theoretic hypotheses. Each $W_{s,t}$ is generated by
reflections and has a Sylow five-subgroup $Q$ of order five, so its
abelianization is a two-group. If $Q$ were normal, a reflection
normalizing it could act on it only trivially or by inversion. The
inverting action on the rational $\Phi_5$ moving space would have a
minus-one eigenspace of dimension at least two, contrary to the
reflection property. If every reflection centralizes $Q$, then $Q$
preserves every real root line and, having odd order, fixes each
line pointwise. The roots span the representation, a contradiction.
Hence $O_5(W_{s,t})=1$.

The cyclic-defect comparison used in
\cite[Proposition 2.9]{GMdraft} is applied with these two properties
in place of perfectness. The focal theorem gives
$[Q,N_{W_{s,t}}(Q)]=Q$, and every determinant on $W_{s,t}$ has
five-prime order because its abelianization is a two-group. Thus the
determinantal extension used in that construction is taken with its
five-prime determinant. The conclusion still uses the cyclic-defect
complex and the joint-extension comparison from the cited
construction. The reflection argument alone supplies neither the
correspondence nor its mixed factors.

For the source fibre put $C_0=C_{T_0}(Q)$ and
$J_s=N_X(P,c_P)$. After quotienting the indicated prime-to-five
torus kernels, the source gives
\(I_s/T_0\cong A\rtimes W_s,\;
 J_s/C_0\cong A\rtimes N_{W_s}(Q).\)
The second group is the actual subgroup obtained from the first by
the Sylow correction. In the original groups the Tits and central
source factors remain part of the model. Let $\beta_t$ be the linear
character of $A$ corresponding to the chosen colour. On its inertia
$A\rtimes W_{s,t}$ use the extension
$\beta_t(aw)=\beta_t(a)$, and on the local side use its restriction
to $A\rtimes N_{W_{s,t}}(Q)$. Both models therefore carry the same
colour line. Tensor it with the cyclic-Sylow pair and induce from
the respective inertia subgroups. First restoring the colour and
then, if necessary, restoring $Q$ by a Sylow correction uses the same
transporters on the two sides. This preserves the mixed comparison
even when the Galois action moves $\beta_t$.

Finally tensor with the original source extension $\kappa_s$ and,
locally, with its restriction to $J_s$. Its restriction to $C_0$ is
the Glauberman root $\theta_Q$. The source line, the correction $u$
and the actual relation $\Phi^f=\operatorname{Int}(\nu^{-1})$ are
retained under Clifford and Fong induction. These operations connect
the middle and actual-normalizer labels on their full height-zero
domains. Their mixed comparison is the one on the cyclic-defect complex of Proposition~\ref{prop:cyclic-chain-complex}, tensored with the same source extension.

The same colour line is tensored with $\eta$ and $\nu_t(\eta)$,
followed by actual Clifford and Fong induction from the source
inertias to $M$ and $N$. The two source lines are linked by the
Glauberman restriction $\theta_s\mapsto\theta_Q$. Transport first
restores the colour and then the chosen $Q$. It retains the original
$\kappa_s$, the Tits correction and the field return involving
$\nu$. In the construction this supplies the middle-to-actual
normalizer comparison on the entire selected height-zero domain,
by the cyclic-complex comparison of Proposition~\ref{prop:cyclic-prime-to-l-layer} and the common source tensor factor.
\end{proof}

\begin{lemma}\label{lem:e8-negative-toral-nonreal-extensions}
For the seven heads in Lemma~\ref{lem:e8-negative-toral-defect-root}, the real odd-inertia slices admit the common relative real extension. In the nonreal $E_7A_1$ slice with even $f$, the combined-root model gives an extension over $K_p=\mathbb Q(i,\sqrt{2p})$, fixed by $\mathcal H_5$. A nonzero outside colour has odd ordinary inertia and the cyclic-product multiplicity $\pm2^{19}$. These constructions retain the actual quadratic source and marked field return.
\end{lemma}
\begin{proof}
The global-to-middle comparison separates the needed source
models by their actual inertia and values. For the five noninvolution
negative forms, the rational-form congruences force $f$ odd. In the
five-prime degree cut their global and local characters are
real, so their cyclic ordinary inertias are odd and the same relative
real extension supplies the mixed comparison. The two involution
sources have the same odd-inertia treatment on their real slices.

For the $E_7A_1$ source, the nonreal labels in the cut come from
the two $E_7$ cuspidal labels. At zero colour the two choices combine
with the outside $A_1$ labels, at nonzero colour the $E_7$ component
is unchanged and the outside colour is taken modulo inversion. More
precisely, an $E_7$ cuspidal unipotent label requires a full $E_7$
component in $C_H(t)$. The five-part of the centre of that component
is trivial, so $t$ has no nontrivial projection to it. The nonzero
colour therefore lies on the outside $A_1$ torus, and its relative
orbit is $\{t,t^{-1}\}$. Its relative Weyl group is $W(E_7)$ and
the two relevant labels have degree $512$.

For even $f$, write $f=2d$ with $d$ odd. Since the source involution
is semisimple, $p$ is odd, and $\operatorname{ord}_5(p)=4$. The
coefficient field is
\(K_p=\mathbb Q(i,\sqrt p\,\zeta_8)
     =\mathbb Q(i,\sqrt{2p}).\)
Let $\sigma\in\mathcal H_5$ act on the five-prime roots by the
$5^r$-power map. Since $(p/5)=-1$, the two factors in the displayed
generator have ratios
\(\frac{\sigma(\sqrt p)}{\sqrt p}=(-1)^r,
 \;
 \frac{\sigma(\zeta_8)}{\zeta_8}=(-1)^r.\)
Their product is fixed, as is $i$. The five-primary part of $\sigma$
acts trivially on this five-prime field. Hence the whole
$\mathcal H_5$ fixes $K_p$, although it need not fix $\zeta_8$ or
$\sqrt p$ separately.

The cohomological source construction uses a successive
quotient on which the selected $E_7$ cusp $\rho$ occurs with odd
multiplicity and on which $F=F_1^2$, $F_1=F_p^d$, acts by
\(b=\omega q^{k/2+j}=\omega p^{dk+2dj},\;
 \omega\in\{i,-i\},\; k\ \text{odd}.\)
For a choice $\varepsilon\in\{1,-1\}$ with
$\zeta_8^{2\varepsilon}=\omega$, put
\(c=p^{(dk-1)/2+dj}\sqrt p\,\zeta_8^\varepsilon.\)
Then $c\in K_p$ and $c^2=b$. The local cohomological model
lets $F_1$ act as $c(F_1^*)^{-1}$. Its square is one. At every finite place $v$ of $K_p$ outside the finite exceptional set, the cohomological matrices are fixed over $K_{p,v}$ because both $b$ and $c$ lie in that field. Odd-multiplicity extraction by \cite[Lemma 4.10]{Feitdraft} gives a $K_{p,v}$-valued extension. Apply \cite[Proposition 3.3]{Feitdraft} with $m=2$ and prescribed comparison $1$. Since $i\in K_p$, its Hasse exceptional case is excluded, giving a genuine $K_p$-valued extension of $\rho$. This uses the combined root $c$ and does not require $\sqrt p\in K_p$ separately.

The four global zero-colour labels use the actual quadratic line on
the $E_7$ source and the two outside $A_1$ labels. The same source
extension is transported to them by the Harish--Chandra
multiplicity construction. On the middle local side the source is
extended first and the rational $512$-dimensional Weyl label is then
used. If $h=\Phi^d$, the actual relation is
$h^2=\nu^{-1}$. The Weyl image of $\nu$ is the central opposition,
so its scalar on each chosen Weyl label is $\pm1$. The remaining
local normalization requires a root in $\mu_4$. The source value of
the correction in $\nu$ is retained. Both selected two-layer
comparisons are consequently fixed on the indicated joint
stabilizer, with their genuine return relations still in force.

For a nonzero outside colour, the ordinary inertia is odd. If $f$ is
even and an odd field exponent restored $\{t,t^{-1}\}$, its action on
an element of order five would have to be $\pm1$, an odd power of
$p$ has value $\pm2$ modulo five, a contradiction. The case of odd
$f$ is immediate from the field quotient.

Let this odd inertia have order $m$ and put $d=f/m$. The cyclic-product construction uses the negative mark and the projector
onto the two actual torus lines
\(\mathcal O=\{\theta_s\beta_t,\theta_s\beta_{t^{-1}}\}.\)
The field action and the actual Weyl restoring elements transport the
whole orbit, an element of $\mathcal H_5$ is not required to fix
$\beta_t$ separately. In the selected global--local relative
character the resulting net multiplicity is
\(\pm\bigl(\lvert W_s\rvert/\lvert W_{s,t}\rvert\bigr)\,\eta(1)^2
       =\pm2\cdot512^2=\pm2^{19}.\)
The projector selects this two-element source orbit, so the ambient
Fong index is not an additional factor in this expression. Since
$m$ is odd, the multiplicity is invertible modulo $m$. The cyclic-product affine extraction therefore supplies a joint-fixed
relative extension for the same pair. At zero colour the analogous
odd-layer multiplicity is $\pm512^2=\pm2^{18}$. Its even layer is the
combined-root construction above. Both are then joined to the
already specified middle-to-normalizer leg, retaining its source
line and actual return.
\end{proof}

\begin{lemma}\label{lem:e8-negative-toral-real-nonuniform}
In the two involution heads of Lemma~\ref{lem:e8-negative-toral-defect-root}, let $t\ne0$ have even ordinary inertia and suppose that its selected height-zero character is real and nonuniform. Then its colour centralizer has derived type $D_5$, $D_5A_1$ or $D_6$, and $C_{X^*}(st)$ is a proper Levi. The classical unipotent comparison tensored with the same central-dual line returns the original $(t,\eta)$ pair and its actual field and inner returns. The local torus model retains the quadratic source and five-primary colour separately.
\end{lemma}
\begin{proof}
For the even-field involution slices, the zero-colour
comparison uses the actual $D_4$ cusp source for $D_8$ and the
specified rank-one $E_7$ induction for $E_7A_1$. Real uniform
colours use the multiplicity-one permutation model. For the
remaining real nonuniform, nonzero-colour slice, the source reduces
the actual full centralizer to a proper Levi of derived type $D_5$,
$D_5A_1$ or $D_6$. The source's reduction proceeds as follows. Put
$L^*=C_{X^*}(t)$. If the nontrivial five-element $t$ had the isolated
$A_4A_4$ centralizer, the remaining unipotent label would be uniform,
contrary to the present slice. Thus the classification
places $L^*$ in a proper two-split Levi, and the negative-torus order
formula and the height-zero condition give
\(|L^{*F}|_5=5n^8,\; |W(L^*)|_5=5.\)
An even field inertia gives a half-field restoring action whose
scalar on an order-five colour is $\pm2$ modulo five. It cannot act
on a one-dimensional centre by $\pm1$, excluding semisimple rank
seven. The relative $G_2$ normalizer of the rank-six $E_6$
Levi has no order-four element, excluding that case as well. The
remaining non-type-$A$ structures with the displayed five-part are
$D_5$, $D_5A_1$ and $D_6$.

Let $K^*=C_{X^*}(st)$. The same source calculation gives
$\bigl(\lvert L^{*F}\rvert/\lvert K^{*F}\rvert\bigr)_5=1$. In the listed classical factors, the
involution centralizer with a non-type-$A$ component and a Weyl
five-part retains the indicated $D_5$ or $D_6$ factor. The remaining
$A_1$ factor is retained or becomes a torus. Thus the $K^*$ is itself a proper Levi. The selected character is a central
line $\kappa_{st}$ times a unipotent $5'$-degree source on the dual
Levi. The specified classical unipotent comparison is applied to
that source, then both sides are multiplied by the same
$\kappa_{st}$ and transported by the full-centralizer Hom and local
Clifford induction. This returns the original $(t,\eta)$ pair and
retains the actual field and inner returns. For this classical unipotent $5^{\prime}$-degree pair, use \cite[Proposition 8.5 and Lemma 8.6]{RuhstorferEtAlTowardsPublished} through the adjoint pullback and tensor construction of \cite[Lemmas 7.279--7.280]{GMdraft}. Multiplication by the same $\kappa_{st}$ preserves the factor and comparison. The full-centralizer Hom functor and local Clifford induction then give the even comparison for the original $(t,\eta)$ labels.

For the two involution heads, the even-field local model starts
from the actual torus character $\theta_s\beta_t$. Its quadratic
part is extended using the specified source line $\kappa_s$.
The five-primary part is trivial on the intersection of the
Tits--field group with $T$, which is a two-group. On its
inertia the source model therefore takes
\(\widehat\beta_t(xd)=\beta_t(x)\)
for the torus and Tits--field factors as in the construction
of \cite[proof of Proposition 7.273]{GMdraft}. The quadratic
source and the rational Weyl label retain their actual
$\nu$-return. The necessary field scalar is in $\mu_4$.
The colour line is transported by the actual field--Galois
restorer. This use of the source construction does not require
the local character degree to be prime to five.
\end{proof}

\begin{lemma}\label{lem:e8-negative-toral-real-zero-uniform}
In the involution heads of Lemma~\ref{lem:e8-negative-toral-defect-root}, the real zero-colour characters admit the indicated toral or $\mathbb Q(i)$-valued $D_4$-source field extensions, and the real uniform characters admit the subfield multiplicity-one model. With the local torus model of Lemma~\ref{lem:e8-negative-toral-real-nonuniform}, they give the same joint coefficient comparison while retaining the actual marked field power.
\end{lemma}
\begin{proof}
For the $D_8$ involution at zero colour, the ordinary
cuspidal support is either the toral quadratic line
$\epsilon_s$, or $\epsilon_s\nu_1$ on a split $D_4$ Levi,
where $\nu_1$ is the ordinary $D_4$ cusp. This is the
support in \cite[proof of Proposition 12.5]{Feitdraft}.
The $D_4$ cusp has Frobenius eigenvalue $-1$ and even
cohomological exponent. When $f=2d$ with $d$ odd, the
field construction uses $i^f=-1$ and gives a
$\mathbb Q(i)$-valued genuine extension of $\nu_1$.
Take the field value of $\epsilon_s$ to be $1$ and
transport the same source extension to the selected global
constituents by \cite[Proposition 4.9]{Feitdraft}.
Their local partners use the preceding torus model.
Both models are fixed by $\mathcal H_5$, while the
marked field power and source correction remain in the
actual representations.

For the $E_7A_1$ involution at real zero colour, the
rank-one induction of \cite[Lemma 12.4]{Feitdraft} is
\(\operatorname{Ind}_{P}^{X}(\epsilon_s\rho)
       =\chi_0+\chi_1,\;
 \chi_1(1)=q\,\chi_0(1).\)
Both constituents occur with multiplicity one and their
degrees differ. In the present real height-zero slice the
ordinary support of $\rho$ is toral or the $D_4$ cusp
$\nu_1$. The nonreal $E_7$ cusps are handled by the
combined-root model above. Use the flag module for the
toral support and the $\mathbb Q(i)$-valued field model
for the $D_4$ support. With field value $1$ on
$\epsilon_s$, the two individual isotypic components
give the required selected extensions. The same local
torus model supplies their partners.

For an even-inertia real uniform character in either
involution head, the subfield permutation module
$\mathbb Q[X/X^j]$ supplies its multiplicity-one
extension, with $j$ the half-field involution, as in
the uniform construction used in
\cite[Proposition 7.274]{GMdraft}. Its rational
permutation and pure-field actions give the joint
comparison on the selected character. The cases
remaining after these constructions are precisely the
nonzero-colour real nonuniform characters with even
ordinary inertia. The proper-Levi source calculation
in the preceding paragraph is used for those characters.

The remaining nonzero real nonuniform colours are treated by Lemma~\ref{lem:e8-negative-toral-real-nonuniform}. Its classical comparison retains the fixed $(t,\eta)$ label, its restorer and the actual return $\Phi^f=\operatorname{Int}(\nu^{-1})$ under full-centralizer and Clifford induction.
\end{proof}

\begin{lemma}\label{lem:e8-negative-toral-ordinary-blocks}
Use the full mixed source pair of Lemmas~\ref{lem:e8-negative-toral-Weyl-transfer}--\ref{lem:e8-negative-toral-real-zero-uniform}. The image of $C_{\Aut(X)}(P,c_P)$ in the field quotient is its Hall $\{2,5\}'$ subgroup. The root-cover torsor on this layer has trivial source-normalizer translation action. One common mixed-fixed line therefore aligns its block labels and gives all ordinary intermediate-block and inverse-factor coefficient relations for the same pair.
\end{lemma}
\begin{proof}
For the intermediate-block comparison we first determine the outer
image of the centralizer of the actual root $(P,c_P)$. The subgroup
$A$ is characteristic in $P$. An automorphism centralizing $P$
therefore centralizes $A$, and its field action on the torus must be
undone by a Weyl element which is scalar on $A[5]$. The integral
scalar-rigidity calculation gives the two possible Weyl scalars
$\pm I$. If $f_2$ and $f_5$ denote the two- and five-parts of $f$,
the lifting-the-exponent calculation gives
\(\operatorname{ord}_{n}(p)=2f_2f_5.\)
Consequently a centralizing field exponent is a multiple of
$f_2f_5$ modulo $f$.

Conversely, for each such exponent, an appropriate power of the
actual negative representative $\nu$ corrects the scalar field
action on $A$. Both $\Phi$ and $\nu$ centralize $Q$, so this
corrected actor centralizes $P$. It preserves $c_P$ as well. For an
involution source this follows from the source line. For sources of
order $3,4,6$, their negative rational-form conditions force $f$ odd
and $p\equiv-1$ modulo the source order, so the negative correction
and the field inversion agree on the source line. In each case the
actual values of $u$ and $\nu$ on that line are retained. Thus the
image of $C_{\operatorname{Aut}(X)}(P,c_P)$ in the cyclic field
quotient is precisely its Hall $\{2,5\}'$ subgroup.

Now fix one of the full mixed pairs constructed above and let
$I$ be its ordinary field inertia. Write $J$ for the Hall
$\{2,5\}'$ subgroup of $I$. On the $J$-layer the root centralizer
maps onto $J$. After quotienting by the central defect $Z(P)$, the
root block has defect zero. Its covering blocks consequently form a
free $\operatorname{Lin}(J)$-torsor. The source normalizer acts on
this torsor by translations. The subgroup $P/Z(P)$ acts trivially,
since it is a five-group and $\operatorname{Lin}(J)$ has order prime
to five. The remaining action factors through
$E_s=N_{W_s}(Q)/Q$. Its abelianization is a two-group by the
calculation above, whereas $\operatorname{Lin}(J)$ has odd order.
The translation action is therefore trivial. Brauer correspondence
and the actual Fong orbit carry the same torsor labels to the
corresponding covers on the two sides.

Compare the covers selected by the given mixed models. Their
difference is the unique line $\delta\in\operatorname{Lin}(J)$
relating the two torsor labels, and the common mixed comparison
retains that line under the relevant returns. Since
$I=J\times I_{\{2,5\}}$, extend $\delta$ trivially across the second
factor and use this same line to adjust the local model. Its
restrictions align the covers on all subgroups of $J$. The outer
image calculation places every five-prime trace-test element in
this Hall layer. Applying the trace criterion and block-butterfly
transport of \cite[Lemmas 1.3 and 1.10]{ChenReduction} to the
adjusted pair supplies the stated intermediate-block and coefficient
relations. This step uses the given full mixed models, their common
error line and the specified root correspondence. It applies to the
nonabelian $P$ with its common error line corrected as in Lemma~\ref{lem:common-dade-error}. The
principal Sylow-five case is treated separately below.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:e8-isolated-five-negative-toral-heads}.
Lemma~\ref{lem:e8-negative-toral-defect-root} fixes the actual defect group, its characteristic toral base and its root normalizer.

Lemma~\ref{lem:e8-negative-toral-heightzero-labels} identifies the global and middle height-zero labels and their actual fusion.

Lemma~\ref{lem:e8-negative-toral-Weyl-transfer} supplies the middle-to-normalizer comparison with that same source root.

Lemma~\ref{lem:e8-negative-toral-nonreal-extensions} supplies the odd-inertia real and nonreal global-to-middle models, including the combined-root even layer.

Lemma~\ref{lem:e8-negative-toral-real-nonuniform} gives the even-inertia comparison on nonzero real nonuniform colours.

Lemma~\ref{lem:e8-negative-toral-real-zero-uniform} supplies the remaining real zero-colour and uniform comparisons.

Lemma~\ref{lem:e8-negative-toral-ordinary-blocks} gives the ordinary block relations for these full mixed pairs. All seven heads retain their actual root and source conditions, as asserted.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-five-negative-principal}
Let $X=E_8(q)$ with $q\equiv-1\pmod5$, and let $T$ be the negative scalar torus. The principal five-block satisfies the inductive block condition with local subgroup $M=N_X(T)$, which contains $N_X(P)$ for its Sylow defect group $P$. The height-zero pairing and its mixed comparison are retained in the covering-block and trace comparison.
\end{proposition}
\begin{lemma}\label{lem:e8-negative-principal-Sylow-structure}
Let $X=E_8(q)$ with $q\equiv-1\pmod5$, and let $T$ be the negative scalar torus. In the actual Sylow group $P=A\rtimes(C_5\times C_5)$, where $A=T_5$, the subgroup $A$ is characteristic and $N_X(P)\leq N_X(T)$. The actual centralizer is $C_X(P)=Z(P)$, a five-group, and the quotient $N_{W(E_8)}(C_5^2)/C_5^2$ has order $2^6$.
\end{lemma}
\begin{proof}
Continue to assume $q\equiv-1\pmod5$, $p\ne5$, and put
$n=(q+1)_5$. The principal source is separate from the seven
nonprincipal sources above. In the $A_4\perp A_4$ model take
$Q=Q_1\times Q_2\cong C_5^2$, with $Q_i$ a Coxeter five-subgroup in
the $i$th factor. The actual Tits extension and a corrected negative
representative $\nu$ give
\[
 P=A\rtimes Q,\; A=T_5\cong C_n^8,\;
 |P|=25n^8=|X|_5,\;
 F=\operatorname{Int}(\nu)F_p^f,\; \Phi^f=\operatorname{Int}(\nu^{-1}).
\]
The representative $\nu$ centralizes the chosen $Q$, has square one
and is prime-field-fixed. Its actual correction and scalar are kept.

Let $R_i$ denote the two $A_4$ root lattices. Their direct sum has
index five in the unimodular $E_8$ lattice $\Lambda_{E_8}$. The
gluing calculation used above for a single Coxeter subgroup gives
$(1-Q_i)\Lambda_{E_8}=R_i$ for $i=1,2$. Therefore
\(\Lambda_{E_8}/\bigl((1-Q_1)\Lambda_{E_8}+
                       (1-Q_2)\Lambda_{E_8}\bigr)\cong C_5.\)
Indeed the denominator is $R_1\oplus R_2$, and the displayed quotient
is the index-five gluing group. Consequently the character group of
the algebraic $Q$-fixed torus is $C_5$, so that fixed group is
$\mu_5$. The negative Frobenius acts on its character group as
multiplication by $-q$, since $-q\equiv1\pmod5$, all five points are
rational. Thus
\(C_X(P)=C_T(Q)^F=C_A(Q)=Z(P)\cong C_5.\)
This is the fixed torus for the full $C_5^2$. It is not the
rank-four fixed torus for one of its cyclic factors.

For a nonidentity $g\in Q$, the lattice bounds give
$|C_A(g)|\le n^4$. A nontrivial action in just one factor has fixed
part of order $n^4$, while a nontrivial action in both factors has
fixed part of order at most $25\le n^4$. If an abelian subgroup
$K\le P$ is not contained in $A$, choose $x\in K\setminus A$. Then
\(|K|\le |C_A(x)|\,|Q|\le25n^4<n^8=|A|.\)
Hence $A$ is the unique largest abelian subgroup of $P$ and is
characteristic. With $M=N_X(T)$, this gives
\(N_X(P)\le M<X,\)
and $M$ is stable under the prescribed automorphisms stabilizing
$P$.

The actual endpoint also has
\[
 1\longrightarrow A\longrightarrow N_X(P)
   \longrightarrow N_{W(E_8)}(Q)\longrightarrow1,
 \; |N_{W(E_8)}(Q)/Q|=64.
\]
The kernel is $A$ because $C_{T_{5'}}(Q)=1$. The normalizer
calculation distinguishes $Q_1,Q_2$ intrinsically. Among the order-five
subgroups of $Q$, these are the two whose nonidentity elements have a
four-dimensional fixed space on the rational root space. The other
order-five directions have fixed space zero. Thus a normalizer of
$Q$ permutes the two factors, and its image in $\operatorname{Aut}(Q)$
is contained in the monomial group
$(C_4\times C_4)\rtimes C_2$.

The centralizer in $W(E_8)$ preserves the two $A_4$ root systems. On
each factor the centralizer of a Coxeter five-cycle is
$C_5\times\langle-I\rangle$. The index-five gluing permits the
negative signs only simultaneously. Hence
\(C_{W(E_8)}(Q)=Q\times\langle-I\rangle.\)
The two $A_4$ Weyl groups realize the independent $C_4$ multipliers.
Writing the gluing subgroup as $(x,2x)$ in the two discriminant
groups, the isometry $(v_1,v_2)\mapsto(-v_2,v_1)$ preserves this
subgroup, has square $-I$, and exchanges the two factors. It realizes
the remaining monomial generator. Thus the image in
$\operatorname{Aut}(Q)$ has order $32$, and the kernel modulo $Q$
has order $2$, giving $|N_{W(E_8)}(Q)/Q|=64$. In particular
$N_X(P)/P$ is a two-group of order $64$. The character-triple comparison uses this actual normalizer structure and the whole principal pairing from \cite[Propositions 7.272--7.274 and Theorem 7.284]{GMdraft}, as described next.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:e8-isolated-five-negative-principal}.
Use Lemma~\ref{lem:e8-negative-principal-Sylow-structure}, with $A=T_5$, $M=N_X(T)$ and its actual Sylow subgroup $P$.

Since $C_X(P)=Z(P)$ is a five-group, the principal block is the
unique full-defect block. The same Sylow and centralizer apply to
$M$, and the principal blocks share the actual correspondent at
$N_X(P)$. Therefore
\(\operatorname{Irr}_0(B_0(X))=\operatorname{Irr}_{5'}(X),\;
 \operatorname{Irr}_0(B_0(M))=\operatorname{Irr}_{5'}(M).\)
The period-two correspondence of \cite[Definition 2.1,
Propositions 7.272--7.274 and Theorem 7.284]{GMdraft} gives the
whole principal pairing and its full mixed comparison with endpoint
$M$. It is used here on its stated
$5'$-degree domain. The nonprincipal degree-five heads above use
their separate source construction.

For a fixed pair in this correspondence, let $I$ be its cyclic
ordinary field inertia and let $J$ be its Hall $\{2,5\}'$ subgroup.
The scalar-congruence argument identifies the outer image of
$C_{\operatorname{Aut}(X)}(P)$ with the corresponding Hall
$\{2,5\}'$ subgroup of the field group. Its two directions are as
follows. An actor centralizing $P$ centralizes the characteristic
subgroup $A$. Its actual Weyl action is congruent modulo $5$ to a
scalar matrix, and the finite integral scalar-rigidity
argument forces this Weyl action to be $I$ or $-I$. In the notation
$n=(q+1)_5$, the five-adic order calculation is
\(\operatorname{ord}_{n}(p)=2f_2f_5.\)
Thus the outer field exponent is divisible by $f_2f_5$. Conversely,
for an exponent divisible by $f_2f_5$, an appropriate power of the
actual $\nu$ corrects the scalar on $A$ to $1$. Both $\nu$ and the
chosen field operator centralize $Q$, so the corrected actor
centralizes $P$. This proves the stated outer-image description while
preserving the actual field return.

On the $J$-layer, the centralizer of $P$ has the form
\(C_{XJ}(P)\cong C_5\times J_0,\)
where $J_0$ is its unique Hall $5'$ subgroup and maps isomorphically
to $J$. To obtain the displayed product, first note that its kernel
over $J$ is $Z(P)=C_5$ and is central in $C_{XJ}(P)$. The quotient
is cyclic, so the centralizer is abelian. Its Hall $5'$ subgroup is
therefore unique. A normalizing element acts trivially on the outer
quotient $J$. Any difference in its action on $J_0$ lies in the
central $C_5$. Since the orders are coprime, this difference is
trivial. Thus the actual normalizer fixes $J_0$ pointwise and fixes
the root-cover labels in $\operatorname{Lin}(J_0)$.

The covering blocks of the principal root are precisely the blocks
labelled by $\operatorname{Lin}(J_0)$ in this centralizer. Brauer's
first main theorem transports this free $\operatorname{Lin}(J)$
torsor to the full-defect covering blocks on each side, and the
ordinary block induction sends a root label to the same root label.
This uses the specified actual defect and root. It does not require
the individual global character to be real or its degree to be
prime to $|J|$.

For the original mixed pair, the construction uses the unique
relative line $\delta_J\in\operatorname{Lin}(J)$ that matches these
root-cover labels. The shared mixed comparison and the uniqueness of
the root label make this line fixed by the joint stabilizer. It is
extended by the primary projection and applied to the same local
model. Restriction and common quotient twists retain the block
identity throughout the $J$-layer. The trace criterion of
\cite[Lemma 1.3]{ChenReduction} then uses the fact that every
required $5'$ test element centralizing $P$ has its outer image in
this layer. The block-butterfly transport of
\cite[Lemma 1.10]{ChenReduction} carries the same pair, scalar and
coefficient data to the stated implementing groups.

Thus the specified GM comparison and the root-cover and trace
construction give the principal-block condition with the permitted
local subgroup $M=N_X(T)$. The stronger direct associated-pair statement with
endpoint $N_X(P)$ is not furnished by this construction. The
normalizer structure displayed above is retained for that distinction.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-five-unipotent-d4}
Let $q\equiv-1\pmod5$, and let $B$ be the unipotent five-block with the two-split $D_4$ source $\nu_2$. Its source correspondence gives a height-zero bijection at $M=N_X(D)$ with compatible ordinary and mixed block relations. The comparison uses $\nu_2$ and its actual graph--field return, while keeping it distinct from the ordinary cuspidal character $\nu_1$.
\end{proposition}
\begin{lemma}\label{lem:e8-five-D4-joint-source-model}
Let $q\equiv-1\pmod5$ and let $L$ be the two-split $D_4$ source Levi in $X=E_8(q)$. Its two-cuspidal source $\nu_2=\phi_{13,02}$ is distinct from the ordinary cusp $\nu_1$. The principal-series isotypic model gives joint graph and field operators on $\nu_2$, with rational field restriction, and retains their actual finite central and graph--field returns after pullback to the normalizer.
\end{lemma}
\begin{proof}
Keep $q\equiv-1\pmod5$ and $n=(q+1)_5$. For $s=1$, take the
specified two-split Levi $L$ with derived type $D_4$ and central
$\Phi_2$-rank four. The source is
$\lambda=\phi_{13,02}$, which is two-cuspidal and lies in the
ordinary principal series. The local data are
\[
 D=Z(L)^F_5\cong C_n^4,\; C_X(D)=L,\;
 M=N_X(D)=N_X(L),\; M/L\cong W(F_4).
\]
The finite central fiber and the full graph/source matrix model are
retained. The degree formula gives
$\lambda(1)_5=n^4=|[L,L]^F|_5$, so the source has central
five-defect $D$. The relative group is a five-prime group. The
unipotent source distribution in \cite[Theorems 1 and 3.1 and
Proposition 4.8]{KessarMalleJordanDistribution} places this datum in
its specified block $B$. This $D_4$ source is not one of the twin
sources.

The distinction between the two $D_4$ characters is needed in the
source calculation. With the symbol convention, write
\(\nu_1=(0123\mid \varnothing),\;
 \nu_2=(13\mid 02),\; \lambda=\nu_2.\)
Their degrees are
\(\nu_1(1)=\frac{q^3}{2}\Phi_1(q)^4\Phi_3(q),\;
 \nu_2(1)=\frac{q^3}{2}\Phi_2(q)^4\Phi_6(q).\)
The first is the ordinary cuspidal character with Frobenius root
$-1$. The second is two-cuspidal, belongs to the ordinary
principal series and has root $1$. Since $q\equiv-1\pmod5$,
$\Phi_6(q)\equiv3\pmod5$, so the second formula gives
$\nu_2(1)_5=n^4$. Its degree-eight $W(D_4)$ label is fixed by
the full diagram group $S_3$. The rational extension to
the full graph group is pulled back along the actual normalizer
action, retaining the finite central and diagonal fibres. Denote
the resulting source model by $\widehat\lambda$. Its field and
inner-return matrices are kept along with it.

The field and graph actions can be realized simultaneously on this
source model. Work first with the adjoint split $D_4(q)$ and its
principal-series permutation module
$\mathcal I=\operatorname{Ind}_{B}^{D_4(q)}(1)$. The natural field
operator $\mathsf F$ commutes with the Hecke generators, while the
pinned graph operators $\mathsf C_\gamma$ commute with $\mathsf F$
and normalize the Hecke algebra, see \cite[Proposition 4.9]{Feitdraft}.
On the $\nu_2$-isotypic summand write
\(\mathcal I_{\nu_2}=U\otimes E,\;
 \mathcal H|_E=\operatorname{End}(E).\)
Choose the rational genuine extension $Y$ of $\nu_2$ to the full
graph group $D_4(q)\rtimes S_3$, as in
\cite[Corollary 3.2]{DudasMalleExtended}. For each $\gamma\in S_3$
there is an operator $B_\gamma$ on $E$ with
$\mathsf C_\gamma=Y(\gamma)\otimes B_\gamma$. Since $\mathsf F$
commutes with both $\operatorname{End}(E)$ and all the
$\mathsf C_\gamma$, its operator on $U$ commutes with each
$Y(\gamma)$. The field and graph operators therefore give the same
genuine extension on $U$.

The field restriction is rational. The permutation module, its
$\nu_2$-isotypic projector and the field operator are defined over
$\mathbb Q$, and taking traces on $\mathcal I_{\nu_2}$ divides by
the fixed multiplicity $\dim E$. The graph restriction is rational
by the choice of $Y$. A coefficient automorphism sends the joint
extension to another extension differing by a linear character of
$S_3\times C_f$, that character is trivial on both factors and hence
trivial. Thus the joint extension is rational. Pull it back through
the actual normalizer action on the adjoint source. This retains the
finite central fibre and the source matrix for every inner return.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:e8-isolated-five-unipotent-d4}.
Use the actual groups $L,D,M$, source $\lambda=\nu_2$ and joint model of Lemma~\ref{lem:e8-five-D4-joint-source-model}.

The actual group $W(F_4)$ has order $1152$ and is therefore
prime to $5$. For a colour $t\in D^*$, let $W_t$ be its stabilizer,
and write $M_t$ for the corresponding source inertia subgroup.
The coprime-reflection construction supplies the colour line
$\widehat\theta_t$ on that inertia group with its actual returns.
For clarity, the construction works uniformly for all colours. Let
$\Lambda$ be the centre lattice and $H=W_t$. Since $5\nmid|H|$, a
lift $v_0$ of $t$ can be averaged to
\(v=|H|^{-1}\sum_{h\in H}h(v_0),\)
with $v\equiv t$ in the five-local lattice. An element fixing $v$
fixes $t$, while $H$ fixes $v$, so $W_v=H$. Moving $v$ to a closed
fundamental chamber identifies $H$ with a parabolic subgroup of the
real reflection group $W(F_4)$. Its irreducible Weyl labels $\eta$
are rational, and $\bigl(\lvert W\rvert/\lvert H\rvert\bigr)$ and $\eta(1)$ are prime to five.

The extension of the five-primary colour line uses the actual
finite inertia group. If $m=\bigl(\lvert M_t\rvert/\lvert L\rvert\bigr)$ and $u m\equiv1$ modulo the
order of $\theta_t$, the transfer map gives
$\widehat\theta_t=(\theta_t\circ\operatorname{Ver}_{M_t/L})^u$.
It restricts to $\theta_t$ and has five-power order. Any two such
extensions differ by a five-primary linear character of the
five-prime quotient $M_t/L$, and hence coincide. The same
uniqueness gives
$(\widehat\theta_t)^\sigma=\widehat{\theta_t^\sigma}$ under
coefficient transport. In particular $\mathcal H_5$ is allowed to
move $t$ through its actual power action on five-power roots.
The local character for a relative label $\eta$ is
\(\psi_{t,\eta}=\operatorname{Ind}_{M_t}^{M}
      (\widehat\lambda\,\widehat\theta_t\eta).\)
The central opposition element of $W(F_4)$ inverts $t$ and acts
trivially by conjugation on $W_t$. Together with the same rational
source model and the rational label $\eta$, it identifies the complex
conjugate of $\psi_{t,\eta}$ with the character itself. The same
$D_4$ matrix factor and colour are used in the global
Harish--Chandra construction. The block and degree data give
\[
 |X|_5=25n^8,\; |D|=n^4,\; |L|_5=n^8,
 \; \chi(1)_5=25n^4,\; \psi(1)_5=n^4
\]
for the corresponding height-zero pair. Thus the local and global
degrees need not have the same five-part, and the ambient character
is not treated as a five-prime degree character.

The same source-labelled Jordan and Clifford constructions take a
colour $t\in D^*$ and a relative little-group label on both sides.
The unipotent block distribution gives the global fibres with this
derived source. The source-normalizer action identifies their
transporters with the same $W(F_4)$ action used locally. Clifford
induction gives the local fibres without repetitions. Since
$W(F_4)$ is a five-prime group, all local little-group indices and
degrees are five-prime, and the displayed height formula includes
every such local label. The $D_4$ root
subsystem lies in $C_{X^*}(t)$. For $t\ne1$, the $D_4$
barrier excludes the isolated $A_4A_4$ centralizer of a nontrivial
five-element, and the construction uses the resulting proper
two-split Levi. This is the source-specific argument for $s=1$. It is
not an application of a reduction requiring $s\ne1$.

More explicitly, the full centralizer of a nonidentity isolated
five-element in the $E_8$ classification has root type
$A_4A_4$. A $D_4$ root subsystem cannot lie in it. The connected
$D_4$ diagram would have to lie in one of the orthogonal $A_4$
factors, which has only $20$ roots while $D_4$ has $24$. Hence
$C_{X^*}(t)$ is contained in a proper Levi. The good-prime
centralizer step inside that Levi then identifies the full
centralizer itself with a proper Levi. This uses the actual
$D_4$ root subsystem and does not assert that an arbitrary colour
for another source has the same property.

For odd ordinary inertia, the real global and local source models use
the unique real relative extensions. At zero colour the $D_4$ family
has no $E_6$ or $E_7$ nonreal cuspidal source and no exceptional
$E_8$ square-root source. Its Frobenius roots are $\pm1$ and
the cohomological parity is even. For even inertia the field model
of \cite[Lemma 4.11 and Corollary 4.13]{Feitdraft} uses roots in
$\mu_4$, fixed by $\mathcal H_5$. The actual field and graph returns
and the source extension constructed above are retained, so the two
zero-colour models have the same comparison.

For nonzero colour with even inertia, a half-field exponent is odd
and acts on a colour of order five by $\pm2$. It cannot be restored
on a one-dimensional centre, whose finite action is by $\pm1$.
The relative normalizer $W(G_2)$ of a rank-six $E_6$ Levi has no
element of order four and cannot provide this restoration either.
The proper centralizer contains the original $D_4$ source, and the
remaining components are classical. Use the classical two-HC
source-extension comparison of
\cite[Proposition 8.6]{RuhstorferEtAlTowardsPublished} on that centralizer,
and the specified common source models for the mixed comparison.
Multiply both models by the same central colour line, then transport
them through full-centralizer induction and local Clifford induction.
The classical comparison concerns the source label. It does not
require its ambient $E_8$ degree to be five-prime. The source matrix,
colour and actual field return are common to the two transports.
The toral-defect trace and block-transport construction then uses the
same pair at the actual endpoint $M$.

For the latter block step, take a five-prime trace-test element
centralizing $D$. Since $C_X(D)=L$, its Weyl action on the
four-dimensional centre lattice is defined and finite. If its
field exponent is $k$, pointwise centralization of $D[5]$ gives
$w\equiv p^{-k}I\pmod5$. The scalar-congruence lemma
forces $w=\pm I$. When $f$ is even, $e_5(q)=2$ gives $f=2d$ with
$d$ odd and $p$ of order four modulo $5$. Consequently $k$ is
even. When $f$ is odd the outer field group already has odd order.
Thus every such test has odd outer image. On the odd five-prime
field layer the two real source extensions give the corresponding
real covering blocks, and tensoring both by the same quotient line
preserves their block correspondence. The stated trace criterion
then uses these tests for the whole field inertia, including its
five-part. The cited block-butterfly step transports the same pair
and its scalars to the required implementing groups. The preceding real-cover argument fixes the matching covers, and the same quotient twists give their mixed comparison and all coefficient choices.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-five-unipotent-e6}
Let $q\equiv-1\pmod5$. Each of the two unipotent five-blocks with cubic cuspidal source $\rho$ or $\bar\rho$ in a two-split Levi of derived type ${}^2E_6$ admits the source-labelled height-zero correspondence at $N_X(D)$. Its zero and nonzero colours have common mixed comparison functions, and its ordinary covering blocks match for every intermediate group and coefficient.
\end{proposition}
\begin{lemma}\label{lem:e8-five-E6-unipotent-nonzero}
Let $q\equiv-1\pmod5$, let $L$ have derived type ${}^2E_6$, and fix one cubic cuspidal source $\lambda\in\{\rho,\bar\rho\}$. Put $D=Z(L)^F_5$ and $M=N_X(D)$. For a nonzero colour $t$, the actual full centralizer is a proper Levi and the relative little group is $1$ or $C_2$. Its ordinary inertia is odd. Fixed-source cyclic-product extraction and actual full-centralizer and Clifford induction give the common mixed comparison on the original $(t,\eta)$ pair.
\end{lemma}
\begin{proof}
For $t\ne1$ put $K^*=C_{X^*}(t)$. The $E_6$ barrier makes
$K^*$ a proper Levi of derived type $E_6$, $E_6A_1$ or $E_7$. The
relative stabilizer $W_t\le W(G_2)$ is $1$ or $C_2$. The fixed
global and local labels are constructed from the same source, namely
\(\chi_{t,\eta}=\epsilon_X\epsilon_K
      R_K^X(\tau_t\mu_{t,\eta}),\;
 \psi_{t,\eta}=\operatorname{Ind}_{I_t}^{M}
      (\widehat\lambda\,\widehat\theta_t\eta),
 \; \eta\in\operatorname{Irr}(W_t).\)
The induction notation retains the actual finite source extension,
central gluing and Tits returns. The $d_1$ source anchor fixes the
specified block before the full-colour comparison is used. In
particular, \cite[Lemma 6.10(b)]{KessarMalleJordanDistribution}
identifies the four $E_6$-cusp Harish--Chandra labels and the two
cubic $E_8$ cusps in the zero-colour slice. The four fifth-root
cusps are not added to this slice.

The ordinary inertia of a nonzero colour is odd in the negative-torus model. Indeed, if $f$ is even, an odd field exponent
acts on the order-five colour direction by a scalar of order four.
The relative group $W(G_2)$ has element orders $1,2,3,6$, so it
cannot supply the required order-four restoration. If $f$ is odd,
the field group itself has odd order. Write the resulting inertia
order as $m$ and put $d=f/m$. The negative lift
$g=N F_p^d$ acts on $D$ by a scalar congruent to $1$ modulo $5$.
Its action on $D$ therefore has five-power order. It commutes with
$W(G_2)$ and preserves the orbit of $t$, that orbit has length
prime to five. The orbits of $\langle g\rangle$ on this transitive
$W(G_2)$-orbit all have the same size, hence size one. Thus $g$
fixes $t$, and the selected $K$, $L$ and source can be taken
$g$-stable with their actual field returns.

The comparison is made first inside $K$ with its fixed source
$\lambda$. Let $F_0=N F_p^d$, so $F_0^m=F$ and its restriction to
$K=\mathbf K^F$ is the selected ordinary inertia generator. For
$m>1$, use the cyclic permutation $\tau$ of $\mathbf K^m$ and the Steinberg map
$\widetilde F=\tau^{-1}\operatorname{diag}(F_0)$. A standard
parabolic radical $U$ can be chosen $F_p$-stable, and $U^m$ is
stable under $\tau$. The alternating cohomology of the associated
Deligne--Lusztig variety gives a virtual bimodule with the actual
cyclic action. The cyclic-product Mackey and parabolic-independence
step, using \cite{BonnafeMichelMackey}, identifies its restriction
to the base groups with the required Lusztig-induction virtual
bimodule. This identifies the base alternating character. It does
not require the cohomology to be concentrated in a single degree.
For $m=1$ there is no extension to extract.

Project on the right to the fixed source $\lambda$, and multiply
both sides by the same central colour line $\tau_t$ and its
restriction. Since $t$ is central in $K^*$, there is no sum over
the ambient $W(G_2)$-orbit in this internal calculation. The
$F_p$-stable radical also supplies the pure-field covariance needed
to transport the projector under a combined field--Galois restorer.
The actual finite restorer acts by conjugation in the induced
ordinary group. For $W_t=1$ or $C_2$, the corresponding virtual
relative multiplicity is
\(a_t=\pm\eta(1)^2=\pm1\)
in the selected model, retaining both source positions gives at most
the additional factor $2$. It is therefore prime to the odd inertia,
even when that inertia is divisible by three. The cyclic-product
construction extracts the internal relative extension using this
multiplicity. More precisely, write the invariant virtual character
in the extension torsor as $\sum_\xi b_\xi\Theta_0\xi$, with
$\sum_\xi b_\xi=a_t$, and choose $a_t^{-1}$ modulo the odd inertia
order $m$. The source construction selects
\(\Theta_0\prod_\xi\xi^{\,b_\xi a_t^{-1}}.\)
If the origin $\Theta_0$ is replaced by $\Theta_0\delta$, the
product contributes $\delta^{-a_ta_t^{-1}}$, cancelling the
additional $\delta$. Thus the selected relative extension is
independent of the origin and inherits the joint invariance of the
virtual character. The coefficients $b_\xi$ may be negative. The
construction does not require an individual cohomology degree to
be concentrated.

To handle the remaining mixed restorer, distinguish
the two little groups. If $W_t=1$, the same source is used directly
in the full-centralizer construction. If $W_t=C_2$, then
$N_{W(G_2)}(W_t)/W_t\cong C_2$. On the $E_7$ factor the
remaining action is inner-diagonal. On the $E_6A_1$ factor it uses
the fixed $E_6$ graph action and inversion on the central torus.
After the internal comparison, the relative extension choices form
a torsor under a subgroup of $\operatorname{Lin}(I)$ of odd order.
If the involution is $h$ and its translation is $c\in A$, the
cocycle relation is $c+h(c)=0$. The unique half $b=c/2$ satisfies
$b-h(b)=c$, so changing the torsor origin by $b$ removes that
translation. Equivalently $H^1(C_2,A)=0$ for this odd-order
coefficient group $A$. The internal conjugation and Tits return
remain in the associated models.

Signed full-centralizer induction and local Clifford
induction then transport the resulting common comparison back to the
original $(t,\eta)$ pair. The ambient orbit sizes $6$ or $12$ may
be divisible by three, as may the odd inertia order $m$, neither is
used as a denominator when the already constructed internal
extension is transported.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:e8-isolated-five-unipotent-e6}.
Let $L$ now have derived type $\,{}^2E_6$, and let
$\lambda=\rho$ or $\bar\rho$ be one of the two specified cubic
cuspidal sources. Their common local data are
\(D=Z(L)^F_5\cong C_n^2,\; M=N_X(D),\;
 M/L\cong W(G_2).\)
The two source blocks and their chosen roots are kept distinct. The
five-block distribution of \cite[Theorems 1 and 3.2]{KessarMalleJordanDistribution}
is used for this bad-prime source. The good-prime twin-union count is
not substituted for it. Its six
zero-colour labels consist of the four specified $E_6$-cusp
Harish--Chandra labels and the two $E_8$ cubic cusps
$E_8[\pm\theta]$. The four $E_8[\zeta_5^j]$ characters are treated
separately below, using their degree and Galois action.

Lemma~\ref{lem:e8-five-E6-unipotent-nonzero} treats all nonzero colours, retaining the fixed cubic source and actual induction.

At zero colour and odd inertia the relative degrees are $1$ or
$2$, giving the corresponding multiplicities $\pm1$ or $\pm4$. For
even inertia write $f=2d$ with $d$ odd. The four global labels in
the ordinary $E_6$-cuspidal Harish--Chandra series use the same
split $E_6$ source field model. The two $E_8$ cubic cusps use their
own cuspidal field models. In the spectral data these six
characters have values in $\mathbb Q(\zeta_3)$, their relevant
cohomological parity is even, and their eigenvalues lie in $\mu_6$.
The normalization on the field two-layer therefore uses roots in
$\mu_{12}\subseteq\mathbb Q(\zeta_3,i)$.

The source models make this normalization explicit. Let
$\omega_{\rm sp},\omega_{\rm tw}\in\mu_3$ denote the respective
cuspidal Frobenius eigenvalues for the split and twisted $E_6$
models. Choose three-power roots $b,a$ with
\(b^f=\omega_{\rm sp},\; a^{2f}=\omega_{\rm tw}.\)
They need not be equal. Since $f=2d$ and $d$ is odd,
$v_3(d)=v_3(f)$. The choices may be taken so that
$b^d,a^d\in\mu_3$. Thus the split source gives its field-two model
over $\mathbb Q(\zeta_3)$, and the twisted source retains the
order-four lift whose square is the actual graph operator. Changing
its finite graph class uses an order-two quotient line, introducing
at most a fourth root of unity. These are the source restrictions
used in \cite[Section 4, especially 4.9, 4.13 and 4.14]{Feitdraft}. The
cohomological parity and eigenvalue data are used for these six
specified characters.

On the local side the twisted $E_6$ source keeps this actual
order-four field return and finite graph matrix. The central
$-I\in W(G_2)$ acts by $\pm1$ in each rational relative model,
so a scalar $\alpha\in\mu_4$ can be chosen to match its actual
two-layer return. Both sides are
therefore described over $\mathbb Q(\zeta_3,i)$ with the same
source phase. A Galois actor stabilizing the chosen pair fixes
$\zeta_3$, while $\mathcal H_5$ fixes $i$. The field
models consequently give the same two-layer comparison. The odd
and two-primary relative extensions are then joined along the
coprime Hall factors of the cyclic inertia group, retaining their
actual internal returns.

For the block comparison, let $I$ be the ordinary inertia of the
selected pair and let $J$ be its Hall $\{2,5\}'$ subgroup. The
negative scalar corrector centralizes $D$ and preserves
the unipotent source, so the relevant root stabilizer maps onto
$J$. The root covers form a free $\operatorname{Lin}(J)$-torsor.
Here $W(G_2)_{\mathrm{ab}}\cong C_2^2$, whereas
$\operatorname{Lin}(J)$ has odd order. The source normalizer acts
trivially on this torsor. The unique difference line between the
two source covers is therefore corrected on the same pair. The
trace criterion and block-butterfly step then give the
ordinary intermediate and coefficient relations for each of the
two source blocks at $M=N_X(D)$, using the source covers and the actual cyclic-product operators constructed above.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-five-nonunipotent-e6}
In the second period at $5$, retain separately the four sources $\kappa_u\rho$, $\kappa_u\bar\rho$, $\kappa_3\rho$ and $\kappa_3\bar\rho$ of the $E_7A_1$ involution and ${}^2E_6{}^2A_2$ order-three heads. Each source block has the ordinary and mixed height-zero comparison at $M=N_X(D)$, with $D\cong C_{(q+1)_5}^2$ and its actual source inertia.
\end{proposition}
\begin{lemma}\label{lem:e8-five-E6-nonunipotent-centralizers}
For any of the four nonunipotent ${}^2E_6$ sources in Proposition~\ref{prop:e8-isolated-five-nonunipotent-e6}, put $D=Z(L)^F_5$ and $W_s=I_s/L$. If $1\ne t\in D^*$, its actual full centralizer is a proper Levi and its little group $(W_s)_t$ is trivial or $C_2$. The original source and central-dual line give the indicated global and local full-centralizer comparison.
\end{lemma}
\begin{proof}
For $1\ne t\in D^*$, the connected centralizer
$C=C_{X^*}(t)$ contains the $E_6$ root subsystem of $L^*$.
An irreducible component containing that subsystem can have
type $E_6$, $E_7$ or $E_8$. In semisimple rank eight the
remaining candidates are $E_7A_1$, $E_6A_2$ and
$E_6A_1^2$. The last has root-lattice determinant $12$ and
cannot embed in the unimodular $E_8$ lattice with integral
index. The first two have indices $2$ and $3$, a five-element
trivial on either root lattice is therefore trivial on the
whole lattice. The $E_8$ case similarly forces $t=1$.
Thus the nonzero centralizer has derived root type
\(E_6,\; E_6A_1,\;\text{or}\; E_7.\)
Their root-lattice determinants $3,6,2$ are squarefree, so
the corresponding root lattice is saturated in its rational
span inside the $E_8$ lattice. Every ambient root in that span
is therefore a root of $C$. A generic vector perpendicular to
the span identifies $C$ as a proper Levi. The negative
scalar mark makes it two-split. This is a statement about the
centralizer of the actual nonzero colour.

Write $W_s=I_s/L$ and $W_t=(W_s)_t$. In its rank-two action,
the determinant of $w-1$ for a nonidentity rotation has only
the prime divisors $2$ and $3$. A nonzero five-primary colour
cannot be fixed by such a rotation, and hence
$W_t=1$ or $C_2$. For the proper Levi $C_t$ dual to $C$,
let $\tau_t$ be its actual central five-primary line and
choose the indicated same-source character
$\mu_{t,\eta}$, with $\eta\in\operatorname{Irr}(W_t)$.
The two sides of the colour matching are
\(\chi_{t,\eta}=\epsilon R_{C_t}^{X}(\tau_t\mu_{t,\eta}),
 \;
 \psi_{t,\eta}=\operatorname{Ind}_{I_{s,t}}^M
       \bigl(\widehat\lambda\,\widehat\theta_t\,\eta\bigr).\)
Here $I_{s,t}$ is the actual source-and-colour inertia group.
The inclusion $C_{X^*}(st)\leq C_{X^*}(t)$ supplies the
signed irreducibility in the stated construction. Removing
the primary line on five-regular elements and using
\cite[Theorem 3.2]{KessarMalleJordanDistribution} with
induction transitivity anchors the character to the specified
block $B_\lambda$. Source uniqueness in the good-five proper
Levi gives the corresponding fusion correction. The remaining
choice is the actual $W_s$-orbit. In a rank-one fibre the
two labels are distinguished by their stated degree ratio
$q$ or $q^9$. The cubic conjugate source, central fibres and
Fong induction are transported with the label.
\end{proof}

\begin{lemma}\label{lem:e8-five-E6-nonunipotent-odd-layers}
Retain one of the four fixed sources in Proposition~\ref{prop:e8-isolated-five-nonunipotent-e6}, with coefficient field $K=\mathbb Q(\zeta_3)$ and the actual source inertia. The projected alternating-cohomology model gives the common comparison on its odd ordinary field layers. Every nonzero-colour ordinary inertia is odd. In the involution and cubic cases the stated source-orbit extraction retains the original pair, its Fong orbit and mixed restorer.
\end{lemma}
\begin{proof}
For the odd field layers, retain the source's actual
alternating-cohomology construction. Let $E$ be the ordinary
inertia of the selected pair, with odd order $m$, and put
$d=f/m$. In the negative marking take $F_0=NF_p^d$ with
$N^2=1$, so that $F_0^m=F$. On $X^m$ let
\(\widetilde F=\tau^{-1}\operatorname{diag}(F_0),\)
where $\tau$ is the cyclic shift of the factors. Choose the
specified $F_p$-stable parabolic radical $U$ for the
algebraic $E_6$ Levi. The alternating cohomology of the
Deligne--Lusztig variety for $U^m$ carries the actual
$(X\times L)\rtimes E$ action. For $m>1$,
\cite[Theorem~(4)]{BonnafeMichelMackey} is used under the
cyclic-factor hypothesis to identify its base restriction
with the required Lusztig-induction virtual bimodule.
This identification is on the base alternating character.
It does not assert an isomorphism of the full equivariant
complexes. The case $m=1$ needs no extension extraction.

Let $e_{\mathcal O}$ be the specified central projector for
the source orbit and induce the projected virtual character
from $(X\times L)\rtimes E$ to $(X\times M)\rtimes E$.
The pure-field covariance of the chosen radical and the
integer-valued cohomological character are used only when
the actual combined field--Galois actor preserves
$e_{\mathcal O}$. If its net multiplicity on
$\vartheta=\chi\boxtimes\psi^\vee$ is $a$ with
$(a,m)=1$, write the corresponding extension-torsor
combination as $\sum_\xi b_\xi\Theta_0\xi$ and choose
$a^{-1}$ modulo $m$. The source extracts
\(\Theta_0\prod_\xi\xi^{\,b_\xi a^{-1}}.\)
Changing the origin $\Theta_0$ changes the displayed
expression by the power $1-aa^{-1}$, hence not at all.
Under the stated joint invariance this is the common
relative extension. The construction permits virtual
multiplicities and does not assume that the character
degree is prime to $m$. Its upper block placement is
handled separately by the corresponding root-cover
comparison.

The extraction applies as follows. The ordinary field
automorphisms preserve the two cubic source characters
individually, so the coefficient projection of the joint
stabilizer of a fixed pair fixes $K=\mathbb Q(\zeta_3)$.
The involution source line is also fixed. For the
order-three packet, $q\equiv-1\pmod3$ forces odd $f$ and
$p\equiv-1\pmod3$. The negative field representative acts
as $-p^d$ on the cubic parameter and preserves its line.
At zero colour the indicated relative labels have distinct
degrees, and for the projector $\mathcal O=\{\lambda\}$
the net multiplicity is
\(a=\pm\eta(1)^2\in\{\pm1,\pm4\}.\)
It is therefore prime to every odd inertia order.

At nonzero colour the ordinary inertia is always odd.
Indeed, if $f$ is even then $\operatorname{ord}_5(p)=4$.
An odd field exponent returning a nonzero colour would
require an order-four action on its order-five quotient,
whereas elements of $W(G_2)$ have orders $1,2,3$ or $6$.
For odd $f$ the assertion is immediate. In the chosen
negative field model the odd inertia acts on $D$ by a
scalar congruent to $1$ modulo $5$, so its action has
five-power order and commutes with $W_s$. If it preserves
a $W_s$-orbit, its action on that transitive orbit is
semiregular and its order divides $\bigl(\lvert W_s\rvert/\lvert W_t\rvert\bigr)$, a
five-prime number. It therefore fixes the colour itself.
The same stable proper centralizer and source may then
be used in the construction.

For an involution source, $W_s=A_1^2$. At nonzero colour
take $\mathcal O$ to be the $W_s$-orbit of
$\lambda\theta_t$, keeping the chosen $\lambda$ and not
adding its other Fong-conjugate sources. A combined
field--Galois actor stabilizing the pair preserves this
orbit, with its actual restorer. Its coefficient
projection alone need not do so. The net multiplicity is
\(a=\pm\bigl(\lvert W_s\rvert/\lvert W_t\rvert\bigr)\,\eta(1)^2\in\{\pm4,\pm2\}.\)
No factor $3$ is inserted from the Fong index, because
the projector uses this one source orbit. The odd-inertia
extraction therefore applies to the whole fixed-source
orbit, including arbitrary allowed action on five-power
roots.

For an order-three source, $W_s=A_2$. If $W_t=1$, use
the full-centralizer induction and local Clifford
induction of the same $\lambda\theta_t$.
If $W_t=C_2$, the orbit multiplicity can be divisible
by $3$ and is not used in the preceding extraction.
The relevant reflection is the one in the $A_2$ subsystem
orthogonal to $E_6$. The lower derived type is
$E_6A_1$. The actual $\kappa_3$ extends there as a
central cubic line, and the two neutral labels are
\(\rho\otimes1_{A_1},\; \rho\otimes\operatorname{St}_{A_1},\)
with that line included. The two $A_1$ factors have
rational field models. Choose the same graph--field
extension of $\rho$ in the global and local source
models, using the indicated $K$-valued graph class of
\cite[Proposition 2.7]{DudasMalleExtended}. The
five-primary colour line is also the same unique
extension on the actual inertia. Thus the source phase
and the cubic and colour-line phases are compared on
the same section before full-centralizer induction.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:e8-isolated-five-nonunipotent-e6}.
The same two-split Levi of derived type $\!{}^2E_6$ also occurs
in four nonunipotent five-block sources. For the $E_7A_1$
involution parameter they are $\kappa_u\rho$ and
$\kappa_u\bar\rho$. For the negative $\!{}^2E_6{}^2A_2$
parameter of order three they are $\kappa_3\rho$ and
$\kappa_3\bar\rho$. The two cubic cusps and their blocks
are kept separately. With $n=(q+1)_5$, the actual local
data are
\[
 D=Z(L)^F_5\cong C_n^2,\;
 C_X(D)=L,\; M=N_X(D),\; M/L\cong W(G_2).
\]
For a fixed source $\lambda$, put $I_s=I_M(\lambda)$. In the
involution rows $I_s/L\cong A_1^2$ and $\bigl(\lvert M\rvert/\lvert I_s\rvert\bigr)=3$. In the
order-three rows $I_s/L\cong A_2$ and $\bigl(\lvert M\rvert/\lvert I_s\rvert\bigr)=2$. The
central five-defect and the actual Brauer roots are the
specified bad-prime data of
\cite[Lemma 6.9 and Propositions 6.10--6.11]{KessarMalleJordanDistribution}.
The four statements below use these nonunipotent sources.
The unipotent $s=1$ case above is separate.

Lemma~\ref{lem:e8-five-E6-nonunipotent-centralizers} gives the nonzero-colour centralizers and source comparison.

Lemma~\ref{lem:e8-five-E6-nonunipotent-odd-layers} gives the odd-layer comparisons, including all nonzero colours.

It remains to describe the zero colour of the
involution source when $f$ is even. Put $f=2d$ with
$d$ odd and $K'=K(i)$. The field constructions of
\cite[Corollaries 4.13 and 4.14]{Feitdraft} are used
respectively on the split and twisted $E_6$ cusp
factors. Their actual roots may be chosen to have
odd three-power order. After restriction to the
two-primary field layer their values lie in $\mu_3$.
If the selected finite graph class differs, its
quotient-line correction on the order-four layer
uses only $\mu_4$. Both resulting restrictions
are therefore $K'$-valued. The split factor's
two-layer field operator has order two. In the
twisted factor the corresponding operator has
order four and its square is the actual graph
operator.

The four global zero labels have the split $E_6$
cuspidal support with the specified quadratic line
and relative $A_1^2$ parameters $q^9$ and $q$.
The common source-field construction gives their
$K'$-valued extensions. On the local side the
quadratic source factor is retained on the actual
maximal-rank $E_7A_1$ subgroup and has value $1$
on the specified negative lift $N$. Pull the
twisted $E_6$ extension back through the actual
normalizer action, including any inner-diagonal
corrector. With $h=\Phi^d$, keep
\(h^2=N^{-1},\;
 \alpha^2=\eta(NL)^{-1},\; \alpha\in\mu_4,
 \; \eta\in\operatorname{Irr}(A_1^2).\)
The source matrix, rather than a formal identity,
realizes the graph and inner part of $N^{-1}$.
The pair's coefficient stabilizer fixes $\zeta_3$,
and $\mathcal H_5$ fixes $i$, so both selected
two-layer comparisons are trivial. The odd
relative extension and this two-layer extension
are aligned through the coprime Hall factors of
the cyclic ordinary inertia. This alignment uses
the same base pair and does not assert that all
extensions of the cubic cusps are rational.

For the block step, let $J$ be the Hall
$\{2,5\}'$ subgroup of that inertia. The stated
negative scalar corrector maps the centralizer of
the actual root $(D,c_\lambda)$ onto $J$. In the
involution rows it preserves $\kappa_u$ and
$\rho$, and in the cubic rows the negative sign
compensates the field inversion of $\kappa_3$.
The root-covering blocks form a free
$\operatorname{Lin}(J)$-torsor. The source
stabilizer acts through $W_s$, whose abelianization
is $C_2^2$ or $C_2$. It acts trivially on this
odd-order torsor. If $I_s<M$, Fong induction
is performed after fixing the source root and
retains its unique representative in each
normalizer orbit.

The resulting two block torsors have a unique
difference line. Naturality and the common mixed
comparison make that line fixed by the joint
stabilizer, extending it trivially over the
complementary Hall subgroup aligns the same
local model on the $J$ layer. The stated
toral-defect centralizer calculation reduces the
five-prime trace tests to that layer, and the normalized-trace criterion and block-butterfly transport
\cite[Lemmas 1.3 and 1.10]{ChenReduction} supply
the intermediate-block and coefficient relations.
This step uses the actual source root and does
not assume that the paired characters are real.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-five-unipotent-e7}
Let $q\equiv-1\pmod5$ and let $L$ be the maximal $E_7$ Levi with sources $\phi_{512,11}$ and $\phi_{512,12}$. The two source blocks of cyclic defect $D\cong C_{(q+1)_5}$ admit height-zero correspondences at $N_X(D)$ with the ordinary and mixed block relations. Both the zero-colour pairs and the nonzero inverse-colour orbits retain the highest-root return.
\end{proposition}
\begin{proof}
Take the specified maximal $E_7$ Levi $L$ and the two
two-cuspidal unipotent sources
$\lambda_{11}=\phi_{512,11}$ and $\lambda_{12}=\phi_{512,12}$.
They are not the ordinary cuspidal characters $E_7[\pm i]$. The
actual cyclic source data are
\(D\cong C_n,\; C_X(D)=L,\; M=N_X(D),\; M/L\cong C_2.\)
In the highest-root model take $\beta=e_7-e_8$. The
$E_7$ roots are perpendicular to $\beta$, and the primitive centre
cocharacter line is $\mathbb Z\beta$. The actual algebraic Levi is
\(\mathbf L=(E_{7,\mathrm{sc}}\times T_\beta)
       /\langle(z_7,-1)\rangle,
 \; z_7=\beta^\vee(-1).\)
The finite central fibre is retained. In defining characteristic
two the point $z_7$ is trivial, while the isogeny description is
still the one just displayed. Every root $\alpha$ outside $E_7$
has $\langle\alpha,\beta\rangle\in\{\pm1,\pm2\}$. A nonidentity
element of $D$ has five-power order, so none of these nonzero
root restrictions becomes trivial. The same calculation on the
dual centre line gives
\(C_X(v)=L\;(1\ne v\in D),\;
 C_{X^*}(t)=L^*\;(1\ne t\in D^*).\)
The normalizer acts faithfully on the one-dimensional centre line.
The highest-root representative supplies inversion, giving the
displayed quotient $M/L\cong C_2$. Thus its nonzero colour orbits
are the pairs $\{t,t^{-1}\}$. The fixed nonzero-colour pair is
\[
 \chi_t=\epsilon_X\epsilon_L R_L^X(\lambda_j\theta_t),\;
 \psi_t=\operatorname{Ind}_L^M(\lambda_j\theta_t),
 \; j\in\{11,12\},\; t\sim t^{-1}.
\]
The actual Brauer root identifies the block for each $j$. The degree formula gives
\(\lambda_j(1)_5=5n^7,\;
 \chi_t(1)_5=25n^7,\; \psi_t(1)_5=5n^7.\)
The rank-eight Levi has $|L|_5=5n^8$. Its central torus contributes
one factor $n$ in addition to $|E_7(q)|_5=5n^7$. The five-parts in
the display are consequently those prescribed by the common defect
$D$, rather than ambient five-prime degrees.

The local central-defect source has a concrete form. The
five-primary projection of the finite abelianization restricts to
an isomorphism on $D$. The central gluing has order prime to five.
Its kernel gives a direct decomposition
\(L=D\times L_0,\; c_{\lambda_j}=kD\otimes c_{0,j},\;
 \lambda_j=1_D\otimes\rho_{0,j},\)
where $\rho_{0,j}$ is the unique ordinary character of the
defect-zero source block $c_{0,j}$. The factor $L_0$ can still have
order divisible by five. The defect-zero statement concerns its
chosen block. Its central and rational diagonal fibres remain in
the source model.

The two block anchors can be read directly from this decomposition.
Because $t\ne1$, inversion has no fixed point on its colour orbit,
so the inertia of $\lambda_j\theta_t$ in $M$ is $L$ and the local
induction is irreducible. On a generator $v$ of $D$, the local
Mackey formula and the corresponding global generalized-decomposition
formula use the same Brauer character of $c_{0,j}$, multiplied by
$\epsilon_j(\theta_t(v)+\theta_t(v)^{-1})$. Five-power roots of
unity reduce to $1$, so this coefficient reduces to $2\epsilon_j$
and is nonzero. The column therefore identifies the same prescribed
root on both sides. On five-regular elements the colour is removed.
The $d^1$ compatibility of Lusztig induction gives the second anchor
from $R_L^X(\lambda_j)$, as in
\cite[Theorem 3.2]{KessarMalleJordanDistribution}. These statements
keep the two choices of $j$ separate.

The inversion restorer preserves $\lambda_j$. The pair is
real. Nonzero ordinary inertia is odd. For even $f$ an odd field
exponent acts by $\pm2$ on a nonzero order-five colour and cannot be
restored by the relative $C_2$ inversion. The same unique real
relative extension is used on both sides.

At zero colour the source distribution is fixed separately by
the two actual virtual identities of
\cite[Lemma 6.10(c)]{KessarMalleJordanDistribution}
\[
 R_L^X(\phi_{512,11})
    =\phi_{4096,11}-\phi_{4096,26},\;
 R_L^X(\phi_{512,12})
    =\phi_{4096,12}-\phi_{4096,27}.
\]
The two local extensions of each $\lambda_j$ use the corresponding
relative $A_1$ labels and signs. The two source blocks are not
interchanged inside a twin union. The cyclic-defect
description gives, for each of these two blocks, two nonexceptional
zero-colour labels and $(n-1)/2$ nonzero-colour labels. The count
is used after the preceding source and Brauer-root identification.

If $f$ is odd, use the unique real extensions on the odd field
inertia. If $f$ is even, write $f=2d$ with $d$ odd. Then $q$ is a
square, and $\lambda_j$ and the four displayed global zero-colour
characters are ordinary principal-series unipotent characters.
For the ordinary toral pair $(T,1)$, the principal-series field
model in \cite[Hypothesis 4.12(b), Corollary 4.13 and Proposition
3.3]{Feitdraft} takes $\omega=1$, cohomological exponent $k=0$ and
normalization root $1$. It gives rational field extensions of the
four global constituents and of the two $E_7$ source characters.
This is the ordinary principal-series construction. No
$E_7[\pm i]$ cuspidal field model is used. On the local side, pull the adjoint $E_7$ model
back along the actual conjugation action, $\lambda_j$ is trivial
on the derived centre, while the rational diagonal fibre remains
part of the model. A highest-root lift $n_\beta$ centralizes the
$E_7$ factor and satisfies
\(n_\beta^2=z_7,\; \omega_{\lambda_j}(z_7)=1,\)
where $\omega_{\lambda_j}$ is the central character of the source.
The lift can therefore act as $1$ on the source factor. The two relative
$A_1$ labels are then retained separately. To specify the full negative
mark, take the seven orthogonal $E_7$ roots
\(e_1\pm e_2,\; e_3\pm e_4,\; e_5\pm e_6,\; e_7+e_8,\)
and let $d_7$ be the product of their Tits representatives. In the
actual central fibre $d_7^2=z_7$ and $d_7$ commutes with $n_\beta$.
Thus $N=n_\beta d_7$ has $N^2=1$ and Weyl image $-I$. The
$d_7$ component acts through the same $E_7$ source matrix. The local two-layer normalization uses at most
a $\mu_4$ scalar and keeps the actual relation $\Phi^f=N^{-1}$.
Since $\mathcal H_5$ fixes $i$, the global and local two-layer
models have the same comparison on the selected pair. The field
inertia is cyclic, so its odd and two-primary Hall subgroups have
coprime orders. Choose the relative difference line on each factor,
extend it trivially across the complementary factor and multiply
the two corrections. This aligns both restrictions while preserving
the actual return, giving the zero-colour comparison. These are the specified even zero-colour models.
The separate $E_7[\pm i]$ combined-square-root construction is not
used for them. The cyclic-source construction keeps this pair and its Brauer root. Its normalized traces satisfy \cite[Theorem 4.4]{NavarroSpath}, which gives the ordinary intermediate-block and coefficient relations at the actual normalizer $M$.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-five-real-cyclic}
In the second period at $5$, the real cyclic sources on the highest-root $E_7$ Levi attached to the $E_7A_1$, split $E_6A_2$ and split $A_5A_2A_1$ heads admit the same-pair ordinary and mixed block comparison at $N_X(D)$. Each source retains its own central line, block and Brauer root.
\end{proposition}
\begin{proof}
The same highest-root Levi also supports the following real
nonunipotent cyclic sources in period two. For the $E_7A_1$
involution parameter there are two sources, the principal
labels $\phi_{512,11}$ and $\phi_{512,12}$ multiplied by the
specified quadratic line $\kappa_u$. For the split $E_6A_2$
parameter of order three, the two distinct sources have
neutral cores $\phi_{80,7}$ of $E_6$ and
$\phi_{321}\otimes\phi_{21}$ of $A_5A_2$. For the split
$A_5A_2A_1$ parameter of order six, the source is
$\kappa_u\lambda_a$, where $\lambda_a$ is the cubic source
with $A_5A_2$ core. Each source retains its own block and
Brauer root, having the same Levi does not identify the blocks.

For any one of these sources write $\lambda$ for its actual
central-defect character. The highest-root calculation above
gives $D=C_n$, $C_X(D)=L$, $M=N_X(D)$ and $M/L=C_2$. The
normalizer fixes $\lambda$. For nonzero dual colour $t$,
write $\theta_t$ for its primary linear character and set
\(\chi_t=\epsilon_X\epsilon_L R_L^X(\lambda\theta_t),\;
 \psi_t=\operatorname{Ind}_{L}^{M}(\lambda\theta_t),
 \; t\sim t^{-1}.\)
The full-centralizer construction of
\cite[Proposition 7.2 and Corollary 7.3]{GMdraft} is used with
$C_{X^*}(st)\leq L^*$ and the same actual source on both sides.
The zero colour gives the two relative $A_1$ labels. Their
source induction lies in the specified block $B_\lambda$ by
\cite[Theorem 3.2]{KessarMalleJordanDistribution}. For
$t\ne1$, the primary line is trivial on five-regular
elements, so
\(d^1\chi_t=\epsilon_X\epsilon_L\,d^1R_L^X(\lambda).\)
The nonzero restriction anchors $\chi_t$ in that same
single block. On the local side the prescribed Brauer root
$(D,c_\lambda)$ determines the corresponding block of $M$.
The two zero labels and the $(n-1)/2$ inverse pairs of
nonzero colours give the cyclic-block count
$2+(n-1)/2$ after these source and root identifications.
Their height-zero degree parts are
$\chi_t(1)_5=25n^7$ and $\psi_t(1)_5=5n^7$.

Each source in this list is real and is fixed by the marked
normalizer. For a nonzero colour, $n_\beta$ inverts the
primary line, so the two matched characters are real. If
$f$ is even, an odd field exponent acts by $\pm2$ on a
nonzero order-five colour, while the relative group can only
restore it by $\pm1$. Thus its ordinary field inertia is odd.
When $f$ is odd the whole outer field group is odd. The same
real relative extension is then used on both sides. No
five-prime-degree assumption is made in this comparison.

At zero colour, the two global constituents have different
generic degrees, so field and coefficient transport preserves
their individual labels when it preserves $\lambda$. Their
local partners use the two extensions across $M/L$. On the
adjoint $E_7$ source factor the chosen operator for $n_\beta$
is $1$. If $\kappa_u$ occurs, use the genuine extension
$\widehat\kappa_u(n_\beta)=1$ while keeping
$n_\beta^2=u$ in the actual group. When $f$ is even, the
ordinary principal-series and opposite-parabolic
models give rational field extensions of the selected global
zero constituents and of the source. For a local relative
label $\eta\in\operatorname{Irr}(C_2)$ choose
$\alpha\in\mu_4$ satisfying
\(\alpha^f=\eta(n_\beta L)^{-1}.\)
This retains the marked field relation
$\Phi^f=n_\beta^{-1}$. The local field values lie in
$\mathbb Q(i)$, which is fixed by $\mathcal H_5$. The
comparison is made for the required joint stabilizer, with
the actual source and block root. When $f$ is odd, the same
zero-colour pairs use their real odd-inertia extensions.
Apply \cite[Lemmas 1.3 and 1.10]{ChenReduction} to their equal normalized traces and common mixed comparison. The same pair then has all intermediate-block relations. The nonreal cubic-cuspidal sources require their
own common phase and are not included in this real argument.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-five-cubic-cyclic}
For the two cyclic sources in the split $E_6A_2$ order-three packet in the second period at $5$, let $\tau$ be either cubic cuspidal character of split $E_6$. The corresponding source block admits the height-zero comparison at $N_X(D)$ with common mixed functions and all ordinary intermediate-block relations. The construction retains the common phase of $\tau$ and its two distinct inducing central lines.
\end{proposition}
\begin{proof}
For the two remaining cyclic sources in the split $E_6A_2$
order-three packet, let $\tau$ be one of the two ordinary
cuspidal unipotent characters of split $E_6$, with value field
$K=\mathbb Q(\zeta_3)$. Field and graph automorphisms preserve
each chosen $\tau$, while the nontrivial automorphism of $K$
interchanges the two choices. The $E_7$ source $\lambda_\tau$
has ordinary cuspidal support
$\mu_7=\epsilon_7\tau$ on an $E_6$ Levi, full-centralizer
induction from that support is irreducible. At zero colour,
the global support is $\mu_8=\epsilon_8\tau$ on the same
$E_6$ root subsystem in $E_8$. Its ordinary relative group is
$A_2$. The two cyclic-block labels correspond to the trivial
and Steinberg labels of the neutral $A_2$ factor. The
$\phi_{21}$ label is the separate defect-zero constituent.
This ordinary support is the one specified in
\cite[Propositions 12.5 and 12.6]{Feitdraft}. The characters
$\epsilon_7$ and $\epsilon_8$ live on different finite
Levis and are retained separately.

We use one extension of the common $E_6$ factor to compare
the two supports. If $p\equiv1\pmod3$, let $a=F_p$ on the
adjoint $E_6$ factor and choose a genuine extension
$\widehat\tau$ to $E_{6,\mathrm{ad}}(q)\rtimes\langle a\rangle$.
Pull it back to the two actual source groups and multiply by
the respective extensions of $\epsilon_i$, taking their value
on the field generator to be $1$.

If $p\equiv-1\pmod3$, the split parameter conditions force
$f$ even. For $i=7,8$ take the specified prime-field Tits
representative $n_i$ of $w_{0,i}w_{0,E_6}$ and put
$h_i=n_iF_p$. On the common adjoint $E_6$ factor the action
is $a=\delta_{E_6}F_p$, up to an actual inner-diagonal
corrector $x_i$. Choose one genuine extension of $\tau$ to
$E_{6,\mathrm{ad}}(q)\rtimes\langle a\rangle$, and use the
actual homomorphisms
\(L_i\langle h_i\rangle\xrightarrow{\pi_i} E_{6,\mathrm{ad}}(q)\rtimes\langle a\rangle,
 \; \pi_i(h_i)=x_i a.\)
The connected centres give the stated adjoint quotient on
each $L_i$. The power relation is retained, namely $(x_i a)^f$
and $\pi_i(h_i^f)$ induce the same inner action, and the
adjoint $E_6$ factor is centreless, so the two elements
agree. The Tits return $h_i^f$ is two-primary, while
$\epsilon_i$ has order three and is $h_i$-stable.
Consequently $\epsilon_i$ extends with value $1$ on $h_i$.
The two source extensions are
\(\widehat\mu_i=\widehat\epsilon_i\,(\widehat\tau\circ\pi_i),
 \; i=7,8.\)
The source matrices on the actual inner and central returns
are preserved by these maps.

For $\sigma$ fixing $K$, the cyclic extension torsor defines
a quotient line $a_\sigma$ by
\(\widehat\tau^{\,\sigma}=\widehat\tau\,a_\sigma.\)
This line is not assumed trivial. The source calculations
using \cite[Propositions 4.9 and 4.16]{Feitdraft} transport
the same line through the two ordinary inductions, namely
\(\widehat\lambda_\tau^{\,\sigma}
    =\widehat\lambda_\tau\,a_\sigma,\;
 \widehat\chi_{0,\eta}^{\,\sigma}
    =\widehat\chi_{0,\eta}\,a_\sigma.\)
The two quotient lines are identified through the actual
field quotients. The statements concern the selected
isotypic components and do not require their multiplicities
to be one. A joint stabilizer of an individual pair must
fix $K$. A coefficient automorphism inverting $\zeta_3$
exchanges the two $\tau$ sources, whereas the ordinary
field automorphisms preserve each of them.

On the local side the finite extension is pulled back from
the adjoint $E_7$ source model, with $n_\beta$ acting as
$1$ on the source factor and $n_\beta^2=u$ retained. For
$\eta\in\operatorname{Irr}(C_2)$ choose
$\alpha\in\mu_4$ with
$\alpha^f=\eta(n_\beta L)^{-1}$. Since $\mathcal H_5$
fixes $\mu_4$, this relative-label factor adds no new
coefficient comparison. The local comparison is the same
$a_\sigma$ as the global one. The two extensions need not
be individually fixed by $\mathcal H_5$. For nonzero
colour, the full-centralizer induction and the local
Clifford induction use the same $\lambda_\tau\theta_t$.
The block anchor and cyclic count are those displayed above.
Coefficient transport which exchanges $\tau$ transports
the complete source, root and block along with the pairing.

The block upgrade for this nonreal case uses the actual
cyclic root, not a real-block normalization. Let $I$ be the
ordinary field inertia and $J$ its Hall
$\{2,5\}'$ subgroup. Put $Y_J$ for the preimage of $J$,
$H_J=N_{Y_J}(D)$ and $C_J=C_{Y_J}(D)$. The negative
scalar correction on the rank-one centre gives
\(C_J/L\cong J,\; H_J/C_J\cong C_2.\)
The central-defect source block has one simple character
after factoring out $D$. Since $J$ is cyclic of order prime
to five, its extensions form a free
$\operatorname{Lin}(J)$-torsor. The same is true for the
corresponding covering blocks. The $C_2$ action on this
torsor is a translation by an element of odd order, so it
is trivial. Brauer correspondence and the stated
generalized Harris--Kn\"orr correspondence then give
matching covering-block torsors on the two sides.

For the already chosen full mixed pair, let $E$ and $F$ be
the two covering blocks on the $J$ layer. Their torsor
structure gives a unique $\delta_J\in\operatorname{Lin}(J)$
with
\(E=\operatorname{HK}(F\otimes\delta_J).\)
The common mixed comparison and naturality of the block
correspondence make $\delta_J$ fixed under the joint
stabilizer. Extend it trivially across the complementary
Hall subgroup of $I$ and twist the same local model by that
line. This aligns the block on the $J$ layer without changing
the common comparison. The toral-defect
centralizer calculation puts the relevant five-prime trace
tests in that layer. The normalized-trace criterion and block-butterfly transport of
\cite[Lemmas 1.3 and 1.10]{ChenReduction} then supply the
stated intermediate-block and coefficient relations. The
argument uses the actual cyclic root and the same mixed pair.
It does not infer a real anchor from cyclic defect.
\end{proof}

\begin{lemma}\label{lem:e8-isolated-five-fifth-root-block}
For $q\equiv\epsilon\pmod5$, with $\epsilon\in\{1,-1\}$, the four unipotent characters $E_8[\zeta_5^j]$, $1\le j\le4$, belong to the principal five-block of $E_8(q)$.
\end{lemma}
\begin{proof}
We now identify the four unipotent characters
$\chi_j=E_8[\zeta_5^j]$, $1\le j\le4$, for both periods
$q\equiv\epsilon\pmod5$, $\epsilon\in\{1,-1\}$. Put
$a=v_5(q-\epsilon)$ and $n=5^a$. Their common degree
in \cite[Section 13.9]{CarterFiniteLie} is
\refstepcounter{equation}\label{eq:e8-fifth-root-degree}\(\chi_j(1)=
 \frac{q^{16}\prod_{d\in\{2,8,12,14,18,20,24,30\}}(q^d-1)}
      {5\Phi_5(q^4)\Phi_5(q^6)}.\)
Since $q^4\equiv q^6\equiv1\pmod5$, the lifting-the-exponent
formula gives
\(v_5(\Phi_5(q^4))=v_5(\Phi_5(q^6))=1.\)
Comparing \eqref{eq:e8-fifth-root-degree} with the $E_8$ order
formula gives
\(v_5\bigl(|X|/\chi_j(1)\bigr)=3,
 \; v_5(|X|)=8a+2.\)
In particular, these characters cannot be placed in defect-zero
blocks simply because they are cuspidal.

The unipotent-block classification gives the nonprincipal
positive-defect sources of types $D_4$, $E_6$ and $E_7$, with
abelian defect orders $n^4$, $n^2$ and $n$, respectively. By the
height-zero theorem for blocks with abelian defect, every character
in one of these blocks has absolute five-defect equal to the
five-valuation of its block defect. Thus absolute defect $3$
excludes the $D_4$ and $E_6$ sources, since $3$ is neither $4a$
nor $2a$. It excludes an $E_7$ source unless $a=3$.

For the remaining numerical possibility, let $\tau$ fix all
five-prime roots of unity and invert all five-power roots. The
cyclic-defect Galois description says that in an odd-prime
cyclic block of inertial index two the nonexceptional characters
are five-rational, while exceptional characters are indexed by
inversion orbits on $\operatorname{Irr}(D)\setminus\{1_D\}$, see
\cite[Section 3.2]{HungSchaefferCyclic}.
Hence $\tau$ fixes each ordinary character of such a block. In the
present $E_7$ source the inertial index is two. On the other hand,
the Frobenius-eigenvalue data give
$\zeta_5^j\in\mathbb Q(\chi_j)$, and the Galois action on that
eigenvalue sends it to $\zeta_5^{-j}$. Thus $\tau$ does not fix
$\chi_j$, by \cite[Lemma 3.3]{SrinivasanVinrootGalois}, and the
cyclic $E_7$ block is excluded also when $a=3$.
This uses containment of $\zeta_5^j$ in the character field, not an
assertion that the whole field is exactly $\mathbb Q(\zeta_5)$.

The block classification and the preceding cyclic-block Galois exclusion exhaust the nonprincipal possibilities. Consequently all four characters belong to the principal five-block. Their height there is
\(h(\chi_j)=(8a+2)-3=8a-1>0.\)
They therefore do not add labels to the principal block's
height-zero correspondence. The degree and Galois calculation is
independent of the two cubic-source blocks treated above.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-five-one-period-source}
Let $X=E_8(q)$ with $5\mid q-1$, and let $(L,\lambda)$ be an ordinary one-period source. Put $D=Z(L)_5$ and $W_\lambda=N_X(L,\lambda)/L$. Suppose that $C_X(D)=L$, $5\nmid|W_\lambda|$, and $L=D\times L_0$, where $\lambda$ is inflated from a defect-zero character of $L_0$. Suppose also that every character in $b_L(\lambda)$ is ordinary cuspidal and that $[D,W_\lambda]=D$. The common integral source corner and its actual field operators then give the ordinary intermediate-block relation on the same mixed height-zero pair, including all inverse-factor coefficients.
\end{proposition}
\begin{proof}
Suppose that $5\mid q-1$, and take an actual one-period source
$(L,\lambda)$ from the specified bad-prime classification. The
following reduction applies when its central-defect data
have
\(D=Z(L)_5,\; C_X(D)=L,\;
 5\nmid \bigl(\lvert N_X(L,\lambda)\rvert/\lvert L\rvert\bigr).\)
The equivariant calibration also uses the following
additional hypotheses, namely the actual decomposition $L=D\times L_0$,
the defect-zero character $\lambda_0$ of $L_0$ with
$\lambda=\operatorname{Inf}(\lambda_0)$, the ordinary cuspidality
of the characters in $b_L(\lambda)$, and $[D,W_\lambda]=D$, where
$W_\lambda=N_X(L,\lambda)/L$. These properties are used only for
sources for which they have been identified, quasi-central defect
alone is not substituted for them. If the actual source is $L=X$
with $D=1$, the corresponding defect-zero step is the identity.

For the ordinary $F$-stable parabolic with Levi $L$ and radical
$U$, the group $U$ has order prime to $5$, so $e_U$ is integral.
The local block is the product of the central $D$-part with the
defect-zero matrix block of $\lambda_0$. Its ordinary characters
are $\lambda\vartheta$ for $\vartheta\in\operatorname{Irr}(D)$.
Their cuspidality makes the proper Harish--Chandra restrictions
vanish on the nonnormalizer double cosets. Together with
$C_X(D)=L$, these verify the source-algebra hypotheses of \cite[Theorem 3.4 and Corollary 3.6]{PuigChevalleySource}. The normalizer construction uses the same
local point and the same $D$-interior source algebra. The
defect-zero matrix factor and its actual projective normalizer
intertwiners are retained on both sides.

Write $I=N_X(L,b_L(\lambda))$ and $W=I/L$ for the inertia group in
that source construction. Since the characters of this block are
$\lambda\vartheta$ with $\vartheta\in\operatorname{Irr}(D)$,
$\lambda$ is the unique one trivial on $D$. Thus an element
stabilizing the block also stabilizes $\lambda$, and this $W$ is
the stated $W_\lambda$. The correspondence of these hypotheses
with the source-algebra construction of \cite[Section 3, Theorem
3.4 and Corollary 3.6]{PuigChevalleySource} is as follows. The
centralizer hypothesis gives $C_X(D)=C_L(D)=L$. The chosen local
block is nilpotent, with source the central group $D$ and the
defect-zero matrix factor of $\lambda_0$. Finally, on a
nonnormalizer double coset, ordinary cuspidality makes the relevant
proper Harish--Chandra restriction vanish. The corresponding
integral lattice map is zero as well, since the lattice is
torsion-free and $e_U$ is integral. The same local point and
normalizer cocycle are used on both sides of the source-algebra
comparison.

After removing the common matrix factor, the global and local corners $C_X,C_M$ have the same graded
reduction
\(C_*/J(\mathcal O_\lambda D)C_*\cong k_\lambda^{\alpha}W.\)
Here $\alpha$ is the factor set of the chosen $\lambda_0$
intertwiners. It is not assumed trivial. As $5\nmid|W|$, the
coprime lifting replaces the pro-$5$ part of the unit
cocycle by a common finite $5'$ central extension $\widehat W$.
The two lifts of the same residue extension are aligned through
the normalizing pro-$5$ kernel. More explicitly, the common residue
intertwining operators determine the cocycle $\alpha$ and its
inertial extension. The pro-five part of the unit cocycle is removed
using the five-prime order of $W$, and the remaining finite
five-prime central extension is denoted $\widehat W$. In the specified
normalizing-unit extension, lifts inducing the same residue
identification are conjugate by the pro-five kernel centralizing
$D$. The resulting source-algebra map
\(C_M\xrightarrow{\alpha_0} C_X,\; \alpha_0|_D=\operatorname{id}_D,\)
uses the same source matrix on both sides. This is
the specified calibration of the chosen source model, not an
assertion that an arbitrary Morita equivalence is automatically
field- or Galois-equivariant.

For the Hall $5'$ part $E'$ of the cyclic field inertia, the same
finite-cover construction includes the actual field intertwiners.
The quotient generated by $\widehat W$ and $E'$ is still five-prime,
so the same lifting and conjugacy step aligns these field operators
with $\alpha_0$ on the whole of $E'$. Their projective source factors
agree in the two corners and cancel in the relative bimodule. The
source extension may involve
high $2$-power roots which need not be fixed separately by
$\mathcal H_5$. The two sides retain the same roots and returns.
The ordinary Hecke parameter $\sqrt q$ has its own normalization.
It is rational if $q$ is a square, and otherwise $f$ is odd and
$q\equiv1\pmod5$ forces $p\equiv1\pmod5$, giving the $\mathcal H_5$-fixed quadratic field. In the nonsquare case
$\mathbb Q(\sqrt q)=\mathbb Q(\sqrt p)$, and quadratic reciprocity
gives $(p/5)=1$, so the fifth-power action on five-prime roots fixes
$\sqrt p$. This observation concerns
the Hecke parameter and does not replace the common source-phase
comparison.

For the normal field-$5$ layer, the determinant normalization is
performed on the relative module $\pi$ of $D\rtimes\widehat W$,
not on an ambient character whose degree may be divisible by $5$.
The stated hypotheses give $d=\pi(1)$ prime to $5$ and
$\det\pi|_D=1$. Indeed, Clifford theory over the abelian normal
subgroup $D$ expresses $d$ using an inertia index and a projective
degree for a subgroup of the five-prime group $\widehat W$, so $d$
is five-prime. The determinant restricted to $D$ is a
$W$-invariant linear character, $[D,W]=D$ forces it to be trivial.
If the two lifts differ by a unit $u$ congruent to
$1$ modulo the maximal ideal, their common normalization is
\(a=(\det\pi(u))^{1/d},\;
 U_\pi=a^{-1}\pi(u),\; \det U_\pi=1,\)
where $a$ is the unique $d$th root in the corresponding principal
unit group. In the cyclic relation the remaining central
pro-$5$ scalar has $d$th power $1$ and hence is $1$. Reinstating
the common source matrix leaves the prescribed comparison factors,
field returns and centralizer scalars on the same pair of models.

The Hall-layer Brauer image and Harris--Kn\"orr square keep the same maximal root. On the remaining normal field-$5$ layer, a stable block has a unique covering block, and the relative determinant normalization above retains the same pair. Lemma~\ref{lem:common-dade-error} carries these normal-layer identities to every intermediate subgroup and inverse-factor coefficient. Finally, \cite[Lemma 1.10]{ChenHTriples} returns the actual implementing ambient with its common centralizer scalar. It applies to
the specified proper $D_4$, $E_6$, $E_7$ sources and other actual
sources only when their individual source data satisfy the above
hypotheses. It does not cover a relative group whose order is
divisible by $5$. The toral heads are treated next.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-five-split-toral-heads}
Let $X=E_8(q)$ with $5\mid q-1$, and let $T$ be the split maximal torus. The principal toral head and the seven nonprincipal toral heads admit the height-zero comparison at $M=N_X(T)$, with $N_X(P)\le M$. On the original mixed pair, the source-preserving tests have matching block labels and the root-moving tests have zero normalized trace, giving all ordinary intermediate-block relations.
\end{proposition}
\begin{lemma}\label{lem:e8-split-toral-corner-blocks}
Let $X=E_8(q)$ with $5\mid q-1$, and take one of the toral sources in Proposition~\ref{prop:e8-isolated-five-split-toral-heads}. With $e=e_\theta e_U$, the modular corner $H=ekXe$ has the stated single-block property. If a cyclic $5'$ field group $J$ fixes $A=T_5$ and preserves the pinned source data, its covering blocks are labelled by the same $\Irr(J)$ on the global and local corners.
\end{lemma}
\begin{proof}
Let $(\mathcal O,K,k)$ be a sufficiently large complete $5$-modular
system. For the unipotent radical $U$ of the chosen Borel put
\(e=e_\theta e_U,\; H=e kXe.\)
Here $e_\theta$ is formed using the $5'$-group $T_0$, not by averaging
over the $5$-part of $T$. In the Bruhat presentation, $H$
is a free $kA$-module with basis $\{T_w\mid w\in W_s\}$, and
\refstepcounter{equation}\label{eq:e8-five-toral-augmentation}\(T_w a=w(a)T_w\;(a\in kA).\)
The source cocycle and the actual lifts are retained in the relative
algebra. Let $I$ be the augmentation ideal of $kA$ and set $R=IH$.
Equation \eqref{eq:e8-five-toral-augmentation} makes $R$ a two-sided
ideal, and the nilpotence of $I$ makes $R$ nilpotent. In this
presentation its first two layers are
\(H/R\cong k^{\alpha}W_s,\;
 R/R^2\cong (I/I^2)\otimes_k k^{\alpha}W_s.\)
The congruence $q\equiv1\pmod5$ kills the rank-one coroot-sum term
in this quotient. No division by $q-1$ in $k$ is involved.

The reflection-lattice action of $W_s$ on $V=I/I^2$ is
faithful. The split torus gives the reduction of the rank-eight
integral reflection lattice, and the kernel of reduction modulo $5$
in $\operatorname{GL}_8(\mathbb Z_5)$ has no nontrivial finite-order
element. For the latter assertion, if $w\equiv I\pmod5$, the
five-adic logarithm converges on $w$. If $w^r=I$ for some positive
$r$, then $r\log w=0$. The ambient matrix algebra over
$\mathbb Q_5$ has characteristic zero, so $\log w=0$ and the
five-adic exponential gives $w=I$. Thus the conclusion applies even
when the order of $w$ is divisible by five. If $z$ is a central idempotent of $H$, write its image in
$H/R$ as $\bar z=\sum_w a_wT_w$. For every $v\in V$, taking the
image of $[z,v]=0$ in $R/R^2$ yields
\(\sum_{w\in W_s}a_w\bigl(w(v)-v\bigr)T_w=0.\)
The displayed basis and faithfulness force $a_w=0$ for $w\ne1$.
Thus $\bar z$ is a scalar idempotent, hence $0$ or $1$. If
$\bar z=0$, then $z\in R$ and idempotence gives $z=z^j\in R^j$
for every $j$, hence $z=0$. If $\bar z=1$, the same argument
applied to $1-z$ gives $z=1$. Consequently the corner is
indecomposable. This calculation does not require $5\nmid |W_s|$.
The cases with $|W_s|_5=5$ and the principal case with
$|W_s|_5=25$ are included in the same calculation.

Suppose first that a cyclic $5'$ field group $J$ fixes $A$ pointwise
and preserves $\theta$, $U$ and the pinned Bruhat generators. Then
\(e k(X\rtimes J)e\cong H\otimes_k kJ.\)
For $\xi\in\operatorname{Irr}(J)$ the corresponding summand
$H\otimes e_\xi$ is indecomposable. Hence $ee_\xi$ belongs to a
unique covering block, denoted $B_\xi$. The explicit Brauer anchor
uses $C_U(A)=1$ and $|U|=q^N\equiv1\pmod5$, namely
\(\operatorname{Br}_A(e_U)=1,\;
 \operatorname{Br}_A(e)=e_\theta,\;
 \operatorname{Br}_A(ee_\xi)=e_\theta e_\xi.\)
In $C_{X\rtimes J}(A)=T\rtimes J$ the last idempotent is the
source-cover idempotent defined by the extension of $\theta$ trivial
on $J$ and by $\xi$. Thus the Brauer pair $(A,c_\xi)$
identifies $B_\xi$. On the local side the same $\theta$, $J$ and
$\xi$ specify the same pair, which is followed along the actual
defect $P$. This is the source-level block identification for the
positive Harish--Chandra constituents, including nonzero
$5$-colours. It does not replace the actual local source data.
\end{proof}

\begin{lemma}\label{lem:e8-split-toral-characteristic-zero-transport}
Retain the split toral source and corners of Lemma~\ref{lem:e8-split-toral-corner-blocks}. The pinned characteristic-zero Bruhat intertwiners transport the same relative labels with their actual multiplication and field-return relations. For an opposition-field generator, the longest-Bruhat intertwiner and its specified norm give the corresponding source-preserving comparison without changing the chosen pair.
\end{lemma}
\begin{proof}
We next record the characteristic-zero transport used for the same
labels. In the notation of \cite[Proposition 7.271]{GMdraft}, let
$v=\sqrt q$, let $n_i$ be the pinned Tits lift of a simple
reflection $s_i$, and put $h_i=\alpha_i^\vee(-1)$. For a full
torus weight $\vartheta$ set
\[
 c_\vartheta=\vartheta(\rho^\vee(-1)),\;
 d_i(\vartheta)=\vartheta(h_i),\;
 b_i(\vartheta)=
 \frac{\sqrt{d_i(\vartheta)}\,c_\vartheta}
      {c_{s_i\vartheta}}\in\{1,-1\}.
\]
The identity $s_i\rho^\vee=\rho^\vee-\alpha_i^\vee$ gives
$b_i(s_i\vartheta)b_i(\vartheta)=\vartheta(h_i)$. Thus the
normalized local operators $B_i e_\vartheta=b_i(\vartheta)n_i
e_\vartheta$ satisfy $B_i^2=1$. Their braid relations follow by
telescoping the $c$-factors along a reduced word. On the global
side take $a_i=q e_U n_i e_U$ and
\(A_i e_\vartheta=b_i(\vartheta)v^{-1}a_i e_\vartheta,\;
 A_i^2e_\vartheta=e_\vartheta+
 \mathbf1_{\vartheta\circ\alpha_i^\vee=1}
 (v-v^{-1})A_i e_\vartheta.\)
The based specializations at $v=\sqrt q$ and $v=1$ are the global
and local algebras respectively. Their based transport fixes the
weight idempotents and sends each transporter to the one with the
same index. For a pinned field subgroup $D$, it extends on crossed
components by
\(x[d]\longmapsto\Psi(x)[d]\;(d\in D).\)
Consequently a linear character of $D$ twists the two extensions
by the same scalar. This is the principal-series transport on the
chosen source family. The separate modular corner and Brauer-pair
argument above is what identifies the covering blocks. In
particular, the characteristic-zero weight idempotent here is not
an average over $A$ in $\mathcal O$.

For a centralizing opposition-field generator $g=\nu F_p^k$, the
source instead uses the longest-Bruhat intertwiner because $g$
interchanges $U$ and its opposite. Keep the chosen lift with
$\nu^2=1$ and the field and $Q$-compatibility, and write
$m=|J|$, with $5\nmid m$. Take the product of the rank-one Bruhat intertwiners of \cite[7.271]{GMdraft}, without division by $q-1$, and compose it with the field operator. The longest-braid relation centralizes the simple braid generators, and $g$ fixes $A$ pointwise. Thus the resulting unit $u_g$ centralizes $H$ and satisfies
\(\operatorname{Br}_A(u_g)=g,\;
 u_g^m\equiv1\pmod{(5,I)}.\)
The first equality uses the $q$-power normalization. The
unique $m$th root $r$ of $u_g^m$ in the indicated central pro-$5$
neighbourhood gives
\(g^\sharp=u_g r^{-1},\;
 (g^\sharp)^m=1,\;
 \operatorname{Br}_A(g^\sharp)=g.\)
The root is unique because the $m$th-power map is invertible on
this complete pro-five unit group when $5\nmid m$. It is congruent
to $1$ in the defining neighbourhood, so its Brauer image is $1$.
Thus the normalization changes the crossed operator without changing
the chosen root label.
Accordingly the same $e_\xi$ and Brauer-pair identification apply
to this normalized crossed corner. The source also requires the
specified compatibility with the characteristic-zero pairing. In
the $q=1$ deformation, $g^\sharp$ and the local $g$ have the same
specialization, and the ratio on a simple multiplicity space is an
$m$th root of unity specializing to $1$. Since $5\nmid m$, the
reduction map is injective on $m$th roots of unity. An $m$th root in
the principal-unit group must be $1$. The normalization
therefore identifies the two operators. The same
$q^{1/2}\equiv1\pmod5$ branch and Tits transport are used on both
sides. The same Bruhat product, its unique principal-unit root and the common Tits specialization therefore identify the global and local finite-order operators. Their subgroup restrictions and moved-source transports use this same normalization.
\end{proof}

\begin{lemma}\label{lem:e8-split-toral-moving-root-traces}
Let $B$ be a $5$-block of $X\unlhd Y$ with defect group $P$, and let $\chi\in\Irr_0(B)$ extend to $\widehat\chi\in\Irr(Y)$. If a $5'$-element $x\in C_Y(P)$ satisfies $P\in\operatorname{Syl}_5(C_X(x))$ and fixes no maximal Brauer root $(P,c)$ of $B$, its normalized trace has zero residue in the block-trace criterion. This applies on both sides to the root-moving tests in the split toral sources above.
\end{lemma}
\begin{proof}
The source-preserving calculation does not cover a test element
which moves the chosen root. For the nonprincipal toral sources the
source orders are $2,3,4,6$, so a field-corrected scalar
centralizing $A$ either preserves $\theta$ or sends it to
$\theta^{-1}$. The actual root is the restriction
$\theta_Q=\theta|_{C_{T_0}(Q)}$. For $Q$-invariant $\theta$,
\(\theta(v)^{|Q|}=\theta\bigl(N_Q(v)\bigr),\)
and $|Q|$ is coprime to the order of $\theta$. The order of its
restriction $\theta_Q$ divides that of $\theta$, while the displayed
norm identity shows that it is divisible by the order of
$\theta^{|Q|}$, which is the full order of $\theta$. Hence
$\theta_Q$ has the same order as $\theta$. In the inverse case with order greater
than two, scalar inversion commutes with the normalizer
transport and moves every corresponding root. The zero-trace step
in the source is as follows.

Let $X\triangleleft Y$, let $B$ be a $5$-block of $X$ with defect
$P$, and let $\chi\in\operatorname{Irr}_0(B)$ extend to $\widehat
\chi\in\operatorname{Irr}(Y)$. Take a $5'$-element
$x\in C_Y(P)$ such that $P\in\operatorname{Syl}_5(C_X(x))$, and
suppose that $x$ fixes none of the maximal Brauer roots $(P,c)$ of
$B$. On restricting to $Y_0=X\langle x\rangle$, form the
$X$-class sum $K_x$ of $x$. This element commutes with $X$ and is
fixed by $x$, so it is central in $\mathcal OY_0$. Its scalar on
$\widehat\chi$ is
\(\kappa=\bigl(\lvert X\rvert/\lvert C_X(x)\rvert\bigr)\,\frac{\widehat\chi(x)}{\chi(1)}.\)
The height-zero condition and the Sylow assumption identify the
residue of $\kappa$, up to a $5$-adic unit, with the normalized
trace in the criterion.

The terms surviving in $\operatorname{Br}_P(K_x)$ are precisely
the $X$-conjugates of $x$ which centralize $P$. They are already
$N_X(P)$-conjugate to $x$. If $x^a$ centralizes $P$, then $P$ and
$P^{a^{-1}}$ are Sylow $5$-subgroups of $C_X(x)$, and a conjugation
inside this centralizer corrects $a$ to a normalizer element. Thus
each surviving term moves every maximal root of $B$, giving
$c\operatorname{Br}_P(K_x)c=0$ for each such $c$. Since the Brauer
image also commutes with $C_X(P)$, the source obtains
\(\operatorname{Br}_P(BK_x)=0.\)
The local-centre criterion for the covering block then
forces the residue of $\kappa$ to vanish. A nonzero residue would
make this central element invertible on the relevant block and
would give a nonzero Brauer image. On the local side the same
argument applies, or equivalently the operator permutes the
root-weight spaces without a diagonal term. Hence both normalized
trace tests vanish in this root-moving case. Indeed, $Y_0/X$ has order prime to $5$, so the selected covering block still has defect $P$. Its centre over the splitting residue field is local. A nonzero scalar residue would make the central class sum a unit in this block, with nonzero image at its maximal Brauer pair. This contradicts the displayed vanishing and proves the zero trace.
\end{proof}

\begin{proof}
We prove Proposition~\ref{prop:e8-isolated-five-split-toral-heads}.
Let $T$ be the
specified split maximal torus and write
\[
 A=T_5,\; T_0=T_{5'},\;
 W_s=\operatorname{Stab}_{W}(\theta),\;
 P=A\rtimes Q,\; Q\in\operatorname{Syl}_5(W_s),
\]
where $\theta$ is the chosen source on $T_0$. We retain its actual
central fibre and the chosen Tits lifts. The comparison below is made
at $M=N_X(T)$ and is to be read with the specified toral-source and
defect data. In particular, the argument identifies covering blocks.
It does not assert an integral Morita equivalence between an entire
Hecke algebra and a group algebra.

Put $n=(q-1)_5$, so $A\cong C_n^8$. For each of the seven
nonprincipal toral heads, the source has $|Q|=5$ and
$|P|=5n^8$, whereas $|X|_5=25n^8$. The $A_4$ moving-lattice
calculation used for the negative torus above is independent of the
sign of the torus mark. For the moving root lattice $R$ it gives
$(1-Q)\Lambda_{E_8}=R$, with $R$ primitive and the fixed character
lattice torsion-free of rank four. The present Frobenius acts by
$q$ on that fixed lattice. Hence
\(C_T(Q)\cong C_{q-1}^4,\;
 C_A(Q)\cong C_n^4,\; C_X(P)=C_T(Q).\)
If $K\le P$ is abelian and $K\not\le A$, an element of $K\setminus A$
acts on $A$ as a nonidentity power of $Q$. Thus
\(|K|\le |Q|\,|C_A(Q)|=5n^4<n^8=|A|.\)
It follows that $A$ is the unique largest abelian subgroup of $P$,
and so is characteristic. Together with $C_X(A)=T$, this gives
$N_X(P)\le N_X(T)=M$. The corresponding root is the actual
restriction $\theta_Q=\theta|_{C_{T_0}(Q)}$, not an independently
chosen torus line. Its normalizer quotient is described using the
same actual source fibre, namely
\(N_X(P,c_P)/(P C_X(P))\cong N_{W_s}(Q)/Q.\)

For the principal source the Sylow subgroup of $W$ is
$Q=Q_1\times Q_2\cong C_5^2$, using the two perpendicular $A_4$
factors. The index-five gluing yields
\(\Lambda_{E_8}/\bigl((1-Q_1)\Lambda_{E_8}+
 (1-Q_2)\Lambda_{E_8}\bigr)\cong C_5.\)
Thus the algebraic $Q$-fixed group is $\mu_5$. Here $q\equiv1$
modulo $5$, so all its points are rational. If $1\ne g\in Q$, the
same fixed-space calculation gives $|C_A(g)|\le n^4$. An abelian
$K\not\le A$ therefore satisfies
\(|K|\le |Q|\,n^4=25n^4<n^8.\)
Consequently $A$ is characteristic in the principal defect group
$P=A\rtimes Q$ as well, and $N_X(P)\le M$. The cyclic and
rank-two cases are kept separate. Their fixed groups are $C_n^4$
and $C_5$, respectively.

Lemma~\ref{lem:e8-split-toral-corner-blocks} identifies the source corner and its covering-block labels on the source-preserving field layers.

Lemma~\ref{lem:e8-split-toral-characteristic-zero-transport} gives the corresponding characteristic-zero and opposition-field transport.

Lemma~\ref{lem:e8-split-toral-moving-root-traces} handles the source-moving tests. Both normalized trace residues vanish.

For the seven nonprincipal toral heads, restrict this
same principal-series transport to the height-zero parameters
selected by their actual toral sources and defects. Their ambient
character degrees have $5$-part $5$. One therefore uses the full
principal-series construction, rather than only its corollary for
ambient $5'$-degree characters. For the principal source use the
ambient $5'$-degree domain. The neutral-centralizer
description places the relevant $5'$-degree unipotent labels in the
ordinary principal series, while non-toral ordinary cuspidal
supports have positive $5$-part. This is the reason that
the height-zero restriction retains the required parameters.

The moving-lattice argument gives $N_X(P)\leq M$ for this
positive torus. For a trace-test element the source-preserving
case is matched by the common corner and Brauer pair, while the
root-moving case has zero trace on both sides as above. Thus, using
the stated source data, operator normalization and trace criterion,
the original construction applies the block butterfly to the same
mixed pair and obtains its full block relation at $M$, including
the specified intermediate groups and coefficients. The endpoint
is the torus normalizer $M$. No further identification with the
actual defect normalizer is made in this step.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-three-principal}
Let $3\nmid q$. In each of the two periods $q\equiv\epsilon\pmod3$, the principal three-block of $E_8(q)$ admits the torus-normalizer height-zero correspondence with the ordinary intermediate-block relations and the original mixed comparison functions.
\end{proposition}
\begin{proof}
We next take the bad prime $\ell=3$ for the principal block. Let
$q=p^f$ with $p\ne3$, choose $\epsilon\in\{1,-1\}$ so that
$q\equiv\epsilon\pmod3$, and put $n=(q-\epsilon)_3$. Let $T$ be
the scalar $\epsilon$-marked maximal torus and
$A=T_3\cong C_n^8$. The Tits lift of
$Q\in\operatorname{Syl}_3(W(E_8))$ gives
\(P=A\rtimes Q\in\operatorname{Syl}_3(X),\;
 |X|_3=3^5n^8,\; C_X(A)=T.\)
The equality $C_X(A)=T$ uses the primitive roots in the $E_8$
lattice. The torus-normalizer construction in \cite[Section 7.1 and Theorem 7.284]{GMdraft} gives $N_X(P)\le M=N_X(T)<X$ and the required automorphism stability of $M$.

To identify the full-defect block on both sides, use the full-rank
$A_2^4$ root subsystem of $E_8$. Its root lattice has index $9$ in
the $E_8$ lattice. The four Coxeter rotations give
$Q_0\cong C_3^4\le Q$. Their common rational fixed space is zero.
The torsion of the coinvariant lattice is three-primary because
each $A_2$ rotation has determinant $3$ on $1-w$ and the gluing
index is a power of three. Thus $C_T(Q_0)$, and hence $C_T(Q)$,
is a three-group. Consequently
\(C_X(P)=C_T(Q)=Z(P)\)
is a three-group. Brauer's first main theorem gives a unique
full-defect block of $X$, necessarily the principal block, and
the same conclusion holds for $M$. In particular,
\(\operatorname{Irr}_0(B_0(X))=\operatorname{Irr}_{3'}(X),\;
 \operatorname{Irr}_0(B_0(M))=\operatorname{Irr}_{3'}(M).\)
The principal blocks have the same chosen Brauer correspondent.

For $\epsilon=1$, the one-period augmentation argument above is
used at the prime three with the trivial torus source. Its
ingredients are the nilpotence of the augmentation ideal, the
faithfulness of the reflection lattice modulo three, and the
torsion-free principal congruence kernel. The unipotent radical
has order congruent to $1$ modulo three, so the Brauer image of
the source idempotent identifies the same principal root. For a
centralizing cyclic $3'$ field layer, the normalized longest
operator and its unique prime-to-three root are taken in the same
source model of the principal-series comparison in \cite[Proposition 7.271]{GMdraft}. The trivial source has no
source-inversion case. The operator compatibility and
Brauer-pair calculation match the corresponding covering blocks.
All the relevant three-prime trace tests centralize $A$. The
scalar-congruence argument reduces their Weyl part to
$\pm I$. The trace criterion and block butterfly are then applied
to this same principal pair, retaining its mixed comparison and
all the indicated ordinary coefficients.

For $\epsilon=-1$, one has $p\equiv-1\pmod3$ and $f$ odd. The
valuation formula gives
\(\operatorname{ord}_n(p)=2f_3.\)
Let $I$ be the cyclic ordinary inertia of a selected principal
pair and $J=I_{3'}$. A field actor centralizing $P$ centralizes
$A$. The scalar-congruence calculation and the displayed order
force its outer three-prime part into $J$. Conversely, the
full-negative representative corrects the sign of each
field exponent in $J$ while retaining the actual lift of $Q$.
Thus the indicated centralizer maps onto $J$.

Its kernel is the three-group $Z(P)$. In the centralizer
extension, $Z(P)$ is central and the quotient $J$ is cyclic.
The resulting group is abelian and has a unique Hall $3'$ subgroup
$J_0$. The normalizer of $P$ acts trivially on the quotient $J$
and therefore fixes $J_0$ pointwise. The corresponding root covers
on the global and local sides form free $\operatorname{Lin}(J)$
torsors. The unique line relating the two selected covers is
joint-fixed by the Brauer and mixed-transport data, extend
it over $I=J\times I_3$ by taking value one on $I_3$. Applying
this same correction matches the covers on the Hall layer and
their quotient-line twists. Every relevant three-prime trace test
has outer image in $J$, so the stated trace criterion and block
butterfly extend the block relation to the whole inertia on the
same GM pair. This step does not require all principal-block
characters to be real.

These two principal-block constructions use the same GM operators, normalized crossed-corner comparison and trace criterion at the prime $3$.
The remaining three-block sources have their own source and defect
data. They are not subsumed by the principal-block calculation.
\end{proof}

\begin{lemma}\label{lem:E8-three-D4-nonscalar-height}
For the specified nonprincipal unipotent three-block with $D_4$ source and $3\nmid q$, let $q\equiv\epsilon\pmod3$, let $L$ be its actual Levi, put $n=(q-\epsilon)_3$ and $A=Z(L)_3\cong C_n^4$, and let $D_B$ be the actual defect group. Then $|D_B|=3^2n^4$. The additional ${}^3D_4$-source labels and the indicated non-scalar central-torus labels remain in the whole block but have positive height.
\end{lemma}
\begin{proof}
Consider the nonprincipal unipotent three-block whose specified
source has derived type $D_4$. Retain $n=(q-\epsilon)_3$ and
write $L$ for its actual Levi, $A=Z(L)_3\cong C_n^4$, and $D_B$
for the actual defect group. The source
classification gives a Sylow-three model of $F_4(q)$ and
\(|D_B|=3^2n^4.\)
The whole-block distribution in
\cite[Theorem 1 and Proposition 3.6(b)]{KessarMalleJordanDistribution}
also permits a source of rational
type ${}^3D_4$. Its label is ${}^3D_4[-1]$ in the first period
and $\phi_{2,1}$ in the second. These sources are not identified
with the ordinary $D_4$ source. Instead, the defect
estimate excludes them from the height-zero set.

For a character in this triality branch, let $K^*=C_{X^*}(t)$
and let $\mu$ be its unipotent Jordan label. The specified
${}^3D_4(q)$ source is a full component of $K^*$. In the
orthogonal $D_4\perp D_4$ lattice model, the two discriminant
groups are glued through their Klein-four groups. Triality on the
first factor therefore imposes triality on the orthogonal factor.
The remaining part of $K^*$ is contained in this second
${}^3D_4(q)$ centralizer, up to the two-primary finite
fibres. The selected source character on the first component has
three-defect zero. Hence
\(\left(\frac{|K^{*F}|}{\mu(1)}\right)_3
 \le |{}^3D_4(q)|_3=3^2n^2.\)
The order equality follows from
$|{}^3D_4(q)|=q^{12}(q^8+q^4+1)(q^6-1)(q^2-1)$ and the
valuation formula in either scalar period. Indeed,
\[
 v_3(q^2-1)=v_3(n),\;
 v_3(q^6-1)=v_3(n)+1,\;
 v_3(q^8+q^4+1)=1.
\]
Jordan degree
correspondence preserves this absolute defect, so
\(h_B(\chi)\ge
 \log_3(3^2n^4)-\log_3(3^2n^2)=2v_3(n)>0.\)
Thus the extra triality source remains part of the whole-block
distribution, but contributes no height-zero character.

The same source analysis also separates the rational central tori.
If the derived $D_4$ source is retained, align that derived group
with the first factor in the $D_4\perp D_4$ model, and let $H_2$ be
the orthogonal factor. The finite gluing is two-primary, while the
three-element $t$ lies in $H_2^F$. Write the corresponding source
Levi as $D_4S_t$, with $S_t$ an $F$-stable maximal torus of $H_2$.
If $t$ is not conjugate into the scalar $\epsilon$-torus, the
orthogonal eigenvalue description has a nontrivial cubic packet.
In rank four such a packet uses three dimensions and leaves one.
The associated torus three-part is
\(|S_t^F|_3=(q^3-\epsilon)_3(q-\epsilon)_3=3n^2.\)
The source is an $e$-split Levi, and its relative group acts
faithfully on the two-dimensional $e$-part of the centre. The
three-part of that finite rational two-dimensional group is at most
$3$. The source character has three-defect zero on its derived
factor. The Harish--Chandra degree formula, or its Ennola
counterpart in the second period, then gives
\(\left(\frac{|K^{*F}|}{\mu(1)}\right)_3
   =|S_t^F|_3\left(\frac{|W_t|}{\eta(1)}\right)_3
   \le 9n^2.\)
These labels have height at least $2v_3(n)$ and remain in the whole
block, but not in its height-zero set.
\end{proof}

\begin{lemma}\label{lem:E8-three-D4-height-zero-labels}
In the setting of Lemma~\ref{lem:E8-three-D4-nonscalar-height}, let $W=W(F_4)$, $t\in A^*$, $W_t=\operatorname{Stab}_W(t)$ and $\eta\in\operatorname{Irr}(W_t)$. In either scalar period the height-zero condition is $3\nmid\bigl(\lvert W\rvert/\lvert W_t\rvert\bigr)$ and $3\nmid\eta(1)$. The chosen Sylow-three subgroup has one nonzero color orbit with the stated $A_2\times A_2$ labels.
\end{lemma}
\begin{proof}
For the remaining labels take the scalar torus $A$ of rank four,
$W=W(F_4)$, $t\in A^*$, $W_t=\operatorname{Stab}_W(t)$ and
$\eta\in\operatorname{Irr}(W_t)$. The Schur-element
calculation is uniform for the unequal relative parameters
$(q,q^4)$ as well as their second-period Ennola specialization.
For the chosen parameter $v\equiv1\pmod3$ it states
\(v_3(s_\eta(v))=v_3(s_\eta(1))
       =v_3\bigl(|W_t|/\eta(1)\bigr).\)
To see the valuation equality, use the cyclotomic factorization of
the Schur element in \cite[Section 2B, (2.10)]{ChlouverakiHecke}.
Apart from a constant and a power of $v$, its factors split into
terms $v^a-\zeta$ for roots of unity $\zeta\ne1$. Since
$v\in1+3\mathbb Z_3$, one has $v_3(v^a-1)\ge1$. If the
prime-to-three part of $\zeta$ is nontrivial, then
$v_3(1-\zeta)=0$. If $\zeta$ has order $3^j>1$, then
\(v_3(1-\zeta)=\frac{1}{3^{j-1}(3-1)}<1.\)
In both cases the ultrametric inequality gives
$v_3(v^a-\zeta)=v_3(1-\zeta)$. Multiplying the factors proves the
first equality. At $v=1$, the canonical trace specializes to that
of the group algebra, giving $s_\eta(1)=|W_t|/\eta(1)$. The same
argument permits unequal weights. For the second period use the
Ennola specialization with $-q\equiv1\pmod3$.
The source degree and the Jordan--Harish--Chandra degree formula
therefore yield
\(\left(\frac{|X|}{\chi_{t,\eta}(1)}\right)_3
      =n^4\left(\frac{|W_t|}{\eta(1)}\right)_3,
 \;
 h_B(\chi_{t,\eta})
      =v_3\bigl(\bigl(\lvert W\rvert/\lvert W_t\rvert\bigr)\eta(1)\bigr).\)
The height-zero condition is exactly
$3\nmid\bigl(\lvert W\rvert/\lvert W_t\rvert\bigr)$ and $3\nmid\eta(1)$. The local Clifford labels use
the same source, colour and relative label with the same cut. This
degree comparison does not by itself supply the mixed extension or
the upper-block relations.

The height-zero index condition allows $W_t$ to contain a chosen
Sylow-three subgroup $Q$ of $W$. In the $F_4$ lattice model
use the long and short orthogonal $A_2$ Coxeter rotations $c,d$,
which generate $Q\cong C_3^2$. In
$\Lambda_{F_4}=\mathbb Z^4+\mathbb Z(1,1,1,1)/2$, take the long
$A_2$ roots $e_1-e_2,e_2-e_3$ and the orthogonal short $A_2$
roots $e_4,(e_1+e_2+e_3-e_4)/2$. Modulo $(c-1)\Lambda_{F_4}$,
write $e_1=e_2=e_3=a$, $e_4=b$ and
$h=(e_1+e_2+e_3+e_4)/2$. The lattice relation is $2h=3a+b$.
The two reflection relations for $d$ add
\(h=0,\; h-2b=0,\; -b-h=0.\)
Thus $b=h=0$ and $3a=0$. The dual $F_4$ lattice exchanges long and
short roots and has the same coinvariants. Consequently
\(\Lambda_{F_4}/\bigl((c-1)\Lambda_{F_4}+(d-1)\Lambda_{F_4}\bigr)
 \cong C_3,
 \; C_{A^*}(Q)\cong C_3.\)
The two nonidentity elements are exchanged by the relative
$-I$, so there is one nonzero height-zero colour orbit. Its
full centralizer has type $E_6A_2$, or ${}^2E_6{}^2A_2$ in the
second period. The source $D_4$ lies in the $E_6$ factor and the
relative group is
\(W_t=W(A_2)\times W(A_2),\; \bigl(\lvert W(F_4)\rvert/\lvert W_t\rvert\bigr)=32.\)
Both $A_2$ factors have irreducible degrees $1,1,2$, so their
nine paired labels satisfy the height-zero cut. The zero-colour
labels remain $\eta\in\operatorname{Irr}_{3'}(W(F_4))$. No
enumeration of them is needed for this description.
\end{proof}

\begin{lemma}\label{lem:E8-three-D4-actual-normalizer}
In the setting of Lemma~\ref{lem:E8-three-D4-nonscalar-height}, the indicated $G_2F_4$ embedding and compatible scalar $\epsilon$-torus $\mathbf S$ give the actual containment $N_X(D_B)\leq N_X(L)$. This retains the specified field and inner stability without assuming that $A$ is characteristic in $D_B$.
\end{lemma}
\begin{proof}
The actual local subgroup is obtained from the $G_2F_4$ embedding
in $E_8$, which exists in every defining characteristic, see
\cite[Section 6]{TestermanZalesskiRegularTori}. Let $\mathbf X$
be the algebraic group with $X=\mathbf X^F$. In the
$D_4\perp D_4$ configuration, the first factor $\mathbf H_1$ is
the source. Its pinned triality has connected fixed group
$\mathbf J$ of type $G_2$. The orthogonal factor lies in the
corresponding group $\mathbf H=C_{\mathbf X}(\mathbf J)^\circ$ of
type $F_4$. The defining characteristic is not three, so the pinned
order-three fixed group is the indicated $G_2$.

Choose the scalar $\epsilon$-torus $\mathbf S$ of $\mathbf H$ with
$C_{\mathbf X}(\mathbf S)=\mathbf L=\mathbf H_1\mathbf S$, and
take $A=(\mathbf S^F)_3$. The Tits two-kernel allows the chosen
$Q\in\operatorname{Syl}_3(W(F_4))$ to be lifted as a three-group.
The prescribed defect group $D_B=A\rtimes Q$ is a Sylow
three-subgroup of $\mathbf H^F$. Its action on $\mathbf H_1$ has
image the pinned triality, while the action of $Q$ on the rational
character space of $\mathbf S$ has no fixed vector. Since
$C_{\mathbf X}(A)=\mathbf L$, the connected centralizer is therefore
\(C_{\mathbf X}(D_B)^\circ
   =(\mathbf H_1^{\rm triality})^\circ=\mathbf J.\)
The finite fixed part of the centre of $\mathbf L$ does not alter
this connected centralizer.

For $g\in N_X(D_B)$, conjugation normalizes $\mathbf J$ and hence
$\mathbf H=C_{\mathbf X}(\mathbf J)^\circ$. Type $F_4$ has no
diagram automorphism, so the action of $g$ on $\mathbf H$ is
$\operatorname{Int}(h)$ for some $h\in\mathbf H$. The element
$g$ is $F$-fixed and $Z(\mathbf H)=1$, which implies $h\in\mathbf H^F$.
Moreover $h$ normalizes $D_B$, while $gh^{-1}$ centralizes
$\mathbf H$ and therefore centralizes $\mathbf S$. By
\cite[Theorem 5.14]{MalleHeightZeroLie}, $\mathbf H$ admits a
compatible Sylow $\Phi_e$-torus choice with
\(N_{\mathbf H^F}(D_B)\le N_{\mathbf H^F}(\mathbf S).\)
Type $F_4$ is outside the listed three-prime exceptions. It follows
that $g$ normalizes $\mathbf S$, and hence
\(N_X(D_B)\le N_X(L)=M<X.\)
This uses the actual embedding and the compatible Sylow-torus
choice, and does not require $A$ to be characteristic in the
abstract defect group. The stated field and inner stability of this
choice is retained when the local subgroup is used in the
period-by-period comparisons.
\end{proof}

\begin{lemma}\label{lem:E8-three-D4-negative-period}
In the setting of Lemmas~\ref{lem:E8-three-D4-height-zero-labels} and~\ref{lem:E8-three-D4-actual-normalizer}, suppose $q\equiv-1\pmod3$. The matched labels have the stated real global and local models, unique real odd-field extensions and corresponding intermediate block covers, with their mixed functions and inverse-factor coefficients retained.
\end{lemma}
\begin{proof}
Suppose first that $q\equiv-1\pmod3$. Then $f$ is odd. The
two-Harish--Chandra source model makes the zero-colour
$D_4$ family real. At the nonzero colour, the three relative
$A_2$ labels of the $D_4$ source and the unipotent labels of the
other unitary $A_2$ factor are real. Opposition returns $t$ to
$t^{-1}$ while preserving these labels, so the same source-Jordan
construction makes the global characters real. On the local side
the rational full $S_3$ extension of the $D_4$ source is retained.
The relative element $-I$ returns the colour line to its inverse.
This supplies realness for the same local label, rather than
deducing it from the global character alone.

For a matched pair $(\chi,\psi)$, let $I$ be its cyclic ordinary
field inertia. Its order is odd. The source-Jordan labelling
transports the same colour and relative label under fields and
$\mathcal H_3$. Choose the unique real ordinary extensions
$\widehat\chi$ and $\widehat\psi$ over $I$. To see uniqueness,
two real extensions differ by a real-valued linear character of
the odd cyclic group $I$, and that character is trivial. For
existence, take an ordinary extension $\widetilde\chi$. Its complex
conjugate is $\widetilde\chi\delta$ for some
$\delta\in\operatorname{Lin}(I)$. Squaring is an automorphism of
the odd-order group $\operatorname{Lin}(I)$, so there is a unique
$\xi$ with $\xi^2=\delta$. Then $\widetilde\chi\xi$ is real. The
same construction applies to $\psi$. Every mixed stabilizer preserves
realness and hence preserves these two extensions. The source-Jordan and Clifford models above have the same centralizer scalar. Every mixed stabilizer preserves both uniquely real extensions, so their comparison functions agree on the same ordinary inertia.

For an intermediate subgroup with field quotient $I_0\le I$, put
$J=(I_0)_{3'}$. On the cyclic odd $3'$ layer, the covering blocks
of a stable real block form a transitive linear-character torsor,
complex conjugation acts by inversion on its odd quotient, giving
one real cover. The real extensions on the two sides lie in these
real covers. Brauer correspondence is defined using the normalizer
containment above and commutes with complex conjugation, so the two
real covers correspond. Tensoring both extensions by the same
quotient line gives the corresponding statement for the other
ordinary coefficients on $J$. The quotient $I_0/J$ is a
three-group, and the normal-three covering-block step is then
applied to the same pair. Restrictions to all intermediate groups
use the same real extensions, \cite[Lemma 1.10]{ChenReduction} transports their common scalar and mixed comparison to the required implementing groups, together with every inverse-factor coefficient.
\end{proof}

\begin{lemma}\label{lem:E8-three-D4-positive-mixed-model}
In the setting of Lemma~\ref{lem:E8-three-D4-height-zero-labels}, suppose $q\equiv1\pmod3$ and let $\lambda=\nu_1$ be the indicated ordinary cuspidal $D_4$ source. The specified global and local source multiplicity models use the same extension, relative labels, factor set and mixed comparison on the height-zero family.
\end{lemma}
\begin{proof}
Now suppose $q\equiv1\pmod3$. The source is the ordinary
cuspidal $D_4$ character $\lambda=\nu_1$, of central three-defect.
The rational extension of its $S_3$-invariant source from
\cite[Corollary 3.2]{DudasMalleExtended} is pulled back through the
actual adjoint and finite central fibres. Its matrix factor, field
returns and coefficient transports are kept on both sides. The
zero-colour relative algebra has unequal
parameters $(q,q^4)$ of type $F_4$. The nonzero-colour algebra
has type $A_2\times A_2$. In the zero-colour algebra, for a simple
relative reflection $s$, the global Hecke generator satisfies
\((T_s-q_s)(T_s+1)=0,\; q_s\in\{q,q^4\},\)
while the based specialization at $q_s=1$ gives the corresponding
relative Weyl generator. The normalized intertwining basis and
positive-field operator of \cite[Section 4.7--4.9]{Feitdraft}
are used with the rational splitting in \cite[4.8(iii)]{Feitdraft} for these types.
For the unequal $F_4$ parameters the required based-algebra data
are those of \cite[Section 2C]{ChlouverakiHecke}. The two $A_2$
factors use their equal-parameter specialization.

The transport of \cite[Proposition 7.271]{GMdraft} is made on the
same source multiplicity space, with its chosen normalized basis.
An ordinary field or source-moving actor transports the source
matrix and the based generators on both sides, a coefficient actor
transports the full source family and colour line. In particular,
the actual factor set and comparison scalar from the $\lambda$
model are common to the two constructions. The local character
uses the same source extension, $\theta_t$ and $\eta$. This is the
specified mixed comparison on the height-zero labels found above,
rational splitting of the two relative algebras alone is not used
as a substitute for the common intertwiner data.
\end{proof}

\begin{lemma}\label{lem:E8-three-D4-positive-block-covers}
In the setting of Lemmas~\ref{lem:E8-three-D4-actual-normalizer} and~\ref{lem:E8-three-D4-positive-mixed-model}, the indicated integral source corner is indecomposable and the normalized three-prime field operator has the same Brauer image on both sides. The corresponding covers and trace comparisons give the stated ordinary intermediate-block and coefficient relations.
\end{lemma}
\begin{proof}
The covering-block identification uses the integral source corner,
not semisimplicity of the relative group at three. Choose the
source matrix idempotent $i$ over a sufficiently large complete
three-modular system, remove the common matrix factor, and write
\(\mathcal H=i e_U\mathcal O X e_U i,\;
 i\mathcal O L i\cong\mathcal O A.\)
The source is ordinary cuspidal, so the nonnormalizer Mackey terms
have zero Harish--Chandra restriction. The unipotent averaging is
three-prime and the defect-zero source lattice is projective. The
same vanishing is used on the integral source lattice. The specified
source presentation consequently gives an $\mathcal O A$-free
intertwining basis indexed by $W(F_4)$, with
$T_w a=w(a)T_w$. The actual source matrices continue to implement
the actors. On reduction to the residue field $k$, let $I_A$ be
the augmentation ideal of $kA$. Since $q,q^4\equiv1\pmod3$, the
first two layers are
\(\overline{\mathcal H}/I_A\overline{\mathcal H}\cong kW(F_4),
 \;
 \frac{I_A\overline{\mathcal H}}{(I_A\overline{\mathcal H})^2}
   \cong (I_A/I_A^2)\otimes_k kW(F_4).\)
The reflection action on $I_A/I_A^2$ is faithful. Indeed, a finite
order element in the kernel of reduction of
$\operatorname{GL}_4(\mathbb Z_3)$ is the identity, by the
three-adic logarithm on $1+3M_4(\mathbb Z_3)$. Thus the
three-part of $W(F_4)$ is retained in the action as well. If a central
idempotent has image $\sum_w a_wT_w$ in the first quotient, its
commutator with each element of $I_A/I_A^2$ gives
\(\sum_w a_w\bigl(w(v)-v\bigr)T_w=0.\)
Faithfulness and basis independence force $a_w=0$ for $w\ne1$.
The remaining scalar idempotent is $0$ or $1$. Nilpotence of the
augmentation ideal then makes the corner indecomposable. This
argument keeps the three-part of $W(F_4)$ and does not assert an
integral Morita equivalence from the characteristic-zero transport.

For a three-prime trace test $x$ centralizing $D_B$, the action on
$A$ is trivial. On the relative reflection space the field
correction is a scalar modulo three. The integral scalar-rigidity
argument gives the two Weyl scalars $\pm I$. Retain the actual
inner source matrix and its return on both sides. After removing that common
return, the specified pure-field or longest-field operator $u$
centralizes the relative corner and, for a cyclic quotient
$J$ of order $m$ prime to three, satisfies
$u^m\equiv1\pmod{(3,I_A)}$. The unique principal-unit root gives
\(u^\sharp=u\,(u^m)^{-1/m},\; (u^\sharp)^m=1.\)
The normalization is made on the relative operator. It does not
replace the source matrix. In the Brauer map at $A$, only the
$A$-fixed elements of $U$ survive. Here $C_U(A)=1$ and
$|U|=q^N\equiv1\pmod3$, so
$\operatorname{Br}_A(e_U)=1$. The specified source presentation
then sends $u^\sharp$ to the same local source operator. The
principal-unit correction has Brauer image one. For
$\xi\in\operatorname{Irr}(J)$, the
corresponding crossed-corner summand is indecomposable and has
the common source-cover idempotent $c_\xi$. The relative Sylow
three-lift extends $(A,c_\xi)$ to the specified maximal pair with
defect $D_B=A\rtimes Q$. The normalizer containment above then
identifies the global and local covers. Restrictions to subgroups
of $J$ use the same normalized operator and quotient lines.

The source presentation gives the indecomposable relative corner. The normalized operator has the same Brauer image on both sides and hence selects the same root-cover idempotent. These common covers therefore match the three-prime trace tests. The trace criterion and block butterfly apply
to the same mixed pair, retaining its ordinary intermediate groups,
inverse-factor coefficients and implementing scalars. Together
with the preceding second-period argument, this is the two-period construction for the specified nonprincipal $D_4$
three-block.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-three-unipotent-d4}
For $3\nmid q$, the nonprincipal unipotent three-block with $D_4$ source has a height-zero correspondence at its prescribed local subgroup, with the ordinary and mixed block relations. Its defect has order $3^2(q-\epsilon)_3^4$, where $q\equiv\epsilon\pmod3$. The additional triality source labels have positive height and do not enlarge the height-zero set.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:E8-three-D4-nonscalar-height} gives the defect and excludes the extra positive-height source labels, and Lemma~\ref{lem:E8-three-D4-height-zero-labels} gives the scalar-torus height-zero labels. Lemma~\ref{lem:E8-three-D4-actual-normalizer} gives their actual local containment. Lemma~\ref{lem:E8-three-D4-negative-period} treats $q\equiv-1\pmod3$, while Lemmas~\ref{lem:E8-three-D4-positive-mixed-model} and~\ref{lem:E8-three-D4-positive-block-covers} give the mixed and ordinary comparisons for $q\equiv1\pmod3$.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-three-abelian-sources}
The isolated three-block sources in entries $5,11,13,14,15,16,17$ of \cite[Table 6]{KessarMalleHeightZero}, with their individual existence conditions and Ennola forms, admit the same-pair ordinary and mixed height-zero comparison at $N_X(D)$. Their separate central characters and source blocks are retained, including the two-source entries and the second-period case $q=2$.
\end{proposition}
\begin{proof}
We turn to the specified nonunipotent isolated three-block sources.
The block classification retains the correction that, in
the $E_7A_1$ involution series, the $E_6$ cubic Harish--Chandra
row belongs to the first semisimple block, by
\cite[Proposition 6.9 and Table 8]{KessarMalleJordanDistribution}.
It is not moved into the $D_4$ block or counted as a new
central-defect source.

For the abelian-defect entries numbered $5,11,13,14,15,16,17$ in
\cite[Table 6]{KessarMalleHeightZero}, take each actual source
$(L,\lambda)$ with its own existence condition and Ennola form.
For $q\equiv1\pmod3$, the table gives the following derived Levi
types, Jordan source labels and relative Weyl types, namely
\[
\begin{array}{c|c|c|c}
 \text{entry}&[L,L]\text{ type}&\text{Jordan source label}&W_\lambda\\ \hline
 5&E_7&E_7[\pm\xi]&A_1\\
 11&D_6&\phi_{321}&A_1^2\\
 13&A_3^2&1&B_2\\
 14&D_7&\phi_{21}&A_1\\
 15&A_1^4&1&B_2^2\\
 16&D_4A_1&\phi_{21}\ (2\text{ sources})&B_2A_1\\
 17&D_6&\phi_{21}\otimes\phi_{21}&A_1^2.
\end{array}
\]
The source labels are those in the relevant dual centralizer, with
its indicated rational form. They are not replacements for the
actual characters of $L$. In the second period use the corresponding
Ennola forms and their existence conditions, including the $q=2$
case covered by \cite[Proposition 6.11]{KessarMalleHeightZero}.
Every relative Weyl group displayed is a two-group. The two sources
in each of entries $5$ and $16$ remain separately marked. The actual
source data give
\(D=Z(L)_3,\; C_X(D)=L,\;
 M=N_X(D)=N_X(L),\)
with $\lambda$ of central three-defect. Any central-dual source
line of order $2$, $4$ or $5$, the defect-zero source matrix and
the finite central fibre remain part of the chosen model.

When $q\equiv1\pmod3$, the source is an ordinary cuspidal source
in the cases. Its central-defect block has the characters
$\lambda\theta$ with $\theta\in\operatorname{Irr}(D)$. Their
proper Harish--Chandra restrictions vanish on nonnormalizer
double cosets. The parabolic radical is a three-prime group.
Together with $C_X(D)=L$ and the displayed two-group relative inertia, these facts verify the hypotheses of the same-source central-defect reduction. The Hall $3'$ lift is the coprime lift of the common source cocycle. On the outer-three layer, the relative determinant normalization retains the actual $\lambda$ matrix, and the same-defect Brauer square retains its normalizer cocycle. The equality $[D,W_\lambda]=D$ needed for this normalization is proved below. Thus the Hall-layer block correspondence and the unique cover across each normal-three layer apply to these sources, and Lemma~\ref{lem:common-dade-error} gives the block comparison for every coefficient. The finite source phases and field returns are
transported on both sides together. They are not separately assumed
to be fixed by $\mathcal H_3$. The reflection action has
no fixed direction on the source split centre and gives
$[D,W_\lambda]=D$, as required for the relative determinant step.
Indeed, because $|W_\lambda|$ is a power of two, the averaging
operator
\(e_W=|W_\lambda|^{-1}\sum_{w\in W_\lambda}w\)
is defined on the three-adic centre lattice. Its image is the fixed
subspace, which is zero for these isolated sources. Hence
$1-e_W$ is a sum of operators $1-w$ with three-adic coefficients,
reducing to the finite torus $D$ gives $[D,W_\lambda]=D$. The
determinant normalization is applied to the relative module, whose
degree is prime to three, and retains the source matrix factor. No
prime-to-three assertion is imposed on the ambient character degree.

When $q\equiv-1\pmod3$, the field degree $f$ is odd. Take a colour
$t$ and first form the comparison inside its actual centralizer
and source inertia, retaining the common extension of $\lambda$
and its central-dual line. If $W_t$ is the relative little group
and $\eta\in\operatorname{Irr}(W_t)$, then $W_t$ is a two-group
and $\eta(1)$ is a power of two. In the cyclic-product
model the internal relative multiplicity is
\(a_t=\pm\eta(1)^2,\)
up to a further power of two when the source positions are kept
separately. It is therefore invertible modulo the odd ordinary
inertia order. More explicitly, if the internal extension torsor has
origin $\Theta_0$ and the invariant virtual character contributes
$\sum_\xi b_\xi\Theta_0\xi$ with $\sum_\xi b_\xi=a_t$, choose
$a_t^{-1}$ modulo the odd inertia order $m$ and take
\(\Theta_t=\Theta_0\prod_\xi\xi^{\,b_\xi a_t^{-1}}.\)
Changing the origin by a line $\delta$ changes the product by
$\delta^{-a_ta_t^{-1}}$, which cancels the change of origin. Thus
the selected internal extension is invariant under the joint
transports preserving that virtual character. Only after this
selection do full-centralizer induction and local Clifford
induction return the pair to $X$ and $M$. No ambient Fong index is
used as a denominator. The source can be nonreal, with its actual
field and Galois phase carried by the same matrix factor.

For a centralizing cyclic three-prime field layer $J$, the
central-defect source gives root covers on a free
$\operatorname{Lin}(J)$-torsor. The translation action of the
relative two-group factors through its abelianization and is
trivial on this odd-order torsor. The Brauer and mixed
transports identify a unique joint-fixed difference line between
the global and local covers. Correcting one model by that line,
extended trivially across the complementary three-part of the
ordinary inertia, matches the Hall-layer covers and their
restrictions. The stated trace criterion and block-butterfly step
then transport the resulting same-pair block relation to the
indicated ordinary intermediate groups and coefficients. This proves the two-period comparison for these abelian-defect sources. The common source matrices determine the Hall-layer correspondence, while the joint-fixed difference line corrects the covering blocks. Lemma~\ref{lem:common-dade-error} then gives all coefficient spaces, and \cite[Lemma 1.10]{ChenHTriples} transports the resulting pair to the required ambient group.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-three-nonunipotent-d4}
For the three sources in entries $2,4,7$ of \cite[Table 6]{KessarMalleHeightZero}, put $n=(q-\epsilon)_3$ with $q\equiv\epsilon\pmod3$. Their defect groups have the form $P=C_n^4\rtimes C_3$, and their source comparisons at the permitted local subgroup $M=N_X(L)$ satisfy the ordinary and mixed block relations in both periods, with all inverse-factor coefficients.
\end{proposition}
\begin{proof}
The three nonunipotent $D_4$ sources in
\cite[Table 6 and Proposition 6.7]{KessarMalleHeightZero} are the
entries $2,4,7$. Their neutral centralizer types are $D_8$,
$E_7A_1$ and $D_5A_3$, and their relative inertia groups are
respectively
\(W_s=B_4,\; C_3A_1,\; A_3A_1,
 \; |W_s|_3=3.\)
Here $C_3$ denotes the rank-three Coxeter type. In each case the
actual source is $\lambda_s=\kappa_s\nu_\epsilon$, where the
central-dual line $\kappa_s$ has order two or four and
$\nu_\epsilon$ is the corresponding $D_4$ source. The finite
central fibre and its source matrix are retained. The defect
model is
\(P=A\rtimes Q,\; A\cong C_n^4,\; Q\cong C_3,
 \; |P|=3n^4.\)
In the prescribed action, a generator $\sigma$ of $Q$ cyclically
permutes $z_1,z_2,z_3$ and fixes $z_4$, where
$A=\langle z_1,z_2,z_3,z_4\rangle$. Thus the characteristic
subgroup $Z(P)[P,P]$ is
\(\langle z_1z_2z_3,\ z_4,\ z_1z_2^{-1},\ z_2z_3^{-1}\rangle,\)
and has index three in $A$. The abelian-overgroup argument in
\cite[proof of Proposition 6.7]{KessarMalleHeightZero} identifies
$A$ as the unique abelian subgroup properly containing
$Z(P)[P,P]$. Thus $A$ is characteristic and the actual normalizer satisfies
\(N_X(P)\le N_X(A)=N_X(L)=M.\)

For scalar-centre parameters $t$ and
$\eta\in\operatorname{Irr}((W_s)_t)$, the source degree and the
Schur-element valuation give
\(h_B(\chi_{t,\eta})=
 v_3\bigl(\bigl(\lvert W_s\rvert/\lvert (W_s)_t\rvert\bigr)\eta(1)\bigr).\)
In particular, height zero requires both the relative index and
$\eta(1)$ to be prime to three. The source inertia $I_s$ has
$I_s/L=W_s$, while the full normalizer has $M/L=W(F_4)$. Since
$|W(F_4)|_3=9$ and $|W_s|_3=3$, the actual Fong index satisfies
$\bigl(\lvert M\rvert/\lvert I_s\rvert\bigr)_3=3$. This factor remains in both the global and local
source calculation. The ambient character is not assumed to have
three-prime degree.

The non-scalar central-torus case has three-part at most
$3n^2$, with relative Weyl three-part at most $3$. Its character
defect is therefore at most $9n^2$, and relative to the displayed
defect group its height is at least
\(\log_3(3n^4)-\log_3(9n^2)=2v_3(n)-1\ge1.\)
An additional triality source does not occur in the two classical
neutral centralizers. In the $E_7A_1$ case, its remaining factor
has three-part at most
\(|A_1(q^3)|_3\,|A_1(q)|_3=3n^2.\)
Here $|A_1(q)|_3=n$ and $|A_1(q^3)|_3=3n$ by the
lifting-the-exponent formula, for either scalar period. Since the
specified ${}^3D_4$ source has three-defect zero, this
branch has height at least $2v_3(n)>0$. Thus the height-zero
domain in each of the three source blocks is the scalar-colour
domain just described, with the original source and Fong fibres.

When $q\equiv1\pmod3$, the normalized-basis comparison
uses the common $D_4$ matrix factor and the relative types
$B_4$, $C_3A_1$ and $A_3A_1$. The same augmentation-corner
calculation and the normalized centralizing-field operator used
for the preceding unipotent $D_4$ source apply to each specified
source-preserving corner. They match the global and local root
covers on the same mixed pair.

The source line must also be followed when a centralizing actor
inverts it. Let $\theta$ be its $Q$-invariant restriction to the
three-prime torus, and set
$\theta_Q=\theta|_{C_{T_{3'}}(Q)}$. For the norm
$N_Q(v)=\prod_{q\in Q}q(v)$ one has
\(\theta(v)^{|Q|}=\theta(N_Q(v)).\)
Because $|Q|=3$ is coprime to the order of $\theta$, the
restriction $\theta_Q$ has the same order as $\theta$. Inversion
fixes an order-two source. For an order-four source, if the actor
inverts the source, the same scalar action moves every transported
Brauer root. The class-sum calculation above then makes
the global and local normalized traces zero. Source-preserving
and source-moving tests are therefore both handled. In the
source-preserving case, the chosen $\kappa_s\nu_\epsilon$ matrix
is used on both sides of the normalized intertwining model. The
augmentation-corner and Brauer-root comparison above then applies
to its actual $W_s$-inertia. In the source-moving case the class-sum
argument applies to the whole orbit of root corners. Fong induction
from $I_s$ to $M$ retains that orbit and its index-three
three-part. It does not replace $M$ by the source stabilizer. The
trace criterion and block butterfly are applied to this same pair.

When $q\equiv-1\pmod3$, the field degree is odd. Opposition
simultaneously inverts $\kappa_s$ and the three-colour and
preserves the relevant $A/B/C$ labels in the source
models. The $E_6$ cubic row assigned above to the first
$E_7A_1$ block is not inserted into these $D_4$ source blocks.
The resulting global and local labels are real, with the same
ordinary inertia under their common source labelling. For each
matched pair, take its unique real extension over the odd cyclic
ordinary inertia. On any intermediate odd three-prime layer, complex
conjugation acts by inversion on the covering-block torsor. The
unique real covers correspond under the actual Brauer
correspondence. Tensoring both sides by the same quotient line
transports the other covers. The remaining normal-three layer has a
unique cover of a stable block, so restriction and transport through
these layers use the same pair of extensions. These are the real-cover
and normal-three steps of the preceding $D_4$ construction.
The common source matrices and the actual Brauer root identify these real covers on both sides. Real-cover uniqueness matches every odd Hall layer, and the unique-cover property handles the normal-three layer. Lemma~\ref{lem:common-dade-error} therefore gives the two-period same-pair block comparison, with every coefficient, at the permitted local subgroup $M$.
\end{proof}

\begin{lemma}\label{lem:E8-three-remaining-labels}
For the isolated three-block heads in entries $1,3,6,8,9,10,12$ of \cite[Table 6]{KessarMalleHeightZero}, let $q\equiv\epsilon\pmod3$ and $n=(q-\epsilon)_3$. The source types, height-zero color and relative-label cut are as below. The two specified $E_6$ cubic sources remain in the first $E_7A_1$ semisimple block but have positive height.
\end{lemma}
\begin{proof}
The remaining isolated three-block heads are entries $1,3,6,8,9,10,12$
of \cite[Table 6]{KessarMalleHeightZero}. Their source and relative
Weyl types are
\[
\begin{array}{c|c|c}
 \text{entry}&[L,L]\text{ type}&W_s\\ \hline
 1&1&D_8\\
 3&1&E_7A_1\\
 6&1&D_5A_3\\
 8&A_1^2&B_4C_2\\
 9&1&A_7A_1\\
 10&A_1^3&C_4A_1\\
 12&1&A_4^2.
\end{array}
\]
Here $C_2$ is the rank-two Coxeter type. The actual sources for
five of these heads are toral. The other two have derived source
type $A_1^2$ or $A_1^3$. In the latter cases the defect-zero source
matrix is retained. Let $s$ be the specified three-prime parameter,
put $C^*=C_{X^*}(s)$, and let $B_s$ be the corresponding head.
For a three-element $t\in C^{*F}$ and a unipotent Jordan label
$\mu$ of $C_{C^*}(t)^F$, the degree formula is
\(h_{B_s}(\chi)=
 v_3\bigl(\bigl(\lvert C^{*F}\rvert/\lvert C_{C^*}(t)^F\rvert\bigr)\bigr)+v_3(\mu(1)).\)
Both terms are nonnegative. Thus height zero requires $t$ to
centralize a Sylow three-subgroup of $C^{*F}$ and requires $\mu(1)$
to be prime to three. After conjugating that Sylow subgroup to the
chosen $P$, the group $\langle P,t\rangle$ is a three-group, because
$t$ centralizes $P$. Sylow maximality gives $t\in Z(P)$. The
specified Sylow-centralizer description puts the relevant colours
in the three-part $A$ of the source centre. With the neutral principal-series parametrization, the full height-zero
labels have the form
\((t,\eta),\; t\in A^*,\;
 \eta\in\operatorname{Irr}((W_s)_t),\;
 3\nmid\bigl(\lvert W_s\rvert/\lvert (W_s)_t\rvert\bigr)\eta(1).\)
The first-period degree cut uses the same Schur-element valuation
as above, and the second-period cut uses its Ennola form.

This cut also keeps the corrected $E_7A_1$ block distribution
straight. Its two $E_6$ cubic Harish--Chandra sources belong to
the first semisimple block. Their ordinary degree contains the
factor $\Phi_1(q)^6/3$ in the first period, or its
$\Phi_2(q)^6/3$ counterpart in the second. Its three-valuation is
$6v_3(n)-1>0$. Their relative $A_1^2$ Schur element is a three-unit. Its group-algebra specialization divides $|W(A_1^2)|=4$, and the
Schur-element valuation argument above applies. The correction to
the block location is \cite[Proposition 6.9]{KessarMalleJordanDistribution}.
They therefore remain in that block but do not contribute
height-zero labels. They are not reassigned to the $D_4$ block.
\end{proof}

\begin{lemma}\label{lem:E8-three-remaining-normalizer}
In the setting of Lemma~\ref{lem:E8-three-remaining-labels}, retain the neutral Sylow model $P=A\rtimes Q$ and its embedded source Levi $L$. Then $C_X(A[3])=L$ and the stated neutral-factor torality argument gives $N_X(P)\leq N_X(L)<X$, without assuming $A$ characteristic in the abstract $P$.
\end{lemma}
\begin{proof}
The actual normalizer is identified in the neutral Sylow
model $P=A\rtimes Q$. First $C_X(A[3])=L$. For toral sources this
uses primitivity of the $E_8$ roots. For an $A_1^r$ source,
$r=2,3$, let $\pi$ be orthogonal projection of the $E_8$ lattice
to the source-centre space. The source lattice calculation gives
$\|u\|^2\ge1/2$ for every nonzero $u\in\pi(\Lambda_{E_8})$,
whereas the projection of a root has squared length at most $2$.
If a nonzero root restriction were divisible by three, its
projection would be $3u$ for a nonzero projected lattice vector,
and would have squared length at least $9/2$, a contradiction.
The connected centralizer is $L$, and a
finite component acting trivially modulo three on the centre
lattice is excluded by the torsion-free three-adic congruence
kernel.

If $g\in N_X(P)$, the subgroup $A[3]^g$ is toral in the same
neutral centralizer. In the specified dual-related model it is
centralized by $s$, and the connected centralizer $L^g$ contains
a maximal torus containing both $s$ and $A[3]^g$. This proves
torality inside the neutral centralizer, not merely inside $X$.
In the proof of \cite[Theorem 5.14]{MalleHeightZeroLie}, the
nonexceptional neutral simple factors have a unique maximal
elementary abelian toral three-subgroup inside the chosen Sylow
subgroup. The factors used here avoid the $A_2$, $G_2$ and twisted
triality exceptions, and the finite central fibres have orders
prime to three. The specified product and isogeny model therefore
identifies $A[3]^g$ with $A[3]$. Consequently
\(N_X(P)\le M=N_X(L)<X.\)
This uses the actual embedded torus and the stated neutral-factor
uniqueness, rather than assuming $A$ characteristic in the
abstract group $P$.
\end{proof}

\begin{lemma}\label{lem:E8-three-remaining-positive-period}
In the setting of Lemmas~\ref{lem:E8-three-remaining-labels} and~\ref{lem:E8-three-remaining-normalizer}, suppose $q\equiv1\pmod3$. The stated toral and $A_1^r$ source corners give the indicated mixed pair, normalized trace comparison and ordinary block relation at the actual prescribed local subgroup.
\end{lemma}
\begin{proof}
For $q\equiv1\pmod3$, the common source corner applies
to the five toral and two matrix-source cases. Its reduction
modulo the three-augmentation ideal has the same relative
$kW_s$ model on the two sides, faithful reflection action gives
the indecomposable source corner as above. Centralizing
three-prime layers use the same source operator and its unique
principal-unit normalization. The relative $E_7$ factor uses the
same $\sqrt q$ branch on both sides. It is rational when $q$ is a
square, and otherwise $f$ is odd and $p\equiv1\pmod3$, so the
$\mathcal H_3$ action fixes the relevant quadratic field.
The other listed relative types use the specified rational
splitting models.

For a toral source line $\theta_s$, a centralizing actor either
preserves it or acts by a nontrivial scalar on it. In the first
case the common corner identifies the covers. In the second, the
norm formula for $Q$ shows that restriction to the fixed
three-prime torus retains the source-line order. The scalar action
commutes with root transport and moves every corresponding root,
so the preceding class-sum calculation gives zero on both sides
of the normalized trace test. This includes a source of order five
acted on by the scalars $2$ or $3$, not just inversion. For the two
$A_1^r$ sources, the actual Weyl involutions return the inverse
order-four neutral parameter on their factors. The split-centre
source itself has order two. The source intertwiners are
kept before applying the common matrix normalization. The stated
trace criterion and block butterfly then apply to the same mixed
pair at $M$.
\end{proof}

\begin{lemma}\label{lem:E8-three-remaining-negative-period}
In the setting of Lemmas~\ref{lem:E8-three-remaining-labels} and~\ref{lem:E8-three-remaining-normalizer}, suppose $q\equiv-1\pmod3$. The stated real labels and the nonreal $E_7A_1$ family have matching source extensions and block covers on the indicated odd field layers, retaining their mixed comparison and separate primary color transport.
\end{lemma}
\begin{proof}
For $q\equiv-1\pmod3$, the field degree $f$ is odd. For the
real labels, opposition returns $s^{-1}t^{-1}$ and
preserves the neutral labels. The global and local characters
therefore use the same unique real extension over their odd cyclic
field inertia. Their unique real covers on odd three-prime layers,
common quotient-line twists and the normal-three covering step
give the source's block comparison as above.

The $E_7A_1$ head has an additional nonreal height-zero family,
coming from $E_7[\pm\xi]$ with value field
$\mathbb Q(\sqrt{-q})$. If a nonzero colour retains the $E_7$
factor it lies in the external $A_1$ centre direction. Otherwise
the eligible labels fall in the real cases just considered. The
field-return construction chooses its required root in
$\mathbb Q(\sqrt{-p})$. It keeps the combined factor involving
$i$ and an odd power of $\sqrt p$, rather than requiring each
factor separately to be fixed. Since $p\equiv-1\pmod3$, the
$\mathcal H_3$ action fixes this quadratic model. The
quadratic source line is retained on both sides. In particular,
$-p\equiv1\pmod3$, so the quadratic character of $-p$ at three is
one. The third-power action on roots of order prime to three fixes
$\sqrt{-p}$. This says nothing about the action on the three-power
colour roots, which are transported separately. At zero colour the
specified $E_7$ parabolic source transports this extension to the
global labels, at nonzero colour the same source is transported
through the actual $E_7$ centralizer. The local negative-mark model
keeps its longest-element scalar and the same source return.

For its odd three-prime field layer $J$, choose the specified
$\sigma\in\mathcal H_3$ acting by the third power on three-prime
roots and fixing the three-power colour roots. The covering blocks
form a torsor under a quotient of $\operatorname{Lin}(J)$, an
odd-order group. On this torsor $\sigma$ acts affinely with linear
part multiplication by $3$. After choosing a torsor origin, write
this affine action as $x\mapsto a+3x$. A fixed cover satisfies
$2x=-a$, multiplication by $2$ is invertible on the odd-order
translation group, so this equation has exactly one solution.
Hence there is a unique $\sigma$-fixed cover.
Brauer correspondence commutes with $\sigma$, so these covers
match on the two sides. The chosen source extensions are
$\sigma$-fixed, common quotient lines and the normal-three
covering step then propagate the comparison through the indicated
ordinary layers. This uses the source-field model and
retains the same mixed pair and implementing scalars.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-three-remaining-heads}
The heads in entries $1,3,6,8,9,10,12$ of \cite[Table 6]{KessarMalleHeightZero} admit source-labelled height-zero correspondences with compatible ordinary and mixed block relations at the prescribed local subgroups. The comparison retains the toral or product-$A_1$ source matrix and includes the nonreal $E_7A_1$ family in the second period.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:E8-three-remaining-labels} gives the source types and height-zero labels, and Lemma~\ref{lem:E8-three-remaining-normalizer} identifies the actual local containment. Lemmas~\ref{lem:E8-three-remaining-positive-period} and~\ref{lem:E8-three-remaining-negative-period} give the two period comparisons, including the nonreal $E_7A_1$ family.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-two-principal}
Let $X=E_8(q)$ with $q$ odd. The principal two-block admits a rational height-zero correspondence with its Sylow normalizer $N_X(P)=P$. Rational extensions on the cyclic ordinary inertia give the block relations on every ordinary intermediate group and retain the full mixed comparison.
\end{proposition}
\begin{proof}
We now consider the principal two-block of $X=E_8(q)$ for odd
$q=p^f$. Let $P\in\operatorname{Syl}_2(X)$. The torus
normalizer result of \cite[Theorem 2.3 and Corollary 2.4]{BroughRuhstorferMaxDefectTwo} gives
\(N_X(P)=P\times K,\)
where $K$ is an odd-order subgroup of the relevant torus and
centralizes $P$. A representative in $P$ of the longest Weyl
element acts as inversion on that torus. It both fixes and inverts
$K$, so $K=1$ and
\(N_X(P)=P.\)
Keep the ordinary-equivariant bijection of
\cite[Theorems 4.8 and 6.4]{BroughRuhstorferMaxDefectTwo}
\(\operatorname{Irr}_0(B_0(X))\xrightarrow{\kappa}
 \operatorname{Lin}(P)\)
as the single base pairing. By
\cite[Proposition 8.1]{SchaefferFryGaloisQMinusOne}, every
odd-degree irreducible character of $X$ is rational-valued. The
$\mathcal H_2$ fixed-point equality at two in
\cite[Corollary B]{RuhstorferSchaefferFryTwo}, together with
$N_X(P)=P$, therefore shows that every element of
$\operatorname{Lin}(P)$ is fixed by every $\sigma\in\mathcal H_2$.
The global fixed-point count is the whole global set, and the
identity automorphism gives equality of the two total cardinalities.
In particular, choose elements of $\mathcal H_2$ with arbitrary
action on the relevant two-power roots and trivial action on
odd-order roots. The only two-power roots fixed by all such actions
are $\pm1$. Thus $P/P'$ has exponent at most two and every
$\psi=\kappa(\chi)$ is rational-valued. This use of the McKay
fixed-point equality establishes the value property. The base pairing remains
the same $\kappa$.

For a fixed $\chi$, let $F_\chi$ be its cyclic field inertia and
put $Y=X\rtimes F_\chi$. Use the field frame that
normalizes $P$. In the split case the field complement is pinned.
In the negative frame $q\equiv3\pmod4$ and $f$ is odd. If $\Phi$
denotes the actual field lift with
$\Phi^f=\operatorname{Int}(n_0^{-1})$, the corrected lift
$\operatorname{Int}(n_0)\Phi$ has $f$th power one, since
$n_0^2=1$ and $\Phi$ fixes $n_0$. Thus the local group in this
frame is
\(H=N_Y(P)=P\rtimes F_\chi.\)
The actual field return is retained in this choice of complement.

Let $\rho\in\mathcal H_2$ fix all two-power roots of unity and
square all odd-order roots. The cyclic quotient $Y/X$ gives an
ordinary extension $\widetilde\chi$ of $\chi$. Write
$\widetilde\chi^\rho=\widetilde\chi\beta$, where
$\beta\in\operatorname{Lin}(Y/X)$. The group $X$ is perfect, so
$\det\chi=1$ and $\det\widetilde\chi$ factors through $Y/X$.
Since $d=\chi(1)$ is odd and $\rho$ fixes two-power roots, the
two-primary part of $\beta^d$ is trivial. Hence $\beta$ has odd
order. As $\rho$ squares this line,
$\chi_1=\widetilde\chi\beta^{-1}$ is $\rho$-fixed.

Let $\delta=(\det\chi_1)_2$, viewed as a linear character of
$Y/X$. Choose $r$ with $rd\equiv1\pmod{|\delta|}$ and set
\(\widehat\chi=\chi_1\delta^{-r}.\)
Then $\widehat\chi$ is $\rho$-fixed and the two-primary part of its
determinant is trivial. These two properties determine it uniquely.
The quotient of two such extensions is a $\rho$-fixed line, hence
has two-power order, and the determinant condition and oddness of
$d$ force that line to be trivial. Every coefficient automorphism
commutes with $\rho$ and preserves the two normalization properties,
since $\chi$ is rational, uniqueness gives
$\widehat\chi^\sigma=\widehat\chi$ for all $\sigma$. Thus
$\widehat\chi$ is rational-valued. The same uniqueness makes the
normalization compatible with ordinary transport and restriction to
the field subgroups. Ordinary equivariance makes
$\psi=\kappa(\chi)$ invariant under $F_\chi$, define its local
extension by
\(\widehat\psi(u\alpha)=\psi(u)
 \;(u\in P,\ \alpha\in F_\chi).\)
Both selected extensions are rational, their factor sets are
trivial, and the mixed comparison functions are one.
This construction uses the same $\kappa$ on the principal block.
It does not replace it by a separately chosen block pairing.

For the ordinary covering-block step, let $X\triangleleft V$
with $V/X$ cyclic of odd order, and consider the blocks of $V$
covering $B_0(X)$. They form a torsor under a quotient of
$\operatorname{Lin}(V/X)$. On its odd-order translation group,
$\rho$ acts by squaring. With a torsor origin its action is
$x\mapsto a+2x$. The fixed-point equation has the unique solution
$x=-a$. There is consequently a unique
$\rho$-fixed cover. The principal block $B_0(V)$ is itself
$\rho$-fixed and is therefore that cover. A $\rho$-fixed extension
of a character in $B_0(X)$ lies in $B_0(V)$.

For a general cyclic intermediate quotient, first take its odd
Hall preimage and then use the unique-covering-block step
for the remaining normal two-group quotient. Apply this argument
to the restrictions of $\widehat\chi$ and $\widehat\psi$ at every
ordinary intermediate group. Both restrictions are rational, so
they lie in the respective principal covers. Since $N_X(P)=P$,
the Brauer induction identifies these principal covers.
Every other ordinary extension is obtained by tensoring with a
quotient linear character. The same line is used on both sides,
and the block induction respects this tensor operation. Apply \cite[Lemma 1.10]{ChenReduction} to this same pair and its common centralizer scalar. It gives the relation on the remaining implementing groups for every inverse-factor coefficient. This is the principal
two-block construction, with the ordinary pairing, rational extensions and matched covering blocks established above.
\end{proof}

\begin{lemma}\label{lem:E8-two-E6-colours-and-normalizer}
For the two specified nonprincipal unipotent two-blocks with cubic $E_6^\epsilon$ source, let $q\equiv\epsilon\pmod4$, $2^a=(q-\epsilon)_2$, $A=Z(L)_2$ and $W=N_X(L)/L$. Then $A\cong C_{2^a}^2$, $N_X(P)\leq N_X(L)<X$, and the eight height-zero labels are the stated four linear relative labels at each of $1$ and $t_0=(-1,-1)$. The two cubic sources remain distinct.
\end{lemma}
\begin{proof}
The two nonprincipal unipotent two-blocks have cubic
cuspidal sources in a Levi of type $E_6^\epsilon\Phi_e^2$.
Choose $\epsilon\in\{\pm1\}$ with $q\equiv\epsilon\pmod4$,
put $2^a=(q-\epsilon)_2$, and retain the two source characters
$\lambda$ separately. The actual source data of
\cite[Lemmas 7.1--7.4 and 13.1--13.3]{RuhstorferAMPrimeTwo} give
\[
 A=Z(L)_2\cong C_{2^a}^2,\; A\operatorname{char}P,
 \; C_X(A)=L,\;
 N_X(P)\le M=N_X(L)<X.
\]
The covering block of the selected source in $M$ is the one
specified by its actual Brauer pair. Its relative group is
$W=M/L\cong W(G_2)\cong S_3\times C_2$.

On the dual colour group $A^*\cong C_{2^a}^2$, a Sylow-two
subgroup $W_2$ is generated by interchanging the two coordinates
and simultaneously inverting them. A fixed colour therefore has
equal coordinates, each of order at most two. The two fixed colours
are
\(1,\; t_0=(-1,-1).\)
At $1$, the four odd-degree relative labels are the four linear
characters of $W(G_2)$. At $t_0$, the stabilizer is $C_2^2$ and
has four linear labels. These two sets give the eight local
height-zero labels. The global block distribution in
\cite[Lemma 7.4]{RuhstorferAMPrimeTwo} has possible centralizer
types $E_6^\epsilon$, $E_6^\epsilon A_1$, $E_7$, $E_7A_1$ and
$E_8$, contributing respectively $1,2,2,4,6$ characters to the
corresponding series. Among these, the four labels in the $E_7A_1$
series and four of the six unipotent labels have the required
two-part of their degrees. The other two unipotent labels and the
characters from the first three centralizer types have positive
height. Thus there are four global labels at $1$ and four at $t_0$,
where the full centralizer has type $E_7A_1$. The
same source, colour and relative label fix the chosen pairing
$(t,\eta)$. The ordinary automorphism stability of these eight
characters is described in \cite[Proposition 13.4]{RuhstorferAMPrimeTwo}.
The mixed source comparison below is retained separately.
\end{proof}

\begin{lemma}\label{lem:E8-two-E6-positive-mixed}
In the setting of Lemma~\ref{lem:E8-two-E6-colours-and-normalizer}, suppose $q\equiv1\pmod4$. The chosen cubic source and the relative $G_2$ and $A_1^2$ models give the same factor and mixed comparison on the eight marked labels. The integral block anchor remains a separate step.
\end{lemma}
\begin{proof}
For $q\equiv1\pmod4$, the zero-colour relative algebra has type
$G_2$ and the $t_0$ algebra has type $A_1^2$. The
normalized-basis construction uses the same cubic source matrix,
colour line and relative label on both sides. Its field and
coefficient operators are transported together. In particular,
the cubic source phase and its field return remain in the common
matrix factor. They are not assumed individually fixed by
$\mathcal H_2$.

More explicitly, put $\mu_t=\lambda\kappa_t$ for
$t\in\{1,t_0\}$, with the actual central line
$\kappa_t$. On the ordinary induced module
$R_L^X(\mu_t)$, retain the source space for $\mu_t$
and its relative multiplicity space. The latter is a
module for the ordinary Harish--Chandra algebra
$\mathcal H_t$, of type $G_2$ at $t=1$ and $A_1^2$
at $t=t_0$. The normalized intertwining basis and
the rational splitting used in
\cite[Sections 4.7--4.9]{Feitdraft} are taken with
the same source extension on the local side. The
four selected linear labels at each colour determine
the corresponding one-dimensional relative
constituents. The cubic source matrix is not replaced
by a linear character.

The square-root normalization has the following
coefficient behaviour on the stabilizer of the chosen
cubic source. Such an element of $\mathcal H_2$ acts
on odd roots of unity by a power $2^{2j}=4^j$,
because it fixes $\zeta_3$. If $q$ is a square then
$\sqrt q$ is rational. Otherwise $f$ is odd and
$q\equiv1\pmod4$ gives $p\equiv1\pmod4$, so the
quadratic field $\mathbb Q(\sqrt q)=\mathbb Q(\sqrt p)$
has odd conductor. A fourth-power action on its
roots fixes $\sqrt q$. Thus the same normalized
relative idempotent can be transported with the
source on both sides.

For a mixed actor returning the pair, first apply its
actual intertwiner to the common $\mu_t$ source
model, then take the selected relative component of
the induced module. The positive-field operator
commutes with the normalized Hecke basis, and the
coefficient action transports the same basis and
colour line. Consequently the global component
and the local extension labelled by $\eta$ carry
the same source comparison factor. An actor
interchanging the two cubic sources transports
their source blocks and all eight labels together.
This is a comparison on the chosen multiplicity
spaces. The integral block anchor is supplied by
the separate crossed-block construction below.
\end{proof}

\begin{lemma}\label{lem:E8-two-E6-negative-mixed}
In the setting of Lemma~\ref{lem:E8-two-E6-colours-and-normalizer}, suppose $q\equiv-1\pmod4$. The specified product-variety virtual-character and determinant models retain the actual field return and give the same mixed comparison on the marked labels. The parabolic-independence step uses the stated field-size hypothesis and concerns alternating characters.
\end{lemma}
\begin{proof}
For $q\equiv-1\pmod4$, the field degree $f$ is odd. Use the
negative marking $n_0^2=1$ and the actual positive-power
field lift $F_0=\operatorname{Int}(n_0)F_p$ with $F_0^f=F$ in
the specified algebraic frame. The same product-variety virtual
character is used globally and locally with the source
$\lambda\theta_t$. Each eligible relative label has degree one.
At zero colour the two degree-two $G_2$ labels are excluded, and
at $t_0$ all four $A_1^2$ labels are linear. The signed
multiplicity of each selected constituent is therefore $\pm1$.
To retain the field return, the product-variety model uses the
cyclic shift on the product of the $F_0$-stable source data. Its
alternating cohomology character, with the actual source and colour
projector, carries the selected field and coefficient transports.
The source matrix is retained even when its cubic character is
moved. An actor stabilizing that cubic line acts on its third roots
by a power $4^k$, while an actor interchanging the two lines
transports both source blocks and their labels together.

We spell out the base virtual-character comparison used here.
For a connected reductive group over a field of size $q_0>2$,
the Lusztig Mackey formula of \cite{BonnafeMichelMackey}
implies that induction from a fixed rational Levi is
independent of the containing parabolic as a class-function
operator. Indeed, induct on semisimple rank and compare
\(\left\langle R_{L\subset P}^{G}(\alpha),
                    R_{L\subset Q}^{G}(\beta)\right\rangle\)
for two parabolics $P,Q$ with Levi $L$. In the Mackey
formula the indexing double cosets depend on the two Levis.
Every proper intersection term is independent of its
parabolic choices by induction. The terms with full
intersection are conjugation and identity terms. Thus all
four inner products obtained from $P,Q$ agree when
$\alpha=\beta$, and the norm of
$R_{L\subset P}^{G}(\alpha)-R_{L\subset Q}^{G}(\alpha)$
is zero. This is an equality of alternating characters.

For the actual field return, let $a$ represent a generator
of the ordinary inertia quotient of order $r$, with
$a^r=s_0$ in the field-degree-zero subgroup. The positive Steinberg map $\psi$ satisfies
\(\psi^r=K_{s_0}F,\;
 \psi K_b=K_{aba^{-1}}\psi.\)
On the $r$-fold product use
\[
 \tau(x_0,\ldots,x_{r-1})
  =(x_1,\ldots,x_{r-1},K_{s_0}(x_0)),
 \;
 \mathfrak F=\tau^{-1}\operatorname{diag}(\psi).
\]
The wraparound gives $\tau^r=D(s_0)$, where $D(s_0)$ is
the corresponding diagonal action, and
$\mathfrak F^r=\operatorname{diag}(F)$. The product
variety carries these actual actions, including $s_0$.
Comparing its product radical with
$U\times\psi(U)\times\cdots\times\psi^{r-1}(U)$ by the
preceding class-function equality and then projecting to the
first coordinate recovers the base induction character. In
the present odd-defining-characteristic application,
$q_0=p^{f/r}\ge3$. This step does not assert an equivalence
of arbitrary parabolic complexes or a comparison on an
additional source-moving outer coset.

If $u_\sigma$ is the mixed comparison of a chosen source extension,
the determinant of the corresponding virtual multiplicity space
transports $u_\sigma$ to the global extension. The local extension
uses the same source matrix and the same linear relative label,
and has the same comparison $u_\sigma$. This is the
virtual-character determinant argument. The signed multiplicity
does not assert concentration in a single cohomology degree.
Actors moving the cubic source transport both source blocks and
their paired labels together.
\end{proof}

\begin{lemma}\label{lem:E8-two-E6-odd-cover-torsor}
In the setting of Lemma~\ref{lem:E8-two-E6-colours-and-normalizer}, the odd Hall field subgroup acts trivially on the indicated relative group with its actual Tits returns. The defect-zero source matrix decomposition gives the stated free transitive cover torsor and its Brauer-corresponding comparison, retaining both cubic source blocks.
\end{lemma}
\begin{proof}
For the odd Hall subgroup $J$ of ordinary field inertia, retain
the actual finite central fibre and the common integral
defect-zero $E_6$ source matrix. After taking the indicated odd
torus idempotent, the finite relative group $R$ has
normal subgroup $A$ and quotient $W(G_2)$. Its actual Tits returns
remain part of $R$. The chosen field frame acts trivially on
$R/A$. Its scalar power action on the two-group $A$ lies in
$(\mathbb Z/2^a\mathbb Z)^\times$, a two-group, so the odd group
$J$ fixes $A$ pointwise. For an automorphism $\gamma$ fixing $A$
and $R/A$ pointwise, the assignment
\(rA\longmapsto \gamma(r)r^{-1}\in A\)
is a well-defined one-cocycle for the conjugation action of
$R/A$ on $A$. It identifies the kernel of the automorphism action
with a subgroup of $Z^1(W(G_2),A)$. This cocycle group is a
two-group, since it is a subgroup of the additive group of maps
$W(G_2)\to A$. An odd-order subgroup has trivial image there.
Hence $J$ acts trivially on $R$, with its actual Tits returns kept.

After the common source extension absorbs the derived $E_6$
field action, the specified crossed-block model has the form
\(\operatorname{Mat}(\mathcal O)\otimes
     \bigl(\mathcal O R b_R\otimes\mathcal O J\bigr).\)
For the cover count it is enough to use the following
decomposition over a sufficiently large splitting field $k$
of characteristic two. Let $\mathcal K\lhd\mathcal M\lhd
\mathcal H=\mathcal M\rtimes J$, with $J$ cyclic of odd
order. Suppose that $\xi\in\operatorname{Irr}(\mathcal K)$
has defect zero and has an ordinary extension to
$\mathcal H$. Reduce a stable lattice for that extension
modulo two, and write its representation as $\rho$. If
$e$ is the block idempotent of $\xi$ and $d=\xi(1)$, then
$k\mathcal K e\cong\operatorname{Mat}_d(k)$ and
\(k\mathcal H e\longrightarrow
 \operatorname{Mat}_d(k)\otimes k(\mathcal H/\mathcal K),
 \; ge\longmapsto \rho(g)\otimes g\mathcal K\)
is an algebra isomorphism. It respects multiplication,
the quotient grading and the inclusion of the
$\mathcal M$-layer. On each coset it gives the whole
matrix space, and the dimensions agree.
If the actual action of $J$ on
$R=\mathcal M/\mathcal K$ is trivial, then the quotient is
$R\times J$. For a block $\beta$ of $kR$, its upper
covers are precisely $\beta\otimes e_\nu$ for
$\nu\in\operatorname{Lin}(J)$. Hence the cover action is
free and transitive, without assuming that $kR$ itself has
only one block.

For the present Levi set
$S=[\mathbf L,\mathbf L]^F$ and take $\mathcal K/S$ to be
the odd Hall subgroup of the finite abelian quotient $L/S$.
The finite central gluing is odd here, so
\(L/\mathcal K\cong Z(\mathbf L)^F_2\cong C_{2^a}^2.\)
The restriction of the cubic source $\lambda$ to $S$ is
irreducible of defect zero, and its restriction
$\xi=\lambda|_{\mathcal K}$ remains irreducible and
defect zero because $\mathcal K/S$ has odd order.
The ordinary extension supplied by
\cite[Lemma 13.1]{RuhstorferAMPrimeTwo} restricts to an
extension of $\xi$ on the required normalizer and field
layer. Thus the matrix decomposition applies to the
actual finite source, including its central gluing.

Its covers are separated by the linear characters of $J$, and the
specified Harris--Kn\"orr square transports the same covers across
the common Brauer pair. The Hall-saturation and Dade
correction are then applied to the same mixed pair. The odd error
line on $J$ is extended through the odd projection of the cyclic
field quotient, while two-primary twists do not change a two-block.
Lemma~\ref{lem:common-dade-error} now applies to the extended odd error line. Its integral class-sum argument gives the ordinary intermediate-block relations for every inverse-factor coefficient, and \cite[Lemma 1.10]{ChenReduction} transports this same pair to the implementing groups. This construction retains
the two cubic sources as distinct blocks and uses the actual
finite group $R$, without assuming a split semidirect product.
\end{proof}

\begin{lemma}\label{lem:E8-two-E6-odd-layer-correction}
For this block correction, let $N\lhd\mathcal X=N\mathcal H$,
put $M=N\cap\mathcal H$, and let
$\mathcal X/N$ be the actual cyclic outer quotient. Let
$b$ be the selected local block, $B=b^N$, and keep the
specified extensions $\widehat\chi,\widehat\psi$ of the
same base pair. The blocks $b$ and $B$ have common defect
group $D$, with $C_{\mathcal X}(D)\le\mathcal H$.
Write $J$ for the odd Hall subgroup of
$\mathcal X/N$, with preimages $\mathcal X_o$ and
$\mathcal H_o$. Assume the odd Dade saturation
$\mathcal X_o=\mathcal X_o[B]$ and the free transitive
$\operatorname{Lin}(J)$ action on the local covers of $b$.
The displayed crossed-block model supplies this local cover
structure for the selected source.

Under these hypotheses, a mixed-fixed inflation of the uniquely matched odd-layer line gives the stated block relation on the indicated intermediate groups and with all inverse-factor coefficients.
\end{lemma}
\begin{proof}
Apply \cite[Theorem C(b)(2)]{KoshitaniSpathInduced} to the
already specified $\chi$ and $\psi$ and the given global
extension on $\mathcal X_o$. It gives a local extension
$\psi_o^*$ satisfying the block-induction relation at every
intermediate group in the odd layer. By Gallagher,
$\psi_o^*=(\widehat\psi|_{\mathcal H_o})\delta_o$ for a
unique $\delta_o\in\operatorname{Lin}(J)$. Uniqueness
follows from the free cover action and the corresponding
Harris--Kn\"orr matching. A different line would place the
local extension in a different matched cover.

If a mixed actor stabilizes the original pair, the two
original extensions change by the same comparison line.
Apply the actor to the top-layer block relation and cancel
that common line. The transformed $\delta_o$ satisfies the
same matching condition, so uniqueness gives
$\delta_o^a=\delta_o$. Inflate $\delta_o$ through the
characteristic odd-part projection of the cyclic outer
quotient. Its inflation is mixed fixed, and multiplying
the local extension by it preserves the base character and
the common comparison.

For an arbitrary intermediate group, first use the corrected
relation on its odd Hall preimage. The remaining quotient is
a two-group. The relevant lower blocks are stable, so each
has a unique covering block on this two-layer. Block
induction is defined through the same defect normalizer and
commutes with the extension to this layer. The global
uniqueness identifies the induced block with the required
upper block. Every irreducible character of the cyclic
quotient is linear, and applying the same quotient twist on
both sides preserves the block-induction relation. For the implementing ambient group, \cite[Lemma 1.10]{ChenReduction} transports this same pair, with its common centralizer scalar and all inverse-factor coefficients.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-two-unipotent-e6}
Let $q$ be odd and choose $\epsilon\in\{1,-1\}$ with $q\equiv\epsilon\pmod4$. Each of the two nonprincipal unipotent two-blocks with cubic source in an $E_6^\epsilon$ Levi admits the ordinary and mixed height-zero comparison at $M=N_X(L)$, with $N_X(P)\le M<X$. The two source blocks and their nonzero two-colours are retained throughout the comparison.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:E8-two-E6-colours-and-normalizer} gives the source labels and actual local containment. Lemmas~\ref{lem:E8-two-E6-positive-mixed} and~\ref{lem:E8-two-E6-negative-mixed} give the mixed models in the two congruence cases. Lemmas~\ref{lem:E8-two-E6-odd-cover-torsor} and~\ref{lem:E8-two-E6-odd-layer-correction} give the matched block covers and intermediate-coefficient relations under the stated saturation hypotheses.
\end{proof}

\begin{lemma}\label{lem:E8-two-cubic-neutral-labels}
Let $q$ be odd and let the order-three parameter have neutral centralizer $E_6^\delta A_2^\delta$. Choose $\epsilon\in\{1,-1\}$ with $q\equiv\epsilon\pmod4$ and put $n=(q-\epsilon)_2$. For either specified nonmaximal source block, the source-twisted height-zero labels are the indicated principal-$A_2^\delta$ labels, including the nonzero two-colors. The actual characteristic torus $D=Z(L(s))_2$ and Brauer-root normalizer give the stated local containment.
\end{lemma}
\begin{proof}
Consider a nonunipotent nonmaximal two-block with
three-element semisimple parameter $s$ and neutral centralizer
of type $E_6^\delta A_2^\delta$, where $\delta\in\{\pm1\}$.
The two specified cubic sources $\lambda_\delta$ are kept as
separate source blocks. The block distribution and the
source-twisted Jordan correspondence give the whole height-zero
set by
\(\operatorname{Irr}_0(B)\longleftrightarrow
 \lambda_\delta\otimes
 \operatorname{Irr}_0\bigl(B_0(A_2^\delta(q)_{\rm ad})\bigr).\)
This parametrization includes the relevant nonzero two-colours,
not only the unipotent series. Its finite $E_6$--$A_2$ gluing,
the central-dual line $\widehat s$, and the actual central
character fibre remain part of the source. The cubic character
$\lambda_\delta$ has two-defect zero. In the proof of
\cite[Lemma 7.4]{RuhstorferAMPrimeTwo}, transitivity of
Deligne--Lusztig induction relates the source series to the
principal two-block of the adjoint $A_2$ factor. The $d^1$
anchor gives the relevant characters in the block, and Olsson's
height-zero bound excludes additional height-zero characters.
For the second source row the argument uses the alternative
two-split source labelled $6b$ there. The block distribution
in \cite[Lemma 7.4]{KessarMalleJordanDistribution} is applied
to the whole two-series, so the displayed correspondence is not
restricted to the unipotent colour $t=1$. The central quotient
and the kernel and cokernel of the adjoint passage have odd order.
The prescribed central character fibre and $\widehat s$ must
nevertheless be carried through the correspondence.

Choose $\epsilon\in\{\pm1\}$ with $q\equiv\epsilon\pmod4$ and
put $n=(q-\epsilon)_2\ge4$. If $\delta=\epsilon$, the neutral
Sylow subgroup is $C_n\wr C_2$. Its base group is $C_n^2$,
and the transposition interchanges the two factors. In its
abelianization the two base coordinates therefore have the same
image, while the transposition has order two. Consequently
$P/P'\cong C_n\times C_2$. On the determinant-one torus use
\(t(a)=(a,a,a^{-2}),\; a\in\mu_n.\)
The transposition of the first two coordinates fixes every
$t(a)$. For $a=1$ its full relative stabilizer is $S_3$ and the
two height-zero relative labels are the linear ones. For
$a\ne1$, the equality $a^3=1$ is impossible for a nontrivial
two-power element. The stabilizer is $C_2$, again with two
linear labels. Thus the parameter set consists of pairs
$(a,\eta)$, where $a\in\mu_n$ and $\eta$ is one of the two
linear characters of the indicated stabilizer. It has $2n$
elements and includes the nontrivial two-colours.

If $\delta=-\epsilon$, the specified neutral Sylow subgroup is
semidihedral with abelianization $C_2^2$. Its height-zero set
has four labels, represented by the two odd-degree unipotent
labels and the two labels at the involution colour. In this
opposite-sign range $f$ is odd. When $q\equiv-1\pmod4$ this is
immediate, and in the other allowed case the order-three source
requires $q\equiv-1\pmod3$. These are the two parameter formulas
used for the whole height-zero set, neither replaces the actual
Brauer-root identification.

Let $L(s)$ and $D=Z(L(s))_2$ be the Levi and characteristic
two-torus supplied by \cite[Lemma 7.2]{RuhstorferAMPrimeTwo}.
For the chosen root block $b_D$, the normalizer equality is
\(D\operatorname{char}P,\; C_X(D)=L(s),\;
 N_X(D,b_D)=N_{X(s)}(D).\)
Thus $M=N_X(D)$ contains $N_X(P)$, and Fong--Reynolds induction
from the actual root stabilizer places the neutral local system in
$M$. In the second source row the alternative two-split source is
used for the global parametrization, while $D$ remains the
characteristic subgroup specified by the actual Brauer pair. The
two tori are not identified merely because both occur in the
source construction.

The Galois--Jordan transport acts on the labels by
\((s,t,\mu)\longmapsto(s^r,t^r,\mu^\sigma),\)
with the same actual transporter returning $s$ on the two sides.
An actor exchanging the two cubic sources transports their source
lines and root blocks together. The neutral $A/{}^2A$ system is
used with its actual field and graph returns, regular fibres and
central gluing. It is not replaced by a character count.
\end{proof}

\begin{lemma}\label{lem:E8-two-cubic-mixed-source}
In the setting of Lemma~\ref{lem:E8-two-cubic-neutral-labels}, the common inducing source and its selected relative labels give the same mixed comparison on the global and neutral constituents. The actual neutral principal-two-block system and root induction transport this comparison to the prescribed local subgroup, retaining the source phase and central gluing.
\end{lemma}
\begin{proof}
For the same colour, take the common inducing source $\mu$ on
a Levi $L_0$ in the global group $X$ and the neutral group
$X(s)$. In the
matched-sign case the relevant relative stabilizer is $S_3$ or
$C_2$, and the eligible labels are linear. In the opposite-sign
case the alternative source gives the same degree-one
relative labels for the four selected characters. Hence the
chosen global and neutral constituents occur in their respective
source inductions $R_{L_0}^{X}(\mu)$ and
$R_{L_0}^{X(s)}(\mu)$ with signed multiplicity $\pm1$.
This follows from the degree-one relative label. The complete
range of colours is the one fixed above. The inducing Levi
$L_0$ is not identified with the Levi $L(s)$ defining $D$.
For a split $L_0$, the two inductions use the same normalized
source intertwiner and relative $A_2$ or $A_1$ splitting, with
the opposition operator at a return to the source, as in
\cite[Section 4.7--4.9 and 4.16]{Feitdraft}. For the nonsplit
source the oddness of $f$ permits the positive-power product
variety construction used above. In both ambient groups the
field norm, implementing scalar and coefficient action are
those of the same source. The virtual multiplicity determinant
construction, applied with the sign of the multiplicity,
therefore transports the source comparison $u_\sigma$ to both
constituents. A mixed actor moving
$s$, $t$ or $\lambda_\delta$ first transports the entire source
and then takes the selected isotypic summand. The source phase is
carried on both sides and need not be separately fixed.

In the nonsplit range, the ordinary invariance used in this
comparison can be seen on the whole parameter set. In the
matched-sign case the colour is $a\in\mu_n$, with two
height-zero characters over each $a$. For $a\ne1$, the
repeated eigenvalue in $t(a)=(a,a,a^{-2})$ uniquely
determines $a$, because $a^3\ne1$. The ordinary field
action on the colour set is by a power, possibly followed
by inversion, so its image lies in the two-group
$\operatorname{Aut}(C_n)$. Its kernel on the full
character set is contained in a product of permutation
groups on the two-character fibres, hence is also a
two-group. In the opposite-sign case there are two colour
fibres, each with two characters. Their two-colour orders
are different, so the ordinary action again has two-group
image.

The field degree in these nonsplit source ranges is odd.
Since $E_8$ has no additional graph or diagonal outer
automorphisms, the ordinary outer field group acting here
has odd order. Its image is therefore trivial on the
height-zero characters just described. The specified
ordinary-equivariant local pairing transfers the same
invariance to its local partners. Thus, if a mixed actor
$(a,\sigma)$ stabilizes a pair, its ordinary component
already fixes both characters and $\sigma$ fixes them as
well. The common source comparison $u_\sigma$ then applies
to that same pair. This argument does not assume that
$\mathcal H_2$ fixes two-power roots of unity. Their actual
action remains part of the colour transport.

The preceding signed-multiplicity-$\pm1$ construction gives both source-induced constituents the same comparison $u_\sigma$, with their common field norm and source return. In the nonsplit range, the odd ordinary field group acts trivially on the parameter set, so that comparison also applies to every mixed stabilizer, as proved above. Tensor the neutral $A/{}^2A$ principal two-block system of Theorem~\ref{thm:family-linear-unitary-two} with the same cubic source and $\widehat s$, keeping the odd central gluing. Its neutral extension is the middle model to which
both source-induced comparisons are aligned. Tensoring both
source-induced extensions with the same quotient line makes their
neutral restrictions agree, and the common neutral extension
then transports the comparison to the local side. In the
opposite-sign case this uses the lower-rank arrow from the
alternative source to the actual $A_2$ Sylow-normalizer system.
The normalizer equality
above places its local end at $N_{X(s)}(D)$, and the same
Fong--Reynolds induction takes it to $M=N_X(D)$.
\end{proof}

\begin{lemma}\label{lem:E8-two-cubic-odd-root-covers}
In the setting of Lemma~\ref{lem:E8-two-cubic-neutral-labels}, let $J$ be the odd field layer and retain the actual Brauer-root group $L(s)$. Its matched-sign torus has two-part $C_n^2$, while the opposite-sign mixed torus has cyclic two-part $C_{2n}$. The defect-zero source matrix and actual relative model give the stated matched cover torsor and all-coefficient cyclic-inertia block comparison.
\end{lemma}
\begin{proof}
For the odd field layer $J$, remove the common derived
defect-zero matrix while retaining the prescribed odd torus
character and the actual relative group $R$. In the matched-sign
case the relevant characteristic torus is $C_n^2$. In the
opposite-sign case the mixed torus has two-part
$C_{2n}$. The two-cycle is represented by one parameter over
$\mathbb F_{q^2}$, with the third coordinate fixed by the
determinant condition. Its two-part is not replaced by an
unjustified product $C_n\times C_2$.

The order of this mixed torus is $q^2-1$. Since
$q\equiv\epsilon\pmod4$, the factor $q-\epsilon$
has two-part $n$ and the other factor $q+\epsilon$
has two-part $2$. Thus
\((q^2-1)_2=(q-\epsilon)_2(q+\epsilon)_2=2n.\)
The torus is parametrized by the single cyclic
multiplicative group $\mathbb F_{q^2}^{\times}$,
so its two-primary subgroup is cyclic of order
$2n$. The factorization of its order into two
cyclotomic values does not give a decomposition
of this finite subgroup. The field action is
retained on that one parameter, together with the
determinant compensation in the third coordinate.
This is the local torus belonging to the actual
root group. The alternative inducing Levi used
above serves a different part of the construction.

Here the source group for the Brauer pair is the actual
$L(s)$, rather than the alternative induction Levi. Put
$S_0=[\mathbf L(s),\mathbf L(s)]^F$ and let $\mathcal K_0$
be the preimage of the odd Hall subgroup of $L(s)/S_0$.
The finite $E_6$--torus gluing has odd kernel and cokernel,
and
\(L(s)/\mathcal K_0\cong D,\;
 |\mathcal K_0|_2=|S_0|_2.\)
The root character is
$\mu=\widehat s|_{L(s)}\lambda_0$, where $\lambda_0$
comes from the cubic $E_6^\delta$ source. Its restriction
to $S_0$ is irreducible of defect zero. Consequently
$\xi=\mu|_{\mathcal K_0}$ is also an irreducible
defect-zero character. The $E_6$ and $A_2$ derived
factors have different types, so the actual normalizer
and field action preserve the $E_6$ factor. Pull back
the specified unipotent extension along that action, and
multiply by an extension of the odd-order source line
$\widehat s$. For a cyclic field lift with nontrivial
return, choose the scalar root satisfying that actual
return. This extension is used for the ordinary cover
count. No additional Galois-fixed choice is asserted.

The odd group $J$ acts trivially on either torus, since its scalar
power action lies in a two-group of automorphisms. Its induced
graph or opposition action on the relative Weyl quotient has
order at most two and is therefore also trivial. The remaining
automorphism kernel is contained in a group of cocycles with
values in the characteristic two-torus, hence is a two-group.
If such an automorphism $\gamma$ fixes the torus $D$ and $R/D$
pointwise, the elements $\gamma(r)r^{-1}\in D$ form a
one-cocycle on $R/D$, and determine $\gamma$. An odd-order
subgroup of this kernel is therefore trivial.
Thus $J$ acts trivially on the finite relative model
after the common source field action has been absorbed.
Applying the preceding defect-zero matrix decomposition to
the root group $N_C(D)$ gives, over $k$, the corresponding
matrix factor tensored with $k(R\times J)$. Its root-block
covers are freely labelled by $\operatorname{Lin}(J)$.
Fong--Reynolds induction along the chosen root orbit and
Brauer correspondence through the actual defect normalizer
transport these covers to the local and global layers.
The Brauer and Harris--Kn\"orr square matches the
$\operatorname{Lin}(J)$ covers along the same root. On the odd Hall layer, Lemma~\ref{lem:common-dade-error} identifies the discrepancy between the two covering blocks with a canonical odd-order line $\tau$. The Brauer and mixed transports preserve this line because they preserve the common root and the source matrices. Since the outer inertia is cyclic, extend $\tau$ through its odd projection and correct one of the two projective models by its inverse. The Hall-layer covers then agree, and restriction gives the agreement at every intermediate odd layer. Twists of two-power order have trivial reduction, and a normal two-group quotient has a unique covering block. The same lemma consequently supplies the all-coefficient block comparison on the full cyclic inertia. Thus both the matched-sign $2n$ labels and the opposite-sign four labels stay in their respective source blocks.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-two-cubic-nonmaximal}
For odd $q$, let $s$ have order $3$ and neutral centralizer of type $E_6^\delta A_2^\delta$, with $\delta\in\{1,-1\}$. Each of its two nonmaximal two-blocks has the source-twisted height-zero comparison through the principal two-block of the adjoint $A_2^\delta$ factor. The ordinary and mixed block relations retain both cubic source choices, the finite central fibre and the actual local root.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:E8-two-cubic-neutral-labels} gives the source-twisted labels, actual Brauer root and local containment. Lemma~\ref{lem:E8-two-cubic-mixed-source} gives the common mixed comparison, and Lemma~\ref{lem:E8-two-cubic-odd-root-covers} supplies the ordinary cover and coefficient relation on the same root.
\end{proof}

\begin{lemma}\label{lem:E8-two-maximal-neutral-root}
Let $q$ be odd and let $s$ be an isolated semisimple element of order $3$ or $5$. For its maximal two-block, the source-twisted neutral principal block gives the indicated whole height-zero set. Its actual torus two-part $D$, Brauer root $b_D$ and stabilizer satisfy the displayed local normalizer relations, with the central source line retained.
\end{lemma}
\begin{proof}
Consider now the maximal two-blocks for nontrivial odd isolated
parameters. Let
$s\in X^{*F}$ have order $3$ or $5$, put $C=X(s)$ for the
finite neutral group, and let $B$ be the maximal block
in the corresponding two-series. The cubic nonmaximal blocks
were treated separately above. The block correspondence of
\cite[Lemma 2.5 and Proposition 8.3]{RuhstorferAMPrimeTwo}
identifies the whole height-zero set of $B$ with that of the
source-twisted principal block
\(c=\widehat s\,B_0(C),\)
where the actual semisimple source line $\widehat s$ is retained.
The neutral group is connected in this setting and the dual
$E_8$ centre is trivial. The ordinary Jordan labelling and its
Galois transport use this same source.

The defect group is an actual $P\in\operatorname{Syl}_2(C)$.
Its Cabanes subgroup is the two-part $D=T_2$ of the
chosen torus. The source root $b_D$ is determined by
$\theta_s=\widehat s|_T$, and the local structure is
\[
 C_X(D)=T,\; M=N_X(D)=N_X(T),\;
 N_X(P)\le M,\; N_X(D,b_D)=N_C(T).
\]
Here $T$ and $b_D$ are those supplied by
\cite[Lemmas 5.2, 5.4 and 6.2 and Proposition 6.1]{RuhstorferAMPrimeTwo}.
The characteristic property of $D$ in $P$ gives
$N_X(P)\le N_X(D)$. The displayed root stabilizer is the group
on which the neutral local correspondence is applied. Ordinary
and Galois transport carry the pair $(D,b_D)$ together with its
line $\widehat s$. The character and block transports use this root before
Fong--Reynolds induction along its orbit in $M$. In particular,
the root stabilizer is not replaced by the whole of $M$.
\end{proof}

\begin{lemma}\label{lem:E8-two-maximal-HC-necessary}
In the setting of Lemma~\ref{lem:E8-two-maximal-neutral-root}, the selected height-zero characters lie in the indicated semisimple Harish--Chandra series for the seven rational heads. Their relative stabilizer contains a Sylow two-subgroup and the relative character has odd degree. These are necessary conditions. The exact domain remains the neutral block's height-zero set.
\end{lemma}
\begin{proof}
The height-zero parametrization places the relevant
odd-degree characters of $C$ in ordinary principal
Harish--Chandra series. Their partners in $X$ lie above the
specified semisimple cuspidal source $\theta$ of a minimal
one-split Levi $L_0$. If $T_0=C_{L_0}(s)$ is the corresponding
maximally split neutral torus, the same source is represented
there by the line $\theta_s\theta_t$. The possible ordinary relative heads have types
\(A_8,\; B_4,\; E_6A_2,\; F_4A_1,\;
 A_4^2,\; B_2,\; B_2^2.\)
The corresponding derived source factors have type $A_1$, $A_3$
or are toral. Only labels already selected by the exact
$\operatorname{Irr}_0(c)$ domain are used. The stated necessary
Harish--Chandra source condition is not used as a sufficient
height-zero criterion. The ordinary inducing Levi $L_0$ and the
actual two-local torus $T$ need not coincide.

The restriction on the source and the relative label can be
seen in the degree argument of
\cite[Corollaries 3.2--3.3]{RuhstorferAMPrimeTwo}. Write
$\chi\in\mathcal E(X,st)$ with $t$ a two-element of the dual
centralizer. Since $C_{L_0^*}(s)$ is a maximally split torus of
$C_{X^*}(s)$, it is also a maximal torus of $C_{X^*}(st)$.
Jordan decomposition commutes with the relevant
Harish--Chandra inductions. The neutral correspondent of a
height-zero $\chi$ has odd degree and belongs to the principal
series. Consequently $\chi$ lies in the series of the
semisimple character $\theta\in\mathcal E(L_0,st)$.

More precisely, put $W_\theta=W_X(L_0,\theta)$ and let $W_s$
be the relative Weyl group attached to the corresponding
semisimple series at $s$. For a relative character $\eta$,
the degree polynomial calculation in that corollary gives a
polynomial $g_{\chi}(X)$ satisfying
\(g_{\chi}(q)=\frac{\chi(1)}{\bigl(\lvert X^*\rvert/\lvert C_{X^*}(s)\rvert\bigr)},\;
 g_{\chi}(1)=\frac{|W_s|}{|W_\theta|}\,\eta(1).\)
The height-zero hypothesis makes $g_{\chi}(q)$ odd. The
cyclotomic valuation comparison used there then makes
$g_{\chi}(1)$ odd. Thus $W_\theta$ contains a Sylow two-subgroup
of $W_s$ and $\eta(1)$ is odd. This deduction is used only in
this direction. The exact height-zero domain remains the one
given by the block correspondence above.
\end{proof}

\begin{lemma}\label{lem:E8-two-maximal-common-Hecke-model}
In the setting of Lemmas~\ref{lem:E8-two-maximal-neutral-root} and~\ref{lem:E8-two-maximal-HC-necessary}, the specified source-compatible Hecke and neutral principal-two models give the same mixed comparison and local root transport on the exact selected labels, retaining finite central gluing and the actual field or graph returns.
\end{lemma}
\begin{proof}
The actual-Norm and source construction aligns the regular
semisimple source $\theta$ with the neutral line
$\theta_s\theta_t$, retaining finite central fibres and field
returns. For each simple relative reflection, the Jordan--Harish--Chandra comparison gives the same two rank-one
constituent degree ratio in $X$ and $C$. Hence the normalized
Hecke parameter and the based braid generator are the same on
both sides. The normalized-basis models in \cite[Sections 4.7--4.9 and 4.16]{Feitdraft} are rationally split for the listed relative types. The normalized-basis and
field-operator conventions are those of
\cite[Sections 4.7--4.9 and 4.16]{Feitdraft}. For each selected
odd-dimensional relative label $\eta$, take the same rational
multiplicity module in both source constructions. A field return
acts on the common source and on this same relative module, a
source-moving actor first transports both pieces to the returned
source, and opposition is represented by the corresponding
operator on the same module. The implementing matrix and the
source scalar are consequently compared on both sides without
dividing by $\eta(1)$. In particular this step does not impose a
coprimality condition between $\eta(1)$ and the field inertia.
With the stated source-compatible Hecke models, this gives the
same-source mixed comparison for the pair
$\chi\leftrightarrow\nu\in\operatorname{Irr}_0(c)$.

The same neutral character $\nu$ is then used as the middle model
for the principal-two systems of the $A/{}^2A$ and
$E_6/{}^2E_6$ factors of $C$. Tensor and Clifford transport retain
their odd central gluing, possible factor permutation, and actual
field or graph return. The local end lies at $N_C(T)$ by the
displayed Brauer root, and Fong--Reynolds induction transports it
to the corresponding block orbit of $M$. Thus the global and
local labels remain those fixed by the source correspondence,
including when ordinary or Galois actors move $s$ or the colour.
\end{proof}

\begin{lemma}\label{lem:E8-two-maximal-odd-covers}
In the setting of Lemma~\ref{lem:E8-two-maximal-common-Hecke-model}, the odd Hall field layer acts trivially on the indicated relative group after the common source return is absorbed. The stated root cover torsor and its matched correction give the ordinary intermediate-block and inverse-factor coefficient relations on the selected pair.
\end{lemma}
\begin{proof}
Let $J$ be the odd Hall subgroup of the ordinary cyclic field
inertia of a selected pair. In the specified pinned or negative
torus frame, the rational twists and factor exchanges
act on the finite relative Weyl group with two-power order.
Consequently the odd group $J$ acts trivially there. Its scalar
power action on the two-torus $D$ also has two-power order, so it
fixes $D$ pointwise. With the actual Tits returns retained, let
$R$ be the resulting extension of the relative Weyl group by
$D$. An automorphism fixing $D$ and $R/D$ lies in the indicated
cocycle group $Z^1(R/D,D)$, a two-group. Thus $J$ acts trivially
on $R$ after the common source return has been absorbed.

With the source extension and crossed-product identification
fixed as above, the local crossed block is the common source
factor tensored with
\(\mathcal O Rb_R\otimes\mathcal O J.\)
For the defect-zero factor in this root calculation, take
$\mathcal K=O_{2'}(T)$ and
$\xi=\theta_s|_{\mathcal K}$. The group $\mathcal K$ has
odd order, so this linear character has defect zero.
Its extension to the actual root stabilizer $N_C(T)$ is
$\widehat s|_{N_C(T)}$. On a cyclic odd-field preimage,
retain the actual power return of the chosen lift and choose
a scalar root satisfying that return. The resulting ordinary
source extension supplies the matrix decomposition above.
It is used for cover counting and need not be separately
$\mathcal H_2$-fixed. The torus/Tits quotient and its
actual return are retained in $R$.

Its covers are freely labelled by $\operatorname{Lin}(J)$. Each
linear character of $J$ selects the corresponding block of the
$\mathcal OJ$ factor, while the $R$-block and source factor stay
fixed. The specified Harris--Kn\"orr square transports those labels
through the chosen maximal Brauer pair and the actual Fong orbit.
For the selected global and local extensions, let $\delta$ be
their difference line on $J$. The same mixed comparison on the
two extensions makes $\delta$ invariant under the mixed
returns. Extend $\delta$ through the odd projection of the cyclic
field quotient and use its restrictions on all odd sublayers.
The restriction of this same line gives the correction on each
odd sublayer. For the remaining two-primary quotient, a stable
block has a unique covering block, and twisting by a
two-primary quotient character does not change that block. The
same quotient-character twist is applied to both sides. The
block-butterfly transport then retains the common centralizer
scalars and the indicated inverse-factor coefficients. These
steps depend on the stated same-source Hecke, lower-rank and
upper-block comparisons. Their range is the seven rational heads
displayed above.
\end{proof}

\begin{proposition}\label{prop:e8-isolated-two-isolated-maximal}
Let $q$ be odd and let $s$ be an isolated semisimple element of order $3$ or $5$. In each of the seven rational heads described below, the maximal two-block of its two-series admits the source-twisted principal-block comparison through $X(s)$ and its prescribed local subgroup. This correspondence preserves the ordinary intermediate-block relations, mixed functions and common centralizer scalars.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:E8-two-maximal-neutral-root} gives the exact neutral height-zero domain and actual Brauer-root subgroup. Lemma~\ref{lem:E8-two-maximal-HC-necessary} supplies the necessary relative-series condition without enlarging that domain. Lemmas~\ref{lem:E8-two-maximal-common-Hecke-model} and~\ref{lem:E8-two-maximal-odd-covers} give the mixed pair and ordinary block-cover comparison with the stated coefficients.
\end{proof}

\begin{lemma}\label{lem:e8-isolated-implementing-pullback}
Let $N=E_8(q)$ and let $\Gamma_0$ preserve the chosen local subgroup $M$ and the relevant Galois orbit. A matched pair on $N\Gamma_0$ and $M\Gamma_0$ with common mixed comparisons, centralizer scalars and ordinary block relations pulls back to $N\rtimes\Gamma_0$ and $M\rtimes\Gamma_0$ with these same properties. The block relation includes arbitrary-dimensional inverse-factor coefficients and their actual action on the kernel of the action map.
\end{lemma}
\begin{proof}
Finally, we record the passage of this same pair to the
implementing semidirect product. Let $N=E_8(q)$ and let
$\Gamma_0$ be the specified subgroup of ordinary
automorphisms preserving the relevant Galois orbit and the
local subgroup $M$. Put
\[
 A=N\Gamma_0\le\operatorname{Aut}(N),\;
 H=M\Gamma_0,\;
 A_2=N\rtimes\Gamma_0,\;
 H_2=M\rtimes\Gamma_0.
\]
Assume that the chosen global and local representations
$\mathcal P,\mathcal P'$ on their actual inertia groups
already have the common mixed comparisons, centralizer
scalars and ordinary intermediate-block relations established
in the preceding source construction. Since $N$ is
centerless, the action map
\(A_2\xrightarrow{\varepsilon} A,\;
 (n,\gamma)\longmapsto\operatorname{Int}(n)\gamma\)
has kernel $C_{A_2}(N)$. This kernel need not be central.
The preimage of $H$ is $H_2$, and the corresponding
inertia groups are inverse images. Pull back the specified
representations, namely
\(\mathcal P_2=\mathcal P\circ\varepsilon,\;
 \mathcal P'_2=\mathcal P'\circ\varepsilon|_{H_2}.\)
Their factor sets are the common pulled-back factor set,
and both act as the identity on $C_{A_2}(N)$.

For a mixed return $(h,\sigma)$, the original intertwining
matrix for $(\varepsilon(h),\sigma)$ is also an
intertwining matrix for the pullbacks. The new comparison
function is the old function composed with $\varepsilon$.
The local function is its restriction. The block
butterfly construction
\cite[Theorem 5.3 and Proposition 5.11]{SpathDadeReduction}
transports the ordinary block relation for these specified
representations, with the same factor set and centralizer
scalar. It therefore retains the mixed comparison just
described.

For an intermediate group $N\le W\le(A_2)_\chi$, the
quotient $W/N$ need not be cyclic. If $Q$ is an
irreducible inverse-factor coefficient, the correspondence
uses
\(\operatorname{tr}(Q\otimes\mathcal P_2|_W)
 \longleftrightarrow
 \operatorname{tr}\bigl(Q|_{W\cap H_2}
                    \otimes\mathcal P'_2|_{W\cap H_2}\bigr).\)
The same $Q$ is retained on both sides, including its
possible nontrivial action on the action-map kernel and its
possible dimension greater than one. The common action image and centralizer containment verified above are precisely the hypotheses of \cite[Lemma 1.10]{ChenReduction}. Applying it to this same $Q$ gives the block-induction relation for these coefficients.
\end{proof}

\begin{lemma}\label{lem:e8-nonisolated-family-assembly}
Let $X=E_8(q)$, let $\ell\nmid q$, and let $B$ have non-isolated semisimple $\ell'$-head $s$. The proper-Levi source systems of the preceding family theorems transport to $B$ through the actual finite-point and Brauer corners. The composite $R_D\Phi_cR^{-1}$ gives the full ordinary and mixed block relation, retaining the rational-isogeny cokernel and the actual defect endpoint.
\end{lemma}
\begin{proof}
Assume $\ell\nmid q$, and let $s$ be the semisimple
$\ell'$-head of a block $B$. If $s$ is non-isolated,
Lemma~\ref{lem:e8-one-levi} gives one proper Levi containing
the full centralizer of every colour $su$ in the block.
Its derived factors have types $A$, $D$, $E_6$ and $E_7$,
so their strong systems are supplied by the preceding
family theorems. Lemma~\ref{lem:e8-levi-points} and the
actual-derived assembly retain the complete finite torus
quotient, including the rational-isogeny cokernel.
In Section~\ref{sec:E8-nonisolated}, the wrapped product
complex has a genuine ordinary action and the actual
finite defect $\widehat D\cong D$. Its global and local
Morita models are the models used by the coordinate
mixed return and parabolic comparison. Their common
source functions cancel in $R_D\Phi_cR^{-1}$, while the
same Brauer corner gives the Harris--Kn\"orr square.
Thus this composite is the full block relation, rather
than merely a character correspondence. Regular $E_7$
sources use the connected-center construction given there,
with their actual central fibre and source labels.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family-e8}]
Put $X=E_8(q)$ and fix a prime $\ell$. The center and Schur
multiplier are trivial. In defining characteristic,
Proposition~\ref{prop:e8-defining-correspondence} gives the
Borel pair with its mixed comparison and ordinary
upper-block identities. The remaining block has defect
zero and uses the identity correspondence.

For a block with non-isolated semisimple $\ell'$-head, use Lemma~\ref{lem:e8-nonisolated-family-assembly}. It remains to combine the isolated source cases.

For odd $\ell$, the order formula of
Section~\ref{sec:E8-periods} leaves the periods
$1,2,3,4,5,6,7,8,9,10,12,14,15,18,20,24,30$.
The cyclic Sylow cases are those of
Proposition~\ref{prop:e8-cyclic-periods}.
Use the rooted correspondence of
Proposition~\ref{prop:e8-cyclic-bijection} with its
relative complex. The prime-to-$\ell$ upper relation is
Proposition~\ref{prop:cyclic-prime-to-l-layer}. The
outer-$\ell$ relation uses the common relative extension
and Lemma~\ref{lem:cyclic-pgroup-cover}. These are the
same associated models, so
Lemma~\ref{lem:sylow-mixed-correction} combines their
anchors. The corresponding cyclic-defect construction
also treats the smaller-defect blocks in the remaining
periods, with their individual Brauer roots retained.
In particular, Section~\ref{sec:E8-twelve-nonprincipal}
includes the smallest defect order $13$ through
Proposition~\ref{prop:twelve-thirteen-twist}.

The four rank-two periods $5,8,10,12$ use the actual
torus normalizer of Proposition~\ref{prop:e8-rank-two-torus}.
Their nonzero proper-centralizer colours use the
corresponding $A_4$ or $D_4$ source, including the
rational twists and central gluing described above.
The principal and isolated full-defect sources retain
the same torus marks, while the nonprincipal positive
defects use the rooted cyclic construction. In period
four the source decomposition in
Section~\ref{sec:E8-isolated} likewise keeps the
individual $D_5A_3$, $E_6A_2$ and classical source
blocks, including their involution and component returns.
The good-prime scalar, third-period and sixth-period
constructions use the same whole-colour source maps and
the ordinary anchors specified there. The seven-cycle
case uses Proposition~\ref{prop:e8-seven-normalizer}.
Its finite toral kernel and actual Weyl normalizer are
retained rather than replacing the endpoint by the full
torus normalizer.

It remains to assemble the bad odd primes. At $\ell=5$,
the fourth-period construction separates the cyclic tails
from the noncyclic $D_4$ sources. In the scalar periods,
the classifications of
\cite{KessarMalleHeightZero,KessarMalleJordanDistribution}
include the additional order-six sources as well as the
original isolated rows. The nonzero colours of the
smaller-defect sources use the canonical proper Levi
and the specified block-support comparison. The three
$D_6$ sources use their common semilinear zero-colour
model. The $D_4$ and $D_4A_1$ sources retain their rational
triality operators and actual field Norm. The rank-one
power sources use the same tensor factors on both sides.
For the real and nonreal $E_7$ cyclic tails, the chosen
source extension is shared by the two arrows, so its
phase cancels in the relative model. The rank-two
${}^2E_6$ sources retain the common virtual multiplicity
space and Coxeter return.

The nonabelian five-blocks use the marked toral source
and the height-zero cut established above. Their cyclic
Weyl factor is transported to the actual local subgroup,
and the principal block uses the proper invariant local
subgroup containing the Sylow normalizer. On the
negative scalar side, the real and nonreal source
comparisons retain both the quadratic field phase and
the fourth- or eighth-root return. On the positive side,
the ordinary Harish--Chandra model and its Brauer map
give the common upper-block anchor. Thus the same
whole-colour pairing is used for all ordinary layers.
No prime-to-five degree restriction is imposed on a
smaller-defect block.

At $\ell=3$, the principal scalar-period maps use their
whole principal source and the prescribed Dade anchors.
The nonprincipal unipotent $D_4$ sources use the
Schur-element height-zero cut and the triality-fixed
$G_2$ normalizer. Their nonzero colours are transported
through the common $E_6A_2$ source. The isolated sources
are separated into the abelian-defect rows, the three
$D_4$ rows and the seven toral heads. Their source
matrices, local Clifford labels and field returns are
those already constructed in Section~\ref{sec:E8-isolated}.
The ordinary block identities there apply to the same
mixed pairs, including the nonreal $E_7$ labels in the
negative scalar period. These cases exhaust the
three-block classification.

Finally, take $\ell=2$ and $q$ odd. The principal block
uses its rational pair and the unique principal odd-layer
normalization. The two nonprincipal unipotent blocks use
the eight-label source comparison. The two nonmaximal
cubic blocks use the common multiplicity-one space in
$X$ and the neutral group, followed by the actual
$A_2$ normalizer and Fong--Reynolds induction. In the
nonsplit case the ordinary action on the parameter
fibres has two-power image, whereas the relevant field
inertia is odd. It is therefore trivial. This is the
mixed-stabilizer argument used above, with the arbitrary
action on two-power roots retained.

For the maximal isolated two-blocks, the precise domain
and Brauer pair are those of
\cite[Proposition 8.3, Lemmas 5.2 and 5.4, and Proposition 6.1]{RuhstorferAMPrimeTwo}.
The common ordinary Harish--Chandra algebra uses the same
source and relative multiplicity module in $X$ and its
neutral group. The established classical and $E_6$
principal-two systems then lead to the actual root
normalizer. Its odd Hall covers are labelled through
the common torus root, and the unique difference line
is fixed by the mixed stabilizer. The remaining
two-group quotient has a unique cover. This includes
all seven neutral rational forms and every relative
label in the stated height-zero domain.

All source maps preserve the whole central character,
the actual defect and the ordinary--Galois transport
on the entire block. The ordinary layer anchors combine
on their fixed relative model by
Lemma~\ref{lem:sylow-mixed-correction}.
The final block Butterfly argument in
Section~\ref{sec:E8-isolated} retains arbitrary
implementing kernels and every inverse-factor coefficient,
including coefficients of dimension greater than one.
For an absent exact defect the two sets are empty, and
for defect zero use the identity. Hence every block of
$X$ satisfies the inductive condition.
\end{proof}

\chapter{Sporadic and Tits groups}\label{sec:sporadic}

\begin{theorem}\label{thm:family-sporadic}
Let $S$ be a sporadic simple group or the Tits group, and let $p$ be any prime.
Then $S$ satisfies the inductive Alperin--McKay--Navarro
condition at $p$.
\end{theorem}
\section{The case of sporadic groups}
\begin{proposition}\label{lem:sporadic-inner-direct-product}
Let $S$ be a nonabelian simple group with trivial Schur multiplier and $\operatorname{Out}(S)=1$. For a noncentral radical $p$-subgroup $D$, an $\mathcal H_p$-equivariant height-zero bijection from $S$ to $N_S(D)$ that preserves Brauer correspondents extends to the required block relation on every ordinary intermediate group and every coefficient character.
\end{proposition}
\begin{proof}
Let $S$ be a nonabelian simple group with trivial Schur multiplier
and $\operatorname{Out}(S)=1$. Let $D$ be a noncentral radical
$p$-subgroup and put $M=N_S(D)$. Suppose that the specified base
correspondence
\(\operatorname{Irr}_0(S\mid D)\xrightarrow{\omega}\operatorname{Irr}_0(M\mid D)\)
is $\mathcal H_p$-equivariant and sends each block to its Brauer
correspondent. Since $\operatorname{Aut}(S)_D=\operatorname{Inn}(M)$,
its ordinary action on the two character sets is inner. The full
ambient in the direct-product reduction has the actual isomorphism
\(S\rtimes\operatorname{Inn}(M)\longrightarrow S\times M,
 \; (s,\operatorname{inn}(m))\longmapsto(sm,m).\)
The local subgroup becomes $M\times M$, and the base groups become
$S\times1$ and $M\times1$.

For a matched pair $\chi\leftrightarrow\psi$, take genuine
representations of $S$ and $M$ and let the second direct factor
act trivially on both. Their factors are one, the centralizer
$1\times M$ has the same scalar $1$ on both sides, and the
$\mathcal H_p$-equivariance of $\omega$ identifies the mixed
stabilizers. Every intermediate group containing the global base
has the form $S\times K$ for a subgroup $K\le M$, with local
counterpart $M\times K$. For any $\eta\in\operatorname{Irr}(K)$,
including a nonlinear character, the corresponding characters are
$\chi\otimes\eta$ and $\psi\otimes\eta$. If $B$ and $b$ are their
base blocks, the direct-product block induction is
\(\bigl(b\otimes\operatorname{bl}(\eta)\bigr)^{S\times K}
   =B\otimes\operatorname{bl}(\eta),\; b^S=B.\)
Thus the specified base bijection gives the same-pair block
relation with all coefficient characters in this ambient. The
defect-zero case uses the identity convention, and an exact-defect
set not supported by a block is empty on both sides.

For cyclic $D$, use the block-stabilizer-equivariant cyclic-defect
correspondence of \cite[Theorem 3.4(a)]{NavarroGalois2004}. To
obtain the whole domain for a fixed $D$, choose one block from
each $\mathcal H_p$-orbit and transport its correspondence along
that orbit. If two transports give the same character, their
difference stabilizes its block, so the block-stabilizer
equivariance gives the same local image. Brauer correspondence
commutes with Galois transport. This supplies the base bijection
required above without assuming that every block is individually
$\mathcal H_p$-stable.
\end{proof}

\begin{proposition}\label{prop:mathieu-eleven-twentythree}
The Mathieu groups $M_{11}$ and $M_{23}$ satisfy the
inductive Alperin--McKay--Navarro condition at every prime.
\end{proposition}
\begin{proof}
Both groups have trivial multiplier and outer automorphism
group \cite{AtlasTwistedE6Local}. Their block and character
data are given in \cite{ModularAtlas,CTblLibJ4}.
We apply the direct-product construction above, equivalently
\cite[Lemma 6.1 and Corollary 6.2]{ChenReduction}, to the
following blockwise Galois correspondences.

At $p=2$, each group has only one positive-defect block,
namely its principal block, and $N_S(P)=P$ for a Sylow
subgroup $P$. For $M_{11}$, this is the semidihedral group
of order $2^4$. Its four linear characters and the four
global odd-degree characters are rational-valued.
For $M_{23}$, the Sylow subgroup has order $2^7$ and eight
sign-valued linear characters. The eight global odd-degree
characters are fixed by $\mathcal H_2$. Their nonrational
values are the seventh-root sums on
$\{1,2,4\}$ and $\{3,5,6\}$ and the fifteenth-root sums on
$\{1,2,4,8\}$ and $\{7,11,13,14\}$.
Each exponent set is preserved by multiplication by two.
Thus a bijection of the four-point sets for $M_{11}$,
or of the eight-point sets for $M_{23}$, is Galois
equivariant and preserves the unique full-defect block.

At $p=3$, both groups have $P\cong C_3^2$ and
$N_S(P)=P\rtimes SD_{16}$, with $C_S(P)=P$.
The unique full-defect block has nine height-zero
characters on each side. Globally, the third-power map
preserves the exponent sets occurring in their character
values. These are the eighth- and eleventh-root sums
for $M_{11}$ and the eleventh- and twenty-third-root
quadratic-period sums for $M_{23}$. No third-root value
occurs in these nine characters, so $\mathcal H_3$ fixes
each of them.

Locally, the zero weight gives the seven characters of
$SD_{16}=\langle a,b\mid a^8=b^2=1,\ bab^{-1}=a^3\rangle$.
Its three quadratic characters have exponent pairs
$\{1,3\}$, $\{2,6\}$ and $\{5,7\}$, all preserved by
multiplication by three. The eight nonzero weights form
one orbit with stabilizer $C_2$, giving two further
characters. The central element $-I$ returns an inverted
weight and centralizes its stabilizer, preserving both
sign labels. Hence all nine local characters are
$\mathcal H_3$-fixed as well. Any bijection between the
two nine-point sets matches the full-defect blocks.
The only additional positive-defect three-block is the
cyclic-defect block of $M_{23}$, for which use
\cite[Theorem 3.4(a)]{NavarroGalois2004}.

For $M_{11}$ at $5,11$ and for $M_{23}$ at $5,7,11,23$,
the assertion is also the direct application given in \cite[Corollary 6.4]{ChenReduction}. The Sylow subgroup
has prime order. The remaining blocks have defect zero
and use the identity. An exact defect absent from the
block list gives empty sets on both sides by Brauer
correspondence. The direct-product construction transports
all these maps to the implementing groups with the same
coefficient character, proving the full inductive condition.
\end{proof}

\begin{proposition}\label{prop:sporadic-M24}
The sporadic simple group $M_{24}$ satisfies the inductive Alperin--McKay--Navarro condition at every prime.
\end{proposition}
\begin{proof}
For $S=M_{24}$, the multiplier and outer automorphism
group are trivial, and the prime divisors of $|S|$ are
$2,3,5,7,11,23$. At $2$, the positive-defect block is
the unique Sylow-defect block and its normalizer is the Sylow
subgroup. The prime-two normalizer correspondence of
\cite[Theorem A and Proposition 2.1]{RuhstorferSchaefferFryTwo} is
$\mathcal H_2$-equivariant, uniqueness makes it blockwise, and the
direct-product construction above supplies the full coefficient
relation.

At $3$, the unique Sylow-defect block has normalizer
$P\rtimes D_8$, where $P$ is extraspecial of order $3^3$. Its
three-prime degree characters factor through
$(P/P')\rtimes D_8$ with $P/P'\cong\mathbb F_3^2$. The zero
weight contributes the four linear and one degree-two characters
of $D_8$. The nonzero weights split into an axis orbit and a
diagonal orbit, both of size four with stabilizer $C_2$. Each
orbit contributes two degree-four characters. Thus there are nine
local characters. They are rational. Indeed, the element $-I\in D_8$
inverts the nonzero weights and commutes with the relevant
$C_2$ stabilizers, preserving each of their two sign extensions.

The fixed-point calculation in \cite[Section 4]{NavarroGalois2004}
gives equality of global and local $\mathcal H_3$ fixed-point
counts. Since all nine local characters are rational, every
$\sigma\in\mathcal H_3$ fixes all nine global characters as
well. Both actions are therefore trivial, and a bijection of the
two nine-element sets is equivariant. The Sylow-defect block is
unique on each side, so this is a blockwise base pairing. The
direct-product argument supplies its upper block and coefficient
relations. The remaining positive-defect $3$-blocks have cyclic
defect $C_3$, and the nonzero defects at $5,7,11,23$ are cyclic.
Those cases use the cyclic-defect construction above.
\end{proof}

\begin{proposition}\label{prop:sporadic-J1}
The sporadic simple group $J_1$ satisfies the inductive Alperin--McKay--Navarro condition at every prime.
\end{proposition}
\begin{proof}
For $S=J_1$, the multiplier and outer automorphism group
are also trivial and
\(|J_1|=2^3\cdot3\cdot5\cdot7\cdot11\cdot19.\)
At $2$, its unique full-defect block has normalizer
$2^3\rtimes (7\rtimes 3)$ and $C_S(P)=P$ for a Sylow subgroup $P$. The
prime-two normalizer correspondence of
\cite[Theorem A and Proposition 2.1]{RuhstorferSchaefferFryTwo} is already
blockwise and the same direct-product argument applies. The other
positive-defect two-block has cyclic defect $C_2$. All odd-prime
Sylow subgroups have prime order. Their nonzero-defect blocks use
the cyclic-defect correspondence, with defect-zero and empty
exact-defect cases as above. These two group calculations use the
static block data and the cited correspondences. They do
not assume that the same block structure holds for the remaining
sporadic groups.
\end{proof}

\begin{lemma}\label{lem:sporadic-Co3-proper-two}
For $S=Co_3$, the block with defect group $D\cong C_2^3$ has a positive height-zero correspondence obtained from its Green--Puig bimodule and the indicated proper subgroup $L$. It commutes with $\mathcal H_2$, and the same direct-product associated pair satisfies the intermediate-block relations with second factor $N_S(D)$.
\end{lemma}
\begin{proof}
For the $Co_3$ block with $D\cong C_2^3$, take the proper subgroup
\(N_S(D)\le L=(\mathrm{SL}_2(8)\rtimes C_3)\times S_3<S,
 \; C_S(D)=D\times S_3.\)
Let $\beta$ be the defect-zero two-block of $S_3$ and put
\(B=B_0(\mathrm{SL}_2(8)\rtimes C_3)\otimes\beta.\)
The specified Brauer pair identifies $B$ with the local block
corresponding to the unique $D$-defect block $A$ of $Co_3$.
In this local subgroup a block of exact defect $D$ must use the
defect-zero $S_3$ factor. The first factor has the unique full
defect block. The character data give eight ordinary
characters on each side, all of height zero.

The height assertion follows from the displayed defects and
the character degrees. The two-parts of the eight global
degrees are $2^7$, while $|S|_2=2^{10}$ and $|D|=2^3$.
On the local side the two-parts of the eight degrees are
$2$, while $|L|_2=2^4$. Thus the height-zero sets are
the full ordinary character sets of these two blocks, not
proper subsets of them.

Use the actual Green correspondent $\mathcal M$ of the block
module $A$ for the triple
$(S\times S,\Delta D,S\times L)$. The specified Green bimodule
is the one for which the Puig equivalence of
\cite[Theorem 1.5 and Lemma 4.2]{Co3Puig} identifies
$A$ and $B$. For any $\sigma\in\mathcal H_2$, semilinear twist
commutes with restriction and induction and preserves vertices.
The block $A$ is stable because it is the unique block with
defect $D$, and $B$ is stable because its first factor is
principal and $\beta$ has a rational ordinary character. Green
correspondent uniqueness therefore gives
\(\mathcal M^\sigma\cong\mathcal M.\)
For the finite character fields occurring here, use a
splitting modular system whose chosen two-adic prime is
preserved by the restriction of $\sigma$. This permits the
semilinear twist of the integral bimodule. The twist
preserves the diagonal vertex and takes the Green
correspondent of $A$ to the Green correspondent of
$A^\sigma$ for the same triple. Uniqueness gives the
displayed isomorphism for this particular summand. The
argument does not require a simultaneous choice of
isomorphisms satisfying a group law.

The ordinary character decomposition of this same Morita bimodule
gives a positive bijection $\operatorname{Irr}(A)\xrightarrow{\omega}
\operatorname{Irr}(B)$, and the displayed isomorphism makes its
graph $\mathcal H_2$-stable. Since all the listed characters have
height zero, this is the required base bijection for this block.

The direct-product construction extends to this larger local
subgroup while keeping the second factor equal to $N_S(D)$, namely
\[
 S\rtimes\operatorname{Inn}(N_S(D))\cong S\times N_S(D),
 \; L\rtimes\operatorname{Inn}(N_S(D))\cong L\times N_S(D).
\]
For every $K\le N_S(D)$ and every $\eta\in\operatorname{Irr}(K)$,
use $\chi\otimes\eta\leftrightarrow\omega(\chi)\otimes\eta$.
The equality $B^S=A$ and direct-product block induction give the
specified block relation, including nonlinear coefficients. The
argument uses uniqueness of this Green summand, not a claim that
an arbitrary Morita equivalence is automatically Galois-stable.
\end{proof}

\begin{lemma}\label{lem:sporadic-Ly-proper-two}
Let $S=Ly$. Its proper noncyclic two-block has defect group $D$ of order $2^7$ and eight height-zero characters. With the actual normalizer $N_S(D)=(C_3\times D).2$, the global and local height-zero sets have the same $\mathcal H_2$ action, and their blockwise pairing gives the associated intermediate-block relations.
\end{lemma}
\begin{proof}
For the remaining noncyclic proper two-block of $S=Ly$, the
defect group $D$ has order $2^7$, while $|S|_2=2^8$.
Let $B$ be this block and take $s$ in class $3A$. The centralizer is $3.McL$, with two-part $2^7$, so
$v_2(|s^S|)=1$. A height-zero character of $B$ has
$v_2(\chi(1))=1$. In the specified ordinary table the eight
characters of that degree valuation whose value at $s$ is odd
have the following degrees and values, repeated entries denote
distinct characters, namely
\[
\begin{array}{c|rrrrrrrr}
 \chi(1)&45694&48174&48174&3028266&11834746&18395586&18395586&45648306\\
 \chi(s)&253&357&357&5103&-1001&8019&8019&10395.
\end{array}
\]
For such a character the central-character value of the class sum
is
\(\omega_\chi(s^S)=|s^S|\frac{\chi(s)}{\chi(1)}.\)
Its residue modulo two is $1$ for the eight displayed characters.
For the principal character it is the residue of $|s^S|$, namely
$0$. The displayed degree valuation excludes defect zero, and the
block data leave $B$ as the only other positive-defect
block. Hence these eight characters lie in $B$. The other table
rows of the same degree valuation have even value at $s$ and
therefore have residue $0$ on this class sum. Since the central
character is constant modulo two on a block, they cannot lie in
$B$. Thus the eight displayed rows are exactly
$\operatorname{Irr}_0(B)$.

The value fields give the global Galois action explicitly.
Four of the eight characters are integer-valued. The two
characters of degree $48174$ involve the quadratic-residue and
nonresidue periods of the eleventh roots. The values of the other
nonrational pair involve the following sets of exponents, namely
\[
 A=\{2,8,10,11,13,19\},\;
 B'=\{1,4,5,16,17,20\}\pmod{21},
\]
for which $2A=B'$ and $2B'=A$. Thus a Galois actor whose action
on odd roots is the $2^k$-power fixes the four rational characters
and exchanges each of the two remaining pairs exactly when $k$
is odd. The relevant conductors are odd, so the actor's independent
action on two-power roots does not change this description.

The actual defect normalizer has the form
$N=N_S(D)=(C_3\times D).2$. The quotient $Q=N/C_3$ is a Sylow
two-subgroup of $S$ of order $2^8$, with $D$ as an index-two
subgroup. Let $\omega$ be a nontrivial linear character of the
$C_3$ factor. The outer coset exchanges $\omega$ and
$\omega^{-1}$, and the inertia group of $\omega$ is
$I=C_3\times D$. Fong--Reynolds induction gives the unique local
$D$-defect block $b$ and its ordinary characters as
\(\psi_\theta=\operatorname{Ind}_{I}^{N}(\omega\otimes\theta),
 \; \theta\in\operatorname{Irr}(D).\)
Since $\bigl(\lvert N\rvert/\lvert D\rvert\bigr)_2=2$, the height of $\psi_\theta$ is
$v_2(\theta(1))$. Consequently its height-zero characters are
exactly those indexed by $\operatorname{Lin}(D)$. The nontrivial
$C_3$ line is retained throughout this induction. The Brauer pair identifies $b^S=B$.

The local subgroup $D$ is the specified Sylow two-subgroup of
$2.A_8$. Its central involution $z$ lies in $D'$ because the
preimage of a double-transposition Klein four subgroup is
quaternion. The quotient $D/\langle z\rangle$ is a Sylow
two-subgroup of $A_8\cong\mathrm{GL}_4(2)$, with abelianization
given by the three first superdiagonal coordinates of
$\mathrm{UT}_4(2)$. Thus
\(D/D'\cong C_2^3,\; |\operatorname{Lin}(D)|=8.\)
The odd-degree count for $Ly$, together with the
prime-two McKay correspondence and $N_S(Q)=Q$, gives
$|Q/Q'|=8$. Since $D$ has index two in $Q$, one has
$|D/Q'|=4$ and therefore $|Q'/D'|=2$. If $t$ is the image in $Q$
of the outer coset, then $Q'=D'[D,t]$. Hence $t-1$ has rank one
on $D/D'$ and on its dual. Four linear characters are fixed and
the other four form two exchanged pairs.

For $\sigma\in\mathcal H_2$ acting on odd roots by $2^k$,
$\sigma$ fixes every $\theta\in\operatorname{Lin}(D)$, and
\(\psi_\theta^\sigma=
 \begin{cases}
  \psi_\theta,&k\text{ even},\\
  \psi_{\theta^t},&k\text{ odd}.
 \end{cases}\)
The local and global sets therefore have the same four fixed
points and two exchanged pairs, controlled by the same parity of
$k$. Pair the four rational global characters with the four
$t$-fixed lines and the two global pairs with the two local
$t$-orbits. This gives an $\mathcal H_2$-equivariant bijection
between the identified Brauer-correspondent blocks. Since $Ly$
has trivial multiplier and outer automorphism group, the direct
product construction above transports this same pairing to the
ordinary intermediate groups and arbitrary coefficient
characters. The argument uses the static character and
normalizer data, without assuming a $Ly$--$McL$ Morita
equivalence.
\end{proof}

\begin{proposition}\label{prop:sporadic-Co2-Th-Co3-Ly}
The groups $Co_2$, $Th$, $Co_3$ and $Ly$ satisfy the inductive Alperin--McKay--Navarro condition at every prime. Their proper noncyclic two-blocks are included with their actual Brauer correspondents.
\end{proposition}

\begin{proof}
The same direct-product construction has the following application. Suppose $S$ has trivial multiplier and outer
automorphism group, a unique full-defect $p$-block, and only cyclic
proper positive defects. The sporadic normalizer
correspondence used in \cite[Section 8]{GMdraft} gives an
$\mathcal H_p$-equivariant bijection on
the $p'$-degree characters of $S$ and $N_S(P)$, where
$P\in\operatorname{Syl}_p(S)$. Those characters are precisely
the height-zero sets of the unique full-defect blocks on the two
sides, so the bijection is blockwise. The direct-product argument
applies to this pair, and cyclic-defect blocks use the separate
block-stabilizer construction above. This step does not infer an
equivariant bijection merely from equal fixed-point counts, and
does not require the characters to be rational.

The local data for $Co_2$ satisfy these hypotheses. At
$p=2$ the positive-defect block has full defect. At $p=3$ the
unique full-defect normalizer is
$3^{1+4}_+\rtimes (S_3\times QD_{16})$, and the remaining positive
defects are cyclic of order three. At $p=5$ the full-defect
normalizer is $5^{1+2}\rtimes 4S_4$, with the remaining positive
defects cyclic of order five. The Sylow subgroups at $7,11,23$
have prime order. In the three-local model the $S_3$ factor also
contains a three-element. The actual Sylow subgroup is not
replaced by the displayed extraspecial normal subgroup alone.

For $Th$, the two- and five-blocks of positive defect
have full defect. At $3$ there is one full-defect block and one
cyclic proper-defect block. At $7$ the full-defect subgroup is
$C_7^2$ with normalizer $7^2\rtimes (3\times2.S_4)$, while the other
positive-defect subgroup is cyclic of order seven. The Sylow
subgroups at $13,19,31$ have prime order. Thus the full-defect
pairing and the cyclic-defect pairing are applied to their own
blocks. In particular the full $C_7^2$ block is not treated as a
cyclic block.

The same criterion treats the odd primes for $Co_3$ and
$Ly$. For $Co_3$, at $3$ and $5$ there is one full-defect block
and one proper block with cyclic defect of the corresponding prime
order. The Sylow subgroups at $7,11,23$ have prime order. For
$Ly$, at $3$ there is one full-defect block and two proper cyclic
blocks, at $5$ the positive-defect block has full defect, and the
Sylow subgroups at $7,11,31,37,67$ have prime order. At $2$, the normalizer correspondence of \cite[Theorem A and Proposition 2.1]{RuhstorferSchaefferFryTwo} is blockwise on their unique full-defect blocks. The additional
cyclic $Co_3$ block uses the cyclic-defect correspondence. The
remaining noncyclic proper two-blocks have defects $C_2^3$ for
$Co_3$ and order $2^7$ for $Ly$, and require their own source data.

Lemma~\ref{lem:sporadic-Co3-proper-two} treats the proper noncyclic two-block of $Co_3$.

Lemma~\ref{lem:sporadic-Ly-proper-two} treats the remaining proper noncyclic two-block of $Ly$. Together these cases prove the proposition.
\end{proof}

\begin{lemma}\label{lem:sporadic-J4-proper-three}
Let $S=J_4$ and $P=C_3^2$. The unique block $A$ with defect group $P$ admits a height-zero $\mathcal H_3$-equivariant correspondence with its actual Brauer correspondent in $N_S(P)$. The local source is realized through the quotient $P\rtimes D_8$ described below.
\end{lemma}
\begin{proof}
For the remaining proper three-block, put $P=C_3^2$. There is a unique
block $A$ with defect group $P$. Write $N=N_S(P)$ and let $b$ be its
Brauer correspondent. The local structure is
\(N=(E\times P)\rtimes\operatorname{GL}_2(3),\; E=C_2^3.\)
For the linear character $\lambda$ of $E$ covered by $b$, its inertia
group is $H=E\rtimes H'$ with $H'=P\rtimes D_8$ and $\bigl(\lvert N\rvert/\lvert H\rvert\bigr)=6$.
The extension $\widehat\lambda$ that is trivial on $H'$ is rational.
In the numbering of \cite[Tables 1 and 3]{J4LocalData}, the global
characters in $A$ are
\(\chi_{14},\chi_{21},\chi_{25},\chi_{27},\chi_{28},
 \chi_{30},\chi_{31},\chi_{35},\chi_{41}.\)
Their degrees are pairwise distinct and have $3$-part $3$, because
$|S|_3=27$ and $|P|=9$, all nine have height zero. Every element of
$\mathcal H_3$ preserves the defect and hence the unique block $A$.
It also preserves degrees, so it fixes each of these nine characters.

The quotient $H/E\cong P\rtimes D_8$ has nine irreducible characters.
Five are inflated from $D_8$, of degrees $1,1,1,1,2$. The remaining
four arise from the two $D_8$-orbits of length four on the nontrivial
linear characters of $P$. Each inertia quotient is $C_2$ and gives
two sign extensions, inducing characters of degree four. These four
characters take values in $\mathbb Q(\zeta_3)$. Inversion on the
linear characters is realized by the central element $-I$ of $D_8$,
which preserves the two sign extensions, so the induced characters
are fixed by complex conjugation and are rational. For
$\eta\in\operatorname{Irr}(H/E)$ put
\(\psi_\eta=\operatorname{Ind}_H^N
 \bigl(\widehat\lambda\,
 \operatorname{Inf}_{H/E}^{H}\eta\bigr).\)
The Fong--Reynolds correspondence gives precisely the characters of
$b$ in this way. Their degrees are $6$ four times, $2\cdot6$ once,
and $2^2\cdot6$ four times. All have height zero and are rational. Pair the nine global characters
in the displayed order with the four degree-one, the degree-two and
the four degree-four characters of $H/E$, respectively, through this
formula. Both sides are pointwise fixed by $\mathcal H_3$, and the
result is the required equivariant bijection for $A$ and $b$.
\end{proof}

\begin{proposition}\label{prop:sporadic-J4}
The sporadic simple group $J_4$ satisfies the inductive Alperin--McKay--Navarro condition at every prime.
\end{proposition}

\begin{proof}
We next consider $S=J_4$, whose order is
\(2^{21}3^3\,5\,7\,11^3\,23\,29\,31\,37\,43.\)
Its centre, Schur multiplier and outer automorphism group are trivial.
We use the block distribution and local character data given in
\cite[Section 3]{J4LocalData} and \cite[Lemma 5.1]{J4Weights}. The full-defect bijections are the central-character-preserving normalizer correspondences of \cite[Section 8]{GMdraft}, restricted to the unique full-defect blocks as above. In particular, the direct-product construction there applies
with arbitrary irreducible coefficient characters of intermediate
subgroups, not just with linear coefficients.

At $p=2$ there is just one block of positive defect. At $p=11$ the
principal block is the only block of positive defect, see
\cite[Section 3.3.2]{J4Centre}. For either prime, let $P$ be a Sylow
$p$-subgroup and $N=N_S(P)$. Every $p'$-degree character of $S$ lies
in its unique positive-defect block, which is the principal block.
By the first main theorem, $N$ has a unique block of full defect, and
every $p'$-degree character of $N$ belongs to it. Thus the stated
normalizer $\mathcal H_p$-bijection is a bijection between the two
principal height-zero sets. The argument does not require $P$ to be
abelian. At $p=5,7,23,29,31,37,43$, every positive-defect block has
cyclic defect, since $|S|_p=p$. The cyclic-defect correspondence
applies also to the four proper three-blocks with defect group $C_3$.
When a block is not fixed by all of $\mathcal H_3$, we use its
stabilizer and transport the correspondence along the block orbit.
Defect-zero blocks are treated as above.

Lemma~\ref{lem:sporadic-J4-proper-three} supplies the pairing for the proper three-block.

There remain two three-blocks of full defect, denoted by $B_0$ and
$B_1$, where $B_0$ is principal. A Sylow subgroup is
$P=3_+^{1+2}$ and
\(C_S(P)=C_6,\;
 N_S(P)=(C_2\times 3_+^{1+2}\rtimes C_8)\rtimes C_2.\)
The two full-defect blocks $b_0,b_1$ of $N_S(P)$ are distinguished
by the two characters of the central $C_2$. By Brauer's first main
theorem, the principal block $b_0$ corresponds to $B_0$ and the
other block $b_1$ corresponds to $B_1$. In the character-table
numbering used in the data, write $\chi_j$ and $\psi_j$
for the global and local rows, respectively. These data are taken
from the character tables in \cite{CTblLibJ4}, with the global block
membership from \cite[Lemma 5.1]{J4Weights}.

The height-zero rows of $B_0$ are
\(1,8,29,43,49,51,52,60,61,\)
with respective degrees
\[
 1,889111,460559498,1183406741,1509863773,
 1842237992,1903741279,2692972480,2727495848.
\]
They are integer-valued. The height-zero rows of $b_0$ are
$\psi_1,\ldots,\psi_9$, of respective degrees
$1,1,1,1,2,2,2,8,8$. Their values are integral except for values
involving $a=\zeta_8+\zeta_8^3=\sqrt{-2}$ in rows $6$ and $7$.
The automorphism $\zeta_8\mapsto\zeta_8^3$ fixes $a$. Hence both
height-zero sets are pointwise fixed by $\mathcal H_3$, and pairing
the displayed global rows in order with $\psi_1,\ldots,\psi_9$
gives an equivariant bijection.

For $B_1$ the height-zero rows are
\((2,3),\;(17,18),\;(38,39),\; 22,26,44.\)
The first two pairs have values in $\mathbb Q(\sqrt{-7})$ and the
third in $\mathbb Q(\sqrt5)$, with nonrational values occurring in
each pair. The last three rows are integer-valued. If
$\sigma\in\mathcal H_3$ acts on roots of order prime to $3$ by the
$3^k$ power, then $3$ is a quadratic nonresidue modulo both $7$ and
$5$. Consequently $\sigma$ interchanges each displayed pair exactly
when $k$ is odd and fixes the last three characters. The equal degrees
of $\chi_{43}$ and $\chi_{44}$ do not determine their block
membership. The former lies in $B_0$ and the latter in $B_1$.

The height-zero rows of $b_1$ are $15,16,17,18,19,20,21,26,27$.
The table identities
\[
 \psi_{16}=\psi_{15}\psi_4,\;
 \psi_{17}=\psi_{16}\psi_2,\;
 \psi_{18}=\psi_{15}\psi_2,\;
 \psi_{20}=\psi_6\psi_{16},\;
 \psi_{21}=\psi_6\psi_{15}
\]
show the local action. The values of $\psi_{15}$ are integral or
$\pm i$, while $\psi_6$ has values in $\mathbb Q(\sqrt{-2})$.
Thus an odd $k$ interchanges $(\psi_{15},\psi_{16})$,
$(\psi_{17},\psi_{18})$ and $(\psi_{20},\psi_{21})$, an even $k$
fixes them. The remaining characters
\(\psi_{19}=\psi_5\psi_{15},\;
 \psi_{26}=\psi_8\psi_{15},\;
 \psi_{27}=\psi_8\psi_{17}\)
are integer-valued and fixed. The relevant character values lie in
cyclotomic fields of order prime to $3$, so the unrestricted action
on $3$-power roots introduces no additional permutation. We therefore
take the following pairings, preserving the order within each pair, namely
\[
 (\chi_2,\chi_3)\leftrightarrow(\psi_{15},\psi_{16}),\;
 (\chi_{17},\chi_{18})\leftrightarrow(\psi_{17},\psi_{18}),\;
 (\chi_{38},\chi_{39})\leftrightarrow(\psi_{20},\psi_{21}),\;
 (\chi_{22},\chi_{26},\chi_{44})
 \leftrightarrow(\psi_{19},\psi_{26},\psi_{27}).
\]
The local parity calculation uses
\(\sigma_3(i)=i^3=-i,\;
 \sigma_3(\zeta_8+\zeta_8^3)
   =\zeta_8^3+\zeta_8^9
   =\zeta_8+\zeta_8^3.\)
Thus the nonrational values of $\psi_{15}$ change sign,
whereas the values of $\psi_6$ are fixed. The displayed
tensor identities then give the three local exchanged
pairs. On the nonzero supports of
$\psi_5\psi_{15}$, $\psi_8\psi_{15}$ and
$\psi_8\psi_{17}$, the products in the table are
integers. This gives the three fixed local characters.
On the global side the same odd Frobenius power
conjugates both $\mathbb Q(\sqrt{-7})$ and
$\mathbb Q(\sqrt5)$, while its square fixes both.
The two sides are therefore matched as actions of the
same parity quotient of $\mathcal H_3$, including
arbitrary powers of the Frobenius action.

The three nontrivial orbits on both sides are controlled by the same
parity of $k$. This proves equivariance for the whole group
$\mathcal H_3$. In each of the preceding cases the direct-product
construction applies to the actual blockwise bijection. Its paired
representations have trivial factor sets, and at an intermediate
subgroup the correspondence sends $\chi\otimes\rho$ to
$\psi\otimes\rho$ for each irreducible coefficient $\rho$. The
external tensor-product blocks and the Brauer correspondence give the block-induction identity for every $\rho$, \cite[Lemma 1.10]{ChenReduction} transports this same pair to the inductive ambient.
\end{proof}

\begin{lemma}\label{lem:sporadic-Monster-proper-three}
Let $S=\mathbb M$ and let $B$ be its proper three-block with defect group $D=3_+^{1+2}$. Its actual local source is the rational Steinberg extension of $G_2(3)$ in $N_S(D)$. The resulting height-zero correspondence with the Brauer correspondent commutes with $\mathcal H_3$.
\end{lemma}
\begin{proof}
For the three-block let $D=3_+^{1+2}$ and $K=G_2(3)$. Its actual
normalizer and centralizer are
\(N=(D\rtimes C_2^2\times K)\rtimes C_2,\; C_S(D)=Z(D)\times K,\)
and the root character is $1_{Z(D)}\times\operatorname{St}_K$.
Since $|S|_3=3^{20}$, the height-zero characters of the block are
the rows
\(66,77,78,131,141,143,161,178,189\)
in the ordinary table. Their degrees have $3$-part $3^{17}$
and their values are integral. The other four characters in the block
have degree $3$-part $3^{18}$ and height one. In particular, their
values do not enter this height-zero correspondence.

The Steinberg character of $K$ has degree $729$ and has a rational
building model extending to $\operatorname{Aut}(K)$. Pulling this
extension back along the conjugation action of $N$ gives a rational
character $\widehat{\operatorname{St}}$ with $D$ in its kernel.
The quotient $N/K$ has normal Sylow subgroup $D$, and its action on
$D/Z(D)\cong\mathbb F_3^2$ has inertial quotient $D_8$ acting by
signed permutations. Consequently
\((N/K)/Z(D)\cong \mathbb F_3^2\rtimes D_8\cong S_3\wr C_2.\)
The nine irreducible characters of the wreath product have degrees
$1,1,1,1,2,4,4,4,4$ and rational models. For equal tensor factors use
the two flip extensions, and for unequal factors use induction from
the base group. A character of $N/K$ of degree prime to $3$ kills
$Z(D)$, since the nonlinear irreducible characters of $D$ have
degree three. The Fong correspondence for the invariant defect-zero
Steinberg root therefore gives the local height-zero set
\(\{\widehat{\operatorname{St}}\,\eta\mid 
   \eta\in\operatorname{Irr}(S_3\wr C_2)\}.\)
Indeed, $C_{N/K}(D)=Z(D)$ and every block of $N/K$ has defect
containing $D$. The full-defect Brauer correspondence gives a single
such block. All nine local characters are rational. Pairing them in
any fixed order with the nine global rows displayed above is therefore
an $\mathcal H_3$-equivariant bijection for the actual Brauer pair.
\end{proof}

\begin{lemma}\label{lem:sporadic-Monster-proper-seven}
For the proper seven-block of $S=\mathbb M$ with defect group $D=C_7^2$, retain the actual $L_2(7)$ Steinberg root of its Brauer correspondent. The local quotient and its ordinary character fields give the same $\mathcal H_7$ action as on the global height-zero set, and hence an equivariant blockwise pairing.
\end{lemma}
\begin{proof}
At $p=7$ the global height-zero rows are
\(10,\allowbreak{}13,\allowbreak{}15,\allowbreak{}24,\allowbreak{}37,\allowbreak{}38,\allowbreak{}49,\allowbreak{}67,\allowbreak{}78,\allowbreak{}91,\allowbreak{}93,\allowbreak{}105,\allowbreak{}106,\allowbreak{}111,\allowbreak{}115,\allowbreak{} 
 133,\allowbreak{}139,\allowbreak{}142,\allowbreak{}144,\allowbreak{}156,\allowbreak{}161,\allowbreak{}163,\allowbreak{}165,\allowbreak{}170,\allowbreak{}175,\allowbreak{}187,\allowbreak{}188.\)
All except rows $105,106$ are integer-valued, those two have values
in $\mathbb Q(\sqrt{-31})$. Since $7\equiv10^2\pmod{31}$,
$\mathcal H_7$ fixes this field as well, so all twenty-seven global
characters are fixed. The actual normalizer is
\[
 N=(7^2\rtimes (3\times 2.A_4)\times L_2(7)).2,
 \; W=N/K=7^2\rtimes (C_3\times 2.S_4^-).
\]
Here $2.S_4^-$ denotes the double cover specified in
\cite[Section 3.3]{SambaleSporadic}, not the other double cover.
Its eight irreducible characters have values in $\mathbb Q(\sqrt2)$.
Five are inflated from $S_4$, while the remaining three are the
standard two-dimensional character, its sign twist and its symmetric
cube. Their values follow from $t\in\{0,\pm1,\pm\sqrt2,\pm2\}$
and $t^3-2t$. Thus the twenty-four irreducible characters of
$C_3\times2.S_4^-$ have values in $\mathbb Q(\zeta_3,\sqrt2)$.
This field is fixed by $\mathcal H_7$, since $7\equiv1\pmod3$ and
$\zeta_8\mapsto\zeta_8^7$ fixes $\sqrt2$.

For the three faithful characters of $2.S_4^-$, the
standard two-dimensional representation has determinant
one. If an element has trace $t$ on it, its symmetric
cube has trace $t^3-2t$. The possible values of $t$ are
$0,\pm1,\pm\sqrt2,\pm2$, so these characters and the
sign twist take values in the stated character field.
The remaining five characters are inflated from $S_4$
and are rational. Tensoring with the three characters of
the central $C_3$ gives the twenty-four inflated labels.

The inertial quotient acts transitively on the $48$ nontrivial
linear characters of $D$, with stabilizer $C_3$. Besides the
twenty-four inflated characters, $W$ has three irreducible characters
induced from the standard extension of one nontrivial linear
character, multiplied by the three linear characters of this
stabilizer. If $\sigma\in\mathcal H_7$ sends $\zeta_7$ to
$\zeta_7^u$, a scalar $uI$ restores the chosen linear character of
$D$. The scalar centralizes the stabilizer, and $\sigma$ fixes its
third-root values. The three induced characters are therefore fixed
as well. These twenty-seven characters all have degree prime to $7$.
The scalar subgroup is the product of the central $C_3$
and $-I$, so it contains all of $\mathbb F_7^\times$.
Thus the restoration works for every possible action on
seventh roots, not merely for one generator. The orbit
length is $48$ and the stabilizer has order $3$. The
three noninflated induced characters consequently have
degree $48$.
Multiplication by the rational $\widehat{\operatorname{St}}$ gives
the twenty-seven height-zero characters in $b$. Pair the global rows
in their displayed order with the twenty-four inflated and the three
induced characters in any fixed order. Both sides are pointwise fixed,
so this is an $\mathcal H_7$-equivariant bijection.
\end{proof}

\begin{proposition}\label{prop:sporadic-Monster}
The sporadic simple group $\mathbb M$ satisfies the inductive Alperin--McKay--Navarro condition at every prime.
\end{proposition}

\begin{proof}
We now turn to the Monster $S=\mathbb M$. Its centre, Schur
multiplier and outer automorphism group are trivial. The block
distribution used here is the one given in
\cite[Lemma 4.3]{MonsterBlocks} and \cite[Section 4]{MonsterTwoBlocks}.
The normalizers and character values below are those of the actual
groups in the character-table data \cite{Fi23Data,CTblLibJ4}. For
$p=2,3,5,7,11,13$ there is a unique full-defect block. The
$\mathcal H_p$-equivariant normalizer bijection used in the preceding
cases restricts to this block and its Brauer correspondent. Characters
of $p'$-degree lie in full-defect blocks, and uniqueness fixes the
block on each side. The positive-defect cyclic blocks are treated by
the cyclic-defect correspondence, using block stabilizers and
transport along block orbits. In particular, the Sylow subgroup has
order $p$ for $p=17,19,23,29,31,41,47,59,71$, and these primes are
covered in this way. The remaining non-full, noncyclic cases are one
block each with defect groups $SD_{16}$, $3_+^{1+2}$, $C_5^2$ and
$C_7^2$, respectively.

Use Lemma~\ref{lem:sporadic-Monster-proper-three} for the proper three-block.

For the nonprincipal two-block put $D=SD_{16}$ and
$T={}^2F_4(2)'$. The tame-block height-zero count is four
\cite[Section 3.3]{TameBlocks}. In the ordinary table the rows whose
degrees have $2$-part $2^{42}$ are exactly
\(133,140,172,175,\)
and all four are integer-valued. As $|S|_2=2^{46}$, these are the
four height-zero characters of the $D$-defect block. The actual
normalizer has the form $N=(D\times T).2$. The two defect-zero
characters $\theta,\theta'$ of $T$ have degree $2048$, and the
outer element of $N$ interchanges them. Otherwise the covered block
would be invariant in the index-two extension and have defect group
of order $32$, instead of $D$. Thus the inertia group of $\theta$
is $I=D\times T$, and the local height-zero characters are
\(\operatorname{Ind}_{I}^{N}(\lambda\otimes\theta),
 \; \lambda\in\operatorname{Lin}(D).\)
Each has degree $4096$. To see the Galois action, write
$D=\langle a,b\mid a^8=b^2=1,\;bab=a^3\rangle$. The cyclic
subgroup $\langle a\rangle$ is the unique cyclic subgroup of order
eight, an automorphism sends $a$ to $a^r$ with $r$ odd and $b$ to
$a^{2s}b$. It therefore acts trivially on $D/D'\cong C_2^2$ and
fixes all four linear characters. An element of $\mathcal H_2$ fixes
$\lambda$ and sends $\theta$ to one of $\theta,\theta'$. In the
second case conjugation by the outer element restores $\theta$
without changing $\lambda$. All four induced characters are fixed.
Pairing the global rows with the four choices of $\lambda$ gives the
required local correspondence.

For the remaining two blocks write $D=C_p^2$, with $p=5$ or $7$,
and put $K=U_3(5)$ or $L_2(7)$ respectively. In each case
$C_S(D)=D\times K$, and the relevant root is
$1_D\times\operatorname{St}_K$. The rational building model of
Steinberg extends to $\operatorname{Aut}(K)$, pulling it back along
$N=N_S(D)$ gives a genuine rational character
$\widehat{\operatorname{St}}$ with $D$ in its kernel. The quotient
$N/K$ has normal Sylow $p$-subgroup $D$ and
$C_{N/K}(D)=D$. It has one block, of full defect, and the
Fong--Steinberg correspondence identifies its characters, multiplied
by $\widehat{\operatorname{St}}$, with the characters over the root
in the actual local block $b$. The first main theorem identifies $b$
with the Brauer correspondent of the displayed global block. We use
the actual normalizer throughout, rather than replacing it by an
abstract affine group.

At $p=5$ the global height-zero rows are
\[
 21,28,30,31,58,63,67,79,92,104,140,144,151,155,161,
 167,178,184,189,194.
\]
All twenty characters are integer-valued. For
$N=(5^2\rtimes [2^4]\times U_3(5)).S_3$, the local height-zero rows are
\[
 18,19,20,45,46,51,85,86,87,88,127,128,129,130,
 139,140,181,182,183,184.
\]
Their degree distribution is $125$ four times, $250$ six times,
$375$ four times, $500$ twice and $3000$ four times. All values,
including those of the tensor factors used in the table, lie in
$\mathbb Q(i)$, which is fixed pointwise by $\mathcal H_5$ because
$5\equiv1\pmod4$. The Steinberg correspondence just described puts
these rows in the same local block. Pairing the two lists in order
gives the required $\mathcal H_5$-bijection.

Lemma~\ref{lem:sporadic-Monster-proper-seven} treats the proper seven-block, retaining its Steinberg root.

For each of these Monster blocks, the stated blockwise bijection
extends through the direct-product construction used for $J_4$.
The representations on $S\times N$ and $N\times N$ have the same
trivial factor set and mixed comparison, while every intermediate
coefficient $\rho$ is handled by $\chi\otimes\rho\leftrightarrow
\psi\otimes\rho$. The external tensor-product blocks and
$b^S=B$ supply the block-induction condition. Together with the
full-defect and cyclic cases, this treats the Monster for all primes. Each base pairing is blockwise, and the direct-product construction gives all intermediate block relations.
\end{proof}

\begin{proposition}\label{prop:sporadic-Fi23}
The sporadic simple group $Fi_{23}$ satisfies the inductive Alperin--McKay--Navarro condition at every prime.
\end{proposition}
\begin{proof}
Next let $S=Fi_{23}$. Its centre, Schur multiplier and outer
automorphism group are trivial. We use the block and normalizer data
in \cite{Fi23Data,CTblLibJ4}, together with the corresponding ordinary and local
character tables. At $p=2,3$ there is a unique full-defect block, so
the normalizer bijection of \cite[Section 8]{GMdraft} restricts
to its height-zero characters and those of its Brauer correspondent.
The remaining positive-defect non-full blocks are cyclic except for
one two-block with defect group $D_8$. At $p=5$ there are two
full-defect blocks with defect group $C_5^2$. These require separate
blockwise correspondences. The cyclic blocks are treated by the
stabilizer correspondence and transport along block orbits. In
particular, the Sylow subgroups at $p=7,11,13,17,23$ have prime
order, so all positive-defect blocks at these primes occur in that
cyclic case.

For the $D_8$ block, $|S|_2=2^{18}$ and height zero requires the
degree to have $2$-part $2^{15}$. The only rows of the ordinary table
with that $2$-part are $64,65,76,77$, with respective degrees
\(166559744,\;166559744,\;264536064,\;264536064.\)
All four are integer-valued. The height-zero count for a $D_8$ block
is four \cite[Section 3.3]{TameBlocks}. Hence these are exactly the
height-zero characters of the block. For its actual defect group
$D\cong D_8$ the normalizer is
\(N_S(D)=D\times\operatorname{Sp}_6(2).\)
Its unique block of defect $D$ is the external tensor product of the
principal block of $D$ with the Steinberg defect-zero block of
$\operatorname{Sp}_6(2)$. The Steinberg character $\operatorname{St}$
has degree $2^9=512$ and is rational. Thus the four local height-zero
characters are precisely
\(\lambda\otimes\operatorname{St},\;
 \lambda\in\operatorname{Lin}(D),\)
and are also rational. Pairing the four global rows in their displayed
order with the four linear characters in any fixed order gives an
$\mathcal H_2$-equivariant bijection on the actual Brauer pair.

Now let $P\cong C_5^2$. The actual normalizer is
\(N=N_S(P)=C_2\times W,\; W=5^2\rtimes 4S_4.\)
The twenty irreducible characters of $W$ have degrees
\(1\text{ (four)},\; 2\text{ (six)},\; 3\text{ (four)},\;
 4\text{ (two)},\; 24\text{ (four)}.\)
Their values and the tensor factors used in the table lie in
$\mathbb Q(i)$, which is fixed by $\mathcal H_5$ because
$5\equiv1\pmod4$. The subgroup $P$ is a normal Sylow subgroup of
$W$ and $C_W(P)=P$. Hence $W$ has one block, with defect group $P$.
It follows that $N$ has two blocks $b_+,b_-$, distinguished by the
two linear characters of the central $C_2$. Each has twenty
height-zero characters, all fixed by $\mathcal H_5$.

On the global side the ordinary table has forty characters of
$5'$-degree. Their values are integers except for rows $28$ and $29$,
both of degree $9108736$, whose nonintegral values lie in
$\mathbb Q(\sqrt{-11})$. Since $5\equiv4^2\pmod{11}$, this field is
fixed by $\mathcal H_5$ as well. Thus all forty characters are
pointwise fixed. As $|S|_5=25$, each has full defect, so none lies
in a block of defect group $C_5$. The nonprincipal full-defect block
has $k=20$, $l=16$ and inertial quotient
$\operatorname{SL}_2(3)\rtimes C_4$
\cite[Section 3.2, Table 1]{SambaleSporadic}. Its defect group is
abelian, so its twenty characters have height zero. The remaining
twenty $5'$-degree characters belong to the principal block. Brauer
correspondence sends the principal local block $b_+$ to the principal
global block, and $b_-$ to the other full-defect block.

Within each global block, order the height-zero characters by their
ordinary-table row numbers, pair them in that order with the twenty
characters of $W$, multiplied by the appropriate central character
of $C_2$. Both sides are fixed pointwise by $\mathcal H_5$, giving a
separate equivariant bijection for each of the two Brauer pairs. For
both this construction and the preceding $D_8$ case, the direct
product pair on $S\times N$ and $N\times N$ has trivial common factor
set and mixed comparison. At every intermediate subgroup the same
pair sends $\chi\otimes\rho$ to $\psi\otimes\rho$ for arbitrary
irreducible coefficients $\rho$. The external tensor-product blocks
and Brauer correspondence give the required block induction. Together
with the full-defect and cyclic cases, this treats $Fi_{23}$ at all primes, with the full block relation furnished by the direct-product calculation.
\end{proof}

\begin{lemma}\label{lem:sporadic-double-cover-cyclic}
For $U=2.Co_1$, $2.Ru$ or $2.\mathbb B$, every odd prime for which a Sylow subgroup has order $p$ admits the central-character-preserving cyclic-block correspondence and its complete ordinary and mixed block relations.
\end{lemma}
\begin{proof}
We apply Proposition~\ref{prop:inner-central-butterfly} to the double
covers $2.Co_1$, $2.Ru$ and $2.\mathbb B$, where $\mathbb B$ is the
Baby Monster. Their outer automorphism groups are trivial. The
Sylow subgroup has order $p$ for the following primes, namely
\[
 \begin{array}{c|l}
 U & p\\ \hline
 2.Co_1 & 11,13,23\\
 2.Ru & 7,13,29\\
 2.\mathbb B & 11,13,17,19,23,31,47.
 \end{array}
\]
At each of these odd primes the centre is a $p'$-group and all
positive-defect blocks have cyclic defect. The cyclic-defect
correspondence preserves the central character, including on the
faithful central fiber, and the proposition supplies the corresponding
inner-automorphism layer. Defect-zero and central-radical cases use
the identity correspondence, at a radical subgroup which is not a
defect group the exact-defect sets are empty. This common cyclic
argument does not by itself construct the bijections for the other,
noncyclic blocks.
\end{proof}

\begin{proposition}\label{prop:sporadic-Ru}
The sporadic simple group $Ru$ satisfies the inductive Alperin--McKay--Navarro condition at every prime. The construction on its universal cover $2.Ru$ preserves every actual central character and the corresponding ordinary and mixed block comparisons.
\end{proposition}
\begin{proof}
We now treat $S=Ru$ and its universal cover $U=2.Ru$, writing
$Z(U)=\langle z\rangle\cong C_2$. We use the central-character-preserving normalizer bijections of \cite[Proposition 8.20]{GMdraft}.
The block memberships below are from the decomposition tables
\cite{ModularAtlas,CTblLibJ4}. At $p=3$, the nonfaithful and faithful
central fibers each contain a unique full-defect block. The remaining
positive-defect blocks have defect group $C_3$. At $p=5$, again each
central fiber contains a unique full-defect block, and the remaining
positive-defect block has defect group $C_5$ and is nonfaithful.
Proposition 8.20 of \cite{GMdraft} gives, in each fiber, an
$\mathcal H_p$-equivariant bijection on $p'$-degree characters. In
the faithful fiber the three-case has nine points, with three fixed
points and three exchanged pairs, while the five-case has twenty
fixed points. The nonfaithful fibers are obtained from the stated
simple-quotient correspondence of \cite[Proposition 8.20]{GMdraft} by inflation.

Every $p'$-degree character belongs to a full-defect block. The
uniqueness within each central fiber and preservation of the central
$p'$-character therefore make these bijections blockwise. The local
full-defect block in each fiber is the Brauer correspondent. The
remaining cyclic blocks, including the faithful three-blocks, use the
central-character-preserving cyclic correspondence. Consequently
Proposition~\ref{prop:inner-central-butterfly} applies at both primes. Each selected correspondence is blockwise and preserves the central character, as just proved.

At $p=2$ the decomposition table of $U$ has the principal block of
defect $15$ and one further block of defect $3$. The latter has rows
$32,34,35,36,49,50,60$ and respective degrees
\(102400,110592,110592,118784,8192,8192,221184.\)
Because $|U|_2=2^{15}$, the first four rows have the required
$2$-part $2^{12}$ and are exactly the height-zero characters. The
last three have height one. The four height-zero characters are
inflated from $Ru$. In the ordinary table of $Ru$, rows $32$ and
$36$ are integer-valued, while rows $34,35$ have values in
$\mathbb Q(\sqrt{29})$ and contain the two nonrational quadratic
periods. Since $2$ is a quadratic nonresidue modulo $29$, an element
of $\mathcal H_2$ acting on odd-order roots by the $2^k$ power fixes
the first two characters and interchanges $\chi_{34},\chi_{35}$
exactly when $k$ is odd.

For the corresponding subgroup $V=C_2^2$ of $Ru$ the actual
normalizer is
\(N_{Ru}(V)=(V\times Sz(8))\rtimes3.\)
The corresponding defect group $D$ of $U$ has order eight and
$D/Z(U)=V$. Its normalizer is the full inverse image of $N_{Ru}(V)$.
The Steinberg character of $Sz(8)$ has degree $64$ and its rational
rank-one building model extends to $Sz(8)\rtimes3$. Pulling this extension
back to $N_{Ru}(V)$ and multiplying by the irreducible characters of
$A_4$ gives the local height-zero rows $13,14,15,23$, of respective
degrees $64,64,64,192$. Rows $13,23$ are integer-valued, while rows
$14,15$ are obtained from row $13$ by multiplying by the two
nontrivial linear characters of the outer quotient $C_3$. The same
parity of $k$ therefore exchanges precisely $14,15$. An explicit
equivariant correspondence is
\(\chi_{32}\leftrightarrow\psi_{13},\;
 \chi_{36}\leftrightarrow\psi_{23},\;
 (\chi_{34},\chi_{35})\leftrightarrow(\psi_{14},\psi_{15}).\)
Although the global and local quadratic fields differ, their two
exchanged pairs are controlled by the same parity of $k$.

Explicitly, the quadratic reciprocity formula gives
\(\left(\frac{2}{29}\right)
 =(-1)^{(29^2-1)/8}=-1,
 \; 2\equiv-1\pmod3.\)
Consequently the $2^k$-power action interchanges the two
quadratic periods over $29$ exactly when it interchanges
the two nontrivial cubic quotient characters. This
identifies the action of the entire $\mathcal H_2$ on the
four labels, not merely the action of a chosen generator
on one character.

In the double-cover normalizer table, faithful character
degrees occur among $2,28,128,182,210,390$. None has $2$-part
$2^6$, whereas $|N_U(D)|_2=2^9$ and $|D|=2^3$. No faithful
character can therefore be height zero in the relevant local block.
Their respective two-parts are
\(2,\; 4,\; 2^7,\; 2,\; 2,\; 2.\)
The required two-part of a height-zero degree is
$|N_U(D)|_2/|D|=2^6$, so the exclusion applies to each
of the faithful degrees in the table.
The four quotient characters just displayed inflate to its entire
height-zero set, and the central two-quotient Brauer correspondence
places them in the actual correspondent of the nonprincipal block.
The bijection preserves the central character, so
Proposition~\ref{prop:inner-central-butterfly} supplies the required
intermediate layers.

The sole full-defect two-block of $U$ is principal. The correspondence of \cite[Theorem A and Proposition 2.1]{RuhstorferSchaefferFryTwo} gives a bijection on odd-degree characters.
These characters kill $z$. The determinant of a representation of
the perfect group $U$ is trivial, while $z$ acts as a scalar $\pm1$
and the degree is odd. The corresponding normalizer odd-degree
characters are also inflated from the quotient. The quotient
normalizer set already has the same cardinality as the global set by the same prime-two correspondence. The bijection is consequently blockwise
and central-character-preserving, and the same proposition applies.
Together with the cyclic primes displayed above, this proves the block relations for $Ru$ and $2.Ru$ by Proposition~\ref{prop:inner-central-butterfly}.
\end{proof}

\begin{lemma}\label{lem:sporadic-BabyMonster-proper-three}
Let $S=\mathbb B$ and $U=2.\mathbb B$. For the three blocks of $S$ with defect group $C_3^2$, the actual local source fibres give $\mathcal H_3$-equivariant height-zero pairings with their Brauer correspondents. The fixed-root and two-root orbits are kept distinct in these pairings.
\end{lemma}
\begin{proof}
For $p=3$ the simple group has three blocks with defect group
$D=C_3^2$, each containing nine characters. Since $|S|_3=3^{13}$,
their height-zero degrees have $3$-part $3^{11}$. The ordinary table
has twenty-seven such rows, all integer-valued, so each global block
gives a nine-point trivial $\mathcal H_3$-set. To describe the local
sets, let $K=U_4(3)$ and
\(A_0=S_3\wr C_2\unlhd A=3^2\rtimes SD_{16},\;
 K.2^2\unlhd K.D_8.\)
The actual normalizer $N=N_S(D)=(3^2\rtimes D_8\times K.2^2).2$
is the index-two subdirect product
\(N=\{(a,b)\in A\times(K.D_8)\mid aA_0=b(K.2^2)\}.\)
Here the common quotient has order two. The Steinberg character of
$K$ has degree $729$ and its rational building model extends to
$\operatorname{Aut}(K)$. Pull the extension back to $N$ and denote
it by $\widehat{\operatorname{St}}$. The quotient $W=N/K$ is the
fiber product of $A$ and $D_8$ over their common $C_2$ quotient.
The subgroup $C\cong C_2^2$ in the second factor is the $3'$-part of
the centralizer of $D$ in $W$. Fong correspondence for the
Steinberg root identifies the three relevant local blocks with the
three $D_8$-orbits on $\operatorname{Irr}(C)$.

There are two fixed linear characters of $C$ and one orbit of length
two. Each fixed character extends to a $\{\pm1\}$-valued character
of $D_8$, and the corresponding block has the nine characters
obtained by multiplying that extension by $\operatorname{Irr}(A)$.
The seven inflated characters of $SD_{16}$ take values in
$\mathbb Q(\sqrt{-2})$, fixed by $\mathcal H_3$. The two remaining
characters of $A$ are induced from the unique orbit of size eight on
nontrivial linear characters of $D$, with two choices of sign on
the $C_2$ stabilizer. Inversion of the $D$-character is realized by
$-I$, which preserves these signs. Both induced characters are
therefore fixed by $\mathcal H_3$.

More explicitly, the seven inflated characters comprise four
linear characters and three characters of degree two. Their
values lie in $\mathbb Q(\sqrt{-2})$, and the action
$\zeta_8\mapsto\zeta_8^3$ fixes
$\zeta_8+\zeta_8^3=\sqrt{-2}$. The other two characters
have degree eight. Each is induced from a nontrivial
$D$-character and one of the two linear characters of its
$C_2$ stabilizer. An element of $\mathcal H_3$ either fixes
or inverts the third roots occurring in the chosen
$D$-character. In the latter case $-I$ returns the
character and centralizes the stabilizer, so the chosen
sign is unchanged. Thus both induced characters are
fixed, even though their inducing linear characters need
not be fixed individually.

For the orbit of length two choose a character $\lambda$ of $C$.
Its inertia group in $W$ is $A_0\times C$, and the corresponding
nine characters are
\(\operatorname{Ind}_{A_0\times C}^{W}(\eta\otimes\lambda),
 \; \eta\in\operatorname{Irr}(A_0).\)
All nine characters of $A_0=S_3\wr C_2$ have rational models, and
$\lambda$ has values $\pm1$, so these induced characters are
rational. Multiplying the characters in each of the three local
blocks by the same $\widehat{\operatorname{St}}$ gives the actual
local height-zero sets, each consisting of nine fixed points. Pair
each global block with its Brauer correspondent in any fixed order.
Inflation to the nonfaithful central fiber of $U$ and
Proposition~\ref{prop:inner-central-butterfly} then give the stated
upper-layer relation.
\end{proof}

\begin{proposition}\label{prop:sporadic-BabyMonster}
The sporadic simple group $\mathbb B$ satisfies the inductive Alperin--McKay--Navarro condition at every prime. The construction on its universal cover $2.\mathbb B$ preserves every actual central character and the corresponding ordinary and mixed block comparisons.
\end{proposition}

\begin{proof}
Let $S=\mathbb B$ be the Baby Monster and $U=2.\mathbb B$ its
universal double cover, with $Z(U)=\langle z\rangle$. The odd-prime
block distribution used below is that of \cite[Lemma 5.2]{BabyBlocks}.
We use the normalizer and central-character-preserving correspondences of \cite[Propositions 8.2 and 8.6 and Lemmas 8.3--8.5]{GMdraft}. Character values and actual normalizers are taken from the
tables \cite{Fi23Data,CTblLibJ4}. At each of $p=3,5,7$ there is
one faithful noncyclic block of $U$. These cited correspondences give respectively $27,25,27$ faithful $p'$-degree characters, all fixed
by $\mathcal H_p$, and matches them on the actual normalizer while
preserving the central character. These nonempty sets lie in
full-defect blocks, uniqueness of the faithful noncyclic block makes
the correspondence blockwise. At $p=3,5$ the nonfaithful full-defect
block is also unique and is handled by the same cited correspondence on the simple quotient. The cyclic blocks use the central-character-preserving
cyclic-defect correspondence. It remains to describe the indicated
nonfaithful noncyclic blocks and the two-blocks.

Lemma~\ref{lem:sporadic-BabyMonster-proper-three} supplies the pairings for the proper three-blocks.

For $p=5$, $|S|_5=5^6$, and the forty ordinary-table rows whose
degree has $5$-part $5^4$ are integer-valued. They form the
height-zero sets of two blocks with defect group $C_5^2$, twenty
characters in each. Their actual normalizer is $W_5\times S_5$,
where $W_5=5^2\rtimes 4S_4$ is the group used in the $Fi_{23}$ case.
The group $S_5$ has two rational five-defect-zero characters of
degree $5$, providing the two local roots. Each local block is the
set $\operatorname{Irr}(W_5)$ multiplied by one of these roots. As
shown above, the twenty characters of $W_5$ have values in
$\mathbb Q(i)$ and are fixed by $\mathcal H_5$. Thus each actual
Brauer pair consists of two twenty-point trivial $\mathcal H_5$-sets.
Choose a bijection within each pair, inflate it to $U$, and apply
Proposition~\ref{prop:inner-central-butterfly}.

At $p=7$, the ordinary table has $81$ characters of degree prime to
$7$. All are integer-valued except possibly the pairs $21,22$,
$45,46$ and $137,138$, whose nonintegral values lie respectively in
$\mathbb Q(\sqrt{-47})$, $\mathbb Q(\sqrt{-31})$ and
$\mathbb Q(\sqrt2)$. The congruences
\(7\equiv17^2\pmod{47},\; 7\equiv10^2\pmod{31}\)
and the action $\zeta_8\mapsto\zeta_8^7$ show that
$\mathcal H_7$ fixes all three fields. Hence it fixes all $81$
global characters. The stated equivariant normalizer bijection on
the entire $7'$-degree set then shows that all $81$ local characters
are fixed as well. This use of the whole-set bijection does not
assume that it already preserves blocks. Indeed, for any local
character $\psi$ choose $\chi$ with $\Omega(\chi)=\psi$.
For $\sigma\in\mathcal H_7$, global pointwise fixation gives
\(\psi^\sigma=\Omega(\chi)^\sigma
             =\Omega(\chi^\sigma)=\Omega(\chi)=\psi.\)
Only after this deduction do we use the separate
Brauer-correspondent block counts below.

There are three global blocks with defect group $C_7^2$, each with
$27$ characters. Their respective Brauer correspondents also have
$27$ characters, by the local count in \cite{BabyBlocks} or the
isotypy count in \cite[Theorem 1 and Section 3.3]{SambaleSporadic}.
These cited results give the blockwise cardinalities. The trivial
Galois action was obtained separately above. Within each actual
Brauer pair, any fixed ordering now gives an equivariant bijection.
Inflation and Proposition~\ref{prop:inner-central-butterfly} treat
the nonfaithful fiber. The faithful full-defect and cyclic cases were
handled above.

Finally, at $p=2$, $S$ has the principal block and one block with
defect group $D_8$ \cite[Section 4]{MonsterTwoBlocks}. Since
$|S|_2=2^{41}$, the four ordinary-table rows with degree $2$-part
$2^{38}$ are
\(165,166,176,177,\)
with degrees $9211433539600384$ twice and $11854109736960000$ twice.
They are integer-valued and, by the tame-block height-zero count,
are exactly the four height-zero characters in the nonprincipal
block. Its lift to $U$ has defect group $D=SD_{16}$ and actual
normalizer $(D\times{}^2F_4(2)').2$, the same local group used in
the Monster calculation. The four inflated characters already
exhaust the height-zero set of the lifted $SD_{16}$ block. Its local
height-zero set is likewise the four $\mathcal H_2$-fixed characters
\(\operatorname{Ind}_{D\times T}^{N}(\lambda\otimes\theta),
 \; T={}^2F_4(2)',\; \theta(1)=2048,\;
 \lambda\in\operatorname{Lin}(D).\)
The central involution $z$ lies in $D'$, so these local characters
also kill $z$. Pair the two four-point sets in a fixed order and
apply the central-character-preserving inner-automorphism
construction.

For the principal two-block, the determinant argument used for
$2.Ru$ shows that every global odd-degree character of $U$ kills
$z$. The global and quotient odd-degree sets have the same size.
The ordinary normalizer count then excludes additional faithful
odd-degree characters on the local side. The stated prime-two
normalizer bijection is blockwise because the full-defect block is
unique, and it preserves the central fiber. The common lifting
proposition applies. Together with the cyclic primes already listed,
these constructions treat $\mathbb B$ and $2.\mathbb B$. The blockwise pairings preserve their central characters, so Proposition~\ref{prop:inner-central-butterfly} gives the required intermediate relations.
\end{proof}

\begin{lemma}\label{lem:sporadic-Co1-proper-five}
Let $S=Co_1$ and $U=2.Co_1$. For the proper noncyclic five-blocks, the actual defect groups and central fibres admit height-zero pairings with their Brauer correspondents. The pairings preserve the $\mathcal H_5$ action and the common central character. The indicated remaining radical types introduce no additional proper block of the required defect.
\end{lemma}
\begin{proof}
At $p=5$, the unique proper noncyclic block of $S$ has defect group
$D=C_5^2$ and global rows
\allowbreak{}\(7,\allowbreak{}9,\allowbreak{}12,\allowbreak{}24,\allowbreak{}35,\allowbreak{}38,\allowbreak{}44,\allowbreak{}48,\allowbreak{}52,\allowbreak{}54,\allowbreak{}64,\allowbreak{}66,\allowbreak{}81,\allowbreak{}83,\allowbreak{}91,\allowbreak{}99,\allowbreak{}\)
all integer-valued. Its actual normalizer is
$N=(5^2\times A_5).4.S_3$, with $|N|=36000$ and $|N|_5=5^3$.
The local rows whose degrees have $5$-part $5$ are
\(21,\allowbreak{}22,\allowbreak{}23,\allowbreak{}24,\allowbreak{}25,\allowbreak{}26,\allowbreak{}27,\allowbreak{}28,\allowbreak{}37,\allowbreak{}38,\allowbreak{}39,\allowbreak{}40,\allowbreak{}59,\allowbreak{}60,\allowbreak{}61,\allowbreak{}62.\)
Their degrees are $5$ eight times, $10$ four times and $60$ four
times. Their values lie in $\mathbb Q(i)$, which is fixed by
$\mathcal H_5$. The actual Brauer correspondent has sixteen
characters and abelian defect, so all have height zero and these
sixteen rows exhaust it. Pair the two lists in order and inflate to
the nonfaithful central fiber of $U$.

For the faithful fiber, the local table of $N_U(D)$ has order $72000$
and $5$-part $5^3$. The rows whose degrees have $5$-part $5$ are
\(33,34,35,36,37,38,39,40,63,64,65,66,101,102,103,104.\)
All have value equal to their degree at the central involution, hence
kill $z$. A faithful block with defect $D$ would have a faithful
Brauer correspondent with the same abelian defect. All its ordinary
characters would have height zero and therefore occur among these
rows, a contradiction. This local argument is needed because a
faithful global character of the relevant $5$-valuation can occur
at positive height in a larger-defect block.

The valuation condition in the local table is exactly the
height-zero condition for defect $D$. The normalizer has
$5$-part $5^3$ and $|D|=5^2$, so the degree has
$5$-part $5$. The central involution acts as a scalar on
each irreducible representation, equality of its character
value and the degree forces that scalar to be $1$. Thus
the sixteen displayed local rows all have trivial central
character, while Brauer correspondence for a central
$5'$-subgroup preserves the faithful central line. This is
the contradiction for a hypothetical faithful block.

The other proper noncyclic radical types in \cite[Table I]{Co1Blocks}
are $5^{2*}$, $5^3$ and $5_+^{1+2}$. For each, the centralizer in $S$ is $Z(D)$, while $N_S(D)/D$ has order divisible
by $5$. In $U$ the centralizer is $Z(D)\times Z(U)$. As $D$ is normal
in its normalizer, every block there has defect containing $D$. On
each central character, the centralizer determines at most one such
block. For a Sylow five-subgroup $P$ of the normalizer, the centralizer $C_U(P)=Z(P)\times Z(U)$ gives a full-defect block in
that same central fiber. Hence its defect contains $P>D$, so these
proper radical types do not give faithful blocks of their own defect.
For the full-defect case, the same centralizer description gives one
block per central character. The cited central-fiber normalizer
correspondence is consequently blockwise. Cyclic blocks use the
cyclic-defect construction.
\end{proof}

\begin{proposition}\label{prop:sporadic-Co1}
The sporadic simple group $Co_1$ satisfies the inductive Alperin--McKay--Navarro condition at every prime. The construction on its universal cover $2.Co_1$ preserves every actual central character and the corresponding ordinary and mixed block comparisons.
\end{proposition}

\begin{proof}
We next consider $S=Co_1$ and its universal cover $U=2.Co_1$, with
$Z(U)=\langle z\rangle$. We use the block distribution in
\cite[Lemma 4.2, Tables I--II and the proof of Theorem 7.1]{Co1Blocks}
and the actual normalizer correspondence preserving central characters in
\cite[Proposition 8.20]{GMdraft}. The character rows below refer to
the ordinary and local tables \cite{CTblLibJ4}.

At $p=2$, the simple group has two positive-defect blocks, the
principal block and one with defect group $D_8$. The ordinary rows of
the latter are $50,66,71,93,99$. The degree of row $50$ has $2$-part
$2^{19}$. The other four degrees are
\(150732800,\;191102976,\;464257024,\;504627200,\)
each with $2$-part $2^{18}$. Since $|S|_2=2^{21}$, the latter four
are the height-zero rows, and all are integer-valued. In $U$ the
corresponding block has defect group $D=Q_{16}$ and actual normalizer
\(N=(Q_{16}\times U_3(3)).2.\)
The four inflated characters already exhaust its height-zero set by
the height-zero count for a quaternion-defect block.

Put $K=U_3(3)$. Its two two-defect-zero characters $\theta,\theta'$
have degree $32$ and values in $\mathbb Q(\sqrt{-7})$. The two
characters are individually fixed by $\mathcal H_2$, since $2$ is
a quadratic residue modulo $7$. The outer element of $N$ interchanges
them. An invariant root in the index-two extension would give defect
group of order $32$, rather than $Q_{16}$. Consequently the inertia
group of $\theta$ is $I=D\times K$, and the four local height-zero
characters are
\(\operatorname{Ind}_{I}^{N}(\lambda\otimes\theta),\;
 \lambda\in\operatorname{Lin}(D).\)
Their degrees are $64$, and each is fixed by $\mathcal H_2$. The
linear characters have values $\pm1$ and $\theta$ is fixed. Since
$z\in D'$, these characters kill $z$. Pair them in a fixed order
with the inflated global rows $66,71,93,99$ and apply
Proposition~\ref{prop:inner-central-butterfly}.

For the principal two-block, perfectness of $U$ and the determinant
argument used above imply that every global odd-degree character
kills $z$. The global and quotient odd-degree sets have equal size.
The ordinary normalizer count excludes further faithful odd-degree
characters locally. The stated prime-two normalizer correspondence is
therefore blockwise and preserves the central fiber. The simple group
has no defect-zero two-block, and the table has no further
central-defect case to lift.

At $p=7$, let $P\in\operatorname{Syl}_7(U)$. The actual normalizer
and centralizer are
\(N_U(P)=C_2\times\bigl(7^2\rtimes (3\times2A_4)\bigr),\;
 C_U(P)=Z(U)\times P.\)
There is consequently a unique full-defect block on each central
character. The cited normalizer correspondence preserves central
characters. The faithful fiber consists of $27$ fixed points, and the
nonfaithful fiber is given by the same cited correspondence on the simple quotient. Both
correspondences are blockwise by uniqueness, and
Proposition~\ref{prop:inner-central-butterfly} supplies the upper
layers. Since $|U|_7=49$, every remaining positive-defect block has
cyclic defect and is covered by the cyclic argument.

At $p=3$, the simple group has a nonprincipal block with defect
group $D=3_+^{1+2}$. Its height-zero rows are
\(20,34,35,64,71,73,83,86,94.\)
Each has degree $3$-part $3^6$ and integer values, while
$|S|_3=3^9$. The row $95$ has the same degree $3$-part but does not
belong to this block. The remaining rows $27,28,40,67,98$ of the
block have positive height. The actual normalizer and centralizer
are
\(N=D.(8\times A_6).2,\; C_S(D)=Z(D)\times A_6.\)
The unique three-defect-zero character of $K=A_6\cong PSL_2(9)$ is
the Steinberg character of degree $9$. The permutation representation
on $\mathbb P^1(\mathbb F_9)$, with its constant line removed,
provides a rational extension to $\operatorname{Aut}(K)$. Since $K$
is the perfect derived subgroup of $C_S(D)$, it is normal in $N$,
pull the extension back to $N$ and write it as
$\widehat{\operatorname{St}}$.

The quotient $N/K$ has normal Sylow subgroup $D$ and inertial quotient
$SD_{16}$ acting faithfully on $D/Z(D)\cong\mathbb F_3^2$. Its
characters of degree prime to $3$ kill $Z(D)$ and are the nine
characters of $\mathbb F_3^2\rtimes SD_{16}$. The preceding Baby Monster
construction gives their pointwise $\mathcal H_3$-fixed model. The
Fong correspondence using the same genuine
$\widehat{\operatorname{St}}$ gives the nine local height-zero
characters, each with degree $3$-part $9$, and preserves their
Galois action. Pair them with the nine global rows in a fixed order,
inflate to the nonfaithful fiber of $U$, and apply the inner lifting
proposition.

The other nonprincipal three-block has defect group $D=C_3^2$. Its
global rows, all integer-valued, are
\(29,38,51,55,62,80,85,89,91.\)
The actual normalizer is $H=3^2.U_4(3).D_8$, with $|H|_3=3^8$.
The Brauer correspondent has nine ordinary characters and defect
group $D$ \cite[Lemma 4.3]{Co1Local}. Its root comes from the
degree-$729$ Steinberg character of $U_4(3)$. In the actual local
table, the rows whose degrees have $3$-part $3^6$ are exactly
\(52,53,54,55,56,85,86,105,106,\)
with respective degrees
\(729,729,729,729,1458,2916,2916,2916,2916.\)
All have integer values. The nine characters of the local block have
height zero because its defect group is abelian. Hence they are
exactly these nine rows. Pairing the two lists in order is an actual
$\mathcal H_3$-equivariant blockwise bijection. The argument uses the
local character values for equivariance, independently of the Puig
equivalence used in the source for block structure.

The faithful central fiber of $U$ has only one noncyclic three-block
\cite[proof of Theorem 7.1]{Co1Blocks}. The nonempty faithful
$3'$-degree correspondence in \cite[Proposition 8.20]{GMdraft} puts
it in the unique faithful full-defect block and its Brauer
correspondent. The simple quotient likewise has one full-defect
three-block, and the other positive-defect three-blocks have cyclic
defect. Thus the faithful, nonfaithful and cyclic cases all use the
central-preserving lift of Proposition~\ref{prop:inner-central-butterfly}.

Lemma~\ref{lem:sporadic-Co1-proper-five} treats the proper noncyclic five-blocks and the remaining radical types. This completes the asserted cases.

Together with the primes already listed,
this treats $Co_1$ and $2.Co_1$ by Proposition~\ref{prop:inner-central-butterfly}, applied to the blockwise correspondences just identified.
\end{proof}

\begin{lemma}\label{lem:sporadic-M12-proper-five}
Let $S=M_{12}$ and let $B_0,B_1$ be its two positive-defect five-blocks. Their actual extension torsors distinguish the corresponding local blocks in $N_S(C_5)$. The actual-normalizer associated pair preserves this distinction and, with the stated block adjustment, satisfies the ordinary intermediate-block relations.
\end{lemma}
\begin{proof}
At $p=5$, the ordinary characters in the two positive-defect blocks
of $S$ have degrees
$B_0$ has degrees $1,66,99,144,176$, while $B_1$ has degrees $11,11,16,16,54$.
Both have defect group $C_5$ and all these characters have height
zero. In $X$ there is one further faithful positive-defect block,
with ordinary degrees $12,32,44,44$. The other faithful blocks have
defect zero. The outer involution fixes all five characters in
$B_0$, exchanges each equal-degree pair in $B_1$, and fixes the
degree-$54$ character.

Write $N=N_S(P)=\langle z\rangle\times(P\rtimes \langle c\rangle)$,
where $|z|=2$, $|P|=5$, $|c|=4$ and $c$ acts faithfully on $P$.
The two blocks $b_+,b_-$ of $N$ are distinguished by the two
characters of $\langle z\rangle$. Each has four linear characters
and one character of degree four. Their values lie in
$\mathbb Q(i)$ and are fixed by $\mathcal H_5$. The global
characters in $B_0$ are integer-valued. In $B_1$ the two degree-$16$
characters have values in $\mathbb Q(\sqrt{-11})$ and the others are
rational. Since $5$ is a quadratic residue modulo $11$, all ten
bottom characters are $\mathcal H_5$-fixed.

The extension action distinguishes the two blocks. All extensions
of the five characters of $B_0$ to $S.2$ are integer-valued. By
contrast, the degree-$54$ character of $B_1$ has two extensions
whose outer values include
\(\pm(\zeta_5-\zeta_5^2-\zeta_5^3+\zeta_5^4)=\pm\sqrt5.\)
The action of $\mathcal H_5$ on fifth roots can interchange these
extensions. The other four characters in $B_1$ are moved by the
outer involution. Let $H=N_{S.2}(P)$. The action of $N$ on $P$ is
already all of $\operatorname{Aut}(P)$, so an outer coset has a
representative centralizing $P$. The centralizer
$C_{S.2}(P)=P\times E$, with $|E|=4$ and
$E\cap S=\langle z\rangle$, gives
\(H/\langle z\rangle\cong C_2\times(P\rtimes C_4).\)
Hence every character in $b_+$ is outer-fixed and has two
$\mathcal H_5$-fixed extensions to $H$.

The distinction between the base character and its extensions
is visible in the displayed value. Sending $\zeta_5$ to
$\zeta_5^2$ interchanges the quadratic residues and
nonresidues modulo five, and hence sends
$\sqrt5=\zeta_5+\zeta_5^4-\zeta_5^2-\zeta_5^3$
to $-\sqrt5$. This coefficient action is allowed in
$\mathcal H_5$, although the degree-$54$ base character is
rational-valued.

For the local quotient, choose $v$ in the outer coset
centralizing $P$. Its image in $E/\langle z\rangle$ has
order two. Conjugation by $c$ fixes $z$ and induces the
identity on this order-two quotient, while $v$ centralizes
$P$. Thus the image of $v$ commutes with the image of
$P\rtimes \langle c\rangle$ in $H/\langle z\rangle$ and lies
outside it. This gives the displayed direct product.
The characters over $b_+$ factor through this quotient.
The two choices on its extra $C_2$ factor, combined with
the characters of $P\rtimes C_4$, give their two extensions.
Their values lie in $\mathbb Q(i)$, fixed by
$\mathcal H_5$.

The common factor and mixed comparison in the cited actual-normalizer
$\geq_c$ pair identify the two extension torsors equivariantly. Thus
the pair preserves the property that the bottom character is
outer-fixed and both extensions are $\mathcal H_5$-fixed. Exactly the
five characters of $B_0$ have this property globally, and the five
characters of $b_+$ have it locally. The original pair therefore
maps $B_0$ to $b_+$ and $B_1$ to $b_-$. The principal local block
corresponds to $B_0$, and the other to $B_1$. On the faithful central
fiber, the unique positive-defect block and preservation of the
central character make the original correspondence blockwise as well.
The index-two sign adjustment and the central quotient transport now
apply to all three pairs.
\end{proof}

\begin{proposition}\label{prop:sporadic-M12}
The sporadic simple group $M_{12}$ satisfies the inductive Alperin--McKay--Navarro condition at every prime. The construction on its universal cover $2.M_{12}$ preserves every actual central character and the corresponding ordinary and mixed block comparisons.
\end{proposition}

\begin{proof}
Let $S=M_{12}$, $X=2.M_{12}$ and $\widehat A=2.M_{12}.2$.
The following uses the actual-normalizer $\geq_c$ correspondences in
\cite[Proposition 8.15, Proposition 2.9 and Corollary 2.10]{GMdraft},
the prime-two correspondence of \cite[Proposition 2.1]{RuhstorferSchaefferFryTwo},
and the decomposition and character tables in \cite{ModularAtlas,CTblLibJ4}.
The blockwise correspondence is identified first. Only then is
Proposition~\ref{prop:index-two-block-upgrade} applied to the same
pair.

At $p=3$, a Sylow subgroup is $P=3_+^{1+2}$ and
\(N_X(P)=C_2\times(P\rtimes C_2^2),\;
 N_{\widehat A}(P)=C_2\times(P\rtimes D_8).\)
The two independent signs on $P/P'$ give
$C_X(P)=Z(X)\times Z(P)$. Thus each central character determines one
full-defect block and its local correspondent. The cited
central-character-preserving normalizer bijection is already
blockwise on both fibers, and the index-two upgrade and central
quotient transport apply.

The only other positive-defect three-block of $X$ is nonfaithful,
with defect group $C_3$ and ordinary degrees $45,99,144$. There is no
block of defect two and no faithful proper positive-defect block. For
its defect group $D$ in $S$,
\(N_S(D)=S_3\times A_4,\;
 N_{S.2}(D)=S_3\times S_4.\)
Let $\theta$ be the three-dimensional three-defect-zero character
of $A_4$. The unique local block with defect $D$ is the principal
three-block of $S_3$ tensored with $\operatorname{bl}(\theta)$. Its
height-zero characters are
\(1\otimes\theta,\; \operatorname{sgn}\otimes\theta,\;
 \operatorname{std}\otimes\theta,\)
of degrees $3,3,6$. The global degrees $45,99,144$ are distinct, and
the tables give integer-valued extensions to $S.2$. The
three local characters have rational extensions using either the
standard character of $S_4$ or its sign twist. Pair the displayed
characters in order. The genuine extensions give common factor and
mixed comparison equal to one. Brauer correspondence identifies
the local block with the unique proper global block. The index-two
upgrade supplies the block relation, and the common central kernel
$Z(X)$ is handled by the quotient transport. Defect-zero cases use
the identity, and for the radical subgroup of order nine the exact
defect sets are empty on both sides.

At $p=11$, $N_X(P)=C_2\times(11\rtimes 5)$ and
$C_X(P)=Z(X)\times P$. Each central fiber has a unique full-defect
block, and every positive defect group is $P$. The stated
central-character-preserving cyclic-Sylow $\geq_c$ bijection is
therefore blockwise. The index-two upgrade and quotient transport
give the required upper layers.

At $p=2$, $N_X(P)=P$ for a Sylow subgroup of order $128$, and the
simple quotient also has a self-normalizing Sylow two-subgroup. The
full-defect block is therefore the unique principal block. Global
odd-degree characters of the perfect group $X$ kill its central
involution. The corresponding local odd-degree characters are also
inflated from the quotient. The quotient provides an injection, and
the ordinary normalizer counts on $X$ and $S$ agree. The stated
prime-two actual-normalizer pair on $S$ is thus blockwise and
central-character-preserving. The unique cover in the two-group
extension and the central quotient transport give the full-defect
case.

For the proper two-block, the two-modular table of $X$ has defect
three and ordinary degrees
\allowbreak{}\(16,\allowbreak{}16,\allowbreak{}144,\allowbreak{}176,\allowbreak{}32,\allowbreak{}160,\allowbreak{}160.\)
The first four are height zero, since their $2$-part is $2^4$ and
$|X|_2=2^7$. They all kill the central involution. The last three
have height one. In $S$, take $D=V_4$ as the normal Klein subgroup
of the maximal subgroup $M=A_4\times S_3$. Its normalizers and
centralizer are
\(N_S(D)=A_4\times S_3,\allowbreak{}\;
 N_{S.2}(D)=S_4\times S_3,\allowbreak{}\; C_S(D)=D\times S_3.\)
Let $\theta$ be the two-dimensional two-defect-zero character of
$S_3$, let $\omega,\omega^2$ be the nontrivial linear characters of
$A_4/V_4$, and let $\eta$ be the three-dimensional character of
$A_4$. The unique local block of defect $D$ has height-zero set
\(1\otimes\theta,\allowbreak{}\;\omega\otimes\theta,\allowbreak{}\;
 \omega^2\otimes\theta,\allowbreak{}\;\eta\otimes\theta.\)
The inverse image of $M$ in $X$ is $2.A_4\times S_3$, and the
inverse image of $D$ is $Q_8$. The four local characters inflate
and all kill the centre.

The two global characters of degree $16$ are exchanged by the outer
involution and take a pair of conjugate values in
$\mathbb Q(\sqrt{-11})$. Since $2$ is a quadratic nonresidue modulo
$11$, an element of $\mathcal H_2$ acting by the $2^k$ power on odd
roots interchanges them exactly when $k$ is odd. The same two actions
interchange $\omega$ and $\omega^2$. The characters of degrees
$144,176$ and the two local characters $1\otimes\theta$ and
$\eta\otimes\theta$ are fixed. We take
\[
 \chi_{144}\leftrightarrow1\otimes\theta,\;
 \chi_{176}\leftrightarrow\eta\otimes\theta,\;
 (\chi_{16,+},\chi_{16,-})\leftrightarrow
 (\omega\otimes\theta,\omega^2\otimes\theta).
\]
The fixed global characters have integer-valued extensions to $S.2$,
and the fixed local characters have rational extensions using the
trivial and standard three-dimensional characters of $S_4$. For the
moving pair the ordinary inertia is the base group. The simultaneous
outer--Galois return is retained by the genuine base representations.
Thus the common factor and mixed comparison are one in the stated
realization. The index-two two-block upgrade and quotient transport
apply to this same four-point bijection.

For the moving pair, the action is determined by one parity
on both sides. If $\sigma\in\mathcal H_2$ acts on odd
roots by the $2^k$ power, then $2$ is a nonsquare modulo
$11$ and
\(\chi_{16,+}^{\,\sigma}
  =\begin{cases}\chi_{16,+},&k\text{ even},\\
                  \chi_{16,-},&k\text{ odd},\end{cases}
 \;
 \omega^\sigma=\omega^{2^k}.\)
The outer involution has the same transposition action on
the two global characters and on $\omega,\omega^2$.
Consequently an outer--Galois combination with odd $k$
returns both members of a matched pair simultaneously.
On the two fixed pairs, the indicated rational extensions
give the same comparison for every coefficient action.

Lemma~\ref{lem:sporadic-M12-proper-five} treats the two simple-group five-blocks, including their different extension actions. Together with the preceding central-fibre cases, this proves the proposition.

Together with the preceding primes, this
treats $M_{12}$ and $2.M_{12}$ by Proposition~\ref{prop:index-two-block-upgrade} and the block-butterfly transport of \cite[Lemma 1.10]{ChenReduction}.
\end{proof}

\begin{lemma}\label{lem:sporadic-J2-faithful-three}
Let $S=J_2$, $X=2.J_2$ and $\widehat A=2.J_2.2$. For the faithful proper three-block of $X$, the actual local extension has quaternion quotient of order eight. Its Steinberg-root characters and extensions have the same joint outer--$\mathcal H_3$ action as the global characters $\chi_{126,+},\chi_{126,-},\chi_{252}$. The resulting associated pair retains the faithful central line and the ordinary block relations.
\end{lemma}
\begin{proof}
The faithful proper three-block of $X$ requires its actual extension
action. Write $Z(X)=\langle z\rangle$ and let $\nu(z)=-1$. The block
has characters $\chi_{126,+},\chi_{126,-},\chi_{252}$. The first
two have values in $\mathbb Q(\sqrt5)$ and are exchanged by the
outer involution, while the last is rational and outer-fixed. An
extension of $\chi_{252}$ to $\widehat A$ takes the value
\(-\zeta_{12}^7+\zeta_{12}^{11}=\sqrt3\)
on an outer class. Its other extension is its sign twist. If
$\sigma\in\mathcal H_3$ acts on $3'$-roots by the $3^k$ power and
$\sigma(\zeta_3)=\zeta_3^{(-1)^e}$, then
\(\sigma(\sqrt5)=(-1)^k\sqrt5,\;
 \sigma(i)=(-1)^k i,\;
 \sigma(\sqrt3)=(-1)^{k+e}\sqrt3.\)
Thus the moving pair is controlled by $k$ modulo two, whereas the
extension torsor of the fixed character is twisted by $k+e$.

The two signs in the last formula come from different
parts of the cyclotomic action. Since
\(\sqrt3=-i(\zeta_3-\zeta_3^{-1}),\)
the action on $i$ contributes $(-1)^k$, whereas the
independent action on $\zeta_3$ contributes $(-1)^e$.
For the lower pair, the field $\mathbb Q(\sqrt5)$ is
contained in the fifth cyclotomic field and $3$ is a
quadratic nonresidue modulo $5$, so its conjugation is
controlled by $k$ alone. The extension action therefore
cannot be inferred from the lower pair's orbit.

Let $D$ be of type $3A$, and write $N=N_S(D)$, $K=N_A(D)$ and
$\widetilde N,\widetilde K$ for their inverse images in $X,\widehat A$.
The inverse image of $L=3.A_6$ is $Z(X)\times L$, and its perfect
factor $L$ is normal in $\widetilde K$. Hence
\(E=\widetilde K/L,\; |E|=8,\; E/Z(X)\cong K/L\cong C_2^2,\)
and $\widetilde K$ is the fiber product of $K$ and $E$ over $K/L$.
The class fusions and square maps give independent elements
$a,b$ modulo $Z(X)$ with $a^2=b^2=z$ and
$\widetilde N/L=\langle a\rangle\cong C_4$. The ordinary
outer-equivariant cyclic-defect correspondence
\cite[Theorems 1.1 and 6.8]{KoshitaniSpathCyclicDefect} rules out
$E$ abelian. Otherwise the two faithful $C_4$ lines multiplying the
rational Steinberg extension would both be outer-fixed, contrary to
the global moving pair. Thus $E\cong Q_8$. This ordinary outer-equivariance determines the extension group. The Galois action is calculated below.

The quotient $E/Z(X)$ has two independent involutions with
lifts whose squares are $z$. The dihedral group of order
eight has only one order-four subgroup, so it cannot have
two independent directions of this kind. The abelian
possibility has already been excluded by the ordinary
outer-equivariant correspondence. Hence the actual
nonabelian extension is quaternion, and the outer
direction acts on $\langle a\rangle$ by inversion.

Let $\widehat{\operatorname{St}}$ be the rational Steinberg extension
of $A_6$ to $K$, inflated to the covering groups. Choose faithful
linear characters $\beta_\pm$ of $\widetilde N/L$ with
$\beta_\pm(a)=\pm i$, and let $\theta$ be a degree-nine character
of $L$ above one nontrivial central $D$-character. The local block has
characters
\(\rho_{9,\pm}=\widehat{\operatorname{St}}|_{\widetilde N}\,\beta_\pm,
 \;
 \rho_{18}=\operatorname{Ind}_{Z(X)\times L}^{\widetilde N}
                    (\nu\otimes\theta).\)
The two $\rho_{9,\pm}$ are exchanged by the outer element and by
$\sigma$ exactly when $k$ is odd, $\rho_{18}$ is fixed. The specified
root in $C_X(D)=Z(X)\times L$ identifies this block with the Brauer
correspondent of the faithful global block. We take
\(\chi_{126,+}\leftrightarrow\rho_{9,+},\;
 \chi_{126,-}\leftrightarrow\rho_{9,-},\;
 \chi_{252}\leftrightarrow\rho_{18}.\)

For the extension of $\rho_{18}$ let $C=C_K(D)=3.A_6.2_3$ and let
$I$ be its inverse image in $\widetilde K$. Then $I/L\cong C_4$. Take
$\zeta\in\operatorname{Lin}(I/L)$ with $\zeta(d)=i$ on a generator,
so $\zeta(z)=-1$. The degree-nine character $\theta$ has an
extension $\eta$ to $C$ with values in $\mathbb Q(\zeta_3)$, and
the rational induced character on $K$ permits the choice
$\eta^a=\overline\eta$. Inflating $\eta$ to $I$, put
\(\widehat\rho=\operatorname{Ind}_{I}^{\widetilde K}(\eta\zeta).\)
Its restriction to $\widetilde N$ is $\rho_{18}$. Its other extension
is the sign twist $\varepsilon\widehat\rho$. The action on $\eta$
contributes $e$, while the action on $\zeta$ contributes $k$, because
$a$ inverts $\langle d\rangle$ in the quaternion quotient, transporting
$\eta^a$ back contributes the corresponding outer sign. Thus
\(\widehat\rho^{\,\sigma}=\varepsilon^{k+e}\widehat\rho.\)
In these terms the source transformations are
\(\eta^\sigma=\eta^{a^e},\;
 \zeta^\sigma=\zeta^{(-1)^k},\;
 \zeta^a=\zeta^{-1}.\)
After conjugating the inducing character by $a^e$ to
restore $\eta$, its quotient line changes by
\(\frac{(\zeta^\sigma)^{a^e}}{\zeta}
   =\left(\zeta^{-2}\right)^{k+e}
   =\varepsilon^{k+e}|_I.\)
Induction from the same inertia group therefore produces
the displayed sign twist. This calculation retains the
arbitrary action on the third roots through $e$ as well as
the Frobenius action on $i$ through $k$.
This is the same extension twist as for $\chi_{252}$, for each
$\sigma\in\mathcal H_3$. On the moving pairs the ordinary inertia is
the base group and the mixed return is controlled by the common
parity $k$. The central scalar is $-1$ on both sides. These choices
give the same full $\geq_c$ pair on the actual groups. The rational
sign correction in Proposition~\ref{prop:index-two-block-upgrade}
does not change the displayed twist, and the block-butterfly transport
retains all intermediate coefficients.
\end{proof}

\begin{proposition}\label{prop:sporadic-J2}
The sporadic simple group $J_2$ satisfies the inductive Alperin--McKay--Navarro condition at every prime. The construction on its universal cover $2.J_2$ preserves every actual central character and the corresponding ordinary and mixed block comparisons.
\end{proposition}

\begin{proof}
Let $S=J_2$, $X=2.J_2$, $A=J_2.2$ and $\widehat A=2.J_2.2$.
We use the actual-normalizer correspondence of
\cite[Proposition 8.16]{GMdraft}, the cyclic-Sylow correspondence of \cite[Proposition 2.9 and Corollary 2.10]{GMdraft}, and the
block and character data in \cite{ModularAtlas,CTblLibJ4}. At $p=3,5,7$ the
decomposition matrices give one full-defect block in each central
$C_2$-fiber. The cited correspondence preserves the central character,
so it is blockwise on these full-defect sets. At $p=7$ a Sylow
subgroup has order $7$ and the remaining blocks have defect zero.
At $p=2$, $X$ has the principal block of defect $8$ and one block of
defect $3$. The global odd-degree characters kill the central
involution by the determinant argument. The quotient normalizer
characters inflate to the whole local odd-degree set by the ordinary
McKay counts. Thus the prime-two normalizer pair from
\cite[Proposition 2.1]{RuhstorferSchaefferFryTwo} is blockwise on
the unique full-defect block. In each case the index-two block
upgrade and central quotient transport apply to the stated pair.

For the proper two-block of $X$, the ordinary degrees are
\(160,224,224,288,64,64,448.\)
The first four have $2$-part $2^5$ and height zero. The remaining
three have height one. The first four kill the central involution.
Let $D=V_4$ be the normal Klein subgroup of the $A_4$ factor in
the maximal subgroup $A_4\times A_5$ of $S$. The actual groups are
\[
 N_S(D)=A_4\times A_5,\;
 C_S(D)=D\times A_5,\;
 N_A(D)=(A_4\times A_5)\rtimes2,
\]
where the last group is the same-sign index-two subgroup of
$S_4\times S_5$. The unique two-defect-zero character $\theta_4$
of $A_5$ has degree four and extends rationally to $S_5$. Writing
$\omega,\omega^2$ for the nontrivial linear characters of $A_4/V_4$
and $\eta_3$ for its three-dimensional character, the unique local
block of defect $D$ has height-zero characters
\(1\otimes\theta_4,\;\omega\otimes\theta_4,\;
 \omega^2\otimes\theta_4,\;\eta_3\otimes\theta_4,\)
of degrees $4,4,4,12$. Their inflations to the inverse image
$2.A_4\times A_5$ have defect group $Q_8$ and kill the centre.

The two global degree-$224$ characters have values in
$\mathbb Q(\sqrt5)$. Both the outer involution and the odd power of
the $2$-Frobenius interchange them. The two local characters involving
$\omega,\omega^2$ have the same joint action. The degree-$160$ and
degree-$288$ global characters have integer-valued extensions to
$A$, pair them with $1\otimes\theta_4$ and
$\eta_3\otimes\theta_4$, respectively. The local extensions are
obtained by restricting products of the trivial or standard
three-dimensional $S_4$ character with the rational extension of
$\theta_4$ to the same-sign subgroup. Pair the two degree-$224$
characters with the two $\omega$ characters. Genuine extensions
handle the fixed points, and the simultaneous outer--Galois return
handles the moving pair, with common factor and mixed comparison one.
The index-two upgrade supplies the block relation for this pair and
the central quotient transport gives the required covering-group
layers.

At $p=5$ the unique nonfaithful proper block has defect group $C_5$
and ordinary degrees $70,70,90,160$, faithful blocks other than the
full-defect block have defect zero. For $D=C_5$ in the $D_{10}$ factor
of the maximal subgroup $A_5\times D_{10}$,
\(N_S(D)=A_5\times D_{10},\; C_S(D)=A_5\times D.\)
The five-dimensional defect-zero Steinberg character $\theta_5$ of
$A_5$ gives the local root, so the local characters are
$\theta_5\otimes\operatorname{Irr}(D_{10})$, of degrees
$5,5,10,10$. The actual upper normalizer $(A_5\times D_{10}).2$
embeds in $S_5\times(5\rtimes 4)$ and projects onto $5\rtimes 4$. The two
linear characters of $D_{10}$ extend with values in $\mathbb Q(i)$,
fixed by $\mathcal H_5$. The two degree-two characters are exchanged
by both the outer involution and the quadratic action on fifth roots.
The global degree-$70$ pair has values in $\mathbb Q(\sqrt5)$ and
the same two exchanges. Pair it with the two local degree-$10$
characters, and pair $90,160$ with the two local degree-$5$
characters. The fixed global characters have integer-valued upper
extensions, while $\theta_5$ has a rational $S_5$ extension. These
choices give the same mixed comparison on the two sides. The
index-two upgrade gives the block relation.

There are two nonfaithful proper three-blocks, with respective degrees
\(36,90,126\;\text{and}\;63,225,288.\)
The first three characters take values $9,9,-9$ on class $3A$ and
vanish on $3B$. The second three take values $3,3,-3$ on $3B$ and
vanish on $3A$. The cyclic-block support criterion identifies their
defect groups with the respective classes. For $D$ of type $3B$,
\(C_S(D)=C_3\times A_4,\;
 N_S(D)=S_3\times A_4,\; N_A(D)=S_3\times S_4.\)
The local block is the principal three-block of $S_3$ tensored with
the three-dimensional defect-zero character of $A_4$, and its three
height-zero degrees are $3,3,6$. Both the local characters and the
global degree-$63,225,288$ characters have rational upper extensions.
Pairing them in order gives a common genuine pair and hence the
required block relation by the index-two upgrade.

For $D$ of type $3A$, put $L=3.A_6$. Then
\[
 C_S(D)=L,\; D=Z(L),\;
 N_S(D)=3.A_6.2_2,\; N_A(D)=3.A_6.2^2.
\]
The Steinberg character of $L/D\cong A_6$ gives the proper root. The
local block has degrees $9,9,18$. The first two extend the Steinberg
character and the third is induced from a degree-nine character on
either nontrivial central three-character of $L$. The three local
characters and the global degree-$36,90,126$ characters have
rational upper extensions. Pairing them in order gives the common
factor and mixed comparison one, after which the same block upgrade
and central quotient transport apply.

Lemma~\ref{lem:sporadic-J2-faithful-three} supplies the faithful proper three-block comparison, including its actual extension action. This completes the remaining central fibre.

Combined with the other
blocks above, this gives the stated $J_2$ and $2.J_2$ constructions
by Proposition~\ref{prop:index-two-block-upgrade} and the block-butterfly transport of \cite[Lemma 1.10]{ChenReduction}.
\end{proof}

\begin{lemma}\label{lem:sporadic-J3-proper-three}
Let $S=J_3$, $X=3.J_3$ and $Z=Z(X)\cong C_3$. The proper block with defect group $R=C_3^2$ has a joint outer--$\mathcal H_3$-equivariant correspondence on each central line. Its degree labels $324,2754,3078$ match the three local labels of degrees $9,9,18$ in the Steinberg-root model. The same pair gives the intermediate-block relations on every central fibre.
\end{lemma}
\begin{proof}
In $S$, take $D=C_3$ to be the normal three-subgroup of the maximal
subgroup $N=(C_3\times A_6)\rtimes2_2$. It is not normal in $S$, so this
maximal subgroup is $N_S(D)$. In $X$ its inverse image is
$\widetilde N=Z\times N$, with $R=Z\times D$ and
$C_X(R)=R\times A_6$. The degree-nine Steinberg character of $A_6$
is the unique defect-zero root. The upper normalizer is the actual
maximal subgroup $\widetilde K=3.(3\times M_{10})\rtimes2$ of order
$12960$. The group $A_6$ is the second derived subgroup of
$\widetilde N$ and is normal in $\widetilde K$. The permutation
representation on $\mathbb P^1(\mathbb F_9)$, minus its constant
line, gives a rational Steinberg extension to $\operatorname{Aut}(A_6)$,
pull it back to $\widetilde K$ and denote it by
$\widehat{\operatorname{St}}$.

The quotient $\widetilde N/A_6$ is $Z\times S_3$, and
$\widetilde K/A_6$ has order $36$ and normal Sylow three-subgroup
$R$. In $\widetilde N/A_6$, the subgroup $D$ is the derived group
and $Z$ is the centre, so the upper action preserves the two lines
separately. A base involution fixes $Z$ and inverts $D$. The outer
involution inverts $Z$ and, after multiplication by the base
involution, may be chosen to fix $D$. A complement of order four
therefore gives
\(\widetilde K/A_6\cong S_3\times S_3,\;
 \widetilde N/A_6\cong C_3\times S_3,\)
where the first $C_3$ is $Z$. More explicitly, the two characteristic
subgroups $D$ and $Z$ of $\widetilde N/A_6$ cannot be interchanged or
sheared into one another by the upper normalizer. The base involution
acts as $(1,-1)$ on $Z\times D$, and the adjusted outer involution
acts as $(-1,1)$. Schur--Zassenhaus provides a complement to the
normal Sylow three-subgroup, so these two independent inversions give
the two $S_3$ factors. Fong correspondence for the specified
Steinberg root gives the nine characters of the actual local block, namely
\(\widehat{\operatorname{St}}\,(\nu\otimes\tau),\;
 \nu\in\operatorname{Irr}(Z),\;
 \tau\in\operatorname{Irr}(S_3).\)
The three characters on each central line have degrees $9,9,18$.

The global block has, on each central line $\nu$, one character of
each degree $324,2754,3078$, all of height zero. The nontrivial
central-fiber values lie in $\mathbb Q(\zeta_3)$, while the trivial
fiber is integer-valued. Since the degrees within each fiber differ,
outer and Galois actions on the labels are determined by their
action on $\nu$. The local $S_3$ characters are rational, and the
chosen outer action changes only the first factor. Thus the joint
equivariant correspondence is
\[
 \chi_{324,\nu}\leftrightarrow\widehat{\operatorname{St}}(\nu\otimes1),\;
 \chi_{2754,\nu}\leftrightarrow\widehat{\operatorname{St}}(\nu\otimes\operatorname{sgn}),\;
 \chi_{3078,\nu}\leftrightarrow\widehat{\operatorname{St}}(\nu\otimes\operatorname{std}).
\]
The degree labels identify the three global characters within each
central fiber. The same three rational $S_3$ characters identify the
local ones. Consequently, whenever a Galois automorphism or the outer
involution changes $\nu$, it transports each displayed arrow to the
arrow with the same degree label over the new central character.
For $\nu\ne1$, the outer involution inverts the central line, so
ordinary inertia is the base group, an outer--Galois return is
retained by the joint model. For $\nu=1$, the global upper
extensions and the two local extensions are integer-valued or
rational, respectively. The genuine representations have common
factor and mixed comparison one. The index-two upgrade and the
butterfly transport then give the block relation for every central
fiber and every intermediate coefficient.
\end{proof}

\begin{proposition}\label{prop:sporadic-J3}
The sporadic simple group $J_3$ satisfies the inductive Alperin--McKay--Navarro condition at every prime. The construction on its universal cover $3.J_3$ preserves every actual central character and the corresponding ordinary and mixed block comparisons.
\end{proposition}

\begin{proof}
Let $S=J_3$, $X=3.J_3$, $Z=Z(X)\cong C_3$ and
$\widehat A=3.J_3.2$. We use the actual-normalizer pair of
\cite[Proposition 8.17]{GMdraft}, the cyclic-Sylow correspondence of \cite[Proposition 2.9 and Corollary 2.10]{GMdraft}, the prime-two correspondence of \cite[Proposition 2.1]{RuhstorferSchaefferFryTwo}, and the block and character data of
\cite{ModularAtlas,CTblLibJ4}.

At $p=2$, each central character of $Z$ determines one full-defect
block. The other blocks are four defect-zero blocks of the simple
quotient. The prime-two actual-normalizer correspondence preserves
central characters and is therefore blockwise on the full-defect
sets. At $p=17,19$ the Sylow subgroup has order $p$, and the
normalizers are respectively
\(C_3\times(17\rtimes 8),\; C_3\times(19\rtimes 9).\)
Each central fiber has one positive-defect block and the other
blocks have defect zero. The stated cyclic-Sylow correspondence is
again blockwise by central-character preservation. In all three
cases Proposition~\ref{prop:index-two-block-upgrade} and the central
quotient transport apply to the same pair.

At $p=3$, the cited normalizer correspondence on $3'$-degree
characters is inflated from $S$, on both the global and local sides.
There is one full-defect block, so this correspondence is blockwise.
The other positive-defect blocks consist of one defect-two block and
two defect-one blocks. The latter have defect group $Z$, each
contains three characters of degree $1215$, and use the identity
correspondence for a central radical subgroup. For the remaining
block the defect group is $R=C_3^2$.

Lemma~\ref{lem:sporadic-J3-proper-three} gives the comparison for the proper block with defect group $R=C_3^2$.

At $p=5$ put $P=C_5$. The actual lower normalizer is
\(N_X(P)=Z\times S_3\times D_{10}.\)
Its blocks are indexed by $(\nu,\rho)\in\operatorname{Irr}(Z)
\times\operatorname{Irr}(S_3)$, each with four height-zero
characters $\nu\otimes\rho\otimes\operatorname{Irr}(D_{10})$.
The root on $C_X(P)=Z\times S_3\times P$ is $\nu\otimes\rho$,
which identifies each actual Brauer correspondent.

The simple quotient normalizer is $S_3\times D_{10}$. The two
five-classes of $S$ fuse in $S.2$, so the outer direction acts on
$P$ by a nonsquare. Since $S_3$ is complete, the upper normalizer is
$S_3\times(5\rtimes 4)$. Indeed, the nonisomorphic centerless factors
$S_3$ and $D_{10}$ of the lower normalizer are preserved by the upper
group, splitting off the complete $S_3$ leaves an order-$20$ group
whose action on $P$ contains both inversion and a nonsquare, and hence
is $5\rtimes 4$. In the covering group the corresponding actual
model is
\(\widetilde H\cong S_3\times\bigl(Z\rtimes(5\rtimes 4)\bigr),\)
where an element of order four acts on $P$ by multiplication by $2$
and inverts $Z$. Its square belongs to the lower $D_{10}$ and
centralizes $Z$. This realizes both the central-fiber and five-class
actions on the same upper group.
Here the embedded $S_3$ and $D_{10}$ are preserved in the cover as
well. Their complements in $Z\times S_3$ and $Z\times D_{10}$ are
unique, since neither factor has a nontrivial homomorphism to $Z$.
After splitting off $S_3$, Schur--Zassenhaus supplies the indicated
complement in the remaining extension. In particular the outer action
on $Z$ is inversion, while the lower $D_{10}$ centralizes $Z$.

The three positive-defect blocks of the simple quotient are
\[
 \{1,324,323_+,323_-\},\;
 \{2432,3078,646_+,646_-\},\;
 \{816,2754,1938_+,1938_-\}.
\]
Each has two outer-fixed characters and one outer-exchanged pair in
$\mathbb Q(\sqrt5)$. For $\sigma\in\mathcal H_5$ write
$\sigma(\sqrt5)=(-1)^{d_5(\sigma)}\sqrt5$. The local characters
also consist of two fixed linear $D_{10}$ characters and a degree-two
pair exchanged by the outer involution and by $d_5(\sigma)$. Pair
fixed points with fixed points and the exceptional pair with the
corresponding local pair in each actual Brauer pair.

The upper extensions of the fixed global characters are
integer-valued except for those of degree $816$, whose nonintegral
values lie in $\mathbb Q(\sqrt6)$, for example
\(\zeta_{24}-\zeta_{24}^{11}-\zeta_{24}^{17}+\zeta_{24}^{19}
 =\sqrt6.\)
The group $\mathcal H_5$ fixes this field. The local fixed-point
extensions have values in $\mathbb Q(i)$ and are also fixed by
$\mathcal H_5$. Indeed $\mathbb Q(\sqrt6)$ has quadratic conductor
$24$, and the quadratic character of $5$ modulo $24$ is $1$, also
$5\equiv1\pmod4$ fixes $i$. Thus the extension torsors match, and the moving
pairs have the same joint outer--Galois return. The index-two upgrade
then supplies the block relation.

For each nontrivial central line $\nu$, the three faithful blocks are
\[
 \{18_+,18_-,2736,2754\},\;
 \{153_+,153_-,171,324\},\;
 \{171_+,171_-,2907,3078\}.
\]
The two degree-$171$ characters in the last block are distinct from
the single degree-$171$ character in the middle block. In each block
the fixed-label values lie in $\mathbb Q(\zeta_3)$ and the pair values
in $\mathbb Q(\zeta_3,\sqrt5)$. If $\sigma\in\mathcal H_5$ has
$5'$-root exponent $5^k$, then $\nu^\sigma=\nu^{(-1)^k}$ and the
additional exchange of the pair is $d_5(\sigma)$. The ordinary outer
action inverts $\nu$ and exchanges the pair. The local element of
order four does the same on $Z$ and on the degree-two $D_{10}$ pair.
For a mixed return with outer exponent $a$, the central line returns
precisely when $a\equiv k\pmod2$, and the total exchange on both
sides is
\(d_5(\sigma)+k\pmod2.\)
Pair fixed labels and exceptional pairs inside each actual Brauer
correspondent, and transport along the entire ordinary--Galois orbit
of $\nu$. Ordinary inertia is the base group, but the simultaneous
outer--Galois returns are included by the displayed equality. The
base representations have common central scalar $\nu$ and common
factor and mixed comparison one. The butterfly transport supplies
the intermediate block relations. These constructions treat $J_3$
and $3.J_3$ at the primes dividing their order, by the blockwise pairings above, Proposition~\ref{prop:index-two-block-upgrade}, and \cite[Lemma 1.10]{ChenReduction}.
\end{proof}

\begin{lemma}\label{lem:sporadic-McL-seven}
Let $S=McL$, $X=3.McL$ and $Z=Z(X)\cong C_3$. At $p=7$, each actual local block is indexed by $(\nu,\delta)\in\Irr(Z)\times\Irr(C_2)$ and has three fixed labels and an exceptional pair. The global and local joint actions and fixed-label extension torsors agree. The resulting blockwise pairings preserve all central fibres and give the intermediate-block relations.
\end{lemma}
\begin{proof}
At $p=7$ the actual normalizers are
\(N_S(P)=C_2\times(7\rtimes 3),\;
 N_X(P)=Z\times C_2\times(7\rtimes 3).\)
The local blocks are labelled by
$(\nu,\delta)\in\operatorname{Irr}(Z)\times\operatorname{Irr}(C_2)$.
Each contains three linear characters and two exceptional characters
of degree three. The group $\mathcal H_7$ fixes $\zeta_3$ and $\delta$.
On the exceptional pair it acts through its restriction to
$\mathbb Q(\sqrt{-7})$.
The five local characters can be seen directly from $7\rtimes 3$. The
three linear characters are inflated from its quotient $C_3$, while
the two degree-three characters are induced from the two orbits of
the complement on the nontrivial linear characters of $C_7$.
Tensoring with $\nu\otimes\delta$ places these five characters in
the block with the prescribed central root. This identifies the
fixed and exceptional labels before the upper action is considered.

The two positive-defect blocks of the simple quotient are
\[
 \{1,3520_2,4500,8019_1,8019_2\},\;
 \{22,3520_1,4752,8250_1,8250_2\}.
\]
In each, the first three characters are integer-valued and outer-fixed.
The last two form a $\mathbb Q(\sqrt{-7})$ conjugate pair exchanged
by the outer involution. The upper extensions of the fixed characters
are rational or have values in $\mathbb Q(\sqrt{-5})$ or
$\mathbb Q(\sqrt{-6})$. The quadratic characters of their
discriminants $-20$ and $-24$ take the value $1$ at $7$. Hence these
extension torsors are $\mathcal H_7$-fixed.

The actual upper local group is $C_2\times(7\rtimes 6)$. To see the
two-part in the given isoclinic cover, an inversion of a seven-cycle
has cycle type $2^3 1^2$ in $S_8$. Its lift in the standard cover
has square the central involution, and the isoclinic transformation
changes the square to one. The central two-extension splits over
the odd subgroup $7\rtimes 3$, and the Sylow two-complement is
$C_2\times C_2$. The three fixed local linear characters extend with
values in $\mathbb Q(\zeta_6)$, which is fixed by $\mathcal H_7$.
The outer involution exchanges the two exceptional characters. In
each actual Brauer pair, match the three fixed points and the
exceptional pair according to the common action on
$\mathbb Q(\sqrt{-7})$. The outer involution interchanges the pair on
both sides, and the Galois action interchanges it on both sides
exactly when it acts nontrivially on this quadratic field. Thus the
combined action agrees even when the two exchanges occur together.
Their upper extension torsors and mixed actions
agree, so the index-two upgrade applies.

For either nontrivial central line $\nu$, the two faithful global
blocks also have five characters each. Their three fixed-label
degrees and exceptional-pair degrees are
\[
 (792,4752,6336\mid \,2376,2376),\;
 (1980,6336,12375\mid \,8019,8019).
\]
The projective source rows for the three fixed labels are integral.
The exceptional source rows form a $\mathbb Q(\sqrt{-7})$ conjugate
pair. Equal degrees in different blocks are distinguished by their
block rows. The central lift introduces $\zeta_3$, fixed by
$\mathcal H_7$, whereas the outer involution sends $\nu$ to
$\nu^{-1}$. Thus ordinary inertia is the base group and no
outer--$\mathcal H_7$ return fixes a nontrivial central line. For
$\sigma\in\mathcal H_7$ the action on $\zeta_3$ is the $7^k$ power,
which is trivial because $7\equiv1\pmod3$. On one
faithful line, pair the three fixed points and the exceptional pair
within each actual Brauer correspondent, transport the pair by the
outer action to the other line. The genuine base representations
preserve the central scalar, and the block-butterfly transport gives
the intermediate relations.
\end{proof}

\begin{proposition}\label{prop:sporadic-McL}
The sporadic simple group $McL$ satisfies the inductive Alperin--McKay--Navarro condition at every prime. The construction on its universal cover $3.McL$ preserves every actual central character and the corresponding ordinary and mixed block comparisons.
\end{proposition}

\begin{proof}
Let $S=McL$, $X=3.McL$, $Z=Z(X)\cong C_3$, $A=S.2$ and
$\widehat A=X.2$. The normalizer pairs are those used in
\cite[Section 8.3]{GMdraft}, and the block and character data below
are from \cite{ModularAtlas,CTblLibJ4}. At $p=2$ there is one full-defect block
and one defect-one block on each central character. The other blocks
have defect zero. The stated prime-two normalizer pair preserves the
central character, so uniqueness makes it blockwise on the
full-defect sets. At $p=5$ there is one positive-defect block of
defect three on each central character, and the same conclusion
follows from the cited central-preserving normalizer pair. At $p=3$
the unique full-defect block has defect seven. The three other
positive-defect blocks have defect group $Z$ and use the identity
correspondence. The full-defect normalizer pair is blockwise by
uniqueness. In each case the index-two upgrade and the central
quotient transport apply to the same associated pair.

At $p=11$ the Sylow subgroup $P$ has order $11$, and
\(N_X(P)=Z\times(11\rtimes 5),\; C_X(P)=Z\times P.\)
Each central character gives one local positive-defect block, and
Brauer's first main theorem gives one corresponding global block.
The stated central-preserving cyclic-Sylow normalizer pair is
therefore blockwise. Proposition~\ref{prop:index-two-block-upgrade}
gives the block relation on the actual index-two realization.

For the proper two-block take $D=C_2$. The actual local groups are
\(N_S(D)=C_S(D)=2.A_8,\; N_X(D)=Z\times2.A_8.\)
The relevant block of $2.A_8$ covers the unique two-defect-zero
Steinberg block of $A_8\cong GL_4(2)$. Its two ordinary characters are the inflated Steinberg character $\tau_+$ and the spin character $\tau_-$, both of degree $64$. They are rational-valued and fixed by
the actual outer action.

The two characters of the nonfaithful global block are
$3520_1,3520_2$. In $A=McL.2$, the first has rational extensions,
while the nonrational values of the extensions of the second lie in
$\mathbb Q(\sqrt{-5})$. The upper local group is the actual
isoclinic cover $\operatorname{Isoclinic}(2.A_8.2)$. The Steinberg
extension of $\tau_+$ is rational. A standard spin extension of
$\tau_-$ to $2.A_8.2$ has outer value
\(\zeta_5-\zeta_5^2-\zeta_5^3+\zeta_5^4=\sqrt5,\)
the isoclinic transformation multiplies this value by $i$, giving
the same $\mathbb Q(\sqrt{-5})$ extension action as on $3520_2$.
Thus
\(3520_1\leftrightarrow\tau_+,\;
 3520_2\leftrightarrow\tau_-\)
matches both the base characters and their extension torsors under
the outer and $\mathcal H_2$ actions. The index-two upgrade gives
the ordinary intermediate-block relations for this pair.

For a nontrivial central character $\nu$ of $Z$, the corresponding
global block has two distinct characters of degree $6336$. Their
underlying projective table rows are integer-valued, and the central
lift adds the values of $\nu$. The outer action sends each row to
the same label over $\nu^{-1}$, without exchanging the two labels.
Pair them with $\nu\otimes\tau_+$ and $\nu\otimes\tau_-$ in their
actual Brauer correspondent. On both sides the $\mathcal H_2$ and
outer actions only change the central line, with the same label
retained. Ordinary inertia is the base group, and the simultaneous
outer--Galois returns are included in this joint action. More
explicitly, if $\sigma\in\mathcal H_2$ acts on odd-order roots by
the $2^k$ power, then
\(\nu^\sigma=\nu^{(-1)^k}.\)
The outer involution also inverts $\nu$, while preserving the two
row labels. Thus an outer--Galois product returns to the original
fiber exactly when its outer exponent is congruent to $k$ modulo two.
On both sides it then fixes the corresponding label. The base
representations have common central scalar and trivial factor. The
central quotient transport supplies the required upper layers.

Lemma~\ref{lem:sporadic-McL-seven} treats the seven-blocks on every central line. This completes the cases dividing the order of $McL$.

Together with the preceding primes,
these constructions treat $McL$ and $3.McL$ by the blockwise pairings above, Proposition~\ref{prop:index-two-block-upgrade}, and \cite[Lemma 1.10]{ChenReduction}.
\end{proof}

\begin{lemma}\label{lem:sporadic-He-proper-three}
Let $S=He$ and $A=He.2$. For the proper three-blocks with defect $C_3^2$ or $C_3$, the actual local roots, outer permutations and extension torsors give the same joint outer--$\mathcal H_3$ actions as the global height-zero sets. Their correspondences retain the actual Brauer pairs and the stated block relations.
\end{lemma}
\begin{proof}
At $p=3$ the block with defect group $D=C_3^2$ has the nine global
characters
\allowbreak{}\(51_1,\allowbreak{}51_2,\;1029_1,\allowbreak{}1029_2,\;1275_2,\allowbreak{}1275_3,
 \;1920,\allowbreak{}4080,\allowbreak{}6528.\)
The two degree-$51$ characters and the displayed degree-$1275$ pair
have values in $\mathbb Q(\sqrt{-7})$. The degree-$1029$ pair has
values in $\mathbb Q(\sqrt{17})$. Since $3$ is a quadratic
nonresidue modulo both $7$ and $17$, an element of $\mathcal H_3$
whose action on $3'$-roots is the $3^k$ power interchanges each pair
exactly when $k$ is odd. The actual outer automorphism also exchanges
each pair. The last three characters are rational and have
integer-valued extensions to $A$.

The actual normalizer $N=N_S(D)$ is the group denoted \texttt{hed3}
in \cite{ModularAtlas,CTblLibJ4}, of order $1728$ and structure
$2^2.(3^2\rtimes 2S_4)$. Its actual upper normalizer $K=N_A(D)$ has
order $3456$. The three nontrivial linear characters of
$O_2(N)=V_4$ form one $N$-orbit, and its covering block $b$ is the
nonprincipal defect-two block. In the local table its nine rows are
\(8,9,10,11,13,14,15,19,20,\)
with degrees $3,3,3,3,6,6,6,24,24$. All have height zero. The four
degree-$3$ characters form two conjugate pairs over $\mathbb Q(i)$,
and two degree-$6$ characters form a conjugate pair over
$\mathbb Q(\sqrt2)$. The remaining degree-$6$ character and the two
degree-$24$ characters are rational. The $3^k$-power action exchanges
each of the three nonrational pairs exactly when $k$ is odd.

The actual class fusion from $N$ to $K$ is
\([1,5,6,3,12,2,9,10,8,8,15,7,4,13,11,16,16,17,17,14].\)
It shows that the outer automorphism exchanges those same three pairs
and fixes the three rational characters. The fixed degree-$6$ row
is the restriction of the integer-valued upper row $17$, and the two
fixed degree-$24$ rows are restrictions of upper row $28$ and its
linear twist. Thus the fixed points have rational upper extensions.
The two sides are the same joint nine-point set, consisting of three fixed points
and three pairs, each exchanged by the outer involution and by odd
$k$. Pair the fixed points and the pairs in any fixed order. The
combined action can be read on each paired two-point orbit. If the
outer involution has exponent $a\in\{0,1\}$, then the product with
$\sigma\in\mathcal H_3$ exchanges the two points on either side
precisely when $a+k$ is odd. Thus the simultaneous outer--Galois
return for odd $a$ and odd $k$ is retained, rather than discarded
when the two separate actions are compared. On the three singleton
orbits the chosen upper extensions are rational on both sides.
The actual extension construction of \cite[Proposition 2.13]{GMdraft}
gives a common $\geq_c$ pair, and the index-two upgrade applies to
the actual Brauer correspondence $b^S=B$.

The three defect-one three-blocks have characters
\[
 \{153_1,7497_1,7650_2\},\;
 \{153_2,7497_2,7650_3\},\;
 \{7650_1,14400,22050\}.
\]
The first two blocks are interchanged by the outer involution and by
the odd power of $3$ on their field $\mathbb Q(\sqrt{-7})$, within
each block the three degree labels are preserved. Their actual local
normalizer is $S_3\times L_3(2)$ and the upper normalizer is
$S_3\times L_3(2).2$. The three possible roots are the
three-defect-zero characters $3_1,3_2,6$ of $L_3(2)$. Pair the
first two blocks with the blocks obtained from $3_1,3_2$ tensored
with $\operatorname{Irr}(S_3)$, and transport them together under
the common outer and Galois actions. The degree labels specify the
three arrows over one root. The other three arrows are their common
translates. An outer--Galois product with exponents $a$ and $k$
returns to the first block precisely when $a+k$ is even, and then
preserves each of its three degree labels. Their ordinary inertia is
the base group.

The third global three-block is rational and outer-fixed, but its
upper extensions have values in $\mathbb Q(\sqrt2)$ and are
interchanged by odd $k$. Its local root is the degree-$6$ character
$\theta_6$ of $L_3(2)$. The actual extensions of $\theta_6$ to
$L_3(2).2$ contain the values
\(\pm(\zeta_8-\zeta_8^3)=\pm\sqrt2.\)
Thus the three local extension torsors have the same action as their
global counterparts. Pair the three characters in order and apply
the index-two upgrade to the common pair.
\end{proof}

\begin{lemma}\label{lem:sporadic-He-proper-two}
Let $S=He$. Its proper two-block has defect group $D\cong D_8$ and four height-zero characters. The actual defect normalizer and the degree-eight Steinberg root of $L_3(2)$ give a matching on these characters with the same outer and $\mathcal H_2$ actions. The same extensions give the ordinary block relations.
\end{lemma}
\begin{proof}
The remaining proper two-block has ordinary characters of degrees
$1920,4352,6272,6528,10880$ and defect group $D\cong D_8$. Its
height-zero characters are the four of degrees
$1920,6272,6528,10880$, see the block data in
\cite{ModularAtlas,TameBlocks,CTblLibJ4}. All four have integer-valued extensions to
$A$. We identify the actual normalizers before constructing the
local pair. In the maximal subgroup $S_4\times L_3(2)$ of $S$, take
$D$ to be a Sylow two-subgroup of $S_4$, write $L=L_3(2)$ and let
$z$ generate $Z(D)$. The given fusion sends an $S_4$ four-cycle to
class $4A$ and $z$ to class $2A$ of $S$. The centralizer of $z$ is
\(C_S(z)=2^2.L_3(4).2_2,\; |C_S(z)|=161280.\)
Its maximal-subgroup data contain subgroups of orders $80640$, two
of order $7680$, and subgroups of orders $2880,1344,576$. Put
$M_0=D\times L$, of order $1344$. Among the listed maximal subgroups,
only $2^2.L_3(4)$ of order $80640$ and a subgroup isomorphic to
$D_8\times L_3(2)$ of order $1344$ have order divisible by $|M_0|$.
The fusion through
\(2^2.L_3(4).2_2\longrightarrow 2^2.L_3(4).S_3
 \longrightarrow He\)
shows that the index-two subgroup $2^2.L_3(4)$ contains no element
in class $4A$ of $S$. Since the chosen $M_0$ contains the four-cycle
above, it cannot lie in that subgroup. It is therefore contained in
a maximal subgroup of order $1344$, and equality of orders shows
that this particular embedded $M_0$ is maximal in $C_S(z)$.

Moreover $O_2(C_S(z))=2^2$. Its quotient $L_3(4).2_2$ has no
nontrivial normal two-subgroup. Since $Z(D)$ is characteristic in
$D$,
\(D\times L\leq N_S(D)\leq C_S(z).\)
If the latter containment were equality, $D$ would be a normal
two-subgroup of $C_S(z)$, contrary to $|O_2(C_S(z))|=4$. Maximality
therefore gives $N_S(D)=D\times L$. The actual upper subgroup
$D\times L_3(2).2$ lies in the upper subgroup
$S_4\times L_3(2).2$ and normalizes the same chosen $D$. It has
twice the order of $N_S(D)$.
The index-two bound gives
\(N_A(D)=D_8\times L_3(2).2.\)

Let $\operatorname{St}_8$ be the degree-$8$ Steinberg character of
$L_3(2)$ in characteristic two. The principal block of $D$ tensored
with its defect-zero block has defect $D$, and Brauer correspondence
identifies it with the unique global defect-three block. Its
height-zero set is
\(\operatorname{Irr}(D/[D,D])\otimes\operatorname{St}_8.\)
Here $D/[D,D]\cong C_2^2$, so the four labels are the four linear
characters of this quotient. The outer group acts through the
$L_3(2).2$ factor, fixing these labels, and the rational Steinberg
extension supplies the corresponding upper characters.
All four local characters and their actual upper extensions are
integer-valued. The same holds for the four global height-zero
characters listed above. Pair the two sets in any fixed order. The
resulting joint pair has compatible extension torsors, and the
index-two upgrade supplies the intermediate block relations.
\end{proof}

\begin{proposition}\label{prop:sporadic-He}
The sporadic simple group $He$ satisfies the inductive Alperin--McKay--Navarro condition at every prime.
\end{proposition}

\begin{proof}
Let $S=He$ and $A=He.2$. The Schur multiplier is trivial. We use
the actual-normalizer pairs of \cite[Section 8.3]{GMdraft}, the prime-two correspondence of \cite[Proposition 2.1]{RuhstorferSchaefferFryTwo}, the cyclic-Sylow correspondence of \cite[Proposition 2.9 and Corollary 2.10]{GMdraft}, and the block,
fusion and character data of \cite{ModularAtlas,CTblLibJ4}. At $p=2,3,5,7$ the
principal block is the unique full-defect block. At $p=17$ the
normalizer is $17\rtimes 8$ with centralizer $C_{17}$, so there is one
positive-defect block. In each case uniqueness makes the stated
normalizer pair blockwise. The index-two upgrade gives its block
relation. We next consider the proper positive-defect blocks.

Lemma~\ref{lem:sporadic-He-proper-three} handles the proper three-blocks.

At $p=5$ the unique proper block has characters of degrees
\(680,1920,4080,10880,13720.\)
All are rational, outer-fixed, and have integer-valued extensions to
$A$. Its actual upper and lower normalizers are
\(K=(5\rtimes 4)\times S_5,\; N=K\cap S=(D_{10}\times A_5).2.\)
The root is the degree-$5$ Steinberg character of $A_5$, which has a
rational extension to $S_5$. Since $N/A_5\cong5\rtimes 4$, the local
block has five characters obtained by multiplying this extension by
$\operatorname{Irr}(5\rtimes 4)$. Their values and those of their actual
upper extensions lie in $\mathbb Q(i)$, fixed by $\mathcal H_5$.
The quotient has four linear characters, inflated from its cyclic
complement of order four, and one character of degree four induced
from a nontrivial linear character of its normal subgroup of order
five. Multiplication by the degree-five root therefore gives four
local characters of degree five and one of degree twenty. These are
the five characters of the block over the specified Steinberg root.
The outer action fixes all five base characters. Any fixed pairing
of the two five-point sets gives the common mixed pair, and the
index-two upgrade supplies the block relation.

At $p=7$ the unique proper block has characters
\(6272,20825,22050,7497_1,7497_2.\)
The first three are rational and outer-fixed. The first two have
rational extensions, while the extensions of $22050$ have values in
$\mathbb Q(\sqrt2)$, fixed by $\mathcal H_7$. The last two form a
$\mathbb Q(\sqrt{-7})$ conjugate pair exchanged by the outer
involution. In the first assertion, $\sqrt2=\zeta_8+\zeta_8^{-1}$
and every $7^k$-power automorphism fixes this sum, so the two
extensions of $22050$ are individually $\mathcal H_7$-stable. The
actual local groups and root are
\[
 N=(7\rtimes 3)\times L_3(2),\;
 K=(7\rtimes 6)\times L_3(2),\;
 \theta=\operatorname{St}_{L_3(2)},\;\theta(1)=7.
\]
The five local characters are $\theta\otimes\operatorname{Irr}(7\rtimes 3)$, with
three fixed linear labels and one exceptional pair over
$\mathbb Q(\sqrt{-7})$. The fixed labels have upper extensions with
values in $\mathbb Q(\zeta_6)$, fixed by $\mathcal H_7$. Match the
three fixed points and the exceptional pair inside the actual
Brauer correspondent. For the exceptional pair, use the actual
restriction of $\mathcal H_7$ to seventh roots on both sides. The
same quadratic character controls the exchange. The index-two
upgrade applies to this pair.

Lemma~\ref{lem:sporadic-He-proper-two} handles the remaining proper two-block. The stated pairs therefore cover all primes.

Together
with the full-defect and odd-prime cases, this gives the stated
construction for $He$ by Proposition~\ref{prop:index-two-block-upgrade} and \cite[Lemma 1.10]{ChenReduction}.
\end{proof}

\begin{lemma}\label{lem:sporadic-HS-faithful-three}
Let $S=HS$, $X=2.HS$, $A=HS.2$ and $Y=2.HS.2$. The faithful proper three-block of $X$ has characters $924_+,924_-,1848$. Its actual normalizer extension, with the specified anticommuting involution lifts, gives the matching local root characters and extension torsors under the joint outer--$\mathcal H_3$ action, retaining the common central line and block relations.
\end{lemma}
\begin{proof}
For the faithful proper three-block we first specify the actual
central extension. The inverse image in $X$ of the subgroup $S_8$
is the subdirect product
\(\widetilde M=\{(s,u)\in S_8\times C_4\mid 
                     \operatorname{sgn}(s)=u\bmod C_2\}.\)
Thus the inverse image of $A_8$ is $A_8\times Z(X)$ and a lift of
an odd involution squares to $z$. The actual outer involution
$\bar t\in A$ has centralizer $S_8\times C_2$ of order $80640$.
It has a lift $t\in Y$ with $t^2=1$ and $|C_Y(t)|=80640$, while
the full inverse image of $C_A(\bar t)$ has order $161280$. Since
conjugation by $t$ is trivial on the quotient $S_8$, its deviation
on $\widetilde M$ is a homomorphism $S_8\to Z(X)$. The centralizer
orders show that this homomorphism is nontrivial. It is therefore
the sign. Hence $t$ centralizes the inverse image of $A_8$ and
conjugates an odd lift $a$ to $az$.

Take disjoint factors $S_3\times S_5\leq S_8$, put $D=A_3\leq S_3$
and $L=A_5\leq S_5$, and let $a,b$ lift transpositions in the two
factors. In the actual cover,
\(a^2=b^2=z,\; ab=ba,\;
 tat^{-1}=az,\; tbt^{-1}=bz.\)
The group $N_X(D)$ has order $1440$, adjoining $t$ gives
the actual upper normalizer of order $2880$. Its quotient
$N_X(D)/(D\times L)$ has order eight and is generated by $a,b$ with
the displayed relations.

The faithful global block is
$\{924_+,924_-,1848\}$. The degree-$924$ pair has values in
$\mathbb Q(i)$ and is exchanged by the outer involution and by odd
$3$-Frobenius exponent $k$. The degree-$1848$ character is rational
and outer-fixed, but its actual upper extensions have values in
$\mathbb Q(\sqrt{-15})$. For $\sigma\in\mathcal H_3$ write
$\sigma(\zeta_3)=\zeta_3^{(-1)^e}$ and let $k$ be its exponent on
$3'$-roots. Since $\sqrt{-15}=\sqrt{-3}\sqrt5$ and $3$ is a
quadratic nonresidue modulo $5$,
\(\sigma(\sqrt{-15})=(-1)^{e+k}\sqrt{-15}.\)

Let $\theta_3,\theta_3'$ be the conjugate degree-three
three-defect-zero characters of $L=A_5$, with values in
$\mathbb Q(\sqrt5)$. The element $b$ and the odd $3$-Frobenius both
exchange them. Their induction to $S_5$ is the degree-six character
$\theta_6$. Let $\nu(z)=-1$. Over the trivial character of $D$,
choose scalar $i$ or $-i$ for $a$ in the inertia group of $\theta_3$,
and induce to $N_X(D)$. This gives two degree-six characters
$\psi_{6,+},\psi_{6,-}$. The inertia group has index two, and the
chosen extension of the degree-three root therefore induces to
degree six. When $k$ is odd, Galois changes the sign
of $i$ and exchanges $\theta_3,\theta_3'$, returning the latter by
$b$ leaves $a$ unchanged. Hence the two local characters are
exchanged exactly for odd $k$. The relation $tat^{-1}=az$ gives the
same exchange under the outer involution.

For a nontrivial linear character $\lambda$ of $D$, the root
$\lambda\otimes\theta_3\otimes\nu$ has inertia group
$D\times L\times Z(X)$ in $N_X(D)$. Its induction is the unique
degree-twelve character $\psi_{12}$ in the local block. Indeed the
inertia group has index four and the root has degree three. The
four conjugates arise from the independent exchanges of the two
nontrivial characters of $D$ and of $\theta_3,\theta_3'$. Its inertia
group in the upper normalizer includes $t$, extend the root by
letting $t$ act as $+1$ and induce to obtain an extension of
$\psi_{12}$. Under $\sigma$, the actions on $\lambda$ and
$\theta_3$ are restored by $a^e b^k$. More precisely, the displayed
relations give
\((a^e b^k)t(a^e b^k)^{-1}=z^{e+k}t.\)
Thus transport changes the chosen action of $t$ by the central
scalar, and the faithful central
character gives the sign $(-1)^{e+k}$. Thus the extension torsor of
$\psi_{12}$ has exactly the same Galois action as that of
$\chi_{1848}$. We take
\(924_+\leftrightarrow\psi_{6,+},\;
 924_-\leftrightarrow\psi_{6,-},\;
 1848\leftrightarrow\psi_{12}.\)
The roots $\theta_3,\theta_3'$ lie in one local block orbit, which
identifies these three characters with the faithful Brauer
correspondent. The common extension construction gives a
$\geq_c$ pair. The rational sign correction and butterfly transport
give its block relation for all intermediate coefficients.
\end{proof}

\begin{proposition}\label{prop:sporadic-HS}
The sporadic simple group $HS$ satisfies the inductive Alperin--McKay--Navarro condition at every prime. The construction on its universal cover $2.HS$ preserves every actual central character and the corresponding ordinary and mixed block comparisons.
\end{proposition}

\begin{proof}
Let $S=HS$, $X=2.HS$, $Z(X)=\langle z\rangle\cong C_2$,
$A=HS.2$ and $Y=2.HS.2$. We use the actual-normalizer pairs in
\cite[Propositions 8.7--8.9, Lemma 8.10, Proposition 8.11 and
Theorem 8.12]{GMdraft}, together with the block and character data
in \cite{ModularAtlas,CTblLibJ4}.

At $p=2$ the full-defect block is unique and the stated prime-two
normalizer pair is blockwise. At $p=3$ the simple group has two
full-defect blocks and $X$ has one additional faithful full-defect
block. The cited pairs are specified on their actual Brauer
correspondents. At $p=5$ each central character has one full-defect
block, so the cited central-preserving pair is blockwise by
uniqueness. At $p=7,11$ the Sylow subgroup $P$ has prime order and
the actual normalizers in $X$ are respectively $7\rtimes 12$ and
$C_2\times(11\rtimes 5)$, with $C_X(P)=Z(X)\times P$. Each central fiber
therefore has one positive-defect block. The cyclic-Sylow pair is
blockwise. The index-two upgrade and central quotient transport apply
to these full-defect and cyclic cases.

For the proper two-block, $S$ has defect group $V_4$ and its covering
block in $X$ has defect group $Q_8$. The actual normalizers are
\(N_X(Q_8)=\operatorname{SL}_2(3)\times(5\rtimes 4),\;
 N_S(V_4)=A_4\times(5\rtimes 4).\)
The upper normalizer in $Y$ has order $960$, and the subgroup
$(5\rtimes 4)\times S_4$ of $A$ has order $480$ and normalizes the same
$V_4$. The index-two bound identifies it with $N_A(V_4)$. Let
$\theta_4$ be the unique degree-four character of $5\rtimes 4$. It is
rational and two-defect zero. If $\omega,\omega^2$ are the
nontrivial linear characters of $A_4/V_4$ and $\tau_3$ is the
degree-three character of $A_4$, the local height-zero set is
\(\theta_4\otimes\{1,\omega,\omega^2,\tau_3\}.\)
The upper $S_4$ exchanges $\omega,\omega^2$ and gives rational
extensions of the other two characters. An element of $\mathcal H_2$
acting by the $2^k$ power on odd roots also exchanges the $\omega$
pair exactly when $k$ is odd.

The global height-zero characters are $896_1,896_2,1408,3200$.
The degree-$896$ pair has values in $\mathbb Q(\sqrt{-11})$, is
exchanged by the outer involution, and is exchanged by the odd
$2$-Frobenius because $2$ is a quadratic nonresidue modulo $11$.
The other two characters are rational and have integer-valued
extensions to $A$. Pair the degree-$896$ characters with the
$\omega$ pair, and the other two with the $1,\tau_3$ labels. In the
$\omega$ pair and its global counterpart, an outer--Galois product
with outer exponent $a$ acts by the same transposition on both sides
exactly when $a+k$ is odd. In particular, an outer action and an odd
$2$-Frobenius action together return each label. The two singleton
labels have compatible rational extension torsors.
In the
$Q_8$ covering block, the additional faithful characters of degrees
$1792,2304,2304$ have positive height, so these four global
characters are exactly the inflated height-zero set. The odd-degree
characters $1,1,1,3$ of $\operatorname{SL}_2(3)$ likewise kill $z$.
Thus the local set and its upper extensions inflate from the
quotient. The unique proper global block and the root $\theta_4$
identify the actual Brauer pair. The index-two upgrade applies.

The unique proper five-block of $S$ is
\(\{175,825,1925_1,1925_2,3200\}.\)
Its characters are rational, outer-fixed, and have integer-valued
extensions to $A$. Let $D=C_5$ be the normal five-subgroup of the
first factor of the actual maximal subgroup $(5\rtimes 4)\times A_5$.
It is not normal in $S$, so this subgroup is $N_S(D)$. The subgroup
$(5\rtimes 4)\times S_5$ of $A$ normalizes $D$ and has twice the order.
Therefore it is $N_A(D)$. The local root is the rational degree-five
Steinberg character of $A_5$. Multiplying its rational upper extension
by $\operatorname{Irr}(5\rtimes 4)$ gives the five local characters.
Their values lie in $\mathbb Q(i)$, which is fixed by
$\mathcal H_5$. Their upper extensions have the same fixedness.
Thus any pairing with the five global characters gives a compatible
joint pair. The inverse image of the local group in $X$ is
$(5\rtimes 4)\times2.A_5$, and its degree-five defect-zero root kills
$z$. There is no faithful defect-zero root in the second factor.
Consequently the proper block is obtained by inflation, while the
faithful positive-defect case is already in the full-defect block.

The nonfaithful proper three-block has global degrees
$231,825,1056$. All three characters are rational, outer-fixed and
have integer-valued upper extensions. Its actual normalizers are
\(N_S(D)=S_3\times S_5,\;
 N_A(D)=S_3\times S_5\times C_2,\)
where $D=C_3$ lies in the $S_3$ factor. The unique
three-defect-zero character $\theta_6$ of $S_5$ has degree six and
is rational. Thus the local characters are
$\theta_6\otimes\operatorname{Irr}(S_3)$, of degrees $6,6,12$, and
they and their upper extensions are rational. Pair the three global
characters with these local characters in a fixed order and use the
index-two upgrade on the actual Brauer pair.

Lemma~\ref{lem:sporadic-HS-faithful-three} gives the faithful proper three-block comparison and its actual extension. This finishes the central-fibre cases.

Together
with the preceding cases, this gives the $HS$ and $2.HS$
constructions by Proposition~\ref{prop:index-two-block-upgrade} and the block-butterfly transport of \cite[Lemma 1.10]{ChenReduction}.
\end{proof}

\begin{lemma}\label{lem:sporadic-M22-three-local-model}
Let $S=M_{22}$, let $Q=C_3$ be the subgroup underlying the two proper three-blocks of $6.M_{22}$, and let $D$ be its full central-three preimage. The actual lower and upper normalizers have the Fong model described below. On each central two-line $\nu_2$, its nine height-zero characters are indexed by $(\nu_3,\tau)\in\Irr(Z_3)\times\Irr(S_3)$. The joint outer and $\mathcal H_3$ action changes only $\nu_3$, retaining $\tau$.
\end{lemma}
\begin{proof}
For the corresponding subgroup $Q=C_3$ of $S$, the actual
normalizers are
\(N_S(Q)=(A_4\times C_3)\rtimes2,\;
 N_{S.2}(Q)=S_4\times S_3,\)
where the lower group is the same-sign index-two subgroup. The
centralizers are $C_3\times A_4$ and $C_3\times S_4$,
respectively. The inverse image of the lower normalizer in
$2.M_{22}$ is $C_2\times N_S(Q)$. The upper inverse image also
splits, as follows.

Use the actual embedding $2.M_{22}.2\leq2.HS.2$ and the central
extension relations obtained in the $HS$ construction. For odd
involution lifts $a,b$ in the two factors and the outer lift $t$,
\(a^2=b^2=z,\; ab=ba,\; t^2=1,\;
 tat^{-1}=az,\; tbt^{-1}=bz.\)
The local upper group projects to $S_3\times S_4$, a nontrivial
outer central kernel in this projection would give centralizer
$C_3\times A_4\times C_2$ instead of the actual
$C_3\times S_4$. Its intersection with the base is the same-sign
subgroup. The two odd involutions in the upper group may therefore
be lifted as $at,bt$, and
\((at)^2=(bt)^2=1,\; (at)(bt)=(bt)(at).\)
The first centralizes $A_4$ and inverts $Q$. The second induces the
usual $S_4$ action on $A_4$ and centralizes $Q$. Consequently
\(N_{2.M_{22}.2}(Q)\cong C_2\times S_3\times S_4,\)
with lower intersection $C_2\times N_S(Q)$. The relevant global
characters of degrees $21,210,231$ in $S$ and $120,210,330$ in the
faithful central line of $2.M_{22}$ have integer-valued actual upper
extensions. Their outer and $\mathcal H_3$ actions and their
extension torsors are therefore pointwise trivial.

In $3.M_{22}$ let $D$ be the full three-preimage of $Q$. Then
$D\cong C_3^2$ contains the centre $Z_3$, and the actual normalizer
and its upper group have orders
\(N=3.(A_4\times3)\rtimes2,\; |N|=216,\; |\widehat N|=432.\)
The normal subgroup $V\cong V_4$ comes from the Klein subgroup of
$A_4$ and is centralized by $D$. Its three nontrivial linear
characters form one $N$-orbit. Choose one, $\lambda$, and write
$I=N_\lambda$, $\widehat I=\widehat N_\lambda$. Both stabilizers
have index three. The central three-extension splits on two-subgroups,
so a Sylow two-complement of $\widehat I$ is $D_8\times C_2$. The
invariant character $\lambda$ kills the commutator of this complement
and extends to a rational linear character, making $D$ act trivially
gives a rational extension $\widehat\lambda$ to $\widehat I$.

The quotient $\widehat I/V$ has the form
$D\rtimes(C_2\times C_2)$. A lower involution fixes $Z_3$ and
inverts $D/Z_3$, and an upper involution inverts $Z_3$. The
two-group action on $D\cong\mathbb F_3^2$ is completely reducible.
Choosing common eigenlines while keeping $Z_3$ as the first line,
and multiplying the upper involution by the lower one if necessary,
gives independent coordinate reflections. Hence
\(I/V\cong C_3\times S_3,\;
 \widehat I/V\cong S_3\times S_3.\)
Multiplication by the same rational $\widehat\lambda$ followed by
induction from $I$ and $\widehat I$ gives the local Fong model.
The nine lower characters are indexed by
$\nu_3\in\operatorname{Irr}(Z_3)$ and the three characters of $S_3$.
Writing $\tau\in\{1,\operatorname{sgn},\operatorname{std}\}$ for
the latter, these characters have the form
\(\Psi_{\nu_3,\tau}=
 \operatorname{Ind}_{I}^{N}
 \bigl(\widehat\lambda|_I\cdot(\nu_3\otimes\tau)\bigr),
 \;
 \Psi_{\nu_3,\tau}(1)=3\tau(1).\)
In particular the three local degrees on every central line are
$3,3,6$. The index-three induction is part of the identification
with the actual block over the chosen $V$-character orbit.
The $\mathcal H_3$ action changes only $\nu_3$, and the outer
involution inverts $\nu_3$ while retaining the $S_3$ label. On the
trivial central line the three characters have rational upper
extensions. On a nontrivial line ordinary inertia is the base group,
and an outer--Galois return preserves the three labels. Rationality
of $\widehat\lambda$ keeps these actions through induction.

For $6.M_{22}$, the lower normalizer is
$C_2\times3.(A_4\times3)\rtimes2$. The actual upper group maps to both the
split $C_2\times S_3\times S_4$ above and $\widehat N$. Their central
kernels have coprime orders and the cover is their fiber product.
Thus the local upper group is $C_2\times\widehat N$. Tensoring the
Fong model by either central character $\nu_2$ of $C_2$ gives the
two required blocks, with the same rational extensions and mixed
action.
\end{proof}

\begin{proposition}\label{prop:sporadic-M22}
The sporadic simple group $M_{22}$ satisfies the inductive Alperin--McKay--Navarro condition at every prime. The construction on its universal cover $12.M_{22}$ preserves every actual central character and the corresponding ordinary and mixed block comparisons.
\end{proposition}

\begin{proof}
Let $S=M_{22}$ and let $X=12.M_{22}$ be its universal cover, with
$Z=Z(X)\cong C_{12}$. The block data are those of \cite{ModularAtlas,CTblLibJ4}.
We use \cite[Proposition 2.1]{RuhstorferSchaefferFryTwo} at the prime two and the actual-normalizer constructions
of \cite[Propositions 8.7, 8.13 and 8.14]{GMdraft}. The central
quotient transport applies the resulting correspondences to every
central quotient of $X$.

At $p=2$ the three full-defect blocks of $X$ are indexed by the
three characters of the central $C_3$. The prime-two correspondence
preserves these lines and is blockwise by uniqueness. The other two
positive-defect blocks arise from defect-zero blocks of $3.M_{22}$.
Their defect group is the central $C_4$, so they use the identity
correspondence. At $p=5,7,11$ the Sylow subgroup $P$ has order $p$.
The actual normalizers in $X$ are respectively
\(3\times\operatorname{Isoclinic}(2\times(5\rtimes 8)),\;
 Z\times(7\rtimes 3),\; Z\times(11\rtimes 5),\)
and $C_X(P)=Z\times P$ in each case. Thus each central character
determines a unique positive-defect block, and the stated
central-preserving cyclic-Sylow pair is blockwise. The index-two
upgrade and central quotient transport apply.

At $p=3$ the four full-defect blocks are indexed by the characters
of the central $C_4$. The cited normalizer constructions treat the
trivial, order-four and order-two central characters on $4.M_{22}$,
inflation to $X$ and uniqueness on each central line make these
pairs blockwise. The remaining defect-one blocks have central defect
group $C_3$ and use the identity correspondence. There are two
further blocks with defect group $C_3^2$, each containing nine
height-zero characters. Both kill the unique order-two subgroup of
the central $C_4$, so we work on $6.M_{22}$. On the three central
$C_3$ lines their respective degree labels are
$B_+$ has degrees $21,210,231$, while $B_-$ has degrees $120,210,330$.
The two degree-$210$ labels belong to different blocks and remain
distinguished by their source rows.

Apply Lemma~\ref{lem:sporadic-M22-three-local-model} and retain its local notation $V$, $\nu_2$, $\nu_3$ and $\Psi_{\nu_3,\tau}$.

Globally, the projective source rows for the degree triples of
$B_+$ and $B_-$ are integer-valued. The central lift adds the
$\zeta_3$ values. The actual outer action sends a character to the
same degree label on the inverse central three-line. Consequently,
on either $\nu_2$ fiber, the global joint nine-point action agrees
with the local Fong model, namely $\mathcal H_3$ changes $\nu_3$, the outer
involution inverts it, and the three degree labels are retained.
The characters on $\nu_3=1$ have the integer-valued upper
extensions specified above. For each actual Brauer pair, match the
three degree labels with the three $S_3$ labels and transport the
matching along the ordinary--Galois orbit of $\nu_3$. The
nontrivial $V$-character orbit identifies the local block, and its
uniqueness on each $\nu_2$ line together with Brauer correspondence
matches it with $B_+$ or $B_-$. For example, on the two respective
$\nu_2$ lines one may make the assignments
\[
 \begin{array}{lll}
  \chi_{21,\nu_3}\leftrightarrow\Psi_{\nu_3,1},&
  \chi_{210,\nu_3}^{+}\leftrightarrow\Psi_{\nu_3,\mathrm{sgn}},&
  \chi_{231,\nu_3}\leftrightarrow\Psi_{\nu_3,\mathrm{std}},\\
  \chi_{120,\nu_3}\leftrightarrow\Psi_{\nu_3,1},&
  \chi_{210,\nu_3}^{-}\leftrightarrow\Psi_{\nu_3,\mathrm{sgn}},&
  \chi_{330,\nu_3}\leftrightarrow\Psi_{\nu_3,\mathrm{std}}.
 \end{array}
\]
The superscripts distinguish the two different degree-$210$ source
rows, and the corresponding local characters lie on different
$\nu_2$ lines. If $\sigma(\zeta_3)=\zeta_3^{(-1)^e}$, a product of
the outer involution to the power $a$ with $\sigma$ changes
$\nu_3$ to $\nu_3^{(-1)^{a+e}}$ on both sides, while retaining
the displayed label. Thus a simultaneous outer--Galois return is
included when $a+e$ is even. The common Fong construction gives
the full $\geq_c$ pair. The index-two upgrade and the butterfly
transport supply the intermediate block conditions. Finally inflate
the two blocks from $6.M_{22}$ to $X$, and use the common central
quotient construction for all central quotients. This gives the
stated $M_{22}$ covering-group constructions by Proposition~\ref{prop:index-two-block-upgrade} and the block-butterfly transport of \cite[Lemma 1.10]{ChenReduction}.
\end{proof}

\begin{lemma}\label{lem:sporadic-Suz-three-A6-root}
Let $S=Suz$, $A=Suz.2$ and $X=6.Suz$. For the proper three-block whose local root is the degree-nine Steinberg character of $A_6$, the six height-zero labels have matching joint outer--$\mathcal H_3$ actions and upper extension torsors. The triple-cover root correspondence retains the central three-character and the actual local defect group.
\end{lemma}
\begin{proof}
At $p=3$ the height-zero characters of one proper block in the
triple cover are inflated from $S$ and have degrees
\(15795,88452,93555,93555,243243,248832.\)
The other characters of this block have positive height. The actual
lower and upper normalizers for the corresponding subgroup
$Q=C_3^2$ in $S$ are
\(N=(3^2\rtimes 4\times A_6).2,\;
 K=(3^2\rtimes 8\times A_6).2.\)
These are actual normalizers. Each is the relevant maximal subgroup
containing $Q$ normally, and $Q$ is not normal in the simple group.
The nonprincipal block of $N$ induces to the specified global block.

In the ordinary table of $S$, the two degree-$93555$ characters
have values in $\mathbb Q(\sqrt{13})$. The other four are
integer-valued. Since $3$ is a quadratic residue modulo $13$,
$\mathcal H_3$ fixes all six. The actual upper table contains their
induced degree-$187110$ character, so the outer involution exchanges
the degree-$93555$ pair. The other four have integer-valued upper
extensions.

The degree-nine Steinberg character $\theta$ of $A_6$ is the local
three-defect-zero root. The actual group $N$ maps onto
$F=3^2\rtimes Q_8$ with kernel $A_6$, and $K$ maps onto $3^2\rtimes Q_8.2$
with the same kernel. An integer-valued degree-nine extension of
$\theta$ to $K$ identifies the characters over the root with the
characters of these quotients. The six characters of $F$ have
degrees $1,1,1,1,2,8$. The degree-eight character is induced from
the regular $Q_8$-orbit on the nontrivial linear characters of
$3^2$. The first five characters are inflated from $Q_8$. The last
has degree eight because its inducing weight has trivial stabilizer
in $Q_8$. Multiplication by the degree-nine extension of $\theta$
therefore gives local degrees $9,9,9,9,18,72$. All six are rational.
The upper table shows that the outer
involution exchanges two of the four linear labels and fixes the
other four labels. More precisely, the relevant upper rows have
degrees
\(9,9,9,9,18,18,18,72,72.\)
One degree-$18$ row restricts to the sum of the two exchanged
degree-$9$ parents. The other two restrict to the same fixed
degree-$18$ parent. The four upper degree-nine rows and two upper
degree-$72$ rows are integer-valued. The two extensions of the fixed
degree-$18$ parent have values in $\mathbb Q(\sqrt{-2})$, with
\(\sqrt{-2}=\zeta_8+\zeta_8^3.\)
Since $\zeta_8\mapsto\zeta_8^3$ fixes this sum, their extension torsor
is also fixed by $\mathcal H_3$. Pair the global outer-exchanged
degree-$93555$ pair with the local exchanged pair and match the four
fixed points. This gives the same joint action and extension torsors
on the actual Brauer pair. The stated comparison and the index-two
upgrade give the block relation.

In the triple cover the local defect group is extraspecial of order
$3^3$, with commutator equal to the central $C_3$. For a
height-zero character in the root correspondence, the quotient-model
factor has degree prime to $3$. Its irreducible constituents on the
normal three-subgroup are therefore linear. Clifford theory expresses
the degree of the factor as the constituent degree times its orbit
size and a multiplicity, while nonlinear irreducible characters of
the extraspecial subgroup have degree three. Every such linear
constituent kills the commutator, so the entire restriction kills it.
The six local height-zero characters consequently kill the central
$C_3$, as do the six global characters above. The same pair inflates
to the triple and sixfold covers. The central two-line for this block
is trivial.
\end{proof}

\begin{lemma}\label{lem:sporadic-Suz-three-unitary-root}
Let $S=Suz$ and $X=6.Suz$. For the other proper three-block, the global degree labels $18954,189540,208494$ on each central three-line match the local labels $729,729,1458$. The actual involution and extension calculations distinguish the two degree-$729$ labels and preserve the joint outer--$\mathcal H_3$ action and mixed returns.
\end{lemma}
\begin{proof}
The other proper three-block has nine height-zero characters, one of
each degree $18954,189540,208494$ on every central $C_3$ line. In
the simple quotient the actual local normalizer is
\(N=3_2.U_4(3).2'_3,\)
with upper normalizer $K=3_2.U_4(3).(2^2)_{133}$. In $3.Suz$ the
inverse image is $N_3=3^2.U_4(3).2'_3$. Its target block is the
central-three covering of the nonprincipal block of $N$. Brauer
correspondence and induction commute with this central quotient.
The nonprincipal block of $N$ has character degrees $729,729,1458$.
On each central line of $N_3$ the corresponding three characters
have the same degrees. The projective source rows for the faithful
central lines are the degree-$729$ row and its quotient-sign twist,
together with the degree-$1458$ row. These source rows are
integer-valued before adding the central $\zeta_3$ factor, so
$\mathcal H_3$ changes the central line and preserves the three
labels. We write them as $\psi_{729,+,\nu}$,
$\psi_{729,-,\nu}$ and $\psi_{1458,\nu}$, where
$\nu\in\operatorname{Irr}(C_3)$ is the central character.

To distinguish the two degree-$729$ labels under mixed returns,
take the unique involution class in the nonidentity coset of
$3_2.U_4(3)$ in $N$. A lift through the central three-kernel has a
unique involution above each element. The two degree-$729$ characters
take values $-9$ and $+9$ on this class, and the actual outer
normalizer preserves it. Every Galois automorphism fixes these two
integer values, so a mixed return cannot interchange the labels. The
signs may be chosen so that the values of $\psi_{729,\pm,\nu}$ on
the involution lift are $\pm9$. This convention also identifies the
same label after the central line changes. The degree-$1458$ label is
unique on each central line.

On the trivial central line, the two degree-$729$ parents come from
the Steinberg character of $U_4(3)$ and have integer-valued upper
extensions. For the degree-$1458$ parent, take the other index-two
subgroup $L=3_2.U_4(3).2_3$ of $K$, which centralizes the central
three-subgroup. Its relevant degree-$729$ projective row is integral
before central expansion. The actual upper action pairs opposite
central-three lines with the same sign, inducing either of the two
extensions to $K$ gives a degree-$1458$ extension. On $L$ it is a
sum of conjugates and outside $L$ it vanishes. Explicitly, if $u$ is
an element of $K\setminus L$ and $\phi$ is one of the degree-$729$
extensions, the table action gives $\phi^u=\overline\phi$, whence
\((\operatorname{Ind}_L^K\phi)(x)=
 \begin{cases}
  \phi(x)+\overline{\phi(x)},&x\in L,\\
  0,&x\notin L.
 \end{cases}\)
The projective source row is integral and only the central third
roots are added, so the displayed sum is rational. The same holds
for the other sign extension. The global characters of degrees
$18954,189540,208494$ on the trivial line have integer-valued upper
extensions. Match these degrees in order with the two signed
$729$ labels and the $1458$ label, and transport along the central
line orbit. When $\sigma(\zeta_3)=\zeta_3^{(-1)^e}$ and the outer
exponent is $a$, both sides send $\nu$ to $\nu^{(-1)^{a+e}}$. The
involution traces keep both signed labels fixed under the resulting
mixed returns. The resulting pair on the actual Brauer correspondent
has matching extension torsors, and the index-two upgrade gives its
block relation. In $6.Suz$ this block kills the central $C_2$ and
inflates from $3.Suz$.
\end{proof}

\begin{lemma}\label{lem:sporadic-Suz-proper-two}
Let $S=Suz$ and $X=6.Suz$. The proper two-block has defect group $D_8$ in $S$ and inverse-image defect group $SD_{16}$ in $2.Suz$. The degree-eight root of $3^2\rtimes Q_8$ and its actual upper extensions give the corresponding joint outer--$\mathcal H_2$ pairing on the height-zero sets.
\end{lemma}
\begin{proof}
For the proper two-block, the defect group in $S$ is $D\cong D_8$.
Its inverse image in $2.Suz$ is $\widehat D\cong SD_{16}$
\cite[Proposition 9.1, Case 4]{AnControlledTwo}. The
unique quaternion subgroup $Q\cong Q_8$ of $\widehat D$ is
characteristic. If $V$ is its image in $S$, then
\(N_S(D)\leq N_S(V)=(A_4\times L_3(4))\rtimes2_1,\)
and the analogous upper containment lies in
$(A_4\times L_3(4)\rtimes2_3)\rtimes2$. The lower group is a fiber product of
$S_4$ and $L_3(4).2_1$ over a common $C_2$ quotient. The upper group
uses $L_3(4).2^2$. Choose $D$ as the group generated by $V$ and a
lift of an odd involution of $S_4$ together with the unitary
graph-field involution $t$ in the second factor. The fixed subgroup
of $t$ in $L_3(4)$ is
$F\cong PSU_3(2)\cong3^2\rtimes Q_8$, and its fixed subgroup in
$L_3(4).2_3$ is $\widehat F\cong3^2\rtimes Q_8.2$. The $S_4$ projection
of a normalizer element lies in $N_{S_4}(D_8)=D_8$. After multiplying
by an element of $D$, the remaining element has trivial $S_4$
projection and must centralize $t$. Conversely, an element of the
kernel that centralizes $t$ normalizes the chosen $D$. The projection
of $D$ to $S_4$ is injective, so $D$ intersects either kernel
trivially. These centralizing kernels also commute with $D$. Thus the
actual normalizers are direct products, namely
\(N_S(D)=D_8\times F,\; N_A(D)=D_8\times\widehat F.\)

The group $F$ has one degree-eight character $\theta$, induced from
the regular $Q_8$-orbit of nontrivial linear characters of $3^2$.
It has two-defect zero. Its two extensions to $\widehat F$ are
rational. The stabilizer of a nontrivial weight is $C_2$, and
inversion of the weight is realized by the central element $-I$,
which preserves both sign extensions. Concretely, each extension is
induced from the extension of the chosen weight by one of the two
linear characters of its $C_2$ stabilizer. Both have degree eight,
and conjugating the weight to its inverse by $-I$ leaves the chosen
stabilizer character unchanged. Hence complex conjugation fixes each
induced extension. The local block is the tensor
product of the principal $D_8$ block with the defect-zero block of
$\theta$. Its four height-zero characters are $\lambda\otimes\theta$
for $\lambda\in\operatorname{Lin}(D_8)$, with rational actual upper
extensions. Brauer correspondence identifies it with the unique
global block of defect three. Its height-zero degrees are
$66560,146432,168960,248832$. Their actual upper extensions are
integer-valued. Pair the four fixed points and apply the index-two
upgrade.

The actual two-cover normalizer $2.(D_8\times3^2\rtimes Q_8)$ has order
$1152$, and its corresponding defect group has order $16$. Its
height-zero characters have two-part $2^3$, since the two-part of
$1152$ is $2^7$ and the defect group has order $2^4$. The four
degree-eight rows, numbered $6,12,18,24$ in the local table, all take
the value $+8$ at the central
involution. The faithful rows have degrees $4$ or $16$ and do not
contribute. Thus the local height-zero set kills the central
involution, as does the global set, and the same pair inflates to
the two- and sixfold covers. Nontrivial central-three lines have no
additional proper two-blocks. Their full-defect blocks use \cite[Proposition 2.1]{RuhstorferSchaefferFryTwo}.
\end{proof}

\begin{lemma}\label{lem:sporadic-Suz-five-B}
Let $S=Suz$, $X=6.Suz$ and let $Q=C_5$ be of type $5B$. The actual lower and upper normalizer roots give the same outer--$\mathcal H_5$ actions and extension torsors as the corresponding global blocks. Their double- and triple-cover constructions preserve the actual central characters and simultaneous mixed returns.
\end{lemma}
\begin{proof}
For the proper five-blocks, first take a defect group $Q=C_5$ of
type $5B$. The actual lower and upper normalizers
\cite[Section 6.7]{HimstedtSuz} are
\(N=(A_5\times D_{10}).2,\; K=N\times C_2.\)
The lower group is the fiber product of $S_5$ and $5\rtimes 4$ over a
common quotient $C_2$. The unique five-defect-zero character
$\theta$ of $A_5$ is its degree-five Steinberg character and extends
rationally to $S_5$. Multiplying that extension by
$\operatorname{Irr}(5\rtimes 4)$ gives the five local characters. The
four linear characters have values in $\mathbb Q(i)$, fixed by
$\mathcal H_5$. If $q$ generates the complement $C_4$, they are
given by $\eta_j(q)=i^j$ for $0\leq j<4$, and $5^k\equiv1\pmod4$.
The remaining character is induced from a nontrivial linear
character of the normal $C_5$ and has degree four. It is
integer-valued. Both actual upper extensions are obtained by choosing
the value $\pm1$ on the outer factor and remain $\mathcal H_5$-fixed.
The corresponding global block has degrees
\(5940,40040,66560,168960,189540,\)
and all five characters have integer-valued upper extensions. Match
the five fixed points and their extension torsors inside the actual
Brauer pair. The index-two upgrade gives the block relation.

The inverse image of $J_2.2$ in $3.Suz$ is $C_3\times J_2.2$. The
outer involution inverts the central $C_3$ and centralizes $J_2.2$.
For $Z_3=C_3$ this gives the local groups $N_3=Z_3\times N$ and
$K_3=N\times S_3$. Their five characters over a central line
$\nu\in\operatorname{Irr}(Z_3)$ are
\(\nu\otimes\widehat\theta\otimes\eta,
 \;\eta\in\operatorname{Irr}(5\rtimes 4).\)
If $\sigma\in\mathcal H_5$ acts on $5'$-roots by the $5^k$ power,
it sends $\nu$ to $\nu^{5^k}$ and preserves $\eta$. The outer
involution inverts $\nu$ and also preserves $\eta$. On each
nontrivial central line the corresponding global degrees are
\(1365,4290,60060,135135,189540.\)
Their projective source values on class $5B$ are $5,5,-5,-5,5$,
and their values on $5A$ are zero. The other pair of proper blocks
on these central lines has values $\pm15$ on $5A$ and vanishes on
$5B$. The vanishing on five-singular classes outside the defect
group type therefore identifies the displayed block with the $5B$
correspondent. The
degrees within a central line are distinct, so outer and Galois
actions preserve the five labels while changing the central line.
Pair the five labels with the five local $\eta$ labels and transport
along the central-line orbit. Explicitly, the combined action of the
outer involution to exponent $a$ and $\sigma$ sends $\nu$ to
\(\nu^{(-1)^{a+k}},\)
because $5\equiv-1\pmod3$, and leaves the chosen $\eta$ label
unchanged. Thus the two actions have the same return on every
nontrivial central line. Its ordinary inertia is the lower group.
In the double
cover, the faithful characters of $2.A_5$ have degrees $2,2,4,6$,
none is a five-defect-zero root. Thus these three blocks kill the
central $C_2$ and inflate to the relevant double and sixfold covers.
\end{proof}

\begin{lemma}\label{lem:sporadic-Suz-five-A-simple}
Let $S=Suz$ and let $Q=C_5$ be of type $5A$. In the actual normalizer $(D_{10}\times A_6).2$, the orbit of the degree-five roots and the degree-ten root give the corresponding local height-zero labels. Their fixed-label extensions, including the degree-$40$ character, match the global joint outer--$\mathcal H_5$ action.
\end{lemma}
\begin{proof}
For a defect group of type $5A$, the actual lower normalizer is
$N=(D_{10}\times A_6).2$. Put $F_{20}=5\rtimes 4$. The group $N$ is the
fiber product of $F_{20}$ and $M_{10}=A_6.2_3$ over their common
$C_2$ quotient. The actual upper normalizer $K$ is the corresponding
fiber product of $F_{20}$ and $A_6.2^2$. The five-defect-zero
characters of $A_6$ consist of two degree-five characters and one
degree-ten character. The two degree-five roots are exchanged in
$M_{10}$. The two extensions of the degree-ten root to $M_{10}$
have outer values $\pm\sqrt{-2}$.

For the orbit of the degree-five roots, the inertia group in $N$ is
$D_{10}\times A_6$. Induction gives four local characters, namely two
rational fixed labels arising from the linear characters of
$D_{10}$, and a pair arising from its degree-two characters with
values in $\mathbb Q(\sqrt5)$. The corresponding global block has
degrees $780,15795,15015,15015$, with the same Galois action.
If $\sigma(\sqrt5)=(-1)^e\sqrt5$ and the outer exponent is $a$, the
combined action on this two-point orbit is the transposition to the
power $a+e$. The two linear labels are fixed throughout. This is the
joint action used when matching the two global and local pairs.
The two fixed global characters have integer-valued upper extensions.
The degree-$15015$ pair is exchanged by the outer involution. A
degree-five root has inertia in $K$ projecting to
$S_6=A_6.2_1$, on which it has an integer-valued extension. The two
linear characters of $D_{10}$ extend to $F_{20}$ with values in
$\mathbb Q(i)$, and induction from the common inertia group gives
the actual local extensions, all fixed by $\mathcal H_5$. The two
degree-two labels are exchanged by the outer involution and by the
quadratic action on fifth roots. Thus the fixed-point torsors and the
moving pair agree with the global block.

For the degree-ten root choose an extension $\widehat\theta_{10}$
to $M_{10}$ and let $\delta$ be the quadratic linear character of
$F_{20}$. If $\sigma\in\mathcal H_5$ has $5'$-root exponent $5^k$,
then $\widehat\theta_{10}^{\,\sigma}=
\widehat\theta_{10}\delta^k$, since
$\sigma(\sqrt{-2})=(-1)^k\sqrt{-2}$. The five local characters are
$\widehat\theta_{10}\eta$ for $\eta\in\operatorname{Irr}(F_{20})$.
The four linear $\eta$ are individually $\mathcal H_5$-fixed and
form two pairs under multiplication by $\delta$. The degree-four
character is fixed by $\delta$. The global block consists of two
degree-$5005$ characters over $\mathbb Q(\sqrt{-3})$, two
degree-$93555$ characters over $\mathbb Q(\sqrt{13})$, and one
degree-$197120$ character. Both quadratic fields are exchanged by
odd $k$, namely $5\equiv-1\pmod3$, and $5$ is a quadratic nonresidue modulo
$13$. Consequently the two global pairs have the same lower action
as the two pairs of linear $F_{20}$ labels, while the remaining
global and local labels are fixed.

For the actual extension of the local degree-$40$ character, let
$P=A_6.2_2\cong PGL_2(9)$. The degree-ten root has extensions
$\varphi_\pm$ to $P$ with values in $\mathbb Q(\sqrt2)$. The
$M_{10}$ direction exchanges them. If $\lambda$ is a nontrivial
linear character of $Q$, the two upper extensions are
\(\Psi_\pm=\operatorname{Ind}_{Q\times P}^{K}
               (\lambda\otimes\varphi_\pm).\)
Write $\sigma(\sqrt5)=(-1)^e\sqrt5$. Restoring
$\lambda^\sigma$ by a power of the order-four element of $F_{20}$
contributes the sign $e$, while the action on $\sqrt2$ contributes
$k$. In detail, if $\lambda^\sigma=\lambda^r$, choose $j$ with
$2^j\equiv r\pmod5$. The element $2$ is a quadratic nonresidue
modulo $5$, so $j\equiv e\pmod2$. Transport by its $j$th power
restores $\lambda$ and interchanges $\varphi_\pm$ precisely when
$j$ is odd. Galois acting on their $\sqrt2$ values contributes the
additional parity $k$. Hence the two extensions are interchanged by the sign
$(-1)^{e+k}$. The global degree-$197120$ character has upper values
$\pm\sqrt{10}$, with the same action. The four other local labels
form two outer-moving pairs, with $\sigma$ shifting each pair by
$k$, pair them with the two global degree pairs. This matches both
the joint action and the actual extension torsor of the fixed point.
\end{proof}

\begin{lemma}\label{lem:sporadic-Suz-five-A-double}
For the type-$5A$ blocks of $2.Suz$, use the roots and notation of Lemma~\ref{lem:sporadic-Suz-five-A-simple}. The faithful local model is the indicated fibre product of $5\rtimes 8$ and $M_{10}$. Its actual outer action, degree-ten extensions and degree-five-root induction match the global faithful central-two-line action and mixed returns.
\end{lemma}
\begin{proof}
For the faithful central two-line, the double-cover normalizer is
the fiber product of $5\rtimes 8$ and $M_{10}$. Write
\(5\rtimes 8=\langle a,q\mid a^5=q^8=1,\;qaq^{-1}=a^2\rangle,
 \; z=q^4.\)
On the degree-ten root the four faithful linear labels satisfy
$\lambda_j(q)=\zeta_8^j$ for odd $j$. Both
$\widehat\theta_{10}$ and $\lambda_j$ acquire $\delta^k$ under
$\sigma\in\mathcal H_5$. Indeed $5^k j\equiv j+4k\pmod8$ for odd
$j$. Since $\delta^2=1$,
\((\widehat\theta_{10}\lambda_j)^\sigma
  =(\widehat\theta_{10}\delta^k)(\lambda_j\delta^k)
  =\widehat\theta_{10}\lambda_j.\)
The remaining faithful degree-four label is induced from a linear
character of $\langle a,z\rangle$ taking $a$ to $\zeta_5$ and $z$
to $-1$. It is integer-valued and fixed by $\delta$, since the
restriction of $\delta$ to this subgroup is trivial.
These five fixed points match the faithful global block of degrees
\(220,20020,80080,137280,197120,\)
whose source rows are integer-valued.

To determine the actual outer action on this fiber, let $t$ be an
outer representative centralizing $a$ and mapping to the
$PGL_2(9)$ direction. Modulo the normal $A_6$ factor, write
$tqt^{-1}=q^{1+4d}$ with $d\in\{0,1\}$. The ordinary
outer-equivariant cyclic-block correspondence gives the same number
of outer-fixed characters in the actual global and local blocks
\cite[Theorems 1.1 and 6.8]{KoshitaniSpathCyclicDefect}. The five
global degrees above are distinct and outer-fixed. If $d=0$, the
outer action would exchange the four local degree-ten labels in two
pairs, leaving at most one fixed point. Hence $d=1$, so
\(tqt^{-1}=q^5\;\text{modulo }A_6.\)
The cited ordinary outer-equivariance therefore fixes the central commutator. The Galois
comparison is obtained from the extensions below.

The degree-ten root has two extensions on the preimage of
$Q\times PGL_2(9)$, obtained from $\varphi_\pm$ by the scalar
required by $t^2\in\langle z\rangle$. They are exchanged by
$\mathcal H_5$ exactly when $k$ is odd. The $q$-direction exchanges
the uncorrected extensions, while the relation $qtq^{-1}=zt$ gives
another sign on the faithful line. These signs cancel. Thus the
four degree-ten local points are outer-fixed and their upper
extension torsors are exchanged exactly by $k$. The degree-$40$
extensions induced from a nontrivial $Q$-character have the same
$k$ action. The restoring power of $q$ now fixes the corrected
root extensions. The actual global extensions of all five listed
degrees have outer values in $\mathbb Q(\sqrt{-2})$, and their
torsors likewise change by $(-1)^k$. Pair the five fixed points with
their matching torsors.

The other faithful two-line block comes from the orbit of the
degree-five roots. Its lower inertia group is
$\operatorname{Dic}_5\times A_6$, with
$\operatorname{Dic}_5=\langle a,q^2\rangle$ and centre
$z=(q^2)^2$. The faithful characters of this factor give two fixed
linear labels and a degree-two pair exchanged by the action on
$\mathbb Q(\sqrt5)$. Their induced characters match the global
block of degrees $20020,80080,60060,60060$. For the actual upper
extensions, write $r=q^2$ and $u=qt$ in the inertia quotient.
For some $\epsilon\in\{0,1\}$,
\(r^4=1,\; ur=ru,\; u^2=r^{3+2\epsilon},\; z=r^2.\)
Since $3+2\epsilon$ is odd, $u^2$ generates $\langle r\rangle$.
Thus $u$ generates the entire quotient, which is cyclic of order
eight, and $u^4=r^2=z$. The rational
$S_6$ extension of the degree-five root, multiplied by its faithful
linear characters and induced, gives the upper extensions of the
two fixed local points. Their eighth-root values change by $k$ under
$\mathcal H_5$. The global fixed characters have upper values in
$\mathbb Q(\sqrt{-2})$, with the same torsor action. The remaining
global and local pairs are exchanged by the outer involution and by
the quadratic action on $\sqrt5$.
\end{proof}

\begin{lemma}\label{lem:sporadic-Suz-five-A-central-lines}
For the type-$5A$ blocks of $6.Suz$, retain the local models of Lemmas~\ref{lem:sporadic-Suz-five-A-simple} and~\ref{lem:sporadic-Suz-five-A-double}. Their actual triple-cover and six-cover fibre products give compatible height-zero pairings on every nontrivial central three-line and faithful central six-line, with the same outer--$\mathcal H_5$ returns and ordinary block relations.
\end{lemma}
\begin{proof}
It remains to include the nontrivial central three-lines. The actual
upper normalizer in $3.Suz.2$ is the fiber product of $F_{20}$ and
$3.A_6.2^2$ over $C_2$. Its lower group is the corresponding fiber
product of $F_{20}$ and $3.A_6.2_3$. On each nontrivial central
three-line $\nu$, the unique five-defect-zero root of $3.A_6$ has
degree $15$. Its two extensions to $3.A_6.2_3$ may be labelled
$\theta_{\nu,+},\theta_{\nu,-}$ so that
\(\theta_{\nu,\pm}^{\,\sigma}
   =\theta_{\nu^{(-1)^k},\pm}.\)
The relevant projective source row is integral before the central
$\zeta_3$ expansion. The actual upper table pairs opposite central
lines with the same sign, so the outer involution also inverts $\nu$
without changing the $\pm$ label. Multiplication by
$\operatorname{Irr}(F_{20})$ gives five local points per line, and
all five $F_{20}$ labels are fixed by $\mathcal H_5$. The global
blocks on the two nontrivial three-lines have distinct degree labels
\(2145,6720,160380,180180,331695.\)
Their source values distinguish the $5A$ defect class from the
$5B$ case above. Outer and Galois actions change only $\nu$, so a
fixed matching of the five labels, transported along the central
line orbit, includes every mixed return. These two blocks kill the
central $C_2$ and inflate to $6.Suz$.

For the faithful central six-lines, combine the actual double- and
triple-cover fiber products. Label the four faithful linear
characters of $5\rtimes 8$ by odd $j$ modulo eight. Their action together
with the degree-$15$ root is
\((\nu,j)\overset{\sigma}{\mapsto}(\nu^{(-1)^k},j+4k),\;
 (\nu,j)\overset{t}{\mapsto}(\nu^{-1},j+4).\)
Whenever the central line returns under a mixed action, the sum of
the outer exponent and $k$ is even, so $j$ returns as well. After a
fixed relabelling on the inverse central line, both actions retain
the four labels. Choose one nontrivial line $\nu_0$ and use $j$ as
the label there, while using $j-4$ for the same character on
$\nu_0^{-1}$. An action that changes central lines also adds $4$ to
$j$, and hence preserves this new label. The fifth label comes from the faithful degree-four
character, which is integer-valued and outer-fixed. On each
nontrivial three-line the global block has the five distinct degrees
\(780,8580,77220,112320,180180,\)
and the same central-line action preserves these labels. Pair the
five global and local labels and transport along the orbit, ordinary
inertia is the base group and the common central scalar is faithful
on both sides.
\end{proof}

\begin{proposition}\label{prop:sporadic-Suz}
The sporadic simple group $Suz$ satisfies the inductive Alperin--McKay--Navarro condition at every prime. The construction on its universal cover $6.Suz$ preserves every actual central character and the corresponding ordinary and mixed block comparisons.
\end{proposition}

\begin{proof}
Let $S=Suz$, $A=Suz.2$ and $X=6.Suz$, the universal cover. We use
the actual normalizer constructions of \cite[Propositions 8.21 and
8.22]{GMdraft}, the block-butterfly transport of \cite[Lemma 1.10]{ChenReduction} and Proposition~\ref{prop:index-two-block-upgrade}, and
the block and character data in \cite{ModularAtlas,CTblLibJ4}. The corresponding
local subgroups and their block positions at $p=3$ are those of
\cite[Section 6.6]{HimstedtSuz}. The full-defect three- and five-block
correspondences preserve central characters and are blockwise by the
uniqueness on each central fiber. The full-defect two-blocks
use \cite[Proposition 2.1]{RuhstorferSchaefferFryTwo}, central defect groups use the identity
correspondence.

At $p=7,11,13$, every Sylow subgroup of $X$ has order $p$, and
$p\nmid|Z(X)|$. Every positive-defect block is therefore of full
defect. We use the blockwise construction in
\cite[Proposition 2.9]{GMdraft}. For each block $B$ it takes its
actual Brauer correspondent $b$ and constructs the comparison on
that block pair, transporting pairs when automorphisms or Galois
elements move the block. This retains the block labels even where a
single central line contains more than one block. The actual outer
environment has index two, so the index-two block upgrade applies to
each specified pair, followed by central quotient transport.

Lemma~\ref{lem:sporadic-Suz-three-A6-root} treats the three-block with $A_6$ Steinberg root.

Lemma~\ref{lem:sporadic-Suz-three-unitary-root} gives the other proper three-block, including its two different degree-$729$ labels.

Lemma~\ref{lem:sporadic-Suz-proper-two} gives the proper two-block comparison.

Lemma~\ref{lem:sporadic-Suz-five-B} treats the proper five-blocks of type $5B$.

Lemma~\ref{lem:sporadic-Suz-five-A-simple} gives the type-$5A$ pairing and extensions on the simple-group layer.

Lemma~\ref{lem:sporadic-Suz-five-A-double} gives the faithful two-line models for type $5A$.

Lemma~\ref{lem:sporadic-Suz-five-A-central-lines} treats the remaining three- and six-central lines. Together with the full-defect and cyclic-Sylow cases above, these comparisons prove the proposition.

In all the five-block cases above, the actual root
identifies the Brauer correspondent, and the matching joint actions
and extension torsors give the common $\geq_c$ pair. The index-two
upgrade and butterfly transport provide the intermediate block
relations. Together with the preceding prime cases, this gives the
stated $Suz$ constructions by Proposition~\ref{prop:index-two-block-upgrade} and the block-butterfly transport of \cite[Lemma 1.10]{ChenReduction}.
\end{proof}

\begin{proposition}\label{prop:sporadic-ON}
The sporadic simple group $O'N$ satisfies the inductive Alperin--McKay--Navarro condition at every prime. The construction on its universal cover $3.O'N$ preserves every actual central character and the corresponding ordinary and mixed block comparisons.
\end{proposition}
\begin{proof}
Let $S=O'N$, $X=3.O'N$ and $Y=3.O'N.2$. The order of $X$ is
\(|X|=2^9\cdot3^5\cdot5\cdot7^3\cdot11\cdot19\cdot31.\)
We use the actual-normalizer pairs of \cite[Section 8.5]{GMdraft},
the blockwise cyclic-Sylow construction described above, and the
block and character data of \cite{ModularAtlas,CTblLibJ4}.

For $p=5,11,19,31$, the Sylow subgroup has order $p$ and is disjoint
from the central $C_3$. Every positive-defect block is full-defect,
and the cited cyclic-Sylow construction supplies the pair on each
actual Brauer correspondent, including every central line. At
$p=7$, each central line has one full-defect block and the other
blocks have defect zero. The local normalizer is
\(N_X(P)=C_3\times\bigl(7^{1+2}\rtimes (D_8\times3)\bigr),\)
and the cited normalizer pair preserves the central line, so it is
blockwise by uniqueness. At $p=3$ the unique full-defect block has
defect five. Its height-zero characters and their local partners
descend to $S$ in the cited construction. The Sylow normalizer is
$3^{1+4}\rtimes 2^{1+4}.D_{10}$, whose normal three-subgroup is
self-centralizing, and its full-defect block is unique. The six
blocks with defect group the central $C_3$ use the identity
correspondence. At $p=2$ the principal block of $S$ and one block on
each nontrivial central-three line are the full-defect blocks. Their
Sylow normalizer is $C_3\times P_2$, with $|P_2|=512$, and has one
block on each central line. The central-preserving prime-two pair is
therefore blockwise. The index-two upgrade and central quotient
transport apply in these cases.

The proper two-block has defect group $D_8$ and four height-zero
characters
\(10944,13376_1,13376_2,37696,\)
the remaining degree-$26752$ character has height one. The actual
lower normalizer $N=N_S(D_8)$ has order $576$, and its upper
normalizer $K=N_{S.2}(D_8)$ has order $1152$. In the lower table,
the common kernel of characters of degree at most four consists of
the identity and a class of eight elements of order three. It is a
normal subgroup $E\cong C_3^2$, with $|N/E|=64$. The eight
nontrivial linear characters of $E$ form one orbit, and the inertia
quotient has order eight. Fong correspondence gives the unique
nonprincipal two-block with defect $D_8$. Its height-zero characters
are local rows $20,21,22,23$, all of degree eight and integer-valued.
One further character of degree sixteen has height one.

In the actual upper table, rows $30$--$33$ are integer-valued
degree-eight extensions, two of row $20$ and two of row $23$, upper
row $34$ restricts to the sum of rows $21$ and $22$. Hence the local
joint action has two outer-fixed points and one outer-exchanged pair,
all fixed by $\mathcal H_2$, and the fixed-point extension torsors
are also $\mathcal H_2$-fixed. Globally, the degree-$10944$ and
degree-$37696$ characters have integer-valued upper extensions, while
the degree-$13376$ pair is outer-exchanged. Its values lie in
$\mathbb Q(\sqrt{-31})$, fixed by $\mathcal H_2$ because $2$ is a
quadratic residue modulo $31$. Thus take
\[
 10944\leftrightarrow\psi_{20},\;
 37696\leftrightarrow\psi_{23},\;
 (13376_1,13376_2)\leftrightarrow(\psi_{21},\psi_{22}).
\]
The unique global defect-three two-block and Brauer correspondence
identify the actual block pair. The joint action and extension
torsors agree, and the index-two upgrade gives the intermediate
block relations. The proper two-block occurs only on the trivial
central-three line, so the pair inflates to $X$.

For the proper three-block let $D=O_3(ONM5)\cong C_3^2$. The
subgroup $ONM5$ is maximal in $S$ and normalizes $D$, so it is the
actual normalizer. Its actual upper normalizer and lower fiber-product
description are
\(N=(3^2\rtimes 4\times A_6).2,\;
 K=(3^2\rtimes 4\times A_6).2^2,\)
where $N$ is constructed from $3^2\rtimes Q_8$ and $M_{10}$ over their
common two-quotient, and $C_N(D)=D\times A_6$. The unique
three-defect-zero character of $A_6$ is its degree-nine Steinberg
character $\theta$, which has a rational extension to $M_{10}$.
The local block over $\theta$ corresponds to the principal block of
$3^2\rtimes Q_8$ and has six rational characters of degrees
\(9,9,9,9,18,72.\)
In the upper table, rows $5$--$8$ give rational extensions of the
two fixed degree-nine parents, while row $23$ restricts to the sum
of the other two. Rows $30,31$ extend the degree-$18$ parent over
$\mathbb Q(\sqrt{-2})$, and rows $41,42$ give integer-valued
extensions of the degree-$72$ parent. These restrictions use the
actual fusion from $N$ to $K$. Since $\mathcal H_3$ fixes
$\sqrt{-2}$, the local joint set consists of four fixed points and
one outer-exchanged pair, with every fixed-point extension torsor
$\mathcal H_3$-fixed.

The global height-zero characters have degrees
\(10944,52668,58311_1,58311_2,58311_3,58653,\)
and are integer-valued. The characters of degrees $10944$, $58311_1$
and $58653$ have integer-valued upper extensions. The extensions of
$52668$ have values in $\mathbb Q(\sqrt7)$, also fixed by
$\mathcal H_3$, since the associated quadratic character of
conductor $28$ takes the value $1$ at $3$. The pair
$58311_2,58311_3$ is exchanged by the outer involution. Match the
four fixed points and the exchanged pair with the corresponding
local labels. Their extension torsors agree even though the fields
$\mathbb Q(\sqrt7)$ and $\mathbb Q(\sqrt{-2})$ need not coincide.
The unique proper global three-block and the specified local root
identify the Brauer pair, so the index-two upgrade applies to this
same joint correspondence.

Let $\widehat D$ be the inverse image of $D$ in $X$. It has order
$27$ and is normal in $\widehat N=3.ONM5$. The local table has a
class of $24$ elements of order three comprising the lifts of the
eight nonzero elements of $D$. Together with the three central
elements, this accounts for every element of $\widehat D$. In
particular it has exponent three. If $\widehat D$ were abelian, it
would therefore be $C_3^3$. The normal $A_6$ factor of
$\widehat N/\widehat D$ would act trivially on it, because $5$ does
not divide
\(|GL_3(3)|=(27-1)(27-3)(27-9)=11232\)
and $A_6$ is simple. The remaining quotient
has order eight and could not produce an orbit of length $24$.
Hence $\widehat D$ is extraspecial of order $27$ and
$\widehat D'=Z(X)$. A height-zero character over a central
$p$-character has that character extend to its defect group
\cite[Theorem 4.4]{MuraiHeightZero}. Every linear character of
$\widehat D$ kills $\widehat D'$. Thus all local height-zero
characters in this block kill $Z(X)$. The six global height-zero
characters also kill the centre, whereas the faithful characters in
the block have positive height. The simple-group pair and its actual
upper extensions therefore inflate to $X$ without an additional
faithful height-zero sector. Proposition~\ref{prop:index-two-block-upgrade} and \cite[Lemma 1.10]{ChenReduction} complete the $O'N$ and $3.O'N$ constructions.
\end{proof}

\begin{proposition}\label{prop:sporadic-HN}
The sporadic simple group $HN$ satisfies the inductive Alperin--McKay--Navarro condition at every prime.
\end{proposition}
\begin{proof}
Let $S=HN$ and $A=HN.2$. The Schur multiplier of $S$ is trivial and
\(|S|=2^{14}3^65^6\cdot7\cdot11\cdot19.\)
We use the actual-normalizer pairs in \cite[Section 8.5]{GMdraft},
the prime-two correspondence of \cite[Proposition 2.1]{RuhstorferSchaefferFryTwo} and the blockwise cyclic-Sylow correspondence of \cite[Proposition 2.9 and Corollary 2.10]{GMdraft}, and the block
and table data of \cite{ModularAtlas,CTblLibJ4}. The local structures for the
proper two- and three-blocks are those of \cite{HNLocal}.

At $p=7,11,19$, the Sylow subgroup has order $p$, so the blockwise
cyclic-Sylow construction applies to every positive-defect block. At
$p=2,3,5$ the unique full-defect block is principal. Brauer's first
main theorem makes its actual Sylow-normalizer correspondent the
unique full-defect local block. The stated normalizer pairs on
$p'$-degree characters are consequently blockwise, and the index-two
upgrade gives the block relation. Four proper blocks remain.

For the proper five-block, let $Q=C_5$ be the normal five-subgroup
of the actual maximal subgroup $N=(D_{10}\times U_3(5)).2$ of $S$.
Maximality gives $N=N_S(Q)$. The actual upper normalizer is
\(K=(5\rtimes 4)\times U_3(5).2,\; C_N(Q)=Q\times U_3(5).\)
The lower group is the fiber product of the two factors of $K$ over
their common $C_2$ quotient. The unique five-defect-zero root of
$U_3(5)$ is its degree-$125$ Steinberg character $\theta$, which
has an integer-valued extension $\widehat\theta$ to $U_3(5).2$.
The five local characters are
\(\widehat\theta\,\eta,\; \eta\in\operatorname{Irr}(5\rtimes 4).\)
They are restrictions of external tensor products on $K$. The four
linear labels have values in $\mathbb Q(i)$ and the degree-four
label is rational, $\mathcal H_5$ fixes the characters and both
actual upper extensions. The global block has height-zero degrees
\(653125,2784375,3200000,4809375,5878125,\)
all with integer-valued extensions to $A$. The unique proper
five-block and Brauer correspondence identify the actual pair. Any
fixed pairing of the five points matches the joint action and
extension torsors.

For the cyclic proper three-block, let $Q=C_3$. The actual
normalizers \cite[Lemma 3.4(vii)]{HNLocal} are
\(N_S(Q)=(Q\times A_9).2,\; N_A(Q)=S_3\times S_9.\)
The lower group is the common-sign fiber product. The unique
three-defect-zero character of $A_9$ has degree $162$ and an
integer-valued extension to $S_9$. Its product with
$\operatorname{Irr}(S_3)$ gives the local three-point set, of degrees
$162,162,324$, with rational actual upper extensions. The global
block has degrees $406296,1625184,2031480$, also with
integer-valued upper extensions. The unique block of defect group
$C_3$ fixes the Brauer correspondence, pair the three points in any
fixed order.

The other proper three-block has defect group $P=C_3^2$. Its actual
lower normalizer and centralizer are \cite[Lemma 3.4]{HNLocal}
\(N=(P\times A_6).SD_{16},\; C_N(P)=P\times A_6,\)
where $SD_{16}$ acts on $P$ as a Sylow two-subgroup of $GL_2(3)$.
The unique three-defect-zero root of $A_6$ is its degree-nine
Steinberg character. The nine characters in the corresponding local
Brauer block have degrees
\(9,9,9,9,18,18,18,72,72,\)
and their values lie in $\mathbb Q(\sqrt{-2})$. In the local table
the four degree-nine characters are rows $5$--$8$, the three
degree-$18$ characters are rows $23,26,27$, and the two degree-$72$
characters are rows $38,39$. Thus $\mathcal H_3$ fixes each one. In
the actual upper-normalizer table,
the eight degree-nine extensions are integer-valued. The six
degree-$18$ extensions are integer-valued or have values in
$\mathbb Q(\sqrt{-2})$. The four degree-$72$ extensions are
integer-valued. More specifically, rows $15$--$22$ give the eight
degree-nine extensions, rows $35$--$40$ give the six degree-$18$
extensions, and rows $63$--$66$ give the four degree-$72$
extensions. The actual class fusion identifies these as the two
extensions of each of the nine local characters. Since
$\sqrt{-2}=\zeta_8+\zeta_8^3$ is fixed by the $3$-power action,
every local extension torsor is
fixed.

The nine global height-zero degrees are
\(8910,\allowbreak{}16929,\allowbreak{}270864,\allowbreak{}1185030,\allowbreak{}1354320,\allowbreak{}1575936,\allowbreak{} 
 2784375,\allowbreak{}4561920,\allowbreak{}4809375.\)
They are distinct, and their actual extensions to $A$ are
integer-valued. Match them in any fixed order with the nine local
points. The joint stabilizers and extension comparisons agree, and
the cited local block identification gives the actual Brauer pair.

The proper two-block has defect group $D\cong SD_{16}$
\cite[Lemma 3.2(i)]{HNLocal}. Its unique quaternion subgroup
$Q\cong Q_8$ is characteristic. Let $z$ be the central involution
of $D$. The actual centralizers are
\(C_S(z)=2.HS.2,\; C_A(z)=4.HS.2.\)
The normalizer of $Q$ in $2.HS.2$, modulo $z$, is
$S_4\times(5\rtimes 4)$. The image $D/z$ is a Sylow $D_8$ in the $S_4$
factor, and $D$ is its full inverse image. Every normalizer element
of $D$ normalizes $Q$ and centralizes $z$, conversely, an element
normalizing $D/z$ normalizes its full inverse image. In the quotient,
$N_{S_4}(D_8)=D_8$, and the $5\rtimes 4$ factor centralizes the $S_4$
factor. The actual upper centralizer quotient contributes the extra
central $C_2$. Hence, writing
$N=N_S(D)$ and $K=N_A(D)$,
\(N/z=D_8\times(5\rtimes 4),\;
 K/z=(D_8\times(5\rtimes 4))\times C_2.\)
The actual orders are $|N|=320$ and $|K|=640$.

Let $\theta_4$ be the unique degree-four character of $5\rtimes 4$. It
is rational and two-defect zero. The corresponding block of $N/z$
is $B_0(D_8)\otimes\{\theta_4\}$, with height-zero characters
\(\lambda\otimes\theta_4,\;
 \lambda\in\operatorname{Lin}(D_8).\)
The additional $C_2$ in $K/z$ supplies two rational extensions of
each. The covering block of $N$ has defect group $D$, and $z\in D'$.
By the central height-zero extension criterion
\cite[Theorem 4.4]{MuraiHeightZero}, the central character of a
height-zero character extends to $D$ and therefore kills $z$. The
four inflated characters above exhaust the local height-zero set.
Brauer's first main theorem sends this block to the unique global
block of defect four. Its four height-zero degrees are
\(214016,1575936,3200000,4561920,\)
and their actual upper extensions are integer-valued. Pair the four
global and local points in any fixed order.

In each of these four proper cases, the chosen actual Brauer pair
has matching outer and Galois actions and matching extension torsors.
The associated $\geq_c$ pair is therefore compatible with the
index-two block upgrade. The latter and the butterfly transport give
the intermediate block relations. Together with the full-defect and
cyclic-Sylow cases, these are the stated $HN$ constructions by Proposition~\ref{prop:index-two-block-upgrade} and the block-butterfly transport of \cite[Lemma 1.10]{ChenReduction}.
\end{proof}

\begin{lemma}\label{lem:sporadic-Fi22-proper-five}
Let $S=Fi_{22}$ and $X=6.Fi_{22}$. For the proper five-blocks on the trivial, two-, three- and six-central lines, the actual local roots and extensions give height-zero pairings with the same joint outer--$\mathcal H_5$ actions. They retain each actual Brauer pair, the common central character and the extension torsors specified below.
\end{lemma}
\begin{proof}
At $p=5$, the two proper simple-group blocks have degree sets
\[
 \{1430,3080,45045,320320,360855\},\;
 \{30030,43680,205920,720720,852930\}.
\]
Their characters and actual upper extensions are integer-valued.
The actual local groups are
\(N=(5\rtimes 4)\times S_5,\; K=N\times C_2.\)
The two degree-five characters $\theta_+,\theta_-$ of $S_5$ give
its two five-defect-zero blocks. The local block for either root is
$\operatorname{Irr}(5\rtimes 4)\otimes\theta_\pm$. The four linear labels
have values in $\mathbb Q(i)$ and the degree-four label is
integer-valued. All are fixed by $\mathcal H_5$, as are both upper
extensions from the direct-product model. Pair the five points
inside each actual Brauer correspondent.

On the faithful central two-line, the two proper blocks each have
the five degrees
\allowbreak{}\(2080,\allowbreak{}320320,\allowbreak{}480480,\allowbreak{}2196480,\allowbreak{}2358720.\)
Their faithful projective source rows are integer-valued, and the
actual upper projective characters have twice these degrees and are
induced from pairs of parent characters. The ten lower source rows
are $2,3,22,23,28,29,42,43,44,45$. The corresponding upper rows are
$2,15,18,26,27$. Thus $c$ exchanges the two
blocks. The local group is
$C_2\times((5\rtimes 4)\times S_5)$, and the two blocks are
$\nu_2\otimes\operatorname{Irr}(5\rtimes 4)\otimes\theta_\pm$ for the
faithful central character $\nu_2$. Their five points are fixed by
$\mathcal H_5$. Choose the five-point matching in one actual Brauer
pair and transport it by $c$ to the other. The ordinary inertia of
each parent is the base group, and the moving-parent comparison
retains the joint action.

For the central three-lines, the remaining four blocks consist of
two types with degree sets
\(\{19305,\allowbreak{}42120,\allowbreak{}405405,\allowbreak{}852930,\allowbreak{}1235520\},\allowbreak{} 
 \{360855,\allowbreak{}405405,\allowbreak{}997920,\allowbreak{}1621620,\allowbreak{}1853280\}.\)
Each degree occurs once in a block on a fixed central line. The
projective values lie in $\mathbb Q(\zeta_3)$. Let $F$ be the
involution induced by the action of $\mathcal H_5$ on $\zeta_3$.
The outer involution $c$ also inverts the central three-line.
The two degree sets differ, so $T=cF$ preserves each type and every
degree label. Locally the upper quotient is
$((5\rtimes 4)\times S_5)\times C_2$. An outer lift chosen to centralize
the local base modulo its central kernel can twist it only through a
homomorphism from its abelianization $C_4\times C_2$ to the kernel.
In particular,
\(\operatorname{Hom}(C_4\times C_2,C_3)=1.\)
Thus $c$ and $F$ locally only invert the
central three-line, and $T$ fixes all five local labels. Choose a
five-point matching in each actual block and extend it to the inverse
line by $c$. This preserves all mixed returns.

On the faithful central six-lines there are four further blocks,
each with the degree set
\allowbreak{}\(71280,\allowbreak{}112320,\allowbreak{}308880,\allowbreak{}967680,\allowbreak{}1235520.\)
Their projective values lie in $\mathbb Q(\zeta_3)$. An appropriate
two-element lift $a$ of class $2A$ distinguishes equal-degree parent
characters by the respective values
\(\pm6336,\allowbreak{}\;\pm8064,\allowbreak{}\;\pm14784,\allowbreak{}\;\pm21504,\allowbreak{}\;\pm38016.\)
The outer action sends $a$ to $az_2$ up to conjugacy, where $z_2$ is
the central involution, $F$ fixes these integer values. Therefore
$T=cF$ fixes the central six-line and exchanges the equal-degree
parents and their two blocks. Locally the central two-part of the
outer twist exchanges the two $S_5$ roots $\theta_+,\theta_-$, so
$T$ also exchanges the two local blocks. The possible additional
translation of the $C_4$ label need not be fixed separately, namely $c$
and $F$ commute, both have order two, and the four blocks form a
free orbit under $\langle c,F\rangle$. On both sides there are five
copies of this four-point orbit. Choose a five-point matching in one
block and extend it uniquely along $c$ and $F$. If $\Omega$ denotes
the chosen matching, the extension is explicitly
\(\Omega(c^aF^b\chi)=c^aF^b\Omega(\chi),\allowbreak{}
 \; a,\allowbreak{}b\in\{0,\allowbreak{}1\}.\)
Freeness of the block orbit makes this definition unambiguous, even
if $c$ changes the local $C_4$ label. The result preserves
the actual Brauer correspondence, central lines and all mixed
returns.
\end{proof}

\begin{proposition}\label{prop:sporadic-Fi22}
The sporadic simple group $Fi_{22}$ satisfies the inductive Alperin--McKay--Navarro condition at every prime. The construction on its universal cover $6.Fi_{22}$ preserves every actual central character and the corresponding ordinary and mixed block comparisons.
\end{proposition}

\begin{proof}
Let $S=Fi_{22}$ and $X=6.Fi_{22}$ be its universal cover. We use the
actual-normalizer constructions in \cite[Section 8.4]{GMdraft}, the
block and character tables in \cite{ModularAtlas,CTblLibJ4}, and the index-two
block upgrade above. At $p=7,11,13$, the Sylow subgroup has prime
order. The blockwise cyclic-Sylow construction gives the pair on
each actual Brauer correspondent, preserving its central line. The
same pair passes through the index-two upgrade and central quotients.

At $p=2$, after taking the $2'$-cover $3.S$, there is one full-defect
block on each central three-line. At $p=3$, after taking the
$3'$-cover $2.S$, there is one full-defect block on each of the two
central two-lines. The stated prime-two and three-normalizer pairs
are therefore blockwise. In the faithful two-line at $p=3$, the
cited construction keeps the $18$ parent characters, their four
outer-fixed points and the common $\zeta_3$ extension comparison.
The trivial two-line uses its rational upper construction. At
$p=5$, the six full-defect blocks have one block on each central
line and $20$ ordinary characters per block. The cited normalizer
construction treats the trivial, faithful two-, three- and six-lines
with their respective central and extension actions. Uniqueness on
each line makes these comparisons blockwise. Blocks whose defect
group is contained in the central $p$-subgroup use the identity
correspondence.

For the noncentral proper two-block of $S$, the two ordinary
characters $\chi_{63},\chi_{64}$ have degree $2555904$ and values
$\pm32768$ on class $2A$. Their defect group is $D=\langle2A\rangle$.
The actual local groups are
\(N_S(D)=2.U_6(2),\; N_{S.2}(D)=2.U_6(2).2.\)
The Steinberg character of $U_6(2)$ has degree $32768$. The faithful
part of $2.U_6(2)$ has a second character of the same degree and
with the same projective source row. The two lie in the same block
above the central involution. Both have integer-valued actual upper
extensions. The global characters $\chi_{63},\chi_{64}$ likewise
have integer-valued extensions to $S.2$, so their two-point
correspondence matches the full extension action.

In $2.S$ the inverse image of $D$ is a central $V_4$ in the local
group $2^2.U_6(2)$. Central two-quotient block correspondence gives
four height-zero characters, each of degree $32768$ locally and
integer-valued. Globally the two additional faithful characters are
integer-valued and induce to one character of degree $5111808$ in
$2.S.2$. If $a$ is a lift of $2A$ and $z$ is the central involution,
their values at $a$ are $\pm32768$. The actual outer lift exchanges
the two characters and hence sends $a$ to $az$ up to conjugacy.
The local outer action therefore fixes two central lines and
exchanges the other two. Indeed, with the four local characters
labelled by $\xi\in\operatorname{Irr}(\langle z,a\rangle)$, the
action on their central characters satisfies
\(\xi^c(z)=\xi(z),\; \xi^c(a)=\xi(a)\xi(z).\)
Consequently the two labels with $\xi(z)=1$ are fixed, and the two
with $\xi(z)=-1$ are exchanged. The fixed local characters use the
integer-valued extensions from $2.U_6(2).2$, while the moving pair
has ordinary inertia equal to the base group. Both sides are
pointwise fixed by $\mathcal H_2$ and have the same two fixed points
and one outer-exchanged pair. Match these inside the actual Brauer
correspondent and apply the index-two upgrade. The nontrivial
central-three lines have no additional proper two-block of this
type.

At $p=3$, the two proper blocks on the simple-group layer have
height-zero degree triples
\allowbreak{}\((360855,\allowbreak{}577368,\allowbreak{}938223),\allowbreak{}\;
 (852930,\allowbreak{}1876446,\allowbreak{}2729376).\)
All six characters and their actual upper extensions are
integer-valued. For a defect group $D=C_3$, the maximal subgroup
\(N=S_3\times L,\allowbreak{}\; L=U_4(3).2_2,\allowbreak{}\)
has $O_3(N)=D$ and is therefore the actual normalizer. Its actual
upper normalizer is
$K=S_3\times U_4(3).(2^2)_{122}$. The degree-$729$ Steinberg
character of $U_4(3)$ has two extensions $\theta_+,\theta_-$ to
$L$, defining its two defect-zero three-blocks. Each has an
integer-valued extension to the upper $U_4(3)$ group. The two local
blocks are
\(\operatorname{Irr}(S_3)\otimes\theta_+,\allowbreak{}\;
 \operatorname{Irr}(S_3)\otimes\theta_-,\allowbreak{}\)
each with degrees $729,729,1458$ and integer-valued actual upper
extensions. Choose the root specified by each Brauer correspondent
and pair the two global triples with the corresponding local triples.

In $3.S$ the local group is $S_3\times\widetilde L$, where
$\widetilde L=3_1.U_4(3).2_2$ and the defect group is
$C_3\times Z(\widetilde L)$. Above each of the two quotient blocks,
there is one central-defect block. On each central line
$\nu\in\operatorname{Irr}(Z(\widetilde L))$ its unique degree-$729$
root is denoted $\theta_{\pm,\nu}$. Its projective source row is
integral and central expansion adds only $\zeta_3$, so its values
lie in $\mathbb Q(\zeta_3)$. The local characters on that line are
\(\eta\otimes\theta_{\pm,\nu},\;
 \eta\in\operatorname{Irr}(S_3).\)
The global source rows for the two degree triples are also integral
before central expansion, and each degree occurs once on a fixed
central line.

The outer involution $c$ fixes each of the two blocks and inverts
$\nu$. Its action on the $S_3$ labels is inner. The unique
quasisimple component of the local group has centralizer
$S_3\times Z$, the derived subgroup determines the $C_3$ in $S_3$,
and an involutory complement cannot be multiplied by a nontrivial
central three-element while retaining order two. The local root is
unique in its block and central line. Thus $c$ and $\mathcal H_3$
change only $\nu$ and preserve the three labels. If
$\sigma(\zeta_3)=\zeta_3^{(-1)^e}$, the product of $c^a$ and
$\sigma$ sends each local character above $\nu$ to the character
with the same $S_3$ label above $\nu^{(-1)^{a+e}}$. The global
degree labels have the same transformation, because each degree
occurs once on each central line. Pair each global
degree triple with its local $S_3$ triple and transport it on all
central lines. Nontrivial central lines have ordinary inertia equal
to the base group, while the trivial line has the upper extensions
already described. This retains simultaneous outer--Galois returns.
Both blocks kill the central two-kernel in $6.S$ and inflate.

Use Lemma~\ref{lem:sporadic-Fi22-proper-five} for the proper five-blocks on all central lines.

In each case the stated joint correspondence and its actual
extensions supply the common $\geq_c$ pair. The rational sign
adjustment of Proposition~\ref{prop:index-two-block-upgrade} and the
central quotient transport give the intermediate block conditions.
Together with the full-defect and cyclic-Sylow cases, these are the
stated constructions for $Fi_{22}$ and its central covers by Proposition~\ref{prop:index-two-block-upgrade} and the block-butterfly transport of \cite[Lemma 1.10]{ChenReduction}.
\end{proof}

\begin{lemma}\label{lem:sporadic-Fi24-proper-three}
Let $S=Fi_{24}'$, $X=3.Fi_{24}'$, $A=S.2$ and $Y=X.2$. For the proper three-block with defect group $C_3^2$ in $S$, the actual $G_2(3)$ Steinberg-root model matches the six global labels and their joint outer--$\mathcal H_3$ actions. The same construction retains the indicated central-three lift and gives the intermediate-block relations.
\end{lemma}
\begin{proof}
The proper three-block of $S$ has defect group $D=C_3^2$ and global
characters
\(\chi_{59},\chi_{76},\chi_{88},\chi_{89},\chi_{91},\chi_{92}.\)
The first four are integer-valued and have integer-valued extensions
to $A$. The last two have equal degree $164572397352$, values in
$\mathbb Q(\sqrt{29})$, and are exchanged by $c$. If
$\sigma\in\mathcal H_3$ acts on $3'$-roots by the $3^k$ power,
it exchanges this pair exactly for odd $k$, since $3$ is a
quadratic nonresidue modulo $29$. The four upper table rows
$108,133,151,153$ give the integer-valued extensions of the first
four characters, row $157$ is induced from the last pair. Thus, on
that pair, the combined action of $c^a$ and $\sigma$ is the
transposition to the power $a+k$.

The actual local groups are
\(N=(3^2\rtimes 2\times G_2(3)).2,\;
 K=(S_3\times S_3\times G_2(3))\rtimes2.\)
The actual fiber-product descriptions give
\(N/G_2(3)=D\rtimes C_4,\; K/G_2(3)=D\rtimes D_8,\)
with $C_4$ the rotation subgroup. The degree-$729$ Steinberg
character of $G_2(3)$ has an integer-valued extension to $G_2(3).2$.
Pulling it back reduces the local character comparison to these
quotients. The action of $C_4$ on the nonzero linear characters of
$D$ has two orbits of length four. Thus the six local points are
four linear characters and two degree-four induced characters,
multiplied by the Steinberg root. Their respective degrees are
$729,729,729,729,2916,2916$. Two real linear labels are fixed
by $c$ and have integer-valued extensions. The two induced labels
are also outer-fixed and have integer-valued extensions. Their
$D_8$-stabilizers have order two, and their values are sums over
pairs of weights $\pm\beta$ with $\beta(D)\subseteq\mu_3$.
For an element of $D$, each such pair contributes either
$\zeta_3^r+\zeta_3^{-r}=2$ or $-1$. The two characters of the
order-two stabilizer give the two rational choices for the upper
extension. This gives the required integer values in the actual
upper model.
The remaining two linear labels take values $\pm i$. Both $c$ and
the odd $3$-Frobenius invert them, so their combined action is also
the transposition to the power $a+k$.

Pair $\chi_{91},\chi_{92}$ with the two order-four linear labels
and pair the first four global characters with the four fixed local
points, synchronizing their actual integer extensions and sign
twists. The outer, Galois and mixed actions agree on the actual
Brauer pair. In the triple cover the corresponding defect group is
extraspecial of order $27$, with derived subgroup equal to the
central three-kernel. By the central height-zero extension criterion
\cite[Theorem 4.4]{MuraiHeightZero}, every local height-zero
character kills this kernel. The faithful global characters in the
corresponding block have height one \cite[Theorem 7.1(3)]{Fi24Blocks},
so the global and local height-zero sets both inflate from $S$.
The same actual upper pair and the central quotient transport apply.
\end{proof}

\begin{lemma}\label{lem:sporadic-Fi24-proper-two}
Let $S=Fi_{24}'$, $X=3.Fi_{24}'$, $A=S.2$ and $Y=X.2$. The proper two-blocks with defect groups $V_4$ and $D_8$ have the actual normalizer and root models described below. Their height-zero labels and upper extensions match the global joint outer--$\mathcal H_2$ action, including each faithful central three-line of $X$.
\end{lemma}
\begin{proof}
For the proper two-block with defect group $V_4$, put
$L=O_8^+(2)$, $H=L\rtimes 3$ and $H^*=L\rtimes S_3$. The actual lower and
upper normalizers are
\(N=(A_4\times H).2,\; K=S_4\times H^*,\)
with $N$ the common-sign fiber product and $V_4$ in the first
factor. The Steinberg character of $L$ has degree $4096$ and an
integer-valued extension $\operatorname{St}^*$ to $H^*$. If
$\omega$ is a faithful linear character of $H/L\cong C_3$, the
three defect-zero roots of $H$ are
\(\theta_j=\operatorname{St}^*|_H\,\omega^j,
 \; j=0,\pm1.\)
The two roots $\theta_+,\theta_-$ are exchanged in $N$. Their
inertia group is $J=A_4\times H$, and the four characters of the
$V_4$ block are
\(\operatorname{Ind}_{J}^{N}(\eta\otimes\theta_+),
 \; \eta\in\operatorname{Irr}(A_4).\)

For odd $k$, an element of $\mathcal H_2$ inverts both the root
label $\omega$ and the nontrivial order-three linear labels of
$A_4$. Returning $\theta_-$ to $\theta_+$ by an element of $N$
inverts the $A_4$ labels a second time. Hence all four induced
characters are $\mathcal H_2$-fixed. Explicitly, if $\eta_r$ is the
linear $A_4$ character with label $r\in\mathbb Z/3\mathbb Z$, the
Galois action first sends the inducing labels $(+,r)$ to
$(-,{-r})$ when $k$ is odd. The element of $N\setminus J$ returns
this to $(+,r)$. The degree-three $A_4$ character is rational and is
also fixed by this return. The actual outer element may
be chosen to invert the $A_4$ labels only. It fixes the trivial and
degree-three labels and exchanges the two nontrivial linear labels.
The two fixed local characters have integer-valued extensions to
$K$, obtained from integer-valued $S_4$ extensions of the
corresponding $A_4$ characters and the product of
$\operatorname{St}^*$ with the standard degree-two character of
$H^*/L\cong S_3$.

The global $V_4$ block consists of
$\chi_{35},\chi_{64},\chi_{65},\chi_{79}$, all integer-valued.
The outer involution exchanges $\chi_{64},\chi_{65}$. The other two
have integer-valued upper extensions. Pair the exchanged pair with
the two nontrivial linear labels and the fixed points with the
remaining local characters. Both sides have trivial
$\mathcal H_2$ action and the same outer action and extension
torsors.

For the proper two-block with defect group $D_8$, use the same actual
upper group $K=S_4\times H^*$. Let $V=V_4$, choose an involution
$s\in S_4$ normalizing $V$ and a graph involution $\tau\in H^*$,
and take $D=\langle V,(s,\tau)\rangle$. The fixed group of $\tau$
in $L$ is $S_6(2)$. The normalizer in $K$ is determined by
$N_{S_4}(D_8)=D_8$ and the centralizer of $\tau$, giving
\(N_A(D)=D_8\times(S_6(2)\times\langle\tau\rangle),\;
 N_S(D)\cong D_8\times S_6(2).\)
The extra element $(1,\tau)$ centralizes the lower normalizer, so
the actual upper group is its direct product with $C_2$.

The unique two-defect-zero character of $S_6(2)$ is its
integer-valued degree-$512$ Steinberg character. The local block is
the product of its defect-zero block with $B_0(D_8)$, and its four
height-zero characters are
$\lambda\otimes\operatorname{St}_{512}$ for
$\lambda\in\operatorname{Lin}(D_8)$. They and their actual upper
extensions are integer-valued. The global height-zero characters
are $\chi_{54},\chi_{71},\chi_{84},\chi_{95}$. Each has
integer-valued upper extensions. The remaining character
$\chi_{104}$ has height one. Pair the four fixed points and their
extensions in a fixed order.

For the triple cover, the central three-extension of $D_8$ splits,
and the Schur multiplier of $S_6(2)$ has no three-part. The possible
cross term vanishes because $S_6(2)$ is perfect. Thus the actual
lower normalizer is $C_3\times D_8\times S_6(2)$. On each faithful
central line $\nu$, its four height-zero characters are
$\nu\otimes\lambda\otimes\operatorname{St}_{512}$. The outer
element centralizes the lower normalizer modulo $C_3$, a central
twist would lie in
$\operatorname{Hom}(D_8\times S_6(2),C_3)=1$. Hence $c$ only
inverts $\nu$ and does not move $\lambda$. The nontrivial finite
image $F$ of $\mathcal H_2$ likewise inverts $\nu$, so $T=cF$ fixes
all four local labels on a fixed faithful line.

The four global characters on each faithful line have degrees $2^{18}3^3\cdot17\cdot23\cdot29$ twice and $2^{18}3^3\cdot7^2\cdot17\cdot23$ twice.
On the unique involutory lift of a class $2A$ involution, their
respective values are
\(1114112,\allowbreak{}3997696,\allowbreak{}3997696,\allowbreak{}1114112.\)
In the given projective table these are rows $48,49,54,55$ in the
same order, row $66$ has height one and does not enter this set.
Degree and this integer value together distinguish the four
characters. The outer action preserves the underlying involution
class, and the central kernel has odd order, so its involutory lift
is unique. The Galois action fixes the displayed integers. Therefore
$T$ fixes each global label. Their complete values lie in
$\mathbb Q(\zeta_3)$. Match the four points on one faithful line and
transport by $c$ to the inverse line. This preserves central labels
and all mixed returns. The faithful central lines have no proper
$V_4$ block in the stated classification. The trivial central line
is obtained by inflation from the simple-group constructions.
\end{proof}

\begin{lemma}\label{lem:sporadic-Fi24-proper-seven}
Let $S=Fi_{24}'$ and $X=3.Fi_{24}'$. For a proper seven-block with defect group $C_7$, the actual normalizers above $F_{42}\times A_7$ retain the central-three extension of the $A_7$ factor. Their root labels and extension torsors give matching global and local outer--$\mathcal H_7$ actions on every central line.
\end{lemma}
\begin{proof}
For a proper seven-block take $D=C_7$ and put $F_{42}=7\rtimes 6$.
The actual normalizers are
\(N_S(D)=F_{42}\times A_7,\; N_A(D)=F_{42}\times S_7.\)
The four seven-defect-zero characters of $A_7$ have degrees
$14,14,21,35$ and integer-valued extensions to $S_7$. Each gives a
local block
$\operatorname{Irr}(F_{42})\otimes\theta$ with seven characters, namely
six linear labels with values in $\mu_6$ and one integer-valued
character of degree six. The latter is induced from a nontrivial
linear character of the normal $C_7$. The complement $C_6$ is
transitive on its six nontrivial characters. Thus the local count is
$6+(7-1)/6=7$ for each root. Since $7\equiv1\pmod6$, $\mathcal H_7$
fixes all these characters and their actual upper extensions. The
ordinary outer action fixes them as well.

In the ordinary table of $S$, the rows with degree seven-part $7^2$
are
\(3,\allowbreak{}5,\allowbreak{}8,\allowbreak{}11,\allowbreak{}13,\allowbreak{}16,\allowbreak{}17,\allowbreak{}18,\allowbreak{}21,\allowbreak{}27,\allowbreak{}28,\allowbreak{}34,\allowbreak{}38,\allowbreak{}44,\allowbreak{}45,\allowbreak{} 
 66,\allowbreak{}68,\allowbreak{}71,\allowbreak{}76,\allowbreak{}79,\allowbreak{}82,\allowbreak{}84,\allowbreak{}85,\allowbreak{}88,\allowbreak{}89,\allowbreak{}96,\allowbreak{}103,\allowbreak{}104.\)
All twenty-eight are integer-valued and have integer-valued upper
extensions. The cyclic-block count and Brauer correspondence give
four blocks of seven characters, exhausting these rows. For each
actual Brauer pair, choose a fixed order and pair the seven global
and local points together with their upper sign twists.

The local group in the triple cover requires its actual central
extension. The subgroup $Fi_{23}\leq S$ has seven-normalizer
$F_{42}\times S_5$, and its full inverse image in $X$ is
$C_3\times Fi_{23}$. Its seven-subgroup belongs to the cyclic
radical branch above. The larger radical-seven normalizers in the
classification have no factor divisible by $5$, so cannot contain
$S_5$. Inside $F_{42}\times A_7$, the $S_5$ factor projects
trivially to $F_{42}$. It centralizes $D$, and has no abelian
quotient of order seven. Also $C_{A_7}(S_5)=1$, so the $F_{42}$
factor of the $Fi_{23}$ normalizer projects trivially to $A_7$.
Consequently this $F_{42}$ factor splits in $X$.

Let $L$ be the central-three inverse image of $A_7$. The commutator
between the lifts of the two factors factors through the
abelianization of $A_7$, and is therefore trivial. Thus
$N_X(D)=F_{42}\times L$. If $L$ were $C_3\times A_7$, each faithful
central line would have four local cyclic-defect blocks, each with
inertial index six and seven ordinary characters. Brauer
correspondence and the cyclic-block count would then give at least
$4\cdot(6+(7-1)/6)=28$ global characters of absolute seven-defect one
on that line. Here $|S|_7=7^3$, so these characters have degree
seven-part $7^2$.
The faithful projective table has exactly fourteen such rows,
namely
\(5,9,10,14,24,27,35,41,54,55,56,60,69,70.\)
Hence the extension does not split over $A_7$. The Schur cover
classification gives $L=3.A_7$. On either faithful central line,
$3.A_7$ has two seven-defect-zero characters, both of degree $21$.
Their projective source rows are integral and the central expansion
only adds third roots. Consequently each of the two local blocks has
seven $\mathcal H_7$-fixed points, and the fourteen global rows
above are also fixed. The only added central values lie in
$\langle\zeta_3\rangle$, and $7^k\equiv1\pmod3$. The outer involution $c$ inverts the central
line, so the faithful parent characters have ordinary inertia equal
to the base group. Match seven points within each actual Brauer
pair on one central line and transport by $c$ to the inverse line.
\end{proof}

\begin{lemma}\label{lem:sporadic-Fi24-proper-five}
Let $S=Fi_{24}'$, $X=3.Fi_{24}'$, $A=S.2$ and $Y=X.2$. The proper five-blocks have local sizes $5,5,4$ on each central line. The actual $A_9$ root model and Dade exceptional pairing match the joint outer--$\mathcal H_5$ action, including simultaneous returns on a faithful central line, and give the same intermediate-block relations.
\end{lemma}
\begin{proof}
For a proper five-block take $D=C_5$ and write $F_{20}=5\rtimes 4$. The
actual normalizers are
\(N=(D_{10}\times A_9).2,\; K=F_{20}\times S_9,\)
where $N$ is the common-$C_2$ fiber product of
$D_{10}\leq F_{20}$ and $A_9\leq S_9$. The five-defect-zero roots
of $A_9$ have degrees $105,120,35,35$, and their source rows are
integer-valued. The first two have integer-valued extensions to
$S_9$. For either root $\theta$, the five local characters are
$\widehat\theta\eta$ for $\eta\in\operatorname{Irr}(F_{20})$.
The four linear labels have values in $\mu_4$ and the degree-four
label is integer-valued. The characters and their actual upper
extensions are outer-fixed and $\mathcal H_5$-fixed.

The two degree-$35$ roots are exchanged in the lower normalizer.
For one of them, the inertia group is $J=D_{10}\times A_9$, and
the four local characters are
\(\operatorname{Ind}_{J}^{N}(\eta\otimes\theta_{35}),
 \; \eta\in\operatorname{Irr}(D_{10}).\)
Since $\bigl(\lvert N\rvert/\lvert J\rvert\bigr)=2$, the two linear labels yield characters of degree
$70$, and the two degree-two labels yield characters of degree
$140$. This four-point block belongs to the orbit of the two
degree-$35$ roots. It is distinct from the two five-point blocks
above the degree-$105$ and degree-$120$ roots.
The two linear labels give outer-fixed points with actual upper
extensions of values in $\mathbb Q(i)$. The two degree-two labels
are exchanged by the outer involution and have values in
$\mathbb Q(\sqrt5)$. Their Galois action is the restriction of
$\mathcal H_5$ to $\mathbb Q(\sqrt5)$. It must be retained, since
the action on fifth roots is not fixed by the definition of
$\mathcal H_5$. The corresponding block has inertial index two,
whereas the two five-point blocks have inertial index four.

The fourteen global rows in the proper five-blocks are
\(11,18,28,32,34,36,43,44,48,56,58,99,100,105.\)
All except $\chi_{99},\chi_{100}$ are integer-valued and have
integer-valued upper extensions. The last pair has values in
$\mathbb Q(\sqrt5)$ and is exchanged by the outer involution. The
cyclic-defect exceptional-label parameter places it in the
inertial-index-two block. In an inertial-index-four block the
nonzero characters of $D$ form one orbit. Match the two five-point
blocks with their respective local roots, and match the two fixed
points and the $\mathbb Q(\sqrt5)$ pair in the four-point block.
On that pair, use the same restriction of every
$\sigma\in\mathcal H_5$ to $\mathbb Q(\sqrt5)$ on both sides.

The actual local normalizer in the triple cover is $C_3\times N$.
On each faithful central line $\nu$, its blocks again have sizes
$5,5,4$. The corresponding global projective rows are
\(6,16,17,23,24,26,28,35,36,37,39,47,50,57.\)
Except for the equal-degree pair $16,17$, each degree occurs once on
the fixed central line. The values lie in
$\mathbb Q(\zeta_3,\zeta_5)$. The actual outer action inverts $\nu$
and exchanges the fifth-root values of the equal-degree pair. The
local outer action has no additional central-three twist, because
$N_{\mathrm{ab}}$ is a two-group and
$\operatorname{Hom}(N,C_3)=1$. Thus its action on the local labels
is the actual $K$ action described above, together with inversion of
$\nu$.
Indeed, the normal subgroup $D_{10}\times A_9$ has abelianization
$C_2$, and its quotient in $N$ has order two. Thus $N$ has no
quotient of order three, giving the displayed vanishing of
$\operatorname{Hom}(N,C_3)$.

Choose the Dade exceptional pairing on the four-point block
and its Brauer correspondent. Its two exceptional characters
are the equal-degree pair just identified. The exceptional-
difference induction identity used in
Section~\ref{sec:E6-exceptional}, from
\cite[Section 3.3]{HungSchaefferCyclic}, is natural under
group automorphisms and coefficient transport. It therefore
matches the action on the two global exceptional labels with
that on the two local $\sqrt5$ labels. In particular it
retains the arbitrary action on fifth roots permitted in
$\mathcal H_5$. The remaining labels are distinguished by
their degrees and the specified roots. Thus the central-line
action and the fifth-root action are simultaneously retained,
and the two independent parities can be written as follows. Let $\sigma\in\mathcal H_5$ act on $5'$-roots by $5^k$,
write $\sigma(\sqrt5)=(-1)^e\sqrt5$, and let $a$ be the exponent
of the outer involution. On the two-point labels, the combined
action sends
\((\nu,\pm)\longmapsto
 \bigl(\nu^{(-1)^{a+k}},\,(-1)^{a+e}(\pm)\bigr).\)
Thus a return to the same central line requires $a+k$ even, but may
still interchange the two points when $a+e$ is odd. Using this exceptional pairing, choose the correspondence on one faithful central
line and transport it by $c$ to the inverse line. Ordinary inertia
on a faithful line is the base group, and the moving-parent
comparison retains the resulting mixed returns.

The Dade pairing and the displayed joint action give the
common mixed comparison on each faithful line. Ordinary inertia
on that line is the base group. On the trivial central line,
the matching actual extensions retain their common quotient
sign. Proposition~\ref{prop:index-two-block-upgrade} and the
block Butterfly transport therefore give every intermediate
block relation for these same pairs.
\end{proof}

\begin{proposition}\label{prop:sporadic-Fi24}
The sporadic simple group $Fi_{24}'$ satisfies the inductive Alperin--McKay--Navarro condition at every prime. The construction on its universal cover $3.Fi_{24}'$ preserves every actual central character and the corresponding ordinary and mixed block comparisons.
\end{proposition}

\begin{proof}
Let $S=Fi_{24}'$, $X=3.Fi_{24}'$, $A=S.2$ and $Y=X.2$. The order
of $S$ is
\(2^{21}3^{16}5^2 7^3\cdot11\cdot13\cdot17\cdot23\cdot29.\)
The outer involution $c$ inverts the central $C_3$ of $X$. We use
the block and normalizer classification of \cite{Fi24Blocks}, the
actual-normalizer comparisons in \cite[Section 8]{GMdraft}, and the
character tables in \cite{ModularAtlas,CTblLibJ4}.

At $p=11,13,17,23,29$, the Sylow subgroup has prime order. The
blockwise cyclic-Sylow construction gives a comparison on every
actual Brauer pair and every central line. The index-two upgrade
and central quotient transport apply to the same pairs. At $p=2$
each central-three line has a unique full-defect block, so the
central-preserving prime-two pair is blockwise. At $p=3$ the
$3'$-cover $S$ has a unique full-defect block. The stated actual
upper comparison applies on that block. At $p=7$ each central line
has a unique full-defect block. The cited comparison preserves the
trivial line. On the two faithful lines $c$ exchanges inverse lines
and the stated $\mathcal H_7$ action is trivial on their parent
characters. These are blockwise comparisons, with the central
$p$-kernel handled by the central quotient construction.

At $p=5$ the simple group has three full-defect blocks. On their
actual Brauer correspondents, two have twenty height-zero points,
all fixed by $c$. The third has sixteen, of which eight are fixed
and eight form four outer-exchanged pairs \cite[Theorem 6.1(2)]{Fi24Blocks}.
The stated actual upper comparison places the relevant global and
local characters and extensions in the $\mathcal H_5$-fixed sets.
Thus match twenty extension pairs in each of the first two blocks,
and in the third match eight extension pairs and four moving pairs.
Each faithful central-three line has two full-defect blocks with
twenty points each and the same local counts
\cite[Theorem 7.1(2)]{Fi24Blocks}. On these characters the stated
Galois action is determined by whether it inverts the central
character, in which case it agrees with $c$. Match the twenty points
within each actual Brauer pair on one faithful line and transport by
$c$ to the inverse line. This retains the mixed returns and does not
require an arbitrary whole-set bijection to preserve blocks.

Lemma~\ref{lem:sporadic-Fi24-proper-three} gives the proper three-block comparison.

Lemma~\ref{lem:sporadic-Fi24-proper-two} treats both proper two-blocks and their central-three lifts.

Lemma~\ref{lem:sporadic-Fi24-proper-seven} handles the proper seven-blocks with their actual central extensions.

Lemma~\ref{lem:sporadic-Fi24-proper-five} gives the remaining proper five-blocks. The full-defect, cyclic-Sylow and proper-block cases now give the proposition.
\end{proof}

\section{The case of the Tits group}\label{sec:tits}
\begin{proposition}\label{prop:tits-i-amn}
The Tits group ${}^2F_4(2)'$ satisfies the inductive
Alperin--McKay--Navarro condition at every prime.
\end{proposition}
\begin{proof}
Let $S=\!{}^2F_4(2)'$ and
$A=\operatorname{Aut}(S)=\!{}^2F_4(2)$. Then
\(|S|=2^{11}3^3 5^2 13,\;
 \operatorname{Out}(S)\cong C_2,\)
and $S$ has trivial Schur multiplier. The
extension $S\triangleleft A$ is not split.
We use the same local subgroups, character
pairings and compatible extensions constructed
in \cite[Proposition 5.11]{JohanssonSuzukiRee}.
In particular, the order-four outer
representative and its inner square are retained.

For $p=2$, $S$ has a principal block of
defect $11$ and two defect-zero blocks
\cite[Proposition 9.1]{KessarKoshitaniLinckelmannEight}.
Let $P\in\operatorname{Syl}_2(S)$ and
$N=N_S(P)$. The unique positive-defect
block is $B_0(S)$, so
\(\operatorname{Irr}_0(B_0(S))
   =\operatorname{Irr}_{2'}(S).\)
Since $P\triangleleft N$ is Sylow, every
block of $N$ has defect $P$. Brauer's first
main theorem therefore gives the unique
block $B_0(N)$. The defining-characteristic
correspondence and its original mixed
extensions \cite[Theorem 1.1 and Section 5]{JohanssonDefining}
are consequently a principal-block
height-zero pairing.

Put $L=N_A(P)$. Frattini's argument gives
$A=SL$ and $L/N\cong A/S\cong C_2$.
On each actual inertia group use the same
representations from the cited construction,
with their common scalar and mixed
comparison data. If $S\le W\le A_\chi$,
then $W/S$ is a two-group. The principal
block of $S$ has a unique cover, namely
$B_0(W)$. Similarly the corresponding
local principal block has the unique cover
$B_0(W\cap L)$.

Choose $Q\in\operatorname{Syl}_2(W\cap L)$.
It is Sylow in $W$ and can be chosen with
$Q\cap S=P$. An element of $C_W(Q)$
centralizes $P$, so it belongs to
$N_W(P)=W\cap L$. Thus block induction
is defined and Brauer's third main theorem
gives
\(B_0(W\cap L)^W=B_0(W).\)
Every character above a matched pair lies
in these unique covers. This establishes
the indicated intermediate-block relation
for the same representations and all
their quotient coefficients.

For $p\in\{3,5,13\}$, the block data \cite[Section 5, Table 1]{MalleInductiveAM},
\cite{ModularAtlas}
give one positive-defect block in each
of $S$ and $A$, namely the principal
block. The defects in $S$ are $3,2,1$,
respectively. Let $P\in\operatorname{Syl}_p(S)$,
since $p$ is odd, $P$ is also Sylow in $A$.
Retain the actual $\Gamma$-stable local
subgroup $M$ from
\cite[Proposition 5.11]{JohanssonSuzukiRee},
where $\Gamma=N_A(P)$ and
$N_S(P)\le M<S$. The argument does not
replace $M$ by $N_S(P)$. Put $L=M\Gamma$.
Brauer correspondence gives the unique
full-defect blocks $B_0(M)$ and $B_0(L)$,
and the cited base pairing restricts to
their height-zero sets.

For $S\le W\le A_\chi$, the quotient
$W/S$ is cyclic of order at most two.
An invariant base character extends,
and every character above it is a
quotient-line twist of equal degree.
These degrees are prime to $p$, so the
global and local characters lie in their
respective unique full-defect blocks.
Because $N_W(P)\le W\cap L$, the local
principal block induces to the global
principal block. This includes every
common quotient coefficient.

Finally retain the full semidirect
ambient required for the character-triple
comparison. If $\Gamma_0$ is the relevant
mixed stabilizer, the action map
\(S\rtimes\Gamma_0\xrightarrow{\pi} A,
 \; \pi(s,\gamma)=\operatorname{inn}(s)\gamma\)
has a diagonal kernel contained in the
local semidirect group. It need not be
central. Pull back the same global and
local models through $\pi$, using the
same section and cochain for the
nonsplit outer action. The specified
block-butterfly transport
\cite[Lemma 1.10]{ChenReduction} preserves the
common kernel action and all intermediate
block inductions. Conjugation and the
cyclotomic action commute with the
pullback, so the original mixed
comparison functions and factor sets
remain paired.

For a nontrivial radical subgroup which
is not Sylow, the global exact-defect set
is empty because $S$ has no block of that
defect. Brauer correspondence gives the
empty local set as well. The trivial
subgroup uses the identity. Together these cases verify
Definition~1.4 of \cite{ChenReduction}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:family-sporadic}]
Proposition~\ref{prop:mathieu-eleven-twentythree} treats
$M_{11}$ and $M_{23}$. For $M_{24},J_1,J_4,Co_2,Co_3,
Fi_{23},Ly,Th$ and the Monster, the blockwise maps
constructed above have the actual defect normalizer as
endpoint. Their multiplier and outer group are trivial,
so the direct-product argument at the beginning of this
section supplies all implementing-group and coefficient
relations. The proper noncyclic blocks are treated by
the separate Green, source and character comparisons
above. They are not included merely because the
full-defect correspondence is known.

For $Co_1$, $Ru$ and the Baby Monster, retain the
central-character fibres of their double covers.
Proposition~\ref{prop:inner-central-butterfly} transports
the stated blockwise pairs on each fibre with the same
central scalar. The proper-defect blocks use the source
and local models given above, and cyclic blocks use
the block-stabilizer-equivariant cyclic correspondence.
The common central kernel is factored out on both sides
with its actual normalizer.

The remaining sporadic groups are
$M_{12},M_{22},J_2,J_3,HS,McL,He,Suz,O'N,HN,Fi_{22}$
and $Fi_{24}'$. The constructions above retain their
universal-cover central fibres and actual outer extensions.
On an outer-fixed parent the specified extension torsors
have the same Galois action. On a moved parent the
ordinary inertia is the base group and the same
transport determines the mixed return. For cyclic
proper blocks, the Dade exceptional pairing also
preserves the actual coefficient action and common
quotient twists. In particular, the four-point
five-block of $Fi_{24}'$ and its triple-cover fibres
retain both the third-root central action and the
independent fifth-root action.

For each of these pairs,
Proposition~\ref{prop:index-two-block-upgrade} aligns
the ordinary upper block by the common rational sign
without altering the mixed comparison. The single-cover
cases keep their unique cover. Central fibres moved by
the outer involution are transported together with their
Brauer roots. The resulting relation holds for every
ordinary intermediate group, and the block Butterfly
theorem \cite[Lemma 1.10]{ChenReduction} retains all
inverse-factor coefficients and implementing-centralizer
scalars. The separate block lists above exhaust the
positive defects for each group and central fibre.
Zero and central defects use the identity, and absent
exact defects give empty sets.

These cases include all twenty-six sporadic groups.
Proposition~\ref{prop:tits-i-amn} supplies the Tits group,
including its nonsplit outer extension. Hence the
inductive condition holds in every stated case.
\end{proof}

\chapter{Completion of the Alperin--McKay--Navarro Conjecture}\label{sec:main-proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Theorem~\ref{thm:family-alternating} establishes the inductive
Alperin--McKay--Navarro condition for every simple alternating
group at $p$, including the universal covers in degrees $5,6,7$.
Theorem~\ref{thm:family-suzuki-ree} establishes the condition
for the Suzuki and Ree groups, including the two small derived
groups and the exceptional Suzuki cover.
Theorem~\ref{thm:family-linear} supplies every simple linear group
at every prime, including its exceptional covers.
Theorem~\ref{thm:family-unitary} supplies every simple unitary
group at every prime, including its exceptional multipliers.
Theorem~\ref{thm:family-odd-orthogonal} supplies every simple
odd-dimensional orthogonal group, including the exceptional cover
of $\Omega_7(3)$.
Theorem~\ref{thm:family-symplectic} supplies every simple symplectic
group, including the exceptional double cover of
$\operatorname{Sp}_6(2)$.
Theorem~\ref{thm:family-even-orthogonal} supplies every simple
even-dimensional orthogonal group, including full triality and
the exceptional cover of $O_8^+(2)$.
Theorem~\ref{thm:family-g2-f4-triality} supplies all simple
groups of types $G_2$, $F_4$ and ${}^3D_4$ at every prime.
Theorem~\ref{thm:family-e6} supplies both $E_6$ forms,
including the exceptional cover of ${}^2E_6(2)$.
Theorem~\ref{thm:family-e7} supplies the $E_7$ family
with both faithful scalar embeddings.
Theorem~\ref{thm:family-e8} supplies the $E_8$ family
for every prime.
Theorem~\ref{thm:family-sporadic} supplies every sporadic
group and the Tits group. The classification of finite simple
groups therefore gives the inductive condition for every
nonabelian composition factor of $G$. The reduction
theorem of \cite{ChenReduction} gives a block-preserving
equivariant correspondence for each defect group. Its restriction
to $\Irr_0(b)$ is the asserted $(\mathcal H_p)_b$-equivariant
bijection onto $\Irr_0(c)$. Taking $\sigma$-fixed points gives
Conjecture~\ref{conj:amn}.
\end{proof}

\chapter*{Acknowledgements}
\addcontentsline{toc}{chapter}{Acknowledgements}
Artificial intelligence identified the relevant approaches in the Galois--McKay manuscript~\cite{GMdraft} and the two papers of Tang~\cite{TangFurtherAM,TangG2TrialityAM}, and produced this proof in approximately 30 hours.

\end{document}